\documentclass[11pt]{article}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\HH}{\mathcal H}
\newcommand{\LL}{\mathcal L}
\newcommand{\ind}{\mathbf1}
\newcommand{\mathbox}[1]{{#1}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}

\title{Generic regularity for increasing families of solutions of the
classical obstacle problem in dimension seven}
\author{Yuanyang Hu\\[3pt]
\small School of Mathematics and Statistics, Henan University\\
\small Kaifeng 475004, China}
\date{20 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We present a proposed proof of Schaeffer's generic regularity conjecture
in dimension seven for increasing families of solutions of the classical
obstacle problem. In the three-dimensional thin obstacle problem we
classify the contact arcs at degrees between three and four by counting
the zeros of a tangential derivative with zero mean on the equator.
\end{abstract}


{\small\tableofcontents}
\section{Introduction and main results}\label{sec:intro}

Consider an increasing one-parameter family of solutions of the
classical obstacle problem with the boundary growth condition
\eqref{eq:boundary-increase} below. For which parameters does the interior
free boundary contain a singular point? Schaeffer's conjecture
\cite{Sch74,FRS20} asserts that the set of such parameters has
Lebesgue measure zero. Monneau \cite{Mon03} settled the
planar case for increasing Dirichlet data. Figalli, Ros-Oton and
Serra \cite[Theorem~1.1]{FRS20} proved generic regularity through
dimension four. In dimension seven their theorem gives zero
three-dimensional Hausdorff measure for the singular set for
almost every parameter. Kim \cite{Kim26} and Hu \cite{Hu26}
treat dimensions five and six, respectively.

We ask whether the singular set in dimension seven is empty
for almost every parameter under the boundary growth condition
of \cite[(1.2)]{FRS20}.
The comparison at two singular points uses the harmonic barriers of
\cite{Kim26} and the estimates for translated expansions in
\cite[Sections~5--6 and 10]{Hu26}. At a singular point of rank two, the Hessian of the quadratic
blow-up has a five-dimensional kernel. To estimate the change of
parameter in directions tangent to this kernel, we separate the
cubic and quartic terms in the expansion.

At points of rank one the proof leads to a three-dimensional thin
obstacle problem. Which contact sets can occur for a homogeneous
solution of degree between three and four? To answer this question
we differentiate in a direction parallel to the thin plane, chosen
so that the derivative has mean zero on the equator. The energy
identity for the derivative then has just one negative Fourier
mode. On a suitable circle of latitude this mode determines the
number of zeros. A winding number argument relates the four zeros
on that circle to the orders of vanishing at the ends of the
contact arcs.

\subsection{The increasing family}

For $x\in\R^7$ and $r>0$, let $B_r(x)$ be the open Euclidean ball
of radius $r$ centred at $x$, and write $B_r=B_r(0)$.
We write $B_r^k$ for the ball of radius $r$ about zero in $\R^k$,
$\mathbb S^{k-1}=\partial B_1^k$ and $\fint$ for the integral divided
by the measure of the domain of integration. Positive constants
$C_1,C_2,\ldots$ are local to each argument unless otherwise specified.
Let $u\in C^{1,1}_{\mathrm{loc}}(B_1)$ satisfy
\begin{equation}\label{eq:obstacle}
 \Delta u=\ind_{\{u>0\}},\qquad u\ge0
 \quad\text{in }B_1
\end{equation}
in distributions. When we use \eqref{eq:obstacle} on another
open set $U$, we require $u\in C^{1,1}_{\rm loc}(U)$ and impose
both conditions in $U$. Put $K=\{u=0\}$. For any real-valued function $f$,
define $f_+=\max\{f,0\}$ and $f_-=\max\{-f,0\}$.

Let $I=(-1,1)$ and $u\in C(\overline{B_1}\times I)$.
For $t\in I$ write $u^t(x)=u(x,t)$ and assume that
$u^t\in C^{1,1}_{\mathrm{loc}}(B_1)$ solves \eqref{eq:obstacle}
in distributions. Suppose $u^s\le u^t$ whenever $s,t\in I$ and
$s<t$. Assume further that for each $s\in I$ and each nonempty
compact set
$F\subset\partial B_1\cap\{u^s>0\}$, there exists
$c_{s,F}>0$ such that
\begin{equation}\label{eq:boundary-increase}
 \inf_F(u^t-u^s)\ge c_{s,F}(t-s)
 \quad\text{for }s<t<1.
\end{equation}
Write $K_s=\{x\in B_1:u^s(x)=0\}$ for $s\in I$. A point $x_0\in\partial\{u^t>0\}\cap B_1$ is singular if
the functions $r^{-2}u^t(x_0+r\,\cdot)$ converge locally
uniformly, as $r\downarrow0$, to a nonnegative homogeneous quadratic
polynomial with Laplacian one. Let $\Sigma^t$ be the set of
these points. Write
$\pi_t(x,t)=t$ and $\pi_x(x,t)=x$.
Write $\LL^1$ for Lebesgue outer measure on $I$ and $\HH^k$ for
$k$-dimensional Hausdorff measure.

For a singular pair $p=(x,s)$, that is, $s\in I$ and $x\in\Sigma^s$,
let $P_p$ be the quadratic blow-up centred at $x$. Put
$L_p=\ker D^2P_p$ and $k_p=\rank D^2P_p$.
The rank of $p$ is $k_p$. By $\Gamma^s$ we denote
$\partial\{u^s>0\}\cap B_1$.

Let $\dim_{\HH}$ denote Hausdorff dimension, with
$\dim_{\HH}\varnothing=0$. For a set $E$ of singular pairs put
$E_t=\{x:(x,t)\in E\}$. Write $U_p(X)=u^s(x+X)$ and
$K_p=\{X:x+X\in K_s\}$ for $p=(x,s)$, using $X\in B_1-x$.
Then $U_p$ solves \eqref{eq:obstacle} in $B_1-x$ with contact set
$K_p$, and $U_p(0)=|\nabla U_p(0)|=0$.
We use $\ell(r)=\log(1/r)$ for $0<r<1$.

\begin{theorem}\label{thm:main}
Let $u\in C(\overline{B_1}\times I)$ be nondecreasing in $t$ and
satisfy \eqref{eq:boundary-increase}. Suppose each
$u^t\in C^{1,1}_{\mathrm{loc}}(B_1)$ solves \eqref{eq:obstacle}
in $B_1$ in the sense of distributions. Then
\[
 \mathbox{\Sigma^t=\varnothing
       \quad\text{for almost every }t\in I.}
\]
For each such $t$, $\Gamma^t$ is locally a real analytic hypersurface.
\end{theorem}

Theorem~\ref{thm:main} concerns a single exceptional set of
parameters for all points of $B_1$. We therefore estimate the
measure of the projection under $\pi_t$ of the singular pairs
$p=(x,s)$, treating each rank $k_p$ separately. On a Lipschitz
graph of dimension $d>1$, a bound of order $r^d$ for the change of
the parameter between centres at distance $r$ suffices to give a
null set of parameters. For the three-dimensional Signorini profiles whose contact arcs are
classified in
Theorem~\ref{thm:limit}, the relevant graph dimension is four.

Unless otherwise stated, singular pairs and parameter increments
refer to a family $(u^t)_{t\in I}$ satisfying the hypotheses of
Theorem~\ref{thm:main}.

\subsection{The frequency and the rank of the quadratic blow-up}

For a singular pair $p=(x,s)$ put $W_p=U_p-P_p$. Since
$\Delta P_p=1$, we have $\Delta W_p=-\ind_{K_p}$ in $B_1-x$
in distributions. If $W_p$ vanishes in
a neighbourhood of zero, set $\Phi_p=+\infty$. Otherwise let
\[
 \Phi_p=\lim_{r\downarrow0}
  \frac{r\int_{B_r}|\nabla W_p|^2}{\int_{\partial B_r} W_p^2}.
\]
The limit exists by \cite[Proposition 3.4]{FRS20}. Following the
distinction between ordinary and anomalous points in \cite{FS19},
write
\[
 \mathcal S=\{p:k_p\ge2\},\quad
 \mathcal A_k=\{p:k_p=k,\ \Phi_p=2\},\quad
 \mathcal O_k=\{p:k_p=k,\ \Phi_p\ge3\}
 \quad\text{for }2\le k\le7,
\]
where $p$ ranges over singular pairs. For $p\in\mathcal S$ set
\begin{equation}\label{eq:intro-directions}
 T_p=\left\{v\in\R^7:
   \left(\fint_{B_r}|\partial_v U_p|^2\right)^{1/2}
   =O(r^{3/2})\ \text{as }r\downarrow0\right\},
 \qquad \mathcal A_2^*=\{p\in\mathcal A_2:\dim T_p=4\}.
\end{equation}
The triangle inequality makes $T_p$ a linear space. By the
local $C^{1,1}$ bound, $r^{-2}U_p(r\,\cdot)$ converges to $P_p$
in $C^1_{\rm loc}$ as $r\downarrow0$. For $v\in T_p$,
\eqref{eq:intro-directions} gives
$\|r^{-1}\partial_v U_p(r\,\cdot)\|_{L^2(B_1)}=O(r^{1/2})$.
Hence $\partial_vP_p=0$ and $T_p\subset L_p$.

\subsection{Polynomial expansions at rank one}
\label{sec:odd-rank-one}

We use the polynomial expansion of Franceschini and Zato\'n
\cite[Sections 3 and 5]{FZ25}. Fix $n=7$ and a rank-one singular pair $p=(x_0,s)$.
Translate $x_0$ to zero and choose coordinates
$x=(y,z)\in\R^{n-1}\times\R$ in which the quadratic blow-up is
$p_2(x)=z^2/2$. Write $L=\{z=0\}$. In this construction $u$
denotes the single solution $U_p$ of \eqref{eq:obstacle} in the
translated and rotated coordinates.

In the recursive construction we allow the homogeneous terms
$p_j$ with $j\ge3$ to vanish identically. Start with $A_2=z$ and
$P_2=p_2$. Given homogeneous harmonic
polynomials $p_i$ of degree $i$ vanishing on $L$ for $3\le i\le j$,
choose the homogeneous polynomial $R_{j-1}$ of degree $j-1$ so that
\[
 A_j=A_{j-1}+p_j/z+zR_{j-1},\qquad
 \Delta(A_j^2/2)=1+O(|x|^j).
\]
Here $p_j/z$ denotes the polynomial quotient. The equation for
$R_{j-1}$ prescribes $\Delta(z^2R_{j-1})$ in the space of homogeneous
polynomials of degree $j-1$. This linear map is invertible, since a
harmonic polynomial divisible by $z^2$ vanishes by uniqueness for its
Cauchy data on $L$. If $P_j$ is the Taylor polynomial of $A_j^2/2$
through degree $j+1$, we have
\begin{equation}\label{eq:odd-square}
 \Delta P_j=1,\quad A_j=z+O(|x|^2),\quad
 P_j=A_j^2/2+O(|x|^{j+2}),\quad
 P_j=P_{j-1}+p_j+O(|x|^{j+1})
\end{equation}
for $j\ge3$, by \cite[Lemma 3.1 and Proposition 3.3]{FZ25}.
The first three identities hold also for $j=2$ since $A_2=z$.

Let $\mathcal T_2$ be the set of rank-one singular pairs. For $j\ge3$,
let $\mathcal T_j$ consist of the pairs in $\mathcal T_{j-1}$ for
which there is a homogeneous harmonic polynomial $p_j$ of degree
$j$, vanishing on $L$, such that
\[
 r^{-j}(u-P_{j-1})(r\,\cdot)\to p_j
 \quad\text{in }H^1_{\rm loc}(\R^n)\cap C_{\rm loc}(\R^n)
 \text{ as }r\downarrow0.
\]
This definition of $\mathcal T_j$ agrees with
\cite[Definition 5.1]{FZ25}. For $v=u-P_j$ put
\[
 h_v(r)^2=\int_{\partial B_1}v(r\theta)^2\,dS_\theta,\qquad
 D_v(r)=r^{2-n}\int_{B_r}|\nabla v|^2.
\]
Using the truncated frequencies of \cite[Definition~5.5]{FZ25}
in the range of \cite[Proposition~4.2 and Remark~5.2]{FZ25}, put
\[
 \lambda_j=\sup_{j\le\gamma<j+2}\lim_{r\downarrow0}
 \frac{D_v(r)+\gamma r^{2\gamma}}{h_v(r)^2+r^{2\gamma}}
 \quad\text{on }\mathcal T_j.
\]

Let $d\ge2$, let $\Omega\subset\R^d$ be open and let $L$ be a
hyperplane in $\R^d$. We call $Q\in C(\Omega)\cap H^1_{\rm loc}(\Omega)$
a Signorini solution in $\Omega$ with thin plane $L$ if
\begin{equation}\label{eq:signorini}
 \begin{aligned}
 Q&\ge0 &&\text{on }\Omega\cap L,\\
 \Delta Q&\le0 &&\text{in }\Omega,\\
 \Delta Q&=0 &&\text{in }\Omega\setminus (L\cap\{Q=0\}).
 \end{aligned}
\end{equation}
The last two conditions hold in the sense of distributions.
Thus $-\Delta Q$ is a nonnegative measure supported on the
contact set $\Omega\cap L\cap\{Q=0\}$. We specify evenness
across $L$ separately whenever it is required.

For $l\in\{3,4,5\}$ put
$\mathcal B_l=\{p\in\mathcal T_l:l<\lambda_l(p)<l+1\}$.
Let $\mathcal N$ denote the rank-one pairs at which
$r^{-3}(U_p-P_p)(r\,\cdot)$ converges locally uniformly to a
nonharmonic homogeneous function of degree three.

For $p\in\mathcal B_3$ let $\mathcal C_p$ be the set of limits of
$v(r\,\cdot)/h_v(r)$ in $H^1_{\rm loc}\cap C_{\rm loc}$ along
sequences $r\downarrow0$, with $v=U_p-P_{3,p}$ and $P_{3,p}$
the polynomial $P_3$ at $p$. By \cite[Proposition 5.9]{FZ25},
$\mathcal C_p$ is nonempty and compact in the stated topology.
Each $q\in\mathcal C_p$ solves \eqref{eq:signorini} in $\R^7$
with thin plane $L_p$ and is homogeneous of degree $\lambda_3(p)$. Let $\mathcal B_3^*$ consist
of the pairs $p\in\mathcal B_3$ for which there is a four-dimensional
subspace $F\subset L_p$ such that
\[
 q(X+Y)=q(X)
 \quad\text{for every }q\in\mathcal C_p,\ X\in\R^7,\ Y\in F .
\]
Write $v^{\rm ev}$ for the even part of $v$ with respect to
$L_p$. Let $\mathcal J$ be the set of $p\in\mathcal B_3^*$ for
which there are a finite set $D_p\subset(3,5)$, an integer
$J_p\ge0$ and continuous functions $F_{p,\nu,j}$ on $\R^7\setminus L_p$
such that
\begin{equation}\label{eq:intro-finite}
 v^{\rm ev}(rX)=\sum_{\nu\in D_p}\sum_{j=0}^{J_p}
 r^\nu\ell(r)^jF_{p,\nu,j}(X)+O(r^5\ell(r)^4)
 \quad\text{as }r\downarrow0
\end{equation}
uniformly on compact subsets of $\R^7\setminus L_p$.
Put $E=\mathcal B_3^*\setminus\mathcal J$. For $q\in\mathcal C_p$
let $K(q)=\{X\in L_p:q(X)=0\}$. Let $\mathcal H_*$ be the subset
of $\mathcal B_3^*$ consisting of the pairs $p$ for which, for every $q\in\mathcal C_p$, there
is a unit vector $e_q\in L_p$ with
\[
 \operatorname{int}_{L_p} K(q)=\{X\in L_p:X\cdot e_q<0\}.
\]

\begin{theorem}\label{thm:reduction}
For the family $(u^t)_{t\in I}$ of solutions of
\eqref{eq:obstacle} in Theorem~\ref{thm:main},
$\Sigma^t=E_t$ for almost every $t\in I$. There exists
$\delta\in(0,1)$ depending only on the dimension such that
$\pi_t E$ is the union of a set of Lebesgue outer measure zero
and countably many images $f_i(D_i)$, where $D_i\subset\R^4$.
For each $i$ there is a Lipschitz graph parametrization
$X_i:D_i\to\R^7$ such that $(X_i(y),f_i(y))\in E$ for $y\in D_i$.
The parameter function $f_i:D_i\to I$ satisfies
\[
 |f_i(y)-f_i(y')|\le C_i |y-y'|^{3+\delta}
        \quad\text{for }y,y'\in D_i .
\]
In particular, if $\dim_{\HH}\pi_x E\le3+\delta$, then
$\Sigma^t=\varnothing$ for almost every $t\in I$.
Moreover, $\dim_{\HH}(\mathcal H_*)_t=0$ for almost every $t\in I$.
\end{theorem}

The graph domains may be arbitrary subsets of their coordinate
planes. Since $E$ consists of rank-one pairs, the equality
$\Sigma^t=E_t$ for almost every $t$ in Theorem~\ref{thm:reduction} gives
\[
 \mathbox{\LL^1(\pi_t\mathcal S)=0.}
\]
Thus almost every member of the family is free of singular points
of rank at least two. For each $p\in E$, there is a four-dimensional subspace
$F\subset L_p$ along which every $q\in\mathcal C_p$ is invariant
under translations. The expansion defining $\mathcal J$ is required
only on compact subsets of the two open half-spaces. The set
$\mathcal J$ has null parameter projection.

\subsection{The angular trace in three variables}

Let $\mathfrak L$ be the set of positive real numbers $\lambda$
for which there is a nonzero solution $Q$ of \eqref{eq:signorini}
in $\R^3$ with thin plane $\{z=0\}$, even in $z$, such that $Q(rX)=r^\lambda Q(X)$ for
$r>0$ and $X\in\R^3$. At $p\in\mathcal B_3^*$ fix a four-dimensional subspace
$F\subset L_p$ such that $q(\cdot+Y)=q$ for every $Y\in F$
and every $q\in\mathcal C_p$. Choose an orthonormal
basis $e_1,e_2$ of $L_p\cap F^\perp$ and a unit normal $n$ to
$L_p$. For $q\in\mathcal C_p$ put
\[
 \widetilde q(x_1,x_2,z)=q(x_1e_1+x_2e_2+zn),\qquad
 Q=\widetilde q/\|\widetilde q\|_{L^2(\mathbb S^2)} .
\]
The norm is positive by homogeneity and invariance along $F$.
The odd part of $q$ across $L_p$ is harmonic by reflection and
vanishes since $\lambda_3(p)$ is nonintegral. Testing the
distributional conditions in \eqref{eq:signorini} for $q$ against
products of test functions on $F^\perp$ and a nonnegative function
of integral one in $C_c^\infty(F)$ gives the same conditions for
$\widetilde q$ by invariance along $F$. Thus $Q$ is an even
solution of \eqref{eq:signorini} in $\R^3$ with thin plane
$\{z=0\}$ and degree $\lambda_3(p)$.
Define the trace $f$ and its Fourier coefficients by
\begin{equation}\label{eq:intro-angular}
 f(\theta)=Q(\cos\theta,\sin\theta,0),\qquad
 f_k=\frac1{2\pi}\int_0^{2\pi}f(\theta)e^{-{\rm i}k\theta}\,d\theta
 \quad\text{for }k\in\mathbb Z .
\end{equation}
Changing the orthonormal basis of $L_p\cap F^\perp$ rotates
or reflects the circle, so each $|f_k|$ is independent of that
choice.
For $s,z\in\R$ let $Q_{7/2}(s,z)=
\operatorname{Re}(s+{\rm i}|z|)^{7/2}$, using the argument in
$[0,\pi]$ and the value zero at the origin.

Put $\mathfrak L_{3,4}=\mathfrak L\cap(3,4)$ and
$\lambda_*=\sup\mathfrak L_{3,4}$. The example $Q_{7/2}$ gives
$7/2\in\mathfrak L_{3,4}$. We use \eqref{eq:intro-angular}
also for the trace of a homogeneous Signorini solution in three
variables.

Let $E^+$ consist of the pairs $p\in E$ for which
$\mathcal C_p$ is a singleton or
$\liminf_{r\downarrow0}r^{-\lambda_3(p)}h_v(r)>0$,
where $v=U_p-P_{3,p}$.

\begin{theorem}\label{thm:angular}
For every $M>0$, the set $\mathfrak L\cap(0,M]$ is finite. Moreover,
\[
 \mathfrak L_{3,4}\subset (\tfrac{436}{125},\tfrac{357}{100}),\qquad
 \tfrac{3557}{1000}<\lambda_*<\tfrac{357}{100} .
\]
Let $Q$ be a nonzero solution of \eqref{eq:signorini} in $\R^3$
with thin plane $\{z=0\}$, even in $z$ and homogeneous of degree
$\lambda\in(3,4)$. Then $\lambda=\lambda_*$ if and only if $Q$
is invariant under rotation through $2\pi/3$ about the $z$-axis.
Any two such solutions of degree $\lambda_*$ agree up to a rotation
about that axis and multiplication by a positive constant.
\end{theorem}

In terms of the angular trace, the symmetry in
Theorem~\ref{thm:angular} is equivalent to $f_1=0$.
For every $Q$ satisfying the hypotheses of Theorem~\ref{thm:angular}
and the normalization $\|Q\|_{L^2(\mathbb S^2)}=1$,
Lemma~\ref{lem:separated} gives $|f_1|\ge c_*$ if $f_1\ne0$.
The constant $c_*>0$ is independent of $Q$.

To prove that $\mathfrak L\cap(0,M]$ is finite, we study
the equation for $Q$ on the upper hemisphere.
When several endpoints of the contact arcs approach each other,
we separate them at successive scales. On the intervening
half-annuli the mixed boundary conditions allow separation of
variables. This reduces the possible eigenvalues to critical
values of functions of finitely many real parameters. The finiteness
theorem for definable subsets of the line \cite{DMM94} applies
even when logarithms of the ratios of the radii occur.

\subsection{Uniqueness and the possible contact arcs}

For $p\in E$ put $\lambda=\lambda_3(p)$. Define $Q_p$, whenever
the limit exists, by
\begin{equation}\label{eq:intro-limit}
 Q_p=\lim_{r\downarrow0}r^{-\lambda}(U_p-P_{3,p})(r\,\cdot)
   \quad\text{in }C_{\rm loc}(\R^7)\cap H^1_{\rm loc}(\R^7).
\end{equation}
Let $\mathcal B_{\rm lim}$ be the set of $p\in E$ for which this
limit exists and is nonzero. For $p\in\mathcal B_{\rm lim}$,
$\mathcal C_p$ consists of the single function
$q=Q_p/\|Q_p\|_{L^2(\mathbb S^6)}$. Restrict $q$ to $F^\perp$
and normalize on $\mathbb S^2$ to obtain $Q$ as above. Define $f$ by
\eqref{eq:intro-angular} and put
\[
 g(\theta)=-\partial_z Q(\cos\theta,\sin\theta,0+)
      \quad\text{for }\theta\in\R/(2\pi\mathbb Z).
\]
The Signorini conditions give $f\ge0$, $g\ge0$ and $fg=0$ on
the equator. Let $D$ be the union of the nondegenerate closed
arcs on which $f=0$, and let $O$ be the complement of $D$ in
the equator. At an endpoint $\theta_0$ of $D$ we call
$\nu$ the order of $f$ from $O$ if
$f(\theta)=a|\theta-\theta_0|^\nu(1+o(1))$ as $\theta\to\theta_0$
from $O$, with $a>0$. For an isolated zero in an open arc we
use the same definition from both sides, for either $f$ or $g$.

Define $\mathcal Z_0\subset\mathcal B_{\rm lim}$ by requiring
that $Q$ be a positive multiple of $Q_{7/2}(x_1,z)$ after a
rotation in the thin plane. For any nonzero even homogeneous
Signorini solution in three variables of degree in $(3,4)$
we use the same notation $Q,f,g,D,O$ after normalization on
$\mathbb S^2$.

Let $\lambda_{\rm min}=\min\mathfrak L_{3,4}$ and let
$\lambda_{\rm e}$ be the least degree in $\mathfrak L_{3,4}$
for which a nonzero even homogeneous Signorini solution in
$\R^3$ is invariant under $x_2\mapsto-x_2$.
Both minima exist by Theorem~\ref{thm:angular} and the example
$Q_{7/2}$.

\begin{theorem}\label{thm:limit}
We have
\[
 \tfrac{436}{125}<\lambda_{\rm min}\le\lambda_{\rm e}<\tfrac72 .
\]
Let $Q$ solve \eqref{eq:signorini} in $\R^3$ with thin plane
$\{z=0\}$. Suppose $Q$ is even in $z$, homogeneous of degree in
$(3,4)$ and satisfies $\|Q\|_{L^2(\mathbb S^2)}=1$.
Either $D$ is a closed semicircle and $Q$
has degree $7/2$, or $D$ consists of three disjoint closed arcs
of positive length. In the second case each component of $D$ and
of $O$ has length less than $\pi$, all six endpoints have order
$3/2$, and
\[
 \mathbox{f>0\ \text{in } O,\qquad
          g>0\ \text{in }\operatorname{int}D.}
\]
\end{theorem}

Theorem~\ref{thm:limit} fixes the geometry required to estimate
the parameter on four-dimensional graphs. The estimates near a
semicircle use the explicit homogeneous functions on a slit.
When $D$ consists of three arcs, we use $f>0$ in $O$ and
$g>0$ in $\operatorname{int}D$ to compare the contact sets
on overlapping annuli. Section~\ref{sec:latitude-upper} gives the Fourier estimate
for a tangential derivative. Section~\ref{sec:count-boundary}
then gives the boundary zero count.

Corollary~\ref{cor:pure-null} gives $\LL^1(\pi_t\mathcal Z_0)=0$.
Fix $p\in E$ on a piece of Corollary~\ref{cor:transfer} with
$l=3$ and exponent $\omega>4$. For small $R>0$, take $V_{p,R}$
as in Section~\ref{sec:nonintegral}. It solves \eqref{eq:signorini}
in $B_{4R}$ with thin plane $L_p$, is even across $L_p$ and
approximates $(U_p-P_{3,p})^{\rm ev}$ as in \eqref{eq:mixed-replacement}.
Here $\widehat T_p$ consists of the vectors $a\in L_p$ for which
$(\fint_{B_R}|\partial_a V_{p,R}|^2)^{1/2}=O(R^{\omega-1})$
as $R\downarrow0$ (Section~\ref{sec:two-dimensional-reduction}).
Assume $\dim \widehat T_p=4$ and put $\lambda=\lambda_3(p)$.
To prove convergence in \eqref{eq:intro-limit} at $p$, we control
both $v(r\,\cdot)/h_v(r)$ and $r^{-\lambda}h_v(r)$, where
$v=U_p-P_{3,p}$. Among nonnegative equatorial traces with
prescribed first and third complex Fourier coefficients, we
minimize the angular energy. Near $(f_1,f_3)$ for a normalized
homogeneous solution $Q$ of \eqref{eq:signorini} in $\R^3$ of
degree $\lambda$, even in $z$ with thin plane $\{z=0\}$, the
minimum depends differentiably on the real and imaginary parts
of the two prescribed coefficients. For all sufficiently large integers $i$, set $r_i=2^{-i}$ and let $H_i$
be the $L^2$ norm on the upper unit hemisphere of
$V_i(Z)=W_{8r_i}(r_i Z)$, where $W_{8r_i}$ is the even solution
of \eqref{eq:signorini} in $B_{16r_i}^3$ with thin plane
$\{z=0\}$. In coordinates $(Y,Z)\in \widehat T_p\times \widehat T_p^\perp$,
for $r=8r_i$ the boundary values of $W_r$ on $\partial B_{2r}^3$ are
$\int_{B_r^4}\eta_r(Y)V_{p,4r}(Y,Z)\,dY$, with
$\eta_r(Y)=r^{-4}\eta(Y/r)$ for a nonnegative
$\eta\in C_c^\infty(B_1^4)$ of integral one. The gradient inequality of
Proposition~\ref{prop:angular-gradient}, proved by adapting
Kurdyka's argument \cite{Kurdyka98}, controls the cumulative changes in the traces divided by $H_i$
and in $\log(H_i/r_i^\lambda)$.

Near the trace of the two-variable profile $Q_{7/2}$, the
minimum is nonpositive by Lemma~\ref{lem:cusp-min}. The proof
uses positive combinations of two reflected traces whose
interaction energy is negative. This sign yields a power rate
of convergence for the two-variable profile.

When every endpoint of $D$ has order $3/2$, $f>0$ in $O$ and
$g>0$ in $\operatorname{int}D$, we compare the contact sets of
the three-dimensional solutions of \eqref{eq:signorini} on
overlapping annuli. For the resulting planar slit and its product
with $\R^4$, Lemma~\ref{lem:kernel} constructs even harmonic
functions $H$ and $G$ off the respective slits. Away from the origin,
each has zero trace on its slit and zero normal derivative on the
rest of the thin plane. Let $n$ be the positive unit vector in
the $z$ direction. Along the ray $Rn$ for $R>0$, $H$ gives a lower bound for the
increment divided by the difference of the parameters, up to a
positive factor. The seven-dimensional function $G$ is singular at zero. The Laplacian of the product of a cutoff with $G$
supplies the kernel in \eqref{eq:var-moment}. The flux identity gives
$R^5H(Rn)G(Rn)\to c$ as $R\downarrow0$ for some $c\in(0,\infty)$.
This relation between the normalizations yields a fourth-order
parameter estimate using the convergence in \eqref{eq:intro-limit}.

The convergence argument also gives a result for the thin
obstacle problem in three variables. Let $r_0>0$ and let $w$
solve \eqref{eq:signorini} in $B^3_{r_0}$ with thin plane
$\{z=0\}$. Suppose $w$ is even in $z$ and
$H(r)=\|w(r\,\cdot)\|_{L^2(\mathbb S^2)}>0$ for $0<r<r_0$.
Since $H(r)>0$, the frequency calculation
of \cite{ACS08,GP09}, carried out in \eqref{eq:window-almgren}
and valid also in dimension three, gives the existence of the limit
\[
 \lambda=\lim_{r\downarrow0}
        \frac{\int_{B^3_r}|\nabla w|^2}{r H(r)^2}.
\]
\begin{theorem}\label{thm:thinlimit}
Let $w$ be an even solution of \eqref{eq:signorini} in $B^3_{r_0}$
with thin plane $\{z=0\}$ and $H(r)>0$ for $0<r<r_0$.
If its limiting frequency $\lambda$ at zero lies in $(3,4)$, then $r^{-\lambda}w(r\,\cdot)$ converges locally
uniformly and strongly in $H^1_{\rm loc}(\R^3)$ as $r\downarrow0$
to a nonzero $\lambda$-homogeneous solution $Q$ of \eqref{eq:signorini}
in $\R^3$ with thin plane $\{z=0\}$, even in $z$.
If, after a rotation of the thin plane, $Q$ is a positive multiple
of $Q_{7/2}$, then there exist $\epsilon>0$ and $C_1>0$ such that
\[
 \sup_{B_r^3}|w-Q|\le C_1 r^{7/2+\epsilon}
       \quad\text{for all sufficiently small }r>0 .
\]
\end{theorem}

\subsection{Contact measures at anomalous points}

We also study a single solution $u^s$ of \eqref{eq:obstacle}
at a rank-two singular pair $p=(x,s)$ with $\Phi_p=2$. For $p\in\mathcal A_2$
and sufficiently small $r>0$, set
\[
 a_p(r)=r^{-2}\|W_p(r\,\cdot)\|_{L^2(\mathbb S^6)},\qquad
 \eta_p(r)=\log(1/a_p(r)),\qquad
 \nu=\left(\frac{21}{4\HH^6(\mathbb S^6)}\right)^{1/2}.
\]
When $p\in\mathcal A_2^*$ choose a unit vector $e_p\in L_p\cap T_p^\perp$.
The square $(X\cdot e_p)^2$ is independent of the choice of sign.

\begin{theorem}\label{thm:measure}
Let $p=(x,s)$ be a singular pair of rank two with $\Phi_p=2$.
For the solution $U_p$ of \eqref{eq:obstacle} in $B_1-x$ and its
contact set $K_p$, we have
\[
 \lim_{r\downarrow0}\frac{\eta_p(r)}{\sqrt{\ell(r)}}=2,\qquad
 \sup_{X\in r^{-1}K_p\cap B_1}\operatorname{dist}(X,L_p)
 \le C_p\sqrt{\frac{a_p(r)}{\eta_p(r)}}
 \quad\text{for all sufficiently small }r>0 .
\]
At each $p\in\mathcal A_2^*$ we also have
\[
 \frac{\eta_p(r)}{a_p(r)}\ind_{r^{-1}K_p}\,dX
 \rightharpoonup 8\pi\nu (X\cdot e_p)^2\,\HH^5\lfloor L_p
 \quad\text{as }r\downarrow0
\]
against compactly supported continuous functions on $\R^7$.
\end{theorem}

Fix $p\in\mathcal A_2^*$ and a unit vector $e\in T_p$.
For $y,y'\in T_p$ and $Z\in T_p^\perp$, consider the difference
$\partial_e U_p(y'+Z)-\partial_e U_p(y+Z)$. It is harmonic in
the eleven variables $(y,y',Z)$ wherever $U_p(y'+Z)>0$ and
$U_p(y+Z)>0$.
After subtraction of terms linear in the normal derivatives, a
quadratic limit constrains the limiting directions of the centres.
Where the difference decays faster, we combine translations with
rotations to compare the translates $U_p$ and $U_{p'}$ of the
classical obstacle solutions at two singular pairs $p$ and $p'$.
This first
gives a parameter modulus of order $r^{4-\epsilon}$ for each
$0<\epsilon<1$. To reach the fourth power, we use the contact
measure to find a length scale on which the free boundary is a
smooth graph. On these graphs an alternating sum over six or eight
points cancels all quadratic terms. A comparison on a planar sector
then bounds the sum in terms of the increase of the solution.
Integration along the rotations gives the fourth power on
countably many pieces outside a set with null parameter image.

At an ordinary rank-two pair $p\in\mathcal O_2$, let $R$ denote
the remainder after subtraction of the quadratic and cubic terms.
Under the hypotheses of Proposition~\ref{prop:ordseven},
$\ell(r)R(r\,\cdot)/r^3$ converges in $H^1(B_2)$ to a nonzero
homogeneous cubic $Q$ as $r\downarrow0$. To compare two centres,
we use moments of $\partial_e R$ in directions $e\in L_p$ for
which $\partial_e Q=0$. The measure in
Theorem~\ref{thm:measure} arises instead from integrating a Newtonian
potential over the five-dimensional plane $L_p$.

\subsection{Rank-one points and the thin obstacle problem}

At a rank-one pair $p$, we compare the trace and one-sided
normal derivative of a solution of \eqref{eq:signorini} in a ball
centred at zero with those of a homogeneous limit on the same
thin plane $L_p$. We use
one-sided regularity \cite{AC06}, the measure estimate for the
relative free boundary \cite{FoSp18}, and the restrictions on
the possible homogeneities \cite{SYgap,FSgap}. The analysis of
singular points by Garofalo and Petrosyan \cite{GP09} uses
monotonicity formulas for the lower dimensional obstacle problem.
Colombo, Spolaor and Velichkov \cite{CSV20} proved epiperimetric
inequalities at frequency $3/2$ and at the even integers.
Carducci and Velichkov \cite{CV25} obtained a rate of convergence
at odd frequencies. Franceschini and Serra \cite{FSthin} proved
partial regularity for the thin obstacle problem, and
Fern\'andez-Real and Torres-Latorre \cite{FRTL} studied generic
regularity for increasing families.

We use the analysis of integer frequencies and of half-space
solutions of frequency $7/2$ by Savin and Yu \cite{SYodd,SYhalf}.
The construction of Franceschini and Savin \cite[Theorem~1]{FScones}
with $m=3$ provides the three-dimensional solution whose degree
is characterized in Theorem~\ref{thm:angular}.

For $p=(x,s)$ and $p'=(x',t)$ in $\mathcal B_3$ with $s\le t$,
we compare the increment $u^t-u^s$
at successive radii $r$ with tangential derivatives of $V_{p,r}$.
Here $V_{p,r}$ solves \eqref{eq:signorini} in $B_{4r}$ with thin
plane $L_p$, is even across $L_p$ and approximates
$(U_p-P_{3,p})^{\rm ev}$ in $L^\infty(B_{4r})$ as in
\eqref{eq:mixed-replacement}. A lower bound for the trace on a ball in $L_p$
improves the parameter estimate by a fixed positive power. If
five independent directions satisfy the resulting derivative
bound, the limit depends on two variables. In that case the
contact set can be compared with a region between two smooth
graphs away from the edge of a half-hyperplane. After excluding a set with null parameter image on
four-dimensional graphs, the comparison determines a fifth-degree
term in the expansion and gives the modulus $r^5\ell(r)$ on
countably many pieces. For pairs in $\mathcal H_*$ we obtain
a parameter estimate of order $4-2\epsilon$ for every
$0<\epsilon<1/4$ by using the first eigenfunction of the slit
and the gap between the degrees $5/2$ and $7/2$.

A separate comparison applies to a three-variable profile of
degree $7/2$ with a half-plane of contact and positive trace
throughout the complementary open half-plane. The normal derivative
may vanish on a ray inside the contact set. To estimate the
distance to the rotated profiles in \eqref{eq:profile3}, we use
the variational inequality and a lower bound for the Weiss energy
of the Signorini replacements. Each comparison profile is harmonic
off its slit, with zero trace on the slit and zero normal derivative
on the complementary half-plane. Weiss introduced this type
of functional for the classical obstacle problem \cite{Wei99}.
For the thin obstacle problem we use the normalization of
Garofalo and Petrosyan \cite{GP09}. The two estimates
eliminate the integral of the normal derivative, whose sign may
vary within the comparison family. A barrier near the ray then
gives a power improvement in the approximation by a solution on
a fixed slit.

For pairs in $\mathcal J$, we evaluate the increment along rays
at radii $2^k r$. A finite product of first-order difference
operators in $k$ removes the terms with degrees greater than
three. The coefficients left by the translation have degrees
between one and three. For $\nu,\nu+1\in D_p$ in \eqref{eq:intro-finite}, the first derivative of
the term of degree $\nu$ and the second derivative of the term
of degree $\nu+1$ both carry the factor $2^{k(\nu-1)}$ in
\eqref{eq:pin-taylor}. At the next order, \eqref{eq:pin-identity}
gives a second relation between the two limiting coefficients,
forcing both to vanish. This yields the parameter modulus
$r^4\ell(r)^4$.

\subsection{Parameter functions and their level sets}

The next result gives the endpoint estimate we use for level sets.
When the dimension of the domain equals the exponent, the conclusion
is the logarithmic case of the image criterion of Altaf and
Cs\"ornyei \cite[Theorem 2]{AC25}.

\begin{theorem}\label{lem:slice}
Let $d\ge k>1$ be integers, let $E\subset\R^d$ and let $f:E\to\R$.
Suppose there are $C_1>0$ and $0<r_0<1$ such that
\begin{equation}\label{sl:mod}
 |f(x)-f(y)|\le C_1|x-y|^k\log^k(1/|x-y|)
 \quad\text{for }x,y\in E,\quad 0<|x-y|<r_0 .
\end{equation}
Then $\HH^{d-k}(\{x\in E:f(x)=t\})=0$ for Lebesgue almost every
$t\in\R$. For $d=k$ we use counting measure $\HH^0$, so that
$f(E)$ has Lebesgue outer measure zero.
\end{theorem}

\subsection{Comparison and projection}

A spatial point determines at most one singular parameter. To apply
\cite[Lemma 6.2(c)]{FRS20} to two parameters $s<t$, restrict the
family to $[s,t]$ and rescale that interval affinely. If $x\in\Sigma^s\cap\Sigma^t$, that lemma gives
$u^s=u^t$ in a neighbourhood of $x$. This contradicts the strict inequality
$u^t>u^s$ throughout $\{u^s>0\}$, which follows from the comparison below.

Each component of $\{u^s>0\}$ reaches a relatively open positive
patch of $\partial B_1$. Indeed, the positive maximum of $u^s$ on
the closure of the component must occur on $\partial B_1$ by the
maximum principle, and continuity gives the patch.

We give the compact-set version of the Harnack chain argument
in the proof of \cite[Lemma~9.2(a)]{FRS20}. Let $d\ge2$ and
assume the hypotheses of
Theorem~\ref{thm:main} with $B_1^d$ in place of $B_1$. Fix $s,t\in I$
with $s<t$ and a component $\Omega$ of $B_1^d\cap\{u^s>0\}$.
Since $u^t\ge u^s$ and both Laplacians equal
one in $\Omega$, the quotient $(u^t-u^s)/(t-s)$ is nonnegative
and harmonic there. Choose a ball $B$ centred on the positive
boundary patch so small that $B\cap B_1^d\subset\Omega$ and
$F=\overline B\cap\partial B_1^d\subset\{u^s>0\}$. On
$\partial(B\cap B_1^d)$ choose continuous data $\varphi$,
nonzero and supported in $B\cap\partial B_1^d$, with
$0\le\varphi\le c_{s,F}$. By \eqref{eq:boundary-increase}
and the maximum principle, the harmonic extension of $\varphi$
to $B\cap B_1^d$ is bounded above by $(u^t-u^s)/(t-s)$. At a fixed interior point the extension has a positive
value independent of $t$. Harnack's inequality extends the bound to
each compact subset of the component. A finite cover by balls in
$\{u^s>0\}$ shows that each nonempty compact set
$K'\subset B_1^d\cap\{u^s>0\}$ meets only finitely many
components. Hence $\inf_{K'}(u^t-u^s)/(t-s)\ge c_{s,K'}>0$
for every $t\in(s,1)$.

\begin{remark}\label{rem:lift}
Theorem~\ref{thm:main} also gives the same assertion in each
dimension $2\le d\le6$. Indeed, let $(u^t)_{t\in I}$ satisfy the
corresponding hypotheses on $B_1^d$. For each $0<R<1$ define
\[
 V_R^t(x,y)=R^{-2}u^t(Rx)
 \quad\text{for }(x,y)\in B_1^7\subset\R^d\times\R^{7-d},
 \quad t\in I .
\]
Since $V_R^t$ is independent of $y$ and
$\Delta_{x,y}V_R^t(x,y)=(\Delta u^t)(Rx)$ almost everywhere,
$V_R^t$ solves \eqref{eq:obstacle} in $B_1^7$ and is nondecreasing
in $t$. Fix $s\in I$ and a nonempty compact set
$F\subset\partial B_1^7\cap\{V_R^s>0\}$.
Its image under $(x,y)\mapsto Rx$ is a compact subset of
$B_1^d\cap\{u^s>0\}$. The preceding comparison in dimension
$d$ gives \eqref{eq:boundary-increase} for $V_R^t$ on $F$.
A singular point $x_0\in B_R^d$ of $u^t$ gives a singular point
$(x_0/R,0)$ of $V_R^t$, since the quadratic blow-up extends by
constancy in $y$. Apply Theorem~\ref{thm:main} for a sequence
$R_j\uparrow1$ and take the union of the resulting null sets.
\end{remark}

We derive a version of the cap estimate of
\cite[Lemma~9.2(b)]{FRS20} by comparison in tangent balls.
Fix a rank-one singular pair $p=(x,s)$. Suppose that a unit
normal $n$ to $L_p$ and a constant $C_1$ satisfy
$|X\cdot n|\le C_1|X|^2$ on $K_p$ near zero. Choose $a>0$ so
small that $2aC_1<1$ and both balls $B_a(\pm an)$ are contained
in the coordinate neighbourhood. The closed balls meet $K_p$
only at the origin. For $t>s$ the function
$g(X)=(u^t(x+X)-U_p(X))/(t-s)$ is positive and harmonic in
the two open balls and continuous and nonnegative on their closures.
The compact-set estimate gives a positive lower bound for $g$
on $\partial B_{a/2}(\pm an)$, uniform in $t\in(s,1)$. In each
annulus $a/2<|X\mp an|<a$ compare $g$ with a small positive
multiple of
$|X\mp an|^{-5}-a^{-5}$. For fixed $0<\chi<1$ this gives
\begin{equation}\label{eq:intro-cap}
 u^t(x+X)-U_p(X)\ge c_{p,\chi}(t-s)r
 \quad\text{for }|X|=r,\quad |X\cdot n|\ge\chi r,\quad
 s<t<1
\end{equation}
at all sufficiently small radii, since
$a^2-|X\mp an|^2\ge 2a\chi r-r^2$ with the appropriate sign.

Let $D$ be a set of singular pairs. To cover $\pi_xD$ by
countably many $d$-dimensional Lipschitz graphs, we order the
pairs by their parameters as in \cite[proof of Proposition~1.2]{Kim26}
and \cite[proof of Proposition~3.14]{Hu26}. At each $p=(x,s)\in D$ suppose there
is a $d$-plane $F_p$ such that every limiting direction of
$x'-x$, as $x'\to x$ through distinct centres of pairs
$p'=(x',t)\in D$ with $t\ge s$, has distance less than one from
$F_p$. The same argument applies if the condition is imposed with
$t\le s$ throughout. By compactness of the set of limiting directions
there are $b_p<1$ and $r_p>0$ such that
\[
 \operatorname{dist}(x'-x,F_p)\le b_p |x'-x|
 \quad\text{for the indicated pairs with }0<|x'-x|<r_p .
\]
Partition $D$ into countably many pieces on each of which
$b_p\le b_0<1$ and $r_p\ge r_0>0$. By compactness of the
Grassmannian, subdivide each piece so that for a fixed $d$-plane
$F$ the orthogonal projections satisfy
$\|\Pi_{F_p}-\Pi_F\|\le(1-b_0)/2$. Restrict the centres to
cubes of diameter less than $r_0$. Ordering two centres by their
parameters and applying the triangle inequality gives
$\operatorname{dist}(x'-x,F)\le b|x'-x|$ with $b=(1+b_0)/2<1$. On each nonempty piece, let $A\subset F$ be the image of the
centres under orthogonal projection onto $F$. The inverse on $A$
has the form $y\mapsto y+g(y)$ with $g:A\to F^\perp$ and is
Lipschitz with constant at most $L=(1-b^2)^{-1/2}$.
In orthonormal coordinates on $F^\perp$, extend each component
$g_j$ to $F$ by McShane's formula \cite{McShane34},
$\widetilde g_j(y)=\sup_{a\in A}\{g_j(a)-L|y-a|\}$.
The Lipschitz bound gives equality with $g_j$ on $A$, and the
triangle inequality gives the same scalar Lipschitz bound on $F$.
The graph of $\widetilde g$ contains the centres of the piece.
For $d=0$ each piece contains at most one centre.

On each graph write the singular parameter as a function
$f:A\to I$ of the graph coordinate, where $A\subset F$.
If $|f(y)-f(y')|\le C_2|y-y'|^\alpha$ on $A$ for some
$\alpha>0$, mapping covers of $A$ under $f$ gives
$\dim_{\HH}f(A)\le\dim_{\HH}A/\alpha$. In particular,
$\LL^1(f(A))=0$ when $\alpha>d$. If $\alpha\le d$, then almost
every level set has dimension at most $d-\alpha$. We give the
covering argument for this case of \cite[Corollary~7.8(b)]{FRS20}.
On a bounded coordinate domain take cubes of side $2^{-j}$. For each
cube meeting the domain, cover its parameter values by an interval
of length at most $C_3 2^{-j\alpha}$. For every $\epsilon>0$,
the sum of the indicators of these intervals multiplied by
$2^{-j(d-\alpha+\epsilon)}$ has integral at most
$C_4 2^{-j\epsilon}$. Summing over $j$ shows that for almost every $t$ the
covering sums for $f^{-1}(t)$ tend to zero as $j\to\infty$.
Thus $\HH^{d-\alpha+\epsilon}(f^{-1}(t))=0$ for almost
every $t$. Taking a countable sequence $\epsilon\downarrow0$
gives the dimension bound for arbitrary subsets of the graph.

At the critical exponent $d\ge2$, a modulus of order
$r^d\ell(r)^\beta$ with $0\le\beta\le d$ gives a null image by
\cite[Theorem 2]{AC25}. On a sufficiently short interval this
modulus is increasing and convex, its ratio to $r^d$ is nonincreasing
and the integral of its negative $1/d$ power diverges at zero.
One can extend the modulus affinely at the right endpoint, preserving
these properties. We include a direct argument that also applies
to level sets in domains of higher dimension.

\section{Parameter estimates and level sets}

\subsection{A comparison near a plane of codimension two}

We use Kim's codimension-two comparison
\cite[Lemma~2.3]{Kim26} in dimension seven. The geometric
hypothesis concerns only the contact set of the earlier solution
$u^s$ of \eqref{eq:obstacle}, in coordinates centred at $x$.

\begin{lemma}\label{lem:barrier-codim}
Let $(u^t)_{t\in I}$ be a nondecreasing family of solutions
of \eqref{eq:obstacle} in $B_1$, jointly continuous on
$\overline{B_1}\times I$ and satisfying \eqref{eq:boundary-increase}
as in Theorem~\ref{thm:main}. Fix $p=(x,s)\in B_1\times I$ and a five-dimensional plane $F$
through zero. Write $\rho(X)=\operatorname{dist}(X,F)$.
Suppose $C_1,\eta>0$ and
$\rho(X)\le C_1|X|^{1+\eta}$ whenever $X$ is sufficiently close
to zero and $u^s(x+X)=0$. For each $\chi\in(0,1)$ there are $c,r_0>0$ such that
\[
 u^t(x+X)-u^s(x+X)\ge c(t-s)\ell(r)^{-1/\eta}
 \quad\text{for }|X|=r<r_0,\quad \rho(X)\ge\chi r,\quad s<t<1 .
\]
\end{lemma}
\begin{proof}
Write $r=|X|$, $\tau=\ell(r)$, $v=\log(r/\rho(X))$ and
$b=1/\eta$ off $F$. For constants $B>1+\max\{0,\log C_1\}$
and $A>0$ put
\[
 H=\tau^{-b-1}(1+A/\tau)(\eta\tau-v-B)
       +\tau^{-b-2}e^{-v}.
\]
In this proof write $U_p(X)=u^s(x+X)$ and $K_p=\{U_p=0\}$
also when $p$ is not a singular pair.
On $K_p\setminus F$ the inequality $\rho\le C_1r^{1+\eta}$
implies $v\ge\eta\tau-\log C_1$. Hence $\eta\tau-v-B<-1$
and $H<0$ for large $\tau$. On $\{\rho\ge\chi r\}$ we have
$v\le\log(1/\chi)$, so $H\ge(\eta/2)\tau^{-b}$ for small $r$.
For fixed $r$, $H$ tends to $-\infty$ as $\rho\downarrow0$,
and $0\le H_+\le C_3\tau^{-b}$ uniformly in $v\ge0$ for
large $\tau$. Thus $H_+$ extends continuously by zero to $F$
near the origin.
Since the normal space has dimension two, $\log\rho$ is harmonic
off $F$. Direct differentiation gives
\[
 r^2\Delta H=H_{\tau\tau}-5H_\tau
       +(e^{2v}-1)H_{vv}+5H_v .
\]
Indeed $r^2|\nabla v|^2=e^{2v}-1$ and
$\nabla v\cdot\nabla\tau=0$. The terms of order $\tau^{-b-1}$
cancel since $\eta b=1$. For the summand $\tau^{-b-2}e^{-v}$,
the two $v$-derivatives in the displayed operator contribute
$e^v-6e^{-v}$ to $r^2\tau^{b+2}\Delta H$, and the terms involving
$\tau$-derivatives of this summand are nonnegative. Adding the
contribution from $\tau^{-b-1}(1+A/\tau)(\eta\tau-v-B)$ gives
\[
 r^2\tau^{b+2}\Delta H
 \ge 5\eta A+\eta b(b+1)-5(b+1)(v+B)
      +e^v-6e^{-v}-C_2(A,B,b)(1+v)/\tau .
\]
Since $e^v$ dominates every affine function of $v$ as
$v\to\infty$, we can choose $A$ so that the right side remains
positive for all $v\ge0$ when the last term is replaced by
$-(1+v)$. Taking $\tau\ge C_2(A,B,b)$ sufficiently large now
gives $\Delta H\ge0$ on $\{H>0\}$.
Fix a sufficiently small $R>0$. Since $H<0$ on $K_p\setminus F$
and $H$ tends to $-\infty$ at $F\cap\partial B_R$ along the
sphere, the closure of $\partial B_R\cap\{H>0\}$ lies in
$\{U_p>0\}$. The compact-set estimate of Section~\ref{sec:intro}
gives $u^t(x+X)-U_p(X)\ge c_1(t-s)H(X)$ there, with $c_1>0$
independent of $t>s$. In $B_R\cap\{H>0\}$ we have
$u^t(x+\cdot)\ge U_p>0$, so \eqref{eq:obstacle} gives
$\Delta(u^t(x+\cdot)-U_p)=0$ there. On the rest of the boundary
$u^t(x+\cdot)-U_p\ge0$ and $H_+=0$. The maximum principle and the lower bound for $H$
on $\{\rho\ge\chi r\}$ prove the assertion.
\end{proof}

\subsection{A logarithmic estimate for level sets}
\label{sec:slice}

\begin{proof}[Proof of Theorem~\ref{lem:slice}]
Put $a=d-k$. Cover $E$ by countably many cubes of diameter
less than $r_0/2$. By \eqref{sl:mod}, $f$ extends continuously
to the closure of its domain in each cube. The original level set
is contained in the union of the corresponding level sets of the
extensions. By countable subadditivity of $\HH^a$, we may therefore
work on one such compact domain, still denoted by $E$. After a translation and a
dilation we can assume $E\subset (0,1)^d$ and
$|f(x)-f(y)|\le C_2\omega(|x-y|)$ on $E$, where $\log_+ b=\max\{0,\log b\}$ for $b>0$ and
\[
 \omega(0)=0,\qquad
 \omega(r)=r^k(4+\log_+(1/r))^k
 \quad\text{for }r>0.
\]
For $t\in\R$ write $E_t=\{x\in E:f(x)=t\}$. When $a=0$,
each ball or cube in a cover has cost one.

\paragraph{A measure on the domain.}
Suppose $\HH^a(E_t)>0$ on a set of parameters of positive
Lebesgue outer measure. We first choose a compact set
$T\subset f(E)$ of positive measure and $c_1>0$ such that every cover of
$E_t$ by open balls $B_i$ satisfies
$\sum_i (\operatorname{diam} B_i)^a\ge c_1$ for every $t\in T$.
Indeed, let $b(t)$ be the infimum of the covering sums above.
Then $b(t)>0$ exactly when $\HH^a(E_t)>0$. Compactness of $E_t$
allows us to use finite covers. If $V$ is the union of the balls
in such a cover, then $f(E\setminus V)$ is compact and omits $t$.
Thus $E_s\subset V$ for all $s$ sufficiently close to $t$, proving
upper semicontinuity of $b$. If $\{b>0\}$ has positive measure,
then so does $\{b\ge 1/j\}$ for some positive integer $j$. We
take this compact set for $T$ and put $c_1=1/j$.

Here cubes have sides parallel to the coordinate axes.
We claim there is a probability measure $\mu$ on $E$ satisfying
\begin{equation}\label{sl:frost}
 \mu(Q\cap f^{-1}(I))\le C_3 r^a |I|
 \quad\text{for every cube }Q\text{ of side }r\le1
 \text{ and every interval }I\subset\R.
\end{equation}
We use a finite dyadic version of the construction in the proof
of Frostman's lemma \cite[Theorem~8.8]{Mat95}. For each $t\in T$
and integer $m\ge1$ we construct a probability measure $\nu_{t,m}$ on $E_t$ which gives each dyadic
subcube of the unit cube of side $r\ge2^{-m}$ mass at most $C_4r^a$.
Use half-open dyadic cubes. At level $m$ assign value $2^{-ma}$ to
a cube meeting $E_t$ and zero otherwise. Working upwards assign
to each cube the smaller of its side length to the power $a$ and
the sum of its children's values. The value at the root is the
minimum cost of covering $E_t$ by cubes of the finite tree, with
cost $r^a$ for a cube of side $r$. It is bounded below by
$c_1/(2\sqrt d)^a$, by enclosing each cube in an open ball.
Assign the root its computed value as mass. At each node the
sum of the children's values is at least the mass assigned to
that node. We can thus divide the mass among the children without
exceeding the value assigned to any child. Place the mass of each terminal cube of positive mass at a point
of $E_t$ in that cube. Divide by the root mass to obtain $\nu_{t,m}$.
Since the mass before normalization is at most $r^a$ on every
cube of side $r$ in the tree, we may take $C_4=(2\sqrt d)^a/c_1$.

Partition $T$ by the dyadic intervals $J$ of length $2^{-m}$.
For each $J$ with $|T\cap J|>0$ choose $t_J\in T\cap J$ and form
\[
 \mu_m=\frac{1}{|T|}\sum_J |T\cap J|\nu_{t_J,m}.
\]
Fix an open axis-parallel cube $Q$ of side $0<r\le1$ and choose
$m$ with $2^{-m}\le r$. At most $3^d$ dyadic cubes of a common
side in $[r,2r)$ cover $Q\cap(0,1)^d$. Thus
$\nu_{t_J,m}(Q)\le 3^d C_4(2r)^a$ for every selected $t_J$. For an open interval $I$, the union of
the intervals $J$ with $t_J\in I$ has length at most
$|I|+2^{1-m}$. Thus
$\mu_m(Q\cap f^{-1}(I))\le C_3 r^a(|I|+2^{1-m})$.
Since $E$ is compact, a subsequence of $\mu_m$ converges weakly
to a probability measure $\mu$ on $E$. For open $Q$ and $I$,
$Q\cap f^{-1}(I)$ is relatively open in $E$. Lower semicontinuity
of its mass under weak convergence gives \eqref{sl:frost}. Enlarging cubes
and intervals and passing to the limit proves \eqref{sl:frost}
in general, where for $r=1$ we use the open unit cube $(0,1)^d$ containing
the support of $\mu$.

\paragraph{Distribution among subcubes.}
Let $\mathcal D_n$ be the partition of $[0,1)^d$ into half-open
dyadic cubes of side $r_n=2^{-n}$. For $Q\in\mathcal D_n$ meeting $E$, the modulus of $f$ bounds
the diameter of $f(Q\cap E)$ by $C_2\omega(\sqrt d\,r_n)$.
Applying \eqref{sl:frost} to the smallest closed interval
containing $f(Q\cap E)$ and using $a+k=d$, we obtain
\begin{equation}\label{sl:mass}
 \rho_Q:=\frac{\mu(Q)}{|Q|}\le C_5(n+1)^k
 \quad\text{for }Q\in\mathcal D_n.
\end{equation}
Put $p=1-1/k$ and
\[
 S_n=\sum_{Q\in\mathcal D_n}|Q|\rho_Q^p
 \quad\text{for }n\ge0 .
\]
Since $\rho_Q$ is the average of the densities of the children
of $Q$, concavity of $s\mapsto s^p$ gives $S_{n+1}\le S_n$,
with $S_0=1$. Let
$l_n=\lceil4\log_2(n+1)\rceil$ for $n\ge1$.
For $Q\in\mathcal D_n$ of positive mass put
\[
 D(Q)=1-\sum_{\substack{Q'\subset Q\\ Q'\in\mathcal D_{n+l_n}}}
          \frac{|Q'|}{|Q|}\left(\frac{\rho_{Q'}}{\rho_Q}\right)^p .
\]
Then $0\le D(Q)\le1$, and
\begin{equation}\label{sl:loss}
 S_n-S_{n+l_n}=\sum_{\substack{Q\in\mathcal D_n\\\mu(Q)>0}}
                   |Q|\rho_Q^p D(Q).
\end{equation}
If $A$ is a union of cubes at level $n+l_n$ inside $Q$, put
$u=\mu(A)/\mu(Q)$ and $v=|A|/|Q|$. Applying concavity on
$A$ and on its complement in $Q$ gives
\[
 D(Q)\ge 1-v^{1-p}u^p-(1-v)^{1-p}(1-u)^p .
\]
The right hand side is continuous on $[0,1]^2$ and strictly
positive off $u=v$, by strict concavity and the endpoint values.
On the compact rectangle $1/4\le u\le1$, $0\le v\le1/8$,
the right hand side has a positive minimum $c_2$. Hence if
$D(Q)<c_2$ and $\mu(A)\ge\mu(Q)/4$, then $|A|\ge |Q|/8$.
For the union $H_Q$ of the subcubes disjoint from $E$, we get
\begin{equation}\label{sl:empty}
 D(Q)\ge 1-(1-|H_Q|/|Q|)^{1-p}
       \ge (1-p)|H_Q|/|Q| .
\end{equation}

\paragraph{Oscillation along segments.}
Write $h(x)=\operatorname{dist}(x,E)$ and fix $B>2^{k+1}C_2$.
Define the locally Lipschitz function
\[
 F(x)=\min_{y\in E}\{f(y)+B\omega(|x-y|)\}
 \quad\text{for }x\in\R^d.
\]
It agrees with $f$ on $E$. If $y$ is a minimizer and $z$ is a
nearest point to $x$ in $E$, the modulus bound and
$\omega(2r)\le2^k\omega(r)$ give
\[
 (B-2^k C_2)\omega(|x-y|)\le B\omega(h(x)).
\]
The function $\omega(r)/r$ is nondecreasing since $k\ge2$,
so $|x-y|\le2h(x)$. On each compact set the functions
$x\mapsto f(y)+B\omega(|x-y|)$ are Lipschitz uniformly for
$y\in E$. Their minimum $F$ is therefore locally Lipschitz.
At a differentiability point $x$ of $F$, fix a minimizer $y$
at $x$ and compare $F(x\pm te)$ with $f(y)+B\omega(|x\pm te-y|)$
for each unit vector $e$ as $t\downarrow0$. This gives
\begin{equation}\label{sl:grad}
 |\nabla F(x)|\le C_7 h(x)^{k-1}(4+\log_+(1/h(x)))^k
 \quad\text{for almost every }x ,
\end{equation}
with value zero at $h(x)=0$. The one-sided Lipschitz constants
of $\omega$ suffice at radius one. Also
for arbitrary $y\in E$, let $y_x$ be a minimizer at $x$.
Then $|y-y_x|\le3|x-y|$. The modulus of $f$ gives
$f(y)-F(x)\le C_2\omega(3|x-y|)$, and the choice of $y$ as a
competitor gives $F(x)-f(y)\le B\omega(|x-y|)$. Hence
$|F(x)-f(y)|\le C_8\omega(|x-y|)$.

We prove that for all sufficiently large $n$,
\begin{equation}\label{sl:local}
 D(Q)\ge c_3\frac{\rho_Q^{1/k}}{n}
 \quad\text{for }Q\in\mathcal D_n,\quad \rho_Q\ge1/4.
\end{equation}
By \eqref{sl:mass}, $\rho_Q^{1/k}/n$ is bounded independently
of $Q$ and $n\ge1$. Hence \eqref{sl:local} holds for $D(Q)\ge c_2$
if $c_3$ is sufficiently small. Fix $Q$ with $\rho_Q\ge1/4$
and $D(Q)<c_2$, and write $r=r_n$. By \eqref{sl:frost},
the measure $\nu=f_\#(\mu|_Q)$ has density at most $C_3r^a$.
Choose $b_1,b_2$ so that $\nu((-\infty,b_i])=(2i-1)\mu(Q)/4$
for $i=1,2$. Since $\nu([b_1,b_2])=\mu(Q)/2$, we have
\[
 b_2-b_1\ge\frac{\mu(Q)}{2C_3r^a}=\frac{\rho_Q r^k}{2C_3}.
\]
Let $A_1,A_2$ be the unions of the level $n+l_n$ subcubes of
$Q$ meeting
$Q\cap E\cap\{f\le b_1\}$ and $Q\cap E\cap\{f\ge b_2\}$,
respectively. Each of $A_1$ and $A_2$ carries at least
$\mu(Q)/4$ by the choice of the quartiles. Since $D(Q)<c_2$,
both sets have volume at least $|Q|/8$. Each $x\in A_1$ lies
within $\sqrt d\,r2^{-l_n}$ of a point of $E$ where $f\le b_1$.
The corresponding bound for $y\in A_2$ uses $f\ge b_2$.
Since $\omega(\sqrt d\,r2^{-l_n})=o(r^k)$ and $\rho_Q\ge1/4$,
applying $|F(z)-f(\xi)|\le C_8\omega(|z-\xi|)$ with $z=x,y$
and the respective points $\xi\in E$ gives
\[
 F(y)-F(x)\ge c_4\rho_Qr^k
 \quad\text{for }x\in A_1,\quad y\in A_2
\]
for all sufficiently large $n$.

Set $\tau=r\rho_Q^{1/k}/n$. By \eqref{sl:mass},
$c_5 r/n\le \tau\le C_9r$. Every point of $Q\setminus H_Q$ has
distance at most $\sqrt d\,r2^{-l_n}=o(\tau)$ from $E$.
For almost every $(x,y)\in A_1\times A_2$, the function $F$ is
differentiable and satisfies \eqref{sl:grad} at almost every point of
the segment $[x,y]$ with respect to length. Indeed, for $0<t<1$
and fixed $y$, the map $x\mapsto(1-t)x+ty$ pulls back the exceptional
null set to a null set. Apply Fubini's theorem in $x,y,t$.
We claim that the length of $[x,y]\cap H_Q$ is at
least $c_6\tau$. Indeed, if $h$ reaches $2\tau$ on the segment,
consider the first point from $x$ where $h=2\tau$ and the last
point before it where $h=\tau$. The intervening segment lies in
$H_Q$, since $h=o(\tau)$ on $Q\setminus H_Q$. Its length is at
least $\tau$ because $h$ is $1$-Lipschitz. Otherwise use the monotonicity of
$h\mapsto h^{k-1}(4+\log_+(1/h))^k$ for $h>0$, which follows
by differentiation since $k\ge2$. By \eqref{sl:grad},
$|\nabla F|\le C_{10}\tau^{k-1} n^k$ almost everywhere along the
segment, since $h\le2\tau$ there and $\tau\ge c_5 r/n$.
On the portion in $Q\setminus H_Q$ the integral of $|\nabla F|$
is bounded by
\[
 C_{11}r^k2^{-(k-1)l_n}(n+l_n+1)^k=o(r^k).
\]
Since $\rho_Q\ge1/4$, the integral over $[x,y]\setminus H_Q$
is at most $c_4\rho_Qr^k/2$ for large $n$. Absolute continuity of
$F$ along the segment and the lower bound for $F(y)-F(x)$ then
give $\HH^1([x,y]\cap H_Q)\ge
c_7\rho_Q r^k/(\tau^{k-1}n^k)=c_7\tau$.

Integrate the lower bound for the length of $[x,y]\cap H_Q$
over $A_1\times A_2$. Since $|A_i|\ge |Q|/8$ for $i=1,2$,
enlarging the domain of integration to $Q\times Q$ gives
\[
 c_8\tau |Q|^2\le
 \int_Q\int_Q |y-x|\int_0^1
 \ind_{H_Q}((1-t)x+ty)\,dt\,dx\,dy
 \le C_{12}r|Q|\,|H_Q|.
\]
For the last inequality integrate first in $x$ when $t\le1/2$
and first in $y$ when $t>1/2$, so that the Jacobian of the
change of variables is at least $2^{-d}$. It follows that
$|H_Q|/|Q|\ge(c_8/C_{12})\tau/r$. Substituting
$\tau/r=\rho_Q^{1/k}/n$ in \eqref{sl:empty} proves
\eqref{sl:local}.

Since the cubes with $\rho_Q<1/4$ carry at most $1/4$ of the
total mass and $p+1/k=1$, \eqref{sl:loss} and \eqref{sl:local}
give $S_n-S_{n+l_n}\ge c_9/n$ for all sufficiently large $n$.
On the other hand
\[
 \sum_{n\ge1}\frac{S_n-S_{n+l_n}}{l_n}
 \le C_{13}\sum_{i\ge1}(S_i-S_{i+1})\le C_{13}.
\]
Indeed, after expanding $S_n-S_{n+l_n}$ as a telescoping sum,
the term $S_i-S_{i+1}$ occurs only when $n\le i<n+l_n$.
Since $l_n\le l_i$, there are at most $l_i$ such indices $n$,
all with $n>i-l_i$. For large $i$ we have $l_n\ge l_i/2$
on this range, so the total coefficient of $S_i-S_{i+1}$ is
bounded independently of $i$. The lower bound $c_9/n$ for
$S_n-S_{n+l_n}$ now contradicts $\sum_{n\ge1}1/(n l_n)=\infty$.
\end{proof}

\begin{remark}\label{rem:slice-sharp}
For $d=k$ the sharp image criterion is due to Altaf and
Cs\"ornyei \cite[Theorem 2]{AC25}. Its existence assertion gives
sharpness also for the level sets by taking a Cartesian product
with $[0,1]^{d-k}$. For the logarithmic moduli we give a
product Cantor construction as in \cite[Section~5]{AC25}.

Let $\alpha>k$, put $N=2^k$, and set
$\epsilon_j=\tfrac12(j+1)^{-\alpha/k}$ for $j\ge1$.
Starting from $[0,1]$, remove at stage $j$ the concentric open
interval of relative length $\epsilon_j$ from each remaining
interval. Denote by $C$ the intersection of the resulting compact
sets. Each interval at stage $j$ has length
\[
 L_j=2^{-j}\prod_{i=1}^j(1-\epsilon_i)\ge c_1 2^{-j}
 \quad\text{for }j\ge1,
\]
where $c_1>0$ since $\sum_i\epsilon_i<\infty$. Put $L_0=1$.
Label the $N$ children of each cube in the product construction of
$C^k$ by the digits $0,\ldots,N-1$. For $x\in C^k$, write
$a_j(x)$ for the label of its unique cube at stage $j$ and put
\[
 F(x,w)=\sum_{j=1}^\infty a_j(x)N^{-j}
 \quad\text{for }(x,w)\in C^k\times[0,1]^{d-k},
\]
where $[0,1]^0$ is a singleton. Every digit sequence occurs,
so each level in $[0,1]$ contains a copy of $[0,1]^{d-k}$.
If two sequences first differ at stage $j$, their values differ
by at most $N^{1-j}$, while the distance $r$ between the points
is at least $\epsilon_j L_{j-1}$. The function
$r^k\log^\alpha(1/r)$ increases for $0<r<e^{-\alpha/k}$ and
its value at $\epsilon_jL_{j-1}$ is at least $c_2 2^{-jk}$
for large $j$. Consequently $F$ satisfies
\eqref{sl:mod} with $\log^\alpha$ in place of $\log^k$.
\end{remark}

\section{Singular pairs of rank at least two}\label{sec:high}

For singular pairs $p=(x,s)$ and $p'=(x',t)$ of rank at least two,
we estimate $|t-s|$ in terms of $|x'-x|$ using the quadratic vanishing
of $u^s$ at $x$ and of $u^t$ at $x'$. We use the notation of
Section~\ref{sec:intro}. The compactness argument for differences
of translates and the estimates for directional derivatives follow
\cite[Section~6, Lemma~6.1 through Corollary~6.8]{Hu26}.
For every $k$ between two and seven, $\mathcal O_k$ and $\mathcal A_k$
exhaust the pairs of rank $k$ by the compactness and harmonicity assertions of
\cite[Proposition 3.9(a)]{FRS20}. Indeed, a
homogeneous harmonic second blow-up of degree greater than two
has integer degree at least three. In rank seven the contact point
is isolated by the positive definiteness of $P_p$, so $U_p-P_p$
is harmonic and its Taylor polynomial through degree two vanishes.

Throughout this section a localized set consists of the pairs
$p=(x,s)\in\mathcal S$ with $x$ in a fixed closed ball contained in
$B_1$, $s$ in a fixed compact subinterval of $I$ and the second
largest eigenvalue of $D^2P_p$ at least $a>0$. These restrictions cover $\mathcal S$ by countably many
sets. By the interior $C^{1,1}$ estimate and the uniform convergence of
the quadratic rescalings at singular points
\cite[(3.2) and Lemma~3.1]{FRS20}, there are $r_0,C_1>0$ and a function
$\omega$ with $\omega(r)\to0$ as $r\downarrow0$ such that
\begin{equation}\label{hi:eq:pair-tubes}
 \begin{aligned}
 \|U_p\|_{L^\infty(B_r)}+r\|\nabla U_p\|_{L^\infty(B_r)}
 &\le C_1r^2,\\
 K_p\cap B_r&\subset
 \{X:\operatorname{dist}(X,F_p)\le r\omega(r)\}
 \quad\text{for }0<r<r_0.
 \end{aligned}
\end{equation}
Here $F_p$ is the orthogonal complement of a two-dimensional subspace
spanned by eigenvectors for the two largest eigenvalues of $D^2P_p$.
Indeed, $P_p(X)\ge (a/2)\operatorname{dist}(X,F_p)^2$.

For a real function $V$ locally square integrable near zero, put
\[
 A_V(r)=\left(\fint_{B_r}V^2\right)^{1/2}.
\]
Fix $p=(x,s)$ and $p'=(x',s')$ in the localized set and
$e\in\mathbb S^6$. For the increment at $x$, let $t\ge s$ vary
in the fixed compact parameter interval independently of $s'$.
On $B_{r_0}$ define
\begin{equation}\label{hi:eq:pair-functions}
 v_{p,e}=\partial_e U_p,\qquad
 H_{p,p'}=U_{p'}-U_p,\qquad
 f_{p,t}(X)=u^t(x+X)-u^s(x+X)\quad\text{for }t\ge s.
\end{equation}

\begin{lemma}\label{hi:lem:pair-compactness}
For every function $V$ in \eqref{hi:eq:pair-functions},
$V^2$ is subharmonic and
\[
 \int\eta^2|\nabla V|^2\le4\int V^2|\nabla\eta|^2
 \quad\text{for }\eta\in C_c^\infty(B_{r_0}).
\]
For each $j$ let $V_j$ be any function in \eqref{hi:eq:pair-functions}
with the same localization. Suppose $r_j\downarrow0$, $b_j>0$ and
$V_j(r_j\,\cdot)/b_j$ are locally bounded in $L^2$ on a ball centred at
zero or on all of $\mathbb R^7$. A subsequence converges strongly in
$L^2_{\mathrm{loc}}$ to a harmonic function on that domain.
\end{lemma}

\begin{proof}
If $V=U_1-U_2$ and $U_1,U_2$ solve \eqref{eq:obstacle} in
$B_{r_0}$, then
$V\Delta V=(U_1-U_2)(\ind_{\{U_1>0\}}-\ind_{\{U_2>0\}})\ge0$
almost everywhere in $B_{r_0}$. Hence
$\Delta(V^2)=2|\nabla V|^2+2V\Delta V\ge0$.
Testing $V\Delta V\ge0$ against $\eta^2$ and integrating by parts
gives the energy estimate. Difference quotients of spatial translates satisfy the
same inequalities. Since $U_p\in C^{1,1}_{\mathrm{loc}}$, these
quotients converge strongly in $H^1_{\mathrm{loc}}$ to $v_{p,e}$,
and the assertions follow by passage to the limit.
The energy estimate and the assumed local $L^2$ bounds give local
$H^1$ bounds for $V_j(r_j\,\cdot)/b_j$. By Rellich compactness and a
diagonal argument, a subsequence converges strongly in $L^2_{\rm loc}$
and weakly in $H^1_{\rm loc}$.
The derivative $v_{p,e}$ is harmonic outside $K_p$, and $H_{p,p'}$
is harmonic outside $K_p\cup K_{p'}$. Since $u^t\ge u^s$,
$f_{p,t}$ is harmonic outside $K_p$. After passage to a subsequence the
planes in \eqref{hi:eq:pair-tubes} converge. Hence the limit is harmonic
outside the union of at most two codimension-two planes. Each such
plane has locally zero Sobolev $2$-capacity, as follows from the
cutoff which rises linearly in the logarithm of the normal distance
from zero at distance $b^2$ to one at distance $b$. On a fixed ball
its Dirichlet integral is $O(|\log b|^{-1})$ as $b\downarrow0$. The union has the same property,
so the weak $H^1$ limit is harmonic throughout the domain.
\end{proof}

\begin{lemma}\label{hi:lem:pair-gap}
For any fixed $\beta\in(0,1)\cup(1,2)$, there is $r_\beta>0$ such
that, for all the functions $V$ in \eqref{hi:eq:pair-functions},
\begin{equation}\label{hi:eq:pair-gap}
 A_V(r/2)>2^{-\beta}A_V(r)
 \quad\Longrightarrow\quad
 A_V(r/4)>2^{-\beta}A_V(r/2)
 \quad\text{for }0<r<r_\beta.
\end{equation}
Consequently, for all sufficiently small radii,
\begin{equation}\label{hi:eq:pair-vanish}
 A_{v_{p,e}}(r/2)\le 2^{-1/2}A_{v_{p,e}}(r),\qquad
 A_{H_{p,p'}}(r/2)\le 2^{-3/2}A_{H_{p,p'}}(r).
\end{equation}
\end{lemma}

\begin{proof}
If \eqref{hi:eq:pair-gap} fails at $r_j\downarrow0$, normalize by
$A_{V_j}(r_j)>0$ and rescale to $B_1$. By
Lemma~\ref{hi:lem:pair-compactness}, a subsequence converges in
$L^2_{\mathrm{loc}}(B_1)$ to a harmonic function $V_0$ satisfying
\[
 A_{V_0}(1)\le1,\qquad A_{V_0}(1/2)\ge2^{-\beta},\qquad
 A_{V_0}(1/4)\le2^{-\beta}A_{V_0}(1/2).
\]
The first bound follows by increasing the interior balls to $B_1$.
The spherical harmonic expansion gives
$A_{V_0}(r)^2=\sum_{k\ge0}a_kr^{2k}$ with $a_k\ge0$.
Cauchy--Schwarz therefore implies
\[
 A_{V_0}(1/2)^2\le A_{V_0}(1/4)A_{V_0}(1)
 \le 2^{-\beta}A_{V_0}(1/2).
\]
Since $A_{V_0}(1/2)\ge2^{-\beta}>0$, equality holds throughout.
Equality in Cauchy--Schwarz forces exactly one coefficient $a_k$ to
be positive. Thus $2^{-k}=A_{V_0}(1/4)/A_{V_0}(1/2)=2^{-\beta}$,
contrary to $\beta\notin\mathbb Z$.
If either inequality in \eqref{hi:eq:pair-vanish} failed, iteration of
\eqref{hi:eq:pair-gap} would contradict, respectively,
$A_{v_{p,e}}(r)=O(r)$ or $A_{H_{p,p'}}(r)=O(r^2)$ from
\eqref{hi:eq:pair-tubes}.
\end{proof}

\begin{lemma}\label{hi:lem:pair-carleson}
Let $n_p$ be a unit vector orthogonal to $F_p$ and let
$Z_r=rn_p$. For every $k>0$ there exist $C_2,r_1>0$, uniform on
the localized set, such that
\begin{equation}\label{hi:eq:pair-carleson}
 \sup_{B_r} f_{p,t}\le C_2 f_{p,t}(Z_r)+C_2r^k
 \quad\text{for }0<r<r_1,\quad t\ge s.
\end{equation}
The upper bound for $t$ is the endpoint of the fixed compact
parameter interval.
\end{lemma}

\begin{proof}
Write $f=f_{p,t}$, $M(r)=\sup_{B_r} f$ and $m(r)=f(Z_r)$.
By monotonicity $f\ge0$, and \eqref{eq:obstacle} gives
$\Delta f=\ind_{\{U_p=0,\ u^t(x+\cdot)>0\}}$ in distributions
in $B_{r_0}$. Thus $f$ is subharmonic there and harmonic in
$B_{r_0}\setminus K_p$. By \eqref{hi:eq:pair-tubes} and Harnack's
inequality applied along the normal ray,
$m(2r)\le C_3m(r)$ for all sufficiently small $r$, with $C_3$
independent of the pair and the vector. For a fixed
$\delta\in(0,1/4)$, the compact set
\[
 \{X:|X|\le3/2,\ \operatorname{dist}(X,F_p)\ge\delta\}
\]
can be joined to $n_p$ by a bounded number of overlapping balls in
$B_2\cap\{\operatorname{dist}(X,F_p)>\delta/2\}$. The number
and radii of these balls can be chosen uniformly after rotation,
since the normal plane is two-dimensional. Hence Harnack's inequality
bounds $f$ by $C_4(\delta)m(r)$ on the dilation of this set by $r$
whenever $2\omega(2r)<\delta/2$. For each $X\in B_r$, apply
the submean inequality on $B_{r/2}(X)$. The portion of
$B_{r/2}(X)$ where $\operatorname{dist}(\cdot,F_p)<\delta r$ has
relative volume at most $C_5\delta^2$, since $F_p$ has codimension two. Thus
\[
 M(r)\le C_4(\delta)m(r)+C_5\delta^2 M(2r).
\]
Choose $\delta$ so that $C_5\delta^2<\min\{(2C_3)^{-1},2^{-k}\}$.
Iterate until $2^j r$ first reaches a fixed small radius.
Since $m(2^i r)\le C_3^i m(r)$ for $0\le i\le j$, the terms
involving $m$ sum to at most $2C_4(\delta)m(r)$. The remaining
term is at most $2^{-jk}M(2^j r)=O(r^k)$ by uniform boundedness
of $f$. This proves \eqref{hi:eq:pair-carleson}.
\end{proof}

\begin{proposition}\label{hi:prop:pair-increment}
Given $0<\delta<1$, there exist $C_6,r_2>0$ such that for every
two localized singular pairs $p=(x,s)$ and $p'=(x',t)$ with $s\le t$
and $0<r=|x'-x|<r_2$, one has
\begin{equation}\label{hi:eq:pair-increment}
 \sup_{B_r} f_{p,t}+rA_{v_{p,e}}(r)\le C_6r^{3-\delta},
 \qquad e=\frac{x'-x}{r}.
\end{equation}
\end{proposition}
\begin{proof}
Suppose the assertion fails. Choose a sequence of pairs violating
the estimate with constants tending to infinity and $r_j\downarrow0$.
Write $e_j=(x'_j-x_j)/r_j$, $v_j=v_{p_j,e_j}$, $f_j=f_{p_j,t_j}$,
and $H_j=H_{p_j,p'_j}$. By Lemma~\ref{hi:lem:pair-carleson} with
$k=4$, we have
\[
 b_j=\max\{f_j(r_j n_{p_j}),r_j A_{v_j}(r_j)\},
 \qquad b_j/r_j^{3-\delta}\to\infty.
\]
Pass to a subsequence with $e_j\to e$, $n_{p_j}\to n$ and
$F_{p_j}\to F$. For any fixed $R\ge1$, the Harnack chain along
the normal ray and \eqref{hi:eq:pair-carleson} give
$\sup_{B_{Rr_j}} f_j\le C_7(R)b_j$. By
Lemma~\ref{hi:lem:pair-compactness}, a subsequence of
$f_j(r_j\,\cdot)/b_j$ converges locally in $L^2$ to a nonnegative
entire harmonic function, hence to a constant $c\ge0$. Since
$n\notin F$, the convergence around $n$ is locally uniform by
interior harmonic estimates, so $f_j(r_j n_{p_j})/b_j\to c$.

To estimate the derivatives, set $\beta=2-\delta/2$. We claim that
for all sufficiently large $j$ and all integers $l\ge0$ such that
$2^l r_j$ is smaller than a fixed radius $r_*<r_\beta/2$,
\begin{equation}\label{hi:eq:pair-outward}
 A_{v_j}(2^l r_j)\le
 2^{l\beta} A_{v_j}(r_j)+C_8(2^l r_j)^\beta .
\end{equation}
Indeed, if $A_{v_j}(2^i r_j)\le2^\beta A_{v_j}(2^{i-1}r_j)$
for every $1\le i\le l$, the first term suffices. Otherwise let $i$ be the first index where the bound fails.
By the contrapositive of \eqref{hi:eq:pair-gap},
$A_{v_j}(2^m r_j)\ge2^\beta A_{v_j}(2^{m-1} r_j)$ for $m\ge i$
up to the last radius $2^m r_j\in[r_*/2,r_*)$. The uniform bound at that radius gives the second
term. This proves \eqref{hi:eq:pair-outward}.

Since $r_j^{1+\beta}/b_j\to0$, Lemma~\ref{hi:lem:pair-compactness}
now gives local strong $L^2$ convergence, along a subsequence, of
$r_jv_j(r_j\,\cdot)/b_j$ to an entire harmonic function $V$ with
$A_V(2^l)\le 2^{l\beta}$ for each $l\ge0$. As $\beta<2$, $V$ is
affine. The first inequality in \eqref{hi:eq:pair-vanish}, iterated
inward and passed to the limit, gives $V(0)=0$. Hence $V$ is linear.
The definition of $b_j$ yields $\max\{c,A_V(1)\}=1$.

On the other hand, the fundamental theorem of calculus gives
\[
 \frac{H_j(r_j X)}{b_j}
 =\frac{f_j(r_j(X+e_j))}{b_j}
 +\int_0^1\frac{r_jv_j(r_j(X+\theta e_j))}{b_j}\,d\theta.
\]
The local strong $L^2$ convergence and continuity of translations
in $L^2$ show that the right-hand side converges locally in $L^2$
to $c+V(X)+V(e)/2$. Passing to the limit in the iterated second inequality of
\eqref{hi:eq:pair-vanish}, we find that the quadratic mean of
$c+V(X)+V(e)/2$ on $B_{2^{-l}}$ is $O(2^{-3l/2})$.
Such decay forces both the constant and linear terms to vanish. It follows that $V=0$ and $c=0$,
contrary to $\max\{c,A_V(1)\}=1$.
\end{proof}

\begin{corollary}\label{hi:cor:pair-time}
For every $0<\delta<1$, the parameter function on $\pi_x\mathcal S$
has modulus $C_9r^{3-\delta}$ on countably many pieces. Consequently,
if $E\subset\mathcal S$ and $\dim_{\mathcal H}\pi_x E<3$, then
\[
 \dim_{\mathcal H}\pi_t E\le\frac13\dim_{\mathcal H}\pi_x E.
\]
\end{corollary}
\begin{proof}
Choose $n_p$ among the unit eigenvectors of $D^2P_p$ in
$F_p^\perp$ corresponding to the largest eigenvalue. By the cone
comparison in \cite[Lemma 9.2(a)]{FRS20},
for each $p=(x,s)$ there exist $c_p,\rho_p>0$ such that
$f_{p,t}(rn_p)\ge c_p(t-s)r^{\delta/2}$ for $0<r<\rho_p$ and
$s<t$ in the compact interval. In this comparison the spherical domain
can be taken to be the complement of a narrow tube around
$F_p\cap\mathbb S^6$. It is connected, and its first Dirichlet
eigenvalue tends to zero by the logarithmic cutoff in the two
normal directions. Indeed, a cutoff linear in the logarithm of the
distance between distances $\epsilon^2$ and $\epsilon$ has energy
$O(1/|\log\epsilon|)$ and tends to one in $L^2$. Let $\varphi$ be the positive first Dirichlet eigenfunction on
this spherical domain, normalized by $\varphi(n_p)=1$.
Then $X\mapsto |X|^\alpha\varphi(X/|X|)$ is harmonic in the cone
and vanishes on its lateral boundary. Its degree
$\alpha\in(0,\delta/2)$ is determined by
$\alpha(\alpha+5)=\lambda_1$, where $\lambda_1$ is this eigenvalue.
By \eqref{hi:eq:pair-tubes}, the closed spherical cross section
at a fixed small radius lies in $\{U_p>0\}$. The comparison on
compact subsets of the positive phase in Section~\ref{sec:intro},
based on \eqref{eq:boundary-increase} and Harnack's inequality,
gives $f_{p,t}\ge c(t-s)$ on this cross section with $c>0$
independent of $t$. Comparison in the cone then gives the asserted bound.
If $(x,t)$ were also singular with $t>s$, the quadratic upper bound
at $x$ would give $f_{p,t}(rn_p)=O(r^2)$, a contradiction. Hence the
spatial coordinate determines the parameter. Apply
Proposition~\ref{hi:prop:pair-increment} with $\delta/2$ and use continuity
up to $\partial B_r$. Partition the set by positive lower bounds on
$c_p$ and $\rho_p$, and then by cubes of sufficiently small diameter.
For $s<t$ and $r=|x'-x|$ on each piece, the bounds at the earlier
pair give $c_p(t-s)r^{\delta/2}\le f_{p,t}(rn_p)\le C_6r^{3-\delta/2}$,
which yields the stated modulus. The dimension bound follows by covering the spatial pieces
by balls and letting $\delta\downarrow0$.
\end{proof}

\subsection{Directional derivatives and the dimension of the singular set}

For $p\in\mathcal S$ and $e\in\mathbb R^7$, put
$v_{p,e}=\partial_e U_p$, extending the notation in
\eqref{hi:eq:pair-functions} by linearity. Define
\[
 T_p=\{e\in\mathbb R^7:A_{v_{p,e}}(r)=O(r^{3/2})
                       \text{ as }r\downarrow0\}.
\]
This is a linear subspace by the triangle inequality. For a linear
subspace $T$ let $\Pi_T$ denote orthogonal projection onto $T$.
We use the operator norm on linear maps.

\begin{lemma}\label{hi:lem:directional-growth}
Let $0<\varepsilon<1/2$. At each $p\in\mathcal S$ there exist
$c_p,C_p,r_p>0$ such that for $0<r<r_p$,
\begin{equation}\label{hi:eq:directional-growth}
 \begin{aligned}
 A_{v_{p,e}}(r)&\le C_p |e|r^{2-\varepsilon}
       &&\text{for } e\in T_p,\\
 A_{v_{p,e}}(r)&\ge c_p |e|r^{1+\varepsilon}
       &&\text{for } e\in T_p^\perp .
 \end{aligned}
\end{equation}
In addition, $T_p\subset L_p$. If $\Phi_p=2$, then
$\partial_e q=0$ for every $e\in T_p$ and every weak
$H^1_{\rm loc}(\R^7)$ limit $q$ of
$W_p(r\,\cdot)/\|W_p(r\,\cdot)\|_{L^2(\mathbb S^6)}$
along a sequence $r\downarrow0$.
\end{lemma}

\begin{proof}
Fix a unit vector $e$, put $V=v_{p,e}$ and fix $1<\beta<2$.
Suppose there is a sufficiently small $R>0$ for which
$A_V(R/2)>2^{-\beta}A_V(R)$. Set $R_i=2^{-i}R$ for integers $i\ge0$.
By Lemma~\ref{hi:lem:pair-gap}, all these norms are positive, and
\[
 A_V(R_i/2)>2^{-\beta}A_V(R_i)\quad\text{for }i\ge0.
\]
We claim that $A_V(R_i/2)/A_V(R_i)\to1/2$.
For every integer $l\ge0$ and $i\ge l$, iteration gives
$A_V(2^lR_i)\le2^{l\beta}A_V(R_i)$. Thus every subsequence of
$V(R_i\,\cdot)/A_V(R_i)$ has a further subsequence which converges
locally in $L^2$ to an entire harmonic function $V_0$, by
Lemma~\ref{hi:lem:pair-compactness}. We have $A_{V_0}(1)=1$ and
$A_{V_0}(2^l)\le2^{l\beta}$ for every $l\ge0$. The harmonic
expansion and $\beta<2$ imply that $V_0$ is affine. Iterating the
first inequality in \eqref{hi:eq:pair-vanish} towards zero gives
$A_{V_0}(2^{-l})\le2^{-l/2}$, whence $V_0(0)=0$. Every such limit is therefore linear with $A_{V_0}(1/2)=1/2$.
Since every subsequence has a further subsequence with this ratio
limit, $A_V(R_i/2)/A_V(R_i)\to1/2$ as $i\to\infty$.

If $e\in T_p$ and $A_V(R/2)>2^{-(2-\varepsilon)}A_V(R)$ at some
sufficiently small $R$, the ratio limit would give
$A_V(R_{i+1})>2^{-5/4}A_V(R_i)$ for all large $i$, in contradiction
to the defining bound for $T_p$. Hence
$A_V(R/2)\le2^{-(2-\varepsilon)}A_V(R)$ at every sufficiently
small radius $R$. Iteration gives
$A_V(r)\le C_p r^{2-\varepsilon}$. To pass from dyadic to arbitrary
radii we use that $A_V(r)$ is nondecreasing, by subharmonicity of
$V^2$. Applying this argument to an orthonormal basis of $T_p$ gives
the first inequality in \eqref{hi:eq:directional-growth}.

If $e\notin T_p$, the strict inequality for $\beta=3/2$ must hold
at some arbitrarily small radius, since otherwise iteration would
give $e\in T_p$. The ratio convergence proved above supplies a
radius $R_e$ at which the strict inequality holds for
$\beta=1+\varepsilon$. Take $R_e<r_{1+\varepsilon}$ as in
Lemma~\ref{hi:lem:pair-gap}. By continuity in the direction, the same
strict inequality holds throughout an open neighbourhood of $e$ on
the unit sphere, and $A_{v_{p,e'}}(R_e)$ has a positive lower bound
on a smaller neighbourhood. Iteration and monotonicity in $r$ give
the lower bound in \eqref{hi:eq:directional-growth} uniformly on
that neighbourhood. A finite subcover of the unit sphere of
$T_p^\perp$ proves the assertion.

The rescalings $r^{-2}U_p(r\,\cdot)$ converge to $P_p$ locally
uniformly. For $e\in T_p$ their derivatives in direction $e$ tend
to zero in $L^2_{\rm loc}$ by \eqref{hi:eq:directional-growth}.
Consequently $\partial_e P_p=0$. If $\Phi_p=2$, put
\[
 a_p(r)=r^{-2}\|U_p(r\,\cdot)-P_p(r\,\cdot)\|_{L^2(\mathbb S^6)}.
\]
For every $\gamma>0$, choose the outer radius so small that the
frequency of $W_p$ there is at most $2+\gamma/2$. By monotonicity
this bound holds at all smaller radii. Applying
\cite[Lemma~3.6]{FRS20} to $W_p$ with this upper frequency bound
and error exponent $\gamma$ for the squared height gives
$a_p(r)\ge c_{p,\gamma}r^\gamma$ for small $r$.
For $e\in T_p$ and fixed $R>0$, the $L^2(B_R)$ norm of the
directional derivative of $(U_p-P_p)(r\,\cdot)/(r^2a_p(r))$
is $O_R(r^{1-\varepsilon}/a_p(r))$ by
\eqref{hi:eq:directional-growth}, since $\partial_eP_p=0$.
Taking $0<\gamma<1-\varepsilon$ makes this bound tend to zero.
Passing to the limit in distributions along any sequence defining
$q$ gives $\partial_e q=0$.
\end{proof}

For $0\le d\le5$, set
$\mathcal S_d=\{p\in\mathcal S:\dim T_p=d\}$.

\begin{proposition}\label{hi:prop:directional-charts}
For every $0<\alpha<1$ and $0\le d\le5$, the set
$\pi_x(\mathcal S_d)$ is contained in countably many
$d$-dimensional $C^{1,\alpha}$ graphs. These can be chosen with
tangent plane $T_p$ at the points $x$ of the corresponding pieces
of the singular graph.
\end{proposition}
\begin{proof}
Fix $\varepsilon=(1-\alpha)/2$. Partition the localized pairs
according to positive lower bounds for $r_p,c_p$ and an upper bound
for $C_p$ in \eqref{hi:eq:directional-growth}. On each such set we have
\begin{equation}\label{hi:eq:directional-distance}
 c r^{1+\varepsilon}|\Pi_{T_p^\perp}e|
 \le A_{v_{p,e}}(r)+C_{211}r^{2-\varepsilon}|e|
 \quad\text{for all }e\in\mathbb R^7
\end{equation}
at small radii, by applying the lower bound to $\Pi_{T_p^\perp}e$
and the upper bound to $\Pi_{T_p}e$.

Take $p=(x,s)$ and $p'=(x',t)$ on one piece with $s\le t$, and
put $r=|x'-x|>0$, $b=(x'-x)/r$ and $f=f_{p,t}$. By
Proposition~\ref{hi:prop:pair-increment} with $\delta=\varepsilon$,
\[
 A_{v_{p,b}}(r)\le C_{212}r^{2-\varepsilon},\qquad
 \sup_{B_r}f\le C_{212}r^{3-\varepsilon}.
\]
Harnack's inequality along the normal ray and
Lemma~\ref{hi:lem:pair-carleson} with $k=4$ give
$\sup_{B_{4r}} f\le C_{213}r^{3-\varepsilon}$.
The energy estimate in Lemma~\ref{hi:lem:pair-compactness} then gives
\begin{equation}\label{hi:eq:directional-time-gradient}
 \left(\fint_{B_{2r}}|\nabla f|^2\right)^{1/2}
 \le C_{214}r^{2-\varepsilon}.
\end{equation}
In particular, for every unit $e\in T_p$, the identity
\[
 v_{p',e}(X)=v_{p,e}(X+rb)+\partial_e f(X+rb)
 \quad\text{for } X\in B_r
\]
together with $B_r+rb\subset B_{2r}$, \eqref{hi:eq:directional-growth}
at $p$ and \eqref{hi:eq:directional-time-gradient} gives
$A_{v_{p',e}}(r)\le C_{215}r^{2-\varepsilon}$.
By \eqref{hi:eq:directional-distance} at $p'$ this gives
$\|\Pi_{T_{p'}^\perp}\Pi_{T_p}\|\le C_{216}r^\alpha$.
The two spaces have equal dimension, so their largest principal
angle is symmetric. Equivalently,
$\|\Pi_{T_{p'}}-\Pi_{T_p}\|=\|\Pi_{T_{p'}^\perp}\Pi_{T_p}\|$.
Applying \eqref{hi:eq:directional-distance} at $p$ to $b$ now yields
\begin{equation}\label{hi:eq:directional-whitney}
 \begin{aligned}
 \|\Pi_{T_p}-\Pi_{T_{p'}}\|&\le C_{217} r^\alpha,\\
 |\Pi_{T_p^\perp}(x'-x)|+|\Pi_{T_{p'}^\perp}(x'-x)|
 &\le C_{217}r^{1+\alpha}.
 \end{aligned}
\end{equation}
These estimates are symmetric in the two pairs.

When $d=0$, the second estimate implies local separation on each
piece. For $d\ge1$, subdivide the pieces into sets of sufficiently
small diameter and fix one plane $T=T_{p_0}$ on each nonempty
piece. By \eqref{hi:eq:directional-whitney}, every $T_p$ on that piece
is the graph over $T$ of a linear map $B_p:T\to T^\perp$ with
$\|B_p\|\le1/4$. Also $\Pi_T$ is injective on the spatial set with
a Lipschitz inverse. In fact the second estimate and the closeness
of the planes give $|\Pi_{T^\perp}(x'-x)|\le|x'-x|/2$.
Write $Y=\Pi_Tx$, $Y'=\Pi_Tx'$ and $g(Y)=\Pi_{T^\perp}x$.
The linear map $Z\mapsto\Pi_{T^\perp}Z-B_p\Pi_T Z$ vanishes
on $T_p$ and has norm at most $2$. Applying it to $x'-x$
gives the first of the inequalities
\[
 \begin{aligned}
 |g(Y')-g(Y)-B_p(Y'-Y)|&\le C_{218}|Y'-Y|^{1+\alpha},\\
 \|B_{p'}-B_p\|&\le C_{219}|Y'-Y|^\alpha .
 \end{aligned}
\]
For the second inequality, apply the same map to $Z=V+B_{p'}V$
with $V\in T$, $|V|=1$, and use
$\operatorname{dist}(Z,T_p)\le2\|\Pi_{T_{p'}}-\Pi_{T_p}\|$.
The two inequalities extend the prescribed values and first
derivatives continuously to the closure of the projected set.
The $C^{1,\alpha}$ Whitney extension theorem \cite[Chapter VI]{Stein} now gives the required
graph, with the prescribed tangent planes.
\end{proof}

\begin{corollary}\label{hi:cor:directional-anomalous}
For $p\in\mathcal A_k$ one has $\dim T_p\le6-k$.
For all $p\in\mathcal S$ and every $\varepsilon\in(0,1/2)$, there
are $C_p,r_p>0$ such that
\begin{equation}\label{hi:eq:fast-gradient}
 \sup_{B_r}|\Pi_{T_p}\nabla U_p|\le C_pr^{2-\varepsilon}
 \quad\text{for }0<r<r_p.
\end{equation}
\end{corollary}
\begin{proof}
At $p\in\mathcal A_k$, \cite[Proposition~3.9(a)]{FRS20} gives
a harmonic quadratic second blow-up $q$ of $U_p-P_p$, normalized
to have unit spherical norm. Set $M=D^2q$ and $D=D^2P_p$.
By \cite[Lemma 2.11 and (2.13)]{FS19},
$\tr(MD)\ge\tr(ME)$ for every positive semidefinite symmetric $E$
of trace one. Indeed, the spherical integral of the product of
two quadratic forms is proportional to the trace of the matrix
product when one matrix has trace zero. Taking $E$ to be the projection onto a top eigenvector gives
$\tr(MD)\ge\lambda_{\max}(M)$. The reverse inequality follows
from $D\ge0$ and $\tr D=1$, so
$\tr((\lambda_{\max}(M)I-M)D)=0$. Since the two factors are
positive semidefinite, their product vanishes. Thus on $L_p^\perp$
the matrix $M$ acts by its largest eigenvalue $2\nu$. As $M$ is
nonzero and trace free, $\nu>0$. For $Y\in L_p$, $z\in L_p^\perp$,
we obtain
\[
 q(Y+z)=\nu|z|^2-Y^{\mathsf T}BY,\qquad \tr B=k\nu>0,
\]
with $B$ symmetric on $L_p$. By Lemma~\ref{hi:lem:directional-growth},
$T_p\subset\ker B\subset L_p$, which proves the dimension bound.
Finally, apply the submean inequality to $v_{p,e}^2$ for the vectors
of an orthonormal basis of $T_p$ and use \eqref{hi:eq:directional-growth}.
\end{proof}

\subsection{Normal derivatives at a fixed pair}

We adapt the estimates for translated contact sets and tangential
differences in \cite[Section~6, Lemma~6.10 through Proposition~6.16]{Hu26}.
Fix $p=(x,t_0)\in\mathcal S$ with $d=\dim T_p\in\{3,4\}$.
Set $T=T_p$ and let $U=U_p$ be the solution of
\eqref{eq:obstacle} in $B_1-x$ with contact set $K=K_p$. Write
$X=y+Z$ with $y\in T$, $Z\in T^\perp$. Denote by $z=\Pi_{L_p^\perp}X$
the component of $Z$ in $L_p^\perp$. In particular $P_p(X)=P_p(z)$.
The dimension of $T^\perp$ is at least three.

\begin{lemma}\label{hi:lem:directional-basis}
Fix $p\in\mathcal S$ with $T=T_p$ of dimension three or four,
and put $U=U_p$. For every sufficiently small $\rho>0$ and every
unit vector $\zeta\in T^\perp$ one can choose a unit vector
$a=a(\rho,\zeta)\in T^\perp$ such that $b=A_{\partial_a U}(\rho)$
satisfies $b\ge c_p\rho^{21/20}$ and
\begin{equation}\label{hi:eq:linear-all}
 \left\|b^{-1}\partial_a U(\rho\,\cdot)+3\zeta\cdot(\,\cdot\,)
   \right\|_{L^2(B_2)}=o(1)
 \quad\text{as }\rho\downarrow0,
\end{equation}
uniformly in $\zeta$.
\end{lemma}
\begin{proof}
For any sequence $\rho_i\downarrow0$ and unit $a_i\in T^\perp$ put
$b_i=A_{\partial_{a_i} U}(\rho_i)$. By \eqref{hi:eq:directional-growth}
with $\varepsilon=1/20$, $b_i\ge c_p\rho_i^{21/20}$. The proof of
\eqref{hi:eq:pair-outward} uses only \eqref{hi:eq:pair-gap} and the bound
at a fixed radius and hence applies to every $a_i$. Taking $\beta=3/2$
gives, for every fixed nonnegative integer $l$,
\[
 \limsup_{i\to\infty}
 b_i^{-1}A_{\partial_{a_i} U}(2^l\rho_i)\le2^{3l/2}.
\]
By Lemma~\ref{hi:lem:pair-compactness}, a subsequence of
$b_i^{-1}\partial_{a_i}U(\rho_i\,\cdot)$ converges strongly in
$L^2_{\rm loc}$ to an entire harmonic function. The growth bound
and \eqref{hi:eq:pair-vanish} make this function linear, with unit
quadratic mean on $B_1$. It is constant in every direction $\tau\in T$.
Indeed, commutation of derivatives gives in distributions
\[
 \partial_\tau[b_i^{-1}(\partial_{a_i}U)(\rho_i\,\cdot)]
 =\partial_{a_i}[b_i^{-1}(\partial_\tau U)(\rho_i\,\cdot)] ,
\]
and the functions on the right inside brackets tend locally uniformly
to zero by \eqref{hi:eq:fast-gradient}.

At each $\rho_i$ use the inner product
$\fint_{B_1}VW$ on the space of functions $(\partial_a U)(\rho_i\,\cdot)$,
$a\in T^\perp$. The lower bound for $b_i$ shows that this space
has dimension $7-d$. Apply the preceding compactness argument to
an orthonormal basis, representing each basis function by a normalized
derivative in a unit direction. Along one subsequence the limits form
an orthonormal basis of all linear functions of $Z$. Given unit vectors
$\zeta_i\to\zeta$ in $T^\perp$, take the linear combination with the
coordinates of $-3\zeta\cdot X$ in the limiting basis.
Since $\fint_{B_1}(\zeta\cdot X)^2=1/9$, the combination has unit
quadratic mean at every scale. It is a derivative in a nonzero
direction $w_i\in T^\perp$ by linearity. Thus it is the derivative
in the unit direction $w_i/|w_i|$ divided by its quadratic mean.
It tends to $-3\zeta\cdot X$ on $B_2$ in $L^2$. A contradiction
argument using compactness of the unit sphere of $T^\perp$ proves
the uniform assertion.
\end{proof}

\begin{lemma}\label{hi:lem:prod-contact}
There exist $C_2,R_0>0$ such that whenever $0<R<R_0$,
$X_0=y_0+Z_0\in K\cap B_R$ and $|Z_0|\ge R^{11/10}$,
\begin{equation}\label{hi:eq:prod-contact}
 |\Pi_T\nabla U(X_0+D)|\le C_2 R^{5/2}
 \quad\text{for }D\in T,\quad |D|\le R .
\end{equation}
\end{lemma}
\begin{proof}
Put $\rho=|Z_0|$, $\zeta=Z_0/\rho$ and choose $a,b$ by
Lemma~\ref{hi:lem:directional-basis}. In the region
$|y|\le 8R$ and $|Z-Z_0|\le\rho/3$ we claim
\begin{align}
 U(X)&=P_p(z)+o(\rho^2),\label{hi:eq:prod-transfer-u}\\
 (\partial_a U(X))_+&=o(b),\label{hi:eq:prod-transfer-v}\\
 \partial_a U(X)&\le -b\quad\text{if }|z|\ge\eta\rho
 \label{hi:eq:prod-transfer-strict}
\end{align}
for each fixed $\eta>0$ as $R\downarrow0$. These statements hold
also for any $Z_0$ with $R^{11/10}\le|Z_0|\le4R$, independently
of the contact assumption. For $y=0$, the first follows from the
quadratic expansion. The positive part of a directional derivative
is subharmonic, by extension by zero from its positivity set.
On each ball of radius $1/10$ about $Z/\rho$ the linear function
$-3\zeta\cdot X$ is strictly negative. Thus the submean inequality
and \eqref{hi:eq:linear-all} prove the second estimate. Away from
$L_p$, the derivatives are harmonic after rescaling on fixed small
balls by the quadratic expansion. Interior harmonic estimates then
give the third bound with $3b/2$ in place of $b$.

For $|y|\le 8R$ the difference $U(y+Z)-U(Z)$ is $O(R^{3-1/20})$
by \eqref{hi:eq:fast-gradient}, uniformly for $|Z|\le 8R$.
Taking the difference quotient along $a$ with step $R^{59/40}$
and using the $C^{1,1}$ bound shows that the difference of the
derivatives is $O(R^{59/40})$. Since $\rho^2\ge R^{11/5}$ and
$b\ge c_p R^{231/200}$, the two errors are $o(\rho^2)$ and $o(b)$,
respectively. This proves the claim.

For any unit vector $e\in T$ put
$\mathcal D=\partial_a+R^{-3/4}\partial_e$. Since
$R^{-3/4}\sup_{B_{16R}}|\Pi_T\nabla U|\le C_3 R^{6/5}=o(b)$,
\eqref{hi:eq:prod-transfer-v} and \eqref{hi:eq:prod-transfer-strict}
hold for $\mathcal D U$ with $b/2$ in the strict estimate.
For any $Y$ with $|\Pi_TY|\le6R$ and
$|\Pi_{T^\perp}Y-Z_0|\le\rho/8$, set
\[
 W(X)=\mathcal D U(X)+\frac{k b}{\rho^2}
       \left(U(X)-\frac{|X-Y|^2}{14}\right)
 \quad\text{for }X\in B_{\rho/8}(Y).
\]
In $B_{\rho/8}(Y)\cap\{U>0\}$, $W$ is harmonic since
$\Delta U=\Delta(|X-Y|^2/14)=1$. Throughout the
ball $U\le C_4\rho^2$ by \eqref{hi:eq:prod-transfer-u}. Choose $k>0$
so that $kC_4<1/4$. On the sphere where $|z|\ge\eta\rho$ we have
$W\le0$ by the strict bound. On the remaining part,
$U\le(\eta^2/2+o(1))\rho^2$. Choosing $\eta^2/2<1/(28\cdot8^2)$
and then taking $R$ small, we have $W\le0$ there by
\eqref{hi:eq:prod-transfer-v}. On $K$ both $U$ and its gradient vanish.
The maximum principle gives $W(Y)\le0$. Since $U(Y)\ge0$,
we have $\mathcal D U(Y)\le0$. Taking the supremum over the unit
vectors $e\in T$ yields
\begin{equation}\label{hi:eq:prod-slope}
 |\Pi_T\nabla U(Y)|\le -R^{3/4}\partial_a U(Y).
\end{equation}
For $X_0\in K$ as in the statement, $U$ is therefore nonincreasing
on the segment joining $X_0$ to $X_0+D+R^{3/4}|D|a$, since
$R^{3/4}|D|=o(\rho)$. The endpoint belongs to $K$. The Lipschitz
bound for $\nabla U$ gives
$|\partial_a U(X_0+D)|\le C_5R^{3/4}|D|$.
Applying \eqref{hi:eq:prod-slope} there proves \eqref{hi:eq:prod-contact}.
\end{proof}

\paragraph{Second and third differences in tangential directions.}
In the coordinates $X=y+Z$ above, fix a unit vector $e\in T$. Set $v=\partial_e U$. For $h>0$ let
$\Delta_{h,e}f(X)=f(X+he)-f(X)$ and define
\[
 W_{m,h}=h^{-m}\Delta_{h,e}^m v
 \quad\text{for }m=0,1,2,3.
\]
In particular $W_{0,h}=v$. We use the exponents
$\epsilon_0=1/1000$ and $\gamma_0=1/100$.
By Corollary~\ref{hi:cor:directional-anomalous}, after decreasing the
range of radii,
\begin{equation}\label{hi:eq:fd-v}
 \sup_{B_{2R}}|v|\le C_{221}R^{2-\epsilon_0}.
\end{equation}

\begin{lemma}\label{hi:lem:tangential-differences}
For all sufficiently small $R>0$ and
$R^{1+\gamma_0}/2\le h\le 8R^{1+\gamma_0}$, we have
\begin{equation}\label{hi:eq:fd-means}
 \left(\fint_{B_{3R/4}} |W_{m,h}|^2\right)^{1/2}
 \le C_{222}R^{2-m-\epsilon_0}
 \quad\text{for }m=0,1,2,3.
\end{equation}
For $m=1,2,3$ set
\begin{equation}\label{hi:eq:fd-error}
 E_{m,h}(X)=C_{223}h^{-m}\left(R^{5/2}+
 R^{2-\epsilon_0}\frac{R^{11/10}}{|Z|}\right)
 \quad\text{for } Z\ne0 .
\end{equation}
Then
\begin{equation}\label{hi:eq:fd-sup}
 |W_{m,h}(X)|\le C_{224}R^{2-m-\epsilon_0}+E_{m,h}(X)
 \quad\text{for }X\in B_{2R/3},\ Z\ne0,\quad m=1,2,3 .
\end{equation}
In particular, for $R^{1+\gamma_0}/2\le h\le2R^{1+\gamma_0}$ and
$j\in\{2,4\}$,
\begin{equation}\label{hi:eq:fd-dyadic}
 |W_{2,jh}(X)-W_{2,h}(X)|
 \le C_{225}\left(R^{9/1000}+
       R^{79/1000}\frac{R}{|Z|}\right)
 \quad\text{for } X\in B_{R/2},\ Z\ne0 .
\end{equation}
The constants are uniform over the unit vectors $e\in T$.
\end{lemma}
\begin{proof}
Choose $R$ so small that $3h<R/48$ for all the indicated steps.
For $m=1,2,3$, the function $W_{m,h}$ is harmonic in $B_R$
outside the relatively closed set
\[
 K_{m,h}=B_R\cap\bigcup_{i=0}^m(K-ihe).
\]
If $X\in K_{m,h}$, then $X+ihe\in K\cap B_{2R}$ for some
$i\in\{0,\ldots,m\}$. Each point $X+jhe$ in the difference has
the same $Z$ and differs from $X+ihe$ by a tangential vector of
length at most $3h$. When $|Z|\ge(2R)^{11/10}$,
Lemma~\ref{hi:lem:prod-contact} at radius $2R$ therefore gives
$|v(X+jhe)|\le C_{226}R^{5/2}$ for all $0\le j\le m$.
When $0<|Z|<(2R)^{11/10}$, we use \eqref{hi:eq:fd-v} instead.
In view of \eqref{hi:eq:fd-error}, choosing $C_{223}$ sufficiently
large yields
\begin{equation}\label{hi:eq:fd-contact}
 |W_{m,h}|\le E_{m,h}
 \quad\text{on } K_{m,h}\cap\{Z\ne0\}.
\end{equation}

Since $\Delta_Z|Z|^{-1}=(3-\dim T^\perp)|Z|^{-3}\le0$ for $Z\ne0$,  each of the functions
\[
 G_{m,h}^{\pm}=(\pm W_{m,h}-E_{m,h})_+
 \quad\text{in }B_R\cap\{Z\ne0\}
\]
is subharmonic on its positivity set by \eqref{hi:eq:fd-contact}.
Extend both functions by zero at $Z=0$. For fixed $R,h$ they vanish
in a neighbourhood of $\{Z=0\}$ by \eqref{hi:eq:fd-v}, and they are
locally Lipschitz in $B_R$. They are subharmonic there and satisfy
\begin{equation}\label{hi:eq:fd-caccioppoli}
 \int_{B_R}\eta^2|\nabla G_{m,h}^{\pm}|^2
 \le 4\int_{B_R}(G_{m,h}^{\pm})^2|\nabla\eta|^2
 \quad\text{for }\eta\in C_c^\infty(B_R).
\end{equation}
Indeed, testing the subharmonicity inequality on the positivity set with
$\eta^2(G_{m,h}^{\pm}-b)_+$, $b>0$, and letting $b\downarrow0$
gives \eqref{hi:eq:fd-caccioppoli} by Cauchy--Schwarz. Subharmonicity
follows by the subharmonic pasting lemma, since the functions vanish
continuously on the boundary of their positivity sets.

Let $G_{m,h}=G_{m,h}^+-G_{m,h}^-$ for $m=1,2,3$ and set
$G_{0,h}=v$, $E_{0,h}=0$. For $m=0$ the energy inequality follows
from Lemma~\ref{hi:lem:pair-compactness}. At all four orders,
$|G_{m,h}|\le |W_{m,h}|$ and $|W_{m,h}-G_{m,h}|\le E_{m,h}$ almost
everywhere. For $1\le m\le3$ the integral of $|Z|^{-2}$ over
$B_R\subset\mathbb R^7$ is at most $C_{227}R^5$, by integration
first in the $7-d\ge3$ variables $Z$. Thus
\begin{equation}\label{hi:eq:fd-error-mean}
 \left(\fint_{B_R} E_{m,h}^2\right)^{1/2}
 \le C_{228}h^{-m}R^{2-\epsilon_0+1/10}.
\end{equation}

For $m=0,1,2,3$ put $b_m=1-m/12$ and
$M_m=(\fint_{B_{b_m R}} |W_{m,h}|^2)^{1/2}$.
When $0\le m\le2$ choose $b'_m=(b_m+b_{m+1})/2$.
By \eqref{hi:eq:fd-caccioppoli} with a cutoff equal to one in
$B_{b'_m R}$ and supported in $B_{b_m R}$,
\[
 \left(\fint_{B_{b'_m R}}|\nabla G_{m,h}|^2\right)^{1/2}
 \le C_{229}R^{-1}M_m.
\]
For $X\in B_{b_{m+1} R}$ the segment from $X$ to $X+he$ lies
in $B_{b'_m R}$. The integral formula for first differences,
the preceding gradient estimate and \eqref{hi:eq:fd-error-mean} give
\[
 \begin{aligned}
 M_{m+1}
 &\le\left(\fint_{B_{b_{m+1}R}}
    |h^{-1}\Delta_{h,e}G_{m,h}|^2\right)^{1/2}
    +\frac{C_{230}}{h}\left(\fint_{B_R}E_{m,h}^2\right)^{1/2}\\
 &\le C_{231}R^{-1}M_m
    +C_{232}R^{1-m-\epsilon_0+1/10-(m+1)\gamma_0}.
 \end{aligned}
\]
Here $1/10-(m+1)\gamma_0\ge7/100$. Starting with \eqref{hi:eq:fd-v}
and iterating proves \eqref{hi:eq:fd-means}. Applying the submean
inequality to $G_{m,h}^{\pm}$ in balls of radius $R/16$ centred
in $B_{2R/3}$ proves \eqref{hi:eq:fd-sup}.

Finally the identity
\[
 W_{2,2h}(X)-W_{2,h}(X)
 =\frac{h}{4}\left(3 W_{3,h}(X)+W_{3,h}(X+he)\right)
\]
follows by expanding the differences. For $X\in B_{R/2}$ the points
on the right lie in $B_{2R/3}$ and have the same $Z$.
In view of \eqref{hi:eq:fd-sup} at order three, the absolute value of
the difference is bounded by
\[
 C_{233}\left(hR^{-1-\epsilon_0}+
 h^{-2}R^{5/2}+h^{-2}R^{2-\epsilon_0}\frac{R^{11/10}}{|Z|}\right).
\]
The three powers of $R$, after factoring out $R/|Z|$ in the last
term, are $9/1000$, $12/25$ and $79/1000$, respectively.
The same estimate applies with $2h$ in place of $h$. Addition gives
\eqref{hi:eq:fd-dyadic}.
\end{proof}

\begin{lemma}\label{hi:lem:paired-contacts}
Fix $p=(x,t)\in\mathcal S$ with $\dim T_p\in\{3,4\}$ and
take $p'=(x',t')\in\mathcal S$ in the same localized set with $t'>t$.
Put $r=|x'-x|>0$,
$U(X)=u^t(x+X)$, $U'(X)=u^{t'}(x'+X)$,
$K=\{U=0\}$ and $K'=\{U'=0\}$. Use $T=T_p$ and the coordinates
$X=y+Z$ at $p$. For all sufficiently small $r$, depending only
on $p$ and the localization, every $X_0=y_0+Z_0\in(K\cup K')\cap B_{4r}$
with $|Z_0|\ge r^{11/10}$ admits a unit vector $a\in T^\perp$ such
that, with $l=r^{17/10}$,
\begin{equation}\label{hi:eq:paired-contact-shifts}
 X_0\in K\ \Longrightarrow\ X_0+l a\in K',
 \qquad
 X_0\in K'\ \Longrightarrow\ X_0+l a\in K .
\end{equation}
Moreover, at $X=X_0$ we have
\begin{equation}\label{hi:eq:paired-contact-bounds}
 |\nabla U(X)|+|\nabla U'(X)|\le C_1r^{17/10},\qquad
 |\Pi_T\nabla U(X)|+|\Pi_T\nabla U'(X)|\le C_1r^{49/20}.
\end{equation}
\end{lemma}

\begin{proof}
For small $r$, both $U$ and $U'$ solve \eqref{eq:obstacle} in
$B_{32r}$. We establish the directional inequalities from the proof of
Lemma~\ref{hi:lem:prod-contact} for both functions in the coordinates
determined by $T_p$.
Write $\gamma=1/1000$. Proposition~\ref{hi:prop:pair-increment}
and the fundamental theorem of calculus give
\begin{equation}\label{hi:eq:paired-H-small}
 \|U'-U\|_{L^\infty(B_{32r})}\le C_2r^{3-\gamma}.
\end{equation}
To justify the bound on $B_{32r}$, put $e=(x'-x)/r$.
The dyadic argument proving \eqref{hi:eq:pair-outward} applies
to $v_{p,e}$ with $\beta=2-\gamma/2$ and $l=7$, since it uses
only \eqref{hi:eq:pair-gap} and the uniform bound at the outer
radius. Together with Proposition~\ref{hi:prop:pair-increment}
this gives
$A_{v_{p,e}}(128r)\le C_3r^{2-\gamma}$. Subharmonicity of
$v_{p,e}^2$ yields the corresponding pointwise bound on $B_{64r}$.
Harnack's inequality along the normal ray and \eqref{hi:eq:pair-carleson}
give $\sup_{B_{64r}} f_{p,t'}\le C_4r^{3-\gamma}$.
For $X\in B_{32r}$ we use the latter bound at $X+re$ and integrate
$v_{p,e}$ from $X$ to $X+re$. 

By Lemma~\ref{hi:lem:pair-compactness}, the centred difference satisfies
\[
 \left(\fint_{B_{16r}}|\nabla(U'-U)|^2\right)^{1/2}
 \le C_5r^{2-\gamma}.
\]
Each squared directional derivative of $U'$ is subharmonic. The last
estimate and the bound for $\Pi_T\nabla U$ therefore imply
\begin{equation}\label{hi:eq:paired-y-small}
 \sup_{B_{12r}}|\Pi_T\nabla U'|\le C_6 r^{2-\gamma}.
\end{equation}
We also have
\begin{equation}\label{hi:eq:paired-s-small}
 \sup_{B_{12r}}|\nabla(U'-U)|\le C_7r^{(3-\gamma)/2},
\end{equation}
by \eqref{hi:eq:paired-H-small} and the interior $C^{1,1}$ estimate,
using difference quotients at step $r^{(3-\gamma)/2}$.

Let $\rho=|Z_0|$, $\zeta=Z_0/\rho$ and choose $a,b$ by
Lemma~\ref{hi:lem:directional-basis}. On $|y|\le6r$ and
$|Z-Z_0|\le\rho/3$, \eqref{hi:eq:prod-transfer-u}--\eqref{hi:eq:prod-transfer-strict}
hold for $U$ by the proof of Lemma~\ref{hi:lem:prod-contact}.
They hold also for $U'$, with $b/2$ in the strict estimate,
by \eqref{hi:eq:paired-H-small}, \eqref{hi:eq:paired-s-small} and
$b\ge c_pr^{231/200}$. By \eqref{hi:eq:paired-y-small},
$r^{-3/4}|\Pi_T\nabla U'|=o(b)$ in this region. The proof of
\eqref{hi:eq:prod-slope} gives
$|\Pi_T\nabla V(X_0)|\le-r^{3/4}\partial_a V(X_0)$
for each $V\in\{U,U'\}$.

Take either ordering $(V_1,V_2)$ of $(U,U')$ with $V_1(X_0)=0$,
and put $V_{2,l}(X)=V_2(X+l a)$. The line segments of length $l$
starting in $B_{\rho/8}(X_0)$ in direction $a$ stay in the region of
the preceding estimates, since $l=o(\rho)$. Also $r^{3-\gamma}=o(lb)$
because $17/10+231/200<3-\gamma$. Integrating the derivative estimates,
we obtain by \eqref{hi:eq:paired-H-small}
\begin{equation}\label{hi:eq:paired-shift-sign}
 \begin{aligned}
 V_{2,l}-V_1&\le o(lb) &&\text{in } B_{\rho/8}(X_0),\\
 V_{2,l}-V_1&\le -lb/4
       &&\text{in } B_{\rho/8}(X_0)\cap\{|z|\ge\eta\rho\}.
 \end{aligned}
\end{equation}
For the strict estimate the segment stays in $|z|\ge\eta\rho/2$
for every fixed $\eta>0$ and all sufficiently small $r$.
For $k>0$ put
\[
 W(X)=V_{2,l}(X)-V_1(X)
       +\frac{k lb}{\rho^2}
         \left(V_{2,l}(X)-\frac{|X-X_0|^2}{14}\right).
\]
In $B_{\rho/8}(X_0)\cap\{V_{2,l}>0\}$ we have
$\Delta W=1-\mathbf1_{\{V_1>0\}}\ge0$ in distributions.
On the relative boundary where $V_{2,l}=0$ we have $W\le0$.
Since $V_{2,l}\le C_9\rho^2$ in the ball, choose $k>0$ with
$kC_9<1/8$. The second inequality in \eqref{hi:eq:paired-shift-sign}
gives $W\le0$ on the spherical portion where $|z|\ge\eta\rho$.
On the rest of the sphere, $V_{2,l}\le(\eta^2/2+o(1))\rho^2$
by \eqref{hi:eq:prod-transfer-u} applied to $U'$ or $U$ and $l=o(\rho)$.
Choosing $\eta^2/2<1/(28\cdot8^2)$ and then reducing $r$,
the first inequality in \eqref{hi:eq:paired-shift-sign} gives $W\le0$ there.
The maximum principle yields $V_{2,l}(X_0)=0$, proving both
inclusions in \eqref{hi:eq:paired-contact-shifts}.
Since $\nabla V_2(X_0+l a)=0$, the Lipschitz bound gives
$|\nabla V_2(X_0)|\le C_{10}l$. The directional inequality at
$X_0$ then yields $|\Pi_T\nabla V_2(X_0)|\le C_{10}r^{3/4}l$,
while $\nabla V_1(X_0)=0$.
\end{proof}

\subsection{Comparison of tangential differences with the parameter increment}

Fix a pair $p=(x,s_0)\in\mathcal S$ with $\dim T_p\in\{3,4\}$.
Write $X=y+Z$ with $y\in T_p$, $Z\in T_p^\perp$ and
$z=\Pi_{L_p^\perp}Z$. For $s_0<t<1$ and $X\in B_1-x$ put
\[
 g(X)=\frac{u^t(x+X)-U_p(X)}{t-s_0}.
\]
Since $u^t(x+\cdot)\ge U_p$ and both solve \eqref{eq:obstacle},
$g\ge0$ and $\Delta g=0$ in $(B_1-x)\setminus K_p$. For every fixed
$\eta>0$ small enough, the cone estimate of
\cite[Lemma 9.2(a)]{FRS20} gives
\begin{equation}\label{hi:eq:fixed-cap-g}
 g(X)\ge c_{p,\eta}R^{1/1000}
 \quad\text{if }|X|\le R,\quad |z|\ge\eta R,\quad 0<R<R_{p,\eta}.
\end{equation}
Indeed, the estimate on a fixed normal ray transfers to this compact
set after rescaling, by Harnack's inequality and the quadratic expansion.
All constants below are independent of $t$ and the unit vector $e\in T_p$.

\begin{lemma}\label{hi:lem:compared-differences}
Let $p=(x,s_0)\in\mathcal S$ with $\dim T_p\in\{3,4\}$, take
$s_0<t<1$ and let $g$ be the increment quotient above. For each
unit vector $e\in T_p$ put $W_{2,h}=h^{-2}\Delta_{h,e}^2\partial_e U_p$.
Then
\begin{equation}\label{hi:eq:diff-time-average}
 \fint_{B_{R/8}}|W_{2,h}|
 \le C_{301}\left(\fint_{B_{R/8}}g+R^{1/200}\right)
 \quad\text{for }\tfrac12R^{101/100}\le h\le2R^{101/100},
 \quad 0<R<R_p .
\end{equation}
\end{lemma}
\begin{proof}
For $Z\ne0$ put
\[
 B_R^*(X)=R^{1/20}\left(1+\frac{R}{|Z|}\right).
\]
Since $\dim T_p^\perp\ge3$, $B_R^*$ is superharmonic off $\{Z=0\}$
and has mean at most $C_{302}R^{1/20}$ on every concentric ball of
radius comparable to $R$. By Lemma~\ref{hi:lem:tangential-differences}
with $m=2$, we can fix $C_{303}$ large enough that the function
\begin{equation}\label{hi:eq:excess-time}
 \bigl(|W_{2,h}|-C_{303} B_R^*-b g\bigr)_+
\end{equation}
is subharmonic in $B_{R/2}$ for every $b\ge0$. Indeed, by \eqref{hi:eq:fd-contact} and \eqref{hi:eq:fd-error},
$|W_{2,h}|\le E_{2,h}\le C_{303}B_R^*$ on
$K_{2,h}\cap B_{R/2}\cap\{Z\ne0\}$, where $K_{2,h}$ is the union
of the three translated contact sets in $B_R$. Off this union and the axis, $W_{2,h}$
and $g$ are harmonic. Extension by zero across the union preserves
subharmonicity, and the expression is zero near the axis for fixed
$R,h$. The third difference estimate also gives
\begin{equation}\label{hi:eq:diff-time-step}
 |W_{2,h}-W_{2,h'}|
 \le C_{304}\bigl(R^{9/1000}+ B_R^*\bigr)
 \quad\text{in }B_{R/4}\setminus\{Z=0\}
\end{equation}
when $h'\in\{h/2,h/4\}$ is admissible at scale $R/2$.
Indeed, apply \eqref{hi:eq:fd-dyadic} at scale $R/2$ with the smaller
step $h'$ and multiplier $h/h'$.

For a given final radius and step choose the larger radii by successive
doubling up to a fixed small interval $[R_*/2,R_*]$. At each doubling
multiply the step by two or four to keep it in the indicated range.
This is possible since $2<2^{101/100}<4$. Number these scales in
decreasing order as $R_j=2^{-j}R_0$, and write $W_j=W_{2,h_j}$.
At the initial scale $R_0$, $|W_0|$ is bounded by a constant independent
of the final scale, since $R_0\ge R_*/2$. Choose $b_0=0$ and $d_0$
equal to such a bound. Suppose
\[
 |W_j|\le b_jg+C_{303}B_{R_j}^*+d_j
 \quad\text{on }B_{R_j/8}\setminus\{Z=0\}.
\]
Put $b_{j+1}=b_j+c_{p,\eta}^{-1}R_j^{-1/1000}d_j$.
By \eqref{hi:eq:fixed-cap-g} and \eqref{hi:eq:diff-time-step}, on $B_{R_j/8}$
the positive part in \eqref{hi:eq:excess-time} at the next scale is at most
\[
 d_j\mathbf1_{\{|z|<\eta R_j\}}
       +C_{305}\bigl(R_j^{9/1000}+B_{R_j}^*\bigr)
 \quad\text{almost everywhere}.
\]
Here and below take $R_*$ sufficiently small for the chosen $\eta$.
For each centre in $B_{R_j/16}$ apply the submean inequality on
the ball of radius $R_j/16$ about that centre. Since
$\dim L_p^\perp\ge2$, the relative volume where $|z|<\eta R_j$
is at most $C_{306}\eta^2$. The mean of $B_{R_j}^*$ on this ball
is $O(R_j^{1/20})$ by inclusion in $B_{R_j/8}$. Thus the positive
part is bounded by $C_{306}\eta^2 d_j+C_{307}R_j^{9/1000}$,
where $C_{306}$ is dimensional. Fix $\eta$ so that $C_{306}\eta^2\le1/4$ and take
$d_{j+1}=d_j/4+C_{307}R_j^{9/1000}$. Induction proves the desired
inequality at every scale. The geometric sum gives
$d_j\le C_{308}R_j^{9/1000}$ and
$\sup_j b_j\le C_{309}$ since $9/1000>1/1000$.
Averaging at the final radius proves \eqref{hi:eq:diff-time-average}.
\end{proof}

\begin{lemma}\label{hi:lem:trapezoid}
Let $p=(x,s_0)$ and $g$ be as in Lemma~\ref{hi:lem:compared-differences}
and set $U=U_p$. Fix $C_{310}>0$. For all sufficiently small
$r>0$ and every $d\in\R^7$ with $|d|=r$ and
$|\Pi_{T_p^\perp}d|\le C_{310}r^{2-2/1000}$, one has
\begin{equation}\label{hi:eq:trapezoid}
 \begin{aligned}
 &\fint_{B_{2r}}\left|U(X+d)-U(X)
       -\frac12d\cdot\bigl(\nabla U(X+d)+\nabla U(X)\bigr)\right|\,dX\\
 &\hspace{18mm}\le C_{311} r^3
              \left(\fint_{B_{8r}}g+r^{1/200}\right).
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Write $d=l e+b$ with $le=\Pi_{T_p}d$, $l=|\Pi_{T_p}d|$ and
$|e|=1$. Thus $r/2\le l\le r$ for small $r$. Take $R=64r$ and choose
an integer $N\ge2$ such that $h=l/N$ belongs to the range of
\eqref{hi:eq:diff-time-average}. Such an integer exists for all sufficiently
small $r$ because $l/R^{101/100}\to\infty$.

First use the displacement $le$. With $v=\partial_e U$, the difference
of values is the integral of $v(X+ae)$ from $a=0$ to $a=l$.
Let $v_i=v(X+ihe)$ for $0\le i\le N$ and linearly interpolate the
$v_i$ on this interval. The error of replacing the integral by that
of the interpolant is bounded by
$2h\int_0^l|\nabla v(X+ae)|\,da$ for almost every $X$.
By the energy estimate in Lemma~\ref{hi:lem:pair-compactness}
and Lemma~\ref{hi:lem:directional-growth} with $\varepsilon=1/1000$,
\begin{equation}\label{hi:eq:gradient-fast}
 \left(\fint_{B_{5r}}|\nabla v|^2\right)^{1/2}
       \le C_{312} r^{1-1/1000}.
\end{equation}
The mean error over $B_{2r}$ is therefore at most
$C_{313}r^{3+9/1000}$. To compare the interpolant with the chord
joining its endpoints, subtract that chord from the $v_i$.
The new consecutive first differences sum to zero, so each is
bounded in absolute value by the sum of the absolute second
differences. The maximum deviation from the chord is therefore at most
\[
 N h^2\sum_{i=0}^{N-2}|W_{2,h}(X+ihe)|.
\]
Multiply by $l$ and average over $B_{2r}$. Each translated ball is in
$B_{8r}$, so \eqref{hi:eq:diff-time-average} and $Nh=l$ give a bound of
$C_{314}r^3(\fint_{B_{8r}}g+r^{1/200})$.
The integral of the chord is $l(v_0+v_N)/2$, which proves
\eqref{hi:eq:trapezoid} for $le$.

For the remaining displacement $b$, the $C^{1,1}$ estimate gives
\[
 U(X+d)-U(X+le)=b\cdot\nabla U(X+le)+O(|b|^2).
\]
After subtracting the two endpoint expressions, the additional
terms have mean bounded by
\[
 C_{315}|b|^2+
 C_{316}|b|l\left(\fint_{B_{5r}}|\nabla v|^2\right)^{1/2}.
\]
Indeed, the two differences to estimate are
$\nabla U(X+le)-\nabla U(X)$ and $v(X+d)-v(X+le)$.
Integrate the former along $le$ and the latter along $b$, using
$D^2U\,e=\nabla v$ almost everywhere. The asserted estimate follows
from \eqref{hi:eq:gradient-fast} and the bound on $|b|$.
\end{proof}

\subsection{The cubic estimate for the parameter}

Fix $p=(x,s_0)\in\mathcal S$ with $\dim T_p\in\{3,4\}$ and
a localized set containing $p$ as in \eqref{hi:eq:pair-tubes}.
For a second pair $p'=(x',t)$ in that set with $t>s_0$, put
$d=x'-x$, $r=|d|$, $U=U_p$ and $U'=U_{p'}$. Define
\[
 D_d(X)=U'(X)-U(X)-\tfrac12d\cdot(\nabla U'(X)+\nabla U(X)).
\]
The subscript in $D_d$ records the displacement, with the two
parameters understood. The next lemma controls the constant
term of a rescaled limit of $D_d$.

\begin{lemma}\label{hi:lem:dd-gap}
For every such $p'=(x',t)$ with $t>s_0$ and $r=|x'-x|>0$
sufficiently small, depending only on $p$ and the localization,
\begin{equation}\label{hi:eq:dd-small-mean}
 A_{D_d}(r)< r^{3+1/1000}
 \quad\text{or}\quad
 A_{D_d}(r/2)\le 2^{-1/4}A_{D_d}(r).
\end{equation}
\end{lemma}
\begin{proof}
The bounds of Proposition~\ref{hi:prop:pair-increment} and
\eqref{hi:eq:directional-distance} at $p$ yield
$|\Pi_{T_p^\perp}d|\le C_{317}r^{2-2/1000}$.
By \eqref{hi:eq:paired-H-small}, \eqref{hi:eq:paired-y-small} and the local
Lipschitz estimates on the gradients,
\[
 |U'-U|+|d\cdot\nabla U|+|d\cdot\nabla U'|
 \le C_{318}r^{3-3/1000}
 \quad\text{in } B_{4r}.
\]
On $(K_p\cup K_{p'})\cap B_{4r}$ with $|Z|\ge r^{11/10}$
we have $|D_d|\le C_{319}r^{3+1/5}$. Indeed, the shifts in
\eqref{hi:eq:paired-contact-shifts} and quadratic growth from a zero
give $U+U'\le C_{320}r^{34/10}$ there. The two estimates in
\eqref{hi:eq:paired-contact-bounds} bound the gradient terms by
$C_{321}(r^{1+49/20}+r^{2-2/1000+17/10})$.
It follows that the function
\[
 E(X)=C_{322}\left(r^{3+1/5}
            +r^{3-3/1000}\frac{r^{11/10}}{|Z|}\right)
 \quad\text{for }Z\ne0
\]
dominates $|D_d|$ on both contact sets in $B_{4r}$, for a suitable
$C_{322}$. Off $\{Z=0\}$ the function $E$ is superharmonic because
$\dim T_p^\perp\ge3$. Where $Z\ne0$ and both points lie in the positive
phase, $D_d$ is harmonic, so $(\pm D_d-E)_+$ are subharmonic. They vanish on the
contact sets away from $Z=0$ and in a neighbourhood of $\{Z=0\}$.
Their zero extensions are subharmonic and satisfy the energy bound
\eqref{hi:eq:fd-caccioppoli}. Since $7-\dim T_p\ge3$, integrating in $Z$ yields
\begin{equation}\label{hi:eq:dd-error}
 A_E(\rho)\le C_{323} r^{3+67/1000}
 \quad\text{for } r^{103/100}\le\rho\le 2r.
\end{equation}

We claim that for all sufficiently small $r$ and every $\rho$
between $r^{103/100}$ and $r$, the conditions
\[
 A_{D_d}(\rho)\ge r^{3+1/50},\qquad
 A_{D_d}(\rho/2)>2^{-1/4}A_{D_d}(\rho)
\]
imply $A_{D_d}(\rho/4)>2^{-1/4}A_{D_d}(\rho/2)$.
To see this, assume failure along a sequence $r\downarrow0$.
Divide by $A_{D_d}(\rho)$ and rescale to $B_1$.
By \eqref{hi:eq:dd-error}, the difference of the two normalized
truncations differs from the normalized $D_d$ by a quantity tending
to zero in $L^2(B_1)$. Their local energy bounds therefore give
strong local $L^2$ compactness, with a limit in $H^1_{\rm loc}$.
By \eqref{hi:eq:pair-tubes} the limit is harmonic off at most two
codimension-two planes, hence harmonic in $B_1$ by removability.
The argument of Lemma~\ref{hi:lem:pair-gap} would give a nonzero
homogeneous harmonic function of degree $1/4$ in $B_1$.
This proves the claim.

If \eqref{hi:eq:dd-small-mean} fails, iterate the claim down to the
last radius $\rho=2^{-j}r\ge r^{103/100}$. At each of these radii
we would have
\[
 A_{D_d}(\rho)\ge(\rho/r)^{1/4}r^{3+1/1000}
        \ge r^{3+17/2000}>r^{3+1/50}.
\]
On the other hand \eqref{hi:eq:pair-vanish}, applied separately to
$U'-U$ and the two directional derivatives, gives at the last radius
\[
 A_{D_d}(\rho)\le C_{324}(\rho/r)^{1/2}r^{3-3/1000}
              \le C_{325} r^{3+12/1000}.
\]
Since $12/1000>17/2000$, this is impossible for small $r$.
\end{proof}

\begin{proposition}\label{hi:prop:cubic-anomalous}
Fix a localized set $A\subset\mathcal S$ and a pair
$p=(x,s_0)\in A$ with $\dim T_p\in\{3,4\}$.
There exist $C_p,r_p>0$ such that
\begin{equation}\label{hi:eq:cubic-time-anomalous}
 t-s_0\le C_p|x'-x|^3
 \quad\text{for } 0<|x'-x|<r_p,\quad t>s_0
\end{equation}
for every $p'=(x',t)\in A$.
\end{proposition}
\begin{proof}
Suppose otherwise. Choose a sequence $p_j'=(x'_j,t_j)$ with
$d_j=x'_j-x$, $r_j=|d_j|\downarrow0$ and
$(t_j-s_0)/r_j^3\to\infty$. Set $f_j=f_{p,t_j}$ and
$m_j=f_j(r_j n_p)$, where $n_p$ is the unit normal in
Lemma~\ref{hi:lem:pair-carleson}. By \eqref{hi:eq:fixed-cap-g},
$m_j/r_j^{3+1/1000}\to\infty$. By Harnack's inequality on the normal
ray and Lemma~\ref{hi:lem:pair-carleson} with $k=4$, the functions
\[
 F_j(X)=f_j(r_j X)/m_j
\]
are uniformly bounded on compact sets. By
Lemma~\ref{hi:lem:pair-compactness} any subsequence admits a further
subsequence converging locally in $L^2$ to a nonnegative entire
harmonic function. By Liouville's theorem the limit is constant.
Since $n_p\notin F_p$, \eqref{hi:eq:pair-tubes} gives harmonicity
of $F_j$ in a fixed neighbourhood of $n_p$ for large $j$.
Interior estimates and $F_j(n_p)=1$ identify the constant as one.
Thus $F_j\to1$ in $L^2_{\rm loc}$ along the full sequence.
Moreover, $\nabla F_j\to0$ in
$L^2_{\rm loc}$. In fact, $\Delta F_j\ge0$ and $F_j\ge0$, so that
$2|\nabla F_j|^2\le\Delta(F_j^2)$ in distributions. Testing with
a nonnegative smooth cutoff and using $F_j^2\to1$ in $L^1_{\rm loc}$
proves the assertion.

By the definition of $D_{d_j}$,
\[
 \begin{aligned}
 D_{d_j}(X)
 &= f_j(X+d_j)-\tfrac12d_j\cdot\nabla f_j(X+d_j)\\
 &\quad+U(X+d_j)-U(X)
       -\tfrac12 d_j\cdot\bigl(\nabla U(X+d_j)+\nabla U(X)\bigr).
 \end{aligned}
\]
After scaling by $r_j$ and dividing by $m_j$, the first line tends
to one in $L^2(B_2)$. The displacement estimate at the start of
the proof of Lemma~\ref{hi:lem:dd-gap} gives
$|\Pi_{T_p^\perp}d_j|\le C_{317}r_j^{2-2/1000}$. Applying
\eqref{hi:eq:trapezoid} with $g=f_j/(t_j-s_0)$, we find that the
$L^1(B_2)$ norm
of the rescaled second line is at most
\[
 C_{326}\left(\frac{r_j^3}{t_j-s_0}\fint_{B_8}F_j
                +\frac{r_j^{3+1/200}}{m_j}\right)\to0 .
\]
Consequently $D_{d_j}(r_j\,\cdot)/m_j\to1$ in $L^1(B_2)$.
The convergence holds in $L^2(B_1)$ as well. Indeed, the two
rescaled positive truncations from Lemma~\ref{hi:lem:dd-gap} have
bounded $L^1(B_2)$ norms and hence are uniformly bounded on $B_1$
by subharmonicity. Their difference converges to one in $L^1(B_1)$
by \eqref{hi:eq:dd-error}, and therefore in $L^2(B_1)$. By \eqref{hi:eq:dd-error}, the $L^2(B_1)$ error in replacing that
difference by $D_{d_j}(r_j\,\cdot)/m_j$ is
$O(r_j^{3+67/1000}/m_j)=o(1)$.
Thus $A_{D_{d_j}}(r_j)/m_j\to1$ and
$A_{D_{d_j}}(r_j/2)/m_j\to1$, contrary to \eqref{hi:eq:dd-small-mean}.
\end{proof}

\subsection{The cubic expansion in three or more normal directions}

We first give a bound valid also in rank two. Fix
$p=(x,s)\in\mathcal O_k$, $2\le k\le7$, and put
$U=U_p$, $P=P_p$, $W=U-P$, $K=K_p$ and $z=\Pi_{L_p^\perp}X$.
Then
\begin{equation}\label{hi:eq:ordinary-start}
 \sup_{B_r}|W|\le C_p r^3,\qquad
 K\cap B_r\subset\{|z|\le C_p r^{3/2}\}
 \quad\text{for all sufficiently small }r .
\end{equation}
Indeed, unless $W$ vanishes near zero, the frequency of $W$ is
at least three by \cite[Proposition 3.4]{FRS20}. Since
$W\Delta W=P\ind_K\ge0$, integration by parts gives
\[
 H_W(r)=r^{-6}\int_{\partial B_r}W^2,\qquad
 rH_W'(r)=2r^{-5}\int_{B_r}(|\nabla W|^2+W\Delta W)
             \ge 6H_W(r).
\]
Hence $H_W(r)=O(r^6)$. Subharmonicity of $W^2$ gives the first
bound in \eqref{hi:eq:ordinary-start} by the submean inequality,
and $P\ge c_p|z|^2$ gives the second.

Assume now $3\le k\le7$. We adapt the expansion of the
Newtonian potential in \cite[Section~2, proof of Theorem~1.5]{Hu26}
to determine a cubic in the mean, allowing an arbitrary trace
on $L_p$.
Suppose $|K\cap B_r|\le C_8r^{7+\delta}$ for $0<r<\rho$,
where $\delta>1$ and $\delta\ne2$. Write
$\Gamma(X)=(5\HH^6(\mathbb S^6))^{-1}|X|^{-5}$ for the fundamental
solution of $-\Delta$ and set
\[
 V(X)=\int_{K\cap B_\rho}\Gamma(X-\xi)\,d\xi,\qquad
 F=W-V .
\]
Here $\rho$ is smaller than the distance from $x$ to $\partial B_1$.
By \eqref{eq:obstacle}, $-\Delta W=\ind_K$ in $B_\rho$,
whereas $-\Delta V=\ind_{K\cap B_\rho}$ in $\R^7$.
Thus $F$ is harmonic in $B_\rho$. For $\xi\ne0$ let $J_\xi$
be the Taylor polynomial of $X\mapsto\Gamma(X-\xi)$ at zero
through degree three. The coefficients of
$J=\int_{K\cap B_\rho}J_\xi\,d\xi$ converge absolutely.
Indeed, the degree $j$ coefficients are bounded by
$C_9|\xi|^{-5-j}$ for $0\le j\le3$, and summation over dyadic
annuli gives
\[
 \int_{K\cap B_a}|\xi|^{-5-j}\,d\xi
 \le C_{10} a^{2+\delta-j}
 \quad\text{for }0<a\le\rho .
\]
Since $\int_{B_r}\Gamma(X-\xi)\,dX\le C_{11}r^2$ for
$|\xi|\le2r$, the contribution of $|\xi|\le2r$ to the mean of
$|V-J|$ is bounded by $C_{12}r^{2+\delta}$. For $|\xi|>2r$
and $X\in B_r$, Taylor's formula bounds the error by
$C_{13}r^4|\xi|^{-9}$. An annulus $b<|\xi|\le2b$ in this range contributes at most
$C_{13}r^4 b^{\delta-2}$, after increasing $C_{13}$ if necessary.
Since $\delta\ne2$, summation over dyadic annuli up to $\rho$
gives
\[
 \fint_{B_r}|V-J|\le C_{14}(r^{2+\delta}+r^4)
 \quad\text{for }0<r<\rho/4 .
\]
Let $J_F$ be the Taylor polynomial of $F$ through degree three.
Each homogeneous term of $J_F+J$ is harmonic, since $F$ and the
kernels defining $J_\xi$ are harmonic near zero. We have
\[
 \fint_{B_r}|W-J_F-J|\le C_{15}(r^{2+\delta}+r^4).
\]
By \eqref{hi:eq:ordinary-start} all terms below degree three vanish.
Two polynomials of degree at most three agreeing with $W$ up to
$o(r^3)$ in the mean must coincide, as is seen by rescaling their
lowest nonzero difference. Thus the polynomial is independent of
the choice of $\delta$ and $\rho$ whenever the volume bound holds.

In particular, \eqref{hi:eq:ordinary-start} gives
$|K\cap B_r|\le C_p r^{7+k/2}$, so we may take $\delta=3/2$.
Writing $Q=Q_{3,p}=J_F+J$, possibly zero, and $R=U-P-Q$, we have
\begin{equation}\label{hi:eq:high-cubic}
 \fint_{B_r}|R|\le C_p r^{7/2}
 \quad\text{for all sufficiently small }r .
\end{equation}
Suppose now that $Q|_{L_p}=0$. Fix $\kappa>0$ so that $P\ge 2\kappa|z|^2$. Since
$|Q(X)|\le C_1r^2|z|$ on $B_r$, we have
\begin{equation}\label{hi:eq:high-square}
 P(X)+Q(X)\ge\kappa|z|^2-C_2r^4
 \quad\text{for }X\in B_r .
\end{equation}

\begin{lemma}\label{hi:lem:high-fourth}
Let $p\in\mathcal O_k$ with $3\le k\le7$ and put
$R=U_p-P_p-Q_{3,p}$. If the harmonic cubic $Q_{3,p}$ in
\eqref{hi:eq:high-cubic} vanishes on $L_p$, then there are
$C_3,r_0>0$ such that
\begin{equation}\label{hi:eq:high-fourth}
 \sup_{B_r}|R|\le C_3r^4
 \quad\text{for }0<r<r_0.
\end{equation}
\end{lemma}
\begin{proof}
Since $\Delta R=-\ind_K$ and $R\le C_2r^4$ on $K\cap B_r$ by
\eqref{hi:eq:high-square}, the functions $R_-$ and $(R-C_2r^4)_+$
are subharmonic on $B_r$. The latter is the extension by zero
of a harmonic function on its positivity set. Hence
\begin{equation}\label{hi:eq:high-means}
 \sup_{B_{r/2}}|R|\le C_4\fint_{B_r}|R|+C_2r^4 .
\end{equation}
By \eqref{hi:eq:high-cubic} we get $\sup_{B_r}|R|=O(r^{7/2})$.
On $K\cap B_r$ we have $P+Q=-R$. Thus \eqref{hi:eq:high-square}
gives $|z|\le C_p r^{7/4}$ there. Since $k\ge3$,
\begin{equation}\label{hi:eq:high-density}
 |K\cap B_r|\le C_p r^{7+9/4}.
\end{equation}
The preceding potential estimate with $\delta=9/4$ gives
$\fint_{B_r}|W-Q|=O(r^4)$ with the same cubic by uniqueness.
Another application of \eqref{hi:eq:high-means} proves the lemma.
\end{proof}

\begin{lemma}\label{hi:lem:high-clearance}
Let $p=(x,s)\in\mathcal O_k$ with $3\le k\le7$ and suppose
$Q_{3,p}|_{L_p}=0$. For the family of solutions of \eqref{eq:obstacle}
in Theorem~\ref{thm:main} there exist $C_p,r_p>0$ such that
\[
 u^t>0\ \text{in }B_{r/2}(x)
 \quad\text{for }0<r<r_p,\quad t\in I,\quad t-s>C_p r^4 .
\]
\end{lemma}
\begin{proof}
By \eqref{hi:eq:high-square} and \eqref{hi:eq:high-fourth},
$|z|\le C_{16}|X|^2$ for all $X\in K$ near zero.
Choose $A>4(C_{16}+1)$, $B=6A$ and define
\[
 \psi(X)=1-A\frac{|X|^2}{|z|}+B|z|
 \quad\text{for }z\ne0.
\]
Since $\Delta |z|^{-1}=(3-k)|z|^{-3}$, we have
\[
 \Delta\psi
 =\frac{(k-1)B-10A}{|z|}
   +A(k-3)\frac{|X|^2}{|z|^3}\ge0
 \quad\text{for }z\ne0.
\]
For a fixed small $\rho>0$ with $B\rho<1$, the function
$\psi$ is negative on the part of $\overline B_\rho$ with
$0<|z|\le (A/2)|X|^2$. On $\partial B_\rho$ its positive part
is supported inside the compact subset
$\{|z|\ge (A/2)\rho^2\}\cap\partial B_\rho$ of $\{U>0\}$.
There $g=(u^t(x+\cdot)-U)/(t-s)$ is bounded from below by a
positive constant independent of $t>s$ by the compact-set
estimate in Section~\ref{sec:intro}. Choose $c_p>0$ so that $c_p\psi\le g$ on the outer
sphere where $z\ne0$.
For $0<\epsilon<\rho$, the function
$c_p(\psi-2\epsilon^5|X|^{-5})$ is subharmonic in the annulus
$\epsilon<|X|<\rho$ off $z=0$ and nonpositive on the inner sphere.
Its positive set lies in $\{U>0\}$, where $g$ is harmonic, and
stays away from $z=0$. Comparison there and passage to the limit
$\epsilon\downarrow0$ give $g\ge c_p\psi$. In particular
\[
 u^t(x+X)-U(X)\ge m,\qquad m=\tfrac12 c_p(t-s)
 \quad\text{for } X\in\partial B_r,\quad |z|\ge r/\sqrt{14}
\]
for every sufficiently small $r$.

We now use the harmonic polynomial in \cite[Lemma~9.1]{FRS20}.
For a unit vector $n\in L_p^\perp$ set
$\phi_r(X)=1/2+(7(n\cdot X)^2-|X|^2)/r^2$.
This harmonic polynomial has maximum $13/2$ on $\partial B_r$
and can be positive there only where $|z|>r/\sqrt{14}$.
By the preceding bound, monotonicity and \eqref{hi:eq:high-fourth},
\[
 P+Q+\tfrac{2m}{13}\phi_r-C_3r^4\le u^t(x+\cdot)
 \quad\text{on }\partial B_r .
\]
Since $\Delta u^t\le1$ and the left side has Laplacian one,
the left side minus $u^t(x+\cdot)$ is subharmonic in $B_r$.
The maximum principle gives the same inequality throughout $B_r$. On $B_{r/2}$, $\phi_r\ge1/4$.
Using \eqref{hi:eq:high-square}, we conclude that
$u^t(x+\cdot)\ge m/26-(C_2+C_3)r^4$ there, as required.
\end{proof}

\subsection{Projection onto the parameter axis}

\begin{proposition}\label{hi:prop:all-high}
We have
\[
 \LL^1\left(\pi_t\left(
   \{p\in\mathcal S:k_p\ge3\}
   \cup\{p\in\mathcal S:\dim T_p\le3\}\right)\right)=0 .
\]
On the subset of $\mathcal S$ with $\dim T_p=4$, the parameter
has a cubic modulus of continuity on countably many pieces of the
spatial projection.
\end{proposition}
\begin{proof}
By Proposition~\ref{hi:prop:directional-charts} and
Corollary~\ref{hi:cor:pair-time}, the pairs with $\dim T_p\le2$
have null parameter projection. If $\dim T_p=3$ or $4$,
use Proposition~\ref{hi:prop:cubic-anomalous}. Following the
partition in the proof of \cite[Proposition~6.17]{Hu26}, group the
localized pairs according to an upper bound for $C_p$ and a positive
lower bound for $r_p$ there, and then by cubes of diameter smaller
than this lower bound. Applying \eqref{hi:eq:cubic-time-anomalous}
at the earlier pair gives a cubic modulus. On the pieces with
$\dim T_p=3$, Proposition~\ref{hi:prop:directional-charts} provides
countably many three-dimensional graphs. Pulling the parameter back to
the domain of each graph preserves the cubic modulus, with a
constant depending on the Lipschitz constant of the graph.
The image of each such set is null by \cite[Theorem 2]{AC25}
with exponent three and the divergent integral $\int_0^1 dr/r$.

By Corollary~\ref{hi:cor:directional-anomalous},
$\dim T_p\le3$ for $p\in\mathcal A_k$ with $k\ge3$.
It remains to consider $p=(x,s)\in\mathcal O_k$ with $k\ge3$
and $\dim T_p\ge4$. Since $T_p\subset L_p$, necessarily $k=3$
and $T_p=L_p$ has dimension four. Where $Q_{3,p}|_{L_p}=0$,
Lemma~\ref{hi:lem:high-clearance} at radius $3|x'-x|$ gives a
fourth-power modulus on countably many pieces as above.
Apply Theorem~\ref{lem:slice} with $d=k=4$ in the coordinates
of Proposition~\ref{hi:prop:directional-charts}.

Suppose instead that $Q_{3,p}|_{L_p}\ne0$. Subdivide the pieces with
the cubic parameter modulus so that the constants and radii in
\eqref{hi:eq:high-cubic} are uniform. Fix $p=(x,s)$ on one such piece
and consider any sequence $p_j=(x_j,t_j)$ on the same piece with
$t_j\ge s$, $r_j=|x_j-x|\downarrow0$, $r_j>0$, and
$e_j=(x_j-x)/r_j\to v$. As $x_j-x\in K_p$, we have $v\in L_p$
by \eqref{hi:eq:ordinary-start}. We claim $Q_{3,p}(v)=0$.

Put $S_p=P_p+Q_{3,p}$ and define $S_{p_j}$ in the same way.
The polynomials
\[
 J_j(X)=r_j^{-3}\bigl(S_{p_j}(r_j X)-S_p(r_j(X+e_j))\bigr)
\]
are harmonic of degree at most three. For each fixed $A\ge1$,
the nonnegativity of $u^{t_j}-u^s$ and \eqref{hi:eq:high-cubic}
at both centres imply
\[
 \fint_{B_A}(J_j)_-\le C_{1651}(A)r_j^{1/2}
 \quad\text{for all large }j .
\]
Indeed the two remainders are evaluated on balls contained in
$B_{Ar_j}$ and $B_{(A+1)r_j}$ in the respective centred coordinates.
Since $P_p\ge0$, we have
$J_j(0)=-r_j^{-1}P_p(e_j)-Q_{3,p}(e_j)\le \sup_{\mathbb S^6}|Q_{3,p}|$.
By the mean-value property,
$\fint_{B_1}|J_j|=J_j(0)+2\fint_{B_1}(J_j)_-$ is bounded.
Equivalence of norms gives a subsequence converging coefficientwise
to a harmonic polynomial nonnegative on every $B_A$. It is constant
by Liouville's theorem. As $v\in L_p$ and both polynomials at the
later centre have zero gradient at zero, we obtain
\[
 0=\lim_{j\to\infty}\partial_v J_j(0)
   =-\lim_{j\to\infty}\partial_v Q_{3,p}(e_j)=-3Q_{3,p}(v).
\]
This proves the claim, also for equal parameters.

Choose a unit vector $a_p\in L_p$ with $Q_{3,p}(a_p)\ne0$.
Both $a_p$ and $-a_p$ are excluded as limiting directions.
Every such direction thus has distance strictly less than one
from the three-plane $L_p\cap a_p^\perp$. The graph argument
of Section~\ref{sec:intro}, ordering each pair of centres by its
parameters, gives countably many three-dimensional Lipschitz graphs.
The cubic modulus on these pieces and Theorem~\ref{lem:slice}
with $d=k=3$ give the remaining null image.
\end{proof}

\subsection{A second comparison at the two centres}\label{sec:anextra}

At a pair $p=(x,s_0)\in\mathcal S$ with $\dim T_p\in\{3,4\}$,
one can improve the cubic estimate by comparing the first
derivatives at the two centres as well as the values.
We keep $p$ fixed and let $p'=(x',t)$ vary in the localization
of Lemma~\ref{hi:lem:paired-contacts}, with $t>s_0$.
Write $U=U_p$ and $U'=U_{p'}$ for the two translated solutions
of \eqref{eq:obstacle}, with contact sets $K=K_p$ and $K'=K_{p'}$.
Set $T=T_p$, $d=x'-x$ and $r=|d|>0$. By
Proposition~\ref{hi:prop:pair-increment} and
\eqref{hi:eq:directional-distance} with $\varepsilon=1/1000$,
$|\Pi_{T^\perp}d|\le C_1r^{2-2/1000}$. Hence $\Pi_Td\ne0$
for small $r$, and we may put
\[
 l=|\Pi_Td|,\qquad e=\Pi_Td/l,\qquad a=d-le.
\]
Thus $|a|\le C_1r^{2-2/1000}$ and $l/r\to1$ as $r\downarrow0$.
Write $v=\partial_e U$, $v'=\partial_e U'$ and $X=y+Z$,
where $y\in T$ and $Z\in T^\perp$. Let $N$ be a positive integer
such that
\[
 h=l/N,\qquad r^{203/200}\le h\le 2r^{203/200}.
\]
Such an integer exists at every sufficiently small radius, since
$l/r^{203/200}\to\infty$. Set
\[
 W=W_{2,h}=h^{-2}\Delta_{h,e}^2v,\qquad
 J=v'-v-lW_{1,h},\qquad W_{1,h}=h^{-1}\Delta_{h,e}v .
\]

\begin{lemma}\label{lem:anextra:constant}
Fix $p=(x,s_0)\in\mathcal S$ with $\dim T_p\in\{3,4\}$.
Let $p'_j=(x'_j,t_j)$ belong to the same localized set as $p$,
with $t_j>s_0$ and $r_j=|x'_j-x|\downarrow0$. At each $j$ use
the direction $e_j$ and an admissible step $h_j$ defined above
to form $W_j=h_j^{-2}\Delta_{h_j,e_j}^2\partial_{e_j}U_p$.
If $b_j\ge r_j^{3+1/1000}$ and $r_j^3 A_{W_j}(4r_j)\le b_j$,
then a subsequence of $r_j^3W_j(r_j\,\cdot)/b_j$ converges
strongly in $L^2_{\rm loc}(\R^7)$ to a constant.
\end{lemma}
\begin{proof}
Keep the step $h$ fixed as the radius $R$ varies. For
$4r\le R\le r^{99/100}$, one has
$R^{1+3/100}\le h\le 2R^{1+1/100}$.
The proof of Lemma~\ref{hi:lem:tangential-differences} at radius
$2R$ therefore gives
\begin{equation}\label{eq:anextra:West}
 A_W(R)\le C_2R^{-1/1000},\qquad
 A_{E_{2,h}}(R)\le C_3 R^{39/1000},
\end{equation}
where $E_{2,h}$ is evaluated with $2R$ in place of $R$.
Indeed, $h/(2R)\to0$ uniformly in this range. In the induction
for the means one uses $h^{-1}\le R^{-1-3/100}$, so the gain
$1/10-(m+1)\gamma_0$ in the error is replaced by
$1/10-(m+1)3/100\ge1/100$ for $m\le2$. For the second bound,
\eqref{hi:eq:fd-error-mean} at radius $2R$ gives
\[
 A_{E_{2,h}}(R)\le C_3 h^{-2}R^{2-1/1000+1/10}\le C_3 R^{39/1000}.
\]

Suppose $A_W(R)\ge r^{1/1000}$. Along every sequence with
$r\downarrow0$, the functions $W(R\,\cdot)/A_W(R)$ admit a
subsequence converging strongly in $L^2_{\rm loc}(B_1)$ to a
harmonic function. In fact the normalized errors in
\eqref{eq:anextra:West} tend to zero. The two positive truncations
of the proof of Lemma~\ref{hi:lem:tangential-differences}
satisfy \eqref{hi:eq:fd-caccioppoli}, so their difference gives
strong local compactness and the limit belongs to $H^1_{\rm loc}$.
Since $h/R\to0$, the three rescaled contact sets lie in shrinking
neighbourhoods of $L_p$ by the quadratic expansion. Harmonicity
outside this plane and removability give the assertion.
Thus the argument of Lemma~\ref{hi:lem:pair-gap} gives
\[
 A_W(R/2)>2^{-1/2}A_W(R)
 \quad\Longrightarrow\quad A_W(R/4)>2^{-1/2}A_W(R/2)
\]
under the same lower bound on $A_W(R)$, for $r$ small enough.

Use the radii $R_i=2^i4r$ for integers $i\ge0$ up to the largest
index $k$ with $R_k\le r^{99/100}$. Write $M_i=A_W(R_i)$.
For $i+2\le k$, suppose
\[
 M_{i+1}\ge 2^{1/2}M_i,\qquad M_{i+1}\ge 16r^{1/1000}.
\]
The inclusion of the two balls gives
$M_{i+2}\ge 2^{-7/2}M_{i+1}\ge r^{1/1000}$. Thus the implication
at $R=R_{i+2}$ applies. Its contrapositive yields
$M_{i+2}\ge 2^{1/2}M_{i+1}$, including the case of equality in the
first hypothesis. Both hypotheses therefore propagate outwards,
so $M_k\ge 2^{(k-i-1)/2}M_{i+1}$. Since $2^k\ge r^{-1/100}/8$,
this would imply $M_k\ge c_i r^{-4/1000}$, whereas
\eqref{eq:anextra:West} gives $M_k\le C_2 R_k^{-1/1000}
\le C_2r^{-1/1000}$. For each fixed $i$ this is impossible for
small $r$. Starting with $M_0\le b_j/r_j^3$ and using
$r_j^{1/1000}\le b_j/r_j^3$, we obtain by induction, for each fixed
$i$ and all sufficiently large $j$,
\[
 A_{W_j}(2^i4r_j)\le 16\cdot 2^{i/2}b_j/r_j^3 .
\]
The same compactness argument, now with normalization $b_j/r_j^3$
on each fixed ball, gives an entire harmonic limit with quadratic
means of growth at most $C_4R^{1/2}$ for $R\ge4$. The interior
gradient estimate makes the limit constant.
\end{proof}

\begin{lemma}\label{lem:anextra:J}
For the fixed $p=(x,s_0)$ and every $p'=(x',t)$ in the same
localized set with $t>s_0$, let $J=v'-v-lW_{1,h}$ for any
admissible step $h=l/N$ as above. For all sufficiently small
$r=|x'-x|>0$ one has
\[
 A_J(r)<r^{2+1/1000}
 \quad\text{or}\quad
 A_J(r/2)\le 2^{-1/4}A_J(r).
\]
\end{lemma}
\begin{proof}
The function $J$ is harmonic off
$K\cup K'\cup(K-he)$. At points of this union in $B_r$ with
$|Z|\ge r^{11/10}$ one has
\begin{equation}\label{eq:anextra:Jcon}
 |v(X)|+|v'(X)|+|v(X+he)|\le C_5r^{49/20}.
\end{equation}
Indeed, put $X_0=X$ if $X\in K\cup K'$ and $X_0=X+he$ otherwise.
By \eqref{hi:eq:paired-contact-shifts}, in the direction $a_0$
selected at $X_0$ in Lemma~\ref{hi:lem:paired-contacts}, each of
$U,U'$ vanishes at $X_0+\tau a_0$ for some
$\tau\in\{0,r^{17/10}\}$.
The proof of Lemma~\ref{hi:lem:paired-contacts} applies the
slope estimate \eqref{hi:eq:prod-slope} to both $U$ and $U'$ at
$X_0$. The same argument applies throughout the region
$|\Pi_TY|\le 3r$, $|\Pi_{T^\perp}Y-Z|\le |Z|/8$,
since each test ball of radius $|Z|/8$ lies in the region
$|\Pi_TY|\le6r$, $|\Pi_{T^\perp}Y-Z|\le |Z|/3$ used in the proof.
For each $V\in\{U,U'\}$ choose $\tau$ with $V(X_0+\tau a_0)=0$.
For $D\in T$, $|D|\le h$, the segment from $X_0+\tau a_0$ to
$X_0+D+(\tau+r^{3/4}|D|)a_0$ stays in that region.
By \eqref{hi:eq:prod-slope} applied to $V$, $V$ is nonincreasing
along the segment and hence vanishes at its endpoint.
The Lipschitz gradient bound at this zero, followed by the
directional inequality at $X_0+D$, yields
\eqref{eq:anextra:Jcon} since $r^{3/4}h=O(r^{17/10})$.

On the full ball $B_{2r}$ both $v$ and $v'$ are
$O(r^{2-1/1000})$ by \eqref{hi:eq:fd-v} and
\eqref{hi:eq:paired-y-small}. As $l/h\le r^{-3/200}$, the function
\[
 E(X)=C_6\left(r^{12/5}
       +r^{2-16/1000}\frac{r^{11/10}}{|Z|}\right)
 \quad\text{for }Z\ne0
\]
therefore dominates $|J|$ on the three contact sets in $B_r$.
For $r^{103/100}\le\rho\le r$ we have
$A_E(\rho)\le C_7 r^{2+54/1000}$. Moreover,
$\rho^{-1}(K-he)\cap B_1$ lies in a shrinking neighbourhood of
$L_p$, uniformly for these $\rho$. Indeed, if $X\in (K-he)\cap B_\rho$,
then $U(X+he)=0$, and \eqref{hi:eq:fd-v} gives
\[
 0\le U(X)\le C_8 h r^{2-1/1000}=o(\rho^2).
\]
The last estimate follows from $h\le 2r^{203/200}$ and
$\rho\ge r^{103/100}$. Thus $P_p(X/\rho)=o(1)$ by the quadratic
expansion. The two other sets satisfy \eqref{hi:eq:pair-tubes}.
For $A_J(\rho)\ge r^{2+1/50}$ the truncations
$(\pm J-E)_+$ now yield the same compactness as in
Lemma~\ref{hi:lem:dd-gap}. The limiting harmonic function on
$B_1$ rules out failure of the implication
\[
 A_J(\rho/2)>2^{-1/4}A_J(\rho)
 \quad\Longrightarrow\quad
 A_J(\rho/4)>2^{-1/4}A_J(\rho/2)
\]
by the strict inequality for nonintegral degrees in
Lemma~\ref{hi:lem:pair-gap}.

If the conclusion failed, iteration to the last dyadic radius
$\rho=2^{-i}r\ge r^{103/100}$ would give
$A_J(\rho)\ge r^{2+17/2000}$ as in Lemma~\ref{hi:lem:dd-gap}.
At that radius $A_v(\rho)+A_{v'}(\rho)\le C_9r^{2+14/1000}$
by \eqref{hi:eq:pair-vanish}. Since $\rho<h$ for small $r$,
\eqref{hi:eq:fd-v} at scale $h$ gives
$lA_{W_{1,h}}(\rho)\le C_{10}r h^{1-1/1000}$.
The exponent $1+(203/200)(1-1/1000)$ exceeds $2+17/2000$,
which contradicts the lower bound and proves the lemma.
\end{proof}

\begin{proposition}\label{prop:anextra}
Fix a localized set $A\subset\mathcal S$ and
$p=(x,s_0)\in A$ with $\dim T_p\in\{3,4\}$.
There exist $C_p,r_p>0$ such that
\begin{equation}\label{eq:anextra:time}
 t-s_0\le C_p|x'-x|^{3+1/2000}
 \quad\text{for }0<|x'-x|<r_p,\quad t>s_0
\end{equation}
for every $p'=(x',t)\in A$.
\end{proposition}
\begin{proof}
We first show that $m=f_{p,t}(rn_p)\le C_{11}r^{3+1/1000}$,
where $n_p$ is the normal in Lemma~\ref{hi:lem:pair-carleson}.
Suppose to the contrary that $m/r^{3+1/1000}\to\infty$ on a
sequence with $r\downarrow0$. We suppress sequence indices and put
\[
 b=\max\{m,r^3 A_W(4r)\},\qquad f=f_{p,t}.
\]
Passing to a subsequence, Lemma~\ref{lem:anextra:constant} and the
argument for $F_j$ in Proposition~\ref{hi:prop:cubic-anomalous}
give constants $c\in\R$ and $a_0\in[0,1]$ with
\begin{equation}\label{eq:anextra:limits}
 \frac{r^3W(r\,\cdot)}b\to c\quad\text{in } L^2_{\rm loc},
 \qquad
 \frac{f(r\,\cdot)}b\to a_0\quad\text{in } H^1_{\rm loc},
 \qquad \max\{|c|,a_0\}=1 .
\end{equation}
Indeed, $a_0$ is the limit of $m/b$, and the convergence of the
quadratic means on $B_4$ identifies $|c|$.

By the identity for successive first differences,
\[
 v(X+le)-v(X)-lW_{1,h}(X)
   =h^2\sum_{i=0}^{N-2}(N-1-i)W(X+ihe)
 \quad\text{for }X\in B_r .
\]
The sum of the coefficients is $l(l-h)/2$, and
$l(l-h)/(2r^2)\to1/2$ since $l/r\to1$ and $h/r\to0$.
The $L^2(B_1)$
errors in replacing $r^3W(r\,\cdot+ihe)/b$ by $c$ are uniformly
bounded by the corresponding error on $B_2$, which tends to zero.
Also, by \eqref{hi:eq:gradient-fast} and integration along $a$,
\[
 A_{v(\cdot+d)-v(\cdot+le)}(r)
     \le C_{12}|a|r^{1-1/1000}\le C_{13}r^{3-3/1000}.
\]
In the identity $v'(X)=v(X+d)+\partial_e f(X+d)$,
the rescaled term $r\partial_e f(r\,\cdot+d)/b$ tends to zero
in $L^2(B_1)$ by the $H^1(B_2)$ convergence in
\eqref{eq:anextra:limits}, since $|d|=r$. Combining the estimates gives
\[
 \frac{rJ(r\,\cdot)}b\to \frac c2
 \quad\text{strongly in }L^2(B_1).
\]
If $c\ne0$, the ratio $A_J(r/2)/A_J(r)$ tends to one and
$A_J(r)/r^{2+1/1000}\to\infty$. Lemma~\ref{lem:anextra:J}
therefore implies $c=0$, and hence $a_0=1$.

We now estimate the integral of $v(X+se)$ over $0\le s\le l$
by the trapezoidal rule at step $h$. As in the proof of
Lemma~\ref{hi:lem:trapezoid}, by \eqref{hi:eq:gradient-fast} the
error in quadratic mean on $B_r$ is at most
$C_{14}hlr^{1-1/1000}=o(b)$, using Minkowski's inequality for
the integrals along the segments. By subtracting the chord through
the two endpoints, the error between this discrete integral and
$l(v(X)+v(X+le))/2$ is bounded by
\[
 lNh^2\sum_{i=0}^{N-2}|W(X+ihe)|\quad\text{for }X\in B_r .
\]
Its quadratic mean is $o(b)$ by \eqref{eq:anextra:limits} with
$c=0$ and $Nh=l$. Replacing $le$ by $d$ in the trapezoidal formula
adds at most $C_{15}(|a|^2+|a|lr^{1-1/1000})=o(b)$ in quadratic
mean. This follows by integrating the two gradient differences
along $le$ and $a$ as in Lemma~\ref{hi:lem:trapezoid}, again using
Minkowski's inequality. Consequently
\[
 \frac{D_d(r\,\cdot)}b\to1
 \quad\text{strongly in }L^2(B_1)
\]
by the identity for $D_d$ in the proof of
Proposition~\ref{hi:prop:cubic-anomalous} and \eqref{eq:anextra:limits}.
As $b/r^{3+1/1000}\to\infty$, this contradicts
Lemma~\ref{hi:lem:dd-gap} and proves the asserted bound on $m$.

Finally the cone comparison in the proof of
Corollary~\ref{hi:cor:pair-time}, with exponent $1/2000$, gives
$m\ge c_p(t-s_0)r^{1/2000}$. This proves \eqref{eq:anextra:time}.
\end{proof}

\begin{corollary}\label{cor:anextra}
Let $E\subset\mathcal S$ consist of pairs with $\dim T_p=4$.
Then
\[
 \dim_{\mathcal H}\pi_t E\le
 (3+1/2000)^{-1}\dim_{\mathcal H}\pi_x E.
\]
For almost every $t\in I$, the set $E_t=\{x:(x,t)\in E\}$
has Hausdorff dimension at most $1-1/2000$.
\end{corollary}
\begin{proof}
Partition as in Corollary~\ref{hi:cor:pair-time}, now using
Proposition~\ref{prop:anextra}. The first conclusion follows
by mapping covers of the spatial pieces under the parameter function.
For the second, each spatial piece has dimension at most four by
Proposition~\ref{hi:prop:directional-charts}. For every $\beta>0$
and integer $j\ge1$ cover it by balls of radii $r_i<2^{-j}$ with
$\sum_i r_i^{4+\beta}<2^{-j}$. For each ball meeting the piece,
the associated parameters lie in an interval $I_i$ of length
at most $C_{16}r_i^{3+1/2000}$. Hence
\[
 \int_I\sum_i r_i^{1-1/2000+\beta}\mathbf1_{I_i}(t)\,dt
 \le C_{16}2^{-j}.
\]
Summability in $j$ and the definition of Hausdorff measure give
the dimension estimate on letting $\beta\downarrow0$ through a
sequence and taking the countable union of the pieces.
\end{proof}

\section{Anomalous points of rank two}

\subsection{The contact measure at anomalous pairs of rank two}
\label{sec:transverse-moment}

Throughout this section the family $(u^t)_{t\in I}$ satisfies the
hypotheses of Theorem~\ref{thm:main}. Fix $p=(x,t_0)\in\mathcal A_2^*$.
The translate $U_p(X)=u^{t_0}(x+X)$ solves \eqref{eq:obstacle} in
$B_1-x$. Choose orthonormal coordinates $X=(Y,z)$ with
$Y=(y,\xi)\in T_p\times\R=L_p$ and $z\in L_p^\perp=\R^2$.
Here $\xi=X\cdot e_p$ is a spatial coordinate. Write
\[
 U=U_p,\qquad P=P_p,\qquad K=K_p,\qquad w=U-P .
\]
By the proof of Corollary~\ref{hi:cor:directional-anomalous},
every quadratic second blow-up is
\[
 q(X)=\nu(|z|^2-2\xi^2),\qquad
 \nu=\left(\frac{21}{4\HH^6(\mathbb S^6)}\right)^{1/2}.
\]
Indeed, the tangential block of its Hessian vanishes on $T_p$
and the trace fixes the coefficient of $\xi^2$. Since $2\nu$ is the largest eigenvalue of the nonzero trace-free
matrix $D^2q$, we have $\nu>0$. The normalization
$\int_{\mathbb S^6}q^2=1$ then determines $\nu$.

In the notation of (3.11) in \cite[Proposition 3.9(a), p.~202]{FRS20}, the eigenvalues of $\tfrac12 D^2q$ are $\nu$ in the
normal directions and $-\nu_j$ in the tangential directions.
The maximal eigenvalue argument of \cite[(2.13)]{FS19},
given in the proof of Corollary~\ref{hi:cor:directional-anomalous},
gives the one-sided estimate $-\nu_j\le\nu$.
Since $\sum_j\nu_j=2\nu$ and the four directions in $T_p$
have zero eigenvalue, the coefficient $\nu_j$ in the $\xi$ direction
is $2\nu$, giving the eigenvalue $-2\nu$ of $\tfrac12D^2q$.
For all sufficiently small $r>0$ set
\[
 w_r(X)=r^{-2}w(rX),\qquad
 a(r)=\|w_r\|_{L^2(\mathbb S^6)},\qquad
 \eta(r)=\log(1/a(r)),\qquad K_r=r^{-1}K .
\]
Since $\Delta P=1$, the rescaled remainder satisfies
$-\Delta w_r=\ind_{K_r}$ in $r^{-1}(B_1-x)$ and $w_r=-P$ on $K_r$.
For each homogeneous harmonic polynomial $Q$ of degree $j\ge2$ put
\[
 c_Q(r)=r^{-j}\int_{\mathbb S^6} w(r\theta)Q(\theta)\,dS_\theta .
\]

For the analogous contact measure in dimension six, see
\cite[Lemma~3.9]{Hu26}. Here we compute the trace of the Newtonian
potential on $L_p$ to identify the limiting measure in dimension seven.

\begin{proposition}\label{prop:transverse-moment}
At every $p\in\mathcal A_2^*$, with $\xi=X\cdot e_p$, we have
\begin{equation}\label{eq:transverse-rate}
 \lim_{r\downarrow0}\frac{\eta(r)}{\sqrt{\log(1/r)}}=2,\qquad
 \frac{\eta(r)}{a(r)}\ind_{K_r}\,dX
 \rightharpoonup 8\pi\nu \xi^2\,\HH^5\lfloor L_p
 \quad\text{as }r\downarrow0
\end{equation}
with weak convergence against compactly supported continuous
functions on $\R^7$. For every homogeneous harmonic polynomial
$Q$ of degree $j>2$ on $\R^7$ we have
\begin{equation}\label{eq:transverse-moment}
 \lim_{r\downarrow0} r^{j-2}\frac{\eta(r)}{a(r)}c_Q(r)
   =\frac{8\pi\nu}{j-2}\int_{B_1^5}\xi^2Q(Y,0)\,dY .
\end{equation}
\end{proposition}

\begin{proof}
Write $a=a(r)$ and $\eta=\eta(r)$, so $a\downarrow0$ and
$\eta\to\infty$ as $r\downarrow0$. We recall the compactness
argument for any $p\in\mathcal A_2$. Let $F_r=w_r/a(r)$ and
$H(b)=\int_{\mathbb S^6} w(b\theta)^2\,dS_\theta$.
For small $r$ and $rR$ we have
\[
 \int_{\mathbb S^6} F_r(R\theta)^2\,dS_\theta
 =\frac{H(rR)}{H(r)}
 \le
 \begin{cases}
 R^4&\text{if }0<R\le1,\\
 C_{1401} R^5&\text{if }R\ge1.
 \end{cases}
\]
Since $\Phi_p=2$, monotonicity bounds the frequency of $W_p$
between $2$ and $2+1/4$ at all sufficiently small radii.
Apply \cite[Lemma 3.6]{FRS20} with $\delta=1/2$ to the two radii
$r$ and $rR$, in increasing order. These bounds give local
$L^2$ bounds by radial integration. Since $F_r\Delta F_r\ge0$, testing this inequality against
the square of a cutoff gives local $H^1$ bounds by the integration
by parts in the proof of Lemma~\ref{hi:lem:pair-compactness}. Each weak subsequential limit is harmonic
off $L_p$ by the quadratic expansion, hence everywhere by the
zero capacity of $L_p$. Compactness of the trace on each sphere
passes the displayed bounds and the unit norm at $R=1$ to the
limit. The spherical expansion at zero and growth at infinity
then leave only degree two. When $\dim T_p=4$, every subsequential
limit is therefore the same normalized quadratic $q$ found above.
Thus for $p\in\mathcal A_2^*$ we have, as $r\downarrow0$,
\[
 w_r/a\to q\quad\text{in }L^2_{\rm loc}(\R^7)
 \text{ and weakly in }H^1_{\rm loc}(\R^7).
\]
Both parts $(w_r)_\pm$ are subharmonic since
$\Delta w_r=-\ind_{K_r}$ and $w_r=-P\le0$ on $K_r$.
For each fixed $R\ge1$, the submean inequality on interior balls
and the positive definiteness of the normal block of $P$ give
\begin{equation}\label{eq:transverse-tube}
 \sup_{B_{8R}} |w_r|\le C_1(R)a,\qquad
 K_r\cap B_{8R}\subset \{|z|\le C_2(R)\sqrt a\}.
\end{equation}
Choose a smooth nondecreasing function $\chi$ with values in $[0,1]$
equal to zero on $(-\infty,0]$ and one on $[1/4,\infty)$.
Put $\beta(z)=\chi(\log(1/|z|)/\eta)$ for $z\ne0$, with
$\beta(0)=1$. In the two normal variables,
\[
 \int_{\R^2}(\beta+|\Delta_z\beta|)\,dz\le C_3/\eta.
\]
Indeed $\beta\le C_4\log(1/|z|)/\eta$ in $B_1^2$, and
$\Delta_z\beta=\chi''(\log(1/|z|)/\eta)/(\eta^2 |z|^2)$
away from zero. By \eqref{eq:transverse-tube}, $\beta=1$
on $K_r\cap B_{4R}$ for small $r$. Test $-\Delta w_r=\ind_{K_r}$
with $\beta(z)$ times a smooth nonnegative cutoff supported
in $B_{6R}^5$ and equal to one on $B_{4R}^5$.
Integrating twice by parts gives
\begin{equation}\label{eq:transverse-volume}
 |K_r\cap B_{4R}|\le C_5(R)a/\eta .
\end{equation}

Let $\Gamma(X)=|X|^{-5}/(5\HH^6(\mathbb S^6))$ and define
\[
 V_r(X)=\int_{K_r\cap B_{4R}}\Gamma(X-X')\,dX',\qquad
 G_r=w_r-V_r .
\]
Since $-\Delta\Gamma=\delta_0$, we have $-\Delta V_r=\ind_{K_r}$
and $\Delta G_r=0$ in distributions in $B_{4R}$.
By \eqref{eq:transverse-volume} and local integrability of $\Gamma$,
$\|V_r\|_{L^1(B_{4R})}=o(a)$. Thus $G_r/a\to q$ in
$L^1(B_{4R})$ and, by harmonicity, uniformly on $\overline B_{3R}$.

For a Borel set $D\subset\R^5$, let $V_{r,D}$ be the same potential
with the integration restricted to $Y'\in D$, where $X'=(Y',z')$.
For any $\phi\in C_c^\infty(B_R^5)$ we claim
\begin{equation}\label{eq:transverse-trace}
 \int_{\R^5}\phi(Y)V_{r,D}(Y,0)\,dY
 =\frac{\eta}{4\pi}\int_{K_r\cap B_{4R}}\ind_D(Y')\phi(Y')\,dX'
   +o(a)
\end{equation}
uniformly in $D$. In fact, for $|Y'|\le4R$ and $0<|z'|<1$,
\[
 \int_{\R^5}\phi(Y)\Gamma(Y-Y',-z')\,dY
 =\frac{\phi(Y')}{2\pi}\log(1/|z'|)+O_{R,\phi}(1).
\]
To see this, replace $\phi(Y)$ by $\phi(Y')$ on $|Y-Y'|<1$.
The Lipschitz error is integrable uniformly, as is the integral
over $|Y-Y'|\ge1$. Radial integration on the unit ball gives the
coefficient $\HH^4(\mathbb S^4)/(5\HH^6(\mathbb S^6))=1/(2\pi)$.
By \eqref{eq:transverse-tube} and \eqref{eq:transverse-volume},
\[
 \int_{K_r\cap B_{4R}}
 \left|\log(1/|z'|)-\eta/2\right|\,dX'=o(a).
\]
Indeed for $|z'|\ge\sqrt a/\eta$ the integrand is
$O_R(1+\log\eta)$ on the set of integration. The integral over
$|z'|<\sqrt a/\eta$ is at most $C_6(R)a(1+\log\eta)/\eta^2$
by direct integration. This proves \eqref{eq:transverse-trace}.

Take any subsequential weak limit $\mu$ of
$(\eta/a)\ind_{K_r}\,dX$ on compact subsets, which exists by
\eqref{eq:transverse-volume}. It is supported on $L_p$ by
\eqref{eq:transverse-tube}. Put $A(Y)=-q(Y,0)=2\nu \xi^2$.
Since $w_r(Y,0)\ge0$, the trace identity with $D=\R^5$
and the uniform limit of $G_r/a$ give
\[
 \frac1{4\pi}\int_{L_p}\phi\,d\mu\ge
 \int_{\R^5}\phi A\,dY
 \quad\text{for }0\le\phi\in C_c^\infty(B_R^5).
\]
For the reverse bound, take an open ball $D\Subset B_R^5$.
On the closed support of the source of $V_{r,D}$, we have
$w_r=-P\le0$, $Y'\in\overline D$ and $|z'|\le C_2(R)\sqrt a$.
Consequently
\[
 0\le V_{r,D}\le V_r=w_r-G_r
 \le a\left(\sup_D A+o(1)\right)
 \quad\text{on this support}.
\]
The restricted potential $V_{r,D}$ is continuous on $\R^7$,
harmonic off the closed support of its source and tends to zero at
infinity. The maximum principle thus extends the upper bound for
$V_{r,D}$ to all of $\R^7$. For $0\le\phi\in C_c^\infty(D)$ we have $\ind_D\phi=\phi$,
so \eqref{eq:transverse-trace} and weak convergence give $(4\pi)^{-1}\int_{L_p}\phi\,d\mu\le
(\sup_D A)\int_D\phi\,dY$. A partition of unity on balls of
arbitrarily small diameter and continuity of $A$ yield the reverse
inequality for the original test functions. Since $R$ is arbitrary, every subsequential limit equals
$4\pi A\,\HH^5\lfloor L_p$. Together with the local mass bound
\eqref{eq:transverse-volume}, this proves the measure convergence
in \eqref{eq:transverse-rate}.

Green's identity gives
\[
 r c_Q'(r)=-r^{2-j}\int_{K_r\cap B_1}Q(X)\,dX
 \quad\text{for almost every small }r>0 .
\]
The limiting measure gives zero mass to $\partial B_1$.
Hence
\begin{equation}\label{eq:transverse-derivative}
 r c_Q'(r)=-r^{2-j}\frac{a}{\eta}
 \left(8\pi\nu\int_{B_1^5}\xi^2Q(Y,0)\,dY+o(1)\right).
\end{equation}
For $Q=q$, put $b(r)=c_q(r)$. Compactness of the trace in
$L^2(\mathbb S^6)$ gives $b(r)/a(r)\to1$. Since
$\int_{B_1^5}\xi^4\,dY=8\pi^2/315$ and
$\HH^6(\mathbb S^6)=16\pi^3/15$, we have
$16\pi\nu^2\int_{B_1^5}\xi^4\,dY=2$. By
\eqref{eq:transverse-derivative}, $rb'(r)=(2+o(1))a/\eta$.
Thus for $r=e^{-\tau}$,
\[
 \frac{d}{d\tau}\bigl(\log(1/b(e^{-\tau}))\bigr)^2=4+o(1)
 \quad\text{for almost every sufficiently large }\tau .
\]
Integration gives $\log^2(1/b(e^{-\tau}))=4\tau+o(\tau)$ as
$\tau\to\infty$. Since $b(r)/a(r)\to1$, we have
$\log(1/b(r))=\eta(r)+o(1)$, proving the first limit in
\eqref{eq:transverse-rate}.

Finally, for $j>2$, put $F_j(r)=r^{2-j}b(r)/\log(1/b(r))$.
The preceding estimates give $F_j(r)\to\infty$,
$F_j(r)\sim r^{2-j}a/\eta$ and
$r F_j'(r)=(2-j+o(1))F_j(r)$ as $r\downarrow0$.
Thus $c_Q'(r)/F_j'(r)$ tends to the right side of
\eqref{eq:transverse-moment}. Integration from $r$ to a small
fixed outer radius, using the fixed sign of $F_j'$ there,
gives \eqref{eq:transverse-moment}.
\end{proof}

\begin{corollary}\label{cor:transverse-four}
Let $p\in\mathcal A_2^*$ and use the coordinates of
Proposition~\ref{prop:transverse-moment}. For the transverse harmonic
polynomial $Q(X)=\xi^4-3\xi^2|z|^2+3|z|^4/8$ one has
\[
 c_Q(r)\sim
 4\pi\nu\left(\int_{B_1^5}\xi^6\,dY\right)
 \frac{a(r)}{r^2\eta(r)}
 \quad\text{as }r\downarrow0.
\]
In particular $r^{2-\delta}c_Q(r)\to+\infty$ for every $\delta>0$.
\end{corollary}
\begin{proof}
The two identities $\Delta_z|z|^2=4$ and $\Delta_z|z|^4=16|z|^2$
give $\Delta Q=0$. Apply \eqref{eq:transverse-moment} and
$\eta(r)\sim2\sqrt{\log(1/r)}$.
\end{proof}

\subsection{The distance to the kernel at rank two}

\begin{lemma}\label{lem:sharp-anomalous-tube}
Let $p=(x,s)$ be a singular pair of rank two and let
$U_p(X)=u^s(x+X)$, where $u^s$ solves \eqref{eq:obstacle}.
Use coordinates $X=(Y,z)\in L_p\times L_p^\perp$
and put $w_r(X)=r^{-2}U_p(rX)-P_p(X)$.
Suppose $0<a=a(r)\to0$ and $\sup_{B_4}|w_r|\le C_1 a$.
Then for all sufficiently small $r$,
\[
 r^{-1}K_p\cap B_1
 \subset\left\{|z|\le C_2\sqrt{\frac{a}{\log(1/a)}}\right\},
\]
where $C_2$ depends only on $C_1$ and the smaller positive eigenvalue
of $D^2P_p$.
\end{lemma}
\begin{proof}
Write $\eta=\log(1/a)$, $h=\sqrt{a/\eta}$ and $d=|z|$.
For $|Y_0|<1$ consider the cylinder
$|Y-Y_0|<1$, $h<d<1/4$. The function
\[
 B(Y,z)=-M a\left(
 \frac1\eta+\frac{\log(d/h)}{\log(1/(4h))}
 +|Y-Y_0|^2-\frac52(d^2-h^2)\right)
\]
is harmonic there. On $d=h$ one has
$w_r\ge-P_p\ge-h^2/2$ by nonnegativity of $U_p$.
On the other boundary faces the expression in parentheses is at
least $1-5/32$. Thus for $M$ large enough in terms of $C_1$ we have
$w_r\ge B$ on the boundary and hence throughout the cylinder,
since $\Delta w_r\le0$.

Take $(Y_0,z)\in r^{-1}K_p\cap B_1$. The inequality
$c d^2\le P_p(Y_0,z)=-w_r(Y_0,z)\le C_1a$ gives $d<1/4$
for small $r$. If $d>h$, the comparison at this point and
$\log(1/(4h))\ge\eta/3$ give
\[
 c d^2\le M h^2\bigl(1+3\log(d/h)\bigr).
\]
This bounds $d/h$ uniformly, as claimed.
\end{proof}

\subsection{The tangential quadratic form at frequency two}
\label{sec:all-anomalies}

We now take any $p\in\mathcal A_2$, retaining $w_r,a(r),\eta(r)$
and $K_r$ from Section~\ref{sec:transverse-moment}. Let
$X=(Y,z)\in L_p\times L_p^\perp$ and identify $L_p$ with $\R^5$.
Write $\mathcal M$ for the space of real symmetric $5\times5$
matrices and define
\[
 Q_M(Y,z)=\tfrac12(\tr M)|z|^2-Y^{\mathsf T}MY
 \quad\text{for }M\in\mathcal M .
\]
By the proof of Corollary~\ref{hi:cor:directional-anomalous},
each normalized second blow-up has the form $Q_M$ with $\tr M>0$.
We shall show that $M$ is positive semidefinite for every such
limit, so $Q_M(Y,0)\le0$ for all $Y\in L_p$.

\begin{proposition}\label{prop:all-anomalies}
Let $p\in\mathcal A_2$. For every sequence $r_i\downarrow0$
such that $w_{r_i}/a(r_i)\rightharpoonup Q_M$ weakly in
$H^1_{\rm loc}(\R^7)$, one has $M\ge0$ and
\begin{equation}\label{eq:all-anomalies-measure}
 \frac{\eta(r_i)}{a(r_i)}\ind_{K_{r_i}}\,dX
 \rightharpoonup 4\pi Y^{\mathsf T}MY\,\HH^5\lfloor L_p
 \quad\text{as }i\to\infty .
\end{equation}
The convergence in \eqref{eq:all-anomalies-measure} is against
compactly supported continuous functions on $\R^7$.
Independently of the sequence, we have
\begin{equation}\label{eq:all-anomalies-rate}
 \lim_{r\downarrow0}
 \frac{\log(1/a(r))}{\sqrt{\log(1/r)}}=2 .
\end{equation}
\end{proposition}

\begin{proof}
We first obtain \eqref{eq:all-anomalies-measure} with
$(Y^{\mathsf T}MY)_+$ in place of $Y^{\mathsf T}MY$. Along the
specified sequence the proof of \eqref{eq:transverse-tube} through
\eqref{eq:transverse-trace} applies with $q=Q_M$, by local strong
$L^2$ convergence along this sequence and the equation
$-\Delta w_r=\ind_{K_r}$. Since $w_r=-P\le0$ on $K_r$, both
$(w_r)_+$ and $(w_r)_-$ are subharmonic. The submean estimates
therefore use only the local $L^2$ bounds for $w_r/a(r)$,
which hold at every $p\in\mathcal A_2$.
For each subsequential limit, positivity of the measure and the
lower bound from $w_r(Y,0)\ge0$ give domination of the measure with density
$4\pi(Y^{\mathsf T}MY)_+$. More precisely one uses that bound
on the open set where $Y^{\mathsf T}MY>0$, and positivity on its
complement. On the source of $V_{r,D}$, the upper bound now reads
\[
 V_{r,D}\le a\left(\sup_{Y\in D}(Y^{\mathsf T}MY)_++o(1)\right).
\]
Applying the maximum principle to $V_{r,D}$ and then shrinking
the balls $D$ as in the proof of Proposition~\ref{prop:transverse-moment}
gives the matching upper bound. This proves the assertion
with the positive part.

Put $\tau=\log(1/r)$, so $r=e^{-\tau}$, and let $A(\tau)\in\mathcal M$
be the coefficient of the orthogonal projection of $w_r|_{\mathbb S^6}$
onto the space of restrictions of the $Q_N$. Thus
\[
 \begin{aligned}
 \langle A(\tau),N\rangle&=c_{Q_N}(r),\qquad
 C_1=\frac{2\HH^6(\mathbb S^6)}{63},\\
 \langle M,N\rangle&=\int_{\mathbb S^6}Q_MQ_N\,dS
 =C_1\left(\tr(MN)+\tfrac12\tr M\,\tr N\right).
 \end{aligned}
\]
The last identity follows by integrating the quadratic forms,
using the fourth moments of surface measure. Along any sequence
as in the statement, put $\tau_i=\log(1/r_i)$. Then
$A(\tau_i)/a(r_i)\to M$ by compactness of the trace map into
$L^2(\mathbb S^6)$. Since every sequence $r_i\downarrow0$ has a
subsequence with such a limit and every limiting matrix satisfies
$\tr M>0$, there exist constants $c_1,C_2>0$
with
\begin{equation}\label{eq:all-trace}
 c_1a(r)\le b(\tau):=\tr A(\tau)\le C_2a(r)
 \quad\text{for all sufficiently large }\tau .
\end{equation}

For $M\in\mathcal M$ define
\begin{equation}\label{eq:all-matrix}
 \mathcal F(M)=\frac{4\pi}{C_1}
 \int_{B_1^5}(Y^{\mathsf T}MY)_-
        \left(YY^{\mathsf T}-\frac{|Y|^2}{7}I_5\right)dY,
\end{equation}
where $I_5$ is the identity on $\R^5$. This map is continuous
and positively homogeneous of degree one. In the above inner product
we have
\[
 \begin{aligned}
 \langle\mathcal F(M),N\rangle
 &=4\pi\int_{B_1^5}(Y^{\mathsf T}MY)_-Y^{\mathsf T}NY\,dY,\\
 4\pi\int_{B_1^5}(Y^{\mathsf T}MY)Y^{\mathsf T}NY\,dY
 &=2\langle M,N\rangle .
 \end{aligned}
\]
For the first equality, the trace of the matrix in parentheses
in \eqref{eq:all-matrix} is $2|Y|^2/7$. For the second, the integral
of $Y_1^2Y_2^2$ on $B_1^5$ is $\HH^4(\mathbb S^4)/315$, and that
of $Y_1^4$ is three times as large.

Green's identity for $c_{Q_N}$, with $d/d\tau=-r\,d/dr$, gives
\[
 \langle A'(\tau),N\rangle=\int_{K_r\cap B_1}Q_N(X)\,dX.
\]
This identity holds at every small radius since the ball integral
depends continuously on the radius. Since the limiting measure gives
zero mass to $\partial B_1$, the preceding measure convergence with
positive part gives
\[
 \frac{\eta(r_i)}{a(r_i)}\langle A'(\tau_i),N\rangle
 \to -4\pi\int_{B_1^5}(Y^{\mathsf T}MY)_+Y^{\mathsf T}NY\,dY
 =-\langle2M+\mathcal F(M),N\rangle .
\]
Test on a fixed basis of $\mathcal M$. Since
$A(\tau_i)/a(r_i)\to M$ and $\mathcal F$ is continuous and positively
homogeneous, $\mathcal F(A(\tau_i))/a(r_i)\to\mathcal F(M)$.
Every sequence of radii tending to zero admits such a subsequence,
so we obtain
\begin{equation}\label{eq:all-dynamics}
 \eta(r) A'(\tau)=-2A(\tau)-\mathcal F(A(\tau))+o(a(r))
 \quad\text{as }\tau\to\infty .
\end{equation}
In view of \eqref{eq:all-trace}, $B(\tau)=A(\tau)/b(\tau)$ is bounded.
Taking the derivative of this quotient yields
\begin{equation}\label{eq:all-divided}
 \eta(r)B'(\tau)=-\mathcal F(B(\tau))
                +B(\tau)\tr\mathcal F(B(\tau))+o(1)
 \quad\text{as }\tau\to\infty .
\end{equation}

Let $\lambda(\tau)$ be the least eigenvalue of $B(\tau)$.
For any unit eigenvector $e$ belonging to this eigenvalue,
\begin{equation}\label{eq:all-order}
 \int_{B_1^5}(Y^{\mathsf T}BY)_-(e\cdot Y)^2\,dY
 \ge\frac15\int_{B_1^5}(Y^{\mathsf T}BY)_-|Y|^2\,dY .
\end{equation}
Indeed choose an orthonormal eigenbasis with $e$ first. On
$\{Y_1^2\ge Y_i^2\}$ the weight $(Y^{\mathsf T}BY)_-$ can only
decrease when $Y_1$ and $Y_i$ are interchanged. Pairing the two
points in the integral shows that the first coordinate has weighted
second moment at least as large as each of the other four.
Summation gives \eqref{eq:all-order}.

For each $\delta>0$, the last integral in \eqref{eq:all-order}
has a positive lower bound whenever $\lambda(\tau)\le-\delta$.
Indeed, the closure of the set of $B(\tau)$ with
$\lambda(\tau)\le-\delta$ is compact by boundedness of $B$.
For each matrix in the closure the quadratic form is strictly
negative on a nonempty open subset of $B_1^5$, so the continuous
integral has a positive minimum whenever the set is nonempty. Hence
$e^{\mathsf T}\mathcal F(B)e\ge c_2(\delta)>0$ by
\eqref{eq:all-matrix}, since $1/5>1/7$. We also have
$\tr\mathcal F(B)\ge0$. The least eigenvalue is locally Lipschitz.
At each differentiability point,
$\lambda'=e^{\mathsf T}B'e$, as follows by testing the Rayleigh
quotient on $e$ at both positive and negative increments. By
\eqref{eq:all-divided}, for all sufficiently large $\tau$,
\[
 \eta(e^{-\tau})\lambda'(\tau)\le-c_2(\delta)/2
 \quad\text{at almost every }\tau\text{ with }\lambda(\tau)\le-\delta .
\]
By \cite[Lemma 3.6]{FRS20} at frequency two, $\eta(e^{-\tau})\le C_3\tau$
for large $\tau$. If $\lambda(\tau_0)<-\delta$ for some sufficiently large $\tau_0$,
then $\lambda'\le-c_2(\delta)/(2C_3\tau)$ almost everywhere
as long as $\lambda\le-\delta$. Integration precludes a return
to $-\delta$ and forces $\lambda(\tau)\to-\infty$ as $\tau\to\infty$.
Since $B$ is bounded, we have $\liminf_{\tau\to\infty}\lambda(\tau)\ge0$.
Along the sequence in the statement,
$B(\tau_i)\to M/\tr M$ since $A(\tau_i)/a(r_i)\to M$ and
$\tr M>0$. Continuity of the least eigenvalue gives $M\ge0$,
so the positive part in the measure formula equals $Y^{\mathsf T}MY$.

Finally, all subsequential limits of $A(\tau)/a(r)$ are positive
semidefinite, and $\mathcal F$ vanishes on such matrices.
Continuity, positive homogeneity and the subsequential compactness
proved above give $\mathcal F(A(\tau))=o(a(r))$. Taking traces in
\eqref{eq:all-dynamics} gives
$\eta(r)b'(\tau)/b(\tau)=-2+o(1)$.
Since $\log(1/b(\tau))=\eta(r)+O(1)$ by \eqref{eq:all-trace},
the derivative of $\log^2(1/b(\tau))$ tends to four.
Integration proves \eqref{eq:all-anomalies-rate}.
\end{proof}

\subsection{Doubling the tangential variables at anomalous pairs}
\label{sec:doubled}

At a fixed $p=(x,s)\in\mathcal A_2^*$ use the notation of
Lemma~\ref{hi:lem:prod-contact}. Write $U=U_p$, $K=K_p$,
$T=T_p$, $N=T^\perp$,
$X=(y,Z)\in T\times N$, $z=\Pi_{L_p^\perp}X$ and
$G=\Pi_N\nabla U$. Use orthonormal coordinates $e_i$ on $T$,
$1\le i\le4$, and put $v_i=\partial_{e_i}U$.
In $T\times T\times N$ we write $\mathbb B_r$ for the
eleven-dimensional ball of radius $r$ and $[\cdot]_r$ for its
quadratic mean norm. For a function $V$ of $X$ and a linear map $B:T\to N$ put
\[
 \mathcal D V(y,y',Z)=V(y',Z)-V(y,Z),\quad
 C_B(y,y',Z)=B(y'-y)\cdot G(y,Z).
\]
If $V$ is harmonic off $K$, then $\mathcal D V$ is
harmonic off $\mathbb K=\{(y,y',Z):(y,Z)\in K
\text{ or }(y',Z)\in K\}$, for the ordinary Laplacian in eleven
variables.

\begin{proposition}\label{prop:double-first}
There exists a subset $\mathcal D_0\subset\mathcal A_2^*$ with
$\dim_{\mathcal H}\pi_x\mathcal D_0\le3$ and
$\LL^1(\pi_t\mathcal D_0)=0$ with the following property.
At each $p\in\mathcal A_2^*\setminus\mathcal D_0$ there are linear
maps $B_i:T\to N$ such that, for $\delta_0=1/20000$ and all
sufficiently small $r>0$,
\begin{equation}\label{eq:double-first}
 [\mathcal D v_i-C_{B_i}]_r\le C_p r^{2+\delta_0}
 \quad\text{for }1\le i\le4.
\end{equation}
Equivalently, with $A_i(y,Z)=(B_i^*Z,-B_i y)$ and
$V_i=(e_i+A_iX)\cdot\nabla U$, one has
$[\mathcal D V_i]_r\le C_p r^{2+\delta_0}$.
Each $V_i$ is harmonic off $K$ and vanishes on $K$.
\end{proposition}

\begin{proof}
Fix $i$ and set $D=\mathcal D v_i$. We minimize over all $B$,
writing
\[
 M(r)=\min_B [D-C_B]_r,\qquad
 B(r)=\operatorname*{argmin}_B [D-C_B]_r .
\]
Here and below $O$-constants may depend on $p$. For every fixed
$0<\epsilon<1/2$,
\begin{equation}\label{eq:double-coeff}
 [C_B]_r\ge c_{1401} r^{2+\epsilon}|B|,\quad
 [D]_r\le C_{1402} r^{2-\epsilon},\quad
 |B(r)|\le C_{1403} r^{-2\epsilon}.
\end{equation}
Indeed one can integrate first in $y'\in B_{r/2}^4$ for
$|(y,Z)|<r/2$, retaining just the variance of the linear term
in $y'$. Apply \eqref{hi:eq:directional-growth} to each column
of $B$. In particular $B\mapsto C_B$ is injective, so the minimizing
matrix is unique. The bound on $[D]_r$ follows from
\eqref{hi:eq:fast-gradient}, and $[C_{B(r)}]_r\le [D]_r$ by
orthogonal projection, giving the bound on $|B(r)|$.

We record two facts about this projection. First, along a
subsequence of any sequence $r\downarrow0$, the spaces of functions
$C_B(r\,\cdot)$ have bases converging in $L^2_{\rm loc}(\R^{11})$
to a basis of
\[
 \mathcal P=\{(y'-y)\cdot H Z:H:N\to T\text{ linear}\}.
\]
In fact the proof of Lemma~\ref{hi:lem:directional-basis} gives
a basis of the components of $G(r\,\cdot)$ converging, after
subsequence selection, to a basis of the linear forms on $N$.
Multiplication by $y'_j-y_j$ gives the assertion.
For fixed $R>1$ and any sequence of nonzero matrices $B$, normalize
the coefficients of $C_B(r\,\cdot)$ in these bases to have
Euclidean norm one. Along a further subsequence the coefficients
converge and the limiting combination is a nonzero homogeneous
quadratic. Its ratio of quadratic means on $\mathbb B_R$ and
$\mathbb B_1$ is $R^2$. Since the sequence was arbitrary,
$[C_B]_{Rr}/[C_B]_r\to R^2$ uniformly in $B\ne0$.

Second, if $r\downarrow0$, $m\ge r^{2+1/2000}$ and
$[D-C_{B(r)}]_r\le m$, the functions
\begin{equation}\label{eq:double-normalized}
 F_r=(D-C_{B(r)})(r\,\cdot)/m
\end{equation}
have a subsequence converging strongly in $L^2_{\rm loc}(\mathbb B_1)$
to a harmonic function. The same holds on larger fixed balls
if the normalized norms there are bounded. Here are details for
the contact sets and the error in the Laplacian. In the remainder
of this argument take $\epsilon=10^{-6}$. On $\mathbb K\cap\mathbb B_r$
where $|Z|\ge(2r)^{11/10}$, Lemma~\ref{hi:lem:prod-contact}
bounds $|D|$ by $Cr^{5/2}$. If $(y,Z)\in K$, then $G(y,Z)=0$. If $(y',Z)\in K$, the segment
constructed in the proof of Lemma~\ref{hi:lem:prod-contact} at radius $2r$ with
tangential displacement $y-y'$ ends at a zero within $Cr^{7/4}$
of $(y,Z)$.
In either case the Lipschitz bound for $\nabla U$ gives
$|G(y,Z)|\le Cr^{7/4}$. Thus on all of
$\mathbb K\cap\mathbb B_r$, away from $Z=0$,
\[
 |D-C_{B(r)}|\le E=C_{1404}\left(r^{5/2}
                 +r^{2-2\epsilon}\frac{r^{11/10}}{|Z|}\right),
 \qquad [E]_r=O(r^{2+1/10-2\epsilon}).
\]
The barrier is superharmonic there and off $Z=0$. Off $\mathbb K$,
\[
 \Delta(D-C_{B(r)})=2\sum_{j=1}^4
 B(r)e_j\cdot\nabla_N v_j(y,Z)=:f_r,\qquad
 [f_r]_r\le C_{1405} r^{1-3\epsilon}
\]
by the energy estimate for $v_j$ on $B_{2r}$. Hence the distributional
Laplacians of $(\pm(D-C_{B(r)})-E)_+$ are bounded below by
$-|f_r|$, by extension by zero as in
\eqref{hi:eq:fd-caccioppoli}. Testing with a cutoff times the
truncation gives a local $H^1$ bound after scaling and dividing by $m$,
since $r^2[f_r]_r/m=o(1)$. The normalized barrier tends to zero
in $L^2$. The strong local limit thus belongs to $H^1_{\rm loc}$
and is harmonic off $\{z=0\}$, by the quadratic expansion.
This plane has locally zero $2$-capacity also in $\R^{11}$.
The same estimates on every fixed dilation prove the asserted
compactness. On compact subsets off $\{z=0\}$ convergence is
locally uniform, since interior estimates for the harmonic $v_j$
give the same bound on $f_r$ there in supremum norm.

By the convergence of the bases, the limit $F$ in
\eqref{eq:double-normalized} is orthogonal to $\mathcal P$ on
$\mathbb B_1$. Indeed $[F_r]_1\le1$, so local strong convergence implies weak
$L^2$ convergence on $\mathbb B_1$ by density. The minimizing
property gives orthogonality to each rescaled basis element,
which converges strongly on $\mathbb B_1$.
Since the elements of $\mathcal P$ are harmonic homogeneous
quadratics this orthogonality holds on every concentric ball
in the domain of harmonicity, by the spherical expansion. Thus
for every fixed interior radius $a$,
\begin{equation}\label{eq:double-distance}
 M(ar)/m\to [F]_a .
\end{equation}
To see this, take the distance of $F_r$ from the rescaled
correction space on $\mathbb B_a$ and use convergence of its bases.

Put $\beta=2+1/10000$. For $b=\beta$ and $b=3/2$, at sufficiently
small $r$ with $M(r)\ge r^{2+1/2000}$ one has
\begin{equation}\label{eq:double-gap}
 M(r/2)>2^{-b}M(r)\quad\Longrightarrow\quad
 M(r/4)>2^{-b}M(r/2).
\end{equation}
Otherwise use $m=M(r)$ in \eqref{eq:double-normalized} and
\eqref{eq:double-distance}, and apply the proof of
Lemma~\ref{hi:lem:pair-gap} to $F$, whose norm on $\mathbb B_1$
is at most one. For $b=3/2$ the antecedent is impossible,
since iteration would contradict \eqref{eq:double-coeff}.
For $b=\beta$, either $M(r)=O(r^\beta)$ or the antecedent holds
at one sufficiently small dyadic radius with $M(r)\ge r^{2+1/2000}$.
Indeed if it never holds, iterating inward gives the first bound
on dyadic radii, using $M(r/2)\le 2^{11/2}M(r)$ below the threshold.
The same elementary nesting bound treats intermediate radii.

Consider the second case. At all subsequent dyadic radii we have
$M(r)\ge c_{1406} r^\beta$ and $M(2r)<2^\beta M(r)$ after the first step.
Along any sequence of these radii the functions in
\eqref{eq:double-normalized} with $m=M(r)$ have an entire
harmonic subsequential limit. In fact for fixed dyadic $R>1$,
\[
 [C_{B(Rr)-B(r)}]_r\le M(r)+R^{11/2}M(Rr),
\]
and the uniform convergence of $[C_B]_{Rr}/[C_B]_r$ to $R^2$
for $B\ne0$ gives
$[C_{B(Rr)-B(r)}]_{Rr}\le C(R)(M(r)+R^{11/2}M(Rr))$.
Now \eqref{eq:double-distance} gives $[F]_1=1$,
$[F]_R\le R^\beta$ for dyadic $R\ge1$, and
$[F]_{2^{-j}}\le 2^{-3j/2}$ for $j\ge0$. It follows that
$F$ is a homogeneous harmonic quadratic. It has the form
\begin{equation}\label{eq:double-cone}
 F(y,y',Z)=Q(y')-Q(y)
\end{equation}
for a nonzero quadratic form $Q$ on $T$. Indeed $F$ is
antisymmetric under interchange of $y,y'$ and its mixed
$y,y'$ derivatives vanish. For the first assertion the symmetric
part of the correction has norm at most
$C_{1420}r|B(r)|[\mathcal D G]_r=O(r^{3-3\epsilon})$,
using $[\mathcal D G]_r\le C_{1407} r^{2-\epsilon}$ by integration
of $\nabla_N v_j$ in $y$ and the energy estimate.
For the latter bound one can integrate over the product of three
balls of radius $r$ and apply Poincar\'e in $y$ for each $Z$.
For the derivative assertion use
$\partial_{y_j}\partial_{y'_k} C_{B(r)}
 =B(r)e_k\cdot\nabla_N v_j$, which tends to zero after scaling
and normalization. Orthogonality to $\mathcal P$ removes the
remaining terms involving $Z$.

We show that all limiting secants at these same scales lie in
$\{(y,0):Q(y)=0\}$. Work on countably many pieces on which
the localization in Lemma~\ref{hi:lem:paired-contacts} is common,
the estimates \eqref{hi:eq:directional-whitney} hold with
$\alpha=1-2\epsilon$, and the constants and radii in the bound
$m\le C_{1408} r^{3+1/1000}$ proved in Proposition~\ref{prop:anextra}
are uniform. For $(x,s)$ and $(x',t)$ in one piece, put $d_*=|x'-x|$.
For sufficiently small $d_*>0$, the solutions $u^s,u^t$ of
\eqref{eq:obstacle} satisfy
$|u^t-u^s|\le C_{1409} d_*^{3+1/1000}$ on
$B_{8d_*}(x)\cup B_{8d_*}(x')$. Apply Lemma~\ref{hi:lem:pair-carleson}
with $k=4$ at the earlier point and Harnack along the normal ray.
At equal parameters the difference vanishes. The energy estimate
bounds its gradient in quadratic mean on either ball of radius
$4d_*$ by $C_{1410} d_*^{2+1/1000}$.

Take any sequence $p'=(x',t)$ on this piece for which
$d=x'-x$, $|d|\le r$ and $d/r\to(w,0)$ along the sequence
in \eqref{eq:double-cone}. We may assume $w\ne0$, so $|d|$
and $r$ are comparable. Set $h=\Pi_T d$, $U'=U_{p'}$ and
\[
 J(X)=\partial_{e_i}U'(X)-v_i(X)-B(r)h\cdot G(X).
\]
Then
\begin{equation}\label{eq:double-J}
 J(r\,\cdot)/M(r)\to Q(y+w)-Q(y)
 \quad\text{in } L^2_{\rm loc}(B_2).
\end{equation}
In fact the parameter change contributes $O(r^{2+1/1000})$
in quadratic mean. Replacing $d$ by $h$ in the spatial translation
costs $O(r^{3-3\epsilon})$ by \eqref{hi:eq:directional-whitney}
and the energy bound for $v_i$. These estimates apply on any
fixed dilation, with constants now depending on $w$, by the same
Harnack and energy estimates. For the restriction of
\eqref{eq:double-normalized} to $y'=y+h/r$, write $R=D-C_{B(r)}$.
The identity
\[
 R(y,u,Z)-R(y+h,u,Z)=R(y,y+h,Z)
    + B(r)(u-y-h)\cdot(G(y+h,Z)-G(y,Z))
\]
holds with an auxiliary variable $u\in T$. Average over
$|u|<r$. The last term costs $O(r^{3-3\epsilon})$ in quadratic
mean by integration of $\nabla_N v_j$ along $h$.
After rescaling, averaging in $u$ over $B_1^4$ is bounded in
$L^2$ by Jensen's inequality. Since $h/r\to w$, local strong
convergence and continuity of translations in $L^2$ give the
difference $(Q(u)-Q(y))-(Q(u)-Q(y+w))$ in the limit before
averaging. This proves \eqref{eq:double-J}.

The limit in \eqref{eq:double-J} vanishes at the origin. To verify
this, we give the relevant bounds for the argument of
Lemma~\ref{lem:anextra:J}. On $B_r$ we have
$|J|\le C_{1411} r^{2-2\epsilon}$. Indeed the bound on
$\partial_{e_i} U'$ follows from \eqref{hi:eq:directional-whitney}
and \eqref{hi:eq:fast-gradient} at $p'$, localizing also the constants
in the latter estimate. On $(K\cup K_{p'})\cap B_r$ with
$|Z|\ge r^{11/10}$ we have $|J|\le C_{1412} r^{49/20}$ by
\eqref{hi:eq:paired-contact-bounds}, since the coefficient of $G$
in $J$ has norm at most $Cr^{1-2\epsilon}$. Here the scale $r$
can exceed $|d|$ and the ordering of the parameters can be reversed.
To verify the estimate in this setting, the increment estimate
above on a fixed dilation (depending on $w$), integration of
\eqref{hi:eq:fast-gradient} along $h$, and the bound
$|d-h|=O(r^{2-2\epsilon})$ give
$\|U'-U\|_{L^\infty(B_{32r})}\le C_{1413}r^{3-1/1000}$.
Starting from this bound, the proof of
Lemma~\ref{hi:lem:paired-contacts} uses the energy estimate for
the centred difference and compares the two translated functions
in both orders. It therefore gives \eqref{hi:eq:paired-contact-bounds}
with this $r$. Thus on the
contact union a superharmonic majorant for $|J|$ is
\[
 E=C_{1414}\left(r^{49/20}+r^{2-2\epsilon}
                   \frac{r^{11/10}}{|Z|}\right),\qquad
 A_E(\rho)\le C_{1415} r^{2+7/100-2\epsilon}
 \quad\text{for }r^{103/100}\le\rho\le r.
\]
Off the union $J$ is harmonic. Exactly as in
Lemma~\ref{hi:lem:dd-gap}, truncation and removability give
the implication of \eqref{hi:eq:pair-gap} with exponent $1/4$
for $J$ at every such $\rho$ with
$A_J(\rho)\ge r^{2+1/50}$. At the smallest dyadic scale
$\rho\in[r^{103/100},2r^{103/100})$,
\eqref{hi:eq:pair-vanish} applied to each derivative separately
gives $A_J(\rho)\le Cr^{2+3/200-2\epsilon}$.
If the affine limit had a nonzero constant term, choose a small
fixed dyadic $a>0$ so that its ratio of means from $a$ to $a/2$
exceeds $2^{-1/4}$. By \eqref{eq:double-J} this holds also for
$J$ from $ar$ to $ar/2$, with $A_J(ar)\ge c_{1416} r^\beta$.
Iteration gives $A_J(\rho)\ge c_{1417} r^{\beta+3/400}$ down to the
smallest scale, contradicting the upper bound there. This proves
$Q(w)=0$.

For clarity, the quadratic form may depend on the sequence of
scales. Fix $s_*>3$. At each point in the second case and every
sufficiently small dyadic $r$, the portion of the spatial piece
in $B_r(x)$ admits a finite cover by balls of radii $b_jr$ with
$0<b_j<1/16$ and $\sum_j(4b_j)^{s_*}<1/2$.
Otherwise pass to the preceding subsequence of failing radii.
The compact zero set of $Q$ in the closed unit ball of $T$
has zero $\HH^{s_*}$ measure. Its regular part lies in countably
many smooth hypersurfaces and its singular part lies in the
proper kernel of the associated matrix. A finite open cover
satisfying the strict bounds therefore exists and covers all
the normalized spatial sets eventually, by the secant assertion
and compactness. This is a contradiction. Partition by a common
lower bound for the radius of validity. Recentring each covering
ball meeting this subset on a point of it and rounding its doubled
radius up to a dyadic radius multiplies the radius by at most four.
Iteration gives zero $\HH^{s_*}$ measure on every such subset.
Letting $s_*\downarrow3$ and taking the finite union over $i$
gives $\dim_{\mathcal H}\pi_x\mathcal D_0\le3$ for the set
where the second case occurs for at least one $i$. Its parameter
image is null by Corollary~\ref{cor:anextra}.

In the first case, \eqref{eq:double-coeff} and
$[C_{B(r)-B(r/2)}]_{r/2}=O(r^\beta)$ show that along dyadic
radii $B(r)$ converges to $B_i$ with
$|B_i-B(r)|\le C_{1418} r^{\beta-2-\epsilon}$.
Since $[C_B]_r\le Cr^2|B|$, nesting yields
\eqref{eq:double-first}. Finally
\[
 \mathcal D V_i=\mathcal D v_i-C_{B_i}
      -B_i y'\cdot\mathcal D G+(B_i^*Z)\cdot\mathcal D\nabla_T U.
\]
The last two terms have norm $O(r^{3-\epsilon})$ as above.
In $\{U>0\}$ we have $\Delta U=1$, so
$\Delta V_i=(e_i+A_iX)\cdot\nabla\Delta U+2\tr(A_iD^2U)=0$
by skew symmetry of $A_i$. On $K$ we have $V_i=0$ since
$\nabla U=0$.
\end{proof}

\subsection{An improved estimate for the derivatives along rotations}
\label{sec:double-bootstrap}

Fix $p\in\mathcal A_2^*\setminus\mathcal D_0$ and retain the
notation of Proposition~\ref{prop:double-first}. We show that
the derivatives $V_i$ in that proposition have nearly cubic
growth close to $T$.

\begin{proposition}\label{prop:double-boot}
Let $p\in\mathcal A_2^*\setminus\mathcal D_0$ and let $V_i$,
$1\le i\le4$, be as in Proposition~\ref{prop:double-first}.
For every $0<\epsilon<1/2$ and all sufficiently small $r>0$,
\begin{align}
 [\mathcal D V_i]_r&\le C_{1501} r^{3-\epsilon},
       \label{eq:boot-mean}\\
 |V_i(y,Z)|&\le C_{1502}\bigl(|Z|^{2-\epsilon}
                              +r^{3-\epsilon}\bigr)
       \quad\text{for }|y|,|Z|\le r.
       \label{eq:boot-target}
\end{align}
The constants and upper bounds on $r$ may depend on $p$ and
$\epsilon$.
\end{proposition}

\begin{proof}
For $0\le d<1$ consider the assertion that, for every
$0<\epsilon<1/2$ and all sufficiently small $r$,
\begin{equation}\label{eq:boot-start}
 |V_i(y,Z)|\le C_{1503} L(\rho),\qquad
 L(\rho)=\rho^{2-\epsilon}+r^{2+d-\epsilon},
 \quad \rho=|Z|,\quad |y|,|Z|\le r,\quad 1\le i\le4.
\end{equation}
It holds for $d=0$ by \eqref{hi:eq:fast-gradient} and
$|\nabla U|\le C_{1504}r$. We will pass from $d$ to any
$d'$ with $d<d'<\min(1,d+1/3)$. All constants below may
depend on these exponents. Take $\epsilon>0$ sufficiently
small that
\begin{equation}\label{eq:boot-exponents}
 100\epsilon<\min\{1-d',\,1-3(d'-d)\},
 \qquad \sigma=r^{(3+d)/2-10\epsilon}.
\end{equation}
We may apply \eqref{eq:boot-start} on every fixed dilation of
the indicated cylinder by changing its constant.

\paragraph{Comparison on parallel sections.}
The definition of $V_i$ and $|\nabla U|\le C_{1505}\sqrt U$
give
\[
 |\nabla_T U(y,Z)|\le C_{1506}\bigl(L(\rho)+r\sqrt{U(y,Z)}\bigr)
 \quad\text{for }|y|,|Z|\le 16r.
\]
The bound by $\sqrt U$ follows from nonnegativity and the interior
$C^{1,1}$ estimate. For $S=\sup_{|y|\le16r}U(y,Z)$,
integration from $y=0$ gives
$S\le C_{1507}(\rho^2+rL(\rho)+r^2\sqrt S)$.
Absorbing the last term and integrating once more yields
\begin{equation}\label{eq:boot-transfer}
 |U(y,Z)-U(0,Z)|\le C_{1508}D(\rho),\qquad
 D(\rho)=rL(\rho)+r^2\rho+r^4.
\end{equation}

Fix $\sigma\le\rho=|Z_0|\le r$. Choose $a\in N$ and $b$ by
Lemma~\ref{hi:lem:directional-basis} with $\zeta=Z_0/\rho$.
In that lemma one has $b\ge c_{1501}\rho^{1+\epsilon}$ by
\eqref{hi:eq:directional-growth}. The proof of the basis assertion
is unchanged, since $\epsilon<1/20$.
For $|Z-Z_0|\le\rho/2$, the functions $D(|Z|),L(|Z|)$
are comparable to $D(\rho),L(\rho)$, respectively. Here
\[
 \rho\ge r^2,\qquad
 D(\rho)/\rho^2\le C_{1509}
   \left(r^{1-2\epsilon}+r^{19\epsilon}
                  +r^{(1-d)/2+10\epsilon}\right).
\]
In particular $D(\rho)^{1/2}=o(b)$ uniformly, since
$\rho^\epsilon\ge r^{2\epsilon}$. Taking difference quotients
in direction $a$ at step $D(\rho)^{1/2}$ in
\eqref{eq:boot-transfer} and using the $C^{1,1}$ bound transfers
the directional estimates at $y=0$ to every $|y|\le 12r$.
More precisely, for $|Z-Z_0|\le\rho/3$ we have
\begin{equation}\label{eq:boot-sections}
 U(y,Z)=P_p(z)+o(\rho^2),\quad
 (\partial_aU(y,Z))_+=o(b),\quad
 \partial_aU(y,Z)\le-b\quad\text{if } |z|\ge\eta\rho
\end{equation}
for any fixed $\eta>0$, uniformly as $r\downarrow0$.
Indeed at $y=0$ these follow from the quadratic expansion,
the submean inequality applied to $(\partial_aU)_+$, and
interior harmonic estimates away from $L_p$, as in the proof of
\eqref{hi:eq:prod-transfer-strict}. The latter estimates give
$-3b/2$ before transfer.

Put
\[
 S_0=r^{-3\epsilon}L(\rho)/\rho,\qquad
 q=r^{-3\epsilon}\bigl(rL(\rho)/\rho+r^2\bigr).
\]
Then $q=o(\rho)$, $D(\rho)=o(qb)$ and
$L(\rho)=o(S_0 b)$ by the preceding bounds and $\rho\ge r^2$.
For $|y|\le 2r$ we claim
\begin{equation}\label{eq:boot-slope}
 |V_i(y,Z_0)|\le -S_0\partial_a U(y,Z_0).
\end{equation}
In fact $H=\partial_a U\pm V_i/S_0$ is harmonic off $K$,
zero on $K$, and satisfies the last two estimates in
\eqref{eq:boot-sections} with $-b/2$ in place of $-b$.
For $Y=(y,Z_0)$ compare
\[
 H(X)+\frac{kb}{\rho^2}
            \left(U(X)-\frac{|X-Y|^2}{14}\right)
 \quad\text{in } B_{\rho/8}(Y)\cap\{U>0\}.
\]
It is harmonic there and nonpositive on the contact boundary.
On the spherical portion where $|z|\ge\eta\rho$ it is
nonpositive for $k>0$ sufficiently small, by
$U\le C_{1510}\rho^2$. On the rest use
$U\le (\eta^2/2+o(1))\rho^2$ and $H\le o(b)$.
Choose $\eta^2/2<1/(28\cdot8^2)$ and then reduce $r$.
The maximum principle evaluated at $Y$ gives \eqref{eq:boot-slope}.

If $|y|,|y'|\le r$ and $U(y,Z_0)=0$, then
\begin{equation}\label{eq:boot-shift}
 U(y',Z_0+qa)=0.
\end{equation}
Indeed on $B_{\rho/8}(Y)$ set
$U_1(X)=U(X)$ and $U_2(X)=U(X+(y'-y)+qa)$.
By \eqref{eq:boot-transfer} the tangential change costs
$O(D(\rho))=o(qb)$. Integration of \eqref{eq:boot-sections}
along the normal segment gives $U_2-U_1\le o(qb)$ throughout
the ball and $U_2-U_1\le-qb/2$ on $|z|\ge\eta\rho$,
using $\eta/2$ for the segment. Also
$U_2=P_p(z)+o(\rho^2)$ there and throughout the ball.
The comparison function
\[
 U_2-U_1+\frac{kqb}{\rho^2}
       \left(U_2-\frac{|X-Y|^2}{14}\right)
\]
has nonnegative Laplacian where $U_2>0$ and is nonpositive on
$\{U_2=0\}$. The same two spherical bounds as before give
nonpositivity there for a fixed small $k>0$, a fixed small
$\eta>0$ and all sufficiently small $r$. Evaluation at $Y$
proves \eqref{eq:boot-shift}.

\paragraph{The error on the lifted contact sets.}
The $C^{1,1}$ estimate at the zero in \eqref{eq:boot-shift}
bounds $|\nabla U(y',Z_0)|$ by $C_{1511}q$. Thus
\eqref{eq:boot-slope} and interchange of $y,y'$ give
$|\mathcal D V_i|\le C_{1512}qS_0$ on
$\mathbb K\cap\mathbb B_r$ for $|Z|\ge\sigma$.
Since $L(\rho)\le r^{-2\epsilon}(\rho^2+r^{2+d})$ there,
\[
 qS_0\le C_{1513}r^{-10\epsilon}
  \left(r\rho^2+r^{3+d}+\frac{r^{5+2d}}{\rho^2}
                         +r^2\rho+\frac{r^{4+d}}\rho\right).
\]
Here $r^{5+2d}\le r^{2+d}\sigma^2$ and
$r^{4+d}\le r^{2+d}\sigma$. For $0<\rho<\sigma$ use
\eqref{eq:boot-start} directly. A superharmonic majorant on
the entire contact union away from $Z=0$ is therefore
\begin{equation}\label{eq:boot-E}
 E_r=C_{1514}r^{-10\epsilon}
       \left(r^3+r^{2+d}\frac{\sigma}{|Z|}\right),
 \quad
 [E_r]_r\le C_{1515}r^{\gamma},\;
 \gamma=\min\{3,(5+3d)/2\}-20\epsilon>2+d'.
\end{equation}
We used $\dim N=3$ both for superharmonicity and for the
quadratic mean of $|Z|^{-1}$.

\paragraph{Improvement of the quadratic mean.}
Write $M(r)=[\mathcal D V_i]_r$. We claim
\begin{equation}\label{eq:boot-gain}
 M(r)\le C_{1516}r^{2+d'} .
\end{equation}
If $d'\le\delta_0$ this follows from Proposition~\ref{prop:double-first}.
Otherwise put $b=2+d'$ and $b_0=2+\delta_0/2$.
For either $a=b$ or $a=b_0$, whenever $M(r)\ge r^b$
at a sufficiently small radius, we have
\[
 M(r/2)>2^{-a}M(r)\quad\Longrightarrow\quad
 M(r/4)>2^{-a}M(r/2).
\]
Indeed $(\pm\mathcal D V_i-E_r)_+$ are subharmonic with the
energy estimate \eqref{hi:eq:fd-caccioppoli} in eleven dimensions.
After division by $M(r)$ the error in \eqref{eq:boot-E} tends
to zero. Local strong compactness, removability of $\{z=0\}$
and the proof of Lemma~\ref{hi:lem:pair-gap} yield the implication
for these nonintegral exponents. The antecedent for $b_0$
would propagate indefinitely, contradicting
$M(r)=O(r^{2+\delta_0})$. If the antecedent holds for $b$,
iterate to smaller dyadic scales $r_j$.
Along a subsequence the normalized functions
$(\mathcal D V_i)(r_j\,\cdot)/M(r_j)$ converge locally in
$L^2(\R^{11})$ to an entire harmonic function $F$.
In fact $M(2^l r_j)\le 2^{lb}M(r_j)$ for each fixed $l\ge0$
and large $j$, and \eqref{eq:boot-E} on those fixed dilations
is negligible after normalization. We obtain
\[
 [F]_1=1,\qquad [F]_{2^l}\le 2^{lb},\qquad
 [F]_{2^{-l}}\le 2^{-lb_0}\quad\text{for }l\ge0.
\]
The bounds at small and large radii exclude all homogeneous terms
in the harmonic expansion of $F$ except those of degree in $[b_0,b]$.
Since $2<b_0<b<3$, this contradicts $[F]_1=1$ and rules out
$M(r/2)>2^{-b}M(r)$ whenever $M(r)\ge r^b$ at small radii.
Iteration, using $M(r/2)\le2^{11/2}M(r)$ below the threshold,
proves \eqref{eq:boot-gain}.

\paragraph{Return to the original variables.}
The submean estimate on the two truncations, with \eqref{eq:boot-gain}
on a fixed dilation of $\mathbb B_r$, implies
\[
 |V_i(y,Z)-V_i(0,Z)|\le C_{1517}\left(
 r^{2+d'}+ r^{-10\epsilon}\left(r^3+
                      r^{2+d}\frac{\sigma}{|Z|}\right)\right)
 \quad\text{for }|y|,|Z|\le 2r,\ Z\ne0.
\]
At $y=0$ the gradient estimate \eqref{hi:eq:fast-gradient} and
the definition of $V_i$ give
$|V_i(0,Z)|\le C_{1518}|Z|^{2-\epsilon}$.
Put $\tau=r^{1+d'/2}$. By \eqref{eq:boot-exponents},
\[
 r^{-10\epsilon}r^{2+d}\sigma/\tau
  = r^{2+d'+(1-3(d'-d))/2-20\epsilon}\le r^{2+d'} .
\]
This proves the new pointwise bound for $|Z|\ge\tau$.
Since $V_i$ is harmonic off $K$ and vanishes continuously on
$K$, $|V_i|$ is subharmonic by extension by zero. For $|Z|<\tau$
and $|y|\le r$ apply the submean inequality on the
seven-dimensional ball of radius $\tau$ about $(y,Z)$. The average of $|Z|^{-1}$ is at most
$C_{1519}/\tau$, while the average of $|Z|^{2-\epsilon}$
is at most $C_{1520}\tau^{2-\epsilon}$. Consequently
$|V_i(y,Z)|\le C_{1521}r^{2+d'-2\epsilon}$ there.
Since $\epsilon$ may be arbitrarily small, this proves
\eqref{eq:boot-start} with $d'$ for every positive loss.
A finite number of steps reaches every $d'<1$.
Taking $d'$ sufficiently close to one in \eqref{eq:boot-start}
and \eqref{eq:boot-gain} proves both conclusions.
\end{proof}

\subsection{The parameter at anomalous points of rank two}

The control in \eqref{eq:boot-target} has a direct consequence for
the positive phase. At distance $r$ from the centre in a direction
of $T$, one can use a cone with vertex at the second centre down
to radii of order $r^{2-\epsilon}$.

\begin{proposition}\label{prop:almostfour}
For each $0<\epsilon<1/4$, the set
$\mathcal A_2^*\setminus\mathcal D_0$ is a countable union of
pieces on each of which
\begin{equation}\label{eq:boot-time}
 |t-s|\le C_{1522}|x'-x|^{4-4\epsilon}
 \quad\text{for all pairs }(x,s),(x',t)\text{ on the piece}.
\end{equation}
\end{proposition}
\begin{proof}
By Proposition~\ref{hi:prop:directional-charts} and its proof,
we may work on pieces with \eqref{hi:eq:directional-whitney}
for $\alpha=1-\epsilon/2$ and uniform interior $C^{1,1}$ bounds.
Fix the earlier pair $p=(x,s)$ and use the same splitting
$T\oplus N$ as in Proposition~\ref{prop:double-boot}.
For a later pair $p'=(x',t)$ on the piece put $d=x'-x$, $r=|d|$
and $\rho=r^{2-\epsilon}$. Then
$|\Pi_N d|\le C_{1523}r^{2-\epsilon/2}=o(\rho)$.

Let $\Omega_\chi=\{\theta\in\mathbb S^6:
|\Pi_{L_p^\perp}\theta|>\chi\}$ for $0<\chi<1$.
These are smooth connected domains. Their first Dirichlet eigenvalues
tend to zero as $\chi\downarrow0$. Indeed the function increasing
linearly in $\log|\Pi_{L_p^\perp}\theta|$ from zero at $\chi$ to
one at $\sqrt\chi$, extended by one above $\sqrt\chi$, has energy
$O(1/\ell(\chi))$ by integration in the two normal directions.
Its squared norm tends to the area of the sphere.
Choose $\chi$ so that the first eigenvalue is $\beta(\beta+5)$
with $0<\beta<\epsilon$. Let $\psi>0$ solve
$-\Delta_{\mathbb S^6}\psi=\beta(\beta+5)\psi$ in $\Omega_\chi$,
with $\psi=0$ on $\partial\Omega_\chi$ and $\max\psi=1$.

There exists $R_p>0$ such that, for all sufficiently small $r$,
\begin{equation}\label{eq:boot-cone}
 U_p(d+b\theta)>0
 \quad\text{for }\rho/4\le b\le R_p,\quad
               \theta\in\overline{\Omega_\chi}.
\end{equation}
In fact write $d+b\theta=y+Z$ in $T\oplus N$ and
$z=\Pi_{L_p^\perp}Z$. Then $|z|\ge\chi b/2$ and $|Z|\le2b$
for small $r$. If $b\ge2r$, the assertion follows from the
quadratic expansion at $p$, since $|d+b\theta|\le3b/2$ and
$P_p(d+b\theta)\ge c_1 b^2$. For $\rho/4\le b\le2r$,
\eqref{eq:boot-target} with loss $\epsilon$ and the integration
leading to \eqref{eq:boot-transfer} give
\[
 |U_p(y,Z)-U_p(0,Z)|\le
 C_{1524}\big(r b^{2-\epsilon}+r^{4-\epsilon}+r^2b\big).
\]
After division by $b^2$ the right side tends uniformly to zero,
since $r\rho^{-\epsilon}\to0$, $r^{4-\epsilon}/\rho^2=r^\epsilon$
and $r^2/\rho=r^\epsilon$. The quadratic expansion at $(0,Z)$
now proves \eqref{eq:boot-cone}.

On the outer spherical section in \eqref{eq:boot-cone}, the increment
$u^t-u^s$ at $x+d+R_p\theta$ is bounded below by $c_2(t-s)$.
Indeed the undisplaced section is a compact subset of the earlier
positive phase, and a fixed compact neighbourhood contains all the
displaced sections for small $r$. Use the comparison of
Section~\ref{sec:intro}. The function
\[
 c_2(t-s)R_p^{-\beta}
       \big(b^\beta\psi(\theta)-(\rho/4)^\beta\big)
\]
is harmonic in the truncated cone and nonpositive on its lateral
and inner boundaries. It lies below the increment on the outer
boundary. By \eqref{eq:boot-cone} and $u^t\ge u^s$, both $u^s$
and $u^t$ are positive in the truncated cone with vertex $x'$.
Thus \eqref{eq:obstacle} gives $\Delta(u^t-u^s)=0$ there, so the maximum principle extends the comparison
throughout the cone.
Choose $\theta_0$ with $\psi(\theta_0)=1$. At $b=\rho$ we obtain
\[
 c_2R_p^{-\beta}(1-4^{-\beta})(t-s)\rho^\beta
 \le u^t(x'+\rho\theta_0)\le C_{1525}\rho^2 ,
\]
where the last bound follows from quadratic growth at $x'$.
As $(2-\epsilon)(2-\beta)>4-4\epsilon$, this gives the desired
estimate from the earlier point. Restrict its constant from above
and its radius of validity from below on countably many pieces
and then subdivide by cubes of smaller diameter. This yields
\eqref{eq:boot-time}.
\end{proof}

\subsection{The regular free boundary away from the four-dimensional plane}
\label{sec:transverse-charts}

Fix $p\in\mathcal A_2^*\setminus\mathcal D_0$. We use $X=(y,\xi,z)$,
$Y=(y,\xi)$ and $Z=(\xi,z)$, so that $y\in T$, $Y\in L_p$ and
$z\in L_p^\perp$. In this subsection $\xi$ denotes the spatial coordinate
in $L_p\cap T^\perp$. We use $a(R)$ and $\eta(R)$ from
Section~\ref{sec:transverse-moment}. The useful length in the two
$z$ variables is $Rh(R)$, where
\[
 h(R)=\sqrt{a(R)/\eta(R)}.
\]
Indeed the next proof gives regularity on a fixed fraction of
this length. A smaller power scale suffices below.

\begin{lemma}\label{lem:transverse-charts}
Fix $p\in\mathcal A_2^*\setminus\mathcal D_0$, write $U=U_p$,
$K=K_p$ and take $V_i$ as in Proposition~\ref{prop:double-first}.
Let $0<\kappa<1/10$, $d=r^{1+2\kappa}$, and suppose that
\[
 X_0=(y_0,Z_0)\in\partial K,\qquad
 |y_0|\le 10r,\qquad r^{1+\kappa}\le |Z_0|\le 10r .
\]
For sufficiently small $r$ the free boundary near $X_0$ is a
smooth graph in a unit direction $n\in L_p^\perp$. More precisely,
in the cylinder $X_0+W+tn$ with $W\perp n$, $|W|,|t|<10d$,
the positive phase is $t>g(W)$, where $g(0)=0$,
$|\nabla g|\le1/10$. For each fixed integer $j\ge1$ and
$0<\epsilon<1/2$,
\begin{equation}\label{eq:transverse-charts}
 \begin{aligned}
 |D^j g|&\le C_{j}d^{1-j},\\
 |D^j U|&\le C_j d^{2-j},\qquad
 |D^j V_i|\le C_{j,\epsilon} r^{2-\epsilon} d^{-j}
 \quad\text{in } B_{4d}(X_0)\cap\overline{\{U>0\}} .
 \end{aligned}
\end{equation}
Derivatives on the free boundary are taken from the positive phase.
The constants and the range of $r$ may depend on the fixed pair.
\end{lemma}

\begin{proof}
Put $R=4|Z_0|$, $a=a(R)$, $\eta=\eta(R)$, $h=h(R)$ and write
$Z_0/R=(\xi_*,z_*)$, $Y_*=(0,\xi_*)$. By
\eqref{eq:transverse-rate} we have $h/R^b\to\infty$ for every $b>0$.
Consider the two rescalings
\[
 U_R(X)=R^{-2}U(RX),\qquad
 \widetilde U_R(X)=R^{-2}U((y_0,0)+RX).
\]
Both $U_R$ and $\widetilde U_R$ solve \eqref{eq:obstacle} in
$B_8$ for small $r$, since translation and quadratic rescaling
preserve the equation. Throughout the proof $o(1)$ refers to
$r\downarrow0$ and is uniform in the indicated centres. By \eqref{hi:eq:fast-gradient}
and the $C^{1,1}$ bound, on $B_8$ we have
\[
 |\widetilde U_R-U_R|\le C_{1810} r^{3-1/20}/R^2,\qquad
 |\nabla(\widetilde U_R-U_R)|\le C_{1810} r^{(3-1/20)/2}/R .
\]
The second estimate follows by taking difference quotients at the
square root of the first bound. Both right sides tend to zero
faster than any fixed positive power of $h$, since
$R\ge4r^{1+\kappa}$. By \eqref{eq:transverse-tube},
$|U_R-P_p|+|\widetilde U_R-P_p|\le C_{1810}a$ on $B_8$.
The proof of Lemma~\ref{lem:sharp-anomalous-tube} therefore gives
\begin{equation}\label{eq:chart-thickness}
 \big(\{U_R=0\}\cup\{\widetilde U_R=0\}\big)\cap B_2
       \subset\{|z|\le C_{1810}h\}.
\end{equation}
Here one dilates by two, using the same $a$. The barrier proof
requires only nonnegativity, superharmonicity after subtraction
of $P_p$, and the indicated uniform bound, so it applies also
at the translated centre. In particular $|z_*|\le C_{1810}h$, and
$|\xi_*|\to1/4$.

\paragraph{A section with contact of positive area.}
We claim that for a fixed $\gamma\in(0,1)$ and some $Y_1$,
\begin{equation}\label{eq:chart-area}
 |Y_1-Y_*|<h^\gamma,\qquad
 \LL^2\big(\{z:|z|\le C_{1810}h,\ U_R(Y_1,z)=0\}\big)\ge c h^2 .
\end{equation}
Use the decomposition $U_R-P_p=G_R+V_R$ from the proof of
Proposition~\ref{prop:transverse-moment}, with source restricted
to $\{U_R=0\}\cap B_4$. There $G_R/a\to q$ locally uniformly
in $B_3$, where $q(Y,0)=-2\nu \xi^2$. Since $U_R(Y_*,0)\ge0$,
we have $V_R(Y_*,0)\ge c_0a$ for some $c_0>0$.

The contribution to this potential from outside $B_2$ is $O(h^2)$
by \eqref{eq:transverse-volume}. Inside $B_2$, the portion
$|Y-Y_*|<h$ also costs $O(h^2)$, by \eqref{eq:chart-thickness}
and integration of $C_{1810}|X-(Y_*,0)|^{-5}$ on a ball of radius $C_{1811}h$.
On $|Y-Y_*|\ge h^\gamma$ the bound on the sectional areas in
\eqref{eq:chart-thickness} gives a contribution at most
\[
 C_{1810} h^2\int_{h^\gamma}^3\frac{dt}{t}
       \le C_{1811} h^2+C_{1811}\gamma a ,
\]
since $\log(1/h)=(\eta+\log\eta)/2$. Fix $\gamma$ so small that
$C_{1811}\gamma<c_0/4$. For small $r$ the intermediate annulus therefore
contributes at least $c_0a/2$. Its contribution is bounded by
$C_{1810}\log(1/h)$ times the supremum of the sectional areas there.
As $a/\log(1/h)\ge c h^2$, this proves \eqref{eq:chart-area}.

\paragraph{A planar limit.}
The local weak $H^1$ bounds for $(U_R-P_p)/a$ give
$\|\nabla_Y U_R\|_{L^2(B_3)}\le C_{1810}a$. Applying the submean inequality to the squares of the $Y$ derivatives
of $U_R$ and using the bound for $\nabla(\widetilde U_R-U_R)$ on
$B_8$, we obtain
\[
 \sup_{B_2}|\nabla_Y U_R|+\sup_{B_2}|\nabla_Y\widetilde U_R|
       \le C_{1810}a .
\]
Consequently, for every $z$ in the set in \eqref{eq:chart-area},
\[
 0\le\widetilde U_R(Y_*,z)\le C_{1810}a h^\gamma+o(h^2)=o(h^2).
\]
At the free boundary point $X_0$ rescale once more, writing
\[
 F_r(X)=\frac{U(X_0+RhX)}{(Rh)^2}
       =h^{-2}\widetilde U_R\big((Y_*,z_*)+hX\big).
\]
On each fixed ball, $F_r$ solves \eqref{eq:obstacle} for all
sufficiently small $r$. Since $X_0\in\partial K$, we have
$F_r(0)=0$ and $\nabla F_r(0)=0$. Together with the uniform
Hessian bound these give local $C^1$ convergence on a subsequence
of any sequence $r\downarrow0$. The limit $F$ is nonnegative and has globally Lipschitz gradient.
Since $\Delta F=1$ in $\{F>0\}$ and $D^2F=0$ almost everywhere
on $\{F=0\}$, we have $\Delta F=\ind_{\{F>0\}}$ in $\R^7$. Moreover $F$ depends only on $z$, since on each fixed ball
$|\nabla_Y F_r|\le C_{1810}a/h\to0$ by the bound on
$\nabla_Y\widetilde U_R$.
The origin is a free boundary point of $F$. Indeed
$\sup_{B_b} F_r\ge b^2/14$ at each fixed $b>0$ for small $r$,
by comparison of $F_r(X)-|X-X'|^2/14$ on the positive phase
in $B_b(X')$ and passage from positive points $X'$ to zero.
By \eqref{eq:chart-area} the zero set of $F$ in the $z$ plane
has area bounded below on a fixed compact disk. To see this,
the sets of $(z-z_*)/h$ from that estimate have area at least
$c$, lie in the disk, and are contained eventually in every
positive sublevel set of $F$ there. Let the sublevel decrease
to zero.

For convexity of global solutions of \eqref{eq:obstacle}, see
Caffarelli's theorem \cite[Corollary~8, p.~24]{CafSNS98}.
Here we give a direct proof for the planar limit $F$. In the plane,
for fixed $v\in\R^2$ the second difference
$F(z+v)+F(z-v)-2F(z)$ is bounded by the global Hessian bound.
It is nonnegative on $\{F=0\}$. In $\{F>0\}$ its Laplacian
is $\ind_{\{F(z+v)>0\}}+\ind_{\{F(z-v)>0\}}-2\le0$
almost everywhere, so the second difference is superharmonic.
Take a compact set $J\subset\{F=0\}$ of positive finite area.
The function
\[
 C_{1810}+\int_J\log|z-w|\,dw
\]
is continuous, nonnegative for sufficiently large $C_{1810}$, harmonic
off $J$, and tends to infinity at infinity. Adding any positive
multiple of this function to the second difference and applying
the minimum principle on large disks proves nonnegativity of the
second difference on letting the multiple tend to zero. Thus $F$
is convex. Its planar contact set is convex with positive area,
so it contains a disk.

\paragraph{Uniform regularity on the rescaled balls.}
To transfer directional monotonicity from $F$ to $F_r$, we use
the cone argument and the quadratic barrier in
\cite[Lemma~9, p.~25, and proof of Lemma~11, p.~30]{CafSNS98}.
Choose a disk in the planar contact set with centre $-b n_0$,
where $b>0$ and $n_0$ is a unit vector in the $z$ plane.
Since $F$ is independent of $Y$, for some $l>0$,
$X-b e$ belongs to the contact set whenever $|X|<2l$ and
the unit vector $e$ lies in a fixed open cone about $n_0$.
Convexity gives $b\partial_e F(X)\ge F(X)$ in this ball.
For $|X'|<l$, compare
\[
 -\partial_e F_r(X)+\frac1{2b}
       \left(F_r(X)-\frac{|X-X'|^2}{14}\right)
 \quad\text{in } B_l(X')\cap\{F_r>0\}.
\]
This function is harmonic there and nonpositive on the contact set.
It is nonpositive on the sphere for large indices by the strict
margin $l^2/(28b)$ in the limiting inequality. Hence
$\partial_e F_r\ge F_r/(2b)$ on $B_l$ for every such $e$.
In particular, near zero the positive phases are epigraphs in
direction $n_0$ with a common Lipschitz bound on a fixed cylinder.
Indeed the backward cone from zero lies in the contact set, and
the forward open cone lies in the positive phase by taking
positive points tending to zero. The same cone condition holds
at each nearby boundary point.

For completeness, the regularity bounds for these graphs can
be obtained from boundary Harnack estimates. The denominator
$\partial_{n_0} F_r$ is positive harmonic in the epigraph,
vanishes on the graph, and is bounded below at a fixed interior
point on the positive $n_0$ axis by convergence to $F$ and
the preceding directional inequality. Each transverse derivative
$\partial_e F_r$ with $e\perp n_0$ is bounded in absolute value
by a fixed multiple of this denominator, by the cone condition
on derivatives. In particular, writing $u_*=\partial_{n_0}F_r$
and $v_*=\partial_e F_r$, the functions $C_{1652}u_*\pm v_*$ are
positive harmonic for a fixed sufficiently large $C_{1652}$ and vanish
continuously on the graph. To obtain a uniform H\"older estimate for $v_*/u_*$,
let $m$ and $M$ be its infimum and supremum in a cylinder
above the graph. If $m<M$, the functions $v_*-m u_*$ and
$M u_*-v_*$ are positive harmonic there and vanish on the graph.
At the interior normalization point at least one of their ratios
to $u_*$ is at least $(M-m)/2$. By the boundary Harnack inequality
in Lipschitz domains \cite[Theorem~1.1]{DS20}, that ratio is at
least $c(M-m)$ in the cylinder of half the size, with $c>0$
independent of the centre and scale. Thus the oscillation decreases
by a factor of at most $1-c$. Iteration at boundary points and
interior harmonic estimates give a uniform $C^\alpha$ bound for
$v_*/u_*$ on a smaller cylinder, for some $\alpha>0$.
By implicit differentiation, the derivative in direction $e$
of the graph of $\{F_r=c\}$ for small $c>0$ equals $-v_*/u_*$
on that level surface. As $c\downarrow0$, strict monotonicity
in the positive phase gives uniform convergence of the level graphs
on compact subdisks to the free boundary graph. The continuous
extension of $v_*/u_*$ gives uniform convergence of the derivatives
there, so the derivative of the free boundary graph is the boundary
value of $-v_*/u_*$. The graphs thus have uniformly
bounded $C^{1,\alpha}$ norms. Now apply
\cite[Theorem 1.1]{DS15} to the same harmonic functions $u_*,v_*$.
At order $j\ge1$, rotate the tangent plane to the horizontal
and shrink the scale by a fixed factor depending on the
$C^{j,\alpha}$ bound for the graph, so its rescaled norm is at
most one. Harnack chains in the common Lipschitz charts transfer
the lower bound for $u_*$ to the interior normalization point at
this scale. The quotient estimate gives $C^{j,\alpha}$ bounds for
the graph derivatives and hence a $C^{j+1,\alpha}$ bound for the
graph on a smaller cylinder. Iteration gives every fixed order.
Boundary Schauder estimates for $\Delta F_r=1$ give the
corresponding bounds for $F_r$ up to the graph from above.

The graphs converge in $C^1$ on smaller disks to the boundary
of the cylindrical limit. In fact any graph limit separates
the zero and positive phases of $F$ by local convergence and
nondegeneracy in balls in the epigraph. Thus the normal at zero
tends to a unit vector in the $z$ plane. Reorient the graphs in
that direction and decrease the cylinder to make the Lipschitz
bound at most $1/10$. Since $d/(Rh)\to0$, the required cylinder
is eventually contained in this smaller one after rescaling.
The estimates for $g$ and $U$ follow by scaling, using also
vanishing of $\nabla U$ at $X_0$ for the first derivative.
For $V_i$, use harmonicity in the positive phase, zero boundary
values, and $\sup_{B_{10d}(X_0)}|V_i|\le C_\epsilon r^{2-\epsilon}$
from \eqref{hi:eq:fast-gradient} and the definition of $V_i$.
Boundary and interior estimates at scale $d$ give
\eqref{eq:transverse-charts}. The argument applies to a subsequence
of every sequence of centres with $r\downarrow0$. A sequence
violating existence of the graphs or any one of the asserted
uniform bounds is consequently impossible.
\end{proof}

\subsection{Comparison on a sector}
\label{sec:wedge}

The following estimate allows the point at which the increment
is evaluated to vary independently of the tangential displacement.

\begin{proposition}\label{prop:wedge-end}
Fix $p=(x,s)\in\mathcal A_2^*\setminus\mathcal D_0$ and take
$V_i$ from Proposition~\ref{prop:double-first}. Let $t>s$ vary
in a fixed compact subinterval of $I$ containing $s$, and put
$g=f_{p,t}/(t-s)$ with $f_{p,t}$ as in \eqref{hi:eq:pair-functions}.
Write $X=(y,Z)$, $\rho=|Z|$ and $z=\Pi_{L_p^\perp}X$.
Let $0<\epsilon<1/1000$, $c=1/250$ and $\kappa_0=3/100$.
For each $1\le i\le4$ and all sufficiently small $r>0$, take
$y,h\in T_p$ and $Z\in T_p^\perp$ with $|y|,|h|,|Z|\le r$
and $Z\ne0$. Then
\begin{equation}\label{eq:wedge-end}
 \begin{split}
 |V_i(y,Z)-V_i(0,Z)|\le C_{1701}\bigl(&r^3g(h,Z)+r^{3+c}
             +r^{5-\epsilon}/\rho\\
             &+r^2\rho^{(1-\epsilon)/(1+\kappa_0)}\bigr).
 \end{split}
\end{equation}
The constants and upper radius may depend on $p,\epsilon$,
uniformly for $t>s$ in the fixed localization.
\end{proposition}

\begin{proof}
By ordering and \eqref{eq:obstacle}, $g\ge0$ and $\Delta g=0$
in $B_{r_0}\cap\{U_p>0\}$. We use the following consequences of the proof of
Proposition~\ref{prop:double-boot}. For every sufficiently small
$\lambda>0$ and any radius $a$ small enough, one has
\begin{align}
 |V_i(y,Z)|&\le C_{1702} a^{-\lambda}(\rho^2+a^3),
                       \label{eq:wedge-V}\\
 |V_i(y,Z)-V_i(y',Z)|&\le C_{1703}a^{3-\lambda}
                       \label{eq:wedge-D}
\end{align}
for $|y|,|y'|,|Z|\le 4a$. In the first bound use
\eqref{eq:boot-target} with a smaller loss and split at
$\rho=a^{3/2}$. For the second, when $\rho\ge a^{3/2}$
use the pointwise estimate in the last paragraph of that proof
with $d,d'$ close enough to one, and otherwise use
\eqref{eq:wedge-V}. We also need the following contact estimates
for $a^{2-\lambda}\le\rho\le 4a$:
\begin{align}
 |V_i(y,Z)|&\le C_{1704}a^{-\lambda}
         (\rho+a^3/\rho)|\nabla U(y,Z)|,\label{eq:wedge-slope}\\
 U(y',Z)=0&\quad\Longrightarrow\quad
 |\nabla U(y,Z)|\le C_{1705}a^{2-\lambda}.
                                      \label{eq:wedge-shift}
\end{align}
Here again $|y|,|y'|\le4a$. To see this apply
\eqref{eq:boot-slope} and \eqref{eq:boot-shift} at scale $4a$,
taking $1-d$ and the loss in that proof smaller than
$\lambda/100$, so its cutoff $\sigma$ is below $a^{2-\lambda}$.
The shift there costs at most
$C_{1706}a^{-\lambda/2}(a\rho+a^4/\rho+a^2)$.
This proves \eqref{eq:wedge-shift} by the gradient Lipschitz bound.
Only the initial assertion \eqref{eq:boot-start} at this $d$ is
used in deriving the two contact estimates.

\paragraph{Tangential cancellation at a regular boundary point.}
In what follows take $\lambda=\epsilon/100$.
Suppose $|y_*|\le 3a$, $2a^{1+1/25}\le|Z_*|\le 3a$, and
$(y_*,Z_*)\in\partial K$. On the positive side of the boundary
the function $V_i(y,Z_*)$, for $|y|\le 3a$, agrees up to
$C_{1707}a^{3+1/10}$ with a polynomial of degree at most two in
$y$, the same polynomial for all such $y$ in the closure of the
positive phase. We give the details because the contact set
need not be invariant under translations in $y$.

Take $k=1/25$ and $b=a^{1+2k}$. By
Lemma~\ref{lem:transverse-charts}, in the charts at this scale,
uniformly up to the boundary from the positive side, we have
\[
 |D^jV_i|\le C_{1708}a^{2-\lambda}b^{-j}\quad\text{for }j=1,2,
 \qquad |D^3U|\le C_{1709}/b.
\]
We will use the same bounds along a graph within distance
$o(b)$ of $Z_*$ in the normal variables, where the factor two
in the lower cutoff ensures the chart lemma still applies.
Write $\nu$ for the unit normal into the positive phase and
$n\in L_p^\perp$ for the unit vector along the projection of
$\nu(y_*,Z_*)$ onto $L_p^\perp$. Thus $\nu(y_*,Z_*)\cdot n\ge1/2$.
On the boundary $D^2 U=\nu\otimes\nu$ on the positive side,
since the gradient is zero there and $\Delta U=1$.
The identity defining $V_j$ implies
\[
 |\nabla v_j|\le C_{1710}a^{1-2k-\lambda},\qquad
 |D^2v_j|\le C_{1711}a^{-4k-\lambda}.
\]
Indeed differentiating $(A_j X)\cdot\nabla U$ once costs
$O(a)$ and twice costs $O(1+a/b)$. In particular
$|\Pi_T\nu|\le C_{1712}a^{1-2k-\lambda}$.

Locally write the boundary in the slice $Z=Z_*+fn$ as
$f=f(y)$, $f(y_*)=0$, with the positive side above the graph.
While $\nu\cdot n\ge1/4$ we have
$|\nabla f|\le C_{1713}a^{1-2k-\lambda}$.
Differentiation of $D^2 U$ on this graph in direction $e_j$
costs at most $|D^2 v_j|+|\partial_j f|\,|D^3 U|$.
Applying the derivative of $\nu\otimes\nu$ to $\nu$ therefore
bounds the tangential variation of $\nu$ by
$C_{1714}a^{-4k-\lambda}$ per unit length.
The graph continues along every segment from $y_*$ to
$|y|\le3a$, with
\begin{equation}\label{eq:wedge-graph}
 |f(y)|\le C_{1715}a^{2-2k-\lambda},\qquad
 |\nu(y)-\nu(y_*)|\le C_{1716}a^{1-4k-\lambda}.
\end{equation}
In fact the first bound is $o(b)$ and the second is $o(1)$,
so at any putative last point the chart and transversality
continue the graph. For uniqueness let $n_c$ be the graph direction
in a chart at a continued point. The slope bound gives
$|n_c-\nu|\le1/10$, hence $n_c\cdot n\ge 1/4-1/10$.
Along a line in direction $n$ the vertical coordinate relative to
$n_c$ minus the graph height therefore increases at rate at least
$1/4-2/10>0$ within the chart. Any two continued heights over the
same $y$ differ by $o(b)$ and would both lie in this chart. Thus
the continuations agree. The same monotonicity shows that $Z_*$
is on or above the graph whenever $(y,Z_*)$ belongs to the closure of
the positive phase.

Put $l_j(y)=\partial_n V_j(y,Z_*+f(y)n)$, from the positive
side. Then
\begin{equation}\label{eq:wedge-normal}
 |l_j(y)-l_j(y_*)|\le C_{1717}a^{3/2-4k-\lambda}.
\end{equation}
Indeed take the difference quotient between the two heights
$a^{3/2}$ and $2a^{3/2}$, both measured relative to $Z_*$.
They are above the graph and within the chart. The error in each
quotient is at most $C_{1718}a^{3/2-4k-\lambda}$ by the second
derivative bound for $V_j$. The two quotients differ by at most
$C_{1719}a^{3/2-\lambda}$ by \eqref{eq:wedge-D}.
On the graph, putting $Z_f=Z_*+f(y)n$ and $\nu_n=\nu\cdot n$,
we have
\[
 \partial_j f=-\frac{l_j}{\nu_n^2}
 +\frac{(B_j^* Z_f)\cdot\Pi_T\nu}{\nu_n}
 -\frac{(B_j y)\cdot\Pi_N\nu}{\nu_n}.
\]
This follows from $l_j=\nu_n(e_j+A_jX)\cdot\nu$.
By \eqref{eq:wedge-graph}, \eqref{eq:wedge-normal} and
$|l_j|\le C_{1720}a^{1-2k-\lambda}$,
freezing $l_j,\nu,Z_f$ at $y_*$ changes the right hand side by
at most $C_{1721}a^{3/2-4k-2\lambda}$. The result is affine in
$y$. Integrating along the segments shows that $f$ agrees with
a quadratic polynomial to within $C_{1722}a^{5/2-4k-2\lambda}$.
Finally, where $f(y)\le0$,
\[
 |V_i(y,Z_*)+f(y)l_i(y)|\le C_{1723}a^{-4k-\lambda}|f(y)|^2 .
\]
Replace $l_i(y)$ by $l_i(y_*)$ and $f$ by its quadratic
approximation. The errors are bounded by
$C_{1724}(a^{4-8k-3\lambda}+a^{7/2-6k-3\lambda})$,
which proves the claimed cancellation.

\paragraph{The sectors and their boundaries.}
Fix $r$ and $|h|\le r$. We use scales
$R\ge r^{1+3/500}$ up to a small fixed outer radius. Set
$a=\max(r,R)$, so $a\le R^{1/(1+3/500)}$.
Take a unit vector $e\in T$. Use independent variables
$w\in T\cap e^\perp$, $(u,v)\in\R^2$, $Y\in T$ and $Z\in N$,
with balls centred at the origin of this twelve-dimensional space.
For $m=3,4$ let
\[
 \begin{aligned}
 \theta_j&=j\pi/m, & y_j&=w+(u\cos\theta_j+v\sin\theta_j)e,\\
 H_m&=\sum_{j=0}^{2m-1}(-1)^j V_i(y_j,Z),
 & P_m&=\operatorname{Re}(u+{\rm i}v)^m .
 \end{aligned}
\]
The sum annihilates polynomials in $y_j$ of degree less than $m$
by the finite geometric series. It vanishes on the rays bounding
the sector $|\arg(u+{\rm i}v)|<\pi/(2m)$, by reflection of
the summands. We use the open part of this sector where
$U(y_j,Z)>0$ for every $j$ and $U(h+Y,Z)>0$. There both $H_m$
and $P_m g(h+Y,Z)$ are harmonic for the full Laplacian. Indeed
the rows of each map to $(y_j,Z)$ are orthonormal, and $P_m$
is harmonic in $(u,v)$, independently of $(Y,Z)$. In the other
seven variables $g(h+Y,Z)$ is harmonic because $U(h+Y,Z)>0$
and the later solution is at least as large.

On the boundary of this open set inside the ball of radius $R$,
where $\rho>0$, we claim that
\begin{equation}\label{eq:wedge-boundary}
 |H_m|\le E_R=C_{1725}\left(R^{3+1/100}
                  +R^{3-4\lambda}\frac{a^2}{\rho}\right).
\end{equation}
Only the contact portion needs proof. At least one of the
sample points or the reference point is then on $\partial K$,
and every sample is in the closure of the positive phase.
For $\rho\ge R^{1+3/100}$ the preceding cancellation applies
since $R^{1+3/100}\ge 2a^{1+1/25}$ for small $R$.
Its cost is $O(a^{3+1/10})=O(R^{3+1/100})$.
When $a^{2-\lambda}\le\rho<R^{1+3/100}$,
apply \eqref{eq:wedge-shift} at scale $a$ and
\eqref{eq:wedge-slope} at scale $R$. Each sample is bounded by
\[
 C_{1726}R^{-2\lambda}a^2(\rho+R^3/\rho)\le E_R
\]
after increasing the constant in the majorant to include the
finite sum. This uses $2/(1+3/500)+1+3/100-2\lambda>3+1/100$.
For $0<\rho<a^{2-\lambda}$ the bound
\eqref{eq:wedge-V} at scale $R$ gives
$C_{1727}R^{3-\lambda}$, which is also absorbed.
In particular, in the range $0<\rho<R^{1+3/100}$
this proof of \eqref{eq:wedge-boundary} applies whenever
any sample or the reference point is in $K$, including its interior.

\paragraph{Comparison with the increment.}
For every fixed sufficiently small $\eta>0$ we have
\begin{equation}\label{eq:wedge-cap}
 g(h+Y,Z)\ge c_{1701}(\eta)R^{1/1000}
 \quad\text{if } |Y|,|Z|\le R,\quad |z|\ge\eta R .
\end{equation}
Here and below the fixed outer radius can be decreased after
choosing $\eta$. For clarity, the cones can be centred at $(h,0)$.
At every radius $b\ge r^{11/10}$ up to a small fixed radius,
on $|(Y,Z)|=b$ we have
\[
 U(h+Y,Z)=P_p(z)+o(b^2)
\]
uniformly as the outer radius goes to zero. In fact
$|h|\le b^{10/11}$ and integration of \eqref{hi:eq:fast-gradient}
costs $O(b^{(10/11)(3-1/20)})$. Therefore a fixed cone
$|z|>\chi |(Y,Z)|$ lies in the positive phase in that annulus.
As in the proof of Corollary~\ref{hi:cor:pair-time}, choose
$\chi<\eta/4$ so small that the first Dirichlet eigenvalue of
$-\Delta_{\mathbb S^6}$ on $\{(Y,Z)\in\mathbb S^6:|z|>\chi\}$
is $\alpha(\alpha+5)$ with $0<\alpha<1/1000$. Let $\phi$ be
the positive first eigenfunction with maximum one. The uniform bound below for
$g$ on the outer cap follows from the same comparison on compact
subsets of $\{U>0\}$, allowing the small translations $h$.
Compare in the annular cone with a sufficiently small constant
times
\[
 b^\alpha\phi((Y,Z)/b)-(r^{11/10})^{5+\alpha} b^{-5},
 \qquad b=|(Y,Z)|.
\]
The comparison function is nonpositive on the inner sphere and
the lateral boundary. Since $r^{11/10}/R\to0$ uniformly in the
scales under consideration, the strict interior lower bound for
$\phi$ proves \eqref{eq:wedge-cap}.

For any $B\ge0$ the positive part
\begin{equation}\label{eq:wedge-positive}
 (\pm H_m-B P_m g(h+Y,Z)-E_R)_+
\end{equation}
on our open set in the ball of radius $R$ extends by zero to
a subharmonic function there. This follows from harmonicity,
\eqref{eq:wedge-boundary}, $P_m\ge0$ and the superharmonicity
of $E_R$ off $Z=0$. The expression vanishes near $Z=0$ for fixed
$R$. Denoting this twelve-dimensional ball by $\mathcal B_R$, we have
\[
 \fint_{\mathcal B_R} E_R\le C_{1728}
   \left(R^{3+1/100}+R^{2-4\lambda}a^2\right)
 \le 2C_{1728}R^{3+1/100}
\]
by integration in the three variables $Z$ and
$a\le R^{1/(1+3/500)}$.

Fix any final radius in the indicated range. Take successive
doublings up to a fixed small interval $[R_*/2,R_*]$ and number
these radii in decreasing order, $R_j=2^{-j}R_0$.
We claim that throughout our open set in the ball of radius
$R_j$,
\[
 |H_m|\le B_j P_m g(h+Y,Z)+E_{R_j}+d_j .
\]
Initially take $B_0=0$ and a fixed upper bound $d_0$ for $|H_m|$.
Set
\[
 B_{j+1}=B_j+C_{1729}(\eta)d_j R_j^{-m-1/1000}.
\]
On the part of the ball where $P_m\ge\eta R_j^m$ and
$|z|\ge\eta R_j$, this increase absorbs $d_j$ by
\eqref{eq:wedge-cap}. The relative volume in the sector
where either inequality fails tends to zero with $\eta$, by
scaling and the zero measure of $\{P_m=0\}$ and $\{z=0\}$.
Apply the submean inequality to \eqref{eq:wedge-positive}
with coefficient $B_{j+1}$ and barrier $E_{R_{j+1}}$ on the
larger ball. To justify using this smaller barrier there,
\eqref{eq:wedge-boundary} is imposed with a fixed extra factor
$2^{6}$ in $C_{1725}$, so $E_{R_{j+1}}$ still dominates the
original contact bound throughout the ball of radius $R_j$.
Indeed $\max(r,R_j/2)\ge\max(r,R_j)/2$, and each term of $E_R$
decreases by a factor of at most $2^5$ when $R$ is halved.
If $D_j$ denotes the exceptional portion, the induction hypothesis
bounds the positive part throughout the larger ball by
$E_{R_j}+d_j\ind_{D_j}$. For a centre in $\mathcal B_{R_j/2}$
the mean of this bound over the ball of radius $R_j/2$ is at most
$2^{12}$ times its mean on $\mathcal B_{R_j}$. Choosing $\eta$
so that $2^{12}|D_j|/|\mathcal B_{R_j}|\le2^{-5}$, independently
of $j$, gives the claim with
\[
 d_{j+1}=2^{-5}d_j+C_{1730}R_j^{3+1/100}.
\]
Thus $d_j\le C_{1731}R_j^{3+1/100}$ and
$B_j\le C_{1732}R_j^{3-m}$ for both $m=3$ and $m=4$,
by summing the two geometric series.

\paragraph{The two one-dimensional differences.}
Take a length $l\le r$ with
$l\ge r^{1+3/500}$ and $\rho\le l^{1+3/100}$.
Use the preceding estimate at $R=2l$ with $Y=w=v=0$, $u=l$.
If the point is outside the open set, the last observation
following \eqref{eq:wedge-boundary} gives the same estimate.
Writing $F(l)=V_i(le,Z)$ and $L_0=g(h,Z)$, we obtain
\[
 \left|\sum_{j=0}^{2m-1}(-1)^j F(l\cos\theta_j)\right|
 \le C_{1733}\left(l^3 L_0 +l^{3+1/100}
                  +l^{3-4\lambda}r^2/\rho\right)=:J(l).
\]
For $m=3$ and $m=4$, respectively, this gives
\[
 \begin{aligned}
 |F_o(l)-2F_o(l/2)|&\le J(l),\quad F_o(l)=F(l)-F(-l),\\
 |F_e(l)-2F_e(l/\sqrt2)|&\le J(l),\quad
                F_e(l)=F(l)+F(-l)-2F(0).
 \end{aligned}
\]
Indeed the two values at zero in the octagonal sum have
positive sign. Start at $l=r$ and iterate each inequality until
the first length below
$L=\max(r^{1+3/500},\rho^{1/(1+3/100)})$, or stop immediately
if $r<L$. At length $l$ the accumulated multiplier is $r/l$ for the odd
difference and $(r/l)^2$ for the even difference. Each power of
$l$ in $J(l)$ exceeds two, so the sum of the errors is bounded by
\[
 C_{1734}(r^3 L_0+r^{3+1/100}+r^{5-4\lambda}/\rho).
\]
If the iteration stops immediately, $l=r\ge\rho$.
Otherwise $l\ge L/2$ and $L\ge\rho^{1/(1+3/100)}\ge\rho$.
In either case $\rho\le2l$. Thus \eqref{eq:wedge-D} bounds the remaining
term by
\[
 C_{1735} r^2 L^{1-\lambda}
 \le C_{1736}\left(r^{3+1/250}
               +r^2\rho^{(1-\epsilon)/(1+3/100)}\right).
\]
Since $2(F(r)-F(0))=F_o(r)+F_e(r)$, the two bounds give
\eqref{eq:wedge-end} for $y=re$. For $y=0$ the bound is immediate.
For $0<|y|<r$ choose
$e=y/|y|$ and start at $l=|y|$. If $|y|\ge L$ the same upper bounds
apply. If $|y|< L$, apply \eqref{eq:wedge-D} at scale
$\min(r,L)$, which is at least $\rho$, and bound its cost by
$C_{1737}r^2L^{1-\lambda}$. This proves \eqref{eq:wedge-end}.
\end{proof}

\subsection{The parameter image of anomalous pairs of rank two}
\label{sec:anomalous-endpoint}

\begin{proposition}\label{prop:anomalous-endpoint}
Outside a set of pairs with null parameter image,
$\mathcal A_2^*$ admits a countable partition on each member of which
\begin{equation}\label{eq:anomalous-endpoint}
 |t-s|\le C_{1591}|x'-x|^4\quad\text{for all } (x,s),(x',t)\text{ in that member}.
\end{equation}
Consequently $\LL^1(\pi_t\mathcal A_2)=0$.
\end{proposition}

\begin{proof}
Discard $\mathcal D_0$ and work on the pieces of
Proposition~\ref{hi:prop:directional-charts} with
$\alpha=1-1/100$. Fix $p=(x,s)$ in one piece and take
$p'=(x',t)$ on the same piece with $t>s$. Put $U=U_p$,
$f=f_{p,t}$, $d=x'-x$, $r=|d|$, $h=\Pi_Td$, $T=T_p$ and
$N=T^\perp$. Suppose that along a sequence
\begin{equation}\label{eq:endpoint-sequence}
 r\downarrow0,\qquad \frac{t-s}{r^4}\to\infty .
\end{equation}
We will use the scale $\rho=r^{15/8}$. By
\eqref{hi:eq:directional-whitney},
$|d-h|\le C_{1592}r^{2-1/100}=o(\rho)$.

\paragraph{The increment at the displaced centre.}
Let $n=n_p$ be a fixed unit vector in $L_p^\perp$ and
$m=f(d+\rho n)$. We claim that
\begin{equation}\label{eq:endpoint-increment}
 m\ge r^{4+1/1000},\qquad
 f(d+\rho\,\cdot)/m\to 1
        \quad\text{in }L^2_{\rm loc}(\R^7).
\end{equation}
For every fixed $0<\chi<1$ and $a>0$,
\eqref{eq:boot-cone} holds for $a\rho\le b\le R_p(\chi)$
once $r$ is sufficiently small. Indeed the estimate following
\eqref{eq:boot-cone} with $\epsilon=1/8$ is still $o(b^2)$
at this lower endpoint. Choose $\chi$ so that the degree of the
cone function is less than $1/3000$. The comparison in the proof
of Proposition~\ref{prop:almostfour}, with inner radius $\rho/4$,
gives $m\ge c_{1591}(t-s)\rho^{1/3000}$, using Harnack's
inequality on a fixed chain at scale $\rho$ from the maximizing
direction to $n$. This proves the lower bound by
\eqref{eq:endpoint-sequence}.

We also have
\[
 \sup_{B_{A\rho}(d)} f\le C_{1593}(A)m
 \quad\text{for every fixed }A\ge1.
\]
Here are the details of the argument of
Lemma~\ref{hi:lem:pair-carleson} in this setting. Put
$M(b)=\sup_{B_b(d)}f$ and $m(b)=f(d+bn)$ for $b\ge\rho$.
On a fixed cone around the ray we have
$m(2b)\le C_{1594}m(b)$ up to a fixed small radius. For each fixed
$0<\delta<1/4$, Harnack chains also give
$f(d+X)\le C_{1595}(\delta)m(b)$ for
$|X|\le3b/2$, $|\Pi_{L_p^\perp}X|\ge\delta b$.
Indeed these chains may be taken where
$|X|\le 2b$ and $|\Pi_{L_p^\perp}X|>\delta b/2$,
using the cone assertion with $a=\delta/2$ and $\chi=\delta/4$.
Thus by the submean inequality on balls of radius $b/2$,
\[
 M(b)\le C_{1595}(\delta)m(b)+C_{1596}\delta^2 M(2b).
\]
Choose $C_{1596}\delta^2<\min\{1/(2C_{1594}),2^{-4}\}$
and iterate to a fixed small radius, where $f$ is bounded.
This gives $M(b)\le C_{1597}(m(b)+b^4)$.
Use dyadic multiples of $\rho$ and $\rho^4=o(m)$ to obtain
the asserted bound. The energy estimate in Lemma~\ref{hi:lem:pair-compactness} now gives
local $H^1$ bounds for $f(d+\rho\,\cdot)/m$, hence strong local
$L^2$ compactness. The cone assertion gives harmonicity of every
limit off $L_p$, and $L_p$ has locally zero $2$-capacity.
Thus each limit is harmonic throughout $\R^7$, is nonnegative and
equals one at $n$ by interior convergence. Liouville's theorem
therefore identifies every subsequential limit with the constant
one, proving \eqref{eq:endpoint-increment}.

\paragraph{Integration of the tangential derivatives.}
Write $h=\sum_i h_i e_i$, $A_h=\sum_i h_i A_i$, and let
$\Psi_v(X)$ solve $\partial_v\Psi_v(X)=h+A_h\Psi_v(X)$ with
$\Psi_0(X)=X$ for $X\in\R^7$ and $0\le v\le1$. Since $A_h$ is skew symmetric and $|A_h|=O(r)$,
\[
 \Psi_v(X)=R_vX+b_v,\qquad R_v=\exp(v A_h),\qquad
 b_v=\int_0^v R_w h\,dw=vh+O(r^2).
\]
Put $R=R_1$, $b=b_1$. We claim that
\begin{equation}\label{eq:endpoint-flow}
 A_{U\circ\Psi_1-U}(A\rho)=o(m)\qquad
       \text{for each fixed }A\ge1 .
\end{equation}
For $X\in B_{A\rho}$ write $\Psi_v(X)=(y,Z)$.
Then $|y|\le 2r$, $|Z|\le (A+1)\rho$ for small $r$.
Use \eqref{eq:wedge-end} at scale $2r$ with reference
point $(h,Z)$. By the bound just proved,
$g(h,Z)=f(h,Z)/(t-s)\le C_{1598}(A)m/(t-s)$.
Also $|V_i(0,Z)|\le C_{1599}|Z|^{2-\epsilon}$ by
\eqref{hi:eq:fast-gradient} and the definition of $V_i$.
As $\Psi_v$ is an isometry and $\dim N=3$,
\[
 \left(\fint_{B_{A\rho}} |\Pi_N\Psi_v(X)|^{-2}\,dX\right)^{1/2}
 \le C_{1600}(A)/\rho
\]
uniformly in $v$. In fact the image ball lies in the product of
a tangential ball of radius $A\rho$ centred at $\Pi_T b_v$ and a
normal ball of radius $(A+1)\rho$ centred at zero. Integrating
$\frac{d}{dv}U(\Psi_v(X))=\sum_i h_i V_i(\Psi_v(X))$,
we obtain by Minkowski's inequality, for $\epsilon=1/2000$,
\[
 A_{U\circ\Psi_1-U}(A\rho)
 \le C_{1601}(A)r\left(\rho^{2-\epsilon}
       +r^3\frac{m}{t-s}+r^{3+1/250}
       +\frac{r^{5-\epsilon}}{\rho}
       +r^2\rho^{(1-\epsilon)/(1+3/100)}\right).
\]
The term containing $m$ is $o(m)$ by \eqref{eq:endpoint-sequence}.
All other terms including the prefactor are $O_A(r^{4+1/250})$.
This proves \eqref{eq:endpoint-flow}.

\paragraph{Comparison of the two centred obstacle solutions.}
We compare $U_p$ with $U_{p'}\circ R$ at the scale $\rho$.
Put $k=R^*(d-b)$, so that $|k|=O(r^{2-1/100})=o(\rho)$,
and define
\[
 w=\partial_k U,\quad B=\max\{m,A_w(\rho)\},\quad
 H(X)=U_{p'}(RX)-U(X).
\]
The identity $d+RX=\Psi_1(X+k)$ gives
\[
 \begin{aligned}
 H(X)&=f(d+RX)+(U\circ\Psi_1-U)(X+k)
            +\int_0^1 w(X+v k)\,dv .
 \end{aligned}
\]
After passage to a subsequence we have
\[
 m/B\to c,\qquad
 w(\rho\,\cdot)/B\to W
      \quad\text{in }L^2_{\rm loc}(\R^7),
\]
where $W$ is linear. Indeed \eqref{hi:eq:pair-outward}, whose
proof applies to every unit direction, gives with exponent $3/2$
\[
 A_w(2^j\rho)\le 2^{3j/2} A_w(\rho)
          +C_{1602}|k|(2^j\rho)^{3/2}
\]
for each fixed $j\ge0$ and all small $r$. The bound holds also
for $k=0$, and $|k|\rho^{3/2}=o(m)$.
Lemma~\ref{hi:lem:pair-compactness} and the harmonic expansion
give an affine limit, which vanishes at zero by
\eqref{hi:eq:pair-vanish}. Also $\max\{c,A_W(1)\}=1$.

The rotations $R$ preserve each centred ball, so
\eqref{eq:endpoint-increment} gives $f(d+\rho R\,\cdot)/B\to c$
locally in $L^2$. Since $|k|/\rho\to0$, \eqref{eq:endpoint-flow}
on a fixed larger ball makes the translated flow error $o(1)$
after division by $B\ge m$. The shifts $vk/\rho$ tend to zero
uniformly for $0\le v\le1$, so continuity of translations in
$L^2$ gives $H(\rho\,\cdot)/B\to c+W$ locally in $L^2$.
The second inequality of \eqref{hi:eq:pair-vanish} applies to $H$
as well. Indeed, $X\mapsto U_{p'}(RX)=u^t(x'+RX)$ satisfies
\eqref{eq:obstacle} on each sufficiently small ball about zero,
since $R$ is orthogonal. The quadratic bound is unchanged, and
the contact set estimate holds with plane $R^{-1}F_{p'}$ in
\eqref{hi:eq:pair-tubes}. The proof of \eqref{hi:eq:pair-vanish}
is uniform in the planes. Iteration at the
radii $2^{-j}\rho$ gives
$A_{c+W}(2^{-j})\le 2^{-3j/2} A_{c+W}(1)$ for every $j\ge0$.
Thus $c+W=0$, contradicting the normalization.

We have proved \eqref{eq:anomalous-endpoint} from each earlier
pair with a point-dependent constant and radius. Localize both on
countably many pieces and subdivide into cubes of smaller diameter.
The Lipschitz parametrizations in
Proposition~\ref{hi:prop:directional-charts} and
Theorem~\ref{lem:slice} with $d=k=4$ give a null image on these
pieces. The discarded set $\mathcal D_0$ has null image by
Proposition~\ref{prop:double-first}, and the remaining anomalous
pairs of rank two with $\dim T_p\le3$ have null image by
Proposition~\ref{hi:prop:all-high}.
\end{proof}

\section{The cubic remainder at ordinary points of rank two}
\label{sec:ord}
Fix $p=(x_0,s)\in\mathcal O_2$ and write
$u(X)=u^s(x_0+X)$ for $X\in B_1-x_0$. By \eqref{eq:obstacle},
$u\ge0$ and $\Delta u=\ind_{\{u>0\}}$ in distributions on $B_1-x_0$.
After an orthogonal change of coordinates, write
$x=(y,z)\in\R^5\times\R^2$. Let $A$ be the positive definite normal Hessian of the quadratic blow-up, with $\tr A=1$. Write
\begin{equation}\label{eq:quadratic}
 p_2(y,z)=\frac12 z^{\mathsf T}Az,\qquad
 L=\R^5\times\{0\},\qquad
 \kappa=\frac12\lambda_{\min}(A)>0.
\end{equation}
Thus $p_2\ge\kappa|z|^2$ and $\Delta p_2=1$.
Put $w=u-p_2$ and $K=\{u=0\}$. As in the proof of
\cite[Lemma~4.1]{Hu26}, we determine $p_3$ by testing $w$ against
the space $\mathcal V_3$ of homogeneous harmonic cubics that vanish
on $L$. Use the inner product on $\mathbb S^6$ with
surface measure. By \eqref{hi:eq:ordinary-start},
$\sup_{B_r}|w|=O(r^3)$, $|z|\le C_1r^{3/2}$ on $K\cap B_r$
and $|K\cap B_r|=O(r^8)$, since there are two normal variables.
For each $H\in\mathcal V_3$ of norm one, Green's identity gives
\[
 \frac{d}{dr}\left(r^{-3}\langle w(r\,\cdot),H\rangle\right)
   =-r^{-12}\int_{K\cap B_r}H(X)\,dX=O(r^{-1/2}).
\]
Indeed $\Delta w=-\ind_K$ and
$|H(y,z)|\le C_2r^2|z|\le C_3r^{7/2}$ on $K\cap B_r$.
Finite dimensionality makes the bound uniform over unit $H\in\mathcal V_3$.
Since $r^{-1/2}$ is integrable at zero, the limits of
$r^{-3}\langle w(r\,\cdot),H\rangle$ as $r\downarrow0$ determine
a unique $p_3\in\mathcal V_3$ by duality.
Put $P=p_2+p_3$ and $R=u-P$. Since $\Delta P=1$,
the remainder satisfies $-\Delta R=\ind_K$ in distributions in
$B_1-x_0$. The bounds for $w$ and its cubic coefficients give
\begin{equation}\label{eq:cubic}
 \sup_{B_r}|R|\le C_4r^3,\qquad
 \|\Pi_{\mathcal V_3}[R(r\,\cdot)]\|_{L^2(\mathbb S^6)}
     \le C_5r^{7/2}
\end{equation}
for all sufficiently small $r$, where the projection is orthogonal.
This includes $p_3=0$ if $u=p_2$ near zero. The other cubic
coefficients will be estimated in Section~\ref{sec:ordseven}.

We first record the lower bound for the polynomial $P$.
Since $p_3(y,0)=0$, homogeneity gives
\begin{equation}\label{eq:p3-bound}
 |p_3(y,z)|\le C_{7}r^2|z|
 \quad\text{for }(y,z)\in B_r,\quad 0<r<1,
\end{equation}
where $C_{7}$ depends on $p_3$.
Young's inequality and \eqref{eq:quadratic} therefore imply
\begin{equation}\label{eq:polynomial-lower}
 P(y,z)\ge\frac{\kappa}{2}|z|^2-C_{8}r^4
 \quad\text{for }(y,z)\in B_r,\quad 0<r<1.
\end{equation}

If $w$ vanishes near zero the following inequality is immediate.
Otherwise $\int_{\partial B_r}w^2>0$ at every small radius by
subharmonicity of $w^2$. The definition of $\mathcal O_2$ and
monotonicity of the frequency \cite[Proposition 3.4]{FRS20} then give
\begin{equation}\label{eq:ordinary}
 r^{-5}\int_{B_r}|\nabla w|^2\ge3r^{-6}\int_{\partial B_r} w^2
 \quad\text{for all small }r>0.
\end{equation}

Define the local quantities
\begin{equation}\label{eq:HD}
 H(r)=r^{-6}\int_{\partial B_r}R^2,\qquad
 D(r)=r^{-5}\int_{B_r}|\nabla R|^2.
\end{equation}
For the truncated frequency of Figalli, Ros-Oton and Serra
\cite[(2.4) and Lemma~2.3]{FRS20}, we use the logarithmic
correction in \cite[(1.9)]{Hu26}. We adapt the
frequency and compactness arguments of
\cite[Theorem~1.3 and Lemmas~3.1--3.4]{Hu26} to dimension seven.
For
$0<r<\min\{e^{-2},1-|x_0|\}$, put
\begin{equation}\label{eq:logfrequency}
 \begin{aligned}
 \ell(r)&=\log(1/r),\qquad a(r)=r^8\ell(r)^3,\\
 \gamma(r)&=4-\frac{3}{2\ell(r)},\qquad M(r)=H(r)+a(r),\\
 N(r)&=\frac{D(r)+\gamma(r)a(r)}{M(r)}.
 \end{aligned}
\end{equation}
Here $a(r)$ replaces the power $r^{2\gamma}$ in the formula with constant
$\gamma$, and $\gamma(r)=ra'(r)/(2a(r))$.
Since $a(r)>0$, we have $M(r)>0$.

Put $h(r)=H(r)^{1/2}$.
\begin{proposition}\label{thm:frequency}
At every $p\in\mathcal O_2$, the frequency $N(r)$ in
\eqref{eq:logfrequency} has a limit $\lambda\in[3,4]$ as $r\downarrow0$.
If $\lambda=4$, then
\begin{equation}\label{eq:log-conclusion}
 \sup_{B_r}|R|\le C_{31}r^4\ell(r)^{3/2}
 \quad\text{for all small }r>0.
\end{equation}
\end{proposition}
For use in differentiating \eqref{eq:HD}, define
\begin{equation}\label{eq:IBJ}
 I(r)=r^{-5}\int_{B_r}R\Delta R,\qquad
 J(r)=r^{-5}\int_{B_r}(x\cdot\nabla R)\Delta R,\qquad
 \mathcal B(r)=r^{-4}\int_{\partial B_r}(\partial_\nu R)^2,
\end{equation}
where $\nu=x/r$ is the outward unit normal on $\partial B_r$.
All identities involving derivatives in $r$ hold for almost
every $r>0$. The functions involved are locally absolutely
continuous away from zero, since $R\in C^{1,1}_{\mathrm{loc}}$.

\begin{lemma}\label{lem:frequency-identities}
Fix $p\in\mathcal O_2$ and let $R=u-p_2-p_3$ be the remainder
in \eqref{eq:cubic}. For all sufficiently small $r>0$,
\[
 D(r)\ge3H(r).
\]
Furthermore,
\begin{equation}\label{eq:radial-identities}
 H'=\frac2r(D+I),\qquad
 D'=\frac2r(\mathcal B-J),\qquad
 \mathcal B H\ge(D+I)^2.
\end{equation}
The modified frequency satisfies
\begin{equation}\label{eq:Nprime}
 N'\ge
 \frac{2}{rM}\left(NI-J+\frac{I^2}{M}\right)
 +\gamma'\frac{a}{M}.
\end{equation}
\end{lemma}

\begin{proof}
Because $p_3$ is harmonic and homogeneous of degree three,
integration by parts gives
\[
 r^{-5}\int_{B_r}\nabla w\cdot\nabla p_3
 =3r^{-6}\int_{\partial B_r}wp_3,
 \qquad
 r^{-5}\int_{B_r}|\nabla p_3|^2
 =3r^{-6}\int_{\partial B_r}p_3^2.
\]
Cancelling the cross terms gives
\[
 D(r)-3H(r)
 =r^{-5}\int_{B_r}|\nabla w|^2
  -3r^{-6}\int_{\partial B_r}w^2\ge0
\]
by \eqref{eq:ordinary}.

Differentiating the surface integral and integrating $R\Delta R$
by parts gives the first identity in \eqref{eq:radial-identities}.
The Rellich identity, obtained by integrating the divergence of
$x|\nabla R|^2-2(x\cdot\nabla R)\nabla R$, gives the second.
These computations apply to $C^{1,1}$ functions by smoothing on
compact subballs and passing to the limit, or directly by the weak
divergence theorem. The last inequality follows from
Cauchy--Schwarz on $\partial B_r$.

By \eqref{eq:logfrequency}, $ra'=2\gamma a$.
Thus
\[
 M'=\frac2r(D+\gamma a+I),\qquad
 (D+\gamma a)'=\frac2r(\mathcal B+\gamma^2a-J)+\gamma'a.
\]
In the product space $L^2(\partial B_r)\times\R$, the inner
product of $(r^{-2}\partial_\nu R,\gamma\sqrt a)$ and
$(r^{-3}R,\sqrt a)$ equals $D+I+\gamma a$ by integration by
parts. The Cauchy--Schwarz inequality therefore gives
\[
 (\mathcal B+\gamma^2a)(H+a)
 \ge(D+I+\gamma a)^2.
\]
Substitution in the derivative of
$N=(D+\gamma a)/M$ gives \eqref{eq:Nprime}.
\end{proof}

\begin{lemma}\label{lem:negative-source}
For each $p\in\mathcal O_2$, let $N$ be given by
\eqref{eq:logfrequency} and $I,J$ by \eqref{eq:IBJ}.
There exist $C_{34},r_4>0$ depending on $p$ such that
\begin{equation}\label{eq:source-estimates}
 I(r)\ge-C_{34}r^8,\qquad
 N(r)I(r)-J(r)\ge-C_{34}N(r)r^8
 \quad\text{for }0<r<r_4.
\end{equation}
\end{lemma}

\begin{proof}
Since $\gamma(r)\ge3$ for sufficiently small $r$,
Lemma \ref{lem:frequency-identities} gives $N(r)\ge3$.
On $K$, nonnegativity and differentiability of $u$ imply
$u=0$ and $\nabla u=0$. Hence
\[
 R=-p_2-p_3,\qquad
 x\cdot\nabla R=-2p_2-3p_3
 \quad\text{on }K.
\]
Using $\Delta R=-\ind_K$, we obtain
\begin{equation}\label{eq:source-polynomial}
 NI-J=r^{-5}\int_{K\cap B_r}
       \bigl((N-2)p_2+(N-3)p_3\bigr).
\end{equation}

For a number $n_0\ge3$, put
$S_{n_0}=(n_0-2)p_2+(n_0-3)p_3$.
If $S_{n_0}(y,z)<0$ in $B_r$, then
\eqref{eq:p3-bound} and
$(n_0-3)/(n_0-2)\le1$ imply
\[
 \kappa|z|^2<C_{7}r^2|z|.
\]
Consequently, its negative part is supported in
$\{|z|\le C_{35}r^2\}\cap B_r$ and is bounded by
$C_{36}n_0r^4$.
This tube has seven-dimensional volume at most $C_{37}r^9$.
Taking $n_0=N(r)$ in \eqref{eq:source-polynomial} proves
the second bound in \eqref{eq:source-estimates}.

Similarly, $P<0$ implies $|z|\le C_{38}r^2$, and
$P\ge-C_{8}r^4$ by \eqref{eq:polynomial-lower}.
Since $I=r^{-5}\int_{K\cap B_r}P$, the first bound follows.
\end{proof}

\begin{proof}[Proof of Proposition \ref{thm:frequency}]
By Lemmas \ref{lem:frequency-identities} and
\ref{lem:negative-source}, and by
$\gamma'=-3/(2r\ell^2)$, there exist $C_{39},r_5>0$ such that
\begin{equation}\label{eq:two-differential}
 N'\ge-\frac{C_{39}N}{r\ell^3}-\frac{3}{2r\ell^2},
 \qquad
 \frac{M'}M\ge\frac{2N}{r}-\frac{C_{39}}{r\ell^3}
 \quad\text{for }0<r<r_5.
\end{equation}
As $N\ge3$, the first inequality implies
\[
 N'\ge-
 \left(\frac{C_{39}}{r\ell^3}+\frac1{2r\ell^2}\right)N.
\]
Thus $N(r)\exp(C_{39}/(2\ell(r)^2)+1/(2\ell(r)))$ is positive
and nondecreasing in $r$. It has a finite limit as $r\downarrow0$,
and the exponential factor tends to one.
It follows that $N$ is bounded and has a limit $\lambda\ge3$.
Integrating the first inequality in
\eqref{eq:two-differential}, now using boundedness of $N$,
gives
\begin{equation}\label{eq:N-lower}
 N(r)\ge\lambda-\frac{3}{2\ell(r)}
                    -\frac{C_{40}}{\ell(r)^2}.
\end{equation}

If $\lambda>4$, convergence implies $N(r)\ge4+\delta$
for some $\delta>0$ and all sufficiently small $r$.
The second inequality in \eqref{eq:two-differential}
then yields $M(r)\le C_{41}r^{8+\delta}$ after integration.
This contradicts $M(r)\ge a(r)=r^8\ell(r)^3$.
Thus $\lambda\le4$.

Suppose now that $\lambda=4$.
Combining \eqref{eq:N-lower} and
\eqref{eq:two-differential}, we find
\[
 \frac{d}{dr}\log\frac{M(r)}{r^8\ell(r)^3}
 \ge-\frac{C_{42}}{r\ell(r)^2}.
\]
The right-hand side is integrable at zero.
Integrating from $r$ to a fixed small radius proves
\begin{equation}\label{eq:H-bound}
 H(r)\le M(r)\le C_{43}r^8\ell(r)^3.
\end{equation}

Finally, $R_-=\max\{-R,0\}$ is subharmonic, since
$\Delta(-R)=\ind_K\ge0$.
Its Poisson majorant on $B_{2r}$, followed by
Cauchy--Schwarz, gives
\[
 \sup_{B_r}R_-
 \le C_{44}
 \left((2r)^{-6}\int_{\partial B_{2r}}R^2\right)^{1/2}
 =C_{44}H(2r)^{1/2}.
\]
By \eqref{eq:H-bound}, this is at most
$C_{45}r^4\ell(r)^{3/2}$, after decreasing the radius.
On $K\cap B_{2r}$, \eqref{eq:polynomial-lower} gives
$R=-P\le C_{8}(2r)^4$. Since $R$ is harmonic off $K$,
$(R-C_{8}(2r)^4)_+$ is subharmonic in $B_{2r}$.
The same Poisson estimate for this truncation bounds $R_+$
and proves \eqref{eq:log-conclusion}.
\end{proof}

Put $F(r)=I(r)/M(r)$. By \eqref{eq:Nprime} and
\eqref{eq:source-estimates} we have
\begin{equation}\label{eq:new-frequency-error}
 N'\ge \frac{2F^2}{r}-\frac{C_{48}N}{r\ell^3}-\frac{3}{2r\ell^2},
 \qquad \frac{M'}M=\frac2r(N+F).
\end{equation}

\begin{lemma}\label{lem:new-doubling}
Let $p\in\mathcal O_2$ and let $\lambda$ be the limit of
$N(r)$ in Proposition~\ref{thm:frequency}.
For every $\varepsilon>0$, there exist $C_{49},r_1>0$ such that
\[
 C_{49}^{-1}\left(\frac{R_0}{r}\right)^{2\lambda-\varepsilon}
 \le\frac{M(R_0)}{M(r)}
 \le C_{49}\left(\frac{R_0}{r}\right)^{2\lambda+\varepsilon}
 \quad\text{for }0<r\le R_0<r_1.
\]
\end{lemma}
\begin{proof}
Since $N$ is bounded, integration of \eqref{eq:new-frequency-error} gives
\[
 \int_0^{r_1}\frac{F(s)^2}{s}\,ds<\infty.
\]
Indeed, the same integral over $(r,r_1)$ is bounded by one half of
$N(r_1)-N(r)$ plus an integrable error, uniformly as $r\downarrow0$.
After decreasing $r_1$, we have
$|N(s)-\lambda|\le\varepsilon/4$ for $s<r_1$.
By Cauchy--Schwarz and Young's inequality,
\[
 2\left|\int_r^{R_0}\frac{F(s)}s\,ds\right|
 \le\frac\varepsilon2\log(R_0/r)+C_{50}
 \quad\text{for }0<r\le R_0<r_1.
\]
Integrating the second identity in \eqref{eq:new-frequency-error}
now proves both estimates.
\end{proof}

\begin{lemma}\label{lem:new-compactness}
Let $p=(x_0,s)\in\mathcal O_2$ and suppose the limit
$\lambda$ in Proposition~\ref{thm:frequency} is less than four.
Set $h(r)=\|R(r\,\cdot)\|_{L^2(\mathbb S^6)}$ for
$R=u-p_2-p_3$.
Then $\lambda=3$ and $h(r)>0$ for all sufficiently small $r>0$.
For every sequence $r_k\downarrow0$ and every fixed
$0<\rho_p<1-|x_0|$, a subsequence of
\[
 q_k(x)=\frac{R(r_kx)}{h(r_k)}
 \quad\text{for }x\in B_{\rho_p/r_k},
\]
converges strongly in $H^1_{\mathrm{loc}}(\mathbb R^7)$ to a nonzero harmonic
homogeneous cubic polynomial $q$. The convergence also holds smoothly on
compact subsets of $\mathbb R^7\setminus L$, and
$\int_{\partial B_1}q^2=1$.
\end{lemma}
\begin{proof}
Fix $\varepsilon>0$ such that $2\lambda+\varepsilon<8$.
Lemma \ref{lem:new-doubling}, with $R_0$ fixed, gives
$M(r)\ge C_{51}^{-1}r^{2\lambda+\varepsilon}$.
Consequently $a(r)/M(r)\to0$, so $H(r)/M(r)\to1$ and
$h(r)>0$ for all sufficiently small $r$.
For $0<t\le1$, Lemma~\ref{lem:new-doubling} gives
$H(rt)/H(r)\le C_{49}t^{2\lambda-\varepsilon}M(r)/H(r)$.
For $1\le t\le T$ the same lemma bounds the ratio uniformly
for each fixed $T$ and all sufficiently small $r$.
Since $D\le NM$, the scaling identities
\[
 \int_{B_T}|\nabla q_k|^2
 =T^5\frac{D(r_kT)}{H(r_k)},\qquad
 \int_{B_T}q_k^2
 =\int_0^T t^6\frac{H(r_kt)}{H(r_k)}\,dt
\]
therefore give uniform $H^1(B_T)$ bounds for each fixed $T>0$.
By local compactness and a diagonal extraction, a subsequence,
still denoted by $q_k$, converges weakly in $H^1_{\mathrm{loc}}$
and strongly in $L^2_{\mathrm{loc}}$ to a function $q$.
Compactness of the trace map from $H^1(B_2)$ to $L^2(\partial B_1)$ gives
$\int_{\partial B_1}q^2=1$.

The polynomial bound $p_2+p_3\ge(\kappa/2)|z|^2-C_{52}r^4$ gives
$R\le C_{52}r^4$ on $K\cap B_r$.
Thus $R_-$ and $(R-C_{52}r^4)_+$ are subharmonic in $B_r$.
Their interior mean-value estimates, the preceding $L^2$ bounds, and
$r_k^4/h(r_k)\to0$ show that $q_k$ is uniformly bounded on every fixed
compact subset of $\mathbb R^7$.
Moreover, the ordinary cubic estimate gives
$K\cap B_r\subset\{|z|\le C_{53}r^{3/2}\}$.
It follows that $q_k$ is harmonic on every compact subset of
$\mathbb R^7\setminus L$ once $k$ is large.
Hence $q$ is harmonic there, and interior harmonic estimates give smooth
convergence away from $L$.

The plane $L$ has zero local $H^1$ capacity. To see the relevant
removability directly, choose logarithmic cutoffs in the two normal
variables which vanish near $z=0$, tend to one away from $z=0$, and
whose gradient norms tend to zero in $L^2$ on bounded cylinders.
Testing the harmonic equation for $q$ off $L$ against a smooth test
function multiplied by these cutoffs, and using
$q\in H^1_{\mathrm{loc}}$, proves $\Delta q=0$ in all of $\mathbb R^7$.

For completeness, the convergence of the gradients is strong.
Since $-\Delta R=\ind_K$, the measure
$\mu_k=-\Delta q_k$ has density
$r_k^2\ind_{r_k^{-1}K}/h(r_k)$ on $B_{\rho_p/r_k}$.
In particular $\mu_k\ge0$.
Distributional convergence and $\Delta q=0$ imply
$\int\chi\,d\mu_k\to0$ for every nonnegative smooth compactly supported
function $\chi$. Choosing $\chi\ge1$ on a given compact set proves that
$\mu_k$ tends to zero there in total mass.
For a nonnegative smooth compactly supported function $\eta$,
local boundedness gives $\int\eta q_k\,d\mu_k\to0$.
Integration by parts yields
\[
 \int\eta|\nabla q_k|^2
 =-\int q_k\nabla q_k\cdot\nabla\eta
   +\int\eta q_k\,d\mu_k.
\]
The first term converges by strong $L^2$ convergence and weak gradient
convergence. Since $q$ is harmonic, the limit is
$\int\eta|\nabla q|^2$. Weighted norm convergence, together with weak
convergence, proves strong $H^1$ convergence on every compact set.

For every $t>0$, strong gradient convergence and compact trace convergence
now give
\[
 \frac{t\int_{B_t}|\nabla q|^2}{\int_{\partial B_t}q^2}
 =\lim_{k\to\infty}\frac{D(r_kt)}{H(r_kt)}
 =\lambda.
\]
If the denominator vanished at some $t>0$, the maximum principle
would give $q=0$ in $B_t$ and analyticity would give $q=0$ everywhere,
contrary to $\int_{\partial B_1}q^2=1$. The final equality follows from
$D/H=N+(N-\gamma)a/H$.
The equality case in the harmonic frequency identity implies that $q$
is homogeneous of degree $\lambda$. Analyticity then makes
$\lambda$ an integer. Since $3\le\lambda<4$, we obtain
$\lambda=3$.
\end{proof}

Thus at each pair of $\mathcal O_2$ either \eqref{eq:log-conclusion}
holds, or $\lambda=3$ and $H/M\to1$. In the latter case
Lemma~\ref{lem:new-doubling} with $\varepsilon=1/2$ gives
\[
 c_{53}(s/r)^{3+1/4}\le h(s)/h(r)\le C_{54}(s/r)^{3-1/4}
 \quad\text{for }0<s\le r<r_p
\]
after reducing $r_p$.

\subsection{The fourth-order expansion at rank two}
\label{sec:qseven}

Write $\mathcal Q$ for the set of singular pairs $p=(x,s)$ of rank two
with the following property. In orthogonal coordinates
$X=(y,z)\in L_p\oplus L_p^\perp=\R^5\times\R^2$, let
$U(X)=u^s(x+X)$ and $p_2(X)=z^{\mathsf T}Az/2$, where $A$ is the
positive definite normal Hessian of the quadratic blow-up.
There is a homogeneous harmonic cubic $p_3$, vanishing on $L_p$,
such that, with $R=U-p_2-p_3$ and $\ell(r)=\log(1/r)$,
\begin{equation}\label{eq:qstart}
 \sup_{B_r}|R|\le C_{4501}r^4\ell(r)^{3/2}
 \quad\text{for all sufficiently small }r>0 .
\end{equation}
Since $U$ solves \eqref{eq:obstacle} on $B_1-x$ and
$\Delta(p_2+p_3)=1$, we have $-\Delta R=\ind_{\{U=0\}}$ there.
All constants in the local estimates may depend on the pair.
We shall prove $\LL^1(\pi_t\mathcal Q)=0$.
The dimension of $L_p$ is five, so a modulus of order four suffices
on sets admitting a further reduction by one dimension. We derive
such a reduction from an expansion of the remainder after degree four.

\paragraph{Contact volume and harmonic polynomials.}

Fix $p\in\mathcal Q$, put $K=\{U=0\}$ and
$\mu(r)=|K\cap B_r|$, and write $L=L_p$.
Since $|p_3(y,z)|\le C_{4502}r^2|z|$ in $B_r$, completing the square
and using \eqref{eq:qstart} gives
\begin{equation}\label{eq:qtube}
 p_2+p_3\ge -C_{4503}r^4\quad\text{in }B_r,\qquad
 K\cap B_r\subset\{|z|\le C_{4504}r^{3/2}\}
 \quad\text{for small }r>0.
\end{equation}
Let $\Gamma(X)=|X|^{-5}/(5|\mathbb S^6|)$ for $X\ne0$, where
$|\mathbb S^6|$ denotes surface area. For small $a>0$ put
$V_a(X)=\int_{K\cap B_a}\Gamma(X-\xi)\,d\xi$.
Then $-\Delta V_a=\ind_{K\cap B_a}$ in distributions on $\R^7$.
For the six-dimensional contact volume estimate and quartic
expansion see \cite[Lemmas~3.7--3.8 and Theorem~1.6]{Hu26}.
Here we estimate the volume by integrating the Green kernel over
the five-dimensional plane $L$.

\begin{lemma}\label{lem:qvolume}
Suppose the contact set $K$ satisfies the inclusion in
\eqref{eq:qtube}. If $w\in C(B_{4r})$ solves
$-\Delta w=\ind_K$ in distributions in $B_{4r}$, then
\begin{equation}\label{eq:qvolume}
 \mu(r)\le C_{4505}\frac{r^5}{\ell(r)}\sup_{B_{4r}}|w|
 \quad\text{for small }r>0 .
\end{equation}
\end{lemma}
\begin{proof}
Let $w_0$ be the harmonic extension into $B_{3r}$ of the boundary
values of $w$ on $\partial B_{3r}$. The Green potential
$w-w_0$ of $\ind_K$ in $B_{3r}$ is bounded above by
$2\sup_{B_{4r}}|w|$. Its Green kernel is at least
$c_{4501}|X-\xi|^{-5}$ for $|X|\le2r$, $|\xi|\le r$, by scaling,
positivity and the fundamental singularity. For each
$\xi=(\xi_y,\xi_z)\in K\cap B_r$ integrate this lower bound at
$X=(y,0)$ over $C_{4504}r^{3/2}<|y-\xi_y|<r$.
By \eqref{eq:qtube}, $|X-\xi|\le\sqrt2|y-\xi_y|$ on this annulus.
The radial integral in five dimensions is thus bounded below by
a positive constant times $\int_{C_{4504}r^{3/2}}^r ds/s$, hence by
$c_{4502}\ell(r)$ for small $r$. Integrating in $\xi$ and using
the upper bound for the potential on $|y|<2r$ gives
\eqref{eq:qvolume}.
\end{proof}

For an integer $j\ge0$ and $\xi\ne0$ let
$T_{j,\xi}(X)=D^j\Gamma(-\xi)[X,\ldots,X]/j!$, with
$T_{0,\xi}=\Gamma(-\xi)$. These harmonic homogeneous polynomials
satisfy
\begin{equation}\label{eq:qrepro}
 |T_{j,\xi}(X)|\le C_{4506}(j)|\xi|^{-5-j}|X|^j,\qquad
 \langle T_{j,\xi},H\rangle
 =\frac{H(\xi)}{(2j+5)|\xi|^{2j+5}}
 \quad\text{for }H\in\mathcal H_j.
\end{equation}
Here $\mathcal H_j$ denotes the space of harmonic homogeneous
polynomials of degree $j$ on $\R^7$ and the inner product and norm
are taken on $\mathbb S^6$ with surface measure. Indeed the function
equal to $H$ in $B_1$ and $|X|^{-2j-5}H$ outside is continuous,
decays at infinity and has negative Laplacian
$(2j+5)H\,\HH^6\lfloor\mathbb S^6$ by the jump of its normal
derivative. Its Newtonian representation, scaled to spheres of
radius less than $|\xi|$, gives the second identity by comparison of
Taylor coefficients.

Fix a small $\rho>0$ and put $f=R-V_\rho$, which is harmonic in
$B_\rho$. Denote by $f_j$ its homogeneous Taylor term of degree $j$.
For $k=4,5$ define
\[
 B_{k,r}=f_k+\int_{K\cap(B_\rho\setminus B_r)}T_{k,\xi}\,d\xi
 \quad\text{for }0<r<\rho .
\]
When $\mu(r)\le C_{4507}r^{5+k}\ell(r)^\sigma$ near zero
for some $\sigma\ge0$, the polynomial
$P_{<k}=\sum_{j<k}(f_j+\int_{K\cap B_\rho}T_{j,\xi}\,d\xi)$
is well defined, and
\begin{equation}\label{eq:qsplit}
 \sup_{B_r}|R-P_{<k}-B_{k,r}-V_{2r}|+\fint_{B_r}V_{2r}
 \le C_{4508}r^k\ell(r)^\sigma
 \quad\text{for small }r>0 .
\end{equation}
To see this, the terms of degree $j<k$ integrated over $B_{2r}$
are bounded on $B_r$ by
$C_{4509}r^k\sum_{i\ge0}2^{-i(k-j)}(\ell(r)+i)^\sigma$, by
\eqref{eq:qrepro} on successive dyadic annuli.
The term of degree $k$ on $B_{2r}\setminus B_r$ has the required
bound by the volume assumption. The Taylor error on $|\xi|>2r$
is bounded by $C_{4510}r^{k+1}|\xi|^{-6-k}$, giving a convergent
geometric sum on the outer annuli. Finally
$\fint_{B_r}V_{2r}\le C_{4511}r^{-5}\mu(2r)$ by integration of
the kernel. These estimates prove \eqref{eq:qsplit}.

\begin{lemma}\label{lem:qfour}
Let $p\in\mathcal Q$ and $R=U_p-p_2-p_3$ as in \eqref{eq:qstart}.
There is a unique $Q\in\mathcal H_4$ such that
\begin{equation}\label{eq:qexact}
 \int_{K\cap B_\rho}|\xi|^{-9}\,d\xi<\infty,\qquad
 \sup_{B_r}|R-Q|=o(r^4)\quad\text{as }r\downarrow0 .
\end{equation}
Put $b(y)=\nabla_zp_3(y,0)$, $d(y)=-A^{-1}b(y)$,
$D(y)=Q(y,0)-b(y)^{\mathsf T}A^{-1}b(y)/2$ and
$P=p_2+p_3+Q$. Then $D\ge0$ on $L$, and
\begin{equation}\label{eq:qcomplete}
 P(y,z)\ge c_{4503}|z-d(y)|^2+D(y)-C_{4512}r^5
 \quad\text{for }(y,z)\in B_r
\end{equation}
at small radii.
\end{lemma}
\begin{proof}
By \eqref{eq:qstart} and Lemma~\ref{lem:qvolume} with $w=R$,
we have $\mu(r)=O(r^9\ell(r)^{1/2})$. We first apply
\eqref{eq:qsplit} with $k=4$ under the more general bound
$\mu(r)=O(r^9\ell(r)^\sigma)$ for $\sigma\ge0$.
By \eqref{eq:qrepro}, $\|B_{4,r}\|\le C_{4513}\ell(r)^{1+\sigma}$.
Thus \eqref{eq:qsplit} and \eqref{eq:qstart} give
$\fint_{B_r}|P_{<4}|=o(r^3)$, so $P_{<4}=0$.
On the contact set, $R\le C_{4503}r^4$ by \eqref{eq:qtube}.
Since $V_{2r}\ge0$, we deduce that
\[
 B_{4,r}(\theta)\le C_{4514}\ell(r)^\sigma
 \quad\text{for }\theta\in\mathbb S^6\text{ with }r\theta\in K .
\]
We use continuity up to $\partial B_r$ in this inequality.
Take $\Psi\in\mathcal H_4$ with $\Psi(y,0)=|y|^4$, for instance
the harmonic extension
$\Psi=|y|^4-|z|^2\Delta_y|y|^4/4+|z|^4\Delta_y^2|y|^4/64$.
By \eqref{eq:qtube}, $\Psi(\theta)\ge1/2$ on the same directions.
Writing $t=\ell(r)$, $B(t)=B_{4,r}$ and $F(t)=\langle B(t),\Psi\rangle$,
we have, by polar integration and \eqref{eq:qrepro},
\[
 \langle B'(t),H\rangle=\frac{r^{-2}}{13}
 \int_{\mathbb S^6}\ind_K(r\theta)H(\theta)\,d\theta
 \quad\text{for }H\in\mathcal H_4\text{ and a.e. large }t.
\]
The formula holds simultaneously for all $H$ by finite dimensionality.
Hence $F'\ge0$ and $(\|B\|^2)'\le C_{4515}t^\sigma F'$.
Integrating the latter inequality and using
$|F(t)|\le\|\Psi\|\|B(t)\|$ gives
$\|B(t)\|\le C_{4516}t^\sigma$. By \eqref{eq:qsplit} the mean of
$|R|$ over $B_r$ is at most $C_{4517}r^4t^\sigma$.
Both $R_-$ and $(R-C_{4503}r^4)_+$ are subharmonic in $B_r$,
the latter by the contact bound and harmonicity off $K$. Their
mean-value estimates, applied at twice the radius, imply
$\sup_{B_r}|R|\le C_{4518}r^4t^\sigma$.
Lemma~\ref{lem:qvolume} now gives
$\mu(r)\le C_{4519}r^9t^{\sigma-1}$.

Starting with $\sigma=1/2$ gives $\mu(r)=O(r^9t^{-1/2})$,
so the argument applies again with $\sigma=0$ and yields a bounded
$F$. If $t_0$ is sufficiently large, polar integration gives
\[
 \int_{K\cap B_{e^{-t_0}}}|\xi|^{-9}\,d\xi
 =\int_{t_0}^\infty r^{-2}\int_{\mathbb S^6}
     \ind_K(r\theta)\,d\theta\,dt
 \le 26\int_{t_0}^\infty F'(t)\,dt<\infty,\qquad r=e^{-t}.
\]
This proves the moment bound in \eqref{eq:qexact}.
Consequently $Q=\lim_{r\downarrow0}B_{4,r}$ exists by absolute
convergence, and
\begin{equation}\label{eq:qave}
 \sup_{B_r}|R-Q-V_{2r}|+\fint_{B_r}V_{2r}=o(r^4).
\end{equation}
Indeed, in the proof of \eqref{eq:qsplit} the inner terms divided by
$r^4$ are bounded by a constant times the moment on $B_{2r}$,
and the outer terms by the integral of
$C_{4520}r|\xi|^{-1}\ind_{\{|\xi|>2r\}}$ against the finite
moment measure, plus $O(r)$.

For $|y|<r/2$, $P(y,d(y))=D(y)+O(r^5)$.
If $D$ were negative at a point, homogeneity and continuity would
give an open ball $E\Subset B_{1/2}^5$ on which $D\le-c_{4504}<0$.
By \eqref{eq:qave} and $U\ge0$,
$\int_{rE}V_{2r}(y,d(y))\,dy\ge c_{4505}r^9$.
On the other hand, this integral is at most
\[
 C_{4521}\mu(2r)\left(1+\log\frac{C_{4522}r^7}{\mu(2r)}\right).
\]
In fact the change $(y,z)\mapsto(y,z-d(y))$ is uniformly
bi-Lipschitz with determinant one. The integral of the kernel
over $rE$ is at most
$C_{4523}(1+\log_+(r/|\xi_z-d(\xi_y)|))$. For $v>0$, the measure
in $K\cap B_{2r}$ where $|\xi_z-d(\xi_y)|<r e^{-v}$ is at most
$\min\{\mu(2r),C_{4524}r^7 e^{-2v}\}$. Integrating in $v$ proves
the bound, interpreted by continuity at zero. By monotonicity of
the displayed expression in $\mu(2r)$, with $C_{4522}$ large,
comparison at $\mu(2r)=c_{4506}r^9/\ell(r)$ for sufficiently small
$c_{4506}>0$ gives $\mu(2r)\ge c_{4506}r^9/\ell(r)$ at all small
radii. This contradicts $\int_0^\rho\mu(r)r^{-10}\,dr<\infty$,
since Tonelli's theorem identifies this integral with
$\frac19\int_{K\cap B_\rho}(|\xi|^{-9}-\rho^{-9})\,d\xi$.
Thus $D\ge0$.

Completing the square in $p_2+z\cdot b(y)$ gives
\eqref{eq:qcomplete}, since the terms left over are bounded by
$C_{4525}(r|z|^2+r^3|z|)$. Indeed, $|d(y)|\le C_{4526}r^2$ and
$2r^3|z|\le r|z|^2+r^5$ bound this error by
$O(r|z-d(y)|^2+r^5)$. For small $r$ the positive quadratic form
in $z-d(y)$ absorbs the first term.
In particular $R-Q\le C_{4512}r^5$ on $K\cap B_r$.
By \eqref{eq:qave}, $\fint_{B_r}|R-Q|=o(r^4)$.
Applying the submean inequality to $(R-Q)_-$ and
$(R-Q-C_{4512}r^5)_+$ on $B_r$ gives
$\sup_{B_{r/2}}|R-Q|=o(r^4)$, as required in \eqref{eq:qexact}.
Two homogeneous quartics with this error agree by scaling.
\end{proof}

\subsection{Two rates for the fourth moment}

Fix $p\in\mathcal Q$ and take $P=p_2+p_3+Q$ and $D$ from
Lemma~\ref{lem:qfour}. Suppose $D\equiv0$. Since $Q$ is harmonic,
$w=U_p-P$ satisfies $-\Delta w=\ind_K$ near zero.
By \eqref{eq:qexact} and \eqref{eq:qcomplete},
\begin{equation}\label{eq:qcontact}
 w\le C_{4512}r^5\text{ on }K\cap B_r,\qquad
 K\cap B_r\subset\{|z|\le C_{4527}r^2\}
 \quad\text{for small }r>0 .
\end{equation}
Write $r_j=2^{-j}$ and choose an integer $j_0$ so large that
$r_{j_0}<\rho/8$. Define
\[
 a(r)=\int_{K\cap B_r}|\xi|^{-9}\,d\xi,\quad
 a_j=a(r_j),\quad m_j=a_j-a_{j+1},\quad
 E_j=r_j+\sum_{i=j_0}^{j-1}2^{i-j}m_i
 \quad\text{for }j\ge j_0 .
\]
For $0<r<\rho$ define
$J_r=-\int_{K\cap B_r}T_{4,\xi}\,d\xi$.

\begin{lemma}\label{lem:qtail}
Let $p\in\mathcal Q$ satisfy $D\equiv0$ in the notation of
Lemma~\ref{lem:qfour}, and put $w=U_p-P$. Either
\begin{equation}\label{eq:qfast}
 \sup_{B_r}|w|\le C_{4528}r^5\ell(r)^{1/2}
 \quad\text{for all sufficiently small }r>0,
\end{equation}
or there are $c_{4507},M>0$ such that, for all sufficiently large $j$,
\begin{equation}\label{eq:qslow}
 a_j\ge c_{4507}j^{-M},\qquad
 E_j+m_j\le C_{4529}a_j/j .
\end{equation}
In the latter case, for each fixed $b\ge1$ and $t=\ell(r)$,
\begin{equation}\label{eq:qscaled}
 \begin{aligned}
 \sup_{B_{br}}|w-J_r-V_{2br}|+\fint_{B_{br}}V_{2br}
      &\le C_{4530}(b)r^4a(r)/t,\\
 \mu(br)&\le C_{4531}(b)r^9 a(r)/t
 \end{aligned}
 \quad\text{for all small }r>0 .
\end{equation}
\end{lemma}
\begin{proof}
By the Taylor decomposition used in \eqref{eq:qave},
\begin{equation}\label{eq:qdyad}
 \sup_{B_{r_j}}|w-J_{r_j}-V_{2r_j}|+\fint_{B_{r_j}}V_{2r_j}
 \le C_{4532}r_j^4
 \left(E_j+\sum_{i\ge j}2^{j-i}m_i\right).
\end{equation}
Indeed the terms through degree three on the $i$th interior annulus
cost at most $C_{4533}r_j^4\,2^{j-i}m_i$ by \eqref{eq:qrepro},
and its contribution to the average of the potential is at most
$C_{4534}r_j^4\,2^{9(j-i)}m_i$. On the outer annuli Taylor's
error of degree five gives the weights $2^{i-j}$. The term of degree
four on $B_{2r_j}\setminus B_{r_j}$ is also bounded by this sum
after multiplication by a constant. Contributions from outside
$B_{r_{j_0}}$ and from the regular Taylor error are $O(r_j^5)$.

By \eqref{eq:qrepro}, $\|J_{r_j}\|\le C_{4535}a_j$. As in the proof of
Lemma~\ref{lem:qfour}, the contact bound \eqref{eq:qcontact} permits
passage from the mean estimate for $|w|$ on $B_{r_j}$ to the supremum
on $B_{r_j/2}$. Since $r_{j-3}/2=4r_j$, the mean bound at $r_{j-3}$ controls
$\sup_{B_{4r_j}}|w|$ in \eqref{eq:qvolume} at radius $r_j$. Hence
\begin{equation}\label{eq:qrec}
 m_j\le C_{4536}(a_j+E_j)/j,\qquad
 E_{j+1}=(E_j+m_j)/2\quad\text{for all large }j.
\end{equation}
Here we used $m_j\le 2^9r_j^{-9}\mu(r_j)$,
$E_{j-3}\le8E_j$ and $a_{j-3}\le a_j+8E_j$.

If $E_j\le a_j$ at one sufficiently large index,
\eqref{eq:qrec} gives $E_{j+1}\le a_{j+1}$ and
$a_{j+1}\ge(1-2C_{4536}/j)a_j$. Iteration gives the polynomial
lower bound in \eqref{eq:qslow}. Dividing the second identity in
\eqref{eq:qrec} by $a_{j+1}$ now gives
$E_{j+1}/a_{j+1}\le(3/4)E_j/a_j+C_{4537}/j$.
Iterating from a fixed large index gives $E_j/a_j=O(1/j)$.
Indeed, in the resulting sum of $(3/4)^{j-1-i}/i$, the terms with
$i<j/2$ are exponentially small in total, and for $i\ge j/2$ we
use $1/i\le2/j$. Together with $m_j\le2C_{4536}a_j/j$ this proves
\eqref{eq:qslow}.
The right-hand side of \eqref{eq:qdyad} is now
$O(r_j^4a_j/j)$, since $m_i\le C_{4529}a_j/i$ for $i\ge j$.
Also $\mu(r_j)\le\sum_{i\ge j}r_i^9m_i\le C_{4538}r_j^9a_j/j$.
For $r_{j+1}<r\le r_j$ choose $k$ with $br\le r_k<2br$.
Then $|k-j|$ is bounded in terms of $b$, and
$a_{i+1}/a_i=1+O(1/i)$ for large $i$ by \eqref{eq:qslow}.
In particular $a_k$ and $a(r)$ are comparable to $a_j$,
and the moment between radii $r$ and $r_k$ is $O_b(a_j/j)$.
Thus $\|J_{r_k}-J_r\|=O_b(a_j/j)$ by \eqref{eq:qrepro}.
On $B_{br}$ the potential removed when the cutoff decreases from
$2r_k$ to $2br$ is at most $C_{4551}(b)r^{-5}\mu(2r_k)=O_b(r^4a_j/j)$.
The mean of the remaining nonnegative potential is controlled
by its mean on the larger ball up to the volume ratio.
Applying \eqref{eq:qdyad} at $r_k$ now gives \eqref{eq:qscaled}.

It remains to treat $a_j<E_j$ for all large $j$.
Equation \eqref{eq:qrec} gives
$E_{j+1}\le (1+2C_{4536}/j)E_j/2$, whence
$E_j\le C_{4539}r_j j^{2C_{4536}}$.
Thus $\mu(r_j)\le r_j^9a_j\le C_{4539}r_j^{10}j^{2C_{4536}}$.
Suppose more generally that
$\mu(r)\le C_{4540}r^{10}\ell(r)^\sigma$ with $\sigma\ge0$.
In \eqref{eq:qsplit} with $k=5$ we have $P_{<5}=Q$.
For $t=\ell(r)$ put $B(t)=B_{5,r}$. By
\eqref{eq:qcontact}, \eqref{eq:qsplit} and positivity of $V_{2r}$,
$B(t)(\theta)\le C_{4541}t^\sigma$ when $r\theta\in K$.
Using \eqref{eq:qrepro} at degree five, we obtain
\[
 (\|B(t)\|^2)'\le C_{4542}t^\sigma r^{-3}
      \int_{\mathbb S^6}\ind_K(r\theta)\,d\theta
 \quad\text{for a.e. large }t .
\]
By polar integration, the integral of
$r^{-3}\int_{\mathbb S^6}\ind_K(r\theta)\,d\theta$ in $t$
over $[v,v+1]$, with $r=e^{-t}$ and $v$ large, is bounded by
$e^{10(v+1)}\mu(e^{-v})\le C_{4543}v^\sigma$.
Consequently $\|B(t)\|\le C_{4544}t^{\sigma+1/2}$.
Applying the same mean-value estimates and Lemma~\ref{lem:qvolume}
yields
\[
 \sup_{B_r}|w|\le C_{4545}r^5t^{\sigma+1/2},\qquad
 \mu(r)\le C_{4546}r^{10}t^{\sigma-1/2}
 \quad\text{for small }r>0.
\]
Finitely many repetitions give the volume hypothesis with $\sigma=0$,
and the first estimate at $\sigma=0$ proves \eqref{eq:qfast}.
\end{proof}

\subsection{The contact measure in the case of slow decay}

Fix $p\in\mathcal Q$ with $D\equiv0$ and suppose that the
second alternative \eqref{eq:qslow} of Lemma~\ref{lem:qtail} holds.
Let $\mathcal W$ be the orthogonal
complement in $\mathcal H_4$ of the polynomials vanishing on $L$,
and let $\Pi_{\mathcal W}$ denote orthogonal projection onto
$\mathcal W$ in $L^2(\mathbb S^6)$. For $t=\ell(r)$ put
\[
 C(t)=r^{-4}\Pi_{\mathcal W}[w(r\,\cdot)],\qquad
 B(t)=\|C(t)\|,\qquad q_t=C(t)/B(t)
\]
whenever $B(t)>0$. Here and below a projected polynomial is identified
with its homogeneous extension. A polynomial $Q_0$ of degree four
homogeneous on $L$ has a unique extension in $\mathcal W$, namely
\begin{equation}\label{eq:qextension}
 \mathcal E Q_0=Q_0-\tfrac14|z|^2\Delta_yQ_0
                     +\tfrac1{64}|z|^4\Delta_y^2 Q_0 .
\end{equation}
Indeed this expression is harmonic and invariant under rotations
of $z$. Averaging a polynomial with zero trace over these rotations
gives zero, by the recursion for the coefficients in powers of
$|z|^2$ imposed by harmonicity. This proves the orthogonality.

By \eqref{eq:qrepro} and \eqref{eq:qcontact},
$\|J_r-\Pi_{\mathcal W}J_r\|\le C_{4547}r a(r)$, since each
unit polynomial vanishing on $L$ is $O(r)$ on the contact directions
of radii at most $r$. Moreover
$\langle J_r,\Psi\rangle\le-a(r)/26$ for $\Psi=\mathcal E(|y|^4)$.
Formula \eqref{eq:qscaled} holds with the mean over $B_r$
replaced by the mean on $\partial B_r$ when $b=1$, since
$\sup_\xi\fint_{\partial B_r}|X-\xi|^{-5}\,dS_X\le C_{4548}r^{-5}$
by polar integration. It follows that
\begin{equation}\label{eq:qC}
 \|C(t)-J_r\|\le C_{4549}a(r)/t,\quad
 c_{4508}a(r)\le B(t)\le C_{4550}a(r),\quad
 \langle q_t,\Psi\rangle\le-c_{4509}
 \quad\text{for large }t .
\end{equation}

For large $t$ define the measure
$d\nu_t(X)=\ind_{r^{-1}K\cap B_4}(X)\,dX/(r^2B(t))$
and let $V=\Gamma*\nu_t$. Thus $-\Delta V=\nu_t$ on $\R^7$
and $-\Delta_X[w(rX)/(r^4B(t))]=\nu_t$ in $B_4$.
Use \eqref{eq:qscaled} with $b=2$ for
the expansion and $b=4$ for the mass. Together with
\eqref{eq:qcontact} and \eqref{eq:qC} this gives
\begin{equation}\label{eq:qV}
 \frac{w(rX)}{r^4B(t)}=q_t(X)+V(X)+O(t^{-1})\quad\text{for }X\in B_2,
 \qquad
 \nu_t(B_4)\le C_{4551}/t .
\end{equation}
The support of $\nu_t$ lies in $\{|z|\le C_{4552}r\}$ and its density
is at most $C_{4553}r^{-2}t^M$ by \eqref{eq:qslow}.

\begin{lemma}\label{lem:qsource}
Let $p\in\mathcal Q$ satisfy $D\equiv0$ and \eqref{eq:qslow}.
For $t=\ell(r)$ let $q_t,\nu_t$ be the polynomial and measure
in \eqref{eq:qV}. Put
$g_t(y)=(-q_t(y,0))_+$ for $y\in L$. For each $H\in\mathcal W$
of norm one,
\begin{equation}\label{eq:qsource}
 t\int_{B_1}H\,d\nu_t
 =2\pi\int_{B_1^5}H(y,0)g_t(y)\,dy+O(t^{-1/6})
 \quad\text{as }t\to\infty ,
\end{equation}
with an error uniform over all such $H$ for the fixed pair $p$.
\end{lemma}
\begin{proof}
In rescaled coordinates the minimum of the completed quadratic
expression occurs at $z=d_r(y)=r d(y)$. Since $D\equiv0$,
$|P(ry,r d_r(y))|\le C_{4554}r^5$ for $|y|\le3/2$.
Using $U\ge0$, $V\ge0$ and \eqref{eq:qV} gives
$V(y,d_r(y))\ge g_t(y)-C_{4555}/t$ there.
On the support of $\nu_t$ in $B_2$, \eqref{eq:qcontact} and
\eqref{eq:qV} give $V(y,z)\le g_t(y)+C_{4556}/t$.
Here $r/B(t)=O(t^{-1})$ follows from \eqref{eq:qslow}.

Fix $|y|\le5/4$ and split the potential into the contributions of
$|\xi_y-y|\le\eta$ and $|\xi_y-y|>\eta$, with $\eta=t^{-1/6}$.
The contribution from $|\xi_y-y|>\eta$ is at most
$C_{4557}/(t\eta^5)$ at $(y,d_r(y))$ by \eqref{eq:qV}.
The potential of $\nu_t$ restricted to $|\xi_y-y|\le\eta$ is
continuous, tends to zero at infinity and is harmonic off the
support of the restricted measure. Unless that measure vanishes,
the maximum principle bounds the potential by its maximum on this
support, which lies in $B_2$ for large $t$. The uniform Lipschitz bound for $g_t$
and the upper bound on $V$ there prove
\begin{equation}\label{eq:qvalue}
 |V(y,d_r(y))-g_t(y)|\le C_{4558}t^{-1/6}
 \quad\text{for }|y|\le5/4 .
\end{equation}

For a Lipschitz function $F$ supported in $B_{5/4}^5$ put
$\|F\|_*=\sup|F|+\operatorname{Lip}(F)$.
We claim
\begin{equation}\label{eq:qfubini}
 \left|\int_{\R^5} F(y)V(y,d_r(y))\,dy-
       \frac{t}{2\pi}\int F(\xi_y)\,d\nu_t(\xi)\right|
 \le C_{4559}\|F\|_*\frac{\log t}{t}.
\end{equation}
Indeed for fixed $\xi$ in the support and
$h=|\xi_z-d_r(\xi_y)|>0$, integration of the kernel gives
\[
 \left|\int F(y)\Gamma((y,d_r(y))-\xi)\,dy-
        \frac{t}{2\pi}F(\xi_y)\right|
 \le C_{4560}\|F\|_*(1+\log_+(r/h)).
\]
To verify this bound, put $v=|y-\xi_y|$ and
split at $v=r$ and $v=1$. The integral on $v<r$ is bounded by
$C_{4561}\sup|F|(1+\log_+(r/h))$ using the uniformly bi-Lipschitz
change $(y,z)\mapsto(y,z-d_r(y))$ on bounded sets.
On $r<v<1$, replacing the kernel by $v^{-5}/(5|\mathbb S^6|)$
costs at most $C_{4562}r^2v^{-7}$ pointwise, since both normal
coordinates are $O(r)$. Replacing $F(y)$ by $F(\xi_y)$ there
costs at most $v\operatorname{Lip}(F)$ in the numerator.
The principal integral has coefficient
$|\mathbb S^4|/(5|\mathbb S^6|)=1/(2\pi)$.
The integral on $v\ge1$ is bounded by $C_{4563}\sup|F|$.
Finally, the measure of the set $h<r e^{-v}$ is bounded by
$\min\{C_{4551}/t,C_{4564}t^M e^{-2v}\}$ for $v>0$, by the density
bound after \eqref{eq:qV}. Integrating in $v$ gives
\eqref{eq:qfubini} by Fubini's theorem.

Combining \eqref{eq:qfubini} with \eqref{eq:qvalue} gives an error
of at most
$C_{4565}(t^{-1/6}\sup|F|+t^{-1}\log t\,\|F\|_*)$ when replacing
$t\int F(\xi_y)\,d\nu_t$ by $2\pi\int Fg_t$.
Use a piecewise linear radial cutoff that equals one on
$||y|-1|\le\eta$ and vanishes for $||y|-1|\ge2\eta$.
The resulting bound for $t\nu_t\{||\xi_y|-1|\le\eta\}$ is
$O(t^{-1/6})$. Taking next $F(y)=H(y,0)$ times a cutoff equal to
one on $B_{1-\eta}^5$ and zero outside $B_1^5$ gives
\eqref{eq:qsource}, since $|\xi_z|\le C_{4552}r$ and
$|H(\xi)-H(\xi_y,0)|\le C_{4566}r$ on the support.
\end{proof}

\begin{lemma}\label{lem:qprofile}
Let $p\in\mathcal Q$ satisfy $D\equiv0$ and \eqref{eq:qslow}.
Put $w=U_p-p_2-p_3-Q$, where $Q$ is the quartic of
Lemma~\ref{lem:qfour}. Then there is a unique nonzero polynomial
$Q^\circ\in\mathcal W$, with $Q^\circ(y,0)\le0$ for every $y\in L$,
such that
\begin{equation}\label{eq:qprofile}
 \frac{\ell(r)}{r^4}w(r\,\cdot)\to Q^\circ
 \quad\text{in }L^1(B_2)\text{ as }r\downarrow0 .
\end{equation}
\end{lemma}
\begin{proof}
For $H,G\in\mathcal W$ one has
\begin{equation}\label{eq:qiso}
 \langle H,G\rangle=\frac{2\pi}{13}
 \int_{\mathbb S^4}H(y,0)G(y,0)\,dy.
\end{equation}
We prove the identity for all degrees $j\ge2$ needed below.
Let $H,G\in\mathcal H_j$, with $G$ invariant under rotations of
the two normal variables. Then
\[
 \langle H,G\rangle=2\pi\int_{B_1^5}H(y,0)G(y,0)\,dy
 =\frac{2\pi}{2j+5}\int_{\mathbb S^4}H(y,0)G(y,0)\,dy .
\]
Indeed apply Green's identity to $H$ and $G\log|z|$ on
$B_1\cap\{|z|>a\}$. There
$\Delta(G\log|z|)=2z\cdot\nabla_zG/|z|^2$ is a polynomial
homogeneous of degree $j-2$, since $G$ depends on $z$ through
$|z|^2$. Its integral against $H$ over $B_1$ vanishes by spherical
harmonic orthogonality. Thus the volume term tends to zero as
$a\downarrow0$. On the unit sphere the boundary integrand
$H\partial_\nu(G\log|z|)-G\log|z|\partial_\nu H$ equals $HG$
by homogeneity. On $|z|=a$ it is $-HG/a+O(|\log a|)$, whose
integral tends to $-2\pi\int_{B_1^5}H(y,0)G(y,0)\,dy$.
This gives the first equality, and the second follows by radial
integration. Taking $j=4$ proves \eqref{eq:qiso} by
\eqref{eq:qextension}.

For $q\in\mathcal W$ let $\mathcal A(q)\in\mathcal W$ be defined by
\[
 \langle\mathcal A(q),H\rangle
 =\frac{2\pi}{13}\int_{\mathbb S^4}(q(y,0))_+H(y,0)\,dy
 \quad\text{for }H\in\mathcal W .
\]
Green's identity with $-\Delta w=\ind_K$ gives
$\langle C'(t),H\rangle=r^{-13}\int_{K\cap B_r}H\,dX
=B(t)\int_{B_1}H\,d\nu_t$.
Indeed the radial derivative of the fourth spherical coefficient
in $r$ is $-r^{-14}\int_{K\cap B_r}H$.
By Lemma~\ref{lem:qsource}, integration in the radial variable on
$B_1^5$ and \eqref{eq:qiso},
\begin{equation}\label{eq:qode}
 tC'(t)=B(t)\bigl(-q_t+\mathcal A(q_t)+O(t^{-1/6})\bigr)
 \quad\text{for large }t.
\end{equation}
The factor $1/13$ here is $\int_0^1v^{12}\,dv$.

Set $\alpha(t)=\langle\mathcal A(q_t),q_t\rangle\ge0$ and
$\beta(t)=\langle\mathcal A(q_t),\Psi\rangle\ge0$.
Since $\Psi(y,0)=1$ on $\mathbb S^4$, finite dimensionality gives
$\|\mathcal A(q_t)\|+\alpha(t)\le C_{4567}\beta(t)$.
Differentiating the normalization in \eqref{eq:qode} yields
\[
 t\frac{d}{dt}q_t=\mathcal A(q_t)-\alpha(t)q_t+O(t^{-1/6}),
 \qquad
 t\frac{d}{dt}\langle q_t,\Psi\rangle
 \ge\beta(t)-C_{4568}t^{-1/6}
 \quad\text{for large }t,
\]
where the inequality uses \eqref{eq:qC}. As the scalar product
is bounded, $\int^\infty\beta(t)\,dt/t<\infty$.
The first identity gives finite total variation of $q_t$ at infinity.
Its limit $q_\infty$ has norm one and has nonpositive trace, since
a positive trace at any point would give a positive limit for
$\beta(t)$. Finally,
$t(d/dt)\log(tB(t))=\alpha(t)+O(t^{-1/6})$ by \eqref{eq:qode}.
Since $0\le\alpha(t)\le C_{4567}\beta(t)$ and
$\int^\infty\beta(t)\,dt/t<\infty$, $\log(tB(t))$ has a finite
limit. Hence $tB(t)\to b_\infty\in(0,\infty)$ as $t\to\infty$.
By \eqref{eq:qscaled} with $b=2$ and \eqref{eq:qC},
$\|t r^{-4}w(r\,\cdot)-tB(t)q_t\|_{L^1(B_2)}=O(a(r))$.
Since $a(r)\to0$ as $r\downarrow0$ by finiteness of the moment,
this proves \eqref{eq:qprofile} with $Q^\circ=b_\infty q_\infty$.
\end{proof}

\subsection{Variation of the parameter on $\mathcal Q$}

\begin{proposition}\label{prop:qprojection}
The parameter projection of $\mathcal Q$ has Lebesgue outer measure
zero.
\end{proposition}
\begin{proof}
We first bound the variation in the parameter. For any $p=(x,s)\in\mathcal Q$,
take $P=p_2+p_3+Q$ and $D$ from Lemma~\ref{lem:qfour} and put
$M_p(r)=\sup_{B_r}|U_p-P|$. By
\eqref{eq:qexact} and \eqref{eq:qcomplete}, the contact set is
contained in $|z|\le C_{4569}|X|^2$ near zero, also when
$D\not\equiv0$. We apply Lemma~\ref{lem:barrier-codim} with $F=L_p$, $\eta=1$
and $\chi=1/\sqrt{14}$. Since $|X\cdot n|\le\operatorname{dist}(X,L_p)$
for every unit vector $n\in L_p^\perp$, we obtain
\[
 u^t(x+X)-u^s(x+X)\ge c_p(t-s)/\ell(r)
 \quad\text{for }X\in\partial B_r,\ |X\cdot n|\ge r/\sqrt{14},
 \quad t>s
\]
for sufficiently small $r$ and $t-s$. Use the harmonic polynomial of \cite[Lemma~9.1]{FRS20},
$\psi_r(X)=1/2+(7(X\cdot n)^2-|X|^2)/r^2$.
It is harmonic, is at least $1/4$ on $B_{r/2}$ and is at most
$13/2$ on $\partial B_r$, with positive values there only on the
indicated caps. Thus on $\partial B_r$,
\[
 P(X)-M_p(r)+\frac{2c_p(t-s)}{13\ell(r)}\psi_r(X)
 \le u^t(x+X).
\]
The left side minus $u^t(x+X)$ is subharmonic in $B_r$ because
$\Delta P=1$, $\Delta\psi_r=0$ and $\Delta u^t\le1$.
The comparison therefore holds throughout $B_r$. At a zero of
$u^t(x+\cdot)$ in $B_{r/2}$, use $\psi_r\ge1/4$ and
$P\ge-C_{4512}r^5$ from \eqref{eq:qcomplete} to obtain
\begin{equation}\label{eq:qtime}
 t-s\le C_{4570}\ell(r)(r^5+M_p(r)).
\end{equation}
In particular there is at most one singular parameter above each
spatial coordinate in $\mathcal Q$, using an intermediate parameter
if needed. Subdivide into countably many pieces with uniform bounds
on the constants and radii and sufficiently small parameter and
spatial diameters. Applying \eqref{eq:qtime} at the earlier of two
pairs with $r=3|x-x'|$, we obtain a parameter modulus
$C_{4571}r^4\ell(r)$ on each piece, with the improved modulus
$C_{4572}r^5\ell(r)^{3/2}$ on pieces satisfying \eqref{eq:qfast}
with uniform constants and radii.

We use the following elementary observation. If every secant between
two spatial points on a piece makes an angle bounded away from zero
with the orthogonal complement of a fixed $k$-plane, the projection
onto the plane has a Lipschitz inverse on the projected set.
Extend the normal components of this inverse to the whole plane
by McShane's formula \cite{McShane34} as in Section~\ref{sec:intro}. It suffices that
the plane be chosen at one endpoint, with a positive lower bound for
the ratio of projected length to length, at sufficiently small
distances. Indeed one can subdivide by positive lower bounds for
this ratio and the admissible radius, cover the Grassmannian by
finitely many balls in projection norm of radius less than half the
ratio bound, and subdivide into spatial cubes of sufficiently small
diameter.

For any two pairs $p=(x,s)$, $p'=(x',t)$ with $s\le t$,
$x'-x$ belongs to the earlier contact set in centred coordinates.
The quadratic tube bound at the earlier point thus gives the preceding
observation with $k=5$. On the pieces satisfying \eqref{eq:qfast},
the improved modulus in these coordinates gives a null parameter
image by \cite[Theorem 2]{AC25}, since
$\int_0^\epsilon r^{-1}\ell(r)^{-3/10}\,dr=\infty$.
For the pairs with $D\not\equiv0$, every limiting direction of
contact points belongs to $L_p$ and is a zero of $D$, by
\eqref{eq:qexact} and \eqref{eq:qcomplete}.
Choose a unit vector $e_p\in L_p$ with $D(e_p)>0$. Both $e_p$ and
$-e_p$ are excluded. By compactness, the observation applies to
$L_p\cap e_p^\perp$ at the earlier endpoint, giving $k=4$.
The first modulus gives a null image, since
$\int_0^\epsilon r^{-1}\ell(r)^{-1/4}\,dr=\infty$.

It remains to consider the pairs satisfying $D\equiv0$ and
\eqref{eq:qslow}. We use the limiting polynomial at the later point.
For $p=(x,s)$ write the polynomial in Lemma~\ref{lem:qfour} as
$\mathcal P_p=P_p+p_{3,p}+Q_{4,p}$ and set
$R_{4,p}=U_p-\mathcal P_p$. Here $P_p$ is the quadratic blow-up, $p_{3,p}$ is the cubic term and $Q_{4,p}$ is the quartic term. Define $\mathcal P_{p'}$ and $R_{4,p'}$ analogously. Subdivide
so that their coefficients are bounded, the smaller eigenvalue of
each normal Hessian is bounded below, and $|R_{4,p}|\le C_{4573}r^4$
on $B_{4r}$ at all sufficiently small radii uniformly on the piece.
For each $p$ choose a unit vector $e_p\in L_p$ with
$Q^\circ_p(e_p)<0$, possible by \eqref{eq:qextension} and
Lemma~\ref{lem:qprofile}. By evenness and continuity, subdivide
further so that, with fixed $\epsilon,\delta>0$ on each piece,
\begin{equation}\label{eq:qcones}
 Q^\circ_p(v)\le-4\epsilon
 \quad\text{for }v\in\mathbb S^6,\quad
 \min\{|v-e_p|,|v+e_p|\}<\delta .
\end{equation}
Using \eqref{eq:qprofile}, impose also the bound
\[
 \int_{B_2}\left|\frac{\ell(r)}{r^4}R_{4,p}(rX)-Q^\circ_p(X)\right|\,dX
 \le\epsilon |B_1|
 \quad\text{for all }0<r<r_*
\]
with a common positive $r_*$. All subdivisions use countably many
bounds.

Take $p=(x,s)$ and $p'=(x',t)$ on the same piece with $s\le t$. Let $h=x'-x$, $r=|h|>0$ and $v=h/r$. The polynomial
$J(X)=\mathcal P_{p'}(X-h)-\mathcal P_p(X)$ is harmonic and satisfies
$J\ge-C_{4574}r^4$ in $B_{2r}$. Indeed, the ordering of the
solutions $u^s,u^t$ of \eqref{eq:obstacle} gives
$U_{p'}(X-h)=u^t(x+X)\ge u^s(x+X)=U_p(X)$, and the remainders
$R_{4,p'}(X-h)$ and $R_{4,p}(X)$ are both $O(r^4)$ for $X\in B_{2r}$.
Since $J(h)=-\mathcal P_p(h)\le C_{4575}r^5$ by \eqref{eq:qcomplete},
Harnack's inequality after addition of $C_{4574}r^4$ and interior
gradient estimates give
\[
 \sup_{B_r}|J|\le C_{4576}r^4,\qquad
 |\nabla J(0)|\le C_{4577}r^3 .
\]
In particular, $\nabla \mathcal P_{p'}(-h)=O(r^3)$. Writing
$-h=(y',z')$ at $p'$, the normal gradient is
$A_{p'}z'+O(r^2)$, so $|z'|\le C_{4578}r^2$.
Substituting this in the cubic derivative gives
$A_{p'}z'+b_{p'}(y')=O(r^3)$, whence
$|z'-d_{p'}(y')|\le C_{4579}r^3$.
As $D_{p'}\equiv0$, completing the square now gives
$|J(0)|=|\mathcal P_{p'}(-h)|\le C_{4580}r^5$.

Average the nonnegative increment
$J(X)+R_{4,p'}(X-h)-R_{4,p}(X)$ on $B_r$.
The mean of $J$ is $J(0)$, and the means of $Q^\circ_{p'}$
and $Q^\circ_p$ on $B_1(-v)$ and $B_1$, respectively, are
$Q^\circ_{p'}(-v)$ and zero by harmonicity. Since
$B_1(-v)\subset B_2$, the uniform integral bounds give
\[
 0\le C_{4580}r\ell(r)+Q^\circ_{p'}(-v)+2\epsilon
 \quad\text{for }0<r<r_* .
\]
Thus for all sufficiently small $r$, \eqref{eq:qcones} at $p'$
excludes both indicated neighbourhoods of $\pm e_{p'}$.
We have also proved $|\operatorname{proj}_{L_{p'}^\perp}v|
\le C_{4578}r$. Hence projection onto $L_{p'}\cap e_{p'}^\perp$
has length bounded below by a positive constant, by orthogonal
decomposition. Applying the observation at the later endpoint gives
four-dimensional Lipschitz graphs. The modulus $C_{4571}r^4\ell(r)$ deduced from
\eqref{eq:qtime} again gives a null parameter image on each graph
by \cite[Theorem 2]{AC25}. This exhausts $\mathcal Q$ by
Lemma~\ref{lem:qtail}.
\end{proof}

\subsection{The logarithmic cubic from the spherical height}
\label{sec:ordseven}

Fix $p\in\mathcal O_2$ and take $p_2,p_3$ as at the start of
Section~\ref{sec:ord}. Write $U=U_p$, $K=K_p$ and $R=U-p_2-p_3$.
Thus both bounds in \eqref{eq:cubic} hold.
Write $h(r)=\|R(r\,\cdot)\|_{L^2(\mathbb S^6)}$ and assume
$h(r)>0$ for all sufficiently small $r$.
In this subsection we use the growth bounds
\begin{equation}\label{eq:ordratios}
 c_{4601}(s/r)^{3+1/4}\le h(s)/h(r)
 \le C_{4601}(s/r)^{3-1/4}
 \quad\text{for }0<s\le r<\rho
\end{equation}
for some $\rho>0$.

For the quantitative estimate of the logarithmic cubic in
dimension six, see \cite[Lemmas~3.12--3.13]{Hu26}. We derive
the seven-dimensional estimate from \eqref{eq:ordratios} by
adapting the proof of Lemma~\ref{lem:qsource} to cubic polynomials.

\begin{proposition}\label{prop:ordseven}
Let $p\in\mathcal O_2$, take $R=U_p-p_2-p_3$ as in
\eqref{eq:cubic}, and suppose the height
$h(r)=\|R(r\,\cdot)\|_{L^2(\mathbb S^6)}$ is positive for small
$r>0$ and satisfies \eqref{eq:ordratios}. Then there exists a
nonzero homogeneous cubic $Q_0$ on $L$ such that, for
$Q(y,z)=Q_0(y)-|z|^2\Delta_y Q_0(y)/4$,
\begin{equation}\label{eq:ordconclusion}
 \left\|\frac{\ell(r)}{r^3}R(r\,\cdot)-Q\right\|_{H^1(B_2)}
 \le C_{4602}\ell(r)^{-1/6}
 \quad\text{for all sufficiently small }r>0 .
\end{equation}
\end{proposition}
\begin{proof}
Write $t=\ell(r)$ and $\mu(r)=|K\cap B_r|$.
Since $p_2+p_3\ge c_{4602}|z|^2-C_{4603}r^4$ on $B_r$, we have
$K\cap B_r\subset\{|z|\le C_{4604}r^{3/2}\}$ for small $r$.
Thus the proof of Lemma~\ref{lem:qvolume} applies. The subharmonic
functions $R_-$ and $(R-C_{4603}(8r)^4)_+$ on $B_{8r}$ are
bounded on $B_{4r}$ by $C_{4605}h(8r)$ by Poisson comparison.
By \eqref{eq:ordratios}, $h(8r)=O(h(r))$ and $r^4=o(h(r))$.
The Poisson bounds and Lemma~\ref{lem:qvolume} with $w=R$ therefore give
\begin{equation}\label{eq:ordmu}
 \sup_{B_{4r}}|R|\le C_{4606}h(r),\qquad
 \mu(r)\le C_{4607}r^5 h(r)/t
 \quad\text{for all small }r>0 .
\end{equation}

Use $\Gamma,V_a,T_{j,\xi}$ as in Section~\ref{sec:qseven} and
let $f_j$ denote the homogeneous Taylor terms of $R-V_\rho$,
decreasing $\rho$ so that \eqref{eq:ordmu} holds up to that radius.
Put
\[
 P_{<3}=\sum_{j=0}^2\left(f_j+\int_{K\cap B_\rho}T_{j,\xi}\,d\xi\right),
 \qquad
 B_{3,r}=f_3+\int_{K\cap(B_\rho\setminus B_{4r})}T_{3,\xi}\,d\xi .
\]
By $\mu(r)=O(r^8)$, the first integrals converge absolutely and
$\|B_{3,r}\|=O(t)$. The Taylor decomposition gives
\begin{equation}\label{eq:ordsplit}
 \sup_{B_{2r}}|R-P_{<3}-B_{3,r}-V_{4r}|
 +\fint_{\partial B_r}V_{4r}\le C_{4608}h(r)/t .
\end{equation}
Indeed, by \eqref{eq:ordmu} the spherical average is at most
$C_{4609}r^{-5}\mu(4r)\le C_{4610}h(r)/t$.
On the inner annuli of radii $s=2^{-i}4r$ for $i\ge0$, the
degree $j\le2$ terms cost at most
$C_{4611}(r/s)^j h(s)/\ell(s)$ each. Their sum is
$O(h(r)/t)$ by \eqref{eq:ordratios}, since $j<3-1/4$.
On each outer annulus $s<|\xi|\le 2s$, $s=2^i4r$, the fourth-order
error costs at most $C_{4612}(r/s)^4 h(2s)/\ell(2s)$ for
$2s<\rho$. For $2s\le\sqrt r$ this gives a geometric sum with
ratio $2^{-3/4}$ after factoring out $C_{4613}h(r)/t$.
For $2s>\sqrt r$ the sum is $O(r^{3/8}h(r))$, apart from the
last truncated annulus which contributes $O(r^4)$.
The regular Taylor error $O(r^4)$ also satisfies the stated bound.
Thus \eqref{eq:ordsplit} holds, and averaging there on $\partial B_r$
gives $\fint_{\partial B_r}|P_{<3}|=o(r^2)$, whence $P_{<3}=0$.

Let $\mathcal W_3\subset\mathcal H_3$ be the orthogonal complement
of the cubics vanishing on $L$. Averaging in the two normal variables
as in \eqref{eq:qextension} shows that its elements have the form of
$Q$ in the statement. Define
\[
 C_3(t)=r^{-3}\Pi_{\mathcal W_3}[R(r\,\cdot)],\qquad
 b(t)=\|C_3(t)\|,\qquad q_t=C_3(t)/b(t)
\]
where the last expression is used when $b(t)>0$.
Projection of \eqref{eq:ordsplit} onto $\mathcal H_3$ bounds the
difference between the cubic projection of $R(r\,\cdot)$ and
$r^3B_{3,r}$ by $C_{4614}h(r)/t$, by equivalence of polynomial norms.
The component of $R(r\,\cdot)$ in $\mathcal V_3$ has norm
$O(r^{7/2})$ by \eqref{eq:cubic}. As
$\mathcal H_3=\mathcal W_3\oplus\mathcal V_3$, it follows that
$\|r^3B_{3,r}-r^3C_3(t)\|\le C_{4616}h(r)/t$, since
$r^{7/2}=o(h(r)/t)$ by \eqref{eq:ordratios}.

The $L^1(\mathbb S^6)$ distance between $R(r\,\cdot)$ and
$r^3C_3(t)$ is therefore $O(h(r)/t)$ by \eqref{eq:ordsplit}.
Both are bounded by $C_{4617}h(r)$ on the sphere, the latter by
finite dimensionality and the $L^2$ projection bound. Hence the
squared $L^2$ distance is $O(h(r)^2/t)$. By orthogonality this
distance squared equals $h(r)^2-r^6b(t)^2$, which gives
\begin{equation}\label{eq:ordnorm}
 r^3 b(t)/h(r)=1+O(t^{-1})\quad\text{as }t\to\infty .
\end{equation}
In particular $q_t$ is defined for all large $t$.

Put $\delta=(h(r)/r^2)^{1/2}$, $\Lambda=2\log(1/\delta)$,
$d\nu=\delta^{-2}\ind_{r^{-1}K\cap B_4}\,dX$ and $V=\Gamma*\nu$.
By \eqref{eq:ordratios}, $\Lambda$ is comparable to $t$ and
$r/\delta=O(r^{3/8})$. By \eqref{eq:ordmu} the support of $\nu$
lies in $|z|\le C_{4618}\delta$ and its mass is $O(1/t)$.
Equations \eqref{eq:ordsplit} and \eqref{eq:ordnorm} give
\begin{equation}\label{eq:ordV}
 R(rX)/h(r)=q_t(X)+V(X)+O(t^{-1})
 \quad\text{for }X\in B_2 .
\end{equation}
We claim that for each unit $H\in\mathcal W_3$,
\begin{equation}\label{eq:ordsource}
 \Lambda\int_{B_1}H\,d\nu
 =4\pi\int_{B_1^5} H(y,0)(-q_t(y,0))_+\,dy+O(t^{-1/6}).
\end{equation}
Here the error is uniform in $H$. We verify the changes in
Lemma~\ref{lem:qsource}. On $z=0$, $U\ge0$ and $p_2+p_3=0$, so
$V(y,0)\ge(-q_t(y,0))_+-C_{4619}/t$ for $|y|<3/2$.
On the support in $B_2$, the contact bound for $R$ and
\eqref{eq:ordratios} give
$V(y,z)\le(-q_t(y,0))_++C_{4620}(r^4/h(r)+\delta+t^{-1})$.
The same division at tangential distance $t^{-1/6}$ as in
\eqref{eq:qvalue} gives
$V(y,0)=(-q_t(y,0))_++O(t^{-1/6})$ for $|y|\le5/4$.
In the proof of \eqref{eq:qfubini} take the graph identically zero
and split the kernel at $\delta$ and $1$. The principal coefficient
is $\log(1/\delta)/(2\pi)=\Lambda/(4\pi)$.
The set $|\xi_z|<\delta e^{-v}$ has $\nu$-measure at most
$\min\{C_{4621}/t,C_{4622}e^{-2v}\}$ for $v>0$.
The error is thus again $O(\|F\|_*\log t/t)$ for Lipschitz tests.
Approximating the ball by the same cutoffs of width $t^{-1/6}$
proves \eqref{eq:ordsource}.

Both $H(y,0)$ and $q_t(y,0)$ are odd, so the term involving
$H(y,0)|q_t(y,0)|$ integrates to zero. Applying the Green identity
in the proof of \eqref{eq:qiso} with $j=3$ and $G=q_t$ gives
\[
 4\pi\int_{B_1^5}H(y,0)(-q_t(y,0))_+\,dy
 =-2\pi\int_{B_1^5}H(y,0)q_t(y,0)\,dy=-\langle H,q_t\rangle .
\]
Green's identity, now for $H\in\mathcal W_3$, therefore gives
\[
 \langle C_3'(t),H\rangle
 =\frac{h(r)}{r^3}\int_{B_1}H\,d\nu,\qquad
 \|\Lambda C_3'(t)+C_3(t)\|
 \le C_{4623}b(t)t^{-1/6}
 \quad\text{for large }t ,
\]
where \eqref{eq:ordnorm} was used in the second estimate.
As $\Lambda$ is comparable to $t$, we first obtain
$|(\log b)'|\le C_{4624}/t$.
Thus $\log b(t)=O(\log t)$ and
$\Lambda=t-\log b(t)+O(t^{-1})=t+O(\log t)$.
Consequently $Z(t)=tC_3(t)$ satisfies
$\|Z'(t)\|\le C_{4625}t^{-7/6}\|Z(t)\|$. Integrating the
corresponding inequalities for $\log\|Z(t)\|$ gives upper and
positive lower bounds for $\|Z(t)\|$. Integration of the derivative
then gives a nonzero $Q\in\mathcal W_3$ with
$\|Z(t)-Q\|\le C_{4626}t^{-1/6}$.

Finally $V$ is uniformly bounded in $B_2$ by \eqref{eq:ordmu}
and \eqref{eq:ordV}. Its integral there is $O(1/t)$ by integration
of the kernel, so $\int_{B_2}V^2\le C_{4627}/t$. Testing
$-\Delta V=\nu$ with $V$ times a squared cutoff gives
$\int_{B_{3/2}}|\nabla V|^2\le C_{4628}/t$.
In $B_2$ both $R(r\,\cdot)/h(r)$ and $V$ have negative Laplacian
$\nu$, since $r^2/h(r)=\delta^{-2}$. Thus the error in
\eqref{eq:ordV} is harmonic there, and interior estimates bound
its $H^1(B_1)$ norm by $O(1/t)$. Equations \eqref{eq:ordnorm} and
\eqref{eq:ordV} now give \eqref{eq:ordconclusion} first on $B_1$.
Applying the estimate at $2r$ and using homogeneity of $Q$ and
$\ell(r)/\ell(2r)=1+O(1/t)$ proves the result on $B_2$.
\end{proof}

\subsection{Tangential derivatives of the logarithmic cubic}
\label{sec:logseven}

Fix a singular pair $p=(x,s)$ of rank two. Write
$U(X)=U_p(X)=u^s(x+X)$, $K=K_p=\{U=0\}$ and
$X=(y,z)\in L\times L^\perp$, where $L$ is the five-dimensional
kernel of the quadratic blow-up. Let $A$ be the restriction of
its Hessian to $L^\perp$, and set $P_2(X)=z^{\mathsf T}Az/2$.
Write $\ell(r)=\log(1/r)$ for $0<r<1$. Let $\mathcal L_3$ be
the set of these pairs at which there exist a homogeneous harmonic
cubic $P_3$ vanishing on $L$, a cubic $q$ and constants
$\delta>0$, $C_1>0$ satisfying the following conditions. With
$R=U-P_2-P_3$ one has
\begin{equation}\label{lg:exp}
 \left\|\frac{\ell(r)}{r^3}R(r\,\cdot)-q\right\|_{H^1(B_2)}
 \le C_1\ell(r)^{-\delta}
 \quad\text{for all sufficiently small }r>0,
\end{equation}
where $q_0$ is a nonzero homogeneous cubic polynomial on $L$ and
\begin{equation}\label{lg:q}
 q(y,z)=q_0(y)-\tfrac14|z|^2\Delta_yq_0(y)
 \quad\text{for }(y,z)\in L\times L^\perp.
\end{equation}
By \eqref{lg:exp}, $r^{-3}(U-P_2)(r\,\cdot)\to P_3$ in
$H^1(B_2)$ as $r\downarrow0$. With $P_3$ fixed, the limit of
$\ell(r)R(r\,\cdot)/r^3$ in the same space determines $q$ uniquely. Define
\[
 S=\{e\in L:\partial_e q_0=0\},\qquad
 [f]_r=\left(\fint_{B_r}|f|^2\right)^{1/2}.
\]
We attach the subscript $p$ when more than one centre is involved.

The estimate needed in directions $e\in S$ is of higher order
than the logarithmic error in \eqref{lg:exp}. We derive it by
testing the Laplacian of a directional derivative against quadratic
and cubic harmonics. The precise coefficient in the quadratic estimate
comes from the part of the kernel $L$ on which $q_0$ is negative.

\paragraph{Harmonic approximation and spherical moments.}

Completing the square gives $P_2+P_3\ge -C_2r^4$ on $B_r$.
Since $\Delta R=-\ind_K$ and $R\le C_2r^4$ on $K\cap B_r$,
the functions $(-R)_+$ and $(R-C_2r^4)_+$ are subharmonic in $B_r$. By \eqref{lg:exp} and the submean inequality,
\begin{equation}\label{lg:tube}
 \sup_{B_r}|R|\le C_3r^3/\ell(r),\qquad
 K\cap B_r\subset\{|z|^2\le C_4r^3/\ell(r)\}
 \quad\text{for all sufficiently small }r.
\end{equation}
For the second bound use $P_2+P_3\ge c_1|z|^2-C_5r^4$ with
$c_1>0$. Every cluster point of $r^{-1}K$ in a fixed bounded
ball lies in $\{(y,0):q_0(y)\le0\}$. Indeed,
$\ell(r)R(r\,\cdot)/r^3$ is superharmonic and converges in
$L^2$ on every fixed ball to $q$ by \eqref{lg:exp} and scaling.
If $X_i\in r_i^{-1}K$, $r_i\downarrow0$ and $X_i\to X$, the
supermean inequality on balls of fixed radius centred at $X_i$
and the mean value property of $q$ give
$\liminf_{i\to\infty}\ell(r_i)R(r_iX_i)/r_i^3\ge q(X)$.
The contact bound gives the upper bound $C_6r_i\ell(r_i)\to0$.

We use the following observation for functions harmonic outside
a narrow tube. In the statement, balls lie in $\R^7$ and the last
two coordinates are denoted by $z$.

\begin{lemma}\label{lg:compact}
Let $F_i$ be continuous on $B_1$ with bounded $L^2(B_1)$ norms.
Suppose $F_i$ is harmonic outside a relatively closed set
$E_i\subset\{|z|\le d_i\}$, where $d_i\downarrow0$.
Suppose that $(F_i-b_i)_+$ and $(-F_i-b_i)_+$ are subharmonic
on $B_1$ for some $b_i\ge0$ tending to zero. Then a subsequence
of $F_i$ converges in $L^2_{\rm loc}(B_1)$ to a harmonic function.
\end{lemma}
\begin{proof}
By the submean inequality the functions are locally uniformly bounded.
Interior estimates give local uniform convergence off $\{z=0\}$
along a subsequence. The limit is locally bounded, hence extends
harmonically over $\{z=0\}$. To see this directly, in any smaller ball
take the harmonic extension of the bounded boundary values of the
limit, with arbitrary bounded values on the plane. In $|z|>d$
the absolute difference is bounded by a constant times
$\log(2/|z|)/\log(2/d)$ by the maximum principle. Let $d\downarrow0$.
Dominated convergence now gives the asserted convergence.
\end{proof}

Fix $p=(x,s)\in\mathcal L_3$ and $0<\rho_p<1-|x|$. Let
$V\in C^{0,1}_{\rm loc}(B_{\rho_p})$ solve $\Delta V=0$ in
$B_{\rho_p}\setminus K_p$ and satisfy
\begin{equation}\label{lg:kdata}
 |V|\le C_7r^3/\ell(r)\quad\text{on } K_p\cap B_r
 \quad\text{for all sufficiently small }r.
\end{equation}
For $j\in\{2,3\}$ let $\mathcal H_j$ be the space of harmonic
homogeneous polynomials of degree $j$ on $\R^7$, with inner product
$\langle\cdot,\cdot\rangle$ and norm $\|\cdot\|$ in
$L^2(\mathbb S^6)$. Fix a nonnegative smooth function $\xi$ supported
in $(1/2,1)$ with integral one. Define $\mathfrak c_j(r)\in\mathcal H_j$ by
\begin{equation}\label{lg:mom}
 \langle \mathfrak c_j(r),Q\rangle=
 \int_{1/2}^1\xi(a)(ar)^{-j}
 \int_{\mathbb S^6} V(ar\theta)Q(\theta)\,d\theta\,da
 \quad\text{for }Q\in\mathcal H_j.
\end{equation}
Put
$\chi_j(X)=\int_{|X|}^\infty\xi(a)a^{-5-2j}\,da$.
For every sufficiently small $r>0$ we have
\begin{equation}\label{lg:green}
 r\langle \mathfrak c_j'(r),Q\rangle
 =r^{-j}\langle \Delta_X[V(r\,\cdot)],\chi_j Q\rangle
 \quad\text{for }Q\in\mathcal H_j.
\end{equation}
Here the right side is a distributional pairing. To verify
the formula, put $s=|X|$, $k_j(s)=s^{-6-2j}\xi(s)$ and
$v_r(X)=V(rX)$. The left side of \eqref{lg:mom} equals
$r^{-j}\int v_r k_j Q$. After the change of variables $Y=rX$
the kernel is smooth in $r$ and supported on a moving annulus.
Differentiating that kernel and returning to $X$ gives
\[
 r\langle\mathfrak c'_j(r),Q\rangle
 =r^{-j}\int v_r\big(-(7+2j)k_j-sk'_j\big)Q .
\]
Since $\chi'_j=-s k_j$ and $Q$ is harmonic of degree $j$,
$\Delta(\chi_jQ)=(\chi_j''+(6+2j)\chi_j'/s)Q$ equals the
factor multiplying $v_r$ inside the integral. This proves
\eqref{lg:green}, since $\chi_jQ$ is smooth even at zero.

\begin{lemma}\label{lg:flux}
Let $p\in\mathcal L_3$ and $j\in\{2,3\}$. Suppose $V$ is locally
Lipschitz near zero, harmonic off $K_p$ and satisfies \eqref{lg:kdata}.
Let $r_i\downarrow0$, $a_i>0$ and
$r_i^3/(a_i\ell(r_i))\to0$. Assume
$V(r_i\,\cdot)/a_i\to Q$ locally in $L^2(\R^7)$ with
$Q\in\mathcal H_j$. Then the vectors
$\ell(r_i)r_i^{j+1}\mathfrak c_j'(r_i)/a_i$ are bounded. Every limit $D$
of these vectors satisfies
\[
 \langle D,Q\rangle\ge0,
 \qquad
 \langle D,Q\rangle\le\|Q\|^2\quad\text{if }j=2 .
\]
\end{lemma}
\begin{proof}
Write $r=r_i$, $\ell=\ell(r)$, $v=V(r\,\cdot)/a_i$ and
$E=r^{-1}K$. By \eqref{lg:kdata}, $v=o(1)$ on $E\cap B_4$.
Truncating above and below these boundary values and applying the
submean inequality bounds $v$ uniformly in $B_3$. Let $H$ be the
harmonic extension to $B_2$ of $v$ on $\partial B_2$ and set $w=v-H$.
By \eqref{lg:tube}, $E\cap B_2\subset\{|z|<d/2\}$ for
$d=C_8\sqrt r$ with $C_8$ fixed and large. Comparison with the
harmonic logarithm gives
\[
 |w(y,z)|\le C_9\frac{\log(3/|z|)}{\log(3/d)}
 \quad\text{for }(y,z)\in B_2,\quad |z|\ge d .
\]
Thus $w\to0$ in $L^2(B_2)$ and $H\to Q$ uniformly on $B_{3/2}$.

Let $m(y,\rho)$ be the average of $w(y,\cdot)$ on the circle
of radius $\rho$ in $L^\perp$. For $|y|<1$ every weak star limit
$m_0$ in $L^\infty(B_1^5)$ of $m(\cdot,d)$ satisfies
\begin{equation}\label{lg:sign}
 \min\{0,-Q(y,0)\}\le m_0(y)\le\max\{0,-Q(y,0)\},\qquad
 m_0(y)=0\quad\text{if }q_0(y)>0
\end{equation}
almost everywhere. Indeed, on $E$ within a fixed distance $t<1/8$
of $(y,0)$, $w=-Q(y,0)+O(t)+o(1)$ uniformly. The positive part of
$w$ above the larger of zero and this upper bound is subharmonic
there. The submean inequality at $(y,d\theta)$ with radius $t/2$
and $\|w\|_{L^2(B_2)}\to0$ give the upper estimate on letting
$i\to\infty$ and then $t\downarrow0$. Apply the same argument to
$-w$ for the lower estimate. Near each compact subset of
$\{(y,0):q_0(y)>0\}$, the sets $E$ are eventually empty, by the
observation following \eqref{lg:tube}. Interior estimates give the
last assertion.

For $\psi\in C_c^\infty(B_1)$ put $f(y)=\psi(y,0)$.
Let $\varphi(z)$ equal one on $|z|\le d$, zero on
$|z|\ge1/2$, and $\log(1/(2|z|))/\log(1/(2d))$ in between.
The distribution $\Delta v=\Delta w$ belongs locally to $H^{-1}$
since $V$ is locally Lipschitz. Thus we may pair it with
$f\varphi\in H^1_0(B_{3/2})$. Since $\Delta w$ is supported on $E$, we obtain
\begin{equation}\label{lg:test}
 \begin{aligned}
 \langle\Delta v,\psi\rangle
 &=\langle\Delta w,f\varphi\rangle+O_\psi(d)\\
 &=\frac{2\pi}{\log(1/(2d))}
    \int f(y)\{m(y,1/2)-m(y,d)\}\,dy
      +\int w\varphi\Delta_y f+O_\psi(d).
 \end{aligned}
\end{equation}
For the first line let $\zeta_d$ be a smooth cutoff in $z$
equal to one on $|z|\le d/2$ and supported in $|z|<d$, with
derivatives of orders $k=1,2$ bounded by $C_{39}d^{-k}$.
The difference $\psi-f\varphi-\zeta_d(\psi-f)$ is supported
away from $E$ and hence pairs to zero with $\Delta w$ by
$H^1$ approximation. Since $\psi-f=O_\psi(|z|)$,
$\Delta(\zeta_d(\psi-f))=O_\psi(1/d)$ on a set of volume
$O(d^2)$. Integration against the bounded function $w$ gives
the stated error. The second line follows
by integration on the normal annulus, or by smoothing $\varphi$
at the two radii, where $w$ is harmonic. The logarithmic bound gives
$m(y,1/2)=O(1/\ell)$ and $\|\varphi\|_{L^2(B_{1/2}^2)}=O(1/\ell)$.
Since $\|w\|_{L^2(B_2)}\to0$, Cauchy--Schwarz gives
$\ell\int w\varphi\Delta_y f=o(1)$. Also $\ell d\to0$ and
$\ell/\log(1/(2d))\to2$. Thus along any subsequence on which
$m(\cdot,d)$ converges in the weak star topology to $m_0$,
\[
 \ell\langle\Delta v,\psi\rangle
 \to -4\pi\int f(y)m_0(y)\,dy.
\]
The circle averages are uniformly bounded, so every subsequence
has a further subsequence with such a weak star limit. Testing
with $\psi=\chi_j P$ for $P$ in a basis of $\mathcal H_j$ in
\eqref{lg:green} therefore proves boundedness of the vectors.
For any subsequence defining a limit $D$, pass to such a further
subsequence. Taking $P=Q$ and using \eqref{lg:sign} gives
\[
 0\le\langle D,Q\rangle
 \le4\pi\int_{\{q_0<0\}}\chi_j(y,0)Q(y,0)^2\,dy.
\]
Here the zero set of the nonzero polynomial $q_0$ has measure zero.
As $q_0$ is odd, the last integral including its factor equals
$2\pi(5+2j)^{-1}\int_{\mathbb S^4}Q(y,0)^2\,dy$ by radial
integration and the definition of $\chi_j$.

Let $\overline Q$ be the average of $Q$ over rotations of $z$.
It has the same trace as $Q$ on $L$, and averaging is an orthogonal
projection in $L^2(\mathbb S^6)$. The Green identity proved with
\eqref{eq:qiso}, applied to $H=G=\overline Q$, gives
\[
 \frac{2\pi}{5+2j}\int_{\mathbb S^4} Q(y,0)^2\,dy
 =\|\overline Q\|^2\le\|Q\|^2 .
\]
In particular this yields the asserted upper bound for $j=2$.
\end{proof}

\begin{lemma}\label{lg:gain}
Let $p\in\mathcal L_3$ and let $V$ be locally Lipschitz near
zero and harmonic off $K_p$. Assume \eqref{lg:kdata} and
$[V]_r=O(r^2\ell(r)^{-1-\alpha})$ for some $\alpha>0$.
Then, for every $\varepsilon>0$,
\[
 [V]_r\le C_{11}(\varepsilon)r^3\ell(r)^\varepsilon
 \quad\text{for all sufficiently small }r.
\]
\end{lemma}
\begin{proof}
Write $F(r)=[V]_r$. For $\beta=3/2,5/2$, at every sufficiently
small radius one has
\begin{equation}\label{lg:prop}
 F(r/2)>2^{-\beta}F(r)+r^3
 \quad\Longrightarrow\quad
 F(r/4)>2^{-\beta}F(r/2)+(r/2)^3 .
\end{equation}
Otherwise take radii tending to zero and divide $V(r\,\cdot)$
by $F(r/2)>r^3$. By \eqref{lg:kdata} the two truncations of
Lemma~\ref{lg:compact} are subharmonic with $b_i\to0$.
Pass to a subsequence with $r^3/F(r/2)\to\eta\in[0,1]$
and $V(r\,\cdot)/F(r/2)\to Z$ in $L^2_{\rm loc}(B_1)$.
The function $Z$ is harmonic. Lower semicontinuity on $B_1$
and strong convergence on the two smaller balls give
\[
 [Z]_1\le 2^\beta(1-\eta),\quad [Z]_{1/2}=1,\quad
 [Z]_{1/4}\le2^{-\beta}+\eta/8 .
\]
The orthogonal expansion of $Z$ in homogeneous harmonics gives
$[Z]_{1/2}^2\le[Z]_1[Z]_{1/4}$ by Cauchy--Schwarz, with equality
only for a single degree. Hence
$1\le(1-\eta)(1+2^{\beta-3}\eta)\le1$, so $\eta=0$ and the
degree must be $\beta$, a contradiction.

For $\beta=3/2$ the premise of \eqref{lg:prop} contradicts the
assumed decay by iteration. Suppose it holds for $\beta=5/2$ at a
small radius $r_0$. Along $r_k=2^{-k}r_0$ it then holds for all $k$,
and $F(r_k)\ge c_2r_k^{5/2}$ for some $c_2>0$.
Since $s^7 F(s)^2$ is nondecreasing, comparison with neighbouring
dyadic radii gives $F(r)\ge c_3 r^{5/2}$ for $0<r<r_0$.
The same comparison using the premise along the dyadic sequence
gives $F(2^m r)\le C_{12}2^{5m/2}F(r)$ for all integers $m\ge0$
with $2^m r\le r_0$. Iterating the reverse weak inequality for
$\beta=3/2$ gives
$F(2^{-m}r)\le C_{13}2^{-3m/2}(F(r)+r^3)$.

By Lemma~\ref{lg:compact}, every sequence $r\downarrow0$ has a
subsequence on which $V(r\,\cdot)/F(r)$ converges locally in $L^2$
to an entire harmonic function $Q$ with $[Q]_1=1$. The inward bound gives $[Q]_{2^{-m}}=O(2^{-3m/2})$ and the
outward bound gives $[Q]_{2^m}=O(2^{5m/2})$ as $m\to\infty$.
By orthogonality in the harmonic expansion these exclude degrees
below two and above two, respectively. Thus $Q\in\mathcal H_2$.
By \eqref{lg:mom}, $r^2\mathfrak c_2(r)/F(r)\to Q$ on this subsequence.
Thus $\mathfrak c_2(r)\ne0$ for all small $r$. To pass from
Lemma~\ref{lg:flux} to the derivative of the norm, write
$P_i=r_i^j\mathfrak c_j(r_i)/a_i$ and
$D_i=\ell(r_i)r_i^{j+1}\mathfrak c'_j(r_i)/a_i$. Whenever
$P_i\ne0$ one has
\[
 \left.\ell(r_i)r_i\frac{d}{dr}\log\|\mathfrak c_j(r)\|
 \right|_{r=r_i}=\frac{\langle D_i,P_i\rangle}{\|P_i\|^2}.
\]
For $j=2$ take $a_i=F(r_i)\ge c_3r_i^{5/2}$, so
$r_i^3/(a_i\ell(r_i))\to0$. Along the selected subsequence
$P_i\to Q\ne0$. The upper bound in Lemma~\ref{lg:flux}
for every limit of $D_i$ therefore gives
\[
 \limsup_{r\downarrow0}
 \ell(r)r\frac{d}{dr}\log\|\mathfrak c_2(r)\|\le1.
\]
Integration with the upper bound $1+\alpha/2$ yields
$\|\mathfrak c_2(r)\|\ge c_4\ell(r)^{-1-\alpha/2}$ for some $c_4>0$.
But \eqref{lg:mom} and Cauchy--Schwarz give
$\|\mathfrak c_2(r)\|=O(r^{-2}F(r))=O(\ell(r)^{-1-\alpha})$,
contradicting this lower bound.
Consequently
\begin{equation}\label{lg:inward}
 F(r/2)\le2^{-5/2}F(r)+r^3
 \quad\text{for all sufficiently small }r .
\end{equation}

Fix $\varepsilon>0$ and take $r_0$ small enough for
\eqref{lg:inward}. Set $G(r)=F(r)/(r^3\ell(r)^\varepsilon)$ and
$J(r)=\|\mathfrak c_3(r)\|/\ell(r)^\varepsilon$. If $G$ is unbounded,
consider radii $r_i\downarrow0$ such that $G(r_i)\to\infty$ and
$G(r_i)=\max_{[r_i,r_0]}G$. For any sequence of such radii the
functions $V(r_i\,\cdot)/F(r_i)$ have subsequential entire harmonic
limits by Lemma~\ref{lg:compact}. The bounds
\[
 F(2^m r_i)\le 2^{3m}F(r_i),\qquad
 F(2^{-m}r_i)\le C_{14}2^{-5m/2}(F(r_i)+r_i^3)
\]
for $m\ge0$ with $2^m r_i\le r_0$ follow from maximality and
\eqref{lg:inward}. Thus every limit is a cubic $Q$ with $[Q]_1=1$.
By \eqref{lg:mom}, $J(r_i)/G(r_i)$ stays bounded away from zero.
In particular, $J$ is also unbounded, and
\begin{equation}\label{lg:records}
 \max_{[r,r_0]}G\le C_{15}\bigl(1+\max_{[r,r_0]}J\bigr)
 \quad\text{for }0<r<r_0,
\end{equation}
since any maximizer of $G$ on the interval is a maximizer on
the interval from that point to $r_0$.

Now choose $s_i\downarrow0$ with $J(s_i)=\max_{[s_i,r_0]}J\to\infty$.
Normalize by $a_i=s_i^3\|\mathfrak c_3(s_i)\|$. By
\eqref{lg:records}, $G(\rho)\le C_{15}(1+J(s_i))$ on $[s_i,r_0]$.
Since $\ell(\rho)\le\ell(s_i)$ there, we obtain
\[
 F(\rho)\le C_{40}(\rho/s_i)^3a_i\quad\text{for }s_i\le\rho\le r_0,\qquad
 F(2^{-m}s_i)\le C_{41}2^{-5m/2}a_i\quad\text{for }m\ge0,
\]
where the second estimate follows by iteration of \eqref{lg:inward}
and $s_i^3=o(a_i)$. Hence any subsequence has a further subsequence
on which $V(s_i\,\cdot)/a_i$ converges locally in $L^2$ to a
homogeneous harmonic cubic $Q$. By \eqref{lg:mom},
$\mathfrak c_3(s_i)/\|\mathfrak c_3(s_i)\|\to Q$, so $\|Q\|=1$.
Applying Lemma~\ref{lg:flux} on these subsequences gives
\[
 \liminf_{i\to\infty}\ell(s_i)s_i
 \left.\frac{d}{dr}\log\|\mathfrak c_3(r)\|\right|_{r=s_i}\ge0 .
\]
On the other hand $J'(s_i)\le0$ implies that the expression inside
the limit is at most $-\varepsilon$. This contradiction proves
the bound on $G$.
\end{proof}

\begin{proposition}\label{lg:direction}
At every $p\in\mathcal L_3$ and for every $\varepsilon>0$,
\begin{equation}\label{lg:deriv}
 [\partial_e R]_r\le C_{16}(p,\varepsilon)|e|r^3\ell(r)^\varepsilon
 \quad\text{for }e\in S_p\text{ and all sufficiently small }r.
\end{equation}
\end{proposition}
\begin{proof}
Take a unit vector $e\in S_p$. Since $P_3$ vanishes on $L$, write
$\partial_eP_3=z\cdot By+Q_2(z)$ with $B:L\to L^\perp$ linear
and $Q_2$ a harmonic quadratic polynomial on $L^\perp$.
Define $D=A^{-1}B$ and the skew-symmetric map
$J(y,z)=(-D^{\mathsf T}z,Dy)$. Set
\[
 V=\partial_e U-(JX)\cdot\nabla U-Q_2(z).
\]
The local $C^{1,1}$ regularity of $U$ makes $V$ locally
Lipschitz. In $\{U>0\}$ we have $\Delta U=1$ and $\Delta Q_2=0$.
Since the rotation field commutes with the Laplacian, $\Delta V=0$
there. On $K$ one has $V=-Q_2(z)$ by $\nabla U=0$, and hence
\eqref{lg:kdata} follows from \eqref{lg:tube}. Since
$(JX)\cdot\nabla P_2=z\cdot By$, we have
$V=\partial_eR-(JX)\cdot\nabla(P_3+R)$.
The second term has quadratic mean $O(r^3)$ by \eqref{lg:exp}.
In view of \eqref{lg:q}, $\partial_eq=0$, and therefore
$[V]_r=O(r^2\ell(r)^{-1-\delta})$ by \eqref{lg:exp}.
Applying Lemma~\ref{lg:gain} and then taking an orthonormal basis
of $S_p$ proves \eqref{lg:deriv}.
\end{proof}

\subsection{Variation of the parameter on $\mathcal L_3$}

Take $p=(x,s)$ and $p'=(x',t)$ in $\mathcal L_3$ with $s\le t$.
Put
\[
 d=x'-x,\quad r=|d|,\quad
 b=\Pi_{L_p\cap S_p^\perp}d,\quad
 T(X)=u^t(x+X)-u^s(x+X),\quad M(r)=\sup_{B_r}T.
\]
Here $\Pi_W$ denotes orthogonal projection onto a subspace $W$.
Define the positive number
\[
 \sigma_p=\min_{e\in L_p\cap S_p^\perp,\ |e|=1}
            \|\partial_e q_{0,p}\|_{L^2(B_1\cap L_p)},
\]
where the integral uses five-dimensional volume.
It is positive by the definition of $S_p$ and compactness.
Fix $0<\varepsilon<1$. Divide $\mathcal L_3$ into countably many
pieces on which the centres and parameters stay in compact subsets,
the smaller eigenvalue of $A$, $\delta$ and $\sigma_p$ have positive
lower bounds, the coefficients of $P_3$ and $q$ are bounded, and
\eqref{lg:exp}, \eqref{lg:tube} and \eqref{lg:deriv} hold with
common constants and radii. All norms of homogeneous polynomials
below are spherical $L^2$ norms.

\begin{proposition}\label{lg:pair}
Fix $0<\varepsilon<1$. On each piece of $\mathcal L_3$ chosen
above for this $\varepsilon$, there are $C_{17},r_0>0$ such that
for all $p=(x,s)$ and $p'=(x',t)$ in
that piece with $s\le t$ and $r=|x'-x|$,
\begin{equation}\label{lg:pairineq}
 M(r)+\frac{|b|r^2}{\ell(r)}
 \le C_{17}r^4\ell(r)^\varepsilon
 \quad\text{for }0<r<r_0.
\end{equation}
\end{proposition}
\begin{proof}
For this proof write $P=P_2+P_3$ for the polynomials at $p$ and
use a prime to indicate the corresponding quantities at $p'$.
By ordering, $P'_2(X)-P_2(d+X)\ge-C_{18}r^3$ in $B_{3r}$.
This harmonic polynomial is nonpositive at zero. After adding
$C_{18}r^3$, Harnack's inequality bounds it in $B_{2r}$ by
$C_{19}r^3$. The linear and quadratic coefficients therefore give
\begin{equation}\label{lg:align}
 |\Pi_{L^\perp}d|\le C_{20}r^2,\qquad
 \|D^2P'_2-D^2P_2\|\le C_{21}r .
\end{equation}
In particular $\|\Pi_L-\Pi_{L'}\|\le C_{22}r$ by the lower
eigenvalue bound. Rotating in the principal two-planes gives an
orthogonal map $O$ with $OL=L'$ and $\|O-I\|\le C_{23}r$.

Suppose \eqref{lg:pairineq} fails, and take a sequence of pairs
with $r\downarrow0$ and
\[
 m=\max\{M(r),|b|r^2/\ell(r)\},\qquad
 m/(r^4\ell(r)^\varepsilon)\to\infty .
\]
Suppressing indices, rotate coordinates so that $L$ is fixed.
We claim that, along a subsequence, $T(r\,\cdot)/m$ converges
in $L^2_{\rm loc}(\R^7)$ to a constant $c\ge0$. Indeed, ordering and \eqref{eq:obstacle} give $T\ge0$ and
$\Delta T(X)=\ind_{K_s}(x+X)-\ind_{K_t}(x+X)\ge0$
almost everywhere. Thus $T$ is subharmonic near zero and harmonic
off $K=K_p$. For a unit normal $n$ to $L$
put $g(\rho)=T(\rho n)$. By Harnack's inequality along the normal
ray $g(2\rho)\le C_{24}g(\rho)$ uniformly at small radii.
By \eqref{lg:tube} the region
$B_{3\rho/2}\cap\{|z|\ge\eta\rho\}$ can be joined to $\rho n$
by a uniformly bounded chain of balls in $B_{2\rho}\setminus K$
for any fixed $0<\eta<1/4$ and sufficiently small $\rho$.
Here we use the connectedness of the complement of a disk in
the two-dimensional normal variables. By the submean inequality
on balls of radius $\rho/2$ and the relative volume of the tube,
\[
 M(\rho)\le C_{25}(\eta) g(\rho)+C_{26}\eta^2 M(2\rho).
\]
Put $\vartheta=C_{26}\eta^2<\min\{2^{-5},1/(2C_{24})\}$,
choosing $\eta$ sufficiently small. Fix a common small $\rho_*>0$
on the piece and take $k$ such that $\rho_*/2<2^k\rho\le\rho_*$.
Iteration gives
\[
 M(\rho)\le C_{25}(\eta)g(\rho)
       \sum_{j=0}^{k-1}(\vartheta C_{24})^j
       +\vartheta^k M(2^k\rho)
 \le C_{27}g(\rho)+C_{28}\rho^5 .
\]
The final bound uses uniform boundedness of the family on compact
sets. For fixed $A\ge1$ take an integer $l$ with $A\le2^l<2A$.
Then $M(Ar)\le M(2^lr)\le C_{29}(A)m$, since
$g(2^lr)\le C_{24}^l g(r)$, $g(r)\le M(r)$ and $r^5=o(m)$.
On each fixed $B_A$, $T(r\,\cdot)/m$ is nonnegative and
subharmonic, and it is harmonic off $r^{-1}K$. The normal width
of $r^{-1}K\cap B_A$ is $O_A(\sqrt r)$ by \eqref{lg:tube}.
Thus Lemma~\ref{lg:compact} applies with $b_i=0$ after rescaling
each ball. A diagonal subsequence yields a nonnegative entire
harmonic limit, hence a constant
$c$ by Liouville's theorem. If $c=0$, the submean inequality on
$B_2$ for $T(r\,\cdot)/m$ gives $M(r)/m\to0$.

Write
\[
 Z(X)=R'(OX)-R(X),\qquad
 J(X)=P(d+OX)-P'(OX).
\]
Thus
\begin{equation}\label{lg:Z}
 Z(X)=T(d+OX)+J(X)+R(d+OX)-R(X).
\end{equation}
We have, for each fixed $A\ge1$,
\begin{equation}\label{lg:shift}
 [R(d+O\,\cdot)-R(b+\cdot)]_{Ar}
       \le C_{30}(A)r^4\ell(r)^\varepsilon .
\end{equation}
Indeed, translating by $\Pi_S d$ costs at most
$C_{31}(A)r^4\ell(r)^\varepsilon$ by integration of
\eqref{lg:deriv} along segments. The normal translation and the
rotation displace points by $O_A(r^2)$ by \eqref{lg:align}.
Integration along the interpolating affine maps, whose Jacobians
are bounded away from zero, costs $O_A(r^4/\ell(r))$ by
\eqref{lg:exp}. Also, by the same integration applied to
$R(X)-r^3q(X/r)/\ell(r)$ at scale $r$,
\begin{equation}\label{lg:b}
 \left[ R(b+\cdot)-R-
 \frac{r^3}{\ell(r)}\{q((b+\cdot)/r)-q(\cdot/r)\}\right]_{Ar}
 \le C_{32}(A)|b|r^2\ell(r)^{-1-\alpha}
\end{equation}
with a common $0<\alpha\le\min\{1,\delta\}$. Here the estimate
on any fixed rescaled ball follows from \eqref{lg:exp} at a
constant multiple of $r$.

The cubic part $J_3=P_3\circ O-P'_3\circ O$ of $J$ cancels after the following subtraction. Put $W=Z-J_3$, so that
\[
 W=U'\circ O-U-(P'_2\circ O-P_2)-(P_3\circ O-P_3).
\]
On $E=(K\cup O^{-1}K')\cap B_\rho$ one has
$|z|\le C_{33}\rho^{3/2}$ by \eqref{lg:tube}.
The quadratic $P'_2\circ O-P_2$ depends only on $z$ and
its coefficients are $O(r)$ by \eqref{lg:align}. Since
$\|O-I\|=O(r)$, we obtain
\begin{equation}\label{lg:defect}
 |P'_2\circ O-P_2|+|P_3\circ O-P_3|
 \le C_{34} r\rho^3=\eta^2 m(\rho/r)^3
 \quad\text{on }E,\quad 0<\rho\le r ,
\end{equation}
where $\eta=(C_{34}r^4/m)^{1/2}\to0$.
Since $\Delta W=\ind_K-\ind_{O^{-1}K'}$, on the set
where $W>\eta^2 m(\rho/r)^3$ the difference $U'\circ O-U$
is positive at every point of $E$, hence $\Delta W\ge0$ there.
The analogous inequality holds for $-W$. Thus the two truncations
of Lemma~\ref{lg:compact} are subharmonic with the bound in
\eqref{lg:defect}.

It follows that for all large sequence indices,
\begin{equation}\label{lg:zin}
 [W]_{\rho/2}\le 2^{-5/2}[W]_\rho+\eta m(\rho/r)^3
 \quad\text{for }0<\rho\le r .
\end{equation}
Indeed, if the strict reverse inequality at $\rho$ failed to
propagate to $\rho/2$ along a subsequence, divide
$W(\rho\,\cdot)$ by $[W]_{\rho/2}>\eta m(\rho/r)^3$.
The normalized truncation bound is at most $\eta\to0$ and
Lemma~\ref{lg:compact} applies. The contradiction in the proof of
\eqref{lg:prop} applies with exponent $5/2$ and error
$\eta m(\rho/r)^3$, which decreases by the factor $1/8$ on halving
$\rho$. Thus any strict reverse inequality propagates to all
smaller dyadic radii. This contradicts $[W]_a=O(a^3)$ as
$a\downarrow0$ for the fixed pair of centres by \eqref{lg:exp}.

Set $J_{\le2}=J-J_3$. By \eqref{lg:align} and the vanishing of
each cubic on its own kernel,
\begin{equation}\label{lg:j}
 \sup_{L\cap B_r}|J_{\le2}|\le C_{35}r^4.
\end{equation}
In fact both $d+OX$ and $OX$ have normal component of order
$O(r^2)$ relative to $L$ when $X\in L\cap B_r$, and $OX\in L'$.
The quadratic part is then $O(r^4)$ and each cubic has at least one
normal factor.

We claim $[J_{\le2}]_r=O(m)$. Otherwise divide
\eqref{lg:Z}, after subtracting $J_3$, by $[J_{\le2}]_r$
along a subsequence on which $[J_{\le2}]_r/m\to\infty$.
In view of \eqref{lg:shift}, \eqref{lg:b} and the bound for $M(2r)$,
the normalized functions $W(r\,\cdot)/[J_{\le2}]_r$ converge
in $L^2(B_1)$ along a further subsequence to a polynomial of degree
at most two with unit quadratic mean. Iteration of \eqref{lg:zin}
gives decay of its quadratic mean at least as fast as $2^{-5k/2}$
at radii $2^{-k}$, which is impossible.

Passing to a further subsequence we may now assume
\[
 J_{\le2}(r\,\cdot)/m\to J_*,\qquad q\to q_*,\qquad
 b/r\to v,\qquad |b|r^2/(m\ell(r))\to\lambda .
\]
By \eqref{lg:j}, $J_*|_L=0$. If $b\ne0$ along the subsequence,
take $b/|b|\to e$ and put
$F(X)=\int_0^1\partial_e q_*(X+\tau v)\,d\tau$.
If $b=0$ throughout, put $F=0$, in which case $\lambda=0$.
The local $L^2$ convergence of the increments to the constant $c$
and \eqref{lg:shift}--\eqref{lg:b} in \eqref{lg:Z} yield
\[
 W(r\,\cdot)/m\to c+J_*+\lambda F
 \quad\text{in }L^2(B_1).
\]
Indeed the translated and rotated increments converge on $B_1$
by the convergence on $B_2$, and the finite difference of $q$ is
the integral of its derivative along the segment. The limit has
degree at most two, so \eqref{lg:zin} again makes it identically
zero. If $\lambda>0$, the quadratic part of its restriction to $L$
is $\lambda\partial_e(q_*|_L)$, which is nonzero by the uniform
lower bound for $\sigma_p$. Thus $\lambda=0$, and restriction to
$L$ gives $c=0$. This implies $M(r)/m\to0$, contradicting the
definition of $m$.
\end{proof}

\begin{proposition}\label{lg:null}
The projection $\pi_x\mathcal L_3$ is covered by countably many
four-dimensional Lipschitz graphs, and
$\LL^1(\pi_t\mathcal L_3)=0$.
\end{proposition}
\begin{proof}
On each piece used in Proposition~\ref{lg:pair} the earlier
centre satisfies, by \eqref{lg:pairineq} and \eqref{lg:align},
\[
 \operatorname{dist}(x'-x,S_p)
 \le C_{36}r^2\ell(r)^{1+\varepsilon}
 \quad\text{for small }r=|x'-x|>0 .
\]
Since $q_{0,p}\ne0$, $\dim S_p\le4$. Choose a four-plane
containing $S_p$ at each pair and partition according to a finite
cover of the Grassmannian by balls of radius $1/8$ in projection
norm. On sufficiently small spatial cubes the component of every
secant normal to the fixed centre plane has length at most half
the secant length, using the earlier of its two endpoints.
On each such piece the inverse of the projection is Lipschitz.
Extending its normal components to the fixed four-plane as in
Section~\ref{sec:intro} gives the required graphs.

At the earlier centre, \eqref{lg:tube} gives a contact tube of
radius $C_{37}|X|^{3/2}$ about $L$. Lemma~\ref{lem:barrier-codim} with
$F=L$, $\eta=1/2$ and $\chi=1/2$ gives
\[
 M(r)\ge c_p(t-s)\ell(r)^{-2}
 \quad\text{for }0<r<r_p,\quad 0<t-s<h_p,
\]
with $c_p,r_p,h_p>0$, by evaluating on a normal ray at radius
$r/2$. Restrict these constants from below by countably many
positive bounds and partition the spatial cubes and parameter
intervals further so that the inequalities apply. For a common
spatial centre the parameter is unique, since otherwise the same
lower bound for an intermediate increment would contradict quadratic
growth of $u^t$ at $x=x'\in\Sigma^t$. By
\eqref{lg:pairineq} the resulting parameter function on each graph
has modulus $C_{38}r^4\ell(r)^{2+\varepsilon}$ in the graph
coordinates. By \cite[Theorem 2]{AC25} its image has Lebesgue
measure zero, since
$\int_0^{r_0}dr/(r\ell(r)^{(2+\varepsilon)/4})=\infty$.
Taking the countable union proves the assertion.
\end{proof}

\section{Polynomial approximation at rank one}\label{sec:polynomial-rank-one}
\subsection{Bounds from the truncated frequency}
Fix $p=(x_0,s)\in\mathcal T_j$, $j\ge2$. In the coordinates of
Section~\ref{sec:odd-rank-one}, let $u(X)=u^s(x_0+X)$, where
$u^s$ solves \eqref{eq:obstacle} in $B_1$. Set $K=\{u=0\}$ and
$v=u-P_j$ in the translated domain. Denote the quotient defining
$\lambda_j$ by $\phi^\gamma(r)=(D_v(r)+\gamma r^{2\gamma})/
(h_v(r)^2+r^{2\gamma})$. We use only $j\le\gamma<j+2$, the range in
\cite[Proposition 4.2 and Remark 5.2]{FZ25}. In this range the limit
$L_\gamma=\phi^\gamma(0+)$ exists and $L_\gamma\le\gamma$.
Since $D_v(r)\ge0$ and $h_v(r)=o(r^j)$, we have
$\phi^j(r)\ge j/(1+h_v(r)^2/r^{2j})\to j$ as $r\downarrow0$.
Hence $L_j\ge j$.
Thus $j\le\lambda_j\le j+2$. For $j=2$, in fact $\lambda_2>2$.
If $v$ vanishes near zero then $\lambda_2=4$. Otherwise
$\Phi_p>2$ by \cite[Proposition 3.9(b)]{FRS20}, and
$L_3\ge\min\{3,\Phi_p\}$ since the quotient is a weighted
average of $3$ and the ordinary frequency. We claim that whenever
$j\le b<j+2$ and $b\le\lambda_j$,
\begin{equation}\label{eq:odd-growth}
 \sup_{B_r}|v|\le C_{301}r^b
 \quad\text{for all sufficiently small }r>0.
\end{equation}
First suppose $b<\lambda_j$. Choose $\gamma$ with $L_\gamma>b$.
By \cite[Corollary 4.3]{FZ25}, $h_v(r)^2+r^{2\gamma}=O(r^{2b})$.
Integration in the radius gives $\fint_{B_{2r}}v^2=O(r^{2b})$.
On $K\cap B_{2r}$ one has $v=-P_j\le C_{302}r^{j+2}$ by
\eqref{eq:odd-square}. Thus $(v-C_{302}r^{j+2})_+$ and $v_-$ are
subharmonic in $B_{2r}$, since $-\Delta v=\ind_K$.
The submean inequality proves \eqref{eq:odd-growth} in this case.

Suppose $k=\lambda_j<j+2$. We first show
\begin{equation}\label{eq:odd-low-growth}
 \lim_{r\downarrow0}\frac{r^{k+\delta}}{h_v(r)}=0
 \quad\text{for every }\delta>0.
\end{equation}
Choose $k<\gamma<\min\{k+\delta,j+2\}$ and $k<a<\gamma$.
Since $L_\gamma\le k$, at small radii
$\gamma r^{2\gamma}\le a(h_v(r)^2+r^{2\gamma})$.
Thus $h_v(r)^2\ge(\gamma/a-1)r^{2\gamma}$, which proves
\eqref{eq:odd-low-growth} since $\gamma<k+\delta$.
For each $k<\gamma<j+2$, \eqref{eq:odd-low-growth} with
$\delta=\gamma-k$ gives $r^{2\gamma}/h_v(r)^2\to0$ as $r\downarrow0$.
Hence $D_v(r)/h_v(r)^2$ tends to the same limit $\tau=L_\gamma\le k$
for every such $\gamma$.

We verify that $\tau=k$, as in \cite[Lemma 5.6]{FZ25}.
Choose $b\in[j,k]$ so close to $k$ that
$b+\min\{2b-2,j+2\}>2k$, taking $b<k$ if $k>j$.
This is possible since $k>2$ and $k<j+2$. We already have
$\sup_{B_r}|v|=O(r^b)$, using the definition of $\mathcal T_j$
when $b=j=k$. We apply the barrier and cutoff test in the proof of
Lemma~\ref{lem:exact-grad} to the solution $u$ of
\eqref{eq:obstacle} and its remainder $v=u-P_j$, for which
$-\Delta v=\ind_K$. These arguments use the growth bound at
exponent $b$ and \eqref{eq:odd-square}. They give
\[
 |A_j|=O(r^{b-1})\text{ on }K\cap B_r,\qquad
 |K\cap B_r|=O(r^{n+b-2}).
\]
Hence $|v|=O(r^{2b-2}+r^{j+2})$ on $K\cap B_r$.
The choice of $b$ gives
$r^{2-n}\int_{K\cap B_r}|v|=O(r^{b+\min\{2b-2,j+2\}})=o(h_v(r)^2)$
by \eqref{eq:odd-low-growth}. Green's formula therefore gives
\[
 \frac{rh_v'(r)}{h_v(r)}
 =\frac{D_v(r)-r^{2-n}\int_{K\cap B_r}v}{h_v(r)^2}
 \to \tau .
\]
If $\tau<k$, take $\tau<a<b'<k$. Integration gives $h_v(r)\ge c_1r^a$,
contradicting $h_v(r)=O(r^{b'})$ when $b'\ge j$ and
$h_v(r)=o(r^j)$ otherwise. Thus $\tau=k$. For $k<\gamma<j+2$, the height estimate used in the case
$b<\lambda_j$ now applies with $L_\gamma=k$. The resulting bound
$h_v(r)^2+r^{2\gamma}=O(r^{2k})$ and the submean inequality for
the two truncations of $v$ prove \eqref{eq:odd-growth} at $b=k$. In particular, when
$k<j+2$ the quotient with $\gamma=j+2$ also tends to $k$ by
\eqref{eq:odd-low-growth}, so including this endpoint would
leave the supremum unchanged.

For $j\ge3$ and $k\le j+1$, \cite[Proposition 5.9 and Remark 5.10]{FZ25} at
this fixed centre now give, along a subsequence of each $r_i\downarrow0$,
convergence of $v(r_i\,\cdot)/h_v(r_i)$ locally uniformly and strongly
in $H^1_{\rm loc}$ to a $k$-homogeneous solution of
\eqref{eq:signorini} in $\R^7$ with thin plane $L$ and
$L^2(\mathbb S^6)$ norm one. If $k<j+1$, the limit is even in $z$.

For $j=2$ and $2<k\le3$ we have proved that the ordinary frequency
tends to $k$. Apply \cite[Proposition~3.9(b)]{FRS20} to obtain the
following convergence along a subsequence of any $r_i\downarrow0$.
The functions $w_i=v(r_i\,\cdot)/h_v(r_i)$ satisfy
$-\Delta w_i=r_i^2\ind_{r_i^{-1}K}/h_v(r_i)$ on every fixed
ball for all sufficiently large $i$. They converge locally uniformly
and weakly in $H^1_{\rm loc}$ to a $k$-homogeneous solution $q$ of
\eqref{eq:signorini} in $\R^7$ with thin plane $L$ and
$\|q\|_{L^2(\mathbb S^6)}=1$. We show that the convergence
in $H^1_{\rm loc}$ is strong. For a compact set $E$, choose a smooth compactly supported
$\eta\ge0$ equal to one near $E$. Then
$(-\Delta w_i)(E)\le-\int w_i\Delta\eta$ is uniformly bounded
for large $i$ by local uniform convergence. The same estimate
applies to $-\Delta q$.
For a smooth cutoff $\chi$ of compact support, testing the
difference equation with $\chi^2(w_i-q)$ gives
\[
 \int\chi^2|\nabla(w_i-q)|^2
 \le 2\|w_i-q\|_{L^\infty(\operatorname{supp}\chi)}
       \int\chi^2\,d(-\Delta w_i-\Delta q)
       +4\int|w_i-q|^2|\nabla\chi|^2 .
\]
The test is justified by approximation in $H^1$ and uniformly on
the support. Both terms tend to zero. When $2<k<3$, the odd part
of $q$ across $L$ is harmonic by reflection, hence zero by
nonintegral homogeneity.

We shall also use the following implication from
\cite[Lemma~5.8]{FZ25},
\begin{equation}\label{eq:poly-next}
 \lambda_j>j+1\quad\Longrightarrow\quad
 p\in\mathcal T_{j+1}\quad\text{with }p_{j+1}=0
\end{equation}
for the pair $p$ under consideration, including $\lambda_j=j+2$.
Indeed, take $j+1<b<\lambda_j$ and choose $\gamma$ with
$L_\gamma>b$. Then $D_v(r)=O(r^{2b})$ by boundedness of
$\phi^\gamma$ and \eqref{eq:odd-growth}. These bounds give
$r^{-j-1}v(r\,\cdot)\to0$ locally uniformly and strongly in
$H^1_{\rm loc}$, proving \eqref{eq:poly-next}.

To apply these estimates at an arbitrary centre, choose $B_\rho$
inside the translated domain and set $u_\rho(X)=\rho^{-2}u(\rho X)$
for $X\in B_1$. Since $\Delta u_\rho(X)=(\Delta u)(\rho X)$
almost everywhere and $u_\rho\ge0$, $u_\rho$ solves
\eqref{eq:obstacle} in $B_1$. Denote its polynomials by
$p_{i,\rho}$, $A_{j,\rho}$ and $P_{j,\rho}$. By uniqueness in the
polynomial recursion,
\[
 p_{i,\rho}=\rho^{i-2}p_i,\quad
 A_{j,\rho}(X)=\rho^{-1}A_j(\rho X),\quad
 P_{j,\rho}(X)=\rho^{-2}P_j(\rho X)
 \quad\text{for }3\le i\le j .
\]
The last two identities also hold for $j=2$.
In the quotient for $u_\rho$ at radius $r/\rho$, multiplication
of numerator and denominator by $\rho^4$ gives the quotient
for $u$ at radius $r$ with $r^{2\gamma}$ replaced throughout by
$\rho^{4-2\gamma}r^{2\gamma}$. In this paragraph let $\lambda_j$
denote the supremum of the limits computed for $u_\rho$.
If $\gamma<\lambda_j$, choose $\gamma<b<\lambda_j$. Then
$h_v^2+D_v=O(r^{2b})$ by \eqref{eq:odd-growth} and boundedness
of $\phi^b$. Thus the limit is $\gamma$. For $\gamma>\lambda_j$
the truncation is negligible by \eqref{eq:odd-low-growth}.
When $\gamma=\lambda_j<j+2$, the quotient is a weighted average
of $D_v(r)/h_v(r)^2$ and $\gamma$. The first tends to $\lambda_j$
and the second equals $\lambda_j$, irrespective of the fixed
factor $\rho^{4-2\gamma}$ in the second weight.
This proves invariance of all the limits used above.

\subsection{Normal displacement of the contact set}

For each $j\ge2$, the zero set of $A_j$ is a graph near zero
since $\partial_z A_j(0)=1$. On this graph $u-A_j^2/2=u\ge0$.
In $\{u>0\}$ the recursion gives
$\Delta(u-A_j^2/2)=O(|X|^j)$.

\begin{lemma}\label{lem:exact-grad}
Let $u\in C^{1,1}_{\rm loc}(B_{r_0})$ solve \eqref{eq:obstacle} in $B_{r_0}$ and put
$K=\{u=0\}$. Let $j\ge2$ and
$j\le b<j+2$. Take $A_j,P_j$ from the recursion
\eqref{eq:odd-square} with $L=\{z=0\}$ and set $v=u-P_j$.
Suppose $\sup_{B_r}|v|\le C_{1001}r^b$ for
$0<r<r_0$. Then
\begin{equation}\label{eq:seven-gradient}
 \sup_{K\cap B_r}|A_j|+\sup_{B_r}|\nabla v|\le C_{1002}r^{b-1}
 \quad\text{for }0<r<r_1.
\end{equation}
If $3\le b\le j+1$, then for each $0<r<r_1$ there is a solution $V$
of \eqref{eq:signorini} in $B_{4r}$ with thin plane $L$ such that
\begin{equation}\label{eq:seven-replace}
 \sup_{B_{4r}}|V-v|\le C_{1003} r^{b+1}.
\end{equation}
The constants and radii are uniform for bounded polynomial coefficients,
fixed $j,b$, bounded $C_{1001}$ and a positive lower bound on $r_0$.
\end{lemma}

\begin{proof}
Write $A=A_j$ and $W=u-A^2/2$. By \eqref{eq:odd-square} and the
order of the polynomial remainder,
\[
 |W|\le C_{1004}r^b,\qquad
 \Delta W\le C_{1005}r^j
 \quad\text{in }B_{8r},
\]
where the second inequality holds in distributions. For $X=(y,z)\in B_r$,
choose $Z=(y,z_0)$ with $A(Z)=0$. For small $r$ we have
$|z_0|\le C_{1006}r^2$, $|X-Z|\le2|A(X)|$ and $X\in B_{2r}(Z)$.
On either side of the graph use $s=A$ or $s=-A$ so that $s>0$.
Consider
\[
 \phi(Y)=C_{1007}r^b
 \left(-C_{1008}\frac{s(Y)}r-\frac{|Y-Z|^2}{r^2}
                 +4n\frac{s(Y)^2}{r^2}\right)
 \quad\text{for }Y\in B_{2r}(Z)\cap\{s>0\}.
\]
Take $C_{1008}$ large enough that $4n s/r\le C_{1008}$ throughout
this set, and then take $4C_{1007}>C_{1004}$. On the spherical
boundary we have $\phi\le W$, and the same holds on $s=0$ since
$W=u$ there. As $|\nabla s|^2=1+O(r)$ and $\Delta s=O(1)$,
we have $\Delta\phi\ge n C_{1007}r^{b-2}\ge\Delta W$ for small $r$.
Comparison at $X$ yields
\[
 W(X)\ge-C_{1009}r^{b-1}|A(X)|\quad\text{for }X\in B_r.
\]
Since $W=-A^2/2$ on $K$, this proves the first bound in
\eqref{eq:seven-gradient}. In particular, $\nabla u=0$ on $K$ and
$\nabla P_j=A\nabla A+O(r^{j+1})$ give the same bound for $|\nabla v|$
on $K\cap B_r$.

Testing $-\Delta v=\ind_K$ with a cutoff equal to one on $B_{2r}$
and supported in $B_{4r}$ gives $|K\cap B_{2r}|\le C_{1010}r^{n+b-2}$.
Testing next with $v$ times a squared cutoff in $B_{2r}$ gives
\[
 \int_{B_{3r/2}}|\nabla v|^2
 \le C_{1011}\left(r^{-2}\int_{B_{2r}}v^2+
                      |K\cap B_{2r}|\sup_{B_{2r}}|v|\right)
 \le C_{1012}r^{n+2b-2}.
\]
To pass from the contact set to the ball we use the truncation
of derivatives from \cite[proof of Lemma~3.6]{FZ25}.
For a unit vector $e$, the function
$(|\partial_e v|-C_{1013}r^{b-1})_+$ is continuous and subharmonic
in $B_{3r/2}$ for $C_{1013}$ sufficiently large. Indeed it vanishes
on $K$ by the contact estimate at radius $2r$ and is subharmonic
wherever it is positive by harmonicity of $v$ off $K$. Its submean
inequality gives the second bound in \eqref{eq:seven-gradient}.

For \eqref{eq:seven-replace} we adapt the comparison with a
Signorini solution in \cite[Section~4.1]{Kim26}. Suppose
$3\le b\le j+1$ and apply \eqref{eq:seven-gradient} at radius $6r$. On $K\cap B_{4r}$ we have $|z|\le C_{1014}r^2$
and $|v|\le C_{1015}(r^{2b-2}+r^{j+2})\le C_{1016}r^{b+1}$.
On the graph $A=0$ in $B_{6r}$, $v=u+O(r^{j+2})$ by
\eqref{eq:odd-square}. Each point of $L\cap\overline B_{4r}$ lies
within vertical distance $O(r^2)$ of this graph. Integrating the
gradient bound \eqref{eq:seven-gradient} along the vertical segment
gives $v\ge-C_{1017}r^{b+1}$ on $L\cap\overline B_{4r}$.
Set $U=v+C_{1017}r^{b+1}$ and let $V$ minimize the Dirichlet
integral in $B_{4r}$ with boundary values $U$ and nonnegative trace
on $L$. Since $U\ge0$ on $L$, $\min\{U,V\}$ is admissible.
Writing $\eta=(V-U)_+\in H^1_0(B_{4r})$, the variational
inequality gives $\int\nabla V\cdot\nabla\eta\le0$, while
superharmonicity gives $\int\nabla U\cdot\nabla\eta\ge0$.
Thus $\int|\nabla\eta|^2=0$, so $V\le U$.
In either half-ball, comparison with the harmonic function
$-C_{1018}r^{b-1}|z|$ gives $V\ge-C_{1018}r^{b-1}|z|$, since
the same inequality for $U$ follows by vertical integration from
$L$. Thus $U-V\le C_{1019}r^{b+1}$ on $K$. Since $U-V$ is
subharmonic off $K$ and has zero boundary data, the same bound
holds throughout the ball. This proves \eqref{eq:seven-replace}.
The odd part of $V$ across $L$ is harmonic by odd variations and
has zero trace on $L$. Thus the even part solves \eqref{eq:signorini}
in $B_{4r}$ with thin plane $L$ and spherical trace equal to the
even part of $U$.
\end{proof}

\subsection{Nonharmonic cubic limits}\label{sec:branches}
For the error after the cubic expansion we follow the moment
argument of \cite[Section~8.1]{Hu26}. The comparison with the sum
of two squared positive parts in \eqref{eq:branches-model} and
the resulting quartic approximation follow
\cite[Section~8.2]{Hu26}. For the cubic classification and the
comparison at a nonharmonic cubic, see also
\cite[Lemma~5.2]{FRS20} and \cite[Section~3]{Kim26}, respectively.
\paragraph{The error after the cubic term.}

Fix $(x_0,s)\in\mathcal N$. Write $u(X)=u^s(x_0+X)$ for the
translate of the solution $u^s$ of \eqref{eq:obstacle}. Use coordinates
$X=(y,z)\in\mathbb R^6\times\mathbb R$ in which $p_2=z^2/2$.
Write $L=\{z=0\}$, $K=\{u=0\}$ and $G_0(y)=u(y,0)$.
For each symmetric $6\times6$ matrix $B$ put
\[
 H_B(y,z)=-|z|\left(y^{\mathsf T}By-\frac{\tr B}{3}z^2\right).
\]
Thus $H_B$ is harmonic in each open half-space, with distributional
Laplacian $-2y^{\mathsf T}By\,\mathcal H^6\lfloor L$.
Let $Q$ be the locally uniform limit of
$r^{-3}(u-p_2)(r\,\cdot)$ as $r\downarrow0$. Local uniform convergence gives $\sup_{B_r}|u-p_2|=O(r^3)$,
so Lemma~\ref{lem:exact-grad} applies with $j=2$ and $b=3$. By
\eqref{eq:seven-gradient} these rescalings are locally uniformly
Lipschitz and $|z|\le C_{501}r^2$ on $K\cap B_r$.
In particular $Q\in H^1_{\rm loc}$, $Q\ge0$ on $L$ and
$\Delta Q\le0$ in distributions. The quadratic blow-up gives
harmonicity of $Q$ off $L$. Near a point of $L$ where $Q>0$,
local uniform convergence gives $u(r\,\cdot)>p_2(r\,\cdot)$
for all small $r$, so $Q$ is harmonic there as well.
Thus $Q$ solves \eqref{eq:signorini} in $\R^7$ with thin plane $L$.

The cubic classification \cite[Lemma~5.2]{FRS20},
\cite[Proposition~2.4]{FZ25} now gives $Q=p+H_A$, where $p$
is a homogeneous harmonic cubic odd in $z$ and $A$ is a
nonzero positive semidefinite matrix. Put
\[
 R=u-p_2-p-H_A,\qquad F(r)=r^{-3}\sup_{B_r}|R|.
\]
Then $F(r)\to0$ as $r\downarrow0$. Since
$|p|+|H_A|\le C_{500}r^2|z|$ on $B_r$, the bound for $z$ yields
\begin{equation}\label{eq:nonh-slab}
 K\cap B_r\subset\{|z|\le C_{501}r^2\},\qquad
 |R|\le C_{502}r^4\quad\text{on } K\cap B_r
\end{equation}
for all sufficiently small $r$. In particular, both
$(R-C_{502}r^4)_+$ and $(-R-C_{502}r^4)_+$ are subharmonic
in $B_r$. Indeed,
\[
 \Delta R=-\mathbf1_K+2y^{\mathsf T}Ay\,\mathcal H^6\lfloor L .
\]
The first truncation vanishes on $K$ by \eqref{eq:nonh-slab},
and the second vanishes on $L$ because $R(y,0)=G_0(y)\ge0$.
In each case the assertion follows by extension from the positivity
set.

For a symmetric matrix $B$ we estimate $G_0(r_iY_i)$ when
$r_i\downarrow0$, $Y_i\to Y$ and
$Y^{\mathsf T}BY>0$. The constant in the trace bound is independent
of the size of the neighbourhood on which this inequality holds.
\begin{lemma}\label{lem:nonh-trace-test}
At the fixed pair $(x_0,s)\in\mathcal N$, let $u(X)=u^s(x_0+X)$.
Then $u$ solves
\eqref{eq:obstacle} in $B_1-x_0$ with cubic limit $p+H_A$
after subtraction of $p_2$. Set $G_0(y)=u(y,0)$.
Let $A_0=0$ or $A_0=A$, and let $B$ be symmetric.
Suppose that $r_i\downarrow0$, $0<\theta_i\le1$, $Y_i\to Y$ in
$\overline{B_1^6}$, $Y^{\mathsf T}BY>0$, and
\[
 \left\|r_i^{-2}u(r_i\,\cdot)-p_2-r_i(p+H_{A_0}+\theta_i H_B)
      \right\|_{L^\infty(B_2)}=o(r_i\theta_i).
\]
Then $G_0(r_iY_i)\le C_{503}r_i^4$ for all sufficiently large $i$,
where $C_{503}$ depends only on $p$ and $A$.
\end{lemma}
\begin{proof}
Choose $0<b<1/2$ and $c>0$ such that
$H_B(y,z)\le-c|z|$ on $B_b((Y_i,0))$ for all large $i$.
This follows from the formula for $H_B$ and the strict inequality
at $Y$. Choose $\kappa>0$ so small that $7\kappa b<c$. On the
boundary of that ball,
\[
 \kappa(|y-Y_i|^2-6z^2)-H_B(y,z)
 \ge\kappa b^2-7\kappa z^2+c|z|\ge\kappa b^2 .
\]
Consequently
\[
 P_i=p_2+r_i(p+H_{A_0})+
        \kappa r_i\theta_i(|y-Y_i|^2-6z^2)+C_{503}r_i^2
\]
dominates $r_i^{-2}u(r_i\,\cdot)$ on the spherical boundary for
large $i$. For large $i$ we have $6\kappa r_i\theta_i\le1/4$. Since
$|p+H_{A_0}|\le C_{504}|z|$ on $B_2$, completion of the square
then gives $P_i\ge0$ throughout the ball with $C_{503}$ depending
only on $p$ and $A$.
Since $A_0$ is positive semidefinite, $\Delta P_i\le1$ in
distributions. In $B_b((Y_i,0))$ the function
$r_i^{-2}u(r_i\,\cdot)$ solves \eqref{eq:obstacle}. Its
difference from $P_i$ is subharmonic where the rescaled solution is positive
and nonpositive on the boundary of its positive phase in the ball
and on the sphere. Hence $r_i^{-2}u(r_i\,\cdot)\le P_i$.
Evaluation at $(Y_i,0)$ proves the estimate.
\end{proof}

Equip the space of symmetric matrices with the inner product
$\langle B,C\rangle_* =\int_{\mathbb S^6}H_B H_C$, and denote
its norm by $|\cdot|_*$. This is an inner product since $H_B$ determines
$B$. Define the matrix $M(r)$ and the scalar $D(r)$ by
\[
 \begin{aligned}
 \langle M(r),B\rangle_*
   &=r^{-3}\int_{\mathbb S^6} R(r\theta)H_B(\theta)\,dS_\theta,\\
 D(r)&=2\int_0^r s^{-12}\int_{B_s^6}G_0(y)|y|^2\,dy\,ds .
 \end{aligned}
\]
The following calculation proves the finiteness of this integral.
For each fixed symmetric $B$, Green's identity gives
\begin{equation}\label{eq:nonh-moment}
 \frac{d}{dr}\langle M(r),B\rangle_*
 =2r^{-12}\int_{B_r^6}G_0(y)y^{\mathsf T}By\,dy
      -r^{-12}\int_{K\cap B_r}H_B(X)\,dX .
\end{equation}
One may apply Green's identity in the two half-balls and add.
The boundary contribution of $\Delta R$ on $L$ vanishes because
$H_B|_L=0$. By \eqref{eq:nonh-slab}, $|K\cap B_r|\le C_{505}r^8$
and $|H_B|\le C_{506}|B|_*r^4$ there. Hence the last term in
\eqref{eq:nonh-moment} is bounded by $C_{507}|B|_*$.
Since $M(r)\to0$ as $r\downarrow0$, the choice $B=I_6$ proves
finiteness of $D(r)$ and
\begin{equation}\label{eq:nonh-controls}
 D(r)\le C_{508}(|M(r)|_*+r),\qquad
 |M(r)|_*\le C_{509}(D(r)+r),\qquad
 |M(r)|_*\le C_{510} F(r).
\end{equation}
The second bound follows by integrating \eqref{eq:nonh-moment}
and using $|y^{\mathsf T}By|\le C_{511}|B|_*|y|^2$.
For any harmonic homogeneous cubic $Q$ odd in $z$, the same
calculation has no term from $\Delta Q$, and $Q|_L=0$ removes
the measure on $L$. Since $|Q|=O(r^2|z|)=O(r^4)$ on $K\cap B_r$,
the radial derivative of the moment is bounded. The moment tends
to zero with $F(r)$, so integration from zero gives
\begin{equation}\label{eq:nonh-odd}
 \left|r^{-3}\int_{\mathbb S^6}R(r\theta)Q(\theta)\,dS_\theta\right|
 \le C_{512}(Q) r .
\end{equation}

\begin{lemma}\label{lem:nonh-compactness}
At the fixed pair in $\mathcal N$, take $R=u-p_2-p-H_A$
and $F(r)=r^{-3}\sup_{B_r}|R|$.
Let $0<\beta<1$. Suppose $r_i\downarrow0$, $r_i/F(r_i)\to0$, and,
for fixed $r_0,C_{513}>0$,
\[
 F(s)\le C_{513}F(r_i)\max\{1,(s/r_i)^\beta\}
 \quad\text{for }0<s<r_0.
\]
After passing to a subsequence there is a symmetric matrix $B$ with
$\sup_{B_1}|H_B|=1$ such that
\[
 \frac{R(r_i\,\cdot)}{r_i^3 F(r_i)}\to H_B
 \quad\text{locally uniformly in }\mathbb R^7,\qquad
 \frac{M(r_i)}{F(r_i)}\to B.
\]
\end{lemma}
\begin{proof}
Write $v_i=R(r_i\,\cdot)/(r_i^3 F(r_i))$. On every fixed ball
$B_S$ these functions are bounded, and
$(\pm v_i-C_{502}S^4r_i/F(r_i))_+$ are nonnegative subharmonic
functions for large $i$. Testing the subharmonic inequality with
the product of the truncation and a squared cutoff gives uniform
interior $H^1$ bounds for the truncations. Their difference differs
uniformly from $v_i$ by a quantity tending to zero.
A diagonal choice over positive integers $S$ gives a subsequence
along which the differences of the truncations converge weakly in
$H^1_{\rm loc}(B_S)$ and strongly in $L^2_{\rm loc}(B_S)$ for
each $S$. The limits agree on overlaps because the differences
approximate $v_i$ uniformly there. Thus $v_i\to v$ in
$L^2_{\rm loc}(\R^7)$ for some $v\in H^1_{\rm loc}(\R^7)$. By
\eqref{eq:nonh-slab}, the convergence is smooth away from $L$
and $v$ is harmonic in both open half-spaces.

We verify the trace of $v$. For each fixed $y$ with
$y^{\mathsf T}Ay>0$, apply Lemma~\ref{lem:nonh-trace-test}
at radii $S r_i$ with $S>|y|+1$, $Y_i=y/S$, $A_0=0$,
$\theta_i=1$ and $B=A$. This gives
$G_0(r_i y)\le C_{503}S^4r_i^4$. Thus $v_i(y,0)\to0$
for almost every $y\in\mathbb R^6$, since $\ker A$ has measure zero.
The traces of the truncated differences converge weakly in $L^2$
on compact disks to the trace of $v$, by the preceding $H^1$ bounds.
Their uniform boundedness and pointwise convergence almost everywhere
show that this trace is zero.

The odd reflection of the restriction of $v$ to either half-space
is consequently an entire harmonic function. By the growth assumption,
\[
 \sup_{B_S}|v|\le C_{513}S^3\max\{1,S^\beta\}
 \quad\text{for }S>0.
\]
The bound as $S\downarrow0$ excludes terms of degree less than
three in each reflection. Interior derivative estimates at the
origin give $O(S^{3+\beta-k})$ for derivatives of order $k\ge4$
as $S\to\infty$. Since $\beta<1$, these derivatives vanish.
Thus each reflection is a homogeneous harmonic cubic, possibly zero.
Consequently the even part of $v$ is $H_B$ for a symmetric matrix
$B$, and its odd part is a harmonic homogeneous cubic.
The convergence is locally uniform also across $L$. Indeed, near
a fixed compact disk of $L$ the absolute value of $v$ is at most a
constant times $|z|$. Apply the submean inequality to the two
truncations on balls of a fixed radius $b>0$ centred within distance
$b$ of this disk. Local $L^2$ convergence gives an upper limit for
$|v_i|$ of at most $C_{514}b$ there, uniformly over these centres.
Letting $b$ tend to zero and using convergence away from the plane
gives the assertion. It follows from \eqref{eq:nonh-odd} and
$r_i/F(r_i)\to0$ that the odd part of $v$ is zero.
Uniform convergence now gives $\sup_{B_1}|H_B|=1$ as well as the
convergence of the matrices.
\end{proof}

\begin{proposition}\label{prop:nonh-initial}
At each $(x_0,s)\in\mathcal N$, let $u(X)=u^s(x_0+X)$ and write
$p+H_A$ for the cubic limit of $r^{-3}(u-p_2)(r\,\cdot)$.
For every $0<\beta<1$ there exist $C_{515},r_0>0$ such that
\[
 \sup_{B_r}|u-p_2-p-H_A|\le C_{515} r^{3+\beta}
 \quad\text{for }0<r<r_0 .
\]
\end{proposition}
\begin{proof}
Suppose that $F(r)/r^\beta$ is unbounded as $r\downarrow0$.
Choose $s_i\downarrow0$ so that $F(s_i)/s_i^\beta\to\infty$ and
this quotient is maximal on $[s_i,r_0]$. Such scales are obtained
by maximizing on closed intervals with left endpoints tending to
zero. Extend $F$ by $F(0)=0$ and choose $r_i\in(0,s_i]$ where
$F$ attains its maximum on $[0,s_i]$. Then
\[
 F(t)\le F(r_i)\max\{1,(t/r_i)^\beta\}
 \quad\text{for }0<t\le r_0,\qquad
 \frac{F(r_i)}{r_i^\beta}\to\infty .
\]
Since $\beta<1$, $r_i/F(r_i)=r_i^{1-\beta}/(F(r_i)/r_i^\beta)\to0$.
By Lemma~\ref{lem:nonh-compactness}, $M(r_i)/F(r_i)$ tends along
a subsequence to a nonzero matrix. On this subsequence
\eqref{eq:nonh-controls} gives
\begin{equation}\label{eq:nonh-size}
 c_1 F(r_i)\le |M(r_i)|_*\le C_{516}F(r_i),\qquad
 c_2 F(r_i)\le D(r_i)\le C_{517}F(r_i)
\end{equation}
with $c_1,c_2>0$.

Fix $0<\eta<1$ and choose $a_i\in(0,r_i)$ with
$D(a_i)=\eta D(r_i)$. This is possible by continuity and $D(0)=0$.
For $a_i\le t\le r_i$, monotonicity of $D$ and
\eqref{eq:nonh-controls} give
\begin{equation}\label{eq:nonh-comparability}
 c_3(\eta)F(r_i)\le |M(t)|_*\le C_{510}F(t)
               \le C_{510}F(r_i)
\end{equation}
for all sufficiently large $i$, since $r_i=o(F(r_i))$.
Let $B_t=M(t)/|M(t)|_*$. We claim that for each $\delta>0$
and $0<\sigma<1$, for all sufficiently large $i$,
\begin{equation}\label{eq:nonh-annular}
 G_0(y)\le C_{503}t^4
 \quad\text{if }a_i\le t\le r_i,\quad
 \sigma t\le|y|\le t,\quad y^{\mathsf T}B_t y>\delta|y|^2.
\end{equation}
Otherwise select violating $t_i,y_i$ and pass to a subsequence with
$y_i/t_i\to Y$. By \eqref{eq:nonh-comparability},
$F(t_i)\ge c_3(\eta)F(r_i)/C_{510}$. Thus $t_i/F(t_i)\to0$,
and the growth bound at $r_i$ also holds at $t_i\le r_i$ with
constant $C_{510}/c_3(\eta)$. We may therefore apply
Lemma~\ref{lem:nonh-compactness} at the radii $t_i$. After passage to a further subsequence,
the limit matrix $B$ satisfies $B_{t_i}\to B/|B|_*$, so $Y^{\mathsf T}BY>0$.
Applying Lemma~\ref{lem:nonh-trace-test} at radii $t_i$, with
$A_0=A$, $\theta_i=F(t_i)$ and $Y_i=y_i/t_i$, contradicts the
violation. This proves \eqref{eq:nonh-annular}.

Differentiating the norm in \eqref{eq:nonh-moment}, we may insert
the fixed value $B_t$ at the radius of differentiation. On the
annulus in \eqref{eq:nonh-annular}, the portion with
$y^{\mathsf T}B_t y\le\delta|y|^2$ contributes at most
$\delta D'(t)$ since $G_0\ge0$. The complementary portion contributes
at most a constant by \eqref{eq:nonh-annular}. In the inner ball
we use $|y^{\mathsf T}B_t y|\le C_{511}|y|^2$. Hence
\[
 \frac{d}{dt}|M(t)|_*\le
 \delta D'(t)+C_{511}\sigma^{12}D'(\sigma t)+C_{518}
 \quad\text{for a.e. }t\in[a_i,r_i].
\]
Since $D$ is nondecreasing, integration and
\eqref{eq:nonh-controls} yield
\[
 |M(r_i)|_*\le
 (C_{509}\eta+\delta+C_{511}\sigma^{11})D(r_i)+C_{519}r_i .
\]
Choose $\eta,\delta,\sigma$ so that the coefficient of $D(r_i)$
is less than $c_1/(2C_{517})$. In view of \eqref{eq:nonh-size}
and $r_i=o(F(r_i))$, this is impossible for large $i$.
\end{proof}

\subsection{Approximation on the two sides of the tangent plane}

Fix $(x_0,t)\in\mathcal N$ and write $u(x)=u^t(x_0+x)$
for the solution of \eqref{eq:obstacle} in $B_1-x_0$, with
$x=(y,z)\in\R^6\times\R$ in centred coordinates. By Proposition~\ref{prop:nonh-initial},
for every $0<\delta<1$ we have
\begin{equation}\label{eq:branches-cubic}
 u(x)=\tfrac12 z^2+p(x)+H_g(x)+O(|x|^{3+\delta})
 \quad\text{as }x\to0,
\end{equation}
where $p$ is a homogeneous harmonic cubic odd in $z$, and
$H_g=-|z|g(y)+|z|^3\Delta_y g/6$ for a nonzero nonnegative
quadratic form $g$. We take $g(y)=y^{\mathsf T}Ay$ in the notation of the preceding subsection. For each sign $\sigma\in\{1,-1\}$ let
\[
 p^\sigma(y,z)=p(y,z)+\sigma(-zg(y)+z^3\Delta_y g/6).
\]
Use $p^\sigma$ as the cubic entry in \eqref{eq:odd-square} and
denote the resulting polynomials by $A^\sigma$ and $P^\sigma$.
Define
\begin{equation}\label{eq:branches-model}
 b_\sigma(x)=\sigma A^\sigma(x)-C_{601}|x|^4,\qquad
 U(x)=\tfrac12\sum_{\sigma=\pm1}(b_\sigma(x))_+^2,
 \qquad W=u-U.
\end{equation}
We choose $C_{601}$ so that the two open sets
$D_\sigma=\{b_\sigma>0\}$ are disjoint near zero. Indeed,
$b_\sigma=\sigma z+O(|x|^2)$, so their common boundary region
lies in $|z|\le C_{602}|y|^2$, where
\[
 A^\sigma(y,z)=z+\partial_zp(y,0)-\sigma g(y)+O(|y|^4).
\]
Here the estimate follows directly from the formula for $A_3$,
since the correction besides $p^\sigma/z$ is $zR_2$ and
$p^\sigma/z$ is even in $z$. Thus $b_++b_-\le-2g(y)$
throughout this region for a sufficiently large fixed $C_{601}$.
More precisely, one first bounds the roots of $A^\sigma=0$ by
$C_{602}|y|^2/2$ and then reduces the radius after choosing $C_{601}$.
The implicit function theorem gives two smooth graphs $z=h_\sigma(y)$
with $b_\sigma(y,h_\sigma(y))=0$ and
\begin{equation}\label{eq:branches-width}
 |h_\sigma(y)|\le C_{602}|y|^2,\qquad
 h_+(y)-h_-(y)\ge g(y).
\end{equation}
In fact $1/2\le\sigma\partial_z b_\sigma\le2$ near zero and the
sum inequality holds at either root. Write
$G=\{U=0\}=\{h_-(y)\le z\le h_+(y)\}$ locally. In view of
\eqref{eq:odd-square}, $U$ is $C^{1,1}$ and
\begin{equation}\label{eq:branches-lap}
 \Delta U=\ind_{\{U>0\}}+O(|x|^3),\qquad
 |U-z^2/2-p-H_g|\le C_{603}|x|^4.
\end{equation}
For the second estimate it suffices to use the cubic expansion on
$|z|>C_{602}|y|^2$ and to bound each term separately on the remaining
slab. By \eqref{eq:branches-lap} the functions $W_+$ and $W_-$
have Laplacian bounded below by $-C_{604}r^3$ in $B_{4r}$.
This follows by the distributional inequality for the positive part,
since $W(\ind_{\{u>0\}}-\ind_{\{U>0\}})\ge0$.

For each small $r$ put
\[
 M=\sup_{B_{4r}}|W|+C_{619}r^5,\qquad D=M/r,\qquad
 F(t)=\sup_{G\cap B_t}u\quad\text{for }r\le t\le 3r.
\]
Here $C_{619}\ge2$ is a sufficiently large fixed constant depending
only on the graphs. In particular, $M=o(r^3)$. We use $D$ only within the estimates
at this fixed radius. Choose a unit vector $e\in\R^6$ and $a>0$
so that $g(y)\ge a(e\cdot y)^2$, and put $s=e\cdot y$.

\begin{lemma}\label{lem:branches-trace}
Let $u$ be the centred solution of \eqref{eq:obstacle} at
$(x_0,t)\in\mathcal N$ and take $U,W$ from \eqref{eq:branches-model}.
With $G=\{U=0\}$ and $F(t')=\sup_{G\cap B_{t'}}u$ for
$r\le t'\le3r$, we have, for all sufficiently small $r$,
\begin{equation}\label{eq:branches-trace}
 \begin{aligned}
 F(2r)&\le C_{605}D^{3/2},\\
 \fint_{B_r^6}|W(y,0)|\,dy&\le C_{606}(D^2/r+r^2D),\\
 \int_{B_r}|\ind_{\{u>0\}}-\ind_{\{U>0\}}|\,dx&\le C_{607}r^6D .
 \end{aligned}
\end{equation}
The two indicators in the last line agree outside $|z|\le C_{608}r^2$
in $B_r$.
\end{lemma}
\begin{proof}
First we record the boundary estimate used repeatedly below.
If the part of $b_\sigma=0$ in a ball of radius $l\le r$ has
$W\le F_0$ there for some $F_0\ge0$, then near the centre in $D_\sigma$,
\begin{equation}\label{eq:branches-boundary}
 -C_{609}(M/l)b_\sigma\le W
 \le F_0+C_{609}(M/l)b_\sigma .
\end{equation}
The ball is taken inside $B_{4r}$ and the estimate is valid on
the concentric ball of radius $l/4$. In fact $W\ge0$ on the graph.
For a point at distance less than $l/8$ from the graph, choose a
nearest boundary point and an exterior tangent ball of radius $l/8$
there. Such a ball exists by the uniform $C^2$ bound on the graphs.
In the concentric annulus with radii $l/8,l/4$, the radial solution
of $-\Delta v=C_{604}r^3$ with boundary data zero and $M$,
respectively, dominates $W_+-F_0$ and $W_-$ on its intersection
with $D_\sigma$ by comparison. Its radial derivative is bounded by
$C_{610}(M/l+r^3l)\le C_{611}M/l$ by scaling. Since distance
to the graph is comparable to $b_\sigma$, this proves
\eqref{eq:branches-boundary}. At larger distances the assertion
follows from $|W|\le M$.
More generally, if $M_l$ bounds $|W|$ on the ball of radius $l$,
the same proof gives \eqref{eq:branches-boundary} with $M/l$
replaced by $M_l/l+r^3l$. We use this local form twice below.

Fix $3r/2\le t<t'\le3r$. Write
\[
 h=t'-t,\qquad D_0=M/h,\qquad F_0=F(t'),\qquad
 w=\sqrt{D_0}+F_0^{1/3}.
\]
We will prove that there are constants $0<\kappa<1$ and $C_{612}$
independent of $t,t',r$ such that
\begin{equation}\label{eq:branches-iteration}
 F(t)\le\kappa F(t')+C_{612}(M/h)^{3/2}.
\end{equation}
Throughout the proof we may assume $h\ge C_{613}M^{1/3}$ for a
sufficiently large fixed $C_{613}$, since otherwise
$F(t)\le M\le C_{613}^{3/2}D_0^{3/2}$.
Thus $w/h$ is as small as needed below by increasing $C_{613}$.
We choose $C_{619}$ first, then $c_8$ small, $C_{616}$ large and
$K_0$ large in the comparison below. We choose $C_{613}$ last.
On $B_{t+h/2}$ estimate \eqref{eq:branches-boundary} yields
\begin{equation}\label{eq:branches-global}
 W\le F_0+C_{614}D_0\big((b_+)_++(b_-)_+\big).
\end{equation}
Indeed, in $G$ we have $W=u\le F_0$. At any point of $D_\sigma$
in $B_{t+h/2}$, use the boundary estimate on the ball of radius
$h/2$ about that point. This ball lies in $B_{t'}$ and $h/2\le r$,
so the graph values are bounded by $F_0$ and $M/(h/2)=2D_0$.

We claim that for a fixed sufficiently large constant $K_0$,
\begin{equation}\label{eq:branches-outer-gap}
 u(x_0)\le C_{615}(D_0+F_0/w)^2
 \quad\text{for }x_0\in G\cap B_{t+h/4},\quad |s_0|\ge K_0 w,
\end{equation}
where $x_0=(y_0,z_0)$ and $s_0=e\cdot y_0$.
Indeed, let $d=C_{616}(D_0+F_0/w)$ and $\mu=c_8 d/w$,
where $c_8>0$ is a sufficiently small fixed constant and
$C_{616}$ is then taken sufficiently large. Since $d\le2C_{616}w^2$,
the regions $\{b_\sigma+d>0\}$ are disjoint in $B_w(x_0)$ for
large $K_0$. Indeed, by \eqref{eq:branches-width} the original
vertical gap there is at least $a(K_0-1)^2w^2$, whereas
$\sigma\partial_z b_\sigma\ge1/2$ bounds the displacement of
each graph by $2d$.
Consider
\[
 \phi(x)=\frac{1-\mu}{2}\sum_{\sigma=\pm1}(b_\sigma(x)+d)_+^2
             +\frac{\mu}{24}|y-y_0|^2
 \quad\text{for }x\in B_w(x_0).
\]
The definition of $b_\sigma$ gives
$\Delta((b_\sigma+d)^2/2)=1+O(r^3+d)$.
Since $w\le r$, $D_0\ge(2/3)C_{619}r^4$ and $\mu=c_8d/w$, we have
$C_{617}(r^3+d)\le\mu/4$ by choosing $C_{616}$ large and $r$
small. Thus $\Delta\phi\le1$ almost everywhere and $\phi\ge0$.

On $\partial B_w(x_0)$, each positive $b_\sigma$ is at most $2w$
after decreasing the radius, since $b_\sigma(x_0)\le0$ and
$|\nabla b_\sigma|\le2$. Consequently,
\[
 \phi-U\ge\tfrac14 d\big((b_+)_++(b_-)_+\big)
                     +\frac{\mu}{24}|y-y_0|^2
 \quad\text{on }\partial B_w(x_0)
\]
by taking $c_8$ small. If $|y-y_0|\ge w/2$, the last term is at
least $c_8dw/96$. Otherwise $|z-z_0|\ge\sqrt3w/2$, and one of
$b_\sigma$ is at least $w/2$. For this use $|z_0|\le C_{618}r^2$,
$b_\sigma=\sigma z+O(r^2)$ and $w\ge\sqrt{2C_{619}/3}\,r^2$ with $C_{619}$ sufficiently large. It follows that
$\phi\ge u$ on the sphere by \eqref{eq:branches-global} and
the choice of $C_{616}$. The maximum principle on $\{u>\phi\}$
therefore gives $u\le\phi$. Evaluation at $x_0$ proves
\eqref{eq:branches-outer-gap}.

We now estimate $u$ at $x_0\in G\cap B_t$ with $|s_0|<K_0w$.
Choose $R=(4K_0+10)w$, which is smaller than $h/8$ with the
preceding choice of $C_{613}$. The upper bound
\eqref{eq:branches-global} gives $W_+\le F_0+C_{620}D_0w$
on $B_R(x_0)$. Consider the ball of radius $w$ centred at
$(y_0+(2K_0+3)we,h_+(y_0+(2K_0+3)we))$. It lies inside
$B_R(x_0)$ and its two boundary graphs satisfy
\eqref{eq:branches-outer-gap}. On this ball
$|W|\le F_0+C_{621}D_0w$ by \eqref{eq:branches-boundary}.
Apply the same boundary estimate on the smaller scale $w$ with
this bound in place of $M$ and with boundary values bounded by
\eqref{eq:branches-outer-gap}. In the concentric ball of radius
$\tau w$, where $0<\tau<1/8$, we obtain
\[
 W_+\le C_{615}(D_0+F_0/w)^2
        +C_{622}\tau(F_0+D_0w)+C_{623}r^3 w^2.
\]
Indeed $b_\sigma\le 2\tau w$ whenever positive in this smaller
ball, and on $G$ we already have \eqref{eq:branches-outer-gap}.
Choose $\tau$ so small that $C_{622}\tau<1/4$.
Since $F_0^2/w^2\le F_0^{4/3}$ and $r^3w^2\le D_0w$,
the last bound is at most $F_0/2+C_{624}D_0w$ for all small $r$.
This ball occupies a fixed positive proportion of $B_R(x_0)$.
By the submean inequality for $W_+$ with error $C_{625}r^3R^2$,
\[
 u(x_0)=W_+(x_0)\le(1-c_9)F_0+C_{626}D_0w
\]
for a fixed $c_9>0$. The same inequality, after adjusting $c_9$,
holds in the range \eqref{eq:branches-outer-gap}. Since
$D_0 F_0^{1/3}\le\epsilon F_0+C_{627}(\epsilon)D_0^{3/2}$,
we obtain \eqref{eq:branches-iteration}.
Iterate \eqref{eq:branches-iteration} with $t=t_j$ and
$t'=t_{j+1}$, where $t_j=3r-r\theta^j$ and $\kappa^{2/3}<\theta<1$.
The errors form a geometric series with ratio $\kappa\theta^{-3/2}<1$,
and $\kappa^jF(t_j)\le\kappa^jM\to0$ as $j\to\infty$.
This proves $F(2r)\le C_{605}D^{3/2}$.

Apply \eqref{eq:branches-outer-gap} with $t'=2r$ and $t=3r/2$.
Since $F(2r)\le C_{605}D^{3/2}$ and $w$ is then comparable to
$\sqrt D$, we obtain $u\le C_{628}D^2$ throughout $G\cap B_{3r/2}$
where $|s|\ge C_{629}\sqrt D$, including both graphs.
Fix $|y|<r$ with $|s|\ge(C_{629}+2)\sqrt D$. As $\sqrt D=o(r)$,
the ball of radius $\sqrt D$ centred at $(y,0)$ lies in $B_{3r/2}$
and the preceding bound holds on its intersection with $G$.
On this ball $|W|\le C_{630}D^{3/2}$ by
\eqref{eq:branches-boundary} applied at a radius comparable to $r$,
since $r^2\le\sqrt D$. If $(y,0)\in G$, use the bound on $G$
directly. Otherwise the local form of \eqref{eq:branches-boundary}
at radius $\sqrt D$, with $b_\sigma(y,0)=O(r^2)$, gives
$|W(y,0)|\le C_{631}(D^2+r^2D)$. In the remaining strip
$|W(y,0)|\le C_{632}D^{3/2}$.
The strip has relative measure at most $C_{633}\sqrt D/r$, proving
the second estimate in \eqref{eq:branches-trace}.

Finally \eqref{eq:branches-boundary} gives $W\ge-C_{634}Db_\sigma$
in $D_\sigma\cap B_{2r}$. At points where $u=0<U$ this implies
$b_\sigma\le C_{635}D$. Hence these points occupy volume at most
$C_{636}r^6D$. Testing \eqref{eq:branches-lap} and the equation for
$u$ against a nonnegative cutoff supported in $B_{2r}$ and equal to
one on $B_r$ bounds the volume of $\{u>0=U\}\cap B_r$ by
$C_{637}(r^5 M+r^{10}+r^6D)\le C_{638}r^6D$.
Since $D=o(r^2)$, both differences are supported in $|z|\le C_{608}r^2$.
\end{proof}

For $\sigma=\pm1$ let $B_r^\sigma=B_r\cap\{\sigma z>0\}$.
We shall use the approximation \eqref{eq:branches-cubic} with
$\delta=3/4$.

\begin{lemma}\label{lem:branch-quartics}
There are homogeneous harmonic quartics $Q^\sigma$ odd in $z$ such
that
\begin{equation}\label{eq:branches-quartics}
 \fint_{B_r^\sigma}|u-P^\sigma-Q^\sigma|
 \le C_{639}r^5\ell(r)
 \quad\text{for all small }r>0,\quad \sigma=\pm1.
\end{equation}
\end{lemma}
\begin{proof}
We give the proof on the upper half-ball. Reflection gives the
other assertion. Write $f(y)=W(y,0)$ and $\mu=-\Delta W$
on $z>0$. By \eqref{eq:branches-cubic} with $\delta=3/4$ and
\eqref{eq:branches-lap}, $\sup_{B_{4r}}|W|=O(r^{15/4})$,
so $D=M/r=O(r^{11/4})$. By
\eqref{eq:branches-lap} and Lemma~\ref{lem:branches-trace},
\begin{equation}\label{eq:branches-data}
 \int_{B_r^6}|f|\le C_{640}r^{6+b},\qquad
 \int_{B_r^+}z|\mu|\le C_{640}r^{6+b},
 \qquad b=9/2 .
\end{equation}
Indeed, the trace average is bounded by
$C_{641}(D^2/r+r^2D)$. The volume bound after multiplication
by $z$ is at most $C_{642}(r^8D+r^{11})$, since the difference
of the indicators lies in $|z|\le C_{608}r^2$.

Let $\xi=(\eta,\zeta)$ and $\bar\xi=(\eta,-\zeta)$.
On $z>0$ use the kernels
\[
 K(x,\eta)=c_{10}z(|y-\eta|^2+z^2)^{-7/2},\qquad
 J(x,\xi)=\Gamma(x-\xi)-\Gamma(x-\bar\xi),
\]
where $c_{10}$ normalizes the Poisson integral to preserve constants
and $\Gamma$ is the fundamental solution of $-\Delta$ in $\R^7$.
As in \cite[Section~3, after (3.12)]{Kim26},
choose a smooth radial cutoff $\chi$ supported in a small ball
and equal to one near zero. In the upper half-space the Poisson
integral of $\chi f$ is harmonic with trace $\chi f$, and the
Dirichlet Green potential of $\chi\mu$ has zero trace and
negative Laplacian $\chi\mu$. Subtracting both from $W$ leaves
a harmonic function with zero flat boundary values near zero. Its odd reflection is harmonic in a full neighbourhood
of zero. These representations apply directly since $f$ is
continuous and $\mu$ is locally bounded.

For source points at distance $s$ from zero and $|x|<s/2$,
the $j$th derivatives in $x$ satisfy
\[
 |D_x^jK(x,\eta)|\le C_{643}(j)s^{-6-j},\qquad
 |D_x^jJ(x,\xi)|\le C_{643}(j)\zeta s^{-6-j}.
\]
The second estimate follows by scaling and reflection, using
the mean value theorem in $\zeta$ when $\zeta<s/4$.
Thus all integrated Taylor coefficients through degree four
converge absolutely by \eqref{eq:branches-data}. Their homogeneous
terms are harmonic and odd in $z$. For $|\xi|<2r$ one also has
\[
 \int_{B_r^+}J(x,\xi)\,dx\le C_{644}r\zeta,\qquad
 \int_{B_r^+}K(x,\eta)\,dx\le r .
\]
Indeed the absolute integral over $B_r^+$ of the gradient of
$\Gamma$ with pole anywhere in $B_{2r}$ is at most $C_{645}r$,
and the Poisson kernel has integral one on each horizontal plane.

In view of these estimates the source points at distance less than
$2r$ contribute at most $C_{646}r^b$ to the averaged absolute error
after Taylor subtraction through degree four. For their Taylor terms
of degree $j\le4$, sum the bounds $C_{647}r^js^{b-j}$ over dyadic
shells of radii $s\le2r$. The remaining shells of radii $s>2r$
contribute at most $C_{648}r^5s^{b-5}$ each by Taylor's formula.
Including the analytic harmonic remainder, we obtain an odd harmonic
polynomial $Q$ of degree at most four such that
\[
 \fint_{B_r^+}|W-Q|
 \le C_{649}
 \begin{cases}
 r^{9/2}&\text{if } b=9/2,\\
 r^5\ell(r)&\text{if } b=5.
 \end{cases}
\]
The second estimate holds whenever \eqref{eq:branches-data}
holds with $b=5$. Since $W=o(r^3)$, all terms of degree at most
three in $Q$ vanish. In particular the first estimate and its lower
half-ball counterpart give $\fint_{B_r}|W|\le C_{650}r^4$.
Using the lower Laplacian bound for both parts of $W$ in
\eqref{eq:branches-lap}, we infer $\sup_{B_r}|W|\le C_{651}r^4$
by the submean inequality at scale $2r$. This gives $D=O(r^3)$,
so the two data bounds now hold with $b=5$. The bound $C_{649}r^5\ell(r)$ therefore applies. The quartic is
unchanged because the difference of the two quartics has mean
absolute value $o(r^4)$ on $B_r^+$ and is homogeneous of degree four.
We have in particular proved
\begin{equation}\label{eq:Wquarter}
 \fint_{B_r^\sigma}|W-Q^\sigma|\le C_{652}r^5\ell(r)
 \quad\text{for }\sigma=\pm1.
\end{equation}
Finally $U-P^\sigma=O(r^5)$ on $B_r^\sigma$ outside the slab
$|z|\le C_{652}r^2$, by the definition of $b_\sigma$ and
\eqref{eq:odd-square}. On the slab, $|U|+|P^\sigma|\le C_{653}r^4$,
and its relative volume is $O(r)$. This proves
\eqref{eq:branches-quartics}.
\end{proof}

\subsection{A fifth-order approximation in the two open half-spaces}

Let $P_j^\sigma,A_j^\sigma$ be given by \eqref{eq:odd-square}
with $p_3^\sigma=p^\sigma$ and $p_4^\sigma=Q^\sigma$.
Thus $P_3^\sigma=P^\sigma$. Define
\[
 S=\ker g,\qquad
 f(y)=\tfrac12\partial_z(Q^+-Q^-)(y,0).
\]
Here the kernel of the nonnegative quadratic form is its zero set.
Changing the orientation of the normal interchanges the two sides
and reverses the derivative, so $f$ is well defined on $L$.
For $a>0$ and $0<\theta<1$ put
$D^\sigma_{a,\theta}=B_a\cap\{\sigma z>\theta a\}$.

\begin{lemma}\label{lem:branches-five}
At a pair in $\mathcal N$, let $g$ be the quadratic form in
\eqref{eq:branches-cubic} and $Q^\pm$ the quartics of
Lemma~\ref{lem:branch-quartics}. Suppose that
$f=\tfrac12\partial_z(Q^+-Q^-)(\cdot,0)$ vanishes on $S=\ker g$. There are homogeneous harmonic polynomials
$p_5^\sigma$ of degree five, odd in $z$, such that
\[
 \sup_{D^\sigma_{r,\theta}}|u-P_5^\sigma|
 \le C_{670}(\theta)r^6\ell(r)^2
 \quad\text{for }0<\theta<1,\quad 0<r<r_\theta .
\]
Here $P_5^\sigma$ is obtained by the recursion \eqref{eq:odd-square}
with the additional entry $p_5^\sigma$.
\end{lemma}
\begin{proof}
Since $g$ is positive definite on $S^\perp\cap L$,
$\operatorname{dist}(y,S)\le C\sqrt{g(y)}$ for $y\in L$.
Moreover $f$ vanishes on $S$ and its gradient is homogeneous of
degree two. Integrating along the segment from the projection of
$y$ on $S$ to $y$ gives
\begin{equation}\label{eq:weighted-f}
 |f(y)|\le C_{671}|y|^2\sqrt{g(y)}\quad\text{for }y\in L.
\end{equation}
We first construct two disjoint open sets. For a constant $B>0$
choose the odd harmonic homogeneous polynomial $q_5^\sigma$ of
degree five with $\partial_z q_5^\sigma(y,0)=-\sigma B|y|^4$.
Successive tangential Laplacians of the Cauchy datum determine
the coefficients of the odd powers of $z$ by the harmonic equation.
Use this provisional fifth term in the recursion, and denote the
resulting polynomials by $\widehat A^\sigma,\widehat P^\sigma$.
Set
\[
 \widehat b_\sigma=\sigma\widehat A^\sigma,\quad
 \widehat U=\tfrac12\sum_{\sigma=\pm1}(\widehat b_\sigma)_+^2,\quad
 \widehat W=u-\widehat U.
\]
The two graphs $\widehat b_\sigma=0$ lie in
$|z|\le C_{672}|y|^2$, with $C_{672}$ independent of $B$ after
the radius is decreased. On this slab we have
\[
 \widehat b_++\widehat b_-
 =-2g(y)+2f(y)-2B|y|^4+E(y,z),\qquad
 |E(y,z)|\le C_{673}|y|^4+C_{674}(B)|y|^5.
\]
In fact, the terms $p^\sigma/z$ differ from their traces by $O(z^2)$,
the terms $Q^\sigma/z$ by $O(|y|z^2)$, and $zR_2^\sigma=O(|y|^4)$
there. The first correction $zR_i^\sigma$ that depends on $B$ has
degree five. By \eqref{eq:weighted-f}, we may choose $B$ large enough,
then the radius small enough, to bound this sum above by
$-g(y)-|y|^4$. This proves disjointness and a lower bound $g(y)/2$
on the distance in the vertical direction between the two graphs.
By the recursion,
\begin{equation}\label{eq:hatted-lap}
 \Delta\widehat U=\ind_{\{\widehat U>0\}}+O(|x|^5).
\end{equation}

We next estimate $\widehat W$. In $B_r^\sigma$ outside
$|z|\le C_{675}r^2$ one has
$\widehat U-U=Q^\sigma+O(r^5)$, by expansion of the squares.
On that slab the two positive parts in the definitions of $U$ and
$\widehat U$ change by $O(r^3)$ and are $O(r^2)$, while
$Q^\sigma=O(r^5)$. Consequently \eqref{eq:Wquarter} gives
$\fint_{B_r}|\widehat W|\le C_{676}r^5\ell(r)$.
By \eqref{eq:hatted-lap} the two functions $(\pm\widehat W)_+$
have Laplacian bounded below by $-C_{677}r^5$ in $B_{2r}$.
The submean inequality thus gives
\begin{equation}\label{eq:new-M}
 \sup_{B_r}|\widehat W|\le C_{678}r^5\ell(r).
\end{equation}

Apply the proof of Lemma~\ref{lem:branches-trace} with
$\widehat b_\sigma,\widehat W$ and
$\widehat D=r^{-1}\sup_{B_{4r}}|\widehat W|+C_{679}r^4$.
The graph slope and curvature bounds are unchanged after the radius
is reduced, and the lower bound for the width now uses $g/2$.
The error $O(r^3+d)$ for a translated square in that proof is
$O(r^5+d)$ here, since $\Delta \widehat b_\sigma$ is bounded.
In particular the same barriers apply, with $C_{679}$ chosen large.
We obtain
\[
 \fint_{B_r^6}|\widehat W(y,0)|\,dy
 \le C_{680}(\widehat D^2/r+r^2\widehat D),\qquad
 \int_{B_r}|\ind_{\{u>0\}}-\ind_{\{\widehat U>0\}}|
 \le C_{681}r^6\widehat D .
\]
By \eqref{eq:new-M}, $\widehat D=O(r^4\ell(r))$. The indicator
difference is supported in $|z|\le C_{682}r^2$. Using the actual
error in \eqref{eq:hatted-lap}, we conclude that
\[
 \int_{B_r^6}|\widehat W(y,0)|\,dy+
 \int_{B_r}|z|\,|\Delta\widehat W|
 \le C_{683} r^{12}\ell(r)\quad\text{for small }r>0 .
\]

In the representation in Lemma~\ref{lem:branch-quartics} we may
therefore subtract the Taylor polynomials through degree five.
The inner shells of radii $s\le2r$ contribute at most
$C_{684}r^6\ell(r)$ to the mean error, since the Taylor terms of
degree $i\le5$ are bounded by $C_{685} r^i s^{6-i}\ell(s)$ on
each shell. The outer shells contribute at most $C_{686}r^6\ell(s)$ each.
Summing over the $O(\ell(r))$ dyadic shells with $s>2r$ inside
the fixed cutoff gives $O(r^6\ell(r)^2)$. By \eqref{eq:new-M}
all coefficients of degree less than five vanish. Thus for an odd harmonic homogeneous
polynomial $Q_5^\sigma$ of degree five we have
\[
 \fint_{B_r^\sigma}|\widehat W-Q_5^\sigma|
 \le C_{687}r^6\ell(r)^2\quad\text{for all small }r>0.
\]
On $D_{r,\theta}^\sigma$ and on balls of radius $\theta r/4$
about its points, $u-\widehat P^\sigma-Q_5^\sigma$ is harmonic
for sufficiently small $r$ by \eqref{eq:nonh-slab}. There
$\widehat U=\widehat P^\sigma+O(r^7)$. The mean value inequality
at scale $\theta r/4$ now proves the lemma with
$p_5^\sigma=q_5^\sigma+Q_5^\sigma$, since
$P_5^\sigma-\widehat P^\sigma-Q_5^\sigma=O(r^6)$.
\end{proof}

\subsection{Comparison at a second singular point}

Lemmas~\ref{lem:branch-quartics} and \ref{lem:branches-five}
give fourth- and fifth-order approximations, respectively, on
closed cones away from $L$, the latter when $f|_S=0$. We use their consequences for the values of the polynomials
and their first two derivatives at a point close to $L$.

\begin{proposition}\label{prop:nonh-projection}
The set $\mathcal N$ satisfies $\LL^1(\pi_t\mathcal N)=0$.
\end{proposition}
\begin{proof}
Use $j=4$ on $\{f|_S\ne0\}$ and $j=5$ on $\{f|_S=0\}$.
By Lemmas~\ref{lem:branch-quartics} and \ref{lem:branches-five},
\begin{equation}\label{eq:weighted-cap}
 \sup_{D_{r,\theta}^\sigma}|u-P_j^\sigma|
 \le C_{688}(\theta) E_j(r),\qquad
 E_j(r)=r^{j+1}\ell(r)^{j-3}.
\end{equation}
For $j=4$ use the mean value inequality as above, together with
$P_4^\sigma=P_3^\sigma+Q^\sigma+O(r^5)$. We restrict to countably
many pieces on which $j$, $\dim S$, upper bounds on the coefficients
and error constants, and positive lower bounds on radii and on the
positive eigenvalues of $g$ are fixed. The estimates on all caps
follow from the same mean bounds and slab widths with constants
depending only on these bounds and $\theta$.

For the comparison of the two normals we follow
\cite[proof of Proposition~8.6]{Hu26}. Translate the family so
that the later centre is zero and retain the notation $u^t$
for the translates. Choose coordinates with later normal $e_7$
and write $d=(y,z)$ for the earlier centre. Write $r=|d|>0$, and denote the times
by $t_0\ge t_1$ and the polynomials by subscripts $0,1$.
The earlier normal $\nu_1$ can be oriented so that
\begin{equation}\label{eq:weighted-align}
 |z|\le C_{689}r^2,\qquad |\nu_1-e_7|\le C_{690}r .
\end{equation}
Indeed $p_{2,0}(d+rX)-p_{2,1}(rX)$ is harmonic in $X$, bounded below
by $-C_{691}r^3$ on $B_3$ by ordering and the cubic approximation,
and nonpositive at $-d/r$. Harnack's inequality after addition of
$C_{691}r^3$ bounds its coefficients by $C_{692}r^3$, as claimed.

Write the earlier polynomials in the same ambient coordinates and set
\[
 J^\sigma(X)=P_{j,0}^\sigma(d+rX)-P_{j,1}^\sigma(rX),\qquad
 m=\max_{\sigma=\pm1}\|J^\sigma\|_{L^\infty(B_1)} .
\]
These polynomials are harmonic. By \eqref{eq:weighted-align} and the
uniform coefficient bounds, $m\le C_{693}r^3$. We claim that
\begin{equation}\label{eq:m-value}
 m\le C_{694}E_j(r).
\end{equation}
Suppose along a sequence that $r\downarrow0$ and $E_j(r)=o(m)$.
Extract coefficientwise limits $J^\sigma/m\to J^\sigma_*$. By
\eqref{eq:weighted-cap} and ordering, $J^\sigma_*\ge0$ throughout
$\{\sigma X_7>0\}$, since each compact subset is in the corresponding
caps at both centres for small $r$.

To compute the trace, put $B_0=A_{j,0}^\sigma(d+rX)$ and
$B_1'=A_{j,1}^\sigma(rX)$. On $B_1\cap\{X_7>1/2\}$ their sum is
at least $r/2$ for small $r$. By \eqref{eq:odd-square} we obtain
$|B_0-B_1'|\le C_{695}(m+r^{j+2})/r$ there and hence throughout
$B_1$ by polynomial norm equivalence. On $X_7=0$ both factors are
$O(r^2)$ by \eqref{eq:weighted-align}. Factoring the squares again
gives $|J^\sigma|\le C_{696}(rm+r^{j+2})$ on that disk.
The limiting polynomials thus vanish on $X_7=0$. Their even
parts have zero Cauchy data there and hence vanish by harmonicity.
For each nonzero limit, its highest homogeneous term is nonnegative
on the corresponding half-sphere by scaling. By oddness, its
product with $\sigma X_7$ is nonnegative on the whole sphere and
has positive integral. Orthogonality to $X_7$ therefore excludes
every degree above one. Consequently
\[
 J^\sigma_*=\sigma c_\sigma X_7,\qquad c_\sigma\ge0,\qquad
 \max\{c_+,c_-\}=1 .
\]

For each later point set
$G=\partial_z(P_{j,0}^+-P_{j,0}^-)/2$.
At the earlier point the two polynomials have zero gradients and
identical Hessians at their own centre. Differentiating $J^+-J^-$ at $X=0$ once and twice and using the
coefficientwise convergence of $J^\sigma/m$ therefore gives
\begin{equation}\label{eq:weighted-J}
 \frac r m G(d)\to\frac{c_++c_-}{2}>0,\qquad
 |\nabla G(d)|=o(m/r^2).
\end{equation}
Write $y=v+w$ with $v\in S_0$ and $w\perp S_0$ in $L_0$.
Since the quartic part of $P_{3,0}^\sigma$ is even in $z$,
\begin{equation}\label{eq:weighted-G}
 G(y,z)=-g_0(w)+a z^2+f_0(y)+zF_2(y,z)+O(|(y,z)|^4)
\end{equation}
for a bounded scalar $a$ and a quadratic form $F_2$ with bounded
coefficients. All remainder estimates for these polynomials hold
also after differentiation with the corresponding loss of degree.
It follows from \eqref{eq:weighted-J} that
$|w|\le C_{697}r^2+o(m/r^2)$ by the lower eigenvalue bound.
By \eqref{eq:weighted-G}, $G(d)\le C_{698}r^3$ since $g_0\ge0$.
Hence $m=O(r^4)$ and $|w|=O(r^2)$.

Assign weight one to the components of $v$ and weight two to
those of $w$ and $z$. For $j=4$ the only possible term of weight
three in $G$ is $f_0(v)$. For $j=5$ this term vanishes. In either
case every monomial has weight at least $j-1$. Consequently
\[
 (v\cdot\nabla_v+2w\cdot\nabla_w+2z\partial_z)G(d)
  =(j-1)G(d)+O(r^j).
\]
In view of \eqref{eq:weighted-J}, the left side is $o(m/r)$, and
$r^j=o(m/r)$ by our choice of sequence. This contradicts the
first limit in \eqref{eq:weighted-J} and proves \eqref{eq:m-value}.

We finish by determining the dimension needed for the parameter
estimate. From \eqref{eq:m-value} and polynomial norm equivalence,
\[
 |G(d)|\le C_{699}E_j(r)/r,\qquad
 |\nabla G(d)|\le C_{700}E_j(r)/r^2 .
\]
By \eqref{eq:weighted-G} this gives $|w|\le C_{701}r^2$ and, for
$j=4$, $|f_0(v/r)|\le C_{702}r\ell(r)$. Thus at a fixed later
point all limiting directions lie in $S_0$, and for $j=4$ they
also lie in $\{f_0=0\}$. Since $\dim S_0\le5$, for $j=5$ there is
a five-plane containing the directions. For $j=4$ and $\dim S_0=5$
choose a unit $v_0\in S_0$ with $f_0(v_0)\ne0$. The limiting
directions avoid the unit sphere of $S_0^\perp+\R v_0$.
For $\dim S_0\le4$ they lie in a four-plane. The graph argument
of Section~\ref{sec:intro} therefore gives countably many
$j$-dimensional Lipschitz graphs in both cases.

Finally apply \eqref{eq:weighted-cap} and \eqref{eq:m-value}
on the cap $|X|<1$, $X_7>1/2$. In the coordinates centred at
the later point, these estimates give
$u^{t_0}(d+rX)-u^{t_1}(d+rX)\le C_{703}E_j(r)$. At $X=3e_7/4$
we have $|X\cdot\nu_1|\ge |X|/2$ for small $r$ by
\eqref{eq:weighted-align}. The earlier contact set lies in a
quadratic slab by \eqref{eq:nonh-slab}. Thus the tangent ball
estimate \eqref{eq:intro-cap} applies at the earlier point with displacement $rX$ and $\chi=1/2$ when $t_0>t_1$.
After further countable subdivision this gives the lower bound
$c_{14}r(t_0-t_1)$, which also holds when $t_0=t_1$. The resulting modulus
$C_{704}r^j\ell(r)^{j-3}$ has null image on the graphs by
\cite[Theorem 2]{AC25}, proving the proposition.
\end{proof}

\section{Comparison at nonintegral frequencies}\label{sec:nonintegral}

We adapt the mixed boundary problem and the comparison at two
centres in \cite[Sections~10.1--10.3]{Hu26} to dimension seven.
There the frequency lies between three and four. Here we take
$l\in\{3,4,5\}$ and let $\mathcal B_l$ denote the set of pairs
$p=(x,t)\in\mathcal T_l$ with $l<\lambda_l(p)<l+1$.
For each such $p$ the translated function $U_p(X)=u^t(x+X)$
solves \eqref{eq:obstacle} in $B_1-x$. Put
$\lambda(p)=\lambda_l(p)$, $w_p=U_p-P_{l,p}$ and
$H_p(r)=h_{w_p}(r)$, using the polynomials of \eqref{eq:odd-square}
at $p$. Since $\Delta P_{l,p}=1$, the remainder satisfies
$-\Delta w_p=\ind_{K_p}$ in $B_1-x$. Superscript $\mathrm{ev}$
denotes the even part with respect to $L_p$.
For the bounds on each piece choose $l<\lambda_0<\lambda_1<\lambda_+<l+1$. We work on pieces where
$\lambda_0<\lambda(p)\le\lambda_1$, the centres and parameters
stay in compact subsets, all polynomial coefficients are bounded and
\begin{equation}\label{eq:mixed-basic}
 \sup_{B_r}|w_p|+r\sup_{B_r}|\nabla w_p|\le C_{801}r^{\lambda_0},
 \quad H_p(r)\ge c_{10}r^{\lambda_+}
 \quad\text{for }0<r<r_0.
\end{equation}
For each application use a countable cover by rational triples
satisfying the bounds required there. To fix the
replacements independently of the triple, use \eqref{eq:odd-growth}
and Lemma~\ref{lem:exact-grad} at each $p$ with $b=\lambda(p)$.
For each sufficiently small $r$, choose a solution of
\eqref{eq:signorini} in $B_{4r}$ with thin plane $L_p$ satisfying
\eqref{eq:seven-replace} for $j=l$, $v=w_p$ and $b=\lambda(p)$.
Its even part $V_{p,r}$ across $L_p$ also solves
\eqref{eq:signorini} in $B_{4r}$. Grouping upper bounds for the constants
and lower bounds for the radii, also in \eqref{eq:odd-low-growth}
with $\delta=\lambda_+-\lambda(p)$, gives a countable cover on
which \eqref{eq:mixed-basic} holds. In particular, on each piece
the stronger error bound $C_{802}r^{\lambda(p)+1}$ implies
\begin{equation}\label{eq:mixed-replacement}
 \|V_{p,r}-w_p^{\rm ev}\|_{L^\infty(B_{4r})}
 \le C_{802}r^{\lambda_0+1}.
\end{equation}

\subsection{Compactness at varying centres}

We describe a separable metric on the data at each point that allows
arbitrarily small scales relative to the distance between centres.
Let $\mathcal X=C_{\rm loc}(\R^7)\cap H^1_{\rm loc}(\R^7)$, with the
metric obtained by summing the uniform and $H^1$ distances on
$\overline B_i$, truncated at one and weighted by $2^{-i}$, over
$i\ge1$. Use a fixed smooth cutoff supported in the common coordinate
ball and equal to one near zero to extend $w_p$ to $\R^7$.
Let $\mathcal C_p$ be the set of limits in $\mathcal X$ of
$w_p(s\,\cdot)/H_p(s)$ as $s\downarrow0$. By
\cite[Proposition 5.9]{FZ25} at a fixed centre, this set is nonempty
and compact. Each $q\in\mathcal C_p$ solves \eqref{eq:signorini} in $\R^7$
with thin plane $L_p$, is homogeneous of degree $\lambda(p)$
and has $L^2(\mathbb S^6)$ norm one. Each such $q$ is even across $L_p$,
since its odd part extends harmonically and $\lambda(p)$ is nonintegral.

Attach to $p$ the orthogonal projection onto $L_p$, the value
$\lambda(p)$, the compact set $\mathcal C_p$ in the Hausdorff metric,
and the sequence
\[
 a_i(p)=\sup_{0<s<2^{-i}r_0}
   \operatorname{dist}_{\mathcal X}
     \big(w_p(s\,\cdot)/H_p(s),\mathcal C_p\big)
 \quad\text{for } i\ge1.
\]
At this fixed $p$, precompactness of the normalized rescalings
by \cite[Proposition~5.9]{FZ25} gives $a_i(p)\to0$. Equip
the set of pairs with the metric obtained by adding the Euclidean
distance to the distances of the attached data, using the supremum
norm for the sequence. The resulting space is separable. Indeed
$\mathcal X$ is a subspace of a countable product of separable
function spaces, finite subsets of a countable dense set approximate
compact sets, and the space $c_0$ is separable.

If $p_i\to p$ in this metric and $s_i\downarrow0$, it follows that,
after passage to a subsequence,
\begin{equation}\label{eq:mixed-compact}
 \frac{w_{p_i}(s_i\,\cdot)}{H_{p_i}(s_i)}\to q
 \quad\text{in }\mathcal X,\qquad q\in\mathcal C_p .
\end{equation}
For fixed $h$ and large $i$, we have $s_i<2^{-h}r_0$. Thus the
distance of the rescaling in \eqref{eq:mixed-compact} to $\mathcal C_p$
is bounded by $a_h(p_i)$ plus the Hausdorff distance between
$\mathcal C_{p_i}$ and $\mathcal C_p$. Its upper limit as $i\to\infty$
is at most $a_h(p)$. Letting $h\to\infty$ and using compactness of
$\mathcal C_p$ gives the required subsequence. Rotations tending to the identity may be used to identify
the planes. The functions $V_{p_i,s_i}(s_i\,\cdot)/H_{p_i}(s_i)$
converge to $q$ locally uniformly on $B_4$ by evenness of $q$
and \eqref{eq:mixed-replacement}, since
$s_i^{\lambda_0+1}/H_{p_i}(s_i)\le c_{10}^{-1}s_i^{\lambda_0+1-\lambda_+}$.
After identifying the planes, apply \eqref{eq:mixed-cacc} below to
the difference between each normalized replacement and $q$. The local
uniform convergence along the same subsequence then gives strong
convergence in $H^1_{\rm loc}(B_4)$.

\subsection{The mixed boundary condition}

Write $L=\{z=0\}$ and let $q$ be a limit in
\eqref{eq:mixed-compact} with $L_p=L$. Put
\[
 K(q)=\{X\in L:q(X)=0\},\qquad
 K^-(q)=\{X=(y,0)\in L:\partial_z q(y,0+)<0\},
\]
where the derivative is taken from the upper half-space.
For a ball $B$ centred at zero we consider even functions $Z$ in
$H^1_{\rm loc}(B)$ with zero trace on $K(q)$ and
\begin{equation}\label{eq:mixed-weak}
 \int_B\nabla Z\cdot\nabla\phi=0
 \quad\text{for every compactly supported }\phi\in H^1(B)
 \text{ with zero trace on }K(q).
\end{equation}
Both $Z$ and each admissible test function have zero trace on
$K(q)\cap B$. In dimension $d$ we understand zero trace on a
subset of the thin plane in the $\HH^{d-1}$-almost everywhere
sense. Here $d=7$. The relatively open sets $K^-(q)$ and
$L\setminus K(q)$ are nonempty. Indeed, the upper normal derivative is continuous by
\cite{AC06}. If it vanished throughout $L$, even reflection would
give a harmonic function. If the trace vanished throughout $L$,
odd reflection from above would give a harmonic function. Either
conclusion contradicts nonintegral homogeneity.

The set $K(q)\setminus K^-(q)$ has locally zero $H^1$ capacity.
In fact, the relative free boundary of $K(q)$ has locally finite
$\HH^5$ measure by \cite[Theorem 1.1]{FoSp18}. On the relative
interior of $K(q)$, odd reflection makes the upper derivative real
analytic. It cannot vanish on an open set by uniqueness of the
harmonic Cauchy problem. Its zero set there is covered by countably
many smooth hypersurfaces in $L$, by applying the implicit function
theorem to derivatives of minimal vanishing order minus one.
For completeness, a bounded set of finite $\HH^5$ measure admits
covers by balls of arbitrarily small radii with bounded sum of fifth
powers of the radii. Take cutoffs equal to one on the balls, supported in the
doubled balls, with gradients bounded by a constant times the
reciprocal radius. Their supremum has bounded $H^1$ norm and tends
to zero in $L^2$, hence weakly in $H^1$. By Mazur's lemma, we can choose convex
combinations of successive tails that converge strongly to zero
in $H^1$ and remain at least one in a neighbourhood of the set. This proves the capacity claim
by countable subadditivity.

Suppose $V_i$ and $\widehat V_i$ are even solutions of
\eqref{eq:signorini} in $B$ with thin plane $L$ and both sequences
converge locally uniformly to $q$ in $B$. Let $Z_i$ be scalar
multiples of $V_i-\widehat V_i$, or of $\partial_{e_i}V_i$ for unit
vectors $e_i\in L$. If $Z_i$ are locally bounded in $L^2$, then a
subsequence converges strongly in $L^2_{\rm loc}$ and weakly in
$H^1_{\rm loc}(B)$ to an even function $Z$ with zero trace on
$K(q)\cap B$ satisfying \eqref{eq:mixed-weak} in $B$.
We first derive the energy bound for any two solutions of
\eqref{eq:signorini} in $B$ with the same thin plane $L$.
The calculation allows different spherical boundary data. Indeed,
$V_i-\widehat V_i\le0$ on the support of $-\Delta V_i$
and $V_i-\widehat V_i\ge0$ on the support of $-\Delta\widehat V_i$.
Both measures are nonnegative, so $Z_i\Delta Z_i\ge0$ for scalar
multiples of the difference. For a smooth compactly supported cutoff
$\eta$ one obtains
\begin{equation}\label{eq:mixed-cacc}
 \int \eta^2 |\nabla Z_i|^2\le4\int |\nabla\eta|^2 Z_i^2 .
\end{equation}
For tangential derivatives apply this estimate to difference
quotients and pass to the limit, using strong $L^2$ convergence of
difference quotients of $H^1$ functions on interior balls.
On compact subsets of the opening $L\setminus K(q)$ the traces
of both solutions are eventually positive. On compact subsets of
$K^-(q)$ they eventually vanish, by the local one-sided $C^1$
estimates of \cite{AC06} and complementarity. The traces of $Z_i$
therefore vanish locally on $K^-(q)$ for large $i$, also for
tangential derivatives. Weak trace convergence gives zero trace of
the limit on $K(q)$ since the remaining set is null in $L$.
For tests in \eqref{eq:mixed-weak} supported away from
$K(q)\setminus K^-(q)$, we pass to the limit by weak $H^1$ convergence.
Near each compact subset of $B\cap(L\setminus K(q))$, $Z_i$
is harmonic for all sufficiently large $i$.
On $K^-(q)$ the tests have zero trace, so we may test separately
in the two half-balls.
To remove the exceptional set, take $H^1$ cutoffs $0\le\chi_j\le1$
equal to one near its intersection with the support of a bounded
test $\phi$, with $\|\chi_j\|_{H^1}\to0$ and $\chi_j\to0$ almost
everywhere. Then $(1-\chi_j)\phi\to\phi$ in $H^1$ by the product
rule and dominated convergence. Truncation gives arbitrary tests.

\begin{lemma}\label{lem:mixed-spectrum}
Fix a limit $q$ in \eqref{eq:mixed-compact} with $L_p=L$.
Thus $q$ is a nonzero even solution of \eqref{eq:signorini}
in $\R^7$ with thin plane $L$ and nonintegral degree of
homogeneity $\lambda(p)$. Let $Z\in H^1_{\rm loc}(B_1)\cap L^2(B_1)$
be even across $L$,
have zero trace on $K(q)\cap B_1$ and satisfy \eqref{eq:mixed-weak}
in $B_1$. Then $Z$ has an $L^2(B_1)$-orthogonal expansion in
homogeneous solutions of the same mixed problem. Their degrees
are positive and nonintegral. In particular
$N_Z(s)=\|Z(s\,\cdot)\|_{L^2(B_1)}$ satisfies
\[
 N_Z(1/2)^2\le N_Z(1)N_Z(1/4).
\]
For nonzero $Z$, equality implies homogeneity of a single degree.
\end{lemma}
\begin{proof}
On the upper unit hemisphere use the Dirichlet energy with form
domain consisting of $H^1$ functions vanishing on
$K(q)\cap\mathbb S^6$ in the trace sense. The eigenfunctions
solve $-\Delta_{\mathbb S^6}\phi=\mu\phi$ there, with this
Dirichlet condition and homogeneous Neumann condition on
$(L\setminus K(q))\cap\mathbb S^6$ in the weak formulation. Compactness of the
embedding into $L^2$ yields an orthonormal eigenbasis. With
multiplicities counted, the $j$th eigenvalue lies strictly between
the $j$th Neumann and Dirichlet eigenvalues of the hemisphere.
Indeed, inclusion of form domains gives the weak inequalities.
For equality with the Neumann eigenvalue, take a nonzero combination
of the first $j$ mixed eigenfunctions orthogonal to the first $j-1$
Neumann eigenfunctions. Both Rayleigh bounds must be equalities.
The combination is then a Neumann eigenfunction vanishing on the open
patch $K^-(q)\cap\mathbb S^6$, contrary to uniqueness for the Cauchy
problem. For the upper bound take a nonzero combination of the first $j$
Dirichlet eigenfunctions orthogonal to the first $j-1$ mixed
eigenfunctions. Equality would make this combination a mixed
eigenfunction. Its Dirichlet trace and its normal derivative would
then both vanish on $(L\setminus K(q))\cap\mathbb S^6$, again a
contradiction.

By even and odd reflection the two comparison spectra consist of
spherical harmonics. For each integer $k\ge0$, the multiplicity of
degree $k$ in the Neumann problem and of degree $k+1$ in the
Dirichlet problem is $\binom{k+5}{5}$ in both cases. In fact, the
even harmonic polynomials are specified by their traces of degree
$k$ on $L$, and the odd ones by their normal derivatives of degree
$k$. Every such datum has a unique polynomial extension by the
harmonic equation. Thus each mixed eigenvalue is $b(b+5)$ with
$k<b<k+1$ for some integer $k\ge0$.

On every annulus, slicing in polar coordinates gives an angular
function in the form domain for almost every radius. Indeed the trace
on the flat boundary in these coordinates is the angular trace for
almost every radius, by smooth approximation and the trace theorem.
Testing \eqref{eq:mixed-weak} against a radial cutoff supported
away from zero times an evenly reflected angular eigenfunction
gives the radial equation
$m''+6m'/s-b(b+5)m/s^2=0$ for its coefficient $m$.
Local square integrability with weight $s^6$ excludes $s^{-5-b}$.
Writing the remaining coefficient as $c_j s^{b_j}$ for the $j$th
eigenfunction, Parseval's identity and radial integration yield
\[
 N_Z(s)^2=2\sum_j\frac{|c_j|^2}{7+2b_j}s^{2b_j}.
\]
Cauchy--Schwarz gives the inequality. Equality for $Z\ne0$
requires $4^{-b_j}$ to be constant over all $j$ with $c_j\ne0$,
so only one degree occurs.
\end{proof}

\subsection{Estimates at consecutive radii}

For a unit vector $e\in L_p$ define
\[
 h_{p,e}(r)=\|\partial_e[V_{p,r}(r\,\cdot)]\|_{L^2(B_1)} .
\]
Thus the factor $r$ from differentiation is included in $h_{p,e}$.
For a pair $p'$ close to $p$ take the rotation $O$ of least angle
taking $L_p$ to $L_{p'}$, equal to the identity on the intersection
when the planes are distinct, and put
\[
 h_{p,p'}(r)=
 \|V_{p',r}(rO\,\cdot)-V_{p,r}(r\,\cdot)\|_{L^2(B_1)} .
\]

\begin{lemma}\label{lem:mixed-transfer}
Fix a piece of $\mathcal B_l$ on which \eqref{eq:mixed-basic}
and \eqref{eq:mixed-replacement} hold for the chosen even
solutions $V_{p,r}$ of \eqref{eq:signorini} in $B_{4r}$ with
thin plane $L_p$. After a further countable subdivision, each
piece admits an exponent
$\omega$ with $l+1<\omega<\lambda_0+1$, and constants
$r_1,C_{813}>0$ and $0<\sigma<1/2$ with the following properties.
For every $p,p'$ in the piece and every unit $e\in L_p$, both
$h=h_{p,e}$ and $h=h_{p,p'}$ satisfy
\begin{equation}\label{eq:mixed-inward}
 h(r/2)\le 2^{-l}h(r)+r^\omega
 \quad\text{for }0<r<r_1.
\end{equation}
In addition, for every unit vector $e\in L_p$,
\begin{equation}\label{eq:mixed-outward}
 h_{p,e}(R)\le C_{813}\bigl((R/r)^{l+1-\sigma}h_{p,e}(r)+R^\omega\bigr)
 \quad\text{for }0<r\le R<r_1,\ R/r\in\{2^j:j=0,1,\ldots\}.
\end{equation}
\end{lemma}

\begin{proof}
We first describe the limits that enter both inequalities. Fix $p$ on
the original piece. For $s_i\downarrow0$ take either unit directions
$e_i\in L_p$, or pairs $p_i'\to p$ in the metric of this section. Write $h_i$ for the corresponding
function and $Z_i$ for the function whose $L^2(B_1)$ norm is
$h_i(s_i)$ in the preceding definitions. Put $k=1$ for derivatives
and $k=0$ for differences. For $b=1/2,1/4$ we have
\begin{equation}\label{eq:mixed-rescale}
 \left|h_i(b s_i)-b^k\|Z_i(b\,\cdot)\|_{L^2(B_1)}\right|
 \le C_{814}s_i^{\lambda_0+1}.
\end{equation}
Indeed, the two replacements at a given centre differ on $B_{4bs_i}$
by $O(s_i^{\lambda_0+1})$ by \eqref{eq:mixed-replacement}.
For derivatives apply \eqref{eq:mixed-cacc} to this difference on
the smaller ball and include the scaling factor $b s_i$.

Suppose $a_i\ge c_{11}s_i^\omega$ for a fixed $c_{11}>0$, where
$\omega$ may also vary in a compact subinterval of $[l+1,\lambda_0+1)$, and
$h_i(s_i)\le C_{815}a_i$. By \eqref{eq:mixed-cacc}, after taking
a subsequence, $Z_i/a_i$ converges weakly in $L^2(B_1)$ and strongly
in $L^2_{\rm loc}(B_1)$ to a function $Z$. We claim that
either $Z$ is homogeneous of degree $\lambda(p)$ or there is
a $q\in\mathcal C_p$ such that $Z$ is even across $L_p$, has
zero trace on $K(q)\cap B_1$ and satisfies \eqref{eq:mixed-weak}
in $B_1$.
For derivatives this follows from \eqref{eq:mixed-compact} and
the compactness argument preceding Lemma~\ref{lem:mixed-spectrum}.
For differences put
$J_i=\max\{H_p(s_i),H_{p_i'}(s_i)\}$. When $J_i/a_i$ is bounded, pass to a subsequence on which
both $H_p(s_i)/a_i$ and $H_{p_i'}(s_i)/a_i$ converge. Applying
\eqref{eq:mixed-compact} at both centres then gives a linear
combination of two homogeneous functions of degree $\lambda(p)$.
If $J_i/a_i\to\infty$, divide both rescaled replacements by $J_i$.
Their difference has $L^2(B_1)$ norm $h_i(s_i)/J_i\to0$. Since
$\max\{H_p(s_i)/J_i,H_{p_i'}(s_i)/J_i\}=1$, \eqref{eq:mixed-compact}
gives a common nonzero limit on $B_1$ after passage to a subsequence. Thus we may use
\eqref{eq:mixed-weak} also in this case. These alternatives exhaust
the subsequences needed in the proof.

We now show that for each fixed $\omega\in(l+1,\lambda_0+1)$ there is $\rho_p>0$ such that for all $0<s<\rho_p$ one has
\begin{equation}\label{eq:mixed-propagation}
 h(s/2)>2^{-l}h(s)+s^\omega
 \quad\Longrightarrow\quad
 h(s/4)>2^{-l}h(s/2)+(s/2)^\omega
\end{equation}
for all directions at $p$ and all $p'$ on the original piece with
$\operatorname{dist}(p',p)<\rho_p$.
Otherwise take a sequence as above violating
\eqref{eq:mixed-propagation} with
$a_i=h_i(s_i/2)>s_i^\omega$. Pass to a subsequence on which
$s_i^\omega/a_i\to\eta\in[0,1]$. Since $\lambda_0+1>\omega$,
\eqref{eq:mixed-rescale} and weak lower semicontinuity give
\[
 N_Z(1)\le2^l(1-\eta),\qquad
 2^{-k} N_Z(1/2)=1,\qquad
 4^{-k} N_Z(1/4)\le 2^{-l}+2^{-\omega}\eta .
\]
For a solution of \eqref{eq:mixed-weak} we use the inequality
in Lemma~\ref{lem:mixed-spectrum}. In the other case the same
inequality holds with equality since $N_Z(s)=s^{\lambda(p)}N_Z(1)$.
Thus
\[
 1\le(1-\eta)(1+\eta/2)\le1 .
\]
Consequently $\eta=0$ and $N_Z(1/2)^2=N_Z(1)N_Z(1/4)$.
In the mixed case Lemma~\ref{lem:mixed-spectrum} now gives
homogeneity. In either case $N_Z(1/2)/N_Z(1)=2^{k-l}$ forces
degree $l-k$, contrary to nonintegrality. This proves \eqref{eq:mixed-propagation}.

For either choice of $h$, the estimate $h(s)\le C_{816}s^{\lambda_0}$
follows from \eqref{eq:mixed-basic} and
\eqref{eq:mixed-replacement}, using \eqref{eq:mixed-cacc} with
the zero thin obstacle solution for the gradient bound.
Iterating \eqref{eq:mixed-propagation} at the same centres or with
the same direction would give $h(2^{-j}s)\ge c_{12}2^{-lj}$ for
all $j\ge1$ if the premise held. Since $\lambda_0>l$, this proves
\eqref{eq:mixed-inward} for the indicated choices. In fact we can
take the error to be $s^\omega/2$ throughout, decreasing $\rho_p$
if necessary. Apply the same argument to $2h$ and $2Z_i$.
The factor two changes only the constants in \eqref{eq:mixed-rescale}
and the growth bound.

For the outward estimate we show that, after decreasing $\rho_p$,
there are $l+1<\omega<\lambda_0+1$, $C_{817}>0$ and $0<\sigma<1/2$ such that
\begin{equation}\label{eq:mixed-out-step}
 h_{p,e}(2s)\le2^{l+1-\sigma}h_{p,e}(s)+C_{817}s^\omega
 \quad\text{for }0<2s<\rho_p
\end{equation}
uniformly in $e$. If this fails for all such $\omega$, put $\omega_i=l+1+1/i$ for
sufficiently large $i$ and take $t_i\downarrow0$ and $e_i$
such that for $h_i=h_{p,e_i}$,
\[
 h_i(2t_i)>2^{l+1-1/i}h_i(t_i)+ i t_i^{\omega_i}.
\]
Choose $u_i$ maximizing $h_i(u)/u^{\omega_i}$ over $u=2^j t_i$, $j\ge1$,
up to a fixed small outer radius. Since the maximum tends to infinity
and $h_i(u)\le C_{816}u^{\lambda_0}$, we have $u_i\to0$ and $2u_i$
is among the radii for large $i$. Also
\[
 h_i(2u_i)\le2^{\omega_i}h_i(u_i),\qquad
 h_i(u_i/2)\le 2^{-l-1+1/i}h_i(u_i) .
\]
For the second inequality use the initial strict inequality when
$u_i=2t_i$ and maximality otherwise. Apply the limit argument at
$s_i=2u_i$ with $a_i=h_i(u_i)$ and $k=1$. Here $a_i/(2u_i)^{\omega_i}\to\infty$
by the lower bound at $2t_i$. Formula
\eqref{eq:mixed-rescale} gives
\[
 N_Z(1)\le2^{l+1},\qquad 2^{-1}N_Z(1/2)=1,\qquad
 4^{-1}N_Z(1/4)\le 2^{-l-1} .
\]
Equality in Lemma~\ref{lem:mixed-spectrum} now forces degree $l$,
again a contradiction. This proves \eqref{eq:mixed-out-step}.
Its dyadic iteration gives \eqref{eq:mixed-outward}, since the
error sum divided by $R^\omega$ is bounded by a geometric series of
ratio at most $2^{-\sigma}$.

The exponent $\omega$ just obtained can be decreased to a rational
number greater than $l+1$ in the outward estimate. For that fixed
exponent apply the inward estimate, reducing $\rho_p$ as needed.
Finally group equal exponents and restrict $\rho_p$ and $\sigma$ from below and $C_{817}$
from above by countably many positive bounds. By separability partition each group further into sets of diameter smaller than
the bound for $\rho_p$ in the metric used in
\eqref{eq:mixed-propagation}. The two estimates then hold uniformly
on each piece.
\end{proof}

\subsection{The parameter increment at nonintegral frequencies}
\label{sec:mixed-pairs}

We continue on a piece supplied by Lemma~\ref{lem:mixed-transfer}.
For two pairs $p=(x,s)$ and $p'=(x',t)$ with $s\le t$, set
\[
 d=x'-x,\qquad r=|d|,\qquad
 T(X)=u^t(x+X)-u^s(x+X),\qquad
 M(R)=\sup_{B_R}T
\]
for $R$ small. Write $L=L_p$, choose a unit normal $n$ to $L$,
and write $X=(y,z)$ with $z=X\cdot n$. The superscript
$\mathrm{ev}$ denotes the even part across $L$.
Let $d_L$ and $d_{L'}$ be the orthogonal projections of $d$
onto $L$ and $L'=L_{p'}$, respectively. For all sufficiently
small $r>0$ these projections are nonzero, as shown below. Put
\[
 e=d_L/|d_L|,\qquad e'=-d_{L'}/|d_{L'}|.
\]
For a function $f$ put
\[
 [f]_R=\left(\fint_{B_R}|f|^2\right)^{1/2}.
\]

\begin{proposition}\label{prop:transfer}
On each piece of Lemma~\ref{lem:mixed-transfer} there are
$C_{901},r_0>0$ such that for all $p=(x,s)$ and $p'=(x',t)$
in the piece with $s\le t$ and $r=|x'-x|$,
\begin{equation}\label{eq:mixed-fourth}
 M(r)+h_{p,e}(r)+h_{p',e'}(r)\le C_{901}r^\omega
 \quad\text{for }0<r<r_0 .
\end{equation}
\end{proposition}

\begin{proof}
We first compare $M$ at two radii. Uniformly on the piece we have
\begin{equation}\label{eq:mixed-M}
 M(R)\le C_{902}(R/r)^{3/2}M(r)+C_{903}R^8
 \quad\text{for }0<r\le R<R_0
\end{equation}
for a fixed small $R_0>0$. Indeed, ordering and
\eqref{eq:obstacle} give $T\ge0$ and
$\Delta T=\ind_{\{u^s(x+\cdot)=0<u^t(x+\cdot)\}}$
in $B_1-x$. Thus $T$ is subharmonic and is harmonic in the
positive phase of $u^s(x+\cdot)$. The quadratic approximation
with a uniform cubic error places the contact set inside
$|z|\le C_{904}|X|^{3/2}$. In particular, the two cones
$\{\pm z>\eta |X|\}$ lie in the positive phase at small radii for each
fixed $\eta>0$. Choose $\eta$ small enough that the first Dirichlet
eigenfunction of the spherical section of each cone has homogeneous
harmonic extension of degree less than $3/2$. This follows from
the Rayleigh principle by exhaustion of a hemisphere.
By Harnack's inequality on a slightly wider cone followed by comparison
with these homogeneous extensions on the two cones, we obtain
\[
 \max_{\pm}T(\pm Rn)\le C_{905}(R/r)^{3/2}M(r).
\]
In fact, on the spherical section at radius $R$, $T$ is bounded
below by a fixed multiple of its value on the corresponding axis.
Normalize the angular eigenfunction to have value one on the axis and
evaluate the lower comparison at radius $r/2$.

For $0<\epsilon<1/4$, Harnack's inequality also controls $T$ on
$B_{2R}\cap\{|z|\ge\epsilon R\}$ by
$C_{906}(\epsilon)\max_{\pm}T(\pm Rn)$ at sufficiently small radii.
The submean inequality on balls of radius $R/2$ centred in $B_R$
therefore gives
\[
 M(R)\le C_{907}(\epsilon)(R/r)^{3/2}M(r)
                  +C_{908}\epsilon M(2R),
\]
where $C_{908}$ is dimensional, by the relative volume of the slab.
Fix $\epsilon$ so that $C_{908}\epsilon<2^{-8}$. On iteration up to
a fixed small outer radius the coefficients of $(R/r)^{3/2}M(r)$
form a geometric sum of ratio $2^{3/2}C_{908}\epsilon<1$.
If $2^k R$ lies in the fixed outer interval, local boundedness
gives $(C_{908}\epsilon)^kM(2^k R)=O(R^8)$, proving \eqref{eq:mixed-M}.

Choose a normal $n'$ to $L_{p'}$ with $n'\cdot n\ge0$,
and an orthogonal map $O$ with $On=n'$ so that
\begin{equation}\label{eq:mixed-align}
 |d\cdot n|\le C_{909}r^2,\qquad
 |n'-n|+\|O-I\|\le C_{910}r.
\end{equation}
For the first bound, ordering gives $0\le u^s(x+d)\le u^t(x')=0$,
so $\nabla u^s(x+d)=0$. Differentiating $U_p=P_{l,p}+w_p$ at
$d$ and using \eqref{eq:mixed-basic} gives
$0=(d\cdot n)n+O(r^2)$. For the second, the harmonic polynomial
$p_{2,p'}(X)-p_{2,p}(d+X)$ is bounded below by $-C_{911}r^3$
on $B_{3r}$ and is nonpositive at zero. Harnack's inequality
after adding $C_{911}r^3$ bounds its absolute value by $C_{912}r^3$
on $B_{2r}$. Comparison of the quadratic coefficients proves
the asserted normal bound, and we take the rotation of least angle.

In view of \eqref{eq:mixed-align}, $|d_L|/r\to1$ and
$|d_{L'}|/r\to1$. Suppose first that the bound for
$M(r)+h_{p,e}(r)$ fails. Choose a sequence with $r\downarrow0$ and
$(M(r)+h_{p,e}(r))/r^\omega\to\infty$, suppressing the sequence index.
For a fixed dyadic number $A\ge1$ set $R=Ar$ and define
\[
 \begin{aligned}
 W_R(X)&=V_{p',R}(OX)-V_{p,R}(X),\\
 F_R(X)&=V_{p,R}(X+d_L)-V_{p,R}(X),\\
 G(X)&=\bigl[T(d+\cdot)\bigr]^{\rm ev}(X).
 \end{aligned}
\]
Here $V_{p,R}$ and $V_{p',R}$ solve \eqref{eq:signorini}
in $B_{4R}$ with thin planes $L_p$ and $L_{p'}$, respectively.
Since $O L_p=L_{p'}$, both terms of $W_R$ solve
\eqref{eq:signorini} with thin plane $L_p$. On $B_R$ one has
\begin{equation}\label{eq:mixed-compare}
 W_R=F_R+G+O_A(r^{\lambda_0+1}).
\end{equation}
At the common point $x'+X$, subtract the expansion of $u^s$ at
$x$ from that of $u^t$ at $x'$. The polynomial
$J(X)=P_{l,p'}(X)-P_{l,p}(d+X)$ is harmonic and bounded below by
$-C_{926}(A)r^{\lambda_0}$ on $B_{3R}$, by ordering and
\eqref{eq:mixed-basic}. At zero, $J(0)\le C_{927}r^{l+2}$ by
\eqref{eq:odd-square}. Thus $\sup_{B_{2R}}|J|\le C_{928}(A)r^{\lambda_0}$
by Harnack's inequality. Orient both $A_{l,p}$ and $A_{l,p'}$
along the chosen normals. On $X\in B_R$ with $X\cdot n>R/2$
their sum at $d+X$ and $X$, respectively, exceeds $R/2$ for small $r$
by \eqref{eq:mixed-align}. Factoring the squares gives a bound
$C_{929}(A)r^{\lambda_0-1}$ on their difference there and hence
on $B_R$ by polynomial norm equivalence. On $L\cap B_R$ their
sum is $O_A(r^2)$, so $J=O_A(r^{\lambda_0+1})$ there. Since the
even part of a harmonic polynomial is determined by its trace,
the same bound holds for $J^{\rm ev}$ on $B_R$.
The gradient estimates for the
remainders show that replacing $X$ by $OX$ at $p'$ and $d$ by
$d_L$ at $p$ costs $O_A(r^{\lambda_0+1})$, where $\lambda_0>l$
is the fixed lower frequency bound. Taking even parts and using
the approximation by $V_{p,R}$ and $V_{p',R}$ proves
\eqref{eq:mixed-compare}.

Define
\[
 m=\max\{M(r),h_{p,e}(r)\}.
\]
Then $r^\omega=o(m)$. By \eqref{eq:mixed-M},
\begin{equation}\label{eq:mixed-G}
 \limsup_{r\downarrow0}\frac{[G]_{Ar}}m\le C_{913}A^{3/2}
 \quad\text{for each fixed dyadic }A\ge1 .
\end{equation}
All limits in this proof are along the chosen sequence. In $F_R$ we may replace $V_{p,R}$ by $V_{p,2R}$ at a cost of
$O_A(r^{\lambda_0+1})$, since \eqref{eq:mixed-replacement} compares
both functions with $w_p^{\rm ev}$ on $B_{2R}$. Integrating the tangential derivative on the segment
and using the inclusion $B_R+[0,1]d_L\subset B_{2R}$ gives
\[
 [F_R]_R\le C_{914}A^{-1}h_{p,e}(2R)+O_A(r^{\lambda_0+1}).
\]
Consequently, by \eqref{eq:mixed-outward},
\eqref{eq:mixed-compare} and \eqref{eq:mixed-G},
\[
 \limsup_{r\downarrow0}\frac{h_{p,p'}(Ar)}m
 \le C_{915}\bigl(A^{l-\sigma}+A^{3/2}\bigr).
\]
For fixed dyadic $B\ge A$ we may first apply this estimate at $B$
and then iterate \eqref{eq:mixed-inward} down to $A$. Since the
sum of the errors is $O_B(r^\omega)=o(m)$, we obtain
\[
 \limsup_{r\downarrow0}\frac{h_{p,p'}(Ar)}m
 \le C_{915}(A/B)^l\bigl(B^{l-\sigma}+B^{3/2}\bigr).
\]
Letting $B\to\infty$ gives
\begin{equation}\label{eq:mixed-Wzero}
 [W_{Ar}]_{Ar}=o_A(m)\qquad\text{for every fixed dyadic }A\ge1 .
\end{equation}

It remains to recover the derivative from the finite differences
in \eqref{eq:mixed-compare}. For dyadic $A\ge1$ put
\[
 D(A)=\limsup_{r\downarrow0}\frac{h_{p,e}(Ar)}{Am}.
\]
By \eqref{eq:mixed-outward}, $D(A)\le C_{916}A^{l-\sigma}$.
For $A\ge4$ we claim
\begin{equation}\label{eq:mixed-derivative}
 D(A)\le C_{917}A^{3/2}+C_{918}A^{-1}D(2A).
\end{equation}
Indeed, let $V$ be an even solution of \eqref{eq:signorini}
in $B_{4R}$ with thin plane $L_p$. For a unit vector $e\in L_p$
and $0<|a|<R$, put $Z=(V(\cdot+ae)-V)/a$ on $B_{3R}$.
Complementarity of the two translates gives $Z\Delta Z\ge0$ there. Testing with a squared cutoff times $Z$ and
passing to the limit gives
\[
 [\nabla\partial_e V]_{3R/2}
 \le C_{919}R^{-1}[\partial_e V]_{2R}
 \quad\text{when }V\text{ solves the problem on }B_{4R}.
\]
The passage to the limit follows from strong local $L^2$ convergence
of the difference quotients and weak compactness in $H^1$.
The same test for the difference $V_{p,R}-V_{p,2R}$ gives
\[
 [\nabla(V_{p,R}-V_{p,2R})]_{2R}
      \le C_{920}R^{\lambda_0},
\]
since both functions differ from the same even remainder by
$O(R^{\lambda_0+1})$ on $B_{3R}$. By integration along segments
of length $|d_L|\le R/4$, the preceding estimates give
\[
 \begin{aligned}
 [F_R-|d_L|\partial_e V_{p,R}]_R
 &\le C_{921}r^2[\nabla\partial_e V_{p,R}]_{3R/2}\\
 &\le C_{922}A^{-2}h_{p,e}(2R)+O_A(r^{\lambda_0+1}).
 \end{aligned}
\]
Since $|d_L|/r\to1$, dividing by $m$ and using
\eqref{eq:mixed-compare}, \eqref{eq:mixed-G} and
\eqref{eq:mixed-Wzero} proves \eqref{eq:mixed-derivative}.
Applying \eqref{eq:mixed-derivative} $l-1$ times, with the initial bound
$D(2^{l-1}A)\le C_{916}(2^{l-1}A)^{l-\sigma}$, yields
$D(A)\le C_{923}A^{3/2}$.

For any fixed dyadic $A_0\ge1$, iteration of
\eqref{eq:mixed-inward} from $Ar$ to $A_0r$ gives
\[
 D(A_0)\le (A_0/A)^{l-1}D(A)
 \quad\text{for dyadic }A\ge\max\{A_0,4\}.
\]
Sending $A$ to infinity shows $D(A_0)=0$. In particular
$h_{p,e}(r)=o(m)$, so $M(r)=m$ eventually. On the other hand,
$D(8)=0$ gives $[F_{4r}]_{4r}=o(m)$, and therefore
$[G]_{4r}=o(m)$ by \eqref{eq:mixed-compare} and
\eqref{eq:mixed-Wzero}. Since $0\le T(d+X)\le2G(X)$,
the submean inequality on balls of radius $r$ with centres in $B_r$
gives $M(r)\le C_{924}[G]_{4r}=o(m)$. This contradiction gives
$M(r)+h_{p,e}(r)\le C_{925}r^\omega$.

Finally interchange the centres, replace $d$ by $-d$ and $O$
by $O^{-1}$, and take even parts with respect to $L'$. To check
the polynomial estimate in this order, the new polynomial is
\[
 P_{l,p}(X)-P_{l,p'}(X-d)=-J(X-d).
\]
It is already $O_A(r^{\lambda_0})$ on $B_R$ by the forward bound
on $B_{2R}$, since $r\le R$. Moreover $|d\cdot n'|=O(r^2)$ by
\eqref{eq:mixed-align}. Factoring on the cap $X\cdot n'>R/2$
and restricting to $L'$ as before gives the reversed even error
$O_A(r^{\lambda_0+1})$. The increment in \eqref{eq:mixed-compare}
is now the even part of $-T(X)$ across $L'$.
Its norm is still bounded by \eqref{eq:mixed-M}, taken at the
original earlier centre. If $h_{p',e'}(r)/r^\omega\to\infty$
along a sequence, use $m=\max\{M(r),h_{p',e'}(r)\}$.
All the estimates through \eqref{eq:mixed-derivative} hold in the
interchanged coordinates since they use only absolute values
of the increment. They give $h_{p',e'}(r)=o(m)$, whereas
$M(r)\le C_{925}r^\omega$ implies $m=h_{p',e'}(r)$ eventually.
This proves \eqref{eq:mixed-fourth}.
\end{proof}

\subsection{The dimensions of the Lipschitz graphs}
\label{sec:two-dimensional-reduction}

Fix a piece of Proposition~\ref{prop:transfer}. Choose
$R_0>0$ smaller than the radii $r_1$ of Lemma~\ref{lem:mixed-transfer}
and $r_0$ of Proposition~\ref{prop:transfer}, and sufficiently
small for \eqref{eq:mixed-basic} and \eqref{eq:mixed-replacement}.
For a pair $p$ on this piece define
\[
 \widehat T_p=\left\{v\in L_p:
    \sup_{0<R<R_0}R^{1-\omega}[\partial_v V_{p,R}]_R<\infty\right\}.
\]
Linearity of differentiation and the triangle inequality show that
$\widehat T_p$ is a vector space. Each limit $q$ in \eqref{eq:mixed-compact}
at the fixed pair $p$ is invariant under translations along $\widehat T_p$.
Indeed, the quadratic mean on $B_1$ of the derivative in any
direction $v\in \widehat T_p$ of $V_{p,R}(R\,\cdot)/H_p(R)$ is at most
$C_{951}(v)R^\omega/H_p(R)$, which tends to zero by
\eqref{eq:mixed-basic}. Homogeneity gives invariance everywhere.
Since the trace of $q$ is nonzero somewhere and vanishes at zero,
we have $\dim \widehat T_p\le5$.

Fix $p=(x,t)$ and let $x'\to x$ with $p'=(x',t')$ on the same
piece and $x'\ne x$. By \eqref{eq:mixed-align}, each limiting direction of
$(x'-x)/|x'-x|$ is also a limit of the corresponding unit projected
directions $e$. We claim that each such limit belongs to $\widehat T_p$.
In fact, with $r=|x'-x|$, Proposition~\ref{prop:transfer}
gives $h_{p,e}(r)\le C_{952}r^\omega$, and \eqref{eq:mixed-outward}
bounds $h_{p,e}(2^j r)$ by $C_{953}(2^j r)^\omega$ for every $j\ge0$
with $2^j r<R_0$. For fixed $0<R<R_0/2$ choose $j$ so that
$R\le 2^j r<2R$. By \eqref{eq:mixed-replacement} and \eqref{eq:mixed-cacc},
$[\nabla(V_{p,R}-V_{p,2^j r})]_R\le C_{954}R^{\lambda_0}$. Since $\lambda_0>\omega-1$, we obtain
$[\partial_e V_{p,R}]_R\le C_{955}R^{\omega-1}$.
For any convergent sequence of projected directions, pass to
the limit along that sequence at each fixed $R<R_0/2$.
On $R_0/2\le R<R_0$ the defining supremum is finite by
$h_{p,e}(R)\le C_{816}R^{\lambda_0}$ uniformly in $e$.
This proves the claim. The graph argument of Section~\ref{sec:intro} proves the following
consequence, with $\widehat T_p$ defined on each piece as above.

\begin{corollary}\label{cor:transfer}
For $0\le d\le5$, the spatial projection of the pairs with
$\dim \widehat T_p\le d$ lies in countably many $d$-dimensional Lipschitz
graphs. On a further countable subdivision,
\[
 |t-s|\le C_{956}|x-x'|^{\omega-1}
 \quad\text{for pairs }(x,s),(x',t)\text{ in a piece}.
\]
In particular $\LL^1(\pi_t\mathcal B_5)=0$. The same conclusion
holds on $\mathcal B_l$ restricted to $\dim \widehat T_p\le l$.
\end{corollary}
\begin{proof}
At the earlier pair $p=(x,s)$, \eqref{eq:seven-gradient} and
$A_{l,p}=z+O(|X|^2)$ give $|z|\le C_{957}|X|^2$ on $K_p$ near zero. Applying
\eqref{eq:intro-cap} at radius $r/2$ with $X=rn/2$ gives
$M(r)\ge c_p(t-s)r$ for small
$r>0$. Localizing the constants and applying \eqref{eq:mixed-fourth}
gives the modulus. If $d\le l$, covering the bounded parameter
domains of the graphs by $O(r^{-d})$ cubes of side $r$ gives a total
length at most $C_{958}r^{\omega-1-d}$, which tends to zero.
\end{proof}

\subsection{A lower estimate for the increase of the solution}
\label{sec:openinggain}

There is a second gain in the parameter estimate when a limiting
profile is positive on part of the thin space. For this purpose,
the position of that part may vary with scale.

\begin{lemma}\label{lem:openinggain}
Let $(u^t)_{t\in I}$ satisfy the hypotheses of Theorem~\ref{thm:main}.
Fix a rank-one pair $p=(x,s)$, choose a unit normal $n$ to $L_p$
and write $X=(y,z)\in L_p\times\R$ with $z=X\cdot n$.
Let $K_p=\{X:u^s(x+X)=0\}$. Suppose there exist $C_{1101},r_p>0$
and $0<b<1/16$ such that
\[
 \begin{aligned}
 |z|&\le C_{1101}|X|^2 &&\text{on }K_p\cap B_{r_p},\\
 B_{br}(Y_r)\cap K_p&=\varnothing &&\text{for some }Y_r\in L_p\cap B_{r/2}
       \text{ at each }0<r<r_p .
 \end{aligned}
\]
There are $\eta\in(0,1)$ and $c_p,\rho_p>0$ such that
\[
 u^t(x+rn)-u^s(x+rn)\ge c_p(t-s)r^{1-\eta}
       \quad\text{for }s<t<1,\quad 0<r<\rho_p .
\]
\end{lemma}
\begin{proof}
Take $B>12(C_{1101}+1)$ and define
\[
 H(X)=|z|+B(z^2-|y|^2/6),\qquad
 g_t(X)=\frac{u^t(x+X)-u^s(x+X)}{t-s}.
\]
The function $H$ is harmonic on $\{H>0\}$ and is strictly negative
on $K_p\setminus\{0\}$ near the origin. Thus $g_t$ is nonnegative
and harmonic on $\{H>0\}$ there. On a sufficiently small fixed
sphere, its minimum on $\{H\ge0\}$ is bounded below uniformly in
$t$ by the compact-set comparison of Section~\ref{sec:intro}.
The maximum principle gives $g_t\ge aH$ inside the sphere with
$a>0$ independent of $t$.

Suppose this bound holds in $B_r$. In $B_{br}(Y_r)$ the function
$g_t$ is harmonic by hypothesis. At $Y_r+(br/2)n$ it is bounded
below by $abr/4$ for small $r$. By Harnack's inequality it is at
least $c_1 ar$ on $B_{br/4}(Y_r)$ with $c_1$ independent of $r,t,a$.
Choose $0<\tau<\min\{b/8,c_1/4\}$. At each of the points
$Y_r\pm\tau rn$ the nonnegative harmonic function $g_t-aH$
is therefore at least $c_1ar/2$. For each fixed $0<\chi<1/4$
Harnack's inequality now yields
\[
 g_t-aH\ge c_2(\chi)ar
 \quad\text{on }\partial B_{3r/4}\cap\{|z|\ge\chi r\}.
\]
Indeed, after rescaling, a finite chain of balls in
$B_1\cap\{\pm z>\min(\tau,\chi)/2\}$ joins the indicated points
to either cap in the corresponding half-ball. These two rescaled
regions lie in $\{H(r\,\cdot)>0\}$ for small $r$.

Set $R=3r/4$ and
\[
 \Psi(X)= H(X)(1/2-|X|^2/R^2)+A H(X)^3/R^2 .
\]
To check subharmonicity on $\{H>0\}\cap B_R$, use
$X\cdot\nabla H=2H-|z|$ and $|\nabla H|\ge1$. In dimension seven,
\[
 R^2\Delta\Psi=-14H-4X\cdot\nabla H+6AH|\nabla H|^2
           \ge(6A-22)H .
\]
Take $A=4$ and then $\chi>0$ sufficiently small. On
$\partial B_R\cap\{H>0,\ |z|<\chi r\}$ we have $\Psi\le0$
for small $r$, since $H\le\chi r+Br^2$. On the remaining spherical
part $|\Psi|\le C_{1102}r$. By comparison on $\{H>0\}\cap B_R$
we conclude that $g_t-aH\ge c_3 a\Psi$ for some $c_3>0$.
Since $\Psi\ge H/18$ on $\{H>0\}\cap B_{r/2}$ and $g_t\ge0$
where $H\le0$, we have $g_t\ge (1+c_3/18)aH$ throughout $B_{r/2}$.
Reducing $c_3$ if needed and iterating at dyadic radii proves
the claim with $\eta=\log_2(1+c_3/18)$.
\end{proof}

Here $\eta$ can be chosen to depend only on $b$. Indeed, $B$ affects
the radius from which the comparison applies. After imposing
$Br\le\min\{\chi,\tau,b\}/100$, the constants in the Harnack
inequalities and the comparison with $\Psi$ can be fixed in terms
of $b$ alone.

\begin{lemma}\label{lem:uniformopening}
There are $b\in(0,1/16)$ and $\epsilon>0$ with the following
property. Let $q$ be an even homogeneous solution of
\eqref{eq:signorini} in $\R^7$ with thin plane $L=\{z=0\}$,
of degree strictly between three and four,
with $\int_{\mathbb S^6}q^2=1$. Then for some $Y\in L\cap B_{1/2}$,
\[
 q\ge\epsilon\quad\text{in }B_{2b}(Y).
\]
\end{lemma}
\begin{proof}
Suppose the assertion fails. Choose a sequence $q_i$ for which
the conclusion fails with $b=\epsilon=1/i$, taking $i>16$.
The degrees $\lambda_i$ converge along a subsequence to
$\lambda\in[3,4]$. The spherical normalization and homogeneity
bound the local $L^2$ norms. Since $q_i^2$ is subharmonic, the
local uniform norms are bounded as well. By the one-sided estimates
of \cite{AC06}, a subsequence converges in $C^1$ on compact subsets
of the closed upper half-space. Its limit $q$ has unit spherical norm
and vanishes on $L\cap B_{1/2}$ by the choice of $q_i$. By homogeneity
it vanishes on $L$. Its odd reflection from above is harmonic in
$\R^7$ and hence is a polynomial of degree three or four. In degree
four the upper normal derivative on $L$ would be an odd polynomial
which is everywhere nonpositive. Its vanishing, together with the
zero trace, would force $q=0$ by uniqueness of harmonic Cauchy data.
Thus $\lambda=3$ and $\partial_z q(\cdot,0+)$ is a nonzero
nonpositive quadratic form.

Let $\Omega=\mathbb S^6\cap\{z>0\}$ and let $D$ be the span of
the Dirichlet eigenfunctions on $\Omega$ with eigenvalues at most
$3(3+5)=24$. By odd reflection the next eigenvalue is $4(4+5)=36$.
Put $v_i=q_i|_\Omega$ and $\Lambda_i=\lambda_i(\lambda_i+5)$.
The trace of $v_i$ is nonzero, since odd reflection would otherwise
give integral homogeneity. Homogeneity and harmonicity in $\{z>0\}$ give
$-\Delta_{\mathbb S^6}v_i=\Lambda_i v_i$ in $\Omega$.
On $\partial\Omega$ the functions in $D$ have zero trace and
$v_i\partial_\nu v_i=0$ by complementarity, where $\nu$ is
the outer conormal. Integration by parts gives
\[
 \int_\Omega\nabla_{\mathbb S^6}v_i\cdot\nabla_{\mathbb S^6}w
   =\Lambda_i\int_\Omega v_iw
 \quad\text{for } w\in D+\operatorname{span}\{v_i\}.
\]
For $w=d+c v_i$ with $d\in D$, the identity shows that
$\int_\Omega(|\nabla_{\mathbb S^6}w|^2-\Lambda_i w^2)$ is unchanged
when $w$ is replaced by $d$. Since $\Lambda_i>24$, this integral is
nonpositive, giving the Rayleigh bound $\Lambda_i$ for $w\ne0$. Choose $w_i$ in the sum, orthogonal
to $D$ in $L^2(\Omega)$ and of norm one. A subsequence converges
weakly in $H^1(\Omega)$ and strongly in $L^2(\Omega)$ to $w$.

On each compact subset of the equator where $\partial_z q<0$,
the trace of $v_i$ eventually vanishes by $C^1$ convergence from
above and complementarity. The trace of $w_i$ then vanishes there
as well, since every element of $D$ has zero trace. Since the
exceptional set is the zero set of a nonzero quadratic form on
the equator, it has surface measure zero. Weak trace convergence
therefore gives $w\in H^1_0(\Omega)$. Weak lower semicontinuity and $\Lambda_i\to24$ bound the Rayleigh
quotient of $w$ by $24$. Since $\|w\|_{L^2(\Omega)}=1$ and $w\perp D$,
the Dirichlet variational principle bounds the same quotient below
by $36$, a contradiction.
\end{proof}

\begin{corollary}\label{cor:uniformopening}
For a constant $\eta\in(0,1)$ depending only on the dimension,
$\mathcal B_3$ admits a countable cover by sets on each of which
\[
 |t-s|\le C_{1103}|x'-x|^{3+\eta}
 \quad\text{for any two pairs }(x,s),(x',t)\text{ in the set}.
\]
\end{corollary}
\begin{proof}
At a fixed $p\in\mathcal B_3$ the first hypothesis of
Lemma~\ref{lem:openinggain} follows from \eqref{eq:seven-gradient}
and $A_3=z+O(|X|^2)$. For the second, use the value of $b$ from
Lemma~\ref{lem:uniformopening}. If the asserted ball failed to exist
along some $r_i\downarrow0$, pass to a subsequence in
\eqref{eq:mixed-compact} and choose $Y$ for its limit $q$ as in
Lemma~\ref{lem:uniformopening}. Then $w_p(r_i\,\cdot)/H_p(r_i)$
is at least $\epsilon/2$ on $B_b(Y)$ for large $i$. At contact
points in this ball the same quotient is at most
$C_{1104}r_i^5/H_p(r_i)=o(1)$ by \eqref{eq:odd-square} and
\eqref{eq:mixed-basic}. This proves the second hypothesis.
After bounding $c_p,\rho_p$ of Lemma~\ref{lem:openinggain} from
below on countably many pieces, apply that lemma at radius $r/2$
at the earlier pair, with $r=|x'-x|$. By Proposition~\ref{prop:transfer}
we have $c_p(t-s)(r/2)^{1-\eta}\le M(r)\le C_{901}r^\omega$ for
$s<t$ and sufficiently small $r$. A further subdivision by small cubes therefore gives the
stronger exponent $\omega-1+\eta>3+\eta$ on each piece.
\end{proof}

\subsection{Comparison when the normalized height stays positive}

We return to $l=3$ and use $\|\cdot\|_S$ for the norm on
$L^2(\mathbb S^6)$. At $p\in\mathcal B_3$ write
$\lambda=\lambda(p)$ and put $v_a=w_p(a\,\cdot)/H_p(a)$ for
all sufficiently small $a>0$. Consider the condition
\begin{equation}\label{eq:window-height}
 \liminf_{a\downarrow0}a^{-\lambda}H_p(a)>0 .
\end{equation}
The following observation permits the use of a single mixed spectrum
at many successive radii, even when the limit depends on the sequence
of radii.

\begin{lemma}\label{lem:window-height}
Fix $p\in\mathcal B_3$ satisfying \eqref{eq:window-height} and
set $v_r=w_p(r\,\cdot)/H_p(r)$. Suppose $v_{r_i}\to q$ in
$\mathcal X$ as $r_i\downarrow0$. For any fixed $0<a<1<A$ and
any choice of $s_i\in[r_i^A,r_i^a]$ we have $v_{s_i}\to q$ in
$\mathcal X$.
\end{lemma}

\begin{proof}
For integers $k$ sufficiently large put $\rho_k=2^{-k}$,
$V_k=V_{p,\rho_k}$ and
\[
 B_k(t)=\|V_k(t\,\cdot)\|_S,\quad
 Z_k(t)=V_k(t\,\cdot)/B_k(t),\quad
 N_k(t)=\frac{t\int_{B_t}|\nabla V_k|^2}
                  {\int_{\partial B_t}V_k^2}
 \quad\text{for }\rho_k/2\le t\le\rho_k .
\]
By \eqref{eq:mixed-compact} and \eqref{eq:mixed-replacement},
$B_k(t)$ is comparable to $H_p(\rho_k)$ throughout this interval.
In fact, along any subsequence on which $v_{\rho_k}$ converges, the
rescaled $V_k$ divided by $H_p(\rho_k)$ converge to the same even
homogeneous limit locally uniformly and in local $H^1$ on $B_4$.
Thus $N_k(\rho_k)\to\lambda$ and $B_k(\rho_k)/H_p(\rho_k)\to1$.

For the even solution $V_k$ of \eqref{eq:signorini} in
$B_{4\rho_k}$ with thin plane $L_p$, we give the Almgren
frequency calculation of \cite[Lemma~1]{ACS08}
and \cite[Section~1.4]{GP09} on the interval where $B_k(t)>0$.
In our normalization the identities are
\begin{equation}\label{eq:window-almgren}
 t(\log B_k)'(t)=N_k(t),\qquad
 N_k'(t)=2t\|Z_k'(t)\|_S^2
 \quad\text{for almost every }\rho_k/2<t<\rho_k .
\end{equation}
Indeed $V_k\Delta V_k=0$ gives
$\int_{B_t}|\nabla V_k|^2=\int_{\partial B_t}V_k\partial_\nu V_k$,
where $\nu$ is the outer unit normal. The thin obstacle solution
minimizes the Dirichlet integral locally among functions with the
same boundary data and nonnegative thin trace, by integration against
the nonnegative measure $-\Delta V_k$ on its zero set. Radial
changes of variables preserve this constraint. Taking the first
variation with vector field $\psi(|X|)X$ for a smooth radial cutoff
supported in $B_{2\rho_k}$ gives
\[
 \int_{B_{2\rho_k}}\left(5\psi|\nabla V_k|^2+
 |X|\psi'(|X|)\bigl(|\nabla V_k|^2-2|\partial_{|X|}V_k|^2\bigr)\right)=0 .
\]
Approximating the indicator of $B_t$ gives
$t\int_{\partial B_t}(|\nabla V_k|^2-2|\partial_\nu V_k|^2)
=5\int_{B_t}|\nabla V_k|^2$. Differentiation of the absolutely
continuous quantities above proves \eqref{eq:window-almgren}.

Set $m_k=N_k(\rho_k)$, $z_k=Z_k(\rho_k)$,
$d_k=\rho_k^{-\lambda}B_k(\rho_k)$ and
$\alpha=\lambda_0+1-\lambda_+>0$. By \eqref{eq:mixed-replacement},
$V_k-V_{k+1}=O(\rho_k^{\lambda_0+1})$ on $B_{2\rho_k}$. Applying
\eqref{eq:mixed-cacc} gives the same bound for
$\|(V_k-V_{k+1})(\rho_k\,\cdot)\|_{H^1(B_1)}$. Since $H_p(\rho_k)\ge c_{10}\rho_k^{\lambda_+}$,
at $t=\rho_k/2$ we obtain
\[
 |N_k(t)-m_{k+1}|+\|Z_k(t)-z_{k+1}\|_S+
 \big|\log(B_k(t)/B_{k+1}(t))\big|\le C_{1901}\rho_k^\alpha .
\]
Integration of \eqref{eq:window-almgren} and Cauchy--Schwarz now give
\begin{align}
 m_{k+1}&\le m_k+C_{1901}\rho_k^\alpha,\notag\\
 (m_{k+1}-\lambda)\log2
 &\le \log d_k-\log d_{k+1}+C_{1902}\rho_k^\alpha,\notag\\
 \|z_{k+1}-z_k\|_S^2
 &\le C_{1903}(m_k-m_{k+1}+C_{1904}\rho_k^\alpha).
 \label{eq:window-sums}
\end{align}
The first inequality and $m_k\to\lambda$ give
$m_k-\lambda\ge-C_{1905}\rho_k^\alpha$. By
\eqref{eq:window-height} the numbers $d_k$ are bounded below by
a positive constant. Summing the second inequality therefore gives
$\sum_k|m_k-\lambda|<\infty$. Multiplying the third by $k$ and
summing by parts yields $\sum_k k\|z_{k+1}-z_k\|_S^2<\infty$,
since the terminal term $-k(m_{k+1}-\lambda)$ is bounded above.
For fixed $0<a<1<A$, Cauchy--Schwarz and the boundedness of
$\sum_{ak\le j\le Ak}j^{-1}$ give
\[
 \sup_{ak\le j\le Ak}\|z_j-z_k\|_S\to0
 \quad\text{as }k\to\infty.
\]
If $t_i\downarrow0$ and $v_{t_i}\to q$ in $\mathcal X$, choose
$k_i$ so that $1\le c_i=\rho_{k_i}/t_i<2$. Along any subsequence
with $c_i\to c$, we have $H_p(\rho_{k_i})/H_p(t_i)\to c^\lambda$
by the spherical normalization. Thus every limit of
$v_{\rho_{k_i}}$ in \eqref{eq:mixed-compact} equals
$c^{-\lambda}q(c\,\cdot)=q$. Since $z_k-v_{\rho_k}|_{\mathbb S^6}\to0$ in
$L^2(\mathbb S^6)$ and the limits are determined by their
restrictions to the unit sphere, the assertion follows upon
slightly enlarging $[a,A]$.
\end{proof}

Fix $4<\gamma<5$. Let $\mathcal W_\gamma$ consist of the pairs
$p\in\mathcal B_3$ such that $\lambda(p)>\gamma-1$ and either
\eqref{eq:window-height} holds or $\mathcal C_p$ is a singleton.
If $\mathcal C_p=\{q\}$, precompactness in $\mathcal X$ implies
$v_a\to q$ as $a\downarrow0$, so the conclusion of
Lemma~\ref{lem:window-height} holds in this case as well. Use $r,M,e,e'$ as in
Section~\ref{sec:mixed-pairs} for two pairs ordered by their
parameters.

\begin{proposition}\label{prop:window}
For $4<\gamma<5$, the set $\mathcal W_\gamma$ admits a countable
cover by pieces on each of which there are $C_{1906},r_0>0$
such that for all pairs $p=(x,s)$ and $p'=(x',t)$ in the
piece with $s\le t$ and $r=|x'-x|$,
\begin{equation}\label{eq:window}
 M(r)+h_{p,e}(r)+h_{p',e'}(r)\le C_{1906}r^\gamma
 \quad\text{for }0<r<r_0 .
\end{equation}
\end{proposition}

\begin{proof}
Take pieces of \eqref{eq:mixed-basic} with $\lambda_0>\gamma-1$
and the separable metric used in \eqref{eq:mixed-compact}.
Fix one pair $p$ on a piece. In this proof $p$ may be either
the earlier or the later pair, and $e$ denotes the unit projected
direction at $p$ towards the other centre. We always take $M$ about
the earlier centre. We prove the bound for $M(r)+h_{p,e}(r)$ with
a constant depending on $p$ in a metric neighbourhood of $p$.

Suppose, to the contrary, that $p_i'\to p$ in this metric and,
writing $r_i$ for the distances of the centres, $e_i$ for the
directions and $M_i$ for the corresponding suprema, we have
\[
 m_i=\max\{M_i(r_i),h_{p,e_i}(r_i)\},\qquad
 m_i/r_i^\gamma\to\infty .
\]
Here $r_i>0$ and $r_i\to0$. Pass to a subsequence on which
$v_{r_i}\to q$ in $\mathcal X$. For any fixed $0<a<1<A$ and $s_i\in[r_i^A,r_i^a]$, we have
$v_{s_i}\to q$ in $\mathcal X$ by Lemma~\ref{lem:window-height}
under \eqref{eq:window-height}, or by uniqueness of the limit
when $\mathcal C_p$ is a singleton. Since the spectrum of
\eqref{eq:mixed-weak} for $q$ is discrete by
Lemma~\ref{lem:mixed-spectrum}, we can choose $b,\sigma,\omega$ with
\[
 \gamma-1<b-\sigma<b<\omega-1<\lambda_0,\qquad \sigma>0,
\]
so that the closed interval $[b-\sigma,\omega-1]$ contains no
degree of a homogeneous mixed solution for $q$.

Write $h_i=h_{p,e_i}$ and $j_i=h_{p,p_i'}$. We first claim that
for every fixed dyadic $D\ge1$, for all sufficiently large $i$,
\begin{equation}\label{eq:window-in}
 j_i(s/2)\le2^{-b}j_i(s)+s^\omega,\qquad
 h_i(s/2)\le2^{-3}h_i(s)+s^\omega
 \quad\text{at }s=Dr_i .
\end{equation}
For the second estimate use the inward part of
Lemma~\ref{lem:mixed-transfer}, proved for each fixed
$4<\omega<\lambda_0+1$. For the first, take
$A>(\omega-b)/(\lambda_0-b)$. The implication
\eqref{eq:mixed-propagation} for differences holds with $b$ in
place of $l$ for $r_i^A\le s\le Dr_i$ and all large $i$.
Indeed a sequence violating it gives, after normalization by
$j_i(s/2)$, either a mixed solution for $q$ or a homogeneous
function of degree $\lambda(p)$ by the proof of
\eqref{eq:mixed-rescale} and the compactness argument following it.
In the mixed case the two normalized profiles have the same limit
since the difference is negligible compared with the larger height.
Since $Dr_i\le r_i^a$ eventually for any fixed $0<a<1$,
the convergence on $[r_i^A,r_i^a]$ identifies the limit at $p$
as $q$. Here we use Lemma~\ref{lem:window-height} when
\eqref{eq:window-height} holds and uniqueness otherwise.
Writing $\xi$ for the subsequential limit of $s^\omega/j_i(s/2)$,
logarithmic convexity as in \eqref{eq:mixed-propagation} gives
\[
 1\le(1-\xi)(1+2^{b-\omega}\xi)\le1 .
\]
Thus the limit has degree $b$, excluded in both alternatives.
If the first inequality in \eqref{eq:window-in} failed, iteration
to the first dyadic descendant $s_*\in[r_i^A/2,r_i^A)$ would give
$j_i(s_*)\ge c_{1901}(D)s_*^b r_i^{\omega-b}$. This contradicts
$j_i(s_*)\le C_{1907}s_*^{\lambda_0}$ by the choice of $A$.

Next, for each fixed dyadic $D\ge1$ we have
\begin{equation}\label{eq:window-out}
 \limsup_i h_i(Dr_i)/m_i\le D^{1+b-\sigma}.
\end{equation}
It suffices to prove that at $t_i=Dr_i$,
$h_i(2t_i)\le2^{1+b-\sigma}h_i(t_i)+o(m_i)$.
Otherwise, along a subsequence the excess is at least $c_{1902}m_i$
with $c_{1902}>0$. Fix $0<a<(\omega-\gamma)/(\omega-\lambda_0)$
and maximize $h_i(u)/u^\omega$ over $u=2^j t_i$, $j\ge1$,
$u\le r_i^a$. At a maximizing radius $u_i$ put $a_i=h_i(u_i)$.
Then
\[
 \frac{a_i}{u_i^\omega}\ge
      \frac{c_{1902}m_i}{(2Dr_i)^\omega},\qquad
 h_i(u_i/2)\le2^{-1-b+\sigma}a_i .
\]
The second estimate follows from the excess at $t_i$ if $u_i=2t_i$,
and from maximality otherwise. Since $h_i(u)\le C_{1908}u^{\lambda_0}$,
the first estimate and the choice of $a$ give $u_i/r_i^a\to0$.
Thus $h_i(2^j u_i)\le 2^{j\omega}a_i$ for every fixed integer
$j\ge0$ and all large $i$.

On $B_{2^j}$ form the functions
\[
 Z_{i,j}(X)=a_i^{-1}\partial_{e_i}
       [V_{p,2^j u_i}(u_i X)]
 \quad\text{for }j\ge0,
\]
where the derivative acts on $X$. By \eqref{eq:mixed-replacement}
and \eqref{eq:mixed-cacc}, the $L^2(B_{2^j})$ distance between
successive functions is at most
$C_{1909}(j)u_i^{\lambda_0+1}/a_i=o(1)$. For each fixed $j$,
\[
 \|Z_{i,j}(2^j\,\cdot)\|_{L^2(B_1)}
 =\frac{h_i(2^ju_i)}{2^j a_i}\le 2^{j(\omega-1)}.
\]
The replacements in these coordinates divided by $H_p(u_i)$
converge locally to $q$ on their respective balls. Indeed, $2Dr_i\le u_i\le r_i^a$, so $v_{u_i}\to q$ by the
same application of Lemma~\ref{lem:window-height} or uniqueness
as in the proof of \eqref{eq:window-in}. The replacement error after division
is $O_j(u_i^{\lambda_0+1-\lambda_+})$.
The compactness preceding Lemma~\ref{lem:mixed-spectrum} and
diagonal extraction give compatible limits on the open balls.
The resulting even function $Z\in H^1_{\rm loc}(\R^7)$ has zero
trace on $K(q)$ and satisfies \eqref{eq:mixed-weak} on every
ball centred at zero. For each fixed $j\ge0$, $Z_{i,j+1}\to Z$ strongly in
$L^2(B_{2^j})$ along this subsequence. The bound for
$Z_{i,j+1}-Z_{i,j}$ gives the same convergence for $Z_{i,j}$. Thus \eqref{eq:mixed-rescale} gives
\[
 N_Z(1)=1,\quad N_Z(1/2)\le2^{-b+\sigma},\quad
 N_Z(2^j)\le2^{j(\omega-1)}
 \quad\text{for integers }j\ge0 .
\]
By orthogonality a nonzero component of degree above $\omega-1$
would violate the bound at $2^j$ as $j\to\infty$. The choice of the
spectral interval thus puts every degree strictly below $b-\sigma$.
Since $N_Z(1)=1$, this gives $N_Z(1/2)>2^{-b+\sigma}$,
a contradiction proving \eqref{eq:window-out}.

To finish, use the functions $W_R,F_R,G$ of
\eqref{eq:mixed-compare} at $R=Dr_i$, taking the difference
from the fixed centre towards the other one. When $p$ is later,
$G$ is the negative even part of the increment in coordinates
centred at the earlier point, with reflection across $L_p$.
The translated polynomial estimate at the end of the proof of
Proposition~\ref{prop:transfer} applies in this order as well.
In either order \eqref{eq:mixed-M} gives
$\limsup_i[G]_{Dr_i}/m_i\le C_{1910}D^{3/2}$.
The estimate of $F_R$ by integration on the segment and
\eqref{eq:window-out} therefore give
\[
 \limsup_i j_i(Dr_i)/m_i
       \le C_{1911}\bigl(D^{b-\sigma}+D^{3/2}\bigr)
 \quad\text{for every dyadic }D\ge1 .
\]
By \eqref{eq:window-in}, iterating from $Dr_i$ to $D_0r_i$
for fixed dyadic $D\ge D_0\ge1$ multiplies this bound by
$(D_0/D)^b$, since $r_i^\omega=o(m_i)$. Letting $D\to\infty$
gives $j_i(D_0r_i)=o(m_i)$.

Set $d(D)=\limsup_i h_i(Dr_i)/(Dm_i)$. The proof of
\eqref{eq:mixed-derivative} uses the preceding vanishing of the
differences and the bound for $G$, and gives
\[
 d(D)\le C_{1912}D^{3/2}+C_{1913}D^{-1}d(2D)
 \quad\text{for dyadic }D\ge4 .
\]
Three iterations using $d(D)\le D^{b-\sigma}$ yield
$d(D)\le C_{1914}D^{3/2}$, since $b<4$.
The second estimate of \eqref{eq:window-in} implies
$d(D_0)\le (D_0/D)^2d(D)$. Hence $d(D_0)=0$ for every
fixed dyadic $D_0\ge1$. By \eqref{eq:mixed-compare} at $R=4r_i$,
the bound on $F_R$ in terms of $h_i(8r_i)$ gives $[G]_{4r_i}=o(m_i)$.
In either order the absolute value of $G$ dominates half the
nonnegative increment centred at the other point. The submean
inequality on balls of radius $r_i$ centred within $r_i$ of the
earlier point thus gives $M_i(r_i)=o(m_i)$. This and $d(1)=0$
contradict the definition of $m_i$.

We have proved the asserted local estimate at each fixed pair,
in either order. Bound its constant from above and its metric
radius from below on countably many subsets. By separability
subdivide these sets into countably many pieces of smaller diameter
than the lower radius bound. Applying the estimate at both points
of each pair proves \eqref{eq:window}.
\end{proof}

\subsection{Reflection across the graph of the cubic approximation}
\label{sec:curved}

We refine the comparison for $l=3$. Fix one of the pieces of
Proposition~\ref{prop:transfer} and put $b=\lambda_0\in(3,4)$.
All radii in this subsection are sufficiently small, uniformly on
the piece. For $p=(x,s)$ let $n$ be a unit normal to $L_p$. Write
$X=y+zn$ with $y\in L_p$, and denote reflection across $L_p$ by
$\bar X=y-zn$. The even and odd parts of a function $f$ are
$f^{\rm ev}(X)=(f(X)+f(\bar X))/2$ and
$f^{\rm od}(X)=(f(X)-f(\bar X))/2$, respectively.

\begin{lemma}\label{lem:early-odd}
The remainder $w_p=U_p-P_{3,p}$ satisfies
\begin{equation}\label{eq:early-odd}
 \sup_{B_r}|w_p^{\rm od}|\le C_{1801}r^4 .
\end{equation}
On each compact subset of $\R^7\setminus L_p$ the same estimate
holds for $w_p^{\rm od}(r\,\cdot)$ and its derivatives of any
fixed order. Here the constants and admissible radii may also depend
on the order, the size of the subset and its distance from $L_p$.
\end{lemma}

\begin{proof}
Let $H_a$ be the odd part across $L_p$ of the solution of
\eqref{eq:signorini} given by Lemma~\ref{lem:exact-grad} for
$v=w_p$, $j=3$ and $r=a$. Then $H_a$ is harmonic in $B_{4a}$
by odd variations, and \eqref{eq:seven-replace} gives
\[
 \sup_{B_{4a}}|H_a-w_p^{\rm od}|\le C_{1802}a^{b+1}
 \quad\text{for all sufficiently small }a>0 .
\]
In view of \eqref{eq:mixed-basic}, $\sup_{B_{4a}}|H_a|\le C_{1803}a^b$.
Hence $D^jH_a(0)\to0$ for $0\le j\le3$. The interior derivative
estimates applied to $H_a-H_{a/2}$ yield
\[
 \sup_{B_a}|D^j(H_a-H_{a/2})|\le C_{1804}a^{b+1-j}
 \quad\text{for }0\le j\le4 .
\]
For $j\le3$, summing towards zero gives
$|D^jH_a(0)|\le C_{1805}a^{b+1-j}$. For $j=4$, sum towards a
fixed interval of outer radii. Since $b-3>0$, this gives
$\sup_{B_a}|D^4H_a|\le C_{1806}$. Taylor's formula now proves
\eqref{eq:early-odd}. The estimate for the derivatives follows
from harmonicity away from the contact set and its reflection,
since \eqref{eq:seven-gradient} places both sets in
$|z|\le C_{1807}|X|^2$ near zero.
\end{proof}

Choose the sign of $A_{3,p}$ so that $\nabla A_{3,p}(0)=n$.
By \eqref{eq:odd-square} and the implicit function theorem there
is a smooth function $F_p$ on a neighbourhood of zero in $L_p$
with $A_{3,p}(y+F_p(y)n)=0$ and
\[
 |F_p(y)|+r|\nabla F_p(y)|+r^2|D^2F_p(y)|
 \le C_{1808}r^2\quad\text{for }|y|\le 10r .
\]
For $X=y+zn$ sufficiently close to zero let $\Psi_p(X)=X+F_p(y)n$ and put
$v_p=w_p\circ\Psi_p$ and $E_b(r)=r^5+r^{2b-2}$. The map $\Psi_p$
has Jacobian determinant one. Reversing the normal changes the
signs of both $A_{3,p}$ and $F_p$ and leaves $\Psi_p$ unchanged.

\begin{lemma}\label{lem:curved}
For each $p$ in the fixed piece of $\mathcal B_3$ and each
sufficiently small $r>0$, there is an even solution
$\widehat V_{p,r}$ of \eqref{eq:signorini} in $B_{4r}$ with thin
space $L_p$ such that
\begin{equation}\label{eq:curved}
 \|\widehat V_{p,r}-v_p^{\rm ev}\|_{L^\infty(B_{4r})}
 \le C_{1809} E_b(r).
\end{equation}
\end{lemma}

\begin{proof}
Abbreviate $V=v_p^{\rm ev}$, $W=v_p^{\rm od}$ and
$a=\nabla F_p(y)\in L_p$. Put $\kappa=\ind_{K_p}\circ\Psi_p$.
Since $\Delta w_p=-\ind_{K_p}$, changing variables in the weak
equation gives
\[
 \operatorname{div}\big((I-a\otimes n-n\otimes a
                   +|a|^2 n\otimes n)\nabla v_p\big)=-\kappa
 \quad\text{in }B_{8r}.
\]
Taking even parts therefore yields
\begin{equation}\label{eq:curved-flux}
 \Delta V=-\kappa^{\rm ev}+\operatorname{div}B,\qquad
 B=(a\otimes n+n\otimes a)\nabla W-|a|^2 n\,\partial_z V
 \quad\text{in }B_{8r}.
\end{equation}

Let $\chi$ be a smooth radial cutoff equal to one on $B_{5r}$,
supported in $B_{6r}$ and satisfying $|\nabla\chi|\le C_{1810}/r$.
Let $\Gamma$ be the radial fundamental solution of $\Delta$ in $\R^7$
vanishing at infinity. We claim that the even function
$D=\Gamma*\operatorname{div}(\chi B)$ satisfies
\begin{equation}\label{eq:curved-newton}
 \sup_{B_{5r}} |D|\le C_{1811}r^5 .
\end{equation}
Indeed \eqref{eq:mixed-basic} implies
$|\nabla V|+|\nabla W|\le C_{1812}r^{b-1}$ in $B_{7r}$.
Taking $H=H_{2r}$ from the proof of Lemma~\ref{lem:early-odd}, we have
\[
 \sup_{B_{7r}}|W-H|\le C_{1813}r^{b+1},\qquad
 \sup_{B_{7r}}|\nabla H|\le C_{1814}r^3 .
\]
The first bound follows by moving the argument of $w_p$ by
$O(r^2)$, and the second by \eqref{eq:early-odd} and the interior
gradient estimate. Since $|\nabla\Gamma(X)|\le C_{1815}|X|^{-6}$,
the contributions of $\nabla H$ and $|a|^2\partial_z V$ to $D$
are bounded by $C_{1816}(r^5+r^{b+2})$.

For the remaining integral fix $X\in B_{5r}$. On $|Y-X|\le r^2$
the bound $|a||\nabla(W-H)|\le C_{1817}r^b$ gives a contribution
at most $C_{1818}r^{b+2}$. Outside this ball integrate by parts
to move the derivative from $W-H$ onto the kernel and the
coefficients. The boundary term is at most $C_{1819}r^{b+2}$
by the bound on $W-H$ and the area of $\partial B_{r^2}(X)$.
As $|D^2\Gamma(Z)|\le C_{1820}|Z|^{-7}$ and
$|\nabla(\chi a)|\le C_{1821}$, the volume integral is bounded by
\[
 C_{1822}r^{b+1}\int_{r^2}^{12r}(r/t+1)\,dt
 \le C_{1823}r^{b+2}(1+\ell(r)).
\]
Since $b>3$, this proves \eqref{eq:curved-newton}.

For $X\in L_p\cap B_{5r}$ we have $A_{3,p}(\Psi_p(X))=0$ and
$V(X)=w_p(\Psi_p(X))$. Hence $U_p\ge0$ and \eqref{eq:odd-square}
give $V\ge-C_{1824}r^5$ on this disk.
Moreover, on the support of $\kappa^{\rm ev}$ in $B_{5r}$ we have
\begin{equation}\label{eq:curved-support}
 |z|\le C_{1825}r^{b-1},\qquad |V|\le C_{1826}E_b(r).
\end{equation}
In fact, one of $\Psi_p(X),\Psi_p(\bar X)$ is a contact point.
There $|A_{3,p}|\le C_{1827}r^{b-1}$ by \eqref{eq:seven-gradient},
and $|w_p|=|P_{3,p}|\le C_{1828}E_b(r)$ by \eqref{eq:odd-square}.
Since $\partial_z A_{3,p}\ge1/2$ near zero, the distance to the
graph in the normal direction is at most $C_{1825}r^{b-1}$.
The points $\Psi_p(X)$ and $\Psi_p(\bar X)$ are $2|z|$ apart.
By \eqref{eq:mixed-basic}, the values of $w_p$ at these points
differ by $O(r^{2b-2})$, proving \eqref{eq:curved-support}.

Put $S=V-D+C_{1829}r^5$ with $C_{1829}$ large enough that
$S\ge V+C_{1824}r^5$ on $B_{5r}$. By \eqref{eq:curved-flux},
$-\Delta S=\kappa^{\rm ev}$ there. The functions in this identity
are understood in the weak sense. In particular $S$ has a continuous
representative in $B_{5r}$ by the local estimates for the Poisson
equation with bounded right hand side. Let $\widehat V_{p,r}$ be the
minimizer of the Dirichlet integral in $B_{4r}$ with boundary data
$S$ and nonnegative trace on $L_p$. Reflection across $L_p$ preserves $S$, the trace constraint and
the energy, so uniqueness of the minimizer gives even symmetry.
The variational inequality with competitor $\min\{\widehat V_{p,r},S\}$
and superharmonicity of $S$ give $\widehat V_{p,r}\le S$.
On the outer sphere, vertical integration of $\partial_z V$ gives
$S\ge-C_{1830}r^{b-1}|z|$. Comparison in the two half-balls thus gives
the same bound for $\widehat V_{p,r}$. By \eqref{eq:curved-support},
\[
 0\le S-\widehat V_{p,r}\le C_{1831}E_b(r)
 \quad\text{on }\operatorname{supp}\kappa^{\rm ev}\cap B_{4r}.
\]
The positive part of $S-\widehat V_{p,r}-C_{1831}E_b(r)$ belongs to
$H^1_0(B_{4r})$ and vanishes on this support. Testing the equation
for $S$ and the inequality $-\Delta\widehat V_{p,r}\ge0$ with this
function extends the bound to $B_{4r}$. Equations
\eqref{eq:curved-newton} and \eqref{eq:curved-support} now imply
\eqref{eq:curved}.
\end{proof}

For two pairs $p=(x,s)$ and $p'=(x',t)$ on the fixed piece, with
$s\le t$ and $x\ne x'$, retain the notation $d=x'-x$, $r=|d|$,
$d_L=\Pi_{L_p}d$ and $T(X)=(u^t-u^s)(x+X)$. Choose the normals
$n,n'$ and the rotation $O$ as in \eqref{eq:mixed-align}. Define
\[
 \widehat G(X)=\big[T(d+\Psi_{p'}(O\,\cdot))\big]^{\rm ev}(X),
\]
where the even part is taken across $L_p$.

\begin{lemma}\label{lem:curved-compare}
For the ordered pairs $p,p'$ above, take the even Signorini
solutions $\widehat V_{p,R},\widehat V_{p',R}$ of
Lemma~\ref{lem:curved} on $B_{4R}$ with thin planes $L_p,L_{p'}$,
respectively. For $0<r=|x'-x|\le R$ sufficiently small we have
\begin{equation}\label{eq:curved-compare}
 \begin{aligned}
 \widehat V_{p',R}(OX)-\widehat V_{p,R}(X)
 &=\widehat V_{p,R}(X+d_L)-\widehat V_{p,R}(X)\\
 &\quad+\widehat G(X)+O(E_b(R))
 \quad\text{for }X\in B_R .
 \end{aligned}
\end{equation}
The error is uniform on the piece.
\end{lemma}

\begin{proof}
Write $P=P_{3,p}$, $P'=P_{3,p'}$, $A=A_{3,p}$, $A'=A_{3,p'}$
and $J(X)=P'(X)-P(d+X)$. We first prove
\begin{equation}\label{eq:curved-polys}
 \sup_{B_{3R}}|J|\le C_{1832}R^4,\quad
 \sup_{B_{3R}}|J^{\rm ev}|\le C_{1833}R^5,\quad
 \sup_{B_{3R}}|A'-A(d+\cdot)|\le C_{1834}R^3 .
\end{equation}
By \eqref{eq:mixed-fourth} and \eqref{eq:mixed-M},
$M(6R)\le C_{1835}R^4$, since $\omega>4$ and $r\le R$.
Thus $|J|\le C_{1836}R^b$ on $B_{4R}$ by \eqref{eq:mixed-basic}.
On the cap $X\cdot n>R/2$ in $B_R$, the sum $A'(X)+A(d+X)$ is
at least $R/2$ for small $R$, by \eqref{eq:mixed-align}.
Factoring the squares in \eqref{eq:odd-square} gives
$|A'(X)-A(d+X)|\le C_{1837}R^{b-1}$ there, hence on $B_{4R}$
by polynomial norm equivalence. On $L_p\cap B_{4R}$ the sum is
$O(R^2)$, so $J$ has trace $O(R^{b+1})$. As $J$ is harmonic and
of bounded degree, its even part is determined by this trace, giving
$J^{\rm ev}=O(R^{b+1})$ on $B_{4R}$.

For the odd part use
$J(X)=T(d+X)-w_{p'}(X)+w_p(d+X)$.
By \eqref{eq:mixed-align}, reflection across $L_{p'}$ differs from
reflection across $L_p$ by $O(R^2)$ on this ball. In the last
term translating by $d$ instead of $d_L$ also costs a displacement
$O(R^2)$. Thus Lemma~\ref{lem:early-odd} and the gradient estimate
in \eqref{eq:mixed-basic} give $J^{\rm od}=O(R^4)$.
We obtain $J=O(R^4)$, and a second application of the factorization
on the cap and the trace estimate gives \eqref{eq:curved-polys}.
By the derivative bound for polynomials, $|\nabla J|\le C_{1838}R^3$
on $B_{2R}$. In particular
\begin{equation}\label{eq:curved-J}
 \big[J(\Psi_{p'}(O\,\cdot))\big]^{\rm ev}=O(R^5)
 \quad\text{in }B_R ,
\end{equation}
since $|\Psi_{p'}(OX)-X|\le C_{1839}R^2$ there.

Put $y_0=y+d_L$, $\theta=\Pi_{L_p}n'$ and
$Z_0=d+\Psi_{p'}(Oy)$. For $y\in L_p\cap B_R$ the rotation of
least angle satisfies $\Pi_{L_p}Oy=y+O(r^2|y|)$.
Since $F_{p'}(Oy)=O(R^2)$ and $|\theta|\le C_{1840}r$, we have
$\Pi_{L_p}Z_0=y_0+O(R^3)$. Moreover $A'(\Psi_{p'}(Oy))=0$, so
$A(Z_0)=O(R^3)$ by \eqref{eq:curved-polys}. The lower bound for
$\partial_z A$ and the estimate on $\nabla F_p$ imply
$Z_0=y_0+F_p(y_0)n+O(R^3)$. Hence
\begin{equation}\label{eq:curved-displace}
 d+\Psi_{p'}(OX)=y_0+(F_p(y_0)+z)n+z\theta+O(R^3)
 \quad\text{for }X\in B_R,
\end{equation}
where we used $n'\cdot n=1+O(r^2)$.

In evaluating $w_p$ at \eqref{eq:curved-displace}, the final
displacement $O(R^3)$ costs $O(R^{b+2})$ by \eqref{eq:mixed-basic}.
We show that after even reflection the term $z\theta$ costs
$O(R^5)$ as well. If $|z|\le C_{1841}R^{b-1}$, the gradient
estimate bounds its cost by $C_{1842}R^{2b-1}$, which suffices.
For $|z|>C_{1841}R^{b-1}$ put $Z_\pm=y_0+(F_p(y_0)\pm z)n$.
Both balls of radius $|z|/4$ about $Z_\pm$ lie in the positive
phase when $C_{1841}$ is large. This follows from
\eqref{eq:seven-gradient} and the bound $|\nabla F_p|\le C_{1843}R$
on the relevant ball. Since $w_p$ is harmonic there, the second
derivatives on the concentric balls of half the radius are bounded by
$C_{1844}R^{b-1}/|z|$. Taylor's formula at $Z_\pm$ with increments
$\pm z\theta$ therefore has error $O(R^{b+2})$.

To estimate the two linear terms, keep $f=F_p(y_0)$ fixed.
The function
\[
 (\eta,\zeta)\longmapsto
 w_p(\eta+(f+\zeta)n)-w_p(\eta+(f-\zeta)n)
\]
is harmonic on the ball of radius $|z|/4$ about $(y_0,z)$ in
$L_p\times\R$. It is bounded by $C_{1845}R^4$ there by
\eqref{eq:early-odd}, since shifting by $f$ costs $O(R^{b+1})$.
The interior gradient bound gives
\[
 |z\theta\cdot(\nabla w_p(Z_+)-\nabla w_p(Z_-))|
 \le C_{1846}R^5 .
\]
Combining the two cases proves
\[
 \big[w_p(d+\Psi_{p'}(O\,\cdot))\big]^{\rm ev}(X)
 =v_p^{\rm ev}(X+d_L)+O(R^5)
 \quad\text{for }X\in B_R .
\]
The later remainder has even part $v_{p'}^{\rm ev}(OX)$ in
these coordinates. Substitution in the identity for $J$,
followed by \eqref{eq:curved-J} and \eqref{eq:curved}, proves
\eqref{eq:curved-compare}.
\end{proof}

\begin{remark}\label{rem:curved-transfer}
The estimates of Lemma~\ref{lem:mixed-transfer} and
Proposition~\ref{prop:transfer} hold for the same $\omega$ and
$\sigma$ when the replacements are $\widehat V_{p,r}$. Indeed,
\eqref{eq:mixed-basic} and \eqref{eq:curved} show that
$\widehat V_{p,r}-V_{p,r}=O(r^{b+1})$ on $B_{4r}$.
By \eqref{eq:mixed-cacc}, the changes in $h_{p,e}(r)$ and
$h_{p,p'}(r)$ are $O(r^{b+1})$. Use the error $r^\omega/2$
proved after \eqref{eq:mixed-propagation} on the original pieces.
Since $\omega<b+1$, the changes at $r$ and $r/2$ together cost
at most $r^\omega/2$ for all sufficiently small $r$, uniformly
on each piece. This gives \eqref{eq:mixed-inward} with coefficient
one. In \eqref{eq:mixed-outward} the propagated change at $r$ is
bounded by a constant times
$(R/r)^{4-\sigma}r^{b+1}\le R^{b+1}$, and the changes in
\eqref{eq:mixed-fourth} are absorbed directly.

Once Proposition~\ref{prop:transfer} has given the bound for $M$
used in \eqref{eq:curved-polys}, the subsequent finite difference
estimates can use \eqref{eq:curved-compare} in place of
\eqref{eq:mixed-compare}.
Indeed $0\le\widehat G\le M(3R)$ on $B_R$ for $R\ge r$, so
\eqref{eq:mixed-G} follows from \eqref{eq:mixed-M} as before.
For the converse estimate, $d+\Psi_{p'}(OB_{4r})$ contains $B_{2r}$
for small $r$, and the change of variables has Jacobian determinant
one. Nonnegativity of $T$ and the submean inequality therefore give
$M(r)\le C_{1847}[\widehat G]_{4r}$. The same change of variables
works when the centres are interchanged, using the absolute value
of the increment. All comparisons between successive replacements
at one centre use the same function $v_p^{\rm ev}$ in
\eqref{eq:curved}. Thus the finite difference and derivative
estimates use errors $O(E_b(R))$ at each fixed multiple $R$ of $r$.
\end{remark}

\section{Odd frequencies and fourth-order expansions at rank one}
\label{sec:highfreqseven}
Let $n=7$. At each rank-one pair $(x_0,t)$ use the centred
coordinates $X=(y,z)$ of Section~\ref{sec:odd-rank-one}.
Write $u(X)=u^t(x_0+X)$, where $u^t$ solves \eqref{eq:obstacle}
in $B_1$, and use the polynomials of \eqref{eq:odd-square}.

\subsection{Moments of odd degree on a smooth graph}

For odd $k\ge5$ the moment and contact arguments below follow
\cite[Sections~7.1--7.2, Proposition~7.3]{Hu26}. We include $k=3$
using the compactness for $j=2$ proved in
Section~\ref{sec:polynomial-rank-one}.

Fix an odd integer $k\ge3$ and let $\mathcal G$ be the space of
homogeneous polynomials of degree $k-1$ in $y$. For $g\in\mathcal G$ put
\begin{equation}\label{eq:odd-H}
 H_g(y,s)=-\sum_{i=0}^{(k-1)/2}
 \frac{(-1)^i|s|^{2i+1}}{(2i+1)!}\Delta_y^i g(y)
 \quad\text{for }(y,s)\in\R^{n-1}\times\R.
\end{equation}
This function is harmonic on each side of $s=0$, with upper normal
derivative $-g$ there. By \cite[Proposition 2.4]{FZ25}, every
$k$-homogeneous solution of \eqref{eq:signorini} in $\R^7$ with
thin plane $L=\{z=0\}$ is the sum of a homogeneous harmonic polynomial
of degree $k$ odd in $z$ and an even function $H_g$ with $g\ge0$.
Equip $\mathcal G$ with the norm $\|g\|_{\mathcal G}
=\|H_g\|_{L^2(\partial B_1)}$ and set $G(y)=|y|^{k-1}$.

Fix $j\in\{k-1,k\}$ and a pair $(x_0,t)\in\mathcal T_j$ with
$\lambda_j(x_0,t)=k$. For the translated solution
$u(x)=u^t(x_0+x)$ set $K=\{x:u(x)=0\}$ and $v=u-P_j$. Set
$A=A_j$, $\Gamma=\{A=0\}$, $F_g(x)=H_g(y,A(x))$ and
$d=n+2k-1$. Define
\[
 c_g(r)=r^{-d}\int_{\partial B_r}vF_g\,dS,\qquad
 M_g(r)=2r^{-d}\int_{\Gamma\cap B_r}u\,g(y)|\nabla A|\,d\HH^{n-1}
 \quad\text{for small }r>0.
\]

\begin{lemma}\label{lem:odd-graph-moment}
Let $k\ge3$ be odd, $j\in\{k-1,k\}$ and $(x_0,t)\in\mathcal T_j$
with $\lambda_j(x_0,t)=k$. Let $u(X)=u^t(x_0+X)$ be the
solution of \eqref{eq:obstacle} in $B_1-x_0$ obtained by
translation. For $v=u-P_j$ and $\Gamma=\{A_j=0\}$
the functions $c_g$, $g\in\mathcal G$, are locally absolutely
continuous in $r$ near zero and satisfy
\begin{equation}\label{eq:odd-moment}
 |c_g'(r)-M_g(r)|\le C_{302}\|g\|_{\mathcal G}
 \quad\text{for almost every sufficiently small }r>0.
\end{equation}
For every $g\in\mathcal G$ the limit of $c_g$ at zero exists and
$M_g$ is absolutely integrable near zero.
\end{lemma}
\begin{proof}
It suffices to consider $\|g\|_{\mathcal G}=1$. By
\eqref{eq:odd-growth}, $|v|\le C_{303}r^k$ in $B_{2r}$. Testing
$-\Delta v=\ind_K$ against a smooth cutoff equal to one on $B_r$,
supported in $B_{2r}$ and with second derivatives bounded by
$C_{304}r^{-2}$, gives
\[
 |K\cap B_r|\le C_{305}r^{n+k-2}.
\]
On $K\cap B_r$ the estimate \eqref{eq:seven-gradient} with $b=k$
gives $|A|\le C_{306}r^{k-1}$. Every summand of \eqref{eq:odd-H}
at $s=A$ is bounded by a constant times $r^{k-1}|A|$ there.
Since $2k-2\ge k+1$, this proves $|F_g|\le C_{307}r^{k+1}$
on $K\cap B_r$.

The jump of the normal derivative across $\Gamma$ and the chain rule
give, in distributions,
\begin{equation}\label{eq:odd-jump}
 \Delta F_g=f_g\,dx-2g(y)|\nabla A|\,\HH^{n-1}\lfloor\Gamma,
 \qquad |f_g|\le C_{308}r^{k-1}\text{ in }B_r\setminus\Gamma.
\end{equation}
In fact, away from $\Gamma$ the terms left after harmonic cancellation
are $(|\nabla A|^2-1)\partial_{ss}H_g$,
$2\nabla_y A\cdot\nabla_y\partial_s H_g$ and
$(\Delta A)\partial_sH_g$, evaluated at $(y,A(x))$.
Also, Euler's identity and $x\cdot\nabla A-A=O(|x|^2)$ give
$|\partial_\nu F_g-kF_g/r|\le C_{309}r^k$ almost everywhere on
$\partial B_r$, with $\nu=x/r$.

Since $F_g$ is locally Lipschitz, differentiation of the spherical
integral followed by Green's formula gives
\[
 c_g'(r)=r^{-d}\left[
 \int_{B_r}(F_g\Delta v-v\Delta F_g)
 +2\int_{\partial B_r}v(\partial_\nu F_g-kF_g/r)\,dS\right]
\]
for almost every small $r$. One can apply Green's formula separately on
the two sides of the smooth graph $\Gamma$ to obtain this identity.
The volume term involving $\Delta v$ is bounded by
$C_{310}r^{k+1}|K\cap B_r|\le C_{311}r^d$ before multiplication
by $r^{-d}$. The same bound holds for the term with $f_g$ and for
the spherical term. On $\Gamma$ we have $v=u+O(r^{k+1})$ by
\eqref{eq:odd-square}, and the area of $\Gamma\cap B_r$ is
$O(r^{n-1})$. Thus replacing $v$ by $u$ in the jump term costs at
most $C_{312}r^d$. This proves \eqref{eq:odd-moment}.

By \eqref{eq:odd-growth}, $c_G$ is bounded. Since $M_G\ge0$,
\eqref{eq:odd-moment} implies $\int_0^{r_0}M_G(r)\,dr<\infty$
for small $r_0$. Norm equivalence gives
$|g(y)|\le C_{313}\|g\|_{\mathcal G}G(y)$. Hence $|M_g|\le C_{313}\|g\|_{\mathcal G}M_G$ near zero.
By \eqref{eq:odd-moment}, $c_g'$ is also absolutely integrable
there, so $c_g(r)$ has a limit as $r\downarrow0$.
\end{proof}

\subsection{Contact on the graph}

We give the barrier used below, following
\cite[proofs of Lemmas 6.3, 6.10 and 7.8]{FZ25}.
Let $B$ be a polynomial with $B(x)=z+O(|x|^2)$ and
$\Delta(B^2/2)=1+O(|x|^k)$. Let $r_i\downarrow0$, let $a_i>0$
satisfy $a_i=o(r_i^2)$ and $r_i^{k+2}=o(a_i)$, and suppose that
\begin{equation}\label{eq:odd-contact-convergence}
 \frac{u(r_iX)-B(r_iX)^2/2}{a_i}\to H_g(X)
 \quad\text{locally uniformly for }X\in\R^n
\end{equation}
for some $g\in\mathcal G$ with $g\ge0$.

\begin{lemma}\label{lem:odd-graph-contact}
Let $u$ be the centred solution of \eqref{eq:obstacle} in
$B_1-x_0$. Assume \eqref{eq:odd-contact-convergence} with the
polynomial $B$ specified above, $g\ge0$, $r_i\downarrow0$ and
$0<a_i=o(r_i^2)$ with $r_i^{k+2}=o(a_i)$. If $Y=(y_0,0)$ and $g(y_0)>0$, there is a radius $\rho>0$ such that
\[
 \{X:B(r_iX)=0\}\cap B_\rho(Y)
 \subset\operatorname{int}\{X:u(r_iX)=0\}
 \quad\text{for all sufficiently large }i.
\]
\end{lemma}
\begin{proof}
Write $X=(X',X_n)$. By \eqref{eq:odd-H} we can choose $m>0$
and $0<\rho<m/10$ so that $H_g(X)\le-m|X_n|$ in $B_{3\rho}(Y)$.
For each $Z\in B_\rho(Y)$ with $B(r_i Z)=0$, put
\[
 \phi_Z(X)=\left(1-\frac{a_i}{r_i^2}\right)\frac{B(r_iX)^2}{2}
            +\frac{a_i}{4n}|X'-Z'|^2
 \quad\text{for }X\in B_\rho(Z).
\]
Then $\phi_Z\ge0$, $\phi_Z(Z)=0$ and
$\Delta\phi_Z\le r_i^2-a_i/2+O(r_i^{k+2})<r_i^2$ for large $i$.
By \eqref{eq:odd-contact-convergence}, on $\partial B_\rho(Z)$
we have
\[
 \frac{u(r_iX)-\phi_Z(X)}{a_i}
 \le -m|X_n|+\frac12X_n^2-\frac{|X'-Z'|^2}{4n}+o(1).
\]
The error is uniform in $Z$. Since $Z_n=O(r_i)$ and
$|X'-Z'|^2=\rho^2-|X_n-Z_n|^2$, the right-hand side is at most
$-\rho^2/(4n)+o(1)$. Wherever $u(r_i\,\cdot)>\phi_Z\ge0$
in $B_\rho(Z)$ we have $\Delta_X u(r_iX)=r_i^2>\Delta\phi_Z$.
The maximum principle therefore gives $u(r_iZ)\le\phi_Z(Z)=0$.
By strictness of the boundary inequality and continuity of $u$,
$u(r_i X)<\phi_Z(X-h)$ on $\partial B_\rho(Z+h)$ for all sufficiently
small $h$. The translated barrier has the same Laplacian bound and
vanishes at $Z+h$. The maximum principle now gives $u(r_i(Z+h))=0$.
\end{proof}

\begin{proposition}\label{prop:odd-strict}
For each odd $k\ge3$ the following assertions hold.
\begin{enumerate}
\item At every pair in $\mathcal T_k$ one has $\lambda_k>k$.
\item At every pair in $\mathcal T_{k-1}$ with $\lambda_{k-1}=k$,
there exist a homogeneous harmonic polynomial $p$ of degree $k$, odd
in $z$, and a polynomial $g\in\mathcal G$ with $g\ge0$ such that
\begin{equation}\label{eq:odd-unique-limit}
 r^{-k}(u-P_{k-1})(r\,\cdot)\to p+H_g
 \quad\text{in }H^1_{\rm loc}(\R^n)\cap C_{\rm loc}(\R^n)
 \text{ as }r\downarrow0.
\end{equation}
The limit is nonzero, and $g=0$ precisely at pairs in $\mathcal T_k$.
\end{enumerate}
\end{proposition}
\begin{proof}
First suppose that $j=k$ and $\lambda_k=k$. Let $g_1,\ldots,g_N$
be an orthonormal basis of $\mathcal G$ for the inner product induced
by \eqref{eq:odd-H}, and put
\[
 c(r)=(c_{g_1}(r),\ldots,c_{g_N}(r)),\qquad b(r)=|c(r)|.
\]
Since $v=u-P_k=o(r^k)$ uniformly in $B_r$, $c(r)\to0$. Also
\begin{equation}\label{eq:odd-approx-moment}
 c_f(r)=r^{-k}\int_{\partial B_1}v(r\theta)H_f(\theta)\,dS_\theta
 +O\!\left(\|f\|_{\mathcal G}r\frac{h_v(r)}{r^k}\right)
 \quad\text{for }f\in\mathcal G.
\end{equation}
Indeed, $A(r\theta)/r=\theta_n+O(r)$, and $H_f$ is Lipschitz on
bounded sets with constant proportional to $\|f\|_{\mathcal G}$.
By the compactness statement following \eqref{eq:odd-low-growth},
every sequence of normalized remainders has a subsequence converging
to an even profile $H_g$, with $g\ge0$ and $\|g\|_{\mathcal G}=1$.
Along this subsequence, \eqref{eq:odd-approx-moment} gives
$r^k c_{g_i}(r)/h_v(r)\to\langle g,g_i\rangle_{\mathcal G}$ for
each $i$. The vector of these limits has norm one for every possible
$g$. Since the initial sequence was arbitrary, we obtain
\begin{equation}\label{eq:odd-norm}
 \frac{r^k b(r)}{h_v(r)}\to1.
\end{equation}
In particular, $b(r)>0$ at all sufficiently small radii. Define
$g_r=\sum_{i=1}^N c_{g_i}(r)g_i/b(r)$. Along every subsequence with
normalized limit $H_g$ we have $g_r\to g$ in $\mathcal G$.
By Lemma~\ref{lem:odd-graph-moment},
\begin{equation}\label{eq:odd-norm-der}
 b'(r)=M_{g_r}(r)+O(1)
 \quad\text{for almost every sufficiently small }r>0.
\end{equation}
Indeed, $b'(r)=c(r)\cdot c'(r)/b(r)$ almost everywhere. Applying
\eqref{eq:odd-moment} to each fixed $g_i$ and using linearity of
$f\mapsto M_f(r)$ gives the term $M_{g_r}(r)$.

Fix $0<\sigma<1$ and $\delta>0$. We claim that, for all small $r$,
\begin{equation}\label{eq:odd-support}
 g_r(y)\le\delta G(y)
 \quad\text{for }x=(y,z)\in\Gamma\cap(B_r\setminus B_{\sigma r})
 \text{ with }u(x)>0.
\end{equation}
Otherwise choose $r_i\downarrow0$ and $x_i$ violating this assertion.
After passing to a subsequence, $x_i/r_i\to Y=(y_0,0)$ with
$|y_0|\ge\sigma$, the normalized remainders converge to $H_g$, and
$g_{r_i}\to g$. Homogeneity gives $g(y_0)\ge\delta G(y_0)>0$.
Take $B=A_k$ and $a_i=h_v(r_i)$. Since $v=o(r^k)$ on $B_r$,
$a_i=o(r_i^2)$, and \eqref{eq:odd-low-growth} gives
$r_i^{k+2}=o(a_i)$. Thus the error in replacing $P_k$ by
$A_k^2/2$ in \eqref{eq:odd-square} is negligible after division
by $a_i$, giving \eqref{eq:odd-contact-convergence}.
Lemma~\ref{lem:odd-graph-contact} now contradicts $u(x_i)>0$.

The inner ball in \eqref{eq:odd-support} requires a separate estimate.
By $|g_r|\le C_{313}G$, the part of $M_{g_r}(r)$ over $B_{\sigma r}$
is bounded in absolute value by $C_{313}\sigma^d M_G(\sigma r)$.
Consequently, by \eqref{eq:odd-norm-der} and \eqref{eq:odd-support},
\[
 b'(r)\le\delta M_G(r)+C_{313}\sigma^d M_G(\sigma r)+C_{314}
 \quad\text{for almost every sufficiently small }r>0.
\]
The integrability proved in Lemma~\ref{lem:odd-graph-moment} permits
integration from zero. Since $c_G(0+)=0$, the moment estimate
gives $\int_0^r M_G(s)\,ds=c_G(r)+O(r)$. Using $M_G\ge0$ and
$|c_G(r)|\le\|G\|_{\mathcal G}b(r)$, we obtain
\[
 \begin{aligned}
 b(r)&\le (\delta+C_{313}\sigma^{d-1})\int_0^r M_G(s)\,ds+C_{314}r\\
 &\le(\delta+C_{313}\sigma^{d-1})\|G\|_{\mathcal G}b(r)+C_{315}r.
 \end{aligned}
\]
Choose $\sigma$ and then $\delta$ so that the factor multiplying
$b(r)$ is less than $1/2$. The resulting estimate $b(r)=O(r)$
contradicts \eqref{eq:odd-norm} and \eqref{eq:odd-low-growth}.
Since $\lambda_k\ge k$ by the definition and the bounds in Section~\ref{sec:polynomial-rank-one}, this proves
the first assertion.

Now let $j=k-1$ and $\lambda_{k-1}=k$. The compactness statement following \eqref{eq:odd-low-growth}
applies to $v(r\,\cdot)/h_v(r)$, including the case $j=2$.
Since $h_v(r)/r^k$ is bounded by \eqref{eq:odd-growth}, the family
$r^{-k}v(r\,\cdot)$ is precompact locally uniformly and in
$H^1_{\rm loc}$. Every limit has the form $p+H_g$ in the statement,
including the possibility of zero. Lemma~\ref{lem:odd-graph-moment}
and \eqref{eq:odd-approx-moment} determine all the moments of its
even part uniquely. For any harmonic homogeneous polynomial $Q$ of
degree $k$ odd in $z$, Green's identity gives
\[
 \frac{d}{dr}\left(r^{-k}\int_{\partial B_1}
 v(r\theta)Q(\theta)\,dS_\theta\right)
 =-r^{-d}\int_{K\cap B_r}Q\,dx .
\]
By \eqref{eq:odd-square} and \eqref{eq:seven-gradient},
$|z|\le |A|+C_{316}r^2\le C_{317}r^2$
on $K\cap B_r$. Thus $|Q|\le C_{318}(Q)r^{k+1}$ there.
By the contact volume estimate in Lemma~\ref{lem:odd-graph-moment},
$r^{-d}\int_{K\cap B_r}|Q|\,dx=O(1)$. Thus the moment against
each such $Q$ has a limit as $r\downarrow0$. These moments determine
the odd part of every subsequential limit. Since the even part is
also unique, precompactness gives \eqref{eq:odd-unique-limit}. The definition
of $\mathcal T_k$ now gives the assertion about $g=0$.

Finally, if $p=0$ and $g=0$, then the pair belongs to $\mathcal T_k$
with $p_k=0$. The first part gives $\lambda_k>k$, so
\eqref{eq:odd-growth} yields $u-P_k=O(r^{k+\eta})$ for some
$0<\eta<1$. Since $P_k-P_{k-1}=O(r^{k+1})$ by
\eqref{eq:odd-square}, this contradicts \eqref{eq:odd-low-growth}
for $v=u-P_{k-1}$. The proof is complete.
\end{proof}
\subsection{The remainder after a nonharmonic quintic}

We first recall why $\lambda_j>j$ for even $j\ge4$, as in
\cite[Corollary~6.2]{FZ25}. At a pair in $\mathcal T_j$
put $K=\{u=0\}$ and $v=u-P_j$, and suppose $\lambda_j=j$.
A subsequential
limit $Q$ of $v(r\,\cdot)/h_v(r)$ is a harmonic homogeneous polynomial
with nonnegative trace on $L$ by \cite[Proposition 2.4]{FZ25}.
On $K\cap B_r$, \eqref{eq:seven-gradient} gives $|z|=O(r^2)$, so
$Q\ge-C_{1017}r^{j+1}$ there. Testing $-\Delta v=\ind_K$ with a cutoff for $B_r$ supported
in $B_{2r}$ and using $\sup_{B_{2r}}|v|=O(r^j)$ gives
$|K\cap B_r|=O(r^{n+j-2})$. Green's formula now gives
\[
 \frac{d}{dr}\left(r^{-j}\int_{\partial B_1}v(r\theta)Q(\theta)\,dS_\theta\right)
 =-r^{1-n-2j}\int_{K\cap B_r} Q\le C_{1018}.
\]
The moment tends to zero at zero by membership in $\mathcal T_j$.
Thus it is at most $C_{1018}r$, whereas along the selected subsequence
it equals $(1+o(1))h_v(r)/r^j$. This contradicts
\eqref{eq:odd-low-growth}.

Now fix $(x_0,t)\in\mathcal T_4\setminus\mathcal T_5$ and write
$u(X)=u^t(x_0+X)$ and $K=\{u=0\}$. We have $\lambda_4>4$.
If $4<\lambda_4<5$, \cite[Proposition~5.9]{FZ25} gives a nonzero
even $\lambda_4$-homogeneous solution of \eqref{eq:signorini}
in $\R^7$ with thin plane $L$, contrary to
\cite[Theorem 1]{FSgap}. Since $\lambda_4>5$ implies membership
in $\mathcal T_5$ by \eqref{eq:poly-next}, we have $\lambda_4=5$.
Take $k=5$ and $p,g$ from Proposition~\ref{prop:odd-strict}, so that
$g\ge0$ is a nonzero homogeneous quartic in $y$.
As in \cite[Section~7.3]{Hu26}, use the odd part $p$ of the
limit as the entry $p_5$ in \eqref{eq:odd-square} to form
$A=A_5$ and $P=P_5$. This is a polynomial construction at
a pair outside $\mathcal T_5$. Set
\[
 v=u-P,\qquad R=v-H_g,\qquad
 F(r)=r^{-5}\sup_{B_r}|R|.
\]
By \eqref{eq:odd-unique-limit}, $F(r)\to0$ as $r\downarrow0$.
Since $H_g$ has degree five and $F(r)\to0$, we have
$\sup_{B_r}|v|=O(r^5)$. Since $u$ solves \eqref{eq:obstacle} and $v=u-P$ has this
growth, Lemma~\ref{lem:exact-grad} applies with $j=b=5$.
It gives a solution $V_r$ of \eqref{eq:signorini} in $B_{4r}$
with thin plane $L$ such that
\begin{equation}\label{eq:hf-rep}
 \sup_{B_{4r}}|V_r-v|\le C_{1020}r^6,\qquad
 \sup_{B_{4r}}|\nabla v|\le C_{1021}r^4
 \quad\text{for all sufficiently small }r>0.
\end{equation}

We use a comparison with harmonic functions that vanish on the
equatorial disk. For $a>0$ let $B_a^\pm=B_a\cap\{\pm z>0\}$.
In the next lemma the two harmonic functions may have independent
normal derivatives.

\begin{lemma}\label{lem:hf-approx}
Let $V$ solve \eqref{eq:signorini} in $B_2$ with thin plane $L$.
Let $H_g$ be given by \eqref{eq:odd-H} with $k=5$ and a nonzero
nonnegative homogeneous quartic $g$. Suppose
$d=\sup_{B_2}|V-H_g|\le1$. There is a function $M$ in $B_1$ whose
restriction to each $B_1^\pm$ extends by odd reflection to a harmonic
function in $B_1$, and
\[
 \sup_{B_1}|M|\le d,\qquad
 \|V-H_g-M\|_{L^2(B_1)}\le C_{1022}(g)d^{1+1/16}.
\]
\end{lemma}
\begin{proof}
Suppose $d>0$. For $Y=(y_0,0)\in B_1$ put $a=g(y_0)$.
If $a>0$, the polynomial formula \eqref{eq:odd-H} gives
$H_g\le-a|z|/2$ in $B_{c_1a}(Y)$ for $c_1>0$ sufficiently small
depending on $g$. We also choose $c_1$ so that $c_1a<1/2$
for all such $Y$. On the boundary of this ball the harmonic
polynomial
\[
 \phi(y,z)=c_2\bigl(|y-y_0|^2-(n-1)z^2\bigr)
\]
satisfies $\phi-H_g\ge c_2 c_1^2 a^2$ if $n c_1c_2\le1/2$.
For $a>C_{1023}(g)\sqrt d$ with $C_{1023}(g)$ sufficiently large,
the boundary bound gives $\phi\ge H_g+d\ge V$. Since $\phi\ge0$
on $L$, $(V-\phi)_+$ is an admissible downward variation for $V$
with zero boundary trace. Comparison gives $0\le V(Y)\le\phi(Y)=0$.
The same comparison holds for any continuous superharmonic majorant
of the boundary values that is nonnegative on $L$.

The subset of $B_1\cap L$ on which $g\le C_{1023}(g)\sqrt d$
has $(n-1)$-dimensional measure at most $C_{1024}(g)d^{1/8}$.
To see this, take a unit vector $e\in L$ with $g(e)>0$.
On each line parallel to $e$ the polynomial has leading coefficient
$g(e)$. Factoring over $\mathbb C$, one sees that each point of this
sublevel set has line coordinate within $C_{1025}(g)d^{1/8}$ of
the real part of one of the four roots. Integration over $e^\perp\cap L$
gives the estimate.

Set $Z=V-H_g$. In each half-ball let $M$ be the harmonic function
with data $Z$ on the spherical boundary and zero on the equatorial
disk, obtained by Poisson extension of the odd reflection of the
spherical data. This construction gives $|M|\le d$. On each
half-ball $Z-M$ is harmonic with boundary values zero on the hemisphere
and $V$ on the disk. Its absolute value is bounded by the half-space
Poisson extension of $V|_{B_1\cap L}$ extended by zero. One can
apply the maximum principle away from the rim of the disk and pass to
the limit. Indeed the rim has zero capacity, and the integral over
the rim of $|X-Y|^{2-n}$ with respect to $\mathcal H^{n-2}(Y)$
is positive and harmonic off the rim and diverges uniformly on
approach to it. Adding an arbitrarily small positive multiple of
this integral justifies the comparison. The half-space Poisson
kernel has integral one on each horizontal slice. Its $L^2$
contraction, the bound $0\le V\le d$ on the disk and the sublevel
estimate give the stated bound after integration in $z$.
The choice $M=0$ suffices when $d=0$.
\end{proof}

With $d_0=n+9$ and $\Gamma=\{A=0\}$ let $c_f$ and $M_f$ denote
the quantities of Lemma~\ref{lem:odd-graph-moment} formed with
$k=5$ and this $v,A$. Let $\langle\cdot,\cdot\rangle_{\mathcal G}$
be the inner product already defined by the spherical norm of $H_f$.
Put
\[
 \langle m(r),f\rangle_{\mathcal G}
       =c_f(r)-\langle g,f\rangle_{\mathcal G},\qquad
 D(r)=\int_0^r M_G(t)\,dt,\qquad G(y)=|y|^4 .
\]
The proof of Lemma~\ref{lem:odd-graph-moment} applies since
$\sup_{B_r}|v|=O(r^5)$ and \eqref{eq:odd-square} holds. By
\eqref{eq:odd-approx-moment} and the expansion of $v$, $m(r)\to0$,
and
\begin{equation}\label{eq:hf-control}
 D(r)\le C_{1026}(|m(r)|+r),\quad
 |m(r)|\le C_{1027}(D(r)+r),\quad
 |m(r)|\le C_{1028}(F(r)+r),
\end{equation}
where $|\cdot|$ on $\mathcal G$ denotes its fixed norm.
For the first inequality integrate \eqref{eq:odd-moment} from zero
with $f=G$. For the second, use $|f|\le C_{1029}\|f\|_{\mathcal G}G$
pointwise and take the supremum over $\|f\|_{\mathcal G}=1$.
The third follows from \eqref{eq:odd-approx-moment} with
$v=H_g+R$ and $\sup_{B_r}|R|=r^5F(r)$. For every odd
harmonic homogeneous quintic $Q$, the formula for the odd moments
in the proof of Proposition~\ref{prop:odd-strict} now yields
\begin{equation}\label{eq:hf-odd}
 \left|r^{-5}\int_{\partial B_1}R(r\theta)Q(\theta)\,dS_\theta\right|
 \le C_{1030}(Q)r.
\end{equation}
Here $|z|\le C_{1031}r^2$ on $K\cap B_r$ by \eqref{eq:seven-gradient},
and $|K\cap B_r|\le C_{1032}r^{n+3}$ by the cutoff test for $v$.

\begin{lemma}\label{lem:hf-limits}
At the fixed pair in $\mathcal T_4\setminus\mathcal T_5$, let
$R=u-P-H_g$ and $F(r)=r^{-5}\sup_{B_r}|R|$.
Fix $0<\beta<1$. Suppose $r_i\downarrow0$, $r_i/F(r_i)\to0$, and
\[
 F(t)\le C_{1033}F(r_i)\max\{1,(t/r_i)^\beta\}
 \quad\text{for }0<t<r_0 .
\]
After passage to a subsequence there is $f\in\mathcal G$ with
$\sup_{B_1}|H_f|=1$ such that
\[
 \frac{R(r_i\,\cdot)}{r_i^5F(r_i)}\to H_f
 \quad\text{locally uniformly},\qquad
 \frac{m(r_i)}{F(r_i)}\to f.
\]
\end{lemma}
\begin{proof}
Write $R_i=R(r_i\,\cdot)/(r_i^5F(r_i))$. On each fixed ball
$B_{2S}$, $S\ge1$, put $W_i=r_i^{-5}V_{S r_i}(r_i\,\cdot)$.
By scaling, $W_i$ solves \eqref{eq:signorini} in $B_{4S}$
with thin plane $L$. On $B_{2S}$, \eqref{eq:hf-rep} and
the growth assumption give
\[
 W_i-H_g=F(r_i) R_i+O_S(r_i),\qquad
 \|W_i-H_g\|_{L^\infty(B_{2S})}\le C_{1034}(S)F(r_i).
\]
Apply Lemma~\ref{lem:hf-approx} to $S^{-5}W_i(S\,\cdot)$.
After division by $F(r_i)$ the error in $L^2(B_S)$ is
$O_S(F(r_i)^{1/16}+r_i/F(r_i))=o(1)$, including the error in
replacing $R_i$ by $(W_i-H_g)/F(r_i)$. Interior harmonic estimates on the two odd extensions
and a diagonal subsequence give $R_i\to R_*$ in $L^2_{\rm loc}$,
where each half-space restriction of $R_*$ extends to an odd entire
harmonic function. The convergence is locally uniform away from $L$
by harmonicity of $W_i-H_g$ there.

Since $W_i$ and $H_g$ are thin obstacle solutions, their squared
difference is subharmonic. In fact the product of the difference
and its Laplacian is a nonnegative measure by complementarity.
On every compact subset of $L$, $R_*$ vanishes and is Lipschitz
in a neighbourhood, by the two odd extensions. On balls of fixed
radius $a>0$ centred within distance $a$ of this compact subset,
the submean inequality for $(W_i-H_g)^2/F(r_i)^2$ and the local
$L^2$ convergence give $\limsup_i|R_i|\le C_{1035}a$ at the centres,
uniformly there. Letting $a\downarrow0$ proves local uniform convergence.

The growth assumption gives $\sup_{B_S}|R_*|\le
 C_{1033}S^5\max\{1,S^\beta\}$ for every $S>0$. The Taylor expansions
at zero and polynomial growth at infinity show that each odd extension
is a homogeneous quintic. Dividing \eqref{eq:hf-odd} at $r=r_i$ by $F(r_i)$ and using
$r_i/F(r_i)\to0$ shows that $R_*$ is orthogonal on $\partial B_1$
to every odd harmonic homogeneous quintic. Its odd part is itself
such a quintic and hence vanishes. Its even part has the form $H_f$ by the harmonic Cauchy
data of the upper extension. The normalization follows from the
uniform convergence, and \eqref{eq:odd-approx-moment} gives the
assertion for $m$.
\end{proof}

\begin{proposition}\label{prop:hf-quintic}
At each $(x_0,t)\in\mathcal T_4\setminus\mathcal T_5$, let
$u(X)=u^t(x_0+X)$ and let $p+H_g$ be the limit in
\eqref{eq:odd-unique-limit} for $k=5$. With $P=P_5$ formed
using $p_5=p$ in \eqref{eq:odd-square}, we have
\begin{equation}\label{eq:hf-sharp}
 \sup_{B_r}|u-P-H_g|\le C_{1036}r^6\log(1/r)
 \quad\text{for sufficiently small }r>0.
\end{equation}
\end{proposition}
\begin{proof}
First we claim that $F(r)=O(r^\beta)$ for every fixed $0<\beta<1$.
Otherwise choose $s_i\downarrow0$ so that $F(s_i)/s_i^\beta\to\infty$
and $F(t)/t^\beta\le F(s_i)/s_i^\beta$ for $s_i\le t\le r_0$.
Extend $F$ by $F(0)=0$ and choose $r_i\in(0,s_i]$ maximizing
$F$ on $[0,s_i]$.
These choices are possible by continuity and maximization on compact
intervals. They give the growth assumption in Lemma~\ref{lem:hf-limits}
with $C_{1033}=1$, and $r_i=o(F(r_i))$.
By that lemma and \eqref{eq:hf-control}, along a subsequence
\[
 c_3 F(r_i)\le |m(r_i)|\le C_{1037}F(r_i),\qquad
 c_4 F(r_i)\le D(r_i)\le C_{1038} F(r_i)
\]
for positive constants $c_3,c_4$. Fix $0<\eta<1$ and choose
$a_i\in(0,r_i)$ with $D(a_i)=\eta D(r_i)$. By monotonicity of $D$
and \eqref{eq:hf-control}, at every $a_i\le t\le r_i$ we have
\[
 c_5(\eta) F(r_i)\le |m(t)|\le C_{1039}(F(t)+t),\qquad F(t)\le F(r_i)
\]
for all large $i$. Thus also $F(t)\ge c_6(\eta)F(r_i)$ there.
Set $f_t=m(t)/|m(t)|$ on these intervals.

Fix $0<\sigma<1$ and $\delta>0$. For all large $i$ we claim that
\begin{equation}\label{eq:hf-contact}
 u(X)\le C_{1040}t^6
 \quad\text{for }a_i\le t\le r_i,\ X=(y,z)\in
 \Gamma\cap(B_t\setminus B_{\sigma t}),\ f_t(y)>\delta G(y).
\end{equation}
Indeed, along any violating sequence $t_i,X_i$ we can assume
$X_i/t_i\to(y_0,0)$ with $|y_0|\ge\sigma$. Since $t_i\le r_i$ and $F(t_i)\ge c_6(\eta)F(r_i)$,
we have $t_i/F(t_i)\to0$. The growth bound of
Lemma~\ref{lem:hf-limits} holds at $t_i$ with constant
$1/c_6(\eta)$, since $(s/r_i)^\beta\le(s/t_i)^\beta$ for $s>0$.
Taking a subsequence, that lemma gives $f_{t_i}\to f/|f|$ with
$f(y_0)>0$, and by \eqref{eq:hf-rep},
\[
 t_i^{-5}V_{t_i}(t_i X)
 =H_g(X)+F(t_i)H_f(X)+o(F(t_i))
 \quad\text{uniformly on }B_2.
\]
Near $(y_0,0)$ we have $H_f\le-c_7|z|$ for some $c_7>0$.
Put $Y_i=(y_i/t_i,0)$ for $X_i=(y_i,z_i)$. On a fixed small
sphere about $Y_i$, the function
\[
 H_g(X)+c_8 F(t_i)(|y-y_i/t_i|^2-(n-1)z^2)
\]
dominates $t_i^{-5}V_{t_i}(t_i X)$ for large $i$, by the
boundary calculation in Lemma~\ref{lem:hf-approx} with $c_8>0$
small. The function is superharmonic and nonnegative on $L$.
Comparison gives $V_{t_i}(y_i,0)=0$. Since $|z_i|=O(t_i^2)$
and $P(X_i)=O(t_i^7)$, \eqref{eq:hf-rep} implies
$u(X_i)\le C_{1040}t_i^6$ with a constant depending only on the
fixed pair. This proves \eqref{eq:hf-contact}.

By \eqref{eq:odd-moment}, differentiation of the norm gives
$(|m(t)|)'=M_{f_t}(t)+O(1)$ almost everywhere on $[a_i,r_i]$.
On the annulus of \eqref{eq:hf-contact} the part with
$f_t(y)\le\delta G(y)$ contributes at most $\delta D'(t)$.
The complementary part contributes $O(1)$, since
$6+4+n-1=d_0$. The inner ball contributes at most
$C_{1041}\sigma^{d_0}D'(\sigma t)$. Integrating and using
\eqref{eq:hf-control} at $a_i$ yields
\[
 |m(r_i)|\le
 (C_{1027}\eta+\delta+C_{1041}\sigma^{d_0-1})D(r_i)+C_{1042}r_i .
\]
Choose $\eta,\delta,\sigma$ so that the coefficient of $D(r_i)$
is less than $c_3/(2C_{1038})$. Since $D(r_i)\le C_{1038}F(r_i)$
and $r_i=o(F(r_i))$, this contradicts $|m(r_i)|\ge c_3 F(r_i)$.
Thus $F(r)=O(r^\beta)$.

Choose $16/17<\beta<1$. Applying Lemma~\ref{lem:hf-approx}
to $r^{-5}V_r(r\,\cdot)$, with $d\le C_{1043}r^\beta$ by
\eqref{eq:hf-rep}, gives a function $M_r$ whose two odd extensions
are harmonic in $B_1$ and for which
\[
 \|R(r\,\cdot)-M_r\|_{L^2(B_1)}\le C_{1044}r^6,\qquad
 \|M_r\|_{L^2(B_1)}\le C_{1045}r^{5+\beta}.
\]
Here we used $\beta(1+1/16)>1$ and incorporated the factor $r^5$
in $M_r$. It follows that
$\|M_{r/2}-M_r(\cdot/2)\|_{L^2(B_1)}\le C_{1046}r^6$.
Expand each odd extension into its homogeneous harmonic polynomials
and combine the two restrictions of degree $l$ to form $M_{r,l}$.
Distinct degrees are orthogonal also on each half-ball by odd
symmetry. For $l\le5$, the quantities $r^{-l}M_{r,l}$ tend to zero
and their differences between consecutive dyadic radii have norm
at most $C_{1047}r^{6-l}$. Summing towards zero yields
$\|M_{r,l}\|_{L^2(B_1)}\le C_{1048}r^6$.
For the sum $M_{r,>}$ of degrees at least six we have
\[
 \|M_{r/2,>}\|_{L^2(B_1)}
 \le 2^{-6}\|M_{r,>}\|_{L^2(B_1)}+C_{1046}r^6 .
\]
Dividing by $(r/2)^6$ shows that $r^{-6}\|M_{r,>}\|_{L^2(B_1)}$
increases by at most a constant at each halving. After
$O(\log(1/r))$ halvings from a fixed outer interval, we add the
lower degrees and the approximation error to obtain
$\|R(r\,\cdot)\|_{L^2(B_1)}\le C_{1049}r^6\log(1/r)$. Applying the submean inequality to
$(V_r-H_g)^2$ on $B_{2r}$ and using \eqref{eq:hf-rep} proves
\eqref{eq:hf-sharp}.
\end{proof}

\subsection{Comparing quintics at two centres}

For $Y\in L$ and quartics $g,g'$ in $\mathcal G$, put
\[
 Z_{g,g',Y}(X)=H_{g'}(X)-H_g(X+Y).
\]
There are dimensional constants $c_9,b_0>0$ such that
\begin{equation}\label{eq:hf-sign}
 \sup_{B_1}(Z_{g,g',Y})_-
 \ge c_9\bigl(\|g'-g\|_{\mathcal G}+
             \|\partial_Y H_g\|_{L^\infty(B_1)}\bigr)
 \quad\text{for }|Y|\le b_0 .
\end{equation}
Indeed $H_{g'-g}$ and $\partial_Y H_g$, restricted to the upper
half-ball and extended oddly, are harmonic homogeneous polynomials
of degrees five and four. Every nonzero sum of such polynomials
changes sign in the upper half-ball. Its integral against $z$ on
that half-ball is zero by odd symmetry and orthogonality to the
harmonic polynomial $z$ on the full ball. Compactness on the unit
sphere of this finite-dimensional direct sum gives the bound for
$H_{g'-g}-\partial_Y H_g$. Taylor's formula in the tangential
direction and polynomial norm equivalence bound the remaining
terms by $C_{1050}|Y|\|\partial_Y H_g\|_{L^\infty(B_1)}$ for
$|Y|\le1$. Choosing $b_0$ small proves \eqref{eq:hf-sign}.

\begin{proposition}\label{prop:hf-odd-time}
In dimension seven the spatial projection of
$\mathcal T_4\setminus\mathcal T_5$ lies in countably many
five-dimensional Lipschitz graphs. On a countable cover of this
set of pairs, any two pairs $(x,s),(x',t)$ in the same piece satisfy
\[
 |t-s|\le C_{1051}r^5\log(1/r)
 \quad\text{for }
 0<r=|x'-x|<r_0 .
\]
In particular $\mathcal L^1(\pi_t(\mathcal T_4\setminus\mathcal T_5))=0$.
\end{proposition}
\begin{proof}
For each pair use a unit normal $\nu$ to $L$ and let
\[
 S_g=\{Y\in L:\partial_Yg=0\}.
\]
Since $g$ is nonzero and homogeneous of degree four, $\dim S_g\le5$.
The upper normal derivative of $H_g$ on the plane is $-g$.
Consequently the map $Y\mapsto\partial_Y H_g$ has kernel $S_g$,
and
$\operatorname{dist}(Y,S_g)\le C_{1052}\|\partial_Y H_g\|_{L^\infty(B_1)}$
for $Y\in L$. Restrict to countably many pieces on which $C_{1052}$,
the polynomial coefficients and the constants in \eqref{eq:hf-rep}
and \eqref{eq:hf-sharp} are bounded and the radii are bounded below.

For any rank-one pair under consideration the earlier contact set
lies in $|z|\le C_{1053}|X|^2$ near zero by \eqref{eq:seven-gradient}.
We recall the resulting lower estimate
\begin{equation}\label{eq:hf-tangent}
 \sup_{B_R(x)}(u^t-u^s)\ge c_{10}(t-s)R
 \quad\text{for }t>s,\ 0<R<R_0 .
\end{equation}
Indeed, in centred coordinates a ball $B_a(a\nu)$ with sufficiently
small $a>0$ and $2aC_{1053}<1$ lies in the earlier positive phase.
On $\partial B_{a/2}(a\nu)$ the compact-set comparison in
Section~\ref{sec:intro} bounds $u^t(x+\cdot)-u^s(x+\cdot)$ below
by a positive multiple of $t-s$. Comparing in the annulus with the radial harmonic
function taking this lower bound at radius $a/2$ and zero at radius
$a$ gives \eqref{eq:hf-tangent} by evaluation at $R\nu/2$.
We localize $c_{10}$ and $R_0$ from below as well.

Let $(x,s),(x',t)$ be two pairs on a piece with $s\le t$, write
$d=x'-x$, $r=|d|>0$, and set $R=Dr$ with $D>\max\{4,1/b_0\}$
fixed. Use primes for the data at $(x',t)$ and put
\[
 J(X)=P'(X)-P(d+X),\qquad
 W(X)=u^t(x'+X)-u^s(x'+X).
\]
Then $J$ is harmonic, $J\ge-C_{1054}R^5$ on $B_{4R}$ by ordering,
and $J(0)=-P(d)\le C_{1055}R^7$ by \eqref{eq:odd-square}.
Harnack's inequality gives $\sup_{B_{2R}}|J|\le C_{1056}R^5$.
Comparing the quadratic coefficients gives
$\|\nu'\otimes\nu'-\nu\otimes\nu\|\le C_{1057}R$, since translating
higher terms changes the quadratic coefficients by $O(R)$.
Orient $\nu'$ so that $|\nu'-\nu|\le C_{1058}R$, reversing $A'$
as necessary. Also $d$ belongs to the earlier contact set by ordering,
so $|d\cdot\nu|\le C_{1059}R^2$.

On $B_R\cap\{X\cdot\nu\ge R/2\}$ the sum $A'(X)+A(d+X)$
is bounded below by $R/2$. Factoring the difference of squares
in \eqref{eq:odd-square} bounds $A'(X)-A(d+X)$ by $C_{1060}R^4$
there, and hence on $B_R$ by polynomial norm equivalence.
On $L\cap B_R$ the sum is $O(R^2)$, giving $|J|\le C_{1061}R^6$
on this disk. The even part $J^{\rm ev}$ across $L$ is a harmonic
polynomial with zero normal derivative there. Its trace determines
it uniquely, so $\sup_{B_R}|J^{\rm ev}|\le C_{1062}R^6$.

Choose a rotation $O$ taking $\nu$ to $\nu'$ with
$\|O-I\|\le C_{1063}R$. Put $\widehat g=g'\circ O$ on $L$ and
$Y=\Pi_Ld/R$, where $\Pi_L$ denotes orthogonal projection.
By \eqref{eq:hf-rep}, the replacements of $v'(X)$ by $v'(OX)$
and of $v(d+X)$ by $v(\Pi_Ld+X)$ cost $O(R^6)$ on $B_R$.
Taking the even part across $L$ in
$W(X)=J(X)+v'(X)-v(d+X)$ and applying \eqref{eq:hf-sharp}
at both centres now gives
\[
 R^{-5}W^{\rm ev}(RX)=Z_{g,\widehat g,Y}(X)+O(R\log(1/R))
 \quad\text{for }X\in B_1.
\]
Since $W\ge0$ and $|Y|\le b_0$, \eqref{eq:hf-sign} bounds
$\|\widehat g-g\|_{\mathcal G}+\|\partial_Y H_g\|_{L^\infty(B_1)}$
by $C_{1064}R\log(1/R)$. By the Taylor estimate following
\eqref{eq:hf-sign} and $0\le W\le2W^{\rm ev}$, we obtain
\[
 \sup_{B_R} W\le C_{1065}R^6\log(1/R),\qquad
 \operatorname{dist}(d,S_g)\le C_{1066}r^2\log(1/r).
\]
Since $B_{R/2}(x)\subset B_R(x')$, \eqref{eq:hf-tangent} gives
the parameter estimate.

Choose a five-plane containing $S_g$ at each pair. Partition by a
finite cover of the Grassmannian with balls of radius $1/8$ in the
norm of the projections and then by cubes of sufficiently small
diameter. Applying the displacement bound at the earlier pair shows
that projection onto one fixed five-plane has length at least
$|d|/2$ on every secant of a piece. Extension of the normal
coordinates of its Lipschitz inverse yields the desired graphs.
The parameter, pulled back to their coordinate domains, has the
displayed modulus up to a constant. The result follows from
\cite[Theorem 2]{AC25} since
$\int_0^{1/2}dr/(r|\log r|^{1/5})=\infty$.
\end{proof}

\subsection{Parameters of pairs admitting a fifth-order expansion}

\begin{lemma}\label{lem:hf-sixth}
In dimension seven,
\[
 \mathcal L^1\bigl(\pi_t\{p\in\mathcal T_5\setminus\mathcal T_6:
                         \lambda_5(p)=6\}\bigr)=0 .
\]
\end{lemma}
\begin{proof}
Fix $(x,s)\in\mathcal T_5\setminus\mathcal T_6$ with
$\lambda_5(x,s)=6$. Write $u(X)=u^s(x+X)$, $K=\{X:u(X)=0\}$
and $v=u-P_5$. Apply \eqref{eq:odd-growth} with $b=6$. By \cite[Proposition 5.9]{FZ25}
the functions $r^{-6}v(r\,\cdot)$ are precompact locally uniformly
and in $H^1_{\rm loc}$. Indeed their spherical normalizations are
precompact and $h_v(r)/r^6$ is bounded. By \cite[Proposition 2.4
and Lemma 5.7]{FZ25}, every limit is a harmonic homogeneous sextic
whose trace on $L$ is nonnegative and nonzero. A limit with zero
trace, including the zero function, would yield membership in
$\mathcal T_6$.

For a harmonic homogeneous sextic $Q$, Green's identity gives
\[
 \frac{d}{dr}\left(r^{-6}\int_{\partial B_1}
          v(r\theta)Q(\theta)\,dS_\theta\right)
 =-r^{-n-11}\int_{K\cap B_r}Q(X)\,dX
 \quad\text{for almost every small }r>0 .
\]
Take first the homogeneous even harmonic extension of the polynomial $|y|^6$
from $L$, obtained recursively by solving the harmonic equation
for the coefficients of the powers of $z$. On $K$ near zero this
extension is at least $|X|^6/2$, since \eqref{eq:seven-gradient}
gives $|z|\le C_{1067}|X|^2$ there. The moment against this extension is bounded and nonincreasing
at small radii, so its derivative is absolutely integrable near
zero. Since $|Q(X)|\le C(Q)|X|^6$, the derivative formula gives
the same integrability for every harmonic homogeneous sextic $Q$. The limits of the moments determine a single
homogeneous polynomial $Q_*$, and we obtain
\[
 u=P_5+Q_*+o(|X|^6)\quad\text{as }X\to0 .
\]
Let $D=Q_*|_L$. Since $P_5\ge-C_{1068}|X|^7$ near the origin,
every limiting contact direction is in
$\{X\in L\cap\partial B_1:D(X)=0\}$.

We construct a smooth connected spherical domain $\Omega$
containing the north pole $\nu$ whose closure avoids these limiting
directions. First enlarge the open upper hemisphere by a small
smooth outward perturbation supported on a patch of the equator
compactly contained in $\{D>0\}$. Then move the entire boundary
a sufficiently small distance inwards. The first enlargement strictly lowers the first Dirichlet eigenvalue
below $n-1$. Indeed equality would force the zero extension of the
positive hemispherical eigenfunction to be a first eigenfunction
on the larger domain. Compactly supported test functions in that
domain have Rayleigh quotients arbitrarily close to its first
eigenvalue, so the subsequent inward displacement can be chosen to
keep the eigenvalue below $n-1$ and retain the north pole $\nu$.

Write the resulting first eigenvalue as $\gamma(\gamma+n-2)$,
where $0<\gamma<1$, and normalize the first eigenfunction to equal
one at $\nu$. The closed cone over $\overline\Omega$, apart from
its vertex, lies in the earlier positive phase near zero. As in
\eqref{eq:hf-tangent}, comparison on a fixed outer section followed
by harmonic comparison with the homogeneous extension of the
eigenfunction gives
\[
 \sup_{B_R(x)}(u^t-u^s)\ge c_{11}(t-s)R^\gamma
 \quad\text{for }0<R<R_1,\quad t>s .
\]
Choose a countable cover fixing an upper bound $\gamma_0<1$ for
$\gamma$, positive lower bounds for $c_{11},R_1$ and uniform
coefficients, constants and radii in \eqref{eq:odd-square} and
\eqref{eq:odd-growth}. For two pairs on a piece with $s\le t$
and $r=|x'-x|>0$ small, the harmonic polynomial
$P'_5(X)-P_5(x'-x+X)$ is bounded below by $-C_{1069}r^6$ in $B_{4r}$
by ordering and is at most $C_{1070}r^7$ at zero. By Harnack's
inequality and the bounds on the remainders,
$\sup_{B_r(x)}(u^t-u^s)\le C_{1071}r^6$.
Thus $t-s\le C_{1072}r^{6-\gamma_0}$ with $6-\gamma_0>5$.
Each pair under consideration belongs to $\mathcal T_5\setminus
\mathcal T_6$, so it lies outside $\bigcap_{j\ge2}\mathcal T_j$.
By \cite[Definition~5.1 and (7.2)]{FZ25}, this intersection is the
set denoted there by $\Sigma^\infty$. On each nondegenerate compact
subinterval of $I$, affine reparametrization gives a continuous
monotone family of solutions of \eqref{eq:obstacle} on $[-1,1]$.
Thus \cite[Theorem~7.9]{FZ25} bounds the dimension of the spatial
projection by $7-2=5$. A countable exhaustion gives the same bound
on $I$. On each piece the parameter image has Hausdorff dimension
at most $5/(6-\gamma_0)<1$, as required.
\end{proof}

\begin{proposition}\label{prop:T4-seven}
In dimension seven one has $\mathcal L^1(\pi_t\mathcal T_4)=0$.
\end{proposition}
\begin{proof}
Proposition~\ref{prop:hf-odd-time} treats
$\mathcal T_4\setminus\mathcal T_5$. On $\mathcal T_5$ we have
$\lambda_5>5$ by Proposition~\ref{prop:odd-strict}.
For $5<\lambda_5<6$, Corollary~\ref{cor:transfer} with $l=5$
gives a null parameter set.
Lemma~\ref{lem:hf-sixth} deals with the pairs of frequency six
outside $\mathcal T_6$, and $\lambda_5>6$ implies membership in
$\mathcal T_6$ by \eqref{eq:poly-next}.

Finally, set $\mathcal T_\infty=\bigcap_{j\ge2}\mathcal T_j$.
The set $\pi_t\mathcal T_\infty$ has Hausdorff dimension zero,
and $\pi_x(\mathcal T_6\setminus\mathcal T_\infty)$ has Hausdorff
dimension at most five by \cite[Theorem 1.2(i),(iii)]{FZ25}.
On $\mathcal T_6$ one has $\lambda_6>6$ by
\cite[Corollary 6.2]{FZ25}. Choose rational
$6<b<\min\{7,\lambda_6\}$. Using $P_6$ and the bound
$\sup_{B_r}|u-P_6|\le C_{1074}r^b$ from \eqref{eq:odd-growth},
the harmonic polynomial comparison in Lemma~\ref{lem:hf-sixth}
gives an increment bound $C_{1075}r^b$ on countably many pieces
with fixed $b$ and uniform bounds. Here $P_6\ge-C_{1076}r^8$
on $B_r$ by \eqref{eq:odd-square}. In view of
\eqref{eq:hf-tangent} the parameter modulus has exponent $b-1>5$,
so the parameter image of each piece of
$\mathcal T_6\setminus\mathcal T_\infty$ has Hausdorff dimension
at most $5/(b-1)<1$. Countable subadditivity now gives
$\mathcal L^1(\pi_t\mathcal T_6)=0$.
\end{proof}

\subsection{Rank-one points with a nonzero quartic trace}
\label{sec:failed-four}

We use the notation of Section~\ref{sec:odd-rank-one}.
Set
\[
 \mathcal F=\{p\in\mathcal T_3:\lambda_3(p)\ge4\}\setminus\mathcal T_4.
\]
For $p=(x,s)\in\mathcal F$ write $U_p(X)=u^s(x+X)$,
$K_p=\{X:U_p(X)=0\}$ and $L_p=\ker D^2p_{2,p}$.
Then $U_p$ solves \eqref{eq:obstacle} in $B_1-x$.
At a fixed pair write $u=U_p$, $K=K_p$, $L=L_p$ and use coordinates
$(y,z)\in L\times\mathbb R$ in which $p_2=z^2/2$. All radii are
chosen inside the domain of the centred solution.

\begin{lemma}\label{lem:failed-jet}
At each pair in $\mathcal F$ there is a unique homogeneous harmonic
quartic $Q$ such that
\[
 u=P_3+Q+o(|X|^4),\qquad Q|_L\ge0,\qquad Q|_L\not\equiv0.
\]
In addition, $\int_{K\cap B_\rho}|\xi|^{-9}\,d\xi<\infty$ for
all sufficiently small $\rho>0$.
\end{lemma}
\begin{proof}
We adapt the quartic moment argument of
\cite[proof of Proposition~1.2]{Kim26} and the proof of the
contact integral estimate in \cite[Lemma~7.4]{Hu26} to dimension
seven.
By \eqref{eq:poly-next}, $\lambda_3=4$ on $\mathcal F$.
Set $v=u-P_3$. By \eqref{eq:odd-growth} and
\cite[Proposition 5.9]{FZ25}, the functions $r^{-4}v(r\,\cdot)$
are precompact locally uniformly and in $H^1_{\rm loc}$.
The homogeneous Signorini limits of degree four are harmonic
quartics with nonnegative trace, by \cite[Proposition 2.4]{FZ25}.
The possible zero limit and every limit with identically zero trace
would give membership in $\mathcal T_4$ by \cite[Lemma 5.7]{FZ25}.

On $K$ we have $P_3=-v=O(|X|^4)$. Thus
$P_3=A_3^2/2+O(|X|^5)$ gives $|A_3|=O(|X|^2)$, and
$A_3=z+O(|X|^2)$ yields $|z|\le C_{401}|X|^2$. Let $\Psi$ be the even harmonic quartic
whose trace on $L$ equals $|y|^4$. It is obtained by taking
$f(y)=|y|^4$ in $f-z^2\Delta_y f/2+z^4\Delta_y^2 f/24$.
Thus $\Psi(\xi)\ge|\xi|^4/2$ for all sufficiently small $\xi\in K$.
For a harmonic homogeneous quartic $H$, Green's formula gives
\[
 \frac{d}{dr}\left(r^{-4}\int_{\mathbb S^6}v(r\theta)H(\theta)\,dS_\theta\right)
 =-r^{-14}\int_{K\cap B_r}H(\xi)\,d\xi .
\]
The moment for $H=\Psi$ is bounded and monotone at small radii.
By Tonelli's theorem this gives
\[
 \int_{K\cap B_\rho}|\xi|^4\bigl(|\xi|^{-13}-\rho^{-13}\bigr)\,d\xi
 =13\int_0^\rho r^{-14}\int_{K\cap B_r}|\xi|^4\,d\xi\,dr<\infty.
\]
It follows that every quartic moment has an absolutely integrable
derivative. The limits of these moments determine a unique polynomial
$Q$, and precompactness proves the expansion.
\end{proof}

At $p\in\mathcal F$ denote the quartic of Lemma~\ref{lem:failed-jet} by $Q_{4,p}$ and set $R_{4,p}=U_p-P_{3,p}-Q_{4,p}$. At a fixed $p$ write $Q=Q_{4,p}$ and put $P=P_3+Q$, $w=u-P$, $D=Q|_L$ and $b(y)=\partial_z p_3(y,0)$.
Since $Q$ is harmonic and $\Delta P_3=1$, we have
$-\Delta w=\ind_K$ in the centred domain and $w=o(|X|^4)$
at zero by Lemma~\ref{lem:failed-jet}.
Write $a(y)=-b(y)$. By \eqref{eq:odd-square}, for $|(y,z)|\le r$
and $|z|\le C_{402}r^2$ we have
\begin{equation}\label{eq:failed-square}
 \begin{aligned}
 P(y,z)&=\tfrac12(z-a(y))^2+D(y)+O(r^5),\\
 \partial_zP(y,z)&=z-a(y)+O(r^3),\qquad
 |\nabla_yP(y,z)|=O(r^3).
 \end{aligned}
\end{equation}
Indeed, $A_3=z+b(y)+O(r|z|+r^3)$ and the degree-four
part of $P_3$ restricted to $L$ equals $b^2/2$.
Also
\begin{equation}\label{eq:failed-P-lower}
 P(X)\ge -C_{403}r^5 \quad\text{for }X\in B_r .
\end{equation}
To see this, use $P_3=A_3^2/2+O(r^5)$, $Q(y,z)\ge-C_{404}r^3|z|$
and $|z|\le|A_3|+C_{405}r^2$, and absorb the term linear in $|A_3|$.

Let $Z=\{(y,0):D(y)=0\}$ and $S=\{v\in L:\partial_vD=0\}$.
Since $D\ge0$, on $K$ the identity $P=-w=o(|X|^4)$ and the nonnegative
square in \eqref{eq:failed-square} give $D(y)=o(|X|^4)$.
Since $z=O(|X|^2)$ there, homogeneity of $D$ places every limiting
direction of $K$ at zero in $Z$. Since $D$ is nonzero and constant on the
cosets of $S$, we have $\dim S\le5$. If $\dim S=5$, then $D$ is
the fourth power of a nonzero linear form and $Z=S$.
For any $D$ under consideration the cone $Z$ has locally zero
Sobolev $2$-capacity. Indeed, at each zero in $L$, a derivative of
$D$ of order one less than its order of vanishing has a regular zero.
The implicit function theorem covers $Z$ by countably many smooth
patches of codimension two in $\R^7$. The logarithmic cutoff in
the two normal directions gives the capacity assertion. The same
argument on $\mathbb S^6$ applies to $Z\cap\mathbb S^6$, since
the gradient of that homogeneous derivative is tangential at its
zeros on the sphere by Euler's identity.

\subsection{The increase of the solution and the tangent directions}

Set $\alpha=399/100$ and $\beta=498/100$.
For $p\in\mathcal F$ let $V_{p,R}$ be the even part across $L_p$
of a solution of \eqref{eq:signorini} in $B_{4R}$ with thin
space $L_p$ supplied by Lemma~\ref{lem:exact-grad} for $j=3$,
$b=4$ and $v=U_p-P_{3,p}$. In particular
\begin{equation}\label{eq:failV}
 \sup_{B_{4R}} |V_{p,R}-(U_p-P_{3,p})^{\rm ev}|\le C_{4301}R^5,
 \qquad
 \sup_{B_R}|\nabla(U_p-P_{3,p})|\le C_{4302}R^3.
\end{equation}
Here we use centred coordinates and the even part across $L_p$.
Use $h_{p,e},h_{p,p'}$ as defined before
Lemma~\ref{lem:mixed-transfer}, with these choices of $V_{p,R}$.
Localize to compact subsets in space and parameter, upper bounds
on the polynomial coefficients and the constants in \eqref{eq:failV}
and \eqref{eq:odd-growth} for $j=3,b=4$, and a common interval of
validity. Use the metric obtained by adding the distances of the
centres, parameters and polynomial coefficients of $P_3,Q$ in
ambient coordinates, and the supremum distance of the functions
\[
  R\longmapsto R^{-4}\sup_{B_{4R}}|w|,
\]
extended continuously by zero at $R=0$ on a fixed small closed
interval. This metric is separable. Thus convergence to a fixed
pair in this metric ensures $R_i^{-4}R_{4,p_i}(R_i\,\cdot)\to0$
uniformly on every fixed ball whenever $R_i\downarrow0$.

\begin{lemma}\label{lem:failtransfer}
There is a countable cover of $\mathcal F$ such that on each
piece there are $R_0,C_{4303}>0$ with the following property.
For every $p,p'$ in the piece and every unit $e\in L_p$,
both $h=h_{p,e}$ and $h=h_{p,p'}$ formed from the solutions
$V_{p,R}$ in \eqref{eq:failV} satisfy, for $0<R<R_0$,
\begin{align}
 h(R/2)&\le 2^{-\alpha}h(R)+R^\beta,\label{eq:failin}\\
 h(R)&\le C_{4303}\bigl((R/r)^\beta h(r)+R^\beta\bigr)
  \quad\text{for }0<r\le R,\quad R/r=2^i,\quad i\ge0 .
 \label{eq:failout}
\end{align}
For two pairs $p=(x,s)$, $p'=(x',t)$ on one piece with $s\le t$,
use $d,r,e,e',M$ as in Section~\ref{sec:mixed-pairs}. Then
\begin{equation}\label{eq:failpair}
 M(r)+h_{p,e}(r)+h_{p',e'}(r)\le C_{4304}r^\beta
 \quad\text{for }0<r=|x'-x|<r_0 .
\end{equation}
\end{lemma}

\begin{proof}
Fix $p$ and consider the normalized differences and derivatives
used in \eqref{eq:mixed-rescale}, allowing $p'_i\to p$ in the
metric just specified. If $R_i\to0$, then by \eqref{eq:failV} and
Lemma~\ref{lem:failed-jet}, both $R_i^{-4}V_{p,R_i}(R_i\,\cdot)$
and $R_i^{-4}V_{p'_i,R_i}(R_i O_i\,\cdot)$ converge to
$Q_{4,p}^{\rm ev}$ locally uniformly in $B_4$, where $O_i$ is the
rotation used in $h_{p,p'_i}$. The rotations $O_i$ tend to the identity since the quadratic
terms converge. On $L\setminus Z$ the limit $Q_{4,p}^{\rm ev}$ has
strictly positive trace. Hence the contact sets of the two rescaled
solutions eventually avoid each compact subset of $B_4\setminus Z$. The rescaling error in \eqref{eq:mixed-rescale}
is now $O(R_i^5)$ by \eqref{eq:failV} and \eqref{eq:mixed-cacc}.
After division by any $b_i\ge c_1R_i^\beta$ with $h_i(R_i)\le C_{4305}b_i$,
the functions whose norms define $h_i$ converge along a subsequence
strongly in $L^2_{\rm loc}(B_1)$ and weakly in $H^1_{\rm loc}(B_1)$,
by \eqref{eq:mixed-cacc}. The limit is harmonic off $Z$ because the thin contact sets
eventually avoid each compact subset of $B_1\setminus Z$. Since
the limit belongs to $H^1_{\rm loc}(B_1)$ and $Z$ has locally zero
Sobolev $2$-capacity, it is harmonic throughout $B_1$.

For $\gamma\in\{\alpha,\beta\}$ we claim that
\begin{equation}\label{eq:failcross}
 h(R/2)>2^{-\gamma}h(R)+R^\beta
 \quad\Longrightarrow\quad
 h(R/4)>2^{-\gamma}h(R/2)+(R/2)^\beta
\end{equation}
when $R$ and the distance to $p'$ are sufficiently small at $p$,
uniformly in the direction. Suppose there is a violating sequence.
Put $b_i=h_i(R_i/2)$, pass to a subsequence on which
$R_i^\beta/b_i\to\eta\in[0,1]$, and write $H$ for the harmonic
limit above. Set $N(s)=\|H(s\,\cdot)\|_{L^2(B_1)}$ and take
$k=0$ for differences and $k=1$ for derivatives. The rescaling
error is $O(R_i^5/b_i)=o(1)$ since $b_i>R_i^\beta$ and $\beta<5$.
The bound on $h_i(R_i)/b_i$ gives weak $L^2(B_1)$ convergence
to the same limit. Lower semicontinuity on $B_1$ and strong $L^2$ convergence
on $B_{1/2}$ and $B_{1/4}$ give
\[
 N(1)\le 2^\gamma(1-\eta),\quad 2^{-k}N(1/2)=1,\quad
 4^{-k}N(1/4)\le 2^{-\gamma}+2^{-\beta}\eta .
\]
The harmonic expansion gives
$1\le (1-\eta)(1+2^{\gamma-\beta}\eta)\le1$.
Equality forces $\eta=0$ and homogeneity of degree $\gamma-k$,
a contradiction since this number is nonintegral.
This proves \eqref{eq:failcross}. We obtain countably many
pieces with a common admissible radius by restricting the radii from
below and taking sets of smaller diameter in the separable metric.

Since $h(R)=O(R^4)$ by \eqref{eq:failV} and
\eqref{eq:mixed-cacc}, iteration of the implication for $\alpha<4$
proves \eqref{eq:failin}. For the outward estimate we use the
following slightly stronger implication at the same centres,
with $C_{4306}$ fixed sufficiently large,
\[
 h(R/2)\le 2^{-\beta}h(R),\quad h(R)\ge C_{4306} R^\beta
 \quad\Longrightarrow\quad
 h(2R)\ge 2^\beta h(R)
\]
whenever $2R$ is sufficiently small. Indeed, otherwise normalize
at $2R$ by $h(R)$, as above. Along any violating sequence with
$R\to0$ the two bounds and \eqref{eq:mixed-rescale} would give
$N(1)\le 2^\beta$, $2^{-k}N(1/2)=1$ and
$4^{-k}N(1/4)\le 2^{-\beta}$, again forcing a nonintegral
harmonic degree. This argument at each fixed $p$ permits the same
countable subdivision, and one can take $C_{4306}=1$.
If a dyadic step from $s/2$ to $s$ between $r$ and $R$ satisfies
$h(s)>2^\beta h(s/2)$ and $h(s)\ge s^\beta$, the implication
makes $h(2^j s)/(2^j s)^\beta$ nondecreasing in $j$ up to a fixed
outer interval. The bound there gives $h(R)\le C_{4307}R^\beta$.
If no such step occurs, induction gives
$h(R)\le\max\{(R/r)^\beta h(r),R^\beta\}$.
This proves \eqref{eq:failout}.

We spell out the use of these estimates in the comparison argument
of Proposition~\ref{prop:transfer}. The proofs of
\eqref{eq:mixed-M} and \eqref{eq:mixed-align} apply by the cubic
bound and \eqref{eq:failV}. In \eqref{eq:mixed-compare} take
$P_{3,p},P_{3,p'}$, so the harmonic polynomial difference is
$O_A(r^4)$ by Harnack's inequality. Since $P_3=A_3^2/2+O(r^5)$,
factoring the two squares on the cap, exactly as in the proof of
\eqref{eq:mixed-compare}, bounds the difference of the two
polynomials $A_3$ by $O_A(r^3)$ on $B_{Ar}$. Their sum is
$O_A(r^2)$ on $L_p\cap B_{Ar}$. Thus the even part of the polynomial
difference is $O_A(r^5)$, which is also the error in
\eqref{eq:mixed-compare} by \eqref{eq:failV}.

Suppose $m=\max\{M(r),h_{p,e}(r)\}$ satisfies $r^\beta=o(m)$
along a sequence. The same segment estimate for $F_R$ gives
\[
 \limsup_{r\downarrow0}\frac{h_{p,p'}(Ar)}m
 \le C_{4308}(A/B)^\alpha(B^{\beta-1}+B^{3/2})
 \quad\text{for fixed dyadic }B\ge A\ge1 ,
\]
by applying \eqref{eq:failout} at $2Br$ and then
\eqref{eq:failin} from $Br$ down to $Ar$. Since
$\beta-1<\alpha$, we obtain \eqref{eq:mixed-Wzero}.
With $D(A)$ as in the proof of Proposition~\ref{prop:transfer},
we now have $D(A)=O(A^{\beta-1})$, and the proof of
\eqref{eq:mixed-derivative} is unchanged since the errors in the
replacement are $O_A(r^5)=o(m)$. Three iterations give
$D(A)\le C_{4309}A^{3/2}$ for dyadic $A\ge4$.
By \eqref{eq:failin}, $D(A_0)\le (A_0/A)^{\alpha-1}D(A)$
for $A\ge A_0$. Hence $D(A_0)=0$ since $\alpha-1>3/2$.
The comparison at $4r$ and the submean inequality for the
nonnegative increment give $M(r)=o(m)$ just as in that proof.
This contradiction proves the estimate for the earlier centre.
Interchanging centres now bounds $h_{p',e'}$, since the absolute
value of the interchanged increment is still bounded by
\eqref{eq:mixed-M} at the earlier centre. This proves
\eqref{eq:failpair}.
\end{proof}

On each piece of Lemma~\ref{lem:failtransfer} define a subspace
\[
 E_p=\{e\in L_p:[\partial_e V_{p,R}]_R=O(R^{\beta-1})
                     \text{ as }R\downarrow0\}.
\]
By linearity this is a vector space. For each fixed $p$,
every limiting secant of the spatial piece at $p$ belongs to $E_p$.
Indeed, \eqref{eq:mixed-align} shows that the normalized projections
of the secants onto $L_p$ have the same limits. For a projected
unit direction $e$ at separation $r$, \eqref{eq:failpair} and
\eqref{eq:failout} give $h_{p,e}(2^ir)\le C_{4310}(2^ir)^\beta$
at every admissible dyadic multiple, for either parameter ordering.
Given $R$ fixed and small, take $R\le 2^ir<2R$.
By \eqref{eq:failV} and \eqref{eq:mixed-cacc} the gradients of the
two replacements on $B_R$ differ in quadratic mean by $O(R^4)$.
Letting the secant tend to its limiting direction gives the assertion.
In addition $E_p\subset S$. Indeed $R^{-4}V_{p,R}(R\,\cdot)\to Q_{4,p}^{\rm ev}$ uniformly in $B_1$.
For $e\in E_p$ the quadratic mean of the derivative of the rescaled
function in direction $e$ is $R^{-3}[\partial_e V_{p,R}]_R
=O(R^{\beta-4})\to0$. Thus $\partial_e Q_{4,p}^{\rm ev}=0$ in
distributions. Restricting this polynomial identity to $L_p$ gives
$\partial_e D=0$.

As in Section~\ref{sec:two-dimensional-reduction}, the set of
spatial points with $\dim E_p\le k$ is covered by countably many
$k$-dimensional Lipschitz graphs. Explicitly, at each point choose
a $k$-plane containing $E_p$ and a radius within which every unit
secant has distance at most $1/4$ from this plane. Restricting to
a common lower radius bound and to planes within $1/8$ of one fixed
plane in projection norm gives a Lipschitz inverse to projection
on sets of sufficiently small diameter.

\subsection{The case of five independent tangent directions}

Suppose $\dim E_p=5$. Then $E_p=S$ and
$D(y)=c_2(y\cdot e)^4$ for a unit vector $e\in L\cap S^\perp$
and $c_2>0$. Write $\ell(r)=\log(1/r)$ and
$\mu(r)=|K\cap B_r|$ at this pair. We use the Newtonian kernel,
the polynomials $T_{j,\xi}$ and the potentials $V_a$ of
Section~\ref{sec:qseven}, with the present $K$.
In particular $V_a$ with one subscript denotes a Newtonian potential,
while the even function $V_{p,R}$ solves \eqref{eq:signorini} in $B_{4R}$ with thin
plane $L_p$ and satisfies \eqref{eq:failV}.

\begin{lemma}\label{lem:failfast}
Let $p\in\mathcal F$ satisfy $\dim E_p=5$. For
$w=u-P_3-Q$, with $Q$ from Lemma~\ref{lem:failed-jet}, we have
\[
 \sup_{B_r}|w|\le C_{4311}r^5\ell(r)^{1/2}
 \quad\text{for all sufficiently small }r>0.
\]
\end{lemma}
\begin{proof}
For the dyadic decomposition and the orthogonality of the
limiting quartic we adapt the proof of \cite[Lemma~7.7]{Hu26}.
Use $r_j,a(r),a_j,m_j,E_j,J_r$ from the definitions before
Lemma~\ref{lem:qtail}, now with $K=\{u=0\}$ at $p$.
In particular $a(r)=\int_{K\cap B_r}|\xi|^{-9}\,d\xi$ is finite
by Lemma~\ref{lem:failed-jet}.
The equation $-\Delta w=\ind_K$, the expansion $w=o(|X|^4)$,
and the contact bound $w\le C_{403}r^5$ on $K\cap B_r$ from
\eqref{eq:failed-P-lower} give \eqref{eq:qdyad} in the present
setting. In detail, the sum of the Taylor terms through degree four
of the harmonic part $w-V_\rho$ and the integrated kernel terms
through degree four is zero. Indeed the mean error after these terms
is $o(r^4)$ by the finite moment, using
\eqref{eq:qrepro} for the Taylor terms on $|\xi|<2r$, the bound
$C_{4312}r^{-5}\mu(2r)=o(r^4)$ for the mean of $V_{2r}$ and
dominated convergence on the outer region for the remainder
$O(r^5|\xi|^{-10})$. Thus the sum vanishes by $w=o(|X|^4)$.
Splitting the same Taylor terms into the dyadic annuli exactly as
in \eqref{eq:qdyad} proves that estimate. The mean inequality for
$w_-$ and $(w-C_{403}R^5)_+$ on $B_R$ then gives
\begin{equation}\label{eq:failfast1}
 \sup_{B_{4r_j}}|w|\le C_{4313}r_j^4(a_j+E_j).
\end{equation}
Here $E_{j-3}\le8E_j$, $a_{j-3}\le a_j+8E_j$ and
$\|J_{r_j}\|\le C_{4314}a_j$.

All nonzero contact directions approach $S$ as the radius tends to
zero. Hence $K\cap B_{r_j}$ lies within distance $\delta_jr_j$ of
$S$ for some $\delta_j\downarrow0$. The Green kernel proof of
Lemma~\ref{lem:qvolume}, integrating along $S$ between distances
$\delta_jr_j$ and $r_j$, now gives
\[
 \mu(r_j)\le \frac{C_{4315}r_j^5}{|\log\delta_j|}
                  \sup_{B_{4r_j}}|w|.
\]
Thus $m_j=o(a_j+E_j)$ by \eqref{eq:failfast1}.

Suppose $a_j\ge E_j$ at one sufficiently large index. As in
Lemma~\ref{lem:qtail}, the identities $a_{j+1}=a_j-m_j$,
$E_{j+1}=(E_j+m_j)/2$ imply $a_i\ge E_i$ at all subsequent
indices. Indeed $m_i\le a_i/5$ under this ordering for large $i$.
Thus $a_{j+1}/a_j\to1$, and taking upper limits in the quotient
of the two recurrences yields $E_j/a_j\to0$. Also
$\sum_{i\ge j}2^{j-i}m_i=o(a_j)$ since $m_i/a_i\to0$.
It follows by \eqref{eq:qdyad} that, along a subsequence,
\[
 \frac{w(r_j\,\cdot)}{r_j^4a_j}\to q
 \quad\text{in }L^1(B_1),\qquad
 \frac{J_{r_j}}{a_j}\to q
 \quad\text{in }\mathcal H_4 .
\]
By \eqref{eq:qrepro},
\[
 \left\langle\frac{J_{r_j}}{a_j},H\right\rangle
 =-\frac{1}{13a_j}\int_{K\cap B_{r_j}}
     H(\xi/|\xi|)|\xi|^{-9}\,d\xi
 \quad\text{for }H\in\mathcal H_4 .
\]
The measure $|\xi|^{-9}\,d\xi/a_j$ on $K\cap B_{r_j}$ has
mass one, and the directions $\xi/|\xi|$ for $\xi\ne0$ approach $S$
uniformly there. Thus $q$ is orthogonal to every $H\in\mathcal H_4$
vanishing on $S$. For $\Psi$ in Lemma~\ref{lem:failed-jet} we obtain
$\langle q,\Psi\rangle=-1/13$ since $\Psi=1$ on $S\cap\mathbb S^6$. In particular $q$ is even across $L$,
since all odd quartics vanish on $S$.
On the other hand, $a_{j+1}/a_j\to1$ implies $r_j^\eta=o(a_j)$
for each $\eta>0$. Taking even parts in the convergence of $w$
and using \eqref{eq:failV}, we may replace $w^{\rm ev}$ at radius
$r_j$ by $V_{p,r_j}-Q^{\rm ev}$ at cost $O(r_j/a_j)$ after
normalization. Since $\partial_v Q^{\rm ev}=0$ for $v\in S$
by the harmonic extension of its trace, the quadratic means of the
normalized derivatives in those directions are
$O_v(r_j^{\beta-4}/a_j)$ by $E_p=S$. Hence $\partial_v q=0$
for every $v\in S$ in distributions. Thus $q$ is constant on $S$ and homogeneity gives $q|_S=0$.
Since $q$ is orthogonal to every harmonic quartic vanishing on $S$,
we obtain $\langle q,q\rangle=0$, contrary to
$\langle q,\Psi\rangle=-1/13$.

We conclude that $a_j<E_j$ at every sufficiently large index.
Thus $E_{j+1}/E_j\to1/2$, and \eqref{eq:failfast1} yields
$\sup_{B_r}|w|=O(r^{4+97/100})$. By
\eqref{eq:failed-square}, on $K\cap B_r$ we now have
$|z|\le C_{4316}r^2$ and $c_2|y\cdot e|^4\le C_{4317}r^{4+97/100}$.
In particular
\begin{equation}\label{eq:failtube}
 \operatorname{dist}(X,S)\le C_{4318}|X|^{1+6/25}
 \quad\text{for }X\in K\text{ near zero}.
\end{equation}
The preceding Green kernel estimate therefore gives the bound
\eqref{eq:qvolume} with $\ell(r)$ in the denominator, and
$m_j\le C_{4319}(a_j+E_j)/j$. The last part of the proof of
Lemma~\ref{lem:qtail} applies verbatim. Indeed the recurrence gives
$E_j\le C_{4320}r_j j^{2C_{4319}}$ and hence
$\mu(r_j)\le C_{4320}r_j^{10}j^{2C_{4319}}$.
For the degree-five decomposition \eqref{eq:qsplit} applied to
$w$ the terms through degree four vanish, as shown above, and
$w\le C_{403}r^5$ on $K\cap B_r$. These are precisely the bounds
used with \eqref{eq:qrepro} to reduce the exponent in the volume
bound by $1/2$ at each step. At exponent zero the resulting estimate
is $\sup_{B_r}|w|\le C_{4311}r^5\ell(r)^{1/2}$, as required.
\end{proof}

\begin{proposition}\label{prop:failed-four}
The set $\pi_t(\mathcal F)$ has Lebesgue measure zero.
\end{proposition}
\begin{proof}
First take $\dim E_p\le4$. At $p=(x,s)$ the complement of
$Z\cap\mathbb S^6$ is connected since the two hemispheres communicate
through the nonempty open set $D>0$ on the equator.
For each $\eta>0$ there exists a smooth connected domain compactly
contained in that complement, containing a unit normal $n_p$ to $L_p$
and having first Dirichlet eigenvalue less than $\eta(5+\eta)$.
Indeed the zero capacity established above gives smooth cutoffs
converging to one in $H^1$ and vanishing near $Z$. Use the Rayleigh
principle on a smooth connected exhaustion. If $Z\cap\mathbb S^6$
is empty one may remove a point of the equator first.
Since all limiting contact directions belong to $Z$, comparison with
the first positive homogeneous harmonic function in this cone, as
in Corollary~\ref{hi:cor:pair-time}, gives
\[
 u^t(x+rn_p)-u^s(x+rn_p)\ge c_p(t-s)r^\eta
 \quad\text{for }0<r<\rho_p,\quad s<t<1.
\]
Taking $\eta=1/4$, \eqref{eq:failpair} gives the modulus
$C_{4321}r^{\beta-1/4}$ on countably many pieces, by restricting
the constants and radii as before. Since $\beta-1/4>4$, the
four-dimensional graphs already obtained give a null image.

When $\dim E_p=5$, the bound \eqref{eq:failtube} allows us to apply
Lemma~\ref{lem:barrier-codim} with $F=S$, $\eta=6/25$ and
$\chi=1/\sqrt{14}$.
For a fixed unit normal $n_p$ to $L_p$ this gives
\[
 u^t(x+rn_p)-u^s(x+rn_p)\ge c_p(t-s)\ell(r)^{-25/6}
 \quad\text{for }0<r<\rho_p,\quad 0<t-s<\rho_p
\]
and the same lower bound holds at every $x+X$ with
$X\in\partial B_r$ and $|X\cdot n_p|\ge r/\sqrt{14}$, since
$S\subset L$ implies $\operatorname{dist}(X,S)\ge |X\cdot n_p|$. By Lemma~\ref{lem:failfast}, the lower bound
\eqref{eq:failed-P-lower} and $\Delta P=1$, the cap comparison in
the proof of Proposition~\ref{prop:qprojection} applies with
$P=P_3+Q$ and gives, whenever a later zero occurs in $B_{r/2}(x)$,
\[
 t-s\le C_p r^5\ell(r)^{25/6+1/2}.
\]
On countably many pieces take common bounds for the constants and
radii, restricting also the parameter diameters. Taking $r$ equal
to three times the spatial separation gives this modulus on each
five-dimensional graph in Lipschitz coordinates, after changing
the constant. By \cite[Theorem 2]{AC25} its image is null since
$(25/6+1/2)/5=14/15<1$. This proves the assertion.
\end{proof}

\section{Rank-one expansions and limits of frequency \texorpdfstring{$7/2$}{7/2}}
\label{sec:slit-sharp}

Let $(u^t)_{t\in I}$ be the increasing family of solutions of
\eqref{eq:obstacle} in Theorem~\ref{thm:main}. Fix
$p=(x,t_0)\in\mathcal T_3$ with $\lambda_3(p)=7/2$ and write
$U(X)=u^{t_0}(x+X)$. Thus $U$ solves \eqref{eq:obstacle} in
$B_1-x$. Choose a unit normal $n$ to the kernel
$L$ of the quadratic blow-up. Put $z=X\cdot n$ and let $e\in L$
be a unit vector. Write $s=X\cdot e$, $y=X-se-zn$ and
$\rho=(s^2+z^2)^{1/2}$. We identify the space of the $y$ variables
with $\R^5$. For $\kappa>0$ put
\[
 Q_{\kappa,e}(X)=\rho^\kappa\cos(\kappa\theta),
 \qquad \theta=\arg(s+i|z|)\in[0,\pi]\quad\text{for }\rho>0,
\]
and set $Q_{\kappa,e}=0$ at $\rho=0$. When $e$ is fixed we write
$Q_\kappa=Q_{\kappa,e}$. Let $\lambda=7/2$ and $q=Q_\lambda$.
For a function $f$, its even part with respect to $L$ is
$f^{\rm ev}(X)=(f(X)+f(X-2zn))/2$.

Take the completed polynomial $P=P_3$ and the polynomial $A=A_3$
of \eqref{eq:odd-square}. In particular,
\begin{equation}\label{eq:slit-A}
 \Delta P=1,\qquad A=z+O(|X|^2),\qquad
 P=A^2/2+O(|X|^5).
\end{equation}
Put $w=U-P$, $K=\{U=0\}$ and
$h(r)=\|w(r\,\cdot)\|_{L^2(\mathbb S^6)}$.
By \eqref{eq:obstacle} and \eqref{eq:slit-A},
$-\Delta w=\ind_K$ in $B_1-x$.
The estimates at frequency $\lambda=7/2$ are
\begin{equation}\label{eq:slit-basic}
 \begin{aligned}
 \sup_{B_r}|w|+r\sup_{B_r}|\nabla w|&\le C_{330}r^\lambda,\\
 h(r)&\ge c_\gamma r^{\lambda+\gamma}
             &&\text{for every }\gamma>0
 \end{aligned}
\end{equation}
at sufficiently small radii, which may depend on $\gamma$.
Indeed, $w$ is the remainder $v$ in \eqref{eq:odd-growth} for
$j=3$. Taking $b=\lambda_3(p)=7/2$ there gives the supremum
bound, and Lemma~\ref{lem:exact-grad} with this same $b$ gives
the gradient bound. Since $h=h_v$, \eqref{eq:odd-low-growth}
gives $r^{\lambda+\gamma}/h(r)\to0$ for each $\gamma>0$.
We also obtain from \eqref{eq:seven-gradient} and \eqref{eq:slit-A}
\[
 |A(X)|\le C_{330}r^{5/2},\qquad |z|\le C_{330}r^2,\qquad
 |w(X)|=|P(X)|\le C_{330}r^5
 \quad\text{for }X\in K\cap B_r,
\]
after increasing $C_{330}$.

Let $\mathcal P$ consist of the pairs $p\in\mathcal T_3$
with $\lambda_3(p)=7/2$ at which,
for some $e\in L\cap\mathbb S^6$, $\beta>0$, $c_0,C_{331}>0$ and
positive numbers $b(r)$, one has, for all sufficiently small $r>0$,
\begin{equation}\label{eq:slit-initial}
 c_0 h(r)\le b(r)\le C_{331}h(r),\qquad
 \|w^{\rm ev}(r\,\cdot)-b(r)q\|_{L^2(B_1)}
       \le C_{331}r^{\lambda+\beta}.
\end{equation}
In \eqref{eq:slit-initial} one may equivalently subtract the
uncompleted cubic polynomial from $U$ after decreasing $\beta$
to at most $1/4$. Indeed the two polynomials differ by
$O(r^4)$ on $B_r$, which is $o(h(r))$ by the lower height
bound with $\gamma=1/4$. At each pair in $\mathcal P$ we will approximate
$w^{\rm ev}$ on $B_r$ by a positive multiple of $q$ with uniform
error $O(r^{9/2}\ell(r))$. We will also cover $\mathcal P$ by
countably many pieces on each of which the parameter has modulus
$C_{364}r^4\ell(r)$ for $0<r<r_0$, with $C_{364}$ and $r_0$
depending on the piece.
We follow the comparison with a thin obstacle solution in
\cite[Section 4]{Kim26}, using $P$ to control the error at order $9/2$.

\subsection{Comparison on a fixed slit}

\begin{lemma}\label{lem:slit-replacement}
Let $p\in\mathcal T_3$ satisfy $\lambda_3(p)=7/2$ and let $w=U-P_3$
at $p$. For every sufficiently small $r>0$ there is an even solution
$V_r$ of \eqref{eq:signorini} in $B_{4r}^7$ with thin plane
$L=\{z=0\}$ such that
\begin{equation}\label{eq:slit-replacement}
 \|V_r-w^{\rm ev}\|_{L^\infty(B_{4r})}\le C_{332}r^{\lambda+1}.
\end{equation}
\end{lemma}
\begin{proof}
The supremum bound for $w$ allows us to apply
Lemma~\ref{lem:exact-grad} with $j=3$, $b=7/2$. Take $V_r$
to be the even part of the solution constructed in the proof of
\eqref{eq:seven-replace}. Its trace on $\partial B_{4r}$ is
$w^{\rm ev}+C_{1017}r^{9/2}$. Reflection fixes $L$ pointwise,
so averaging preserves the trace on $L$ and the Laplacian
measure supported there. Hence $V_r$ solves \eqref{eq:signorini}
in $B_{4r}$ with thin plane $L$.
\end{proof}

We use the mixed problem \eqref{eq:mixed-weak} in dimensions
$m=7$ and $m=3$, with $K(q)$ replaced by the fixed slit
$\mathcal D=\{z=0,\ s\le0\}$. On the upper half-ball this means
zero Dirichlet data on the slit and zero Neumann data on the
opening $\{z=0,\ s>0\}$.
For this discussion let $B_1=B_1^m$ and $X=(y,s,z)$ with
$y\in\R^{m-2}$. A mixed solution is a function
$M\in H^1_{\rm loc}(B_1)$ that is even in $z$, has zero trace
on $\mathcal D$ and satisfies
\[
 \int_{B_1}\nabla M\cdot\nabla\phi=0
 \quad\text{for every compactly supported }\phi\in H^1(B_1)
 \text{ with zero trace on }\mathcal D .
\]
For $M\in H^1(B_1)$ this identity also holds for all
$\phi\in H^1_0(B_1)$ with zero trace on $\mathcal D$.
Indeed, dilate the zero extension of $\phi$ towards the origin.
These tests retain zero trace on the slit and converge in $H^1$.

\begin{lemma}\label{lem:slit-modes}
For $m\in\{3,7\}$ let $M\in L^2(B_1^m)$ solve the mixed problem
above with slit $\mathcal D=\{z=0,\ s\le0\}$. Then $M$ has an
orthogonal expansion in $L^2(B_1^m)$ into homogeneous solutions
of this mixed problem
of degrees $1/2,3/2,5/2,\ldots$. Each degree has finite multiplicity.
In particular, the sum $M_>$ of the terms of degree greater than
$7/2$ satisfies
\[
 \|M_>(\,\cdot/2)\|_{L^2(B_1)}
       \le2^{-9/2}\|M_>\|_{L^2(B_1)} .
\]
\end{lemma}
\begin{proof}
For the expansion of bounded continuous harmonic functions
vanishing on a flat slit and even across the thin plane, see
De Silva and Savin \cite[Theorem~4.5]{DSslit}. We derive the
$L^2$ expansion for the weak solutions above by separation of variables.
On the upper unit hemisphere the coordinates $(y,\theta)$ range
over $B_1^{m-2}\times(0,\pi)$ and surface measure is $dy\,d\theta$.
Indeed $\rho=(1-|y|^2)^{1/2}$, the $y$ block of the metric has
determinant $\rho^{-2}$ and the orthogonal angular direction has
length $\rho$. For
$\kappa=j+1/2$ with $j$ a nonnegative integer consider
$Q_\kappa$ multiplied by polynomials in $y$ and $\rho^2$.
Each homogeneous product of degree $a$ is a sum of terms
$|X|^{2l}H_{a-2l}$, where $l$ is a nonnegative integer and
$H_{a-2l}$ is harmonic off $\mathcal D$ and belongs to the same
class of products. To verify this by induction, observe that
\[
 \Delta(\rho^{2i}Q_\kappa)
   =4i(i+\kappa)\rho^{2i-2}Q_\kappa
 \quad\text{for } X\notin\mathcal D,\ i\ge1.
\]
Decompose the Laplacian of the product using the induction hypothesis.
For a homogeneous harmonic term $H_b$ of degree $b$,
\[
 \Delta(|X|^{2l+2}H_b)
  =(2l+2)(2b+2l+m)|X|^{2l}H_b .
\]
Subtracting the resulting primitives leaves a harmonic product.
More explicitly, for fixed $\kappa$ and a nonnegative integer $k$,
a harmonic product of degree $\kappa+k$ has the form
\[
 Q_\kappa\sum_{i=0}^{\lfloor k/2\rfloor}\rho^{2i}p_i(y),
 \qquad
 p_{i+1}=-\frac{\Delta_y p_i}{4(i+1)(i+1+\kappa)}
 \quad\text{for }0\le i<\lfloor k/2\rfloor.
\]
Here $p_0$ is an arbitrary homogeneous polynomial of degree $k$.
In dimension three it is a multiple of $y^k$, so each angular
factor contributes exactly one mode at that degree.
Each harmonic term has zero trace on $\mathcal D$ and zero upper
normal derivative on $\{z=0,s>0\}$. Its gradient is locally square
integrable, since it is $O(\rho^{\kappa-1})$ near the edge on
bounded sets. The weak equation up to the edge follows by first
testing away from it and then using a cutoff linear in $\log\rho$
between $\delta^2$ and $\delta$. Its Dirichlet integral
on bounded sets is $O(1/|\log\delta|)$. This argument first applies
to bounded energy tests and then to general tests by truncation.

The spherical restrictions are mixed eigenfunctions with eigenvalues
$b(b+m-2)$ by the polar formula for the Laplacian. They span a dense
subspace of the even spherical $L^2$ space. Indeed the functions
$\cos((j+1/2)\theta)$ form a complete orthogonal family on
$(0,\pi)$ by the one-dimensional mixed Fourier expansion. For each
$j$, the functions $(1-|y|^2)^{\kappa/2}$ times polynomials in $y$
are dense in $L^2(B_1^{m-2})$ by polynomial density and positivity of
the weight almost everywhere. The preceding decomposition therefore
proves completeness. Distinct eigenvalues are orthogonal by the
weak mixed identity. Choose an orthonormal basis in each degree.

For a spherical basis function $\phi$ of degree $b$, let
$u(r)$ be the coefficient of $\phi$ in $M(r\,\cdot)$ on the unit
sphere. Testing the equation for $M$ with $\phi$ times a radial
cutoff supported in $0<r<1$ gives
\[
 u''+\frac{m-1}{r}u'-\frac{b(b+m-2)}{r^2}u=0
\]
on $(0,1)$. The solution proportional to $r^{2-m-b}$
is excluded by local square integrability, since its squared radial
integral at zero contains $\int_0^\epsilon r^{3-m-2b}\,dr$,
which diverges even when $m=3$ and $b=1/2$.
Hence the coefficient is a multiple of $r^b$ on every interior
sphere, using continuity of the $L^2$ traces in $r$ on compact
subintervals of $(0,1)$.
Parseval's identity followed by radial integration proves the stated
expansion and contraction.
\end{proof}

\begin{lemma}\label{lem:slit-approx}
Let $V$ be an even solution of \eqref{eq:signorini} in $B_2^7$
with thin plane $L=\{z=0\}$. Fix a unit vector $e\in L$, put
$s=X\cdot e$ and $q=Q_{7/2,e}$, and let $a>0$. Suppose
$\|V-aq\|_{L^\infty(B_2)}\le d$, where $d>0$ is sufficiently small
depending on $a$. Then there is an even function $M\in H^1(B_1^7)$
with zero trace on $\mathcal D\cap B_1^7$, where
$\mathcal D=\{z=0,\ s\le0\}$, satisfying \eqref{eq:mixed-weak}
in $B_1^7$ with $K(q)$ replaced by $\mathcal D$, such that
\[
 \|V-aq-M\|_{L^2(B_1)}\le C_{341}(a)d^{1+1/14}.
\]
\end{lemma}
\begin{proof}
Put $Z=V-aq$. On the thin plane the trace of $V$ is positive if
$s>\delta$, where $\delta=C_{342}(a)d^{2/7}$.
It vanishes on $B_1\cap\{z=0,s<-\delta\}$ if $C_{342}(a)$ is
large enough. For the vanishing, we adapt the quadratic barrier
in the proof of \cite[Lemma~3.1]{SYhalf} to $Q_{7/2,e}$ in seven
dimensions. Fix $Y=(y_0,-b,0)$ with $b>\delta$ and $|Y|<1$. Since
$\partial_z q(y,-b,0+)=-\lambda b^{5/2}$, homogeneity and
one-sided smoothness give a fixed $0<c<1/4$ such that
$q\le-c_1b^{5/2}|z|$ in $B_{cb}(Y)$. On this ball use the
harmonic polynomial
\[
 \phi(X)=c_2 b^{3/2}
       \left(|y-y_0|^2+(s+b)^2-6z^2\right)
\]
with $c_2>0$ small depending on $a$. On its boundary
$\phi-aq\ge c_3 b^{7/2}$, because the negative term
$7c_2 b^{3/2}z^2$ there is dominated by $a c_1 b^{5/2}|z|$.
Taking $C_{342}(a)$ sufficiently large gives $V\le\phi$ on
this sphere. The trace of $\phi$ is nonnegative on the thin plane.
Thus $(V-\phi)_+$ is an admissible test for lowering $V$, which
gives $V\le\phi$ in the ball. In particular $V(Y)=0$.

Choose a smooth cutoff $\chi(\rho)$ which vanishes for
$\rho\le\delta$ and is one for $\rho\ge2\delta$, with
$0\le\chi\le1$. Let $M$ minimize the Dirichlet integral with
boundary values $\chi Z$ on $\partial B_1$, zero trace on
$\mathcal D$ and even symmetry. The function $\chi Z$ itself is
admissible. By truncation $|M|\le d$. On $\{\rho>2\delta\}$ the
difference $Z-M$ is harmonic above the thin plane. It has
zero trace on the slit $\mathcal D$, zero normal derivative on
$\{z=0,\ s>0\}$ and zero trace on $\partial B_1$, all restricted
to $\rho>2\delta$.
For $z\ge0$ use the positive harmonic function
\[
 B(X)=C_{343}d(\delta/\rho)^{1/4}\cos(\theta/4)
 \quad\text{for }\rho>2\delta.
\]
The normal derivative of $B$ vanishes on the opening $z=0,s>0$,
and $B$ is positive on the slit. Since $|Z-M|\le2d$, we can choose
$C_{343}$ so that $B\ge |Z-M|$ at $\rho=2\delta$. Comparison
on the upper half-ball with this tube removed gives $|Z-M|\le B$.
In the normal polar coordinates the integral of $B^2$ is
bounded by a constant times
$d^2\delta^{1/2}\int_{2\delta}^1\rho^{1/2}\,d\rho$.
Using $|Z-M|\le2d$ on the remaining tube of volume at most
$C_{344}\delta^2$ gives
$\|Z-M\|_{L^2(B_1)}\le C_{345}d\delta^{1/4}$.
This proves the lemma.
\end{proof}

\begin{proposition}\label{prop:slit-sharp}
At every pair in $\mathcal P$ there exists $a>0$ such that
\begin{equation}\label{eq:slit-sharp}
 \sup_{B_r}|w^{\rm ev}-a q|
 \le C_{346} r^{9/2}\ell(r)
 \quad\text{for all sufficiently small }r>0 .
\end{equation}
\end{proposition}
\begin{proof}
By decreasing $\beta$ in \eqref{eq:slit-initial}, assume
$0<\beta<1$. For $r/2\le t\le r$, compare the approximations
of $w^{\rm ev}(rX)$ at radii $r$ and $t$ by evaluating the
second at $rX/t$ for $X\in B_{1/2}$. Homogeneity of $q$ gives
\[
 \left|\frac{b(r)}{r^\lambda}-\frac{b(t)}{t^\lambda}\right|
 \le C_{347}r^\beta\quad\text{for }r/2\le t\le r.
\]
Summing over dyadic radii and using the same inequality between them
proves $b(r)/r^\lambda=a+O(r^\beta)$ for some $a\ge0$.
If $a=0$, then $h(r)=O(r^{\lambda+\beta})$, contradicting
\eqref{eq:slit-basic} with $\gamma=\beta/2$. Thus $a>0$.

Set $F=w^{\rm ev}-a q$ and
$B(r)=\|F(r\,\cdot)\|_{L^2(B_1)}$.
We have $B(r)\le C_{348}r^{\lambda+\beta}$. For the replacement in
Lemma~\ref{lem:slit-replacement}, the square $(V_r-aq)^2$ is
subharmonic. Indeed, $V_r$ and $aq$ solve \eqref{eq:signorini}
in $B_{4r}$ with the same thin plane $L$.
Their negative Laplacians are nonnegative measures on $L$ supported
where their respective traces vanish. Thus
$(V_r-aq)\Delta(V_r-aq)\ge0$, which gives the assertion by the
weak product rule. Equivalently, this follows by testing the two
variational inequalities with variations towards each other.
The submean inequality and \eqref{eq:slit-replacement} give
\begin{equation}\label{eq:slit-sup}
 \sup_{B_{2r}} |V_r-aq|+\sup_{B_{2r}} |F|
 \le C_{349}\bigl(B(4r)+r^{\lambda+1}\bigr).
\end{equation}

Suppose $B(r)=O(r^{\lambda+\beta})$ as $r\downarrow0$ for
some $0<\beta<1$, and put $\beta'=\min\{1,15\beta/14\}$.
Apply Lemma~\ref{lem:slit-approx} to $r^{-\lambda}V_r(r\,\cdot)$
with $d=C_{350}r^\beta$ using \eqref{eq:slit-sup}. After restoring
the original normalization, we obtain solutions $M_r$ of the mixed
problem in $B_1$ with
\begin{equation}\label{eq:slit-linear}
 \|F(r\,\cdot)-M_r\|_{L^2(B_1)}
       \le C_{351}r^{\lambda+\beta'}.
\end{equation}
Thus $\|M_r\|_{L^2(B_1)}\le C_{352}r^{\lambda+\beta}$ and
\[
 \|M_{r/2}-M_r(\,\cdot/2)\|_{L^2(B_1)}
       \le C_{353}r^{\lambda+\beta'} .
\]
Let $M_{r,b}$ be the degree-$b$ projection of $M_r$ in
Lemma~\ref{lem:slit-modes}. For $b\le\lambda$, the norm bound on
$M_r$ gives $r^{-b}M_{r,b}\to0$ in $L^2(B_1)$ as $r\downarrow0$.
Projecting the estimate for $M_{r/2}-M_r(\,\cdot/2)$ gives
\[
 \|(r/2)^{-b}M_{r/2,b}-r^{-b}M_{r,b}\|_{L^2(B_1)}
       \le C_{354} r^{\lambda+\beta'-b}.
\]
Summing towards zero shows
$\|M_{r,b}\|_{L^2(B_1)}\le C_{355}r^{\lambda+\beta'}$.
For the sum of the higher degrees, the contraction in
Lemma~\ref{lem:slit-modes} gives
\[
 \|M_{r/2,>}\|_{L^2(B_1)}
 \le 2^{-9/2}\|M_{r,>}\|_{L^2(B_1)}
       +C_{353}r^{\lambda+\beta'} .
\]
Iterating from a fixed compact interval of small outer radii yields
a bound by $C_{356}r^{\lambda+\beta'}$ if $\beta'<1$, and by
$C_{357}r^{9/2}\ell(r)$ if $\beta'=1$. This follows by summing
a geometric progression in the first case and counting the dyadic
radii in the second. By \eqref{eq:slit-linear} the same bounds hold
for $B(r)$. Finitely many repetitions give the second bound.
Applying \eqref{eq:slit-sup} proves \eqref{eq:slit-sharp}.
\end{proof}

\subsection{The parameter estimate}

\begin{lemma}\label{lem:slit-barrier}
Fix $p=(x,t_0)\in\mathcal P$ and a unit normal $n$ to $L_p$.
For $0<\chi<1$ there are $c_\chi,r_0>0$, independent of
$t\in(t_0,1)$, such that
\begin{equation}\label{eq:slit-cap}
 u^t(x+X)-u^{t_0}(x+X)\ge c_\chi (t-t_0)r^{1/2}
 \quad\text{for } |X|=r<r_0,\ |z|\ge\chi r,\ t>t_0 .
\end{equation}
\end{lemma}
\begin{proof}
We use the slit comparison in \cite[Proposition 4.3]{Kim26}.
We give a direct barrier in dimension seven. For $X\in K$ with
$r=|X|$ small, the contact estimates following \eqref{eq:slit-basic}
give $|z|\le C_{358}r^2$ and $|w(X)|\le C_{359}r^5$.
By \eqref{eq:slit-basic}, reflection across $L$ changes $w(X)$
by at most $C_{360}r^{9/2}$. Since $|\nabla q|\le C_{361}r^{5/2}$
in either half of $B_{2r}$ and $q(s,0)=s_+^{7/2}$,
\eqref{eq:slit-sharp} yields
\[
 s_+^{7/2}\le C_{362}r^{9/2}\ell(r)
 \quad\text{on }K.
\]
Consequently $H=Q_{1/2}$ satisfies $H\le C_{363}r^\alpha$ on $K$
for $\alpha=3/5$, since $H^2=(\rho+s)/2\le s_++|z|/2$.

For positive constants $B,C,D$ consider the function
\[
 \Psi=H-B r^\alpha+C r^{\alpha-1/2}H+D r^{\alpha-1}H^2
 \quad\text{for } r>0,
\]
extended by zero at the origin. Fix $B>C_{363}$. Off the slit,
$H$ is harmonic, $|\nabla H|^2=1/(4\rho)$ and $H\le r^{1/2}$.
The product rule and homogeneity give
\[
 \begin{aligned}
 r^{2-\alpha}\Delta\Psi
 &=-B\alpha(\alpha+5)
   +C(\alpha-1/2)(\alpha+11/2)\frac{H}{\sqrt r}\\
 &\quad+D\left(\frac{r}{2\rho}
         +(\alpha-1)(\alpha+6)\frac{H^2}{r}\right).
 \end{aligned}
\]
First take $D>2B\alpha(\alpha+5)$, and then choose $C$ so that
$C(\alpha-1/2)(\alpha+11/2)>D(1-\alpha)(\alpha+6)$.
Since $H^2/r\le H/\sqrt r$, these choices give $\Delta\Psi\ge0$.
On $K$ the terms $C r^{\alpha-1/2}H$ and
$D r^{\alpha-1}H^2$ are $o(r^\alpha)$ since $\alpha>1/2$.
Since $B>C_{363}$, we have $\Psi<0$ on $K\setminus\{0\}$ for small
$r$, and on the slit $\Psi=-B r^\alpha$. Thus $\{\Psi>0\}$ near zero is in $\{U>0\}$.
On a sufficiently small fixed outer sphere the closed set
$\{\Psi\ge0\}$ is a compact subset of $\{U>0\}$.
On this compact set the boundary increment hypothesis and
Harnack's inequality give a positive lower bound for
$(u^t-u^{t_0})(x+X)/(t-t_0)$ independent of $t>t_0$, as in
\cite[Lemma 9.2]{FRS20}. The quotient is nonnegative and is
harmonic in $\{\Psi>0\}$ inside the sphere. Since $\Psi$ is
subharmonic there, comparison bounds the quotient from below
by a fixed positive multiple of $\Psi$. Finally $H\ge c'_\chi\sqrt r$
on $|z|\ge\chi r$, so reducing $r_0$ gives \eqref{eq:slit-cap}.
\end{proof}

We use one elementary consequence of the signs of the slit profiles.
In the next lemma the normal $n$ is fixed. We write $Q_\lambda(s+b,z)$
for the profile with the first variable shifted by $b$.

\begin{lemma}\label{lem:slit-signed}
Fix $0<a_0<a_1$. There are $b_0,c>0$ such that for any unit
$e,e'\in L$, $a,a'\in[a_0,a_1]$ and $|b|\le b_0$, the function
\[
 G(X)=a'Q_{\lambda,e'}(X)-aQ_\lambda(e\cdot X+b,z)
\]
satisfies
\[
 \sup_{B_1}G_-\ge c\bigl(|a'-a|+|e'-e|+|b|\bigr).
\]
\end{lemma}
\begin{proof}
Otherwise we can choose sequences with $b\to0$ and
$|a'-a|+|e'-e|+|b|>0$ for which
$\sup_{B_1}G_-/(|a'-a|+|e'-e|+|b|)\to0$. Passing to
a subsequence, all parameters converge. In the limit $G\ge0$ on
$B_1$. Restriction to $L$ gives inclusion of the open positive
half-space for $e$ in that for $e'$, hence equality of the limiting
directions. Since $Q_\lambda$ changes sign, the limiting amplitudes
also agree. Denote the common limits by $e$ and $a$.
Write $a_i,a_i',e_i,e_i',b_i$ for the parameters of the
sequence and set $d_i=|a_i'-a_i|+|e_i'-e_i|+|b_i|$. Then
$d_i\to0$. Along a further subsequence let $A_0,V,B_0$ be
the limits of $(a_i'-a_i)/d_i$, $(e_i'-e_i)/d_i$ and $b_i/d_i$,
respectively. Dividing $G$ by $d_i$ and passing to the limit gives the nonnegative function
\[
 A_0 Q_{\lambda,e}(X)+a\lambda(V\cdot X-B_0)Q_{\lambda-1,e}(X)
 \quad\text{in }B_1,
\]
where $V\in L\cap e^\perp$ and $|A_0|+|V|+|B_0|=1$.
Indeed $\partial_sQ_\lambda=\lambda Q_{\lambda-1}$ continuously
on the closed upper half-plane and we use even reflection.
The term homogeneous of degree $5/2$ changes sign unless $B_0=0$,
as seen by shrinking towards zero. With $B_0=0$, restriction to
$X\in\operatorname{span}\{e,n\}$ and the change of sign of
$Q_\lambda$ give $A_0=0$. Varying the sign of the component along
$V$ while keeping $s>0$ and $z=0$ fixed then gives $V=0$.
This contradicts the normalization.
\end{proof}

\begin{proposition}\label{prop:slit-time}
The spatial projection of $\mathcal P$ is contained in countably
many five-dimensional Lipschitz graphs. The set $\mathcal P$
has a countable cover by pieces, on each of which there are
$C_{364},r_0>0$ such that
\[
 |t-t_0|\le C_{364} r^4\ell(r)
 \quad\text{for }(x,t_0),(x',t)\text{ in the piece},
 \quad 0<r=|x'-x|<r_0.
\]
For almost every $t$, the set $\{x:(x,t)\in\mathcal P\}$ has
zero $\HH^1$ measure.
\end{proposition}
\begin{proof}
Localize the pairs by uniform upper bounds for the polynomials'
coefficients and constants in \eqref{eq:slit-basic},
\eqref{eq:slit-sharp}, by positive lower bounds for the radii and
the cap constant in \eqref{eq:slit-cap} with $\chi=1/4$, and
by $a\in[a_0,a_1]\subset (0,\infty)$. These restrictions require
only countably many choices. Let $(x,t_0)$ be the earlier pair, use
primes for the data of $(x',t)$, and put $d=x'-x$, $r=|d|>0$.
Choose $R=Dr$ with $D>2$ fixed large enough that $1/D<b_0$ in
Lemma~\ref{lem:slit-signed}. Use the same ambient coordinates for
the two polynomials and define
\[
 J(X)=P'(X)-P(d+X)\quad\text{for }X\in\R^7 .
\]
Monotonicity gives $J\ge-C_{365}R^\lambda$ on $B_{4R}$.
Also $J(0)=-P(d)\le C_{366}R^5$ by \eqref{eq:slit-A}.
Harnack's inequality for the nonnegative harmonic function
$J+C_{365}R^\lambda$ in $B_{4R}$ gives
$\|J\|_{L^\infty(B_{2R})}\le C_{367}R^\lambda$.
Comparing quadratic coefficients on this scale yields
$\|n'\otimes n'-n\otimes n\|\le C_{368}R$, since translating
the cubic and quartic terms changes the quadratic coefficients by
$O(R)$. Choose the sign of $n'$ such that $|n'-n|\le C_{369}R$,
also changing the sign of $A'$ if necessary. Moreover, $d\in K$
by monotonicity, so $|d\cdot n|\le C_{370}R^2$.

On the cap $X\in B_R$, $X\cdot n\ge R/2$, the sum
$A'(X)+A(d+X)$ is bounded below by $R/2$ for small $R$.
By factoring the difference of squares in \eqref{eq:slit-A},
we obtain $|A'(X)-A(d+X)|\le C_{371}R^{\lambda-1}$ on this cap,
hence on $B_R$ by finite-dimensional norm equivalence for the
rescaled polynomials. On $L\cap B_R$ the sum is $O(R^2)$.
Consequently $|J|\le C_{372}R^{\lambda+1}$ on $L\cap B_R$.
The even part of a harmonic polynomial is uniquely determined by
its trace on $L$, by harmonicity and its zero normal derivative
there. Norm equivalence gives
\begin{equation}\label{eq:slit-even-J}
 \|J^{\rm ev}\|_{L^\infty(B_R)}\le C_{373}R^{\lambda+1}.
\end{equation}

Choose an orthogonal map $O$ with $On=n'$ and
$\|O-I\|\le C_{374}R$, and put $e''=O^{-1}e'\in L$.
Let $f(X)=u^t(x'+X)-u^{t_0}(x'+X)\ge0$.
In its even part with respect to $L$, replacing $w'(X)$ by $w'(OX)$
and replacing $d$ in $w(d+X)$ by $\Pi_Ld$ cost at most
$C_{375}R^{\lambda+1}$, since both $|OX-X|$ for $X\in B_R$
and $|d-\Pi_Ld|$ are $O(R^2)$ and the gradient estimate in
\eqref{eq:slit-basic} is $O(R^{\lambda-1})$ on this scale. With $b=e\cdot d/R$, equations
\eqref{eq:slit-sharp} and \eqref{eq:slit-even-J} therefore give
\[
 R^{-\lambda} f^{\rm ev}(RX)
 =a'Q_{\lambda,e''}(X)-a Q_\lambda(e\cdot X+b,z)
          +O(R\ell(R))\quad\text{for }X\in B_1.
\]
By nonnegativity and Lemma~\ref{lem:slit-signed},
\[
 |b|+|e''-e|+|a'-a|\le C_{376}R\ell(R).
\]
The profiles depend locally Lipschitz continuously on these
parameters on bounded sets. Since $0\le f\le2 f^{\rm ev}$,
we obtain
\[
 |e\cdot d|\le C_{377}r^2\ell(r),\qquad
 \sup_{B_R}f\le C_{378}R^{9/2}\ell(R).
\]
The ball $B_R(x')$ contains the transverse caps at radius $R/2$
about $x$. Estimate \eqref{eq:slit-cap} on these caps proves
the asserted parameter estimate.

The normal and opening displacement estimates show that $d$ has
distance at most $C_{379}r^2\ell(r)$ from
$L\cap e^\perp$ at the earlier pair. Subdivide each piece according
to a finite cover of the Grassmannian by balls of radius $1/8$
in the norm of the orthogonal projections. Restrict further to
cubes of sufficiently small diameter. Then for all displacements
on a piece, the projection onto one fixed five-plane has length
at least $|d|/2$. The inverse of this projection is Lipschitz on its
image, and extension of its normal coordinates gives a Lipschitz
graph. A spatial point belongs to at most one parameter by
\cite[Lemma 6.2(c)]{FRS20} and the strict boundary increase.
The parameter function pulled back to these graphs satisfies the
same modulus up to a constant. Apply Theorem~\ref{lem:slice} with $d=5$, $k=4$, and then use the Lipschitz parametrizations to obtain the assertion about the slices.
\end{proof}
\subsection{Reduction to the plane}

Return to the countable pieces of Corollary~\ref{cor:transfer}
for $l=3$. On each piece we use $\widehat T_p$ and the exponent $\omega>4$
of Section~\ref{sec:two-dimensional-reduction}, with
$w_p=U_p-P_{3,p}$ and $H_p=h_{w_p}$. Fix $p$ on one such piece
with $\dim \widehat T_p=5$. Each $q\in\mathcal C_p$ is invariant along $\widehat T_p$
and restricts to a homogeneous solution of \eqref{eq:signorini}
in $\widehat T_p^\perp$ with thin line $L_p\cap \widehat T_p^\perp$. The planar
classification in \cite[Lemma A.2]{FRS20} gives $\lambda_3(p)=7/2$. Choose a unit vector $e\in L_p\cap \widehat T_p^\perp$
and write $X=(y,s,z)\in \widehat T_p\times\R^2$, where $s=e\cdot X$
and $z$ is the normal coordinate to $L_p$.
Let $D_a=\{(s,z):s^2+z^2<a^2\}$ for $a>0$.

\begin{lemma}\label{lem:two-dimensional-reduction}
Let $p\in\mathcal B_3$ lie on a piece of Corollary~\ref{cor:transfer}
with $\dim \widehat T_p=5$, and let $e$ be a unit vector in $L_p\cap \widehat T_p^\perp$.
After possibly reversing $e$, there is a constant $b>0$ such that
\[
 \sup_{B_r}\left|w_p^{\rm ev}
       -b\operatorname{Re}(s+{\rm i}|z|)^{7/2}\right|
       \le C_{956}r^{15/4}
 \quad\text{for all sufficiently small }r>0,
\]
where the argument of $s+{\rm i}|z|$ is taken in $[0,\pi]$.
\end{lemma}
\begin{proof}
We adapt the averaging, planar comparison and reflection argument
of Hu \cite[proof of Lemma~10.4]{Hu26} to five tangential
directions. Let $V=V_{p,4r}$ be the even solution of
\eqref{eq:signorini} in $B_{16r}^7$ with thin plane $L_p$
from \eqref{eq:mixed-replacement}. The square of
each tangential difference quotient of $V$ is subharmonic by
complementarity. The submean inequality
followed by passage to the derivative therefore gives
\[
 \sup_{B_{3r}}|\nabla_y V|\le C_{957}r^3
\]
since $[\partial_v V]_{4r}=O(r^{\omega-1})$ for each vector
$v$ of a fixed orthonormal basis of $\widehat T_p$ and $\omega>4$.
Take a nonnegative smooth function $\eta$ of integral one and
compact support in $B_1^5$, set $\eta_r(y)=r^{-5}\eta(y/r)$ and put
\[
 F_r(s,z)=\int_{\R^5}\eta_r(y)V(y,s,z)\,dy
 \quad\text{for }(s,z)\in D_{2r}.
\]
Thus $|F_r(s,z)-V(y,s,z)|\le C_{958}r^4$ for $|y|\le r$.
The function $F_r$ is even in $z$ and nonnegative on $z=0$.
Let $\mu_r$ be the pushforward of $\eta_r(-\Delta V)$ restricted
to $B_r^5\times D_{2r}$ under $(y,s,z)\mapsto(s,z)$. Then in
$D_{2r}$, in the sense of distributions, we have
\[
 \Delta_{s,z}F_r=-\mu_r+f_r,\qquad
 f_r(s,z)=-\int_{\R^5}\Delta_y\eta_r(y)V(y,s,z)\,dy .
\]
Since $\int_{\R^5}\Delta_y\eta_r=0$, we may replace $V(y,s,z)$
by $V(y,s,z)-F_r(s,z)$ in the integral for $f_r$. The oscillation
bound and $\|\Delta_y\eta_r\|_{L^1(\R^5)}=O(r^{-2})$ give
$|f_r|\le C_{959}r^2$. Since $-\Delta V$ is supported on
$\{z=0,\ V=0\}$, the same oscillation bound places the support
of $\mu_r$ in $\{z=0,\ F_r\le C_{958}r^4\}$.

Let $W_r$ solve \eqref{eq:signorini} in $D_{2r}$ with thin
line $\{z=0\}$ and boundary values $F_r$ on $\partial D_{2r}$.
By uniqueness and the symmetry of $F_r$, $W_r$ is even in $z$. For a sufficiently
large $C_{960}$ put
$\Psi=C_{960}r^2(5r^2-s^2-z^2)$. Then $F_r+\Psi$ is superharmonic
with nonnegative thin trace, so the variational inequality gives
$W_r\le F_r+\Psi$. On $\operatorname{supp}\mu_r$ we have
$F_r\le C_{958}r^4\le\Psi$ and $W_r\ge0$. Hence on
$\{F_r-\Psi>W_r\}$ the measure $\mu_r$ vanishes and
$\Delta(F_r-\Psi)=f_r+4C_{960}r^2\ge0$. Comparison gives
$F_r-\Psi\le W_r$. Consequently
\begin{equation}\label{eq:two-disk}
 |W_r(s,z)-w_p^{\rm ev}(y,s,z)|\le C_{961}r^4
 \quad\text{for } |y|\le r,\ (s,z)\in D_{2r},
\end{equation}
by \eqref{eq:mixed-replacement}. In particular
$|W_r(0)|\le C_{961}r^4$ and $\sup_{D_{2r}}|W_r|\le C_{962}r^{7/2}$
by \eqref{eq:odd-growth}.

We square the complex derivative as in Lewy
\cite[proof of Theorem~3.1]{Lewy72}. Write $\zeta=s+{\rm i}z$.
On the upper half-disk
let $g_r=\partial_sW_r-{\rm i}\partial_zW_r$ and $G_r=g_r^2$.
By harmonicity, $G_r$ is holomorphic there. Its continuous boundary
values on the diameter are real, since at each point either the
thin trace vanishes and $\partial_sW_r=0$, or
$\partial_zW_r=0$ by complementarity. Here we use the one-sided
$C^1$ regularity in \cite{AC06}. Schwarz reflection extends $G_r$
holomorphically to $D_{2r}$. We claim that
\begin{equation}\label{eq:two-hol}
 \sup_{D_r}|G_r|\le C_{963} r^5,\qquad
 \sup_{D_{r/2}}|G_r-G_{r/2}|\le C_{964}r^{11/2}.
\end{equation}
In fact, \eqref{eq:mixed-cacc} for $W_r$ and zero bounds the
quadratic mean of $\nabla W_r$ on $D_{3r/2}$ by $C_{965}r^{5/2}$.
By \eqref{eq:two-disk} at $y=0$ the difference $W_r-W_{r/2}$
is bounded by $C_{966}r^4$ on $D_r$. The same energy inequality
bounds the quadratic mean of its gradient on $D_{3r/4}$ by
$C_{967}r^3$. Factoring the difference of squares and applying
Cauchy--Schwarz gives the corresponding $L^1$ mean bound
$C_{968}r^{11/2}$ for $G_r-G_{r/2}$. The submean inequality for
the modulus of a holomorphic function proves \eqref{eq:two-hol}.

Take $r$ in a fixed dyadic sequence. By Cauchy's estimates, the
Taylor coefficients through degree five of $G_r$ converge, and
the error for the coefficient of degree $k$ is at most
$C_{969}r^{11/2-k}$ for $0\le k\le5$, by summing
\eqref{eq:two-hol}. All limiting coefficients below degree five
vanish by the first bound there. Let $c$ be the real limiting
coefficient of degree five. On $D_{r/4}$ the Taylor remainder after
degree five of $G_a-G_{a/2}$ for a dyadic $a\ge r$ is bounded by
$C_{970}r^6a^{-1/2}$, by the second bound in \eqref{eq:two-hol}.
The Taylor remainder at a fixed outer radius is $O(r^6)$
on $D_{r/4}$. Summing the dyadic remainders down to $r$ and
using the coefficient errors through degree five gives
\[
 \sup_{D_{r/4}}|G_r-c\zeta^5|\le C_{971}r^{11/2}.
\]
If $c=0$, this bound on the square gives
$\sup_{D_{r/4}}|\nabla W_r|\le C_{972}r^{11/4}$ in either half-disk.
By integration from zero and \eqref{eq:two-disk},
$\sup_{B_{r/4}}|w_p^{\rm ev}|\le C_{973}r^{15/4}$.
By \eqref{eq:slit-basic}, $H_p(r)\ge c_{16}r^{7/2+1/8}$ at
this fixed pair. Hence $w_p^{\rm ev}(r\,\cdot)/H_p(r)$ would
converge uniformly to zero on $B_{1/4}$ along the dyadic radii,
contradicting the nonzero even homogeneous subsequential limit
in \eqref{eq:mixed-compact}.

Reversing $e$ replaces $G_r(\zeta)$ by $G_r(-\zeta)$ under
Schwarz reflection, so we may take $c>0$. On the upper half-annulus
$C_{974}r^{11/10}\le|\zeta|\le r/4$, choose $C_{974}$ large enough
that $|G_r/(c\zeta^5)-1|\le1/2$. By connectedness a single sign
$\epsilon_r\in\{-1,1\}$ satisfies
\[
 |g_r-\epsilon_r\sqrt c\,\zeta^{5/2}|\le C_{975}r^{11/4}.
\]
Indeed the ratio $g_r/(\sqrt c\,\zeta^{5/2})$ stays in one of
the two components where its square is within $1/2$ of one.
Factoring the difference of squares then gives the estimate.
Inside the omitted half-disk each term is bounded by
$C_{976}r^{11/4}$. Integration from zero, the bound on $W_r(0)$
and even reflection now give
\[
 \left|W_r(s,z)-\epsilon_r\frac{2\sqrt c}{7}
                 \operatorname{Re}(s+{\rm i}|z|)^{7/2}\right|
 \le C_{977}r^{15/4}\quad\text{for }(s,z)\in D_{r/4}.
\]
Since $W_r(r/8,0)\ge0$, the sign is positive for all small dyadic
$r$. Combining this estimate with \eqref{eq:two-disk} and enlarging
an arbitrary small radius to a comparable dyadic one proves the lemma.
\end{proof}

By Lemma~\ref{lem:two-dimensional-reduction}, $p$ satisfies
\eqref{eq:slit-initial} with
$b(r)=br^{7/2}$ and $\beta=1/4$. Indeed the norm of the even part
on the sphere gives $h(r)\ge c_{17}r^{7/2}$ at small radii and
\eqref{eq:slit-basic} gives the reverse inequality. Thus
Proposition~\ref{prop:slit-time} applies at all such pairs.

\subsection{Three-variable limits of frequency \texorpdfstring{$7/2$}{7/2}}

A four-dimensional space $\widehat T_p$ leaves three variables in the
limiting problem. An explicit family in three variables has enough
parameters to account for every mixed eigenfunction of degree $7/2$.
This permits a rate of convergence to be deduced from a single
convergent sequence.

Fix $p\in\mathcal B_3$ with $\dim \widehat T_p=4$ and $\lambda_3(p)=7/2$.
Use coordinates $X=(Y,s,\xi,z)\in \widehat T_p\times\R^3$ with $z$ normal to
$L_p$. Put $\rho=(s^2+z^2)^{1/2}$ and use
$Q_\kappa=\operatorname{Re}(s+{\rm i}|z|)^\kappa$ with the argument
in $[0,\pi]$, extended by zero at $\rho=0$. To describe the
half-space solutions of Savin and Yu \cite[(1.7)--(1.8)]{SYhalf}
we put, for $a,b,c\in\R$,
\begin{equation}\label{eq:profile3}
 q_{a,b,c}=aQ_{7/2}+b\xi Q_{5/2}
             +c(\xi^2-\rho^2/5)Q_{3/2}.
\end{equation}
Consider the following two quadratic forms in $(s,\xi)$
\begin{equation}\label{eq:profile3-forms}
 (a-c/5)s^2+bs\xi+c\xi^2,\qquad
 (7a/2-3c/10)s^2-(5b/2)s\xi+(3c/2)\xi^2.
\end{equation}
Assume the first is positive definite and the second positive
semidefinite. The triple $(1,0,1)$ satisfies these conditions.
Since $\Delta(\rho^2Q_{3/2})=10Q_{3/2}$ off the slit,
\eqref{eq:profile3} is harmonic there. On $z=0$ its trace for
$s>0$ is $s^{3/2}$ times the first form. At $(-s,\xi,0)$
with $s>0$, its negative upper normal derivative is $s^{1/2}$
times the second form evaluated at $(s,\xi)$. Indeed
$\partial_z Q_\kappa(-s,0+)=\kappa s^{\kappa-1}\sin(\kappa\pi)$.
The one-sided gradients are $O(\rho^{1/2})$ near the edge on
bounded sets. Thus there is no measure on the edge in $-\Delta q_{a,b,c}$,
as follows by integration by parts outside $\{\rho<\epsilon\}$ and
passage to the limit. The density on the slit with respect to
thin-plane measure is $-2\partial_z q_{a,b,c}(\cdot,0+)$.
These formulas hold for all coefficients, also when the density
changes sign. Under the stated sign conditions, $q_{a,b,c}$ solves
\eqref{eq:signorini} in $\R^3$ with thin plane $\{z=0\}$
and contact set $\{z=0,\ s\le0\}$.

Let $\mathcal D_*$ consist of the pairs $p\in\mathcal B_3$ with
$\dim \widehat T_p=4$ and $\lambda_3(p)=7/2$ for which some
$q_0\in\mathcal C_p$ has the form \eqref{eq:profile3} in some
orthonormal coordinates of the above form, with the first form in
\eqref{eq:profile3-forms} positive definite and the second positive
semidefinite.

\begin{remark}
For $(a,b,c)=(134/105,2,1)$ the forms in
\eqref{eq:profile3-forms} are $(\xi+s)^2+8s^2/105$ and
$(3/2)(\xi-5s/3)^2$. In particular the upper derivative can
vanish along a ray in the interior of the contact half-plane.
For $(a,b,c)=(1/5,0,1)$ the first form is $\xi^2$ and the second
is $(2/5)s^2+(3/2)\xi^2$. In this example the trace has an
additional zero ray in $s>0$. In both examples the two forms in \eqref{eq:profile3-forms}
are nonnegative. The trace and normal derivative formulas therefore
show that both functions solve \eqref{eq:signorini} in $\R^3$
with thin plane $\{z=0\}$.
\end{remark}

We regard \eqref{eq:profile3} as a function of seven variables
by extending it constantly along $\widehat T_p$.

\begin{lemma}\label{lem:transverse-power}
Fix $p\in\mathcal D_*$ and choose $q_0\in\mathcal C_p$ and
coordinates as in the definition of $\mathcal D_*$.
For some $\alpha>0$ and $a_*>0$ depending on $p$,
\[
 \sup_{B_r}|w_p^{\rm ev}-a_*q_0|
       \le C_{1201}r^{7/2+\alpha}
 \quad\text{for all sufficiently small }r>0 .
\]
\end{lemma}
\begin{proof}
Write $Z=(s,\xi,z)$, $\lambda=7/2$ and $F(Z)=w_p^{\rm ev}(0,Z)$.
We first show that at every sufficiently small $r$ there is an
even Signorini solution $W_r$ in $B_{2r}^3$ with
\begin{equation}\label{eq:profile3-disk}
 |W_r(Z)-w_p^{\rm ev}(Y,Z)|\le C_{1202}r^4
 \quad\text{for }|Y|\le r,\quad |Z|<2r.
\end{equation}
Take the even solution $V=V_{p,4r}$ of \eqref{eq:signorini} in
$B_{16r}^7$ with thin plane $L_p$ from \eqref{eq:mixed-replacement}.
The squares of its directional derivatives
along $\widehat T_p$ are subharmonic by the difference quotient inequality
used in \eqref{eq:mixed-cacc}. From the definition of $\widehat T_p$ and
$\omega>4$ we have $\sup_{B_{3r}}|\nabla_Y V|\le C_{1203}r^3$.
Choose a nonnegative smooth kernel $\eta$ of integral one supported
in $B_1^4$, put $\eta_r(Y)=r^{-4}\eta(Y/r)$ and set
$F_r(Z)=\int\eta_r(Y)V(Y,Z)\,dY$. Then
\[
 |V(Y,Z)-F_r(Z)|\le C_{1204}r^4,\qquad
 \Delta_Z F_r=-\mu_r+f_r
 \quad\text{for }|Y|\le r,\quad |Z|<2r ,
\]
where $\mu_r$ is the projection of $\eta_r(-\Delta V)$ and
$f_r=-\int(\Delta_Y\eta_r)V\,dY$. The oscillation bound gives
$|f_r|\le C_{1205}r^2$ by cancellation. It also places the support
of $\mu_r$ on $\{z=0,\ F_r\le C_{1204}r^4\}$. Let $W_r$ solve
\eqref{eq:signorini} in $B_{2r}^3$ with thin plane $\{z=0\}$
and boundary values $F_r$ on $\partial B_{2r}^3$. The evenness
of $F_r$ and uniqueness give the evenness of $W_r$. Put $\Psi=C_{1206}r^2(5r^2-|Z|^2)$.
For large $C_{1206}$, $F_r+\Psi$ is superharmonic with nonnegative
thin trace. On $\{F_r-\Psi>W_r\}$ the measure $\mu_r$ vanishes and
$F_r-\Psi$ is subharmonic. The two comparisons yield
$|W_r-F_r|\le\Psi$, which proves \eqref{eq:profile3-disk} by
\eqref{eq:mixed-replacement}.

In $L^2(B_1^3)$, with norm denoted by $\|\cdot\|$, let
$q_*=q_0/\|q_0\|$, restricting $q_0$ to its three variables.
Let $\mathcal M$ be the image of a small closed parameter ball
about $q_*$ in the family \eqref{eq:profile3}, allowing also a
rotation through an angle $\theta$ in $(s,\xi)$. We require only
the first form in \eqref{eq:profile3-forms} to be positive definite.
Each $Q\in\mathcal M$ solves the mixed problem
\eqref{eq:mixed-weak} on its rotated slit in $B_1^3$.
It solves \eqref{eq:signorini} there precisely when the second
form is positive semidefinite. This four-parameter map is continuously differentiable in $L^2$ by the
formula and the continuity of the tangential derivatives.
Its tangent space at each interior point is exactly the space
of mixed solutions of degree $\lambda$ on the corresponding slit.
Indeed the three coefficient derivatives are independent. The
rotation derivative, with generator $\xi\partial_s-s\partial_\xi$,
has the term $(3c/2)\xi^3Q_{1/2}$, with $c>0$. The remaining
terms have higher order in $\rho$ for bounded $\xi$. The rotation
derivative is a mixed solution since it is harmonic away from the
slit, has zero trace on the slit and zero upper derivative on the
opening, and its gradient is locally square integrable up to
the edge. The logarithmic cutoff in Lemma~\ref{lem:slit-modes}
gives the weak equation. In three dimensions the separation of
variables in the same proof gives dimension four at degree $\lambda$.
For explicit bases of this space see Savin and Yu
\cite[(2.15)--(2.16)]{SYhalf}. In fact there
is one mode for each angular power $1/2,3/2,5/2,7/2$, since for
a given power the coefficient of the highest power of the single
variable $\xi$ determines all others by harmonicity. Shrinking the
parameter ball makes the map injective with Lipschitz inverse on its
image, by projecting onto the tangent space at its centre and using
the inverse function theorem.

For nearby coefficients the measure $\mu_Q=-\Delta Q$ of a member
$Q\in\mathcal M$ can have either sign on its slit. We give the
compactness argument for comparison with these functions.
Following Garofalo and Petrosyan \cite{GP09}, we define the
Weiss functional at $\lambda=7/2$ for $U\in H^1_{\rm loc}(B_1^3)$
by the formula in \cite[(2.6)]{SYhalf},
\[
 {\mathcal W}(U,t)=t^{-8}\int_{B_t^3}|\nabla U|^2
              -\lambda t^{-9}\int_{\partial B_t^3}U^2
 \quad\text{for }0<t<1 .
\]
If $U$ solves \eqref{eq:signorini} in $B_1^3$ with thin plane
$\{z=0\}$, then $t\mapsto\mathcal W(U,t)$ is nondecreasing. Indeed,
minimality against the homogeneous extension of degree $\lambda$
of the boundary data gives
\[
 8\int_{B_t^3}|\nabla U|^2\le t\int_{\partial B_t^3}
        \bigl(|\nabla_{\rm tan}U|^2+\lambda^2 U^2/t^2\bigr)
 \quad\text{for almost every }0<t<1,
\]
where $\nabla_{\rm tan}$ is the spherical tangential gradient on
$\partial B_t^3$. The competitor has nonnegative thin trace by
continuity. Differentiating the locally absolutely continuous
expression for $\mathcal W$ gives
$\partial_t\mathcal W\ge t^{-8}\int_{\partial B_t^3}
(\partial_{\nu}U-\lambda U/t)^2$, with $\nu$ the outer unit normal.

Let $U$ solve \eqref{eq:signorini} in $B_1^3$ with thin plane
$\{z=0\}$. For $Q\in\mathcal M$ put $h=U-Q$. Fix
$0<b<b'<1$ and take a smooth radial nonincreasing cutoff
$\chi=\zeta^2$ equal to one on $B_b^3$ and zero off $B_{b'}^3$.
Assume $\mathcal W(U,t)\ge -e$ for $b\le t\le b'$, with $e\ge0$.
Then
\begin{equation}\label{eq:signed-cacc}
 \int_{B_b^3}|\nabla h|^2
 \le C_{1221}(b,b')\left(\int_{B_1^3}h^2+e\right).
\end{equation}
Indeed, the first form in \eqref{eq:profile3-forms} stays positive
definite throughout the parameter patch. Since $Q$ has nonnegative
thin trace, $U-\chi h$ is admissible. The variational inequality
and $Q\mu_Q=0$ give
\[
 \int\chi|\nabla h|^2+\int\chi U\,d\mu_Q
 \le -\int h\nabla h\cdot\nabla\chi .
\]
On the other hand, integration by parts and
$\partial_\nu Q=\lambda Q/t$ on $\partial B_t^3$ show that
\[
 t^8\mathcal W(U,t)= t^8\mathcal W(h,t)+2\int_{B_t^3}U\,d\mu_Q
 \quad\text{for almost every }0<t<1.
\]
Multiply by $-\chi'(t)$ and integrate. Dropping the nonpositive
boundary term from the right gives
$\int\chi|\nabla h|^2+2\int\chi U\,d\mu_Q\ge-e$.
Subtract this bound from twice the variational inequality and
use $\nabla\chi=2\zeta\nabla\zeta$. Young's inequality yields
\eqref{eq:signed-cacc}.

Suppose now that $U_i$ are even solutions of \eqref{eq:signorini}
in $B_1^3$ with thin plane $\{z=0\}$, converging locally uniformly
to a profile $Q\in\mathcal M$ that also solves \eqref{eq:signorini}, and
$Q_i\in\mathcal M$ converge to $Q$ in the parameters. If $d_i>0$,
$\|(U_i-Q_i)/d_i\|$ is bounded and for each $0<b<b'<1$ there
are $e_i=e_i(b,b')\ge0$ with $e_i=O_{b,b'}(d_i^2)$ and
$\mathcal W(U_i,t)\ge-e_i$ for $b\le t\le b'$, then a subsequence
of $(U_i-Q_i)/d_i$ converges strongly in local $L^2$ and weakly
in local $H^1$ to a mixed solution for the slit of $Q$.
Indeed, after division by $d_i^2$, \eqref{eq:signed-cacc}
bounds the normalized differences in $H^1(B_b^3)$ for each
$b<1$. Rellich compactness and a diagonal subsequence give the
stated strong and weak limits. On compact subsets
of the opening, $U_i$ and $Q_i$ eventually have zero upper
normal derivative. On compact subsets of the slit where the upper derivative
of $Q$ is strictly negative, the one-sided estimates of
\cite{AC06} give convergence of the upper normal derivatives.
Thus $U_i$ has zero trace there for large $i$ by complementarity,
and $Q_i$ has zero trace by its formula. The edge
and the possible ray on which the second quadratic form vanishes
have locally zero $H^1$ capacity in three dimensions. The cutoff
argument following \eqref{eq:mixed-weak} proves the assertion.

We now prove a local form of the isolation result of Savin and Yu
\cite[Theorem~1.1]{SYhalf}. Every even $\lambda$-homogeneous solution
of \eqref{eq:signorini} in $\R^3$ with thin plane $\{z=0\}$
that is sufficiently close to $q_*$ in $L^2(B_1^3)$ belongs to
$\mathcal M$. Otherwise take such solutions converging to $q_*$
and subtract their closest elements of $\mathcal M$, dividing by
the distances. The closest parameters tend to the centre, so the
normalized differences are orthogonal to the four tangent vectors.
The original solutions converge locally uniformly by homogeneity
and subharmonicity of the square of their difference from $q_*$.
Their energies $\mathcal W$ vanish by homogeneity and complementarity,
so the compactness argument following \eqref{eq:signed-cacc}
applies with zero error.
The limit of the differences is therefore a mixed solution, still
homogeneous of degree $\lambda$. Its norm is one by homogeneity and
strong convergence on $B_{1/2}^3$, while weak convergence on $B_1^3$
gives orthogonality to its entire eigenspace. This contradiction
proves the consequence.

Take $r_i=2^{-i}$ and put
\[
 f_i=r_i^{-\lambda}F(r_i\,\cdot),\qquad
 a_i=\|f_i\|,\qquad g_i=f_i/a_i,\qquad
 d_i=\operatorname{dist}(g_i,\mathcal M).
\]
By \eqref{eq:mixed-compact}, every sequence of normalized remainders
has a subsequence converging to a nonzero homogeneous limit invariant
along $\widehat T_p$. Restriction to $Y=0$ thus has norm bounded above and
away from zero after division by the spherical height. In view of
\eqref{eq:odd-growth} and \eqref{eq:odd-low-growth} it follows that
\[
 c_4r_i^{1/8}\le a_i\le C_{1207},\qquad
 a_{i+1}/a_i\to1,\qquad
 \|g_{i+1}-g_i\|\to0.
\]
For the two limits use $f_{i+1}=2^\lambda f_i(\cdot/2)$ and
homogeneity of each subsequential limit of $g_i$. Moreover $q_*$
is a subsequential limit of $g_i$. To see this, enlarge each radius
in the sequence defining $q_0$ to a comparable dyadic radius and
pass to a subsequence along which the dilation factors converge.
The scalar factor disappears on normalization.

To apply \eqref{eq:signed-cacc} to the replacements, put
$U_r=r^{-\lambda}W_r(r\,\cdot)$ in $B_2^3$. In view of
\eqref{eq:profile3-disk} and \eqref{eq:slit-basic}, $U_r$ is uniformly
bounded there and
\[
 \|U_{r/2}-2^\lambda U_r(\,\cdot/2)\|_{L^\infty(B_2^3)}
 \le C_{1222}r^{1/2}
 \quad\text{for all sufficiently small }r>0.
\]
By \eqref{eq:mixed-cacc} the difference has the same order in
$H^1(B_1^3)$. The individual $H^1$ norms are bounded by comparison
with zero. Hence monotonicity and scaling give
\[
 \mathcal W(U_r,t)\ge\mathcal W(U_r,t/2)
 \ge\mathcal W(U_{r/2},t)-C_{1223}(b)r^{1/2}
 \quad\text{for }b\le t<1 .
\]
Along a subsequence as $j\to\infty$, the rescaled solutions
$U_{2^{-j}r}$ converge locally uniformly in $B_2^3$ either
to zero or to a nonzero $\lambda$-homogeneous solution of
\eqref{eq:signorini} in $B_2^3$ with thin plane $\{z=0\}$. This follows by
\eqref{eq:mixed-compact}, invariance along $\widehat T_p$, the height
bound in \eqref{eq:slit-basic} and \eqref{eq:profile3-disk}.
Convergence is strong in $H^1(B_1^3)$ by \eqref{eq:mixed-cacc}.
Iterate the energy inequality down to $2^{-j}r$. The errors
sum to at most $C_{1223}(b)r^{1/2}\sum_{k\ge0}2^{-k/2}$.
Along the chosen subsequence the energy at each fixed $t$ tends
to zero by strong convergence, homogeneity and complementarity.
This gives
$\mathcal W(U_r,t)\ge-C_{1224}(b)r^{1/2}$ for $b\le t<1$.
Consequently
\[
 \mathcal W(U_{r_i}/a_i,t)\ge-C_{1225}(b)r_i^{1/4}
 \quad\text{for }b\le t<1 ,
\]
by the lower bound on $a_i$.

Choose $\epsilon>0$ so small that every even $\lambda$-homogeneous
Signorini solution at distance at most $3\epsilon$ from $q_*$
belongs to the interior of the parameter patch, and all closest
points to functions in this ball are interior. This is possible
since the image of the boundary of the parameter ball is compact
and does not contain $q_*$. On indices for which
$\|g_i-q_*\|\le 2\epsilon$ we have $d_i\to0$ by compactness and
the consequence proved above. Write $Q_i$ for any nearest element
on these indices. We claim that for all large $i$ with
$g_i,g_{i+1},g_{i+2}$ in that neighbourhood,
\begin{equation}\label{eq:profile3-decay}
 d_{i+1}\le\tfrac45\max(d_i,d_{i+2})+ C_{1208}r_i^{1/8}.
\end{equation}
If this fails, choose violating triples with $i\to\infty$ and
$d_{i+1}/r_i^{1/8}\to\infty$. Pass to a common limit
$Q$ of the three $g$'s and of the closest elements. This limit
is an even Signorini solution. Indeed, the restrictions of the
normalized remainders to $Y=0$ are locally uniformly precompact
by \eqref{eq:mixed-compact}, and their $L^2(B_1^3)$ norms are
bounded away from zero. Thus along a further subsequence the
$g_i$ converge locally uniformly to $Q$. By \eqref{eq:profile3-disk}
the even Signorini solutions $U_{r_i}/a_i$ differ from $g_i$ on
$B_1^3$ by at most
$C_{1209}r_i^{1/2}/a_i=o(d_{i+1})$. Hence
\[
 Z_i=(g_i-Q_i)/d_{i+1}
\]
converges along a subsequence weakly in $L^2(B_1^3)$ and strongly
on smaller balls to a mixed solution $Z$ for the slit of $Q$.
Indeed we apply \eqref{eq:signed-cacc} with $U=U_{r_i}/a_i$,
$h=U-Q_i$ and $e=C_{1225}(b)r_i^{1/4}=o(d_{i+1}^2)$.
The uniform approximation allows us to pass back to $g_i$.
Since $Q_i$ minimizes the distance to $g_i$ at an interior
parameter, $g_i-Q_i$ is orthogonal to the tangent space at $Q_i$.
Passing to the limit gives orthogonality of $Z$ to all mixed
modes of degree $\lambda$ on the slit of $Q$. Define
$\mathcal R f=2^\lambda f(\cdot/2)$. Then
\[
 \|Z\|\le5/4,\qquad \|\mathcal R Z\|\ge1,\qquad
 \|\mathcal R^2 Z\|\le5/4 .
\]
For the middle bound, $(a_i/a_{i+1})Q_i$ belongs to
$\mathcal M$ for large $i$ since $a_i/a_{i+1}\to1$ and
$Q$ has interior parameters. Testing the distance at $i+1$
with this profile gives $\|\mathcal R Z_i\|\ge a_{i+1}/a_i$.
Strong convergence on $B_{1/2}^3$ gives the middle inequality
in the limit. For the last bound, write
\[
 \mathcal R^2 Z_i
 =\frac{a_{i+2}}{a_i}\frac{g_{i+2}-Q_{i+2}}{d_{i+1}}
   +\frac{(a_{i+2}/a_i)Q_{i+2}-Q_i}{d_{i+1}} .
\]
The second quotient is bounded since the other two terms are.
Its limits belong to the tangent space at $Q$ by continuous
differentiability and the Lipschitz inverse. Projecting off this
space gives the last bound since $\mathcal R^2 Z$ is orthogonal
to it. By the slit expansion each degree $b$ occurring in $Z$
has $|b-\lambda|\ge1$. Thus
\[
 \|Z\|^2+\|\mathcal R^2 Z\|^2
 \ge(4+1/4)\|\mathcal R Z\|^2 ,
\]
by summing the inequality $1+2^{4(\lambda-b)}
\ge(4+1/4)2^{2(\lambda-b)}$ on the orthogonal modes.
This contradicts the three bounds and proves \eqref{eq:profile3-decay}.

For a finite interval $m\le i\le N$ staying in the neighbourhood,
fix $19/20=\tau>\max\{4/5,2^{-1/8}\}$. Comparison in
\eqref{eq:profile3-decay} gives
\[
 d_i\le (d_m+C_{1210}r_m^{1/8})\tau^{i-m}+d_N\tau^{N-i}
 \quad\text{for }m\le i\le N .
\]
Indeed either adjacent value of the right side is at most
$\tau^{-1}$ times its value at $i$. Taking $C_{1210}$ large absorbs
the forcing, and a positive interior maximum of the difference
is impossible. Since $\mathcal R Q_i=Q_i$, we have
\[
 |a_{i+1}/a_i-1|+\|g_{i+1}-g_i\|\le C_{1211}d_i .
\]
This follows by applying $\mathcal R$ to $g_i-Q_i$ and using
$\|g_i\|=1$. Take a sequence $m\to\infty$ with $g_m\to q_*$.
If there were a first $N>m$ with $\|g_N-q_*\|\ge\epsilon$,
the entire interval would lie in the $2\epsilon$ neighbourhood
for large $m$, since consecutive distances tend to zero.
The sum of the last estimates would give
$\|g_N-g_m\|\le C_{1212}(d_m+d_N+r_m^{1/8})\to0$,
a contradiction. Thus for some fixed $m$ the interval extends
to infinity. Letting $N\to\infty$ gives $d_i=O(\tau^i)$.
Summing the consecutive differences from $i$ to infinity
shows that $g_i$ converges in $L^2(B_1^3)$ with error $O(\tau^i)$.
Its limit is $q_*$ by the subsequence $g_m\to q_*$. Since
$|\log(a_{i+1}/a_i)|=O(\tau^i)$, the same summation for
$\log a_i$ gives $a_i=a_\infty+O(\tau^i)$ with $a_\infty>0$.

Set $a_*=a_\infty/\|q_0\|$. For
$r_i^{-\lambda}W_{r_i}(r_i\,\cdot)-a_*q_0$ the same $L^2$ estimate
holds by \eqref{eq:profile3-disk}. Subharmonicity of its square gives
the uniform bound $C_{1213}\tau^i$ in $B_{1/2}^3$.
By \eqref{eq:profile3-disk} and comparison with adjacent dyadic radii
we obtain the asserted estimate with $\alpha=-\log_2\tau$.
\end{proof}

\begin{lemma}\label{lem:transverse-sharp}
At each pair in $\mathcal D_*$, with $q=a_*q_0$ as in
Lemma~\ref{lem:transverse-power}, we have
\[
 \sup_{B_r}|w_p^{\rm ev}-q|\le C_{1214}r^{9/2}\ell(r)
 \quad\text{for all sufficiently small }r>0 .
\]
\end{lemma}
\begin{proof}
Write $q=q_{a,b,c}$ in its active coordinates, absorbing $a_*$
into the coefficients. Put
\[
 \tau=\frac{\xi+5bs/(6c)}{\sqrt{1+(5b/(6c))^2}},
 \qquad R=(\tau^2+z^2)^{1/2}.
\]
By completing the square in the second form of
\eqref{eq:profile3-forms} and using strict positivity of the
first form, we have
\[
 q(Y,s,\xi,0)\ge c_5s^{7/2}\ \text{for }s>0,\qquad
 -\partial_z q(Y,s,\xi,0+)\ge c_6|s|^{1/2}\tau^2\
 \text{for }s<0 .
\]
Let $V$ be an even solution of \eqref{eq:signorini} in $B_2^7$
with thin plane $L_p$ and $\|V-q\|_{L^\infty(B_2)}\le d$, where $d>0$ is small. Put
$\delta=d^{1/6}$ and $Z=V-q$. On $L_p\cap B_1$ the trace of $V$
is positive for $s>\delta$ and vanishes for $s<-\delta$,
$|\tau|>\delta$. To prove the vanishing, fix such a point $X_0$.
The one-sided Hessian of $q$ is bounded by
$C_{1215}\delta^{-1/2}$ on $B_{\delta/4}(X_0)$ by
\eqref{eq:profile3}. Since the negative upper derivative at $X_0$
is at least $c_6\delta^{5/2}$, we have
$q\le-(c_6/2)\delta^{5/2}|z|$ in $B_{\epsilon_0\delta^3}(X_0)$
for a fixed small $\epsilon_0>0$. Write $X'$ for the projection of
$X$ onto $L_p$. On the boundary of this ball the harmonic polynomial
\[
 \varphi(X)=\kappa\delta^{-1/2}(|X'-X_0|^2-6z^2)
\]
satisfies $\varphi-q\ge \kappa\epsilon_0^2\delta^{11/2}>d$ for
small fixed $\kappa>0$ and all sufficiently small $d$. Indeed
$7\kappa\delta^{-1/2}z^2\le(c_6/2)\delta^{5/2}|z|$ there.
Comparison as in Lemma~\ref{lem:slit-approx} gives $V(X_0)=0$.

Choose a smooth nondecreasing function $\chi$ equal to zero on
$[0,1]$ and one on $[2,\infty)$. Let $M$ solve the mixed problem in $B_1^7$
with slit $\{z=0,\ s\le0\}$ and spherical data
\[
 \chi(\rho/(3\delta))
 \bigl[1-\ind_{\{s<0\}}\bigl(1-\chi(R/\delta)\bigr)\bigr] Z .
\]
The multiplier is smooth across $s=0$ since $R\ge\rho$ there,
and these data extended by the same formula have zero trace on
the slit. Thus the minimizer exists and $|M|\le d$ by truncation.

In the upper half-ball remove $\{\rho\le 10\delta\}$ and
$\{s<0,\ R\le 2\delta\}$. Put $\beta=1/8$,
$\theta=\arg(s+{\rm i}z)$ and $\vartheta=\arg(\tau+{\rm i}z)$
with values in $[0,\pi]$. Choose a smooth nonincreasing function
$\psi$ equal to one on $[0,1/4]$ and zero on $[1/2,\infty)$.
On the remaining region consider
\[
 \begin{aligned}
 B_1^*&=C_{1216}d(\delta/\rho)^\beta\cos(2\beta\theta),\\
 B_2^*&=C_{1217}d(\delta/R)^\beta
 \cos\bigl(\beta(\vartheta-\pi/2)\bigr)
 \psi(R/\rho)\ind_{\{s<0\}} .
 \end{aligned}
\]
The second function is defined to be zero on $s\ge0$.
Its support stays away from $s=0$ in this region, and the factor
in $(\tau,z)$ preceding the cutoff is harmonic since these are
orthonormal coordinates. On the transition region $R$ is comparable
to $\rho$. Differentiating the cutoff therefore gives
$|\Delta B_2^*|\le C_{1226}C_{1217}d\delta^\beta\rho^{-\beta-2}$.
On the other hand $-\Delta B_1^*=3\beta^2 B_1^*/\rho^2$.
Choose $C_{1217}$ large enough that $B_2^*\ge 2d$ on
$R=2\delta$, $s<0$, $\rho>10\delta$. Then take $C_{1216}$
large enough that the sum is superharmonic and is at least $2d$
on $\rho=10\delta$. Both functions have zero normal derivative
on the opening. On the remaining part of the slit, $s<-\delta$
and $|\tau|>\delta$, so $V=q=M=0$ in trace. On the remaining
outer sphere the multiplier in the boundary data for $M$ equals
one. Thus $Z-M$ has zero trace on both Dirichlet portions.
Increasing the two constants together, we may take
$B_1^*+B_2^*>2d$ on the artificial tube boundaries. For either
sign, $(\pm(Z-M)-B_1^*-B_2^*)_+$ then vanishes near these
boundaries and extends there by zero. Testing the mixed equation
against this function and using superharmonicity of the sum
gives $|Z-M|\le B_1^*+B_2^*$ in the remaining region.

The removed tubes have volume at most $C_{1227}\delta^2$,
and both $\rho^{-2\beta}$ and $R^{-2\beta}$ are integrable in $B_1$.
Consequently $\|Z-M\|_{L^2(B_1)}\le C_{1228}d\delta^\beta
=C_{1228}d^{49/48}$. Starting with Lemma~\ref{lem:transverse-power},
apply the proof of Proposition~\ref{prop:slit-sharp} using this
estimate. At every iteration an exponent $\gamma\in(0,1)$ is
replaced by $\min\{1,49\gamma/48\}$, since $q$ is a Signorini
solution and a mixed mode of degree $7/2$. The higher modes
contract by $2^{-9/2}$ as before. After finitely many iterations
the dyadic sum gives the stated logarithmic bound.
\end{proof}

\begin{proposition}\label{prop:transverse-null}
The parameter projection of $\mathcal D_*$ has Lebesgue outer
measure zero.
\end{proposition}
\begin{proof}
We use a comparison of profiles allowing the two active tangential
directions to vary. Fix the normal and take a compact set of
coefficients satisfying the two sign conditions on
\eqref{eq:profile3-forms}, allowing all
orthonormal frames for $(s,\xi)$ in the thin space. For $q$ in
this family write $E_q$ for the two-plane of these coordinates.
There are $\epsilon_1,c_7>0$ such that
\begin{equation}\label{eq:profile3-sign}
 \sup_{B_1}\big(q'(\cdot)-q(\cdot+h)\big)_-
 \ge c_7\big(\|q'-q\|_{L^2(B_1)}+|h|\big)
 \quad\text{for }h\in E_q,\quad |h|\le\epsilon_1
\end{equation}
for all such profiles $q,q'$.

To see this, recall that an even function harmonic in the upper
half-space and homogeneous of degree greater than one changes sign
in $B_1$ unless it vanishes. Indeed a nonzero nonnegative function
would have a positive lower bound on the sphere of radius $a/2$
centred at $an$, for $0<a<1/2$. Compare in the concentric
annulus of radii $a/2$ and $a-\epsilon$ with the radial harmonic
function taking that lower bound on the inner sphere and zero on
the outer sphere. Letting $\epsilon\downarrow0$ gives a linear
lower bound on the normal ray, contradicting the homogeneity.
This argument only uses values in the open upper half-ball.

If \eqref{eq:profile3-sign} fails, choose sequences with
$h_i\to0$ and with the quotient of the left side by
$m_i=\|q_i'-q_i\|_{L^2(B_1)}+|h_i|>0$ tending to zero.
Take convergent subsequences of the coefficients and frames.
The preceding sign property applied to the difference of the limits
shows that both limits are the same function $q$, so $m_i\to0$.
Pass to a further subsequence with $h_i/m_i\to h\in E_q$.
The functions $(q_i'-q_i)/m_i$ converge strongly in $L^2(B_1)$
along a subsequence to an even function $Z$ harmonic in the upper
half-space and homogeneous of degree $7/2$. Indeed homogeneity
bounds their norms on $B_2$, so \eqref{eq:mixed-cacc} and local
compactness apply. Thus $\|Z\|_{L^2(B_1)}+|h|=1$.
Since the tangential derivatives depend continuously on the
parameters including at the edge, the limiting inequality is
$Z-\partial_h q\ge0$ in the upper half-ball. Rescaling towards zero
gives $-\partial_h q\ge0$ there. Its degree is $5/2$, so the sign
property gives $\partial_h q=0$. On the opening this forces $h=0$.
Indeed, a nonzero component in the $s$ direction would make the
trace constant on lines crossing into the slit, and the trace
depends quadratically on $\xi$ since $c>0$. Applying the sign
property once more gives $Z=0$, a contradiction. This proves
\eqref{eq:profile3-sign}.

Use countably many restrictions to fix the compact sets of profile
coefficients, bounds on the coefficients of $A_3,P_3$, the error
bounds and radii of Lemma~\ref{lem:transverse-sharp}, and the upper
bounds and radii in \eqref{eq:slit-basic} and its contact estimates.
The proof of
Lemma~\ref{lem:slit-barrier} applies to $q$ since its trace dominates
$c_5s_+^{7/2}$ and its one-sided gradient is $O(r^{5/2})$ in $B_r$.
Restrict also the resulting cap constant and radius from below.
For two pairs in a piece, put $d=x'-x$, $r=|d|>0$ and
$R=Dr$ with $D>\max\{2,1/\epsilon_1\}$. Use the earlier centre $x$
and its frame. As in \eqref{eq:slit-even-J}, the even part of the
polynomial difference is $O(R^{9/2})$ in $B_R$.
After a rotation aligning the normals, the later profile belongs
to the same family. Call it $q'$. The even part of the nonnegative
increment centred at $x'$ therefore satisfies
\[
 R^{-7/2}\big[(u^t-u^s)(x'+R\,\cdot)\big]^{\rm ev}
    =q'-q(\cdot+h)+O(R\ell(R))
 \quad\text{on }B_1,\qquad h=\Pi_{E_q}d/R .
\]
Here $s\le t$ denote the two parameters. By \eqref{eq:profile3-sign}
we get $\|q'-q\|_{L^2(B_1)}+|h|\le C_{1218}R\ell(R)$.
The uniform bound on the tangential derivatives of $q$ in $B_2$
controls $q(\cdot+h)-q$ by a constant times $|h|$. Since a
nonnegative function is bounded by twice its even part, the
quadratic mean of $u^t-u^s$ on $B_R(x')$ is at most
$C_{1219}R^{9/2}\ell(R)$.
Since $\{u^s>0\}\subset\{u^t>0\}$, the equation gives
$\Delta(u^t-u^s)\ge0$. The submean inequality therefore bounds
the supremum on $B_{R/2}(x')$ by a constant times the preceding
quadratic mean.
Taking $D>4$ if necessary and using the cap lower bound at
$x+(R/4)n$, we find
\[
 t-s\le C_{1220} r^4\ell(r).
\]
The spatial projection is covered by countably many four-dimensional
Lipschitz graphs by Corollary~\ref{cor:transfer}. The last modulus on
the graph domains gives a null image by \cite[Theorem 2]{AC25},
since $\int_0^{r_0}dr/(r\ell(r)^{1/4})=\infty$.
\end{proof}

\subsection{Approximation by a single three-dimensional Signorini solution}

Suppose $p\in\mathcal B_3$, $\dim \widehat T_p=4$ and $\lambda_3(p)=7/2$.
Let $\mathcal D_{\rm slit}$ be the set of these pairs at which
every $q_0\in\mathcal C_p$ has the form \eqref{eq:profile3} after
a rotation of the active tangential variables, with both forms in
\eqref{eq:profile3-forms} positive semidefinite. Write
$(Y,Z)\in \widehat T_p\times\R^3$ and identify each $q_0$ with its
restriction to $Y=0$.

\begin{lemma}\label{lem:shadow}
For every $p\in\mathcal D_{\rm slit}$ there are $r_0>0$ and
an even solution $U$ of \eqref{eq:signorini} in $B_{r_0}^3\subset \widehat T_p^\perp$
with thin plane $L_p\cap \widehat T_p^\perp$ such that
\[
 \sup_{B_r}|w_p^{\rm ev}(Y,Z)-U(Z)|\le C_{1701}r^{7/2+1/4}
 \quad\text{for all sufficiently small }r>0 .
\]
For each $q_0\in\mathcal C_p$ there is a sequence $r_i\downarrow0$
along which $U(r_i\,\cdot)/\|U(r_i\,\cdot)\|_{L^2(\mathbb S^2)}$
converges locally uniformly and strongly in $H^1_{\rm loc}(\R^3)$
to $q_0|_{\widehat T_p^\perp}/\|q_0|_{\widehat T_p^\perp}\|_{L^2(\mathbb S^2)}$.
\end{lemma}
\begin{proof}
Put $\lambda=7/2$, $Z=(s,\xi,z)$ and $F(Z)=w_p^{\rm ev}(0,Z)$.
The averaging argument for \eqref{eq:profile3-disk} uses
$\dim \widehat T_p=4$, the derivative bounds defining $\widehat T_p$ and
\eqref{eq:mixed-replacement}. It applies also when the first form
in \eqref{eq:profile3-forms} is singular. For every small $r$ take
the even solution $W_r$ of \eqref{eq:signorini} in $B_{2r}^3$
with thin plane $\{z=0\}$ and spherical data
$F_r(Z)=\int_{\R^4}\eta_r(Y)V_{p,4r}(Y,Z)\,dY$ as in that argument.
Then
\begin{equation}\label{eq:shadow-disk}
 |w_p^{\rm ev}(Y,Z)-W_r(Z)|\le C_{1702}r^4
 \quad\text{for }|Y|\le r,\quad |Z|<2r .
\end{equation}

\paragraph{The limiting slits.}
Let $\mathcal E$ be the real Hilbert space of even functions of $z$
in $L^2(\mathbb S^2)$, with norm $\|\cdot\|_2$. For positive integers
$i$ sufficiently large define
\[
 r_i=2^{-i},\qquad f_i(\theta)=r_i^{-\lambda}F(r_i\theta)
 \quad\text{for }\theta\in\mathbb S^2,\qquad m_i=\|f_i\|_2 .
\]
By \eqref{eq:mixed-compact} and invariance along $\widehat T_p$, every
subsequence of $F(r_i\,\cdot)/H_p(r_i)$ has a further
subsequence converging locally uniformly to a nonzero
$\lambda$-homogeneous solution of \eqref{eq:signorini}
in $\R^3$ with thin plane $\{z=0\}$. Indeed the seven-dimensional limit is constant
in $Y$, and testing its equation against products with a nonnegative
function of $Y$ of integral one gives the three-dimensional equation.
Thus $m_i$ is comparable to $r_i^{-\lambda}H_p(r_i)$, and
\eqref{eq:slit-basic} gives
\begin{equation}\label{eq:shadow-height}
 c_1 r_i^{1/8}\le m_i\le C_{1703}
 \quad\text{for all large }i.
\end{equation}
The sequence $f_i/m_i$ is precompact in $C(\mathbb S^2)$.
Its consecutive differences tend to zero in that space by
homogeneity of each limit on the two spheres of radii $1$ and
$1/2$. Fix $q_0\in\mathcal C_p$.
The cluster set contains $q_0/\|q_0\|_2$, where the norm is taken
on the three-dimensional unit sphere. To verify this, replace the
radii defining $q_0$ by the next larger dyadic radii and pass to a
subsequence on which their ratios converge. Homogeneity cancels the
resulting scalar in the normalization.

Let $\mathcal Q\subset\mathcal E$ consist of the unit spherical
traces of the nonzero profiles \eqref{eq:profile3} satisfying both
semidefinite conditions, allowing rotations about the $z$-axis.
These are precisely the normalizations of the family in
\cite[(1.7)--(1.8)]{SYhalf}. Indeed $c\ge0$ and $a\ge c/5$
by the first sign condition. Equality $a=0$ would give $c=b=0$,
so $a>0$. Put $a_1=b/a$ and $a_2=c/a$. Nonnegativity of the
determinants in \eqref{eq:profile3-forms} is then equivalent to
\[
 a_1^2\le\min\left\{4a_2(1-a_2/5),
       \frac{24}{25}a_2\left(\frac72-\frac{3a_2}{10}\right)\right\}
 \quad\text{for }0\le a_2\le5 .
\]
This description makes $\mathcal Q$ compact. The definition
of $\mathcal D_{\rm slit}$ places the entire cluster set in
$\mathcal Q$.

Choose $q_i\in\mathcal Q$ minimizing the uniform distance to
$f_i/m_i$. The slit of $q_i$ is the closure of the relative
interior of its zero set in the thin plane. It is uniquely
determined and depends continuously on $q_i$ by compactness of
the normalized coefficients and rotations. Let $R_i$ be the rotation
about the $z$-axis taking this slit to
$\mathcal D=\{s\le0,\ z=0\}$. We let rotations act on functions
by composition with their inverses. Precompactness and the
description of the cluster set give
$\|f_i/m_i-q_i\|_\infty\to0$. Thus $q_{i+1}-q_i\to0$ uniformly
by the consecutive difference estimate, so $R_{i+1}R_i^{-1}\to I$.

\paragraph{The map from the unit sphere to the sphere of radius $1/2$.}
For smooth $f\in\mathcal E$ vanishing near the equator, let $U_f$
minimize the Dirichlet integral in $H^1(B_1^3)$ with spherical
trace $f$ and nonnegative trace on $\{z=0\}$. Thus $U_f$ solves
\eqref{eq:signorini} in $B_1^3$ with thin plane $\{z=0\}$ and is
even in $z$ by uniqueness. If $P$ denotes harmonic
Poisson extension from $\mathbb S^2$, then
\begin{equation}\label{eq:shadow-poisson}
 |U_f-U_g|\le P|f-g|\quad\text{in }B_1^3 .
\end{equation}
Indeed $U_g+P|f-g|$ is superharmonic, is nonnegative on the thin
plane and dominates the boundary data of $U_f$. Testing with the
positive part of their difference gives the upper bound, and
interchanging the data gives the other bound. By density and
\eqref{eq:shadow-poisson}, $U_f$ is defined for every $f\in\mathcal E$
as a locally uniform limit. By \eqref{eq:mixed-cacc} and local
uniform convergence, $U_f$ solves the thin obstacle problem in
$B_1^3$ with thin plane $\{z=0\}$. The comparison in
\eqref{eq:shadow-poisson} gives $U_f=V$ in $B_1^3$ for every
solution $V$ of this problem continuous on $\overline{B_1^3}$
with $V=f$ on $\mathbb S^2$.

Define $A f=2^\lambda U_f(\,\cdot/2)|_{\mathbb S^2}$.
This map is Lipschitz on $\mathcal E$, positively homogeneous
of degree one and commutes with rotations about the $z$-axis.
Let $L$ act on the orthogonal mixed modes for $\mathcal D$ of
degree $j+1/2$ by multiplication by $2^{\lambda-j-1/2}$ for each
integer $j\ge0$. By the separation of variables in
Lemma~\ref{lem:slit-modes} in three dimensions these spaces
span $\mathcal E$ and have finite multiplicity. In particular $L$
is compact.

For each $q\in\mathcal Q$ with slit $\mathcal D$ we claim
\begin{equation}\label{eq:shadow-linear}
 \frac{\|A f-A g-L(f-g)\|_2}{\|f-g\|_2}\to0
 \quad\text{as }f,g\to q\text{ in }\mathcal E,\quad f\ne g .
\end{equation}
To see this, take such sequences $f_k,g_k$ and put
$a_k=\|f_k-g_k\|_2$, $\eta_k=(f_k-g_k)/a_k$,
$Z_k=(U_{f_k}-U_{g_k})/a_k$. Pass to a subsequence with
$\eta_k\rightharpoonup\eta$ in $\mathcal E$. By
\eqref{eq:shadow-poisson} and Jensen's inequality,
\[
 |Z_k|\le P|\eta_k|,\qquad
 \|Z_k(\rho\,\cdot)\|_2\le1\quad\text{for }0<\rho<1 .
\]
By \eqref{eq:shadow-poisson}, $U_{f_k}$ and $U_{g_k}$ converge
locally uniformly in $B_1^3$ to the homogeneous extension of $q$.
The extra trace zeros of this extension and the zeros of its
normal derivative inside the slit lie in finitely many rays by
\eqref{eq:profile3-forms}. These rays and the edge have locally
zero $H^1$ capacity. Thus the compactness argument preceding
Lemma~\ref{lem:mixed-spectrum} gives a subsequence of $Z_k$
converging weakly in $H^1_{\rm loc}(B_1^3)$ to a mixed solution
$Z$ for $\mathcal D$. Compactness of the trace on interior spheres
gives $Z_k(\,\cdot/2)\to Z(\,\cdot/2)$ strongly in $L^2(\mathbb S^2)$.

We identify the boundary values of $Z$. On a spherical cap with
closure disjoint from the equator, $Z_k-P\eta_k$ extends harmonically
across the sphere by odd Kelvin reflection. For smooth compatible
data this follows from its zero boundary trace there. For general
data, approximate by such functions. Estimate
\eqref{eq:shadow-poisson} gives convergence in $L^2(B_1^3)$
for the corresponding extensions inside the ball, and the reflection
formula gives convergence on an exterior collar of the cap as well.
The reflected functions are uniformly bounded in $L^2$ on smaller
collars by the spherical bounds just proved. Interior harmonic
estimates therefore give zero trace for $Z-P\eta$ on every such
cap. Since $\|Z(\rho\,\cdot)\|_2\le1$ and functions supported
away from the equator are dense in $\mathcal E$, it follows that
$Z(\rho\,\cdot)\rightharpoonup\eta$ as $\rho\uparrow1$.
Taking the scalar product with each mixed mode of degree $b$
now gives the corresponding coefficient of $Z(\rho\,\cdot)$ as
$\rho^b$ times that of $\eta$. Consequently
$2^\lambda Z(\,\cdot/2)=L\eta$ on the unit sphere. Since
$L\eta_k\to L\eta$ strongly by compactness of $L$, the
quotient tends to zero along this subsequence. Every sequence
admits such a subsequence, proving \eqref{eq:shadow-linear}.

\paragraph{Choice of the boundary data.}
Put $y_i=R_i f_i$, $A_i=R_{i+1}R_i^{-1}A$ and
$d_i=y_{i+1}-A_i y_i$. By applying \eqref{eq:shadow-poisson} to
the rescaled solution $r_i^{-\lambda}W_{r_i}(r_i\,\cdot)$ and
using \eqref{eq:shadow-disk} on both spheres, we obtain
\[
 \|d_i\|_2\le C_{1704}r_i^{1/2}\quad\text{for all large }i .
\]
For $h\in\mathcal E$ define
$N_i(h)=A_i(y_i+h)-A_i(y_i)-Lh$. There are $\epsilon_i\to0$ with
\[
 \|N_i(h)-N_i(k)\|_2\le\epsilon_i\|h-k\|_2
 \quad\text{for }\|h\|_2,\|k\|_2\le r_i^{1/4}.
\]
Indeed, by \eqref{eq:shadow-height}, the distances of
$(y_i+h)/m_i$ and $(y_i+k)/m_i$ from $y_i/m_i$ are at most
$r_i^{1/4}/m_i=O(r_i^{1/8})$ in $\mathcal E$. Every subsequence
has a further subsequence on which $y_i/m_i$ tends to a profile
with slit $\mathcal D$. Apply \eqref{eq:shadow-linear} and positive
homogeneity. The remaining linear error is $(R_{i+1}R_i^{-1}-I)L$.
It tends to zero in operator norm because the rotations converge
strongly to $I$ and the image of the unit ball under $L$ is
relatively compact.

For an integer $N$ sufficiently large let $\mathcal X_N$ be the
Banach space of sequences in $\mathcal E$ with finite norm
$\|h\|_{\mathcal X_N}=\sup_{i\ge N}2^{i/4}\|h_i\|_2$.
Let $P_-$ and $P_+$ project onto the mixed modes of degrees at most
$\lambda$ and greater than $\lambda$, respectively, and let $L_-$
and $L_+$ be the corresponding restrictions of $L$. For
$z\in\mathcal X_N$ put
\[
 (Gz)_i=\sum_{j=N}^{i-1}L_+^{i-1-j}P_+z_j
 -\sum_{j=i}^\infty L_-^{i-1-j}P_-z_j
 \quad\text{for }i\ge N .
\]
As $\|L_+\|\le1/2$ and $\|L_-^{-1}\|\le1$, the two geometric
series give $\|Gz\|_{\mathcal X_N}\le C_{1705}\|z\|_{\mathcal X_N}$
independently of $N$, and $(Gz)_{i+1}-L(Gz)_i=z_i$.
It follows that
\[
 h\longmapsto G\big((N_i(h_i)-d_i)_{i\ge N}\big)
\]
is a contraction of the closed unit ball into itself for large
$N$. Indeed its Lipschitz constant is at most
$C_{1705}\sup_{i\ge N}\epsilon_i$, and its value at zero has norm
at most $C_{1705}C_{1704}2^{-N/4}$. At the fixed point we have
$y_{i+1}+h_{i+1}=A_i(y_i+h_i)$. Thus
$\widetilde f_i=R_i^{-1}(y_i+h_i)$ satisfies
$\widetilde f_{i+1}=A\widetilde f_i$ and
$\|\widetilde f_i-f_i\|_2\le r_i^{1/4}$.

Define $U(Z)=r_N^\lambda U_{\widetilde f_N}(Z/r_N)$ in $B_{r_N}^3$.
The function $2^\lambda U_{\widetilde f_i}(\,\cdot/2)$ solves
\eqref{eq:signorini} in $B_1^3$ with thin plane $\{z=0\}$ and is
continuous on $\overline{B_1^3}$. Its boundary trace is
$\widetilde f_{i+1}$ by the definition of $A$. The identification
following \eqref{eq:shadow-poisson} therefore gives, by induction,
$r_i^{-\lambda}U(r_i\,\cdot)=U_{\widetilde f_i}$ in $B_1^3$
for every $i\ge N$. Comparing with $W_{r_i}$ by
\eqref{eq:shadow-poisson} and then using \eqref{eq:shadow-disk}
gives
\[
 \sup_{B_{r_i/2}}|w_p^{\rm ev}(Y,Z)-U(Z)|
 \le C_{1706}r_i^{\lambda+1/4}\quad\text{for } i\ge N .
\]
By taking comparable dyadic radii the estimate holds at every
sufficiently small radius. In particular $U(0)=0$. By
\eqref{eq:slit-basic} with exponent $1/8$, the error divided by
$H_p(r)$ tends to zero locally uniformly in the rescaled variables.
Along the sequence giving $q_0$, the functions $U(r\,\cdot)/H_p(r)$
therefore converge to $q_0$ in three variables. The convergence
is also strong in $H^1_{\rm loc}$ by \eqref{eq:mixed-cacc} applied
to the difference of these Signorini solutions. Their spherical
norms tend to $\|q_0\|_2>0$, so $q_0/\|q_0\|_2$ is a blow-up in
the normalization of \cite[(1.2)]{SYhalf}.
\end{proof}

\subsection{A higher order estimate at an additional zero ray}

Let $\mathcal D_{\rm ray}$ consist of the pairs $p\in\mathcal B_3$ with $\dim \widehat T_p=4$ and $\lambda_3(p)=7/2$ having
a limit $q_0\in\mathcal C_p$ of the form \eqref{eq:profile3} in
coordinates $(Y,s,\xi,z)\in \widehat T_p\times\R^3$, with $c>0$, the first
form in \eqref{eq:profile3-forms} positive semidefinite and singular,
and the second positive semidefinite. On $s>0$ the trace of $q_0$
is $cs^{3/2}(\xi+bs/(2c))^2$. We use the same notation for $q_0$
and its restriction to $Y=0$.

In defining $\mathcal D_{\rm ray}$ we impose the further condition
that there exist $a_*>0$ and $\alpha>0$ with
\begin{equation}\label{eq:ray-input}
 \sup_{B_r}|w_p^{\rm ev}-a_*q_0|\le C_{1707}r^{7/2+\alpha}
 \quad\text{for all sufficiently small }r>0 .
\end{equation}

\begin{remark}
Suppose $p\in\mathcal D_{\rm slit}$ and a limit $q_0\in\mathcal C_p$
has the additional zero ray described above. For the three-dimensional
Signorini solution $U$ from Lemma~\ref{lem:shadow}, a bound
$\sup_{B_r^3}|U-a_*q_0|\le C_{1708}r^{7/2+\alpha_0}$
as in the second alternative of \cite[Theorem~1.2]{SYhalf}, with
$a_*,\alpha_0>0$, gives \eqref{eq:ray-input} by the triangle
inequality with $\alpha=\min\{\alpha_0,1/4\}$.
The argument below uses \eqref{eq:ray-input} as a hypothesis.
\end{remark}

Fix $p\in\mathcal D_{\rm ray}$ and let $q=q_{a,b,c}$ denote the
profile in \eqref{eq:ray-input}, including its positive scalar
factor in the coefficients. We use $X=(Y,s,\xi,z)$ as in
\eqref{eq:profile3}. The trace and the negative upper derivative
are controlled by the respective linear forms
\[
 \tau_+=\frac{\xi+bs/(2c)}{\sqrt{1+(b/(2c))^2}},\qquad
 \tau_-=\frac{\xi+5bs/(6c)}{\sqrt{1+(5b/(6c))^2}}.
\]
Indeed, by completing the squares in \eqref{eq:profile3-forms},
for some $c_1>0$ we have
\begin{equation}\label{eq:ray-sign}
 q(Y,s,\xi,0)\ge c_1s^{3/2}\tau_+^2
 \quad\text{for }s>0,\qquad
 -\partial_z q(Y,s,\xi,0+)\ge c_1|s|^{1/2}\tau_-^2
 \quad\text{for }s<0 .
\end{equation}

\begin{lemma}\label{lem:ray-upper}
Let $p\in\mathcal D_{\rm ray}$ and $q=a_*q_0$ with $q_0$
and $a_*$ as in \eqref{eq:ray-input}. There are $C_{1751}>0$
and $r_p>0$ such that
\[
 \sup_{B_r}|w_p^{\rm ev}-q|\le C_{1751}r^{9/2}\ell(r)
 \quad\text{for }0<r<r_p .
\]
\end{lemma}

\begin{proof}
Put $\lambda=7/2$, $\mu=9/2$, $F=w_p^{\rm ev}-q$ and
$H(r)=\|F(r\,\cdot)\|_{L^2(\mathbb S^6)}$. By
\eqref{eq:ray-input} we may fix $0<\alpha<1$ so that
$\sup_{B_r}|F|\le C_{1752}r^{\lambda+\alpha}$ for small $r$.
With $a_0=\lambda+\alpha$ define
\[
 A(r)=r^\mu+\sup_{0<t\le r}(r/t)^{a_0}H(t).
\]
Thus $A(r)\le C_{1753}r^{a_0}$ and
$A(t)\le(t/r)^{a_0}A(r)$ for $0<t\le r$. Choose an even solution
$V_r$ of \eqref{eq:signorini} in $B_{4r}$ with thin plane $L_p$
given by Lemma~\ref{lem:slit-replacement} and set
$Z_r(X)=V_r(rX)-q(rX)$ for $X\in B_4$.
By \eqref{eq:slit-replacement} and the subharmonicity of $Z_r^2$
used in \eqref{eq:slit-sup}, we have
\begin{equation}\label{eq:ray-size}
 \|Z_r-F(r\,\cdot)\|_{L^\infty(B_4)}\le C_{1754}r^\mu,\qquad
 \|Z_r\|_{L^\infty(B_2)}\le d_r:=C_{1755}A(4r).
\end{equation}
For the second estimate, integrate
$H(t)\le(t/(4r))^{a_0}A(4r)$ for $0<t\le4r$ in polar
coordinates on $B_{4r}$. Use the first estimate to pass from
$F(r\,\cdot)$ to $Z_r$ and apply the submean inequality to $Z_r^2$.

\paragraph{Approximation on the slit.}
Put $\delta=r^{\alpha/7}$. By \eqref{eq:ray-size},
$r^{-\lambda}V_r(r\,\cdot)$ differs from $q$ by at most
$C_{1756}\delta^7$ on $B_2$. Its trace on $B_1\cap\{z=0\}$ is
positive where $s>\delta$ and $|\tau_+|>\delta$, by
\eqref{eq:ray-sign}. It is zero where $s<-\delta$ and
$|\tau_-|>\delta$. In fact, at such a point $X_0$ the negative
upper derivative of $q$ is at least $c_1\delta^{5/2}$, and
the one-sided second derivatives in $B_{\delta/4}(X_0)$ are
bounded by $C_{1757}\delta^{-1/2}$ by \eqref{eq:profile3}. Thus
$q\le-(c_1/2)\delta^{5/2}|z|$ in $B_{c_2\delta^3}(X_0)$
for a small fixed $c_2>0$. On its boundary the harmonic polynomial
$c_3\delta^{-1/2}(|X-X_0|^2-7z^2)$ exceeds $q$ by at least
$c_3c_2^2\delta^{11/2}$ for $7c_3c_2<c_1/2$.
This is greater than $C_{1756}\delta^7$ for small $r$.
Comparison as in Lemma~\ref{lem:slit-approx} gives the assertion.

Put $R_0=(s^2+z^2)^{1/2}$ and
$R_\pm=(\tau_\pm^2+z^2)^{1/2}$. Take a smooth function
$0\le\chi\le1$ on $[0,\infty)$, equal to zero on $[0,1]$ and
one on $[2,\infty)$. Let $M_r$ be the energy minimizer for the
mixed problem in $B_1$ on $\mathcal D=\{z=0,\ s\le0\}$, with
boundary data $Z_r\prod_{j\in\{0,+,-\}}\chi(R_j/\delta)$. The same expression
inside $B_1$ gives an admissible extension by the preceding trace
properties. Truncation gives $|M_r|\le d_r$. On the region where
all $R_j>2\delta$, the function $Z_r-M_r$ satisfies the mixed
equation with zero spherical data. The function
\[
 B(X)=2d_r\sum_{j\in\{0,+,-\}}
       \frac{\log(3/R_j)}{\log(3/(2\delta))}
\]
is positive and harmonic there, since each term depends on a pair
of orthonormal coordinates. Its normal derivative vanishes on
the opening and $B\ge2d_r$ on the inner tube boundaries.
For a weak comparison, replace $R_j$ in the numerators by
$\max\{R_j,\delta\}$ and denote the resulting $H^1$ function by
$\widetilde B$. The tests $(\pm(Z_r-M_r)-\widetilde B)_+$ belong
to $H^1_0(B_1)$ and vanish wherever any $R_j\le2\delta$.
They have zero slit trace by the contact estimate. Hence each
is admissible in the mixed equation for $M_r$, and pairs to
zero with the Laplacians of $Z_r$ and $\widetilde B$. Testing
gives zero Dirichlet energy for both positive parts. Thus
$|Z_r-M_r|\le\widetilde B\le B$ almost everywhere.
Each $\log(3/R_j)$ belongs to $L^4(B_1)$ by integration
in the two normal coordinates, and
$\log(3/(2\delta))=(\alpha/7)\ell(r)+\log(3/2)$.
Cauchy--Schwarz with $|X|^{-2}\in L^2(B_1)$ therefore gives
\begin{equation}\label{eq:ray-mixed}
 \int_{B_1}|X|^{-2}|Z_r-M_r|^2\,dX
 \le C_{1758}d_r^2/\ell(r)^2 .
\end{equation}

\paragraph{Projections of degree less than $\mu$.}
Let $\{\phi_j\}$ be a real orthonormal basis of the even spherical
eigenfunctions of the slit from Lemma~\ref{lem:slit-modes}, and
write $b_j(b_j+5)$ for their eigenvalues, with $b_j>0$.
Let $P_{<\mu}$ and $P_{\le\mu}$ be the spherical orthogonal
projections onto the corresponding degrees. In $B_1$ put
$\Phi_j(X)=|X|^{b_j}\phi_j(X/|X|)$ for $X\ne0$ and $\Phi_j(0)=0$.
For $b_j<\mu$ define
\[
 m_j(r)=\frac{\int_{B_1} F(rX)\Phi_j(X)\,dX}
                   {\int_{B_1}\Phi_j^2\,dX},\qquad
 D(r)=A(4r)/\ell(r)+r^\mu .
\]
By \eqref{eq:ray-size} and \eqref{eq:ray-mixed}, the coefficient
of $\Phi_j$ in $M_r$ differs from $m_j(r)$ by at most $C_{1759}D(r)$.
Applying the same comparison to $M_r(\,\cdot/2)$ and
$F(r\,\cdot/2)$, and using the homogeneous expansion, gives
\[
 |m_j(r)-2^{b_j}m_j(r/2)|\le C_{1760}D(r).
\]
Since $b_j\le\lambda<a_0$, we have
$2^{kb_j}m_j(2^{-k}r)\to0$ as $k\to\infty$. Also
$D(2^{-k}r)\le2^{-ka_0}D(r)$. Summation towards zero now bounds
each such $m_j(r)$ by $C_{1761}D(r)$. In view of
\eqref{eq:ray-mixed} and the finite number of these modes,
\begin{equation}\label{eq:ray-low}
 \int_0^1 t^4\|P_{<\mu}[Z_r(t\,\cdot)]\|_{L^2(\mathbb S^6)}^2\,dt
 \le C_{1762}D(r)^2 .
\end{equation}

\paragraph{Angular energy.}
In the next estimates the norm $\|\cdot\|$ and the inner product
are those of $L^2(\mathbb S^6)$, and $\nabla_S$ denotes the spherical
gradient. For $0<t<1$ put $f=Z_r(t\,\cdot)$, $P=P_{\le\mu}f$
and $g=f-P$. We claim that for almost every such $t$,
\begin{equation}\label{eq:ray-angular-upper}
 \|\nabla_S f\|^2\ge \mu(\mu+5)\|f\|^2
       - C_{1763}\|P_{<\mu} f\|^2
       - C_{1764}d_r^2(\delta/t)^{1/2}.
\end{equation}
The trace of $g$ on the spherical slit vanishes except in the
strips $|s|\le\delta/t$ and $|\tau_-|\le\delta/t$. For
$\delta/t$ sufficiently small we have
$\|\nabla_S g\|^2\ge\mu(\mu+5)\|g\|^2$. Indeed, if this failed
as the strip widths tend to zero, the functions $g/\|g\|$
would have uniformly bounded $H^1(\mathbb S^6)$ norms. By
compactness a subsequence would converge weakly in $H^1$ and
strongly in $L^2$ to an even unit function orthogonal to all degrees
at most $\mu$. Weak trace convergence gives zero trace on the slit,
since the two limiting strips have zero equatorial measure.
The next eigenvalue $(\mu+1)(\mu+6)$ in
Lemma~\ref{lem:slit-modes} contradicts lower semicontinuity.

To bound the cross term, integrate by parts against each $\phi_j$
with $b_j\le\mu$ on the upper hemisphere. The interior term is
zero by orthogonality of $g$, and the opening contributes zero.
On the spherical slit the normal derivative of $\phi_j$ is bounded
by $C_{1765}|s|^{-1/2}$, by the polynomial representation in
Lemma~\ref{lem:slit-modes}. The integration by parts follows first
away from $R_0=0$ and then by removing a tube $R_0<\epsilon$.
The additional boundary integral is $O(d_r\epsilon^{1/2})$, since
$\|g\|_\infty\le C_{1766}d_r$ by finite dimensionality and
\eqref{eq:ray-size}. The integral of $|s|^{-1/2}$ on either strip
of the equator is at most $C_{1767}(\delta/t)^{1/2}$. For the
second strip this follows by splitting at $|s|=\delta/t$ and using
the bound $C_{1768}\delta/t$ for the measure of the strip.
Consequently the cross term is bounded in absolute value by
$C_{1769}d_r^2(\delta/t)^{1/2}$. Combining this with the energy of
$P$ proves \eqref{eq:ray-angular-upper} for small $\delta/t$. The bound
$\|f\|\le C_{1770}d_r$ proves it for the remaining values after
increasing $C_{1764}$.

\paragraph{Integration in the radial variable.}
Put $h_r(t)=\|Z_r(t\,\cdot)\|$. By complementarity,
$Z_r\Delta Z_r\ge0$ as a measure. Testing with radial cutoffs times
$Z_r$ gives, for almost every $0<t<1$,
\[
 \tfrac12 t^6(h_r^2)'(t)\ge\int_{B_t}|\nabla Z_r|^2 .
\]
In polar coordinates the right side contains the angular integral
with weight $s^4$. By \eqref{eq:ray-angular-upper} and
\eqref{eq:ray-low}, the total error in replacing this angular energy
by $\mu(\mu+5)\int_0^t s^4 h_r(s)^2\,ds$ from below is at most
$C_{1771}(D(r)^2+d_r^2\delta^{1/2})\le C_{1772}D(r)^2$.
Completing the square in the radial derivative gives
\[
 \int_0^t \left(s^6\|\partial_s[Z_r(s\,\cdot)]\|^2+
                  \mu(\mu+5)s^4 h_r(s)^2\right)ds
 \ge \mu t^5h_r(t)^2 .
\]
Indeed the difference equals the integral of
$s^6\|\partial_s[Z_r(s\,\cdot)]-\mu Z_r(s\,\cdot)/s\|^2$,
since $Z_r$ is bounded at zero. Integrating the resulting lower
bound for $(t^{-2\mu}h_r(t)^2)'$ on $[1/2,1]$ yields
\[
 h_r(1/2)^2\le 2^{-2\mu}h_r(1)^2+C_{1773}D(r)^2 .
\]
The first estimate in \eqref{eq:ray-size} and the triangle inequality
in $\R^2$ therefore give
\[
 H(r/2)\le
 \bigl(2^{-2\mu}H(r)^2+C_{1774} A(4r)^2/\ell(r)^2\bigr)^{1/2}
       +C_{1775}r^\mu .
\]
For $0<t\le r$ apply this estimate at $t$, multiply by $(r/t)^{a_0}$
and take the supremum. Since $A(4t)\le(t/r)^{a_0}A(4r)$, we obtain
\[
 A(r/2)\le
 \bigl(2^{-2\mu}A(r)^2+C_{1774} A(4r)^2/\ell(r)^2\bigr)^{1/2}
       +C_{1776}r^\mu .
\]
Fix a sufficiently large integer $k_0$ and put
$B_k=\max_{k_0\le j\le k} 2^{j\mu}A(2^{-j})$ for $k\ge k_0$.
At $r=2^{-k}$ with $k\ge k_0+2$, the definition of $B_k$
bounds both $r^{-\mu}A(r)$ and $(4r)^{-\mu}A(4r)$ by $B_k$.
Since $\ell(2^{-k})=k\log2$, the preceding inequality gives
$B_{k+1}\le(1+C_{1777}/k^2)B_k+C_{1778}$.
The product of the factors $1+C_{1777}/k^2$ is bounded, so that
$B_k\le C_{1779}k$. By comparison with adjacent dyadic radii,
$A(r)\le C_{1780}r^\mu\ell(r)$ for small $r$. The conclusion follows
from \eqref{eq:ray-size}.
\end{proof}

\subsection{The parameter estimate at an additional zero ray}

Fix $p=(x,t_0)\in\mathcal D_{\rm ray}$ and let $n$ be the unit
normal specifying the coordinate $z$. Write $X=(Y,Z)$ with
$Z=(s,\xi,z)$ as in \eqref{eq:ray-input}. Put
$R=|X|$, $r=|Z|$, $\rho=(s^2+z^2)^{1/2}$ and
$H(Z)=\operatorname{Re}(s+{\rm i}|z|)^{1/2}$.
Let $e$ be the unit vector on the ray $s>0$, $\xi+bs/(2c)=z=0$
of the limiting profile. The following lower bound accounts for
the possible contact near this ray.

\begin{lemma}\label{lem:ray-lower}
Let $p=(x,t_0)\in\mathcal D_{\rm ray}$ and let $n$ be a unit
normal to $L_p$. There exist $c_p,R_p>0$ such that
\[
 (u^t-u^{t_0})(x+Rn)\ge c_p(t-t_0)R^{1/2}\ell(R)^{-2}
 \quad\text{for }t_0<t<1,\quad 0<R<R_p .
\]
\end{lemma}
\begin{proof}
Let $\Omega=\mathbb S^2\setminus\{s\le0,\ z=0\}$,
$\phi=H|_{\mathbb S^2}$ and $d(\theta)=\operatorname{dist}_{\mathbb S^2}
(\theta,e)$ for $\theta\in\Omega$.
We first construct a function $v\ge0$ on $\Omega\setminus\{e\}$ with
\begin{equation}\label{eq:ray-angular}
 \Delta_{\mathbb S^2} v+
 2\nabla_{\mathbb S^2}\log\phi\cdot\nabla_{\mathbb S^2}v
 =A,\qquad A=4\phi(e)^2/\pi .
\end{equation}
We require $v$ to be bounded outside each neighbourhood of $e$,
with
\[
 v(\theta)=\log(1/d(\theta))+O(1),\qquad
 |\nabla_{\mathbb S^2}v(\theta)|\ge c_1/d(\theta)
 \quad\text{as }\theta\to e .
\]
By the slit expansion, $\phi$ is the positive first Dirichlet
eigenfunction on $\Omega$ with eigenvalue $3/4$. In fact,
in polar coordinates $(\eta,\vartheta)$ about the $\xi$-axis,
with $\vartheta=\arg(s+{\rm i}z)\in(-\pi,\pi)$, we have
$\phi=(\sin\eta)^{1/2}\cos(\vartheta/2)$. Thus
$\int_\Omega\phi^2=\pi^2/2$. Solve
\[
 (\Delta_{\mathbb S^2}+3/4)W=A\phi-2\pi\phi(e)\delta_e
 \quad\text{in }\Omega,\qquad W=0\quad\text{on the slit},
\]
where $\delta_e$ is the point mass at $e$. More precisely, subtract
$\phi(e)\log(1/d)$ times a smooth cutoff supported in $\Omega$ and equal
to one near $e$. The remaining right side belongs to
$L^p(\Omega)$ for every $1\le p<\infty$ and is orthogonal
to $\phi$ by the choice of $A$. Since $\phi$ spans the first eigenspace, the Dirichlet spectral
theorem gives a remainder in $H^1_0(\Omega)$.
Local $W^{2,p}$ estimates with $p>2$ give a bounded first
derivative of this remainder near $e$. Taking the even part in
$z$ preserves the equation.

The quotient $W/\phi$ is bounded near each smooth portion of the slit
by boundary regularity and the formula for $\phi$. Near either end
take $\eta$ to be spherical distance from that end. For a smooth
function $f$ of this variable,
\[
 (\Delta_{\mathbb S^2}+3/4)(\phi f)
     =\phi(f''+2\cot\eta\, f') .
\]
On a sufficiently small cap choose $f=C_{1786}-C_{1787}\eta^2$,
first taking $C_{1787}$ large enough that
$f''+2\cot\eta\,f'\le-A$ and then taking $C_{1786}$ large enough
that $\phi f\ge|W|$ on the outer circle. The first Dirichlet
eigenvalue on the cap exceeds $3/4$ by strict domain monotonicity,
so comparison gives $|W|\le\phi f$ there. The missing endpoint
has zero $H^1$ capacity on the sphere. We may therefore take
$v=W/\phi+C_{1788}$ with $C_{1788}$ chosen to make $v$ nonnegative.
The equation for $W$ gives \eqref{eq:ray-angular}, and the local
expansion at $e$ gives the two estimates there.

Put $\kappa=5/2$, $y_*=25-5\sqrt{23}$ and
$F(y)=1-y+y^2/50$ for $0\le y\le y_*$, with $F(y)=0$ for
$y>y_*$. For $0<r<1$, $Z/r\in\Omega\setminus\{e\}$, put
\[
 T=\ell(r),\qquad y=\kappa v(Z/r)/T,\qquad
 \Phi(Z)=H(Z)T^{-2}F(y).
\]
Extend $\Phi$ by zero on the slit, on the ray through $e$ and at
zero. This extension is continuous. Where $\Phi>0$, the product
rule and \eqref{eq:ray-angular} give
\begin{equation}\label{eq:ray-sublap}
 \begin{aligned}
 \frac{r^2\Delta_Z\Phi}{H T^{-2}}
 &=\frac{4F+(2y+\kappa A)F'}{T}\\
 &\quad+\frac{6F+6yF'+y^2 F''
   +\kappa^2 F''|\nabla_{\mathbb S^2}v|^2}{T^2}.
 \end{aligned}
\end{equation}
At $y=0$ the first numerator is $4-\kappa A\ge4-10/\pi>0$.
Hence it is bounded below by a positive constant on a fixed
interval $[0,y_0]$ with $y_0>0$. When $y_0\le y<y_*$ and $T$ is
large, the bound on $v$ gives $d(Z/r)\le C_{1789}\exp(-y_0T/\kappa)$.
Since $F''=1/25$ on this interval, the gradient term in
\eqref{eq:ray-sublap} dominates all terms of order $T^{-1}$ there.
Consequently, for some $c_2>0$,
\begin{equation}\label{eq:ray-lap}
 \Delta_Z\Phi\ge c_2 H r^{-2}T^{-3}
 \quad\text{where }\Phi>0\text{ and }r\text{ is sufficiently small}.
\end{equation}

To obtain a lower bound for
$(u^t-u^{t_0})(x+X)/(t-t_0)$ in seven variables, put
$\alpha=51/100$ and $h=H^2/R$ for $R>0$. Choose $D>4\alpha(\alpha+5)$.
Let $\psi$ be a smooth nonnegative function equal to the identity
on $[0,h_0]$, constant on $[2h_0,\infty)$ and bounded by $2h_0$.
Choose $h_0>0$ so small that $2Dh_0<1/2$ and
$(1-\alpha)(\alpha+6)h_0<1/4$. Define
\[
 \Psi(X)=\Phi(Z)+R^\alpha(-1+D\psi(h))\quad\text{for }R>0,
 \qquad \Psi(0)=0.
\]
Where $\Psi>0$ we have $\Phi>0$. For $h\le h_0$ the Laplacian of
the second term, multiplied by $R^{2-\alpha}$, equals
\[
 -\alpha(\alpha+5)+D\bigl(R/(2\rho)+(\alpha-1)(\alpha+6)h\bigr)>0
\]
by $|\nabla H|^2=1/(4\rho)$ and $\rho\le R$.
If $h\ge h_0$, then $R\ge r\ge\rho\ge h_0 R$ and
$H\ge\sqrt{h_0R}$. The absolute value of this Laplacian is at most
$C_{1790}R^{\alpha-2}$, whereas \eqref{eq:ray-lap} gives
$\Delta_Z\Phi\ge c_3R^{-3/2}\ell(R)^{-3}$. Thus
$\Delta\Psi\ge0$ on $\{\Psi>0\}$ near zero.

We next show that $\Psi<0$ on $K_p\setminus\{0\}$ near zero.
For $X\in K_p$, \eqref{eq:seven-gradient} with $j=3$, $b=7/2$
gives $|A_3(X)|=O(R^{5/2})$. Thus \eqref{eq:odd-square}
gives $|z|\le C_{1791}R^2$ and
$|w_p(X)|\le C_{1792}R^5$. Since $|\nabla w_p|\le C_{1793}R^{5/2}$
on $B_{2R}$, Lemma~\ref{lem:ray-upper} and the formula for the
trace yield
\[
 s_+^{3/2}(\xi+bs/(2c))^2\le C_{1794}R^{9/2}\ell(R)
 \quad\text{for }X\in K_p\text{ near zero}.
\]
If $H\le R^\alpha/2$, the assertion follows from $0\le F\le1$
and $D\psi<1/2$. Otherwise $H^2\le s_++|z|/2$ implies
$s\ge c_4 R^{51/50}$. Hence
\[
 d(Z/r)\le C_{1795}\frac{|\xi+bs/(2c)|+|z|}{s}
 \le C_{1796}R^{93/200}\ell(R)^{1/2}.
\]
Since $T\le (51/50)\ell(R)+C_{1797}$ and
$\kappa(93/200)/(51/50)>y_*$, the expansion of $v$ at $e$
gives $\Phi=0$ for all small $R$ in this case. This proves the claim.

On a sufficiently small fixed sphere the closed set where
$\Psi\ge0$ lies in $\{U_p>0\}$. The compact-set comparison in
Section~\ref{sec:intro} therefore gives a uniform positive lower
bound for $(u^t-u^{t_0})(x+\cdot)/(t-t_0)$ there. This quotient
is nonnegative and harmonic wherever $\Psi>0$ inside the sphere.
The maximum principle bounds it from below by a fixed positive
multiple of $\Psi$ on that set. Along $X=Rn$ we have $r=R$,
$H=\sqrt{R/2}$ and $v(n)$ finite, so
$\Psi(Rn)\ge c_5\sqrt R\,\ell(R)^{-2}$ for small $R$.
This proves the lemma.
\end{proof}

\begin{proposition}\label{prop:ray-null}
The parameter projection of $\mathcal D_{\rm ray}$ has Lebesgue
outer measure zero.
\end{proposition}
\begin{proof}
The estimate \eqref{eq:profile3-sign} holds on compact sets of
the present coefficients, absorbing $a_*$ into the coefficients.
Indeed the compactness argument for the difference of two profiles
uses only the Signorini conditions. Its final step requires
$\partial_h q=0$ with $h\in E_q$ to imply $h=0$. If the
$s$-component of $h$ were nonzero, a line parallel to $h$ from a
point of positive trace would meet the contact half-plane, contrary
to constancy along that line. The coefficient $c>0$ of $\xi^2$
then forces the remaining component to vanish.

Restrict to countably many pieces with the coefficients in such
compact sets. On each piece impose uniform upper bounds on the
constants in Lemma~\ref{lem:ray-upper}, \eqref{eq:seven-gradient}
and the upper estimate in \eqref{eq:slit-basic}, and a positive
lower bound on $c_p$ in Lemma~\ref{lem:ray-lower}. Bound all
corresponding radii from below and the coefficients of $P_3$ and
$A_3$ in absolute value from above. For
$p=(x,t_0)$ and $p'=(x',t)$ in one piece with $t>t_0$, put
$d_0=|x'-x|$ and $R=D_0d_0$ with $D_0>\max\{4,1/\epsilon_1\}$,
where $\epsilon_1$ is the constant in \eqref{eq:profile3-sign}.
As in the proof of Proposition~\ref{prop:transverse-null}, use the
earlier coordinates and rotate the later profile $q'$ to align
the two normals. Writing $q$ for the earlier profile and
$h=\Pi_{E_q}(x'-x)/R$, we obtain
\[
 R^{-7/2}\big[(u^t-u^{t_0})(x'+R\,\cdot)\big]^{\rm ev}
  =q'-q(\cdot+h)+O(R\ell(R))\quad\text{on }B_1 .
\]
Here the polynomial error follows from \eqref{eq:slit-even-J}
and the remainder from Lemma~\ref{lem:ray-upper}. Nonnegativity
and \eqref{eq:profile3-sign} give
$\|q'-q\|_{L^2(B_1)}+|h|\le C_{1798}R\ell(R)$.
Using the bounded tangential gradients of the profiles and then
the submean inequality for the nonnegative subharmonic increment
gives
\[
 \sup_{B_{R/2}(x')}(u^t-u^{t_0})\le C_{1799}R^{9/2}\ell(R)
 \quad\text{for all sufficiently small }d_0>0 .
\]
Applying Lemma~\ref{lem:ray-lower} at $x+(R/4)n$ yields
$t-t_0\le C_{1800}d_0^4\ell(d_0)^3$. By Corollary~\ref{cor:transfer}
the spatial projection lies on countably many four-dimensional
Lipschitz graphs. In graph coordinates this modulus implies
\eqref{sl:mod} with $d=k=4$. Theorem~\ref{lem:slice} proves
the assertion.
\end{proof}

\subsection{A dimension estimate for limits with a half-space of contact}

For the class $\mathcal H_*$ of Section~\ref{sec:intro}, the
orientation of the half-space may depend on the limit. The trace
may vanish at additional points outside the closed half-space.

\begin{lemma}\label{lem:half-bound}
For each $0<\epsilon<1/4$, the set $\mathcal H_*$ has a countable
cover by pieces on each of which
\[
 |t-s|\le C_{1231}|x'-x|^{4-2\epsilon}
 \quad\text{for any two pairs }(x,s),(x',t)\text{ in the piece}.
\]
\end{lemma}

\begin{proof}
For $p\in\mathcal H_*$ and $q\in\mathcal C_p$ let
$\mathcal D_q$ be the closure in $L_p$ of the relative interior
of $K(q)$. The set $K(q)\setminus\mathcal D_q$ lies in the relative
boundary of $K(q)$ and has locally zero $H^1$ capacity by the argument
following \eqref{eq:mixed-weak}. Thus the weak mixed problem for
$K(q)$ is the one for $\mathcal D_q$. By Lemma~\ref{lem:slit-modes}
all degrees are positive half-integers of the form $j+1/2$,
$j=0,1,\ldots$. In particular $\lambda_3(p)=7/2$.

Fix $\omega=9/2-\epsilon$ and choose $\lambda_0,\lambda_1,\lambda_+$
in Section~\ref{sec:nonintegral} with
$\omega-1<\lambda_0<7/2<\lambda_1<\lambda_+<4$. We claim that
Lemma~\ref{lem:mixed-transfer} holds on countably many pieces for
this specified $\omega$. The inward estimate was proved there for
every such exponent. For the outward estimate, suppose that at a
fixed $p$ the estimate \eqref{eq:mixed-out-step} fails for every
choice of the constant, the radius and $\sigma$. Take unit vectors
$e_i\in L_p$ and $t_i\downarrow0$ so that, with $h_i=h_{p,e_i}$,
\[
 h_i(2t_i)>2^{4-1/i}h_i(t_i)+i t_i^\omega .
\]
As in the proof of \eqref{eq:mixed-out-step}, maximize $h_i(u)/u^\omega$
over $u=2^j t_i$, $j\ge1$, up to a fixed small outer radius.
For a maximizer $u_i$ put $a_i=h_i(u_i)$. Then $u_i\to0$,
$a_i/u_i^\omega\to\infty$ and
\[
 h_i(u_i/2)\le 2^{-4+1/i}a_i,\qquad
 h_i(2^j u_i)\le 2^{j\omega}a_i
 \quad\text{for every fixed }j\ge0\text{ and all large }i.
\]

Pass to a subsequence on which the rescalings at $u_i$ in
\eqref{eq:mixed-compact} converge to $q$. On $B_{2^j}$ consider
\[
 Z_{i,j}(X)=a_i^{-1}\partial_{e_i}
                [V_{p,2^j u_i}(u_i X)]
 \quad\text{for }j=0,1,\ldots .
\]
The derivative here acts on $X$, so the $L^2(B_1)$ norm of
$Z_{i,j}(2^j\,\cdot)$ is $2^{-j}h_i(2^j u_i)/a_i$.
By \eqref{eq:mixed-replacement}
and \eqref{eq:mixed-cacc}, two successive functions differ in
$L^2(B_{2^j})$ by at most $C_{1232}(j)u_i^{\lambda_0+1}/a_i=o(1)$.
For each fixed $j$, the functions
$V_{p,2^j u_i}(u_i\,\cdot)/H_p(u_i)$ converge locally uniformly
to $q$ on $B_{2^j}$. Indeed \eqref{eq:mixed-replacement} and
\eqref{eq:mixed-basic} bound the normalized replacement error by
$O_j(u_i^{\lambda_0+1-\lambda_+})=o(1)$. The bounds on $h_i(2^j u_i)$ therefore give,
by the compactness preceding Lemma~\ref{lem:mixed-spectrum} and a
diagonal choice, a single even solution $Z$ of \eqref{eq:mixed-weak}
on every ball in $\R^7$ with zero trace on $\mathcal D_q$.
Using the next larger ball gives strong $L^2$ convergence on each
fixed ball.
By the definition of $h_i$ and \eqref{eq:mixed-rescale} we have
\[
 N_Z(1)=1,\qquad N_Z(1/2)\le 2^{-3},\qquad
 N_Z(2^j)\le2^{j(\omega-1)}
 \quad\text{for all integers }j\ge0.
\]
By orthogonality, the growth at infinity excludes every degree
greater than $\omega-1<7/2$. The remaining modes have degree
at most $5/2$, giving $N_Z(1/2)\ge 2^{-5/2}$. This contradiction
proves the outward estimate. Iteration and the countable subdivision
at the end of Lemma~\ref{lem:mixed-transfer} now give both estimates.
By Proposition~\ref{prop:transfer}, $M(r)\le C_{1233}r^\omega$
on the resulting pieces.

For the lower estimate fix $p=(x,s)\in\mathcal H_*$, a unit
normal $n$ to $L_p$ and $s<t<1$. Put
$g(X)=(u^t(x+X)-U_p(X))/(t-s)$ in $B_1-x$. By monotonicity
$g\ge0$ there, and \eqref{eq:obstacle} gives $\Delta g=0$
in $\{U_p>0\}$ since both Laplacians equal one there.
We prove that for some $c_p,\rho_p>0$ independent of $t$,
\begin{equation}\label{eq:half-lower}
 g(rn)\ge c_p r^{1/2+\epsilon}
 \quad\text{for }0<r<\rho_p .
\end{equation}
For $q\in\mathcal C_p$ write $\Omega_q=\mathbb S^6\setminus K(q)$.
There is a smooth connected domain $G_q$ compactly contained in
$\Omega_q$, containing $n$, whose first Dirichlet eigenvalue
$b_q(b_q+5)$ satisfies $0<b_q<1/2+\epsilon/2$.

To verify this, take coordinates in which $\mathcal D_q=\{s_1\le0,z=0\}$
and $z=X\cdot n$. The restriction of
$\operatorname{Re}(s_1+{\rm i}|z|)^{1/2}$ to $\mathbb S^6$ belongs
to $H^1_0(\Omega_q)$ and has Rayleigh quotient $(1/2)(1/2+5)$.
Indeed the edge can be removed by the logarithmic cutoffs in
Lemma~\ref{lem:slit-modes}, and the function has zero trace on
the smooth faces. The spherical relative boundary has zero
$H^1$ capacity as well. To see this, average cutoffs for the
conical relative boundary over radii between one and two.
The averages are at least one on a neighbourhood of its spherical
section, and their $H^1(\mathbb S^6)$ norms tend to zero by
Cauchy--Schwarz. Truncating these cutoffs between zero and one
and passing to an almost everywhere convergent subsequence gives
the required approximation, since the angular function is bounded.
The mixed equation gives the stated quotient. Finally $\Omega_q$
is connected through the opening. Smooth connected interior
exhaustion and the Rayleigh principle give $G_q$.

Let $\phi_q$ be the positive first eigenfunction on $G_q$ with
maximum one. Choose $0<\tau_q<1/4$, to be fixed below. When
$w_p(r\,\cdot)/H_p(r)$ is sufficiently close to $q$ on $\overline B_2$
and $r$ is sufficiently small, the set
\[
 \{a\theta:\tau_q/2\le a\le 3/2,\ \theta\in\overline G_q\}
\]
is disjoint from $r^{-1}K_p$. Indeed a limiting contact point
there would have to lie in $L_p$ by \eqref{eq:seven-gradient}.
On the compact intersection with $L_p$ the trace of $q$ is
strictly positive, whereas at a contact point the normalized
remainder is at most $C_{1234}r^5/H_p(r)=o(1)$ by
\eqref{eq:odd-square}. The same holds in a slightly larger compact
angular neighbourhood. Thus, on the section $a=1$, Harnack's
inequality gives $g(r\theta)\ge c_q g(rn)$ for $\theta\in\overline G_q$,
with $c_q>0$ independent of $\tau_q$, by chains in $1/2<a<3/2$.

Comparison with the harmonic function vanishing on the inner
section and the lateral boundary gives
\[
 g(ra\theta)\ge c_q g(rn)
 \big(a^{b_q}-(\tau_q/2)^{5+2b_q}a^{-5-b_q}\big)\phi_q(\theta)
 \quad\text{for }\tau_q/2<a<1,\ \theta\in G_q .
\]
Since $b_q<1/2+\epsilon/2$, we can fix $\tau_q$ so small that
$g(r\tau_q n)\ge \tau_q^{1/2+\epsilon}g(rn)$. The closeness
condition on the profile is imposed after this choice.
Compactness of $\mathcal C_p$ gives finitely many such neighbourhoods,
and by \eqref{eq:mixed-compact} they cover every sufficiently small
rescaling at $p$. Starting at a fixed small radius, iterate the
comparison with the ratio for any applicable neighbourhood at
each step. The compact-set comparison in Section~\ref{sec:intro}
bounds $g$ below at the starting point, uniformly in $t$.
The ratios have a positive minimum. Therefore Harnack's inequality
along the normal ray, using $|z|\le C_{1235}|X|^2$ on $K_p$,
gives \eqref{eq:half-lower} also at every intermediate radius.

On countably many pieces, bound $c_p$ and $\rho_p$ from below.
Applying \eqref{eq:half-lower} at radius $r/2$ about the earlier
centre gives
$c_p(t-s)(r/2)^{1/2+\epsilon}\le M(r)\le C_{1233}r^\omega$
for $r=|x'-x|$ sufficiently small. The assertion follows since
$\omega-1/2-\epsilon=4-2\epsilon$. Subdivide each piece into
sets of spatial diameter smaller than the uniform threshold for
$r$. Coincident centres have the same parameter by the comparison
in Section~\ref{sec:intro}.
\end{proof}

\subsection{The term of degree \texorpdfstring{$9/2$}{9/2} at a two-variable limit}
\label{sec:slitnext}

Fix $p=(x,t_0)\in\mathcal P$ and use the coordinates $(y,s,z)$
and notation of Section~\ref{sec:slit-sharp}. Thus $y\in\R^5$.
Write $q=aQ_{7/2}$ for the leading term of the even part, with
$a>0$, and $w=U-P_3$. Write $w^{\rm od}=w-w^{\rm ev}$.
Fix $\beta=1/28$.

\begin{lemma}\label{lem:slitnext}
Let $p\in\mathcal P$ and let $q=aQ_{7/2,e}$ be the leading term
in \eqref{eq:slit-sharp}. There are a homogeneous harmonic
polynomial $H_4$ of degree four, odd in $z$, and an even
$9/2$-homogeneous solution $P_{9/2}$ of \eqref{eq:mixed-weak}
in $\R^7$ with zero trace on $K(q)=\{s\le0,\ z=0\}$ such that
\begin{equation}\label{eq:slitnext}
 \begin{aligned}
 \sup_{B_r}|w^{\rm od}-H_4|&\le C_{1301}r^{9/2},\\
 [w^{\rm ev}-q-P_{9/2}]_r&\le C_{1302}r^{9/2+\beta}
 \end{aligned}
 \quad\text{for all small }r>0 .
\end{equation}
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:exact-grad} with $j=3$ and $b=7/2$.
Choose a solution $V$ of \eqref{eq:signorini} in $B_{4r}$
with thin plane $L$ satisfying \eqref{eq:seven-replace}. Its odd
part $h_r=V-V^{\rm ev}$ is harmonic because $\Delta V$ is a
measure supported on $L$ and is invariant under reflection across $L$.
Taking odd parts in \eqref{eq:seven-replace} gives
$\sup_{B_{4r}}|h_r-w^{\rm od}|\le C_{1003}r^{9/2}$. For dyadic $r$ the harmonic difference
$h_r-h_{r/2}$ is bounded by $C_{1303}r^{9/2}$ in $B_{2r}$.
Derivatives of order $j\le4$ at zero therefore converge with
errors $O(r^{9/2-j})$, and those of order at most three tend to
zero by \eqref{eq:slit-basic}. The Taylor remainder after degree
four of $h_b-h_{b/2}$ on $B_{r/2}$, for $b\ge r$ dyadic, is at
most $C_{1304}r^5 b^{-1/2}$. Summing up to a fixed outer radius
gives the first estimate in \eqref{eq:slitnext}, with the limit
of the fourth Taylor terms as $H_4$.

We next improve the approximation by even Signorini solutions.
Set $\lambda=7/2$, write $Y=(y,s)$ and let $z=g(Y)$ be the graph
$A_3(Y,z)=0$ near zero. In rescaled coordinates put
\[
 W(X)=r^{-\lambda}w(rX),\quad
 g_r(Y)=r^{-1}g(rY),\quad \Phi_r(Y,z)=(Y,z+g_r(Y)),\quad
 F=W\circ\Phi_r .
\]
Below $r$ is small enough that these functions are defined on
$B_8$. The graph satisfies $\|g_r\|_{C^1(B_8^6)}\le C_{1305}r$.
By the first estimate in \eqref{eq:slitnext},
\eqref{eq:slit-sharp} and \eqref{eq:slit-basic},
\[
 \|W-q\|_{L^\infty(B_8)}\le C_{1306}r^{1/2},\qquad
 \|\nabla W\|_{L^\infty(B_8)}\le C_{1307}.
\]
By scaling, $-\Delta W=r^{2-\lambda}\ind_{r^{-1}K}$ in $B_8$,
whereas $-\Delta q$ is a nonnegative measure on the slit by
\eqref{eq:signorini}. Testing against a smooth cutoff equal to
one on $B_7$ and supported in $B_8$ gives a uniform mass bound
there for both measures. Testing the
difference with a squared cutoff times $W-q$ yields
\[
 \|\nabla(W-q)\|_{L^2(B_6)}\le C_{1308}r^{1/4}.
\]
Since $q$ has bounded one-sided second derivatives on $B_6$,
the gradient of $q\circ\Phi_r-q$ has $L^2(B_5)$ norm $O(r^{1/2})$.
In fact it is $O(r)$ outside a slab of width $C_{1309}r$ and
bounded throughout. The change of variables has Jacobian one.
Since $q$ is even, these estimates imply
\begin{equation}\label{eq:slitnext-even}
 \|\nabla F^{\rm od}\|_{L^2(B_5)}\le C_{1310}r^{1/4},\qquad
 \|F^{\rm ev}-W^{\rm ev}\|_{L^2(B_5)}\le C_{1311}r^{5/4}.
\end{equation}
Indeed, with $R=W-q$, integration along the shift gives
\[
 \|R\circ\Phi_r-R\|_{L^2(B_5)}
 \le \|g_r\|_\infty \|\partial_z R\|_{L^2(B_6)}=O(r^{5/4}),
\]
since the intermediate translations also have Jacobian one.
The even part of $q\circ\Phi_r-q$ is the centred second difference
with steps $\pm g_r(Y)$ divided by two. It is $O(r^2)$ outside
$|z|\le\|g_r\|_\infty$ and $O(r)$ inside, hence $O(r^{3/2})$ in
$L^2(B_5)$.

Let $\nu$ be the pullback of $-\Delta W$ under $\Phi_r$.
The coefficient matrix in the equation for $F$ has diagonal
blocks $I_6$ and $1+|\nabla g_r|^2$ and off-diagonal blocks
$-\nabla g_r$ and its transpose. Testing against even functions
and using \eqref{eq:slitnext-even} therefore gives
\begin{equation}\label{eq:slitnext-force}
 \int_{B_4}\nabla F^{\rm ev}\cdot\nabla\phi
       =\int_{B_4}\phi\,d\nu^{\rm ev}
           +\int_{B_4}E\cdot\nabla\phi,\qquad
 \|E\|_{L^2(B_4)}\le C_{1312}r^{5/4}
\end{equation}
for even $\phi\in H^1_0(B_4)$. Here $\nu^{\rm ev}$ is the average
of $\nu$ and its reflection. The off-diagonal part pairs only
with the odd part of $F$, and the change in the last diagonal
entry is $O(r^2)$. The measure has a bounded density for each
fixed $r$.

By \eqref{eq:seven-gradient}, the rescaled support of $\nu$ lies
in $|z|\le C_{1313}r^{3/2}$ since the unscaled $|A_3|$ is
$O(r^{5/2})$ on $K$. On that support $|F|\le C_{1314}r^{3/2}$
by $U=0$ and $P_3=A_3^2/2+O(|X|^5)$ in unscaled coordinates.
Also $F\ge-C_{1315}r^{3/2}$ on the flat thin space by
$U\ge0$ and $A_3=0$ on the graph. Using the gradient bound for $F$
gives
\[
 |F^{\rm ev}|\le C_{1316}r^{3/2}
 \quad\text{on }\operatorname{supp}\nu^{\rm ev}\cap B_4.
\]
Let $V$ be the even solution of \eqref{eq:signorini} in $B_4^7$
with thin plane $\{z=0\}$ and boundary values
$F^{\rm ev}+C_{1315}r^{3/2}$. Its boundary values dominate
$-C_{1317}|z|$ by the gradient bound, so $V\ge-C_{1317}|z|$
by comparison in the two half-balls. For a sufficiently large
fixed $D$ the two functions
\[
 \phi_\pm=\big(\pm(F^{\rm ev}-V)-Dr^{3/2}\big)_+
\]
have zero boundary values. Moreover $\phi_+$ vanishes on
$\operatorname{supp}\nu^{\rm ev}$, and $\phi_-$ vanishes on the
thin zero set of $V$. Testing \eqref{eq:slitnext-force} and the
Signorini inequality gives
$\int|\nabla\phi_\pm|^2\le\|E\|_2\|\nabla\phi_\pm\|_2$.
For $\phi_-$ one may lower $V$ by $\phi_-$ since
$F^{\rm ev}+Dr^{3/2}\ge0$ on the thin space. Poincar\'e's inequality
and \eqref{eq:slitnext-even} now give
\[
 \|V-W^{\rm ev}\|_{L^2(B_4)}\le C_{1318}r^{5/4}.
\]

By \eqref{eq:slit-sharp} we have
$\|V-q\|_{L^2(B_4)}\le C_{1319}r\ell(r)$.
Since $V$ and $q$ both solve \eqref{eq:signorini} in $B_4^7$
with thin plane $L$,
$(V-q)^2$ is subharmonic. The submean inequality gives
$\|V-q\|_{L^\infty(B_2)}\le C_{1320}r\ell(r)$. Apply
Lemma~\ref{lem:slit-approx} with $d=C_{1320}r\ell(r)$ and
multiply the resulting mixed solution by $r^\lambda$ to obtain
a mixed solution $M_r$ on $B_1$ such that
\[
 \|(w^{\rm ev}-q)(r\,\cdot)-M_r\|_{L^2(B_1)}
 \le C_{1321}r^{9/2+\beta}.
\]
Indeed, $(r\ell(r))^{1+1/14}+r^{5/4}=O(r^{1+\beta})$.
Consequently $\|M_r\|_2\le C_{1322}r^{9/2}\ell(r)$ and
$\|M_{r/2}-M_r(\cdot/2)\|_2\le C_{1323}r^{9/2+\beta}$.
On dyadic radii, project onto the degrees in
Lemma~\ref{lem:slit-modes}. For $b\le9/2$ the successive
differences of the degree-$b$ coefficients divided by $r^b$
are $O(r^{9/2+\beta-b})$. Their limits vanish for $b<9/2$
by the norm bound. Let $P_{9/2}$ be the limit at $b=9/2$.
The higher modes contract by $2^{-11/2}$ at each halving.
Summing their errors from a fixed outer scale gives
$\|M_r-r^{9/2}P_{9/2}\|_2\le C_{1324}r^{9/2+\beta}$.
Comparison with a larger dyadic ball proves the second estimate
of \eqref{eq:slitnext}.
\end{proof}

By Lemma~\ref{lem:slit-modes}, $P_{9/2}$ has the unique expression
\begin{equation}\label{eq:slitnext-polys}
 P_{9/2}=\sum_{i=0}^4 Q_{9/2-i}
      \sum_{j=0}^{\lfloor i/2\rfloor}\rho^{2j}\mathfrak p_{i,j}(y),
 \qquad \mathfrak p_i=\mathfrak p_{i,0},
\end{equation}
where $\mathfrak p_{i,j}$ is homogeneous of degree $i-2j$ and is determined
by $\mathfrak p_i$ through the harmonic equation. Denote by $\mathcal P_*$ the pairs in $\mathcal P$
where at least one of $\mathfrak p_4,\mathfrak p_3$ in this formula is nonzero.

\begin{proposition}\label{prop:slitnext}
The spatial projection of $\mathcal P_*$ is contained in countably
many four-dimensional Lipschitz graphs. In particular
$\LL^1(\pi_t\mathcal P_*)=0$.
\end{proposition}
\begin{proof}
Use the pieces of Proposition~\ref{prop:slit-time} and restrict
the constants and reciprocal radii of \eqref{eq:slitnext} and all
polynomial coefficients to countable bounds. Fix $p=(x,t_0)$
and compare it with $p'=(x',t)$ in the same piece, allowing
$t\ge t_0$ and requiring $x'\ne x$. Let $n$ be the normal at
$p$, $e$ the unit opening direction, and $a$ the leading
coefficient. Use primes for the data at $p'$, put $d=x'-x$,
$r=|d|$ and orient $n'$ so that $n'\cdot n\ge0$. Choose the rotation
$O$ of least angle taking $n$ to $n'$ and put $e''=O^{-1}e'$.
The proof of Proposition~\ref{prop:slit-time} gives
\[
 |n'-n|=O(r),\quad |d\cdot n|=O(r^2),\quad
 |e''-e|+|a'-a|+|e\cdot d|/r=O(r\ell(r)).
\]
The same proof and the comparison of positive increments in
\eqref{eq:mixed-M} give an $O_A(r^{9/2}\ell(r))$ bound on the
increment in $B_{Ar}(x')$ for each fixed $A>1$.
Equivalently, for large $A$ one may use the proof at dilation
$D>2A$ in Proposition~\ref{prop:slit-time}.

Consider the harmonic polynomial $J(X)=P_3'(X)-P_3(d+X)$ in
the unscaled physical variables. In fact
\begin{equation}\label{eq:slitnext-J}
 \|J\|_{L^\infty(B_{Ar})}=O_A(r^4),\qquad
 \|J^{\rm ev}\|_{L^\infty(B_{Ar})}=O_A(r^5).
\end{equation}
For the first bound subtract the two expansions at the common
point $x'+X$. Their respective odd parts have size $O_A(r^4)$
by \eqref{eq:slitnext}. The leading terms $a'Q_{7/2,e'}(X)$ in
the primed frame and $aQ_{7/2,e}(d+X)$ in the original frame
differ by $O_A(r^{9/2}\ell(r))$, by the preceding bounds and
local Lipschitz continuity of the scaled profiles. Estimate
\eqref{eq:slit-sharp} and the bound for the increment prove the
first assertion. Factoring the difference of squares as in
\eqref{eq:slit-even-J} bounds $A_3'(X)-A_3(d+X)$ by $O_A(r^3)$.
The sum of these polynomials is $O_A(r^2)$ on the thin space,
proving the second assertion.

Write $d_L$ for the projection of $d$ on $L_p$, and let
$G_r(X)=(u^t-u^{t_0})(x'+rX)$ for $t\ge t_0$. In the even part
of the comparison we may replace $w'(rX)$ by $w'(rOX)$ and
$w(d+rX)$ by $w(d_L+rX)$ at cost $O_A(r^{9/2+1/4})$ in
$L^2(B_A)$. To verify this, for the second replacement apply
the gradient estimate for $W-q$ in the proof of
Lemma~\ref{lem:slitnext} on a larger fixed ball. The displacement
after scaling is normal and $O(r)$. For $q$ the first variation
is odd in $z$ and cancels, with $L^2$ error $O_A(r^{3/2})$ in
rescaled variables, as in \eqref{eq:slitnext-even}. For the first
replacement work instead with $w'(rO\,\cdot)$ and compare its values
at $O^{-1}X$ and $X$. The infinitesimal rotation has the form
$X\mapsto (v\cdot X)n-zv$ with $v\in L_p$, $|v|=O(r)$.
Applied to the even leading profile its first variation is again
odd. On $|z|>C_{1325}(A)r$ Taylor's theorem gives error $O_A(r^2)$,
while in the complementary slab Lipschitz continuity suffices.
The remainder is estimated by integrating the gradient along
rotations, which preserve volume. This proves both estimates.

Put $b_r=e\cdot d/r$ and $\widehat P_{9/2}'=P_{9/2}'\circ O$.
By \eqref{eq:slitnext}, \eqref{eq:slitnext-J} and the replacements,
\begin{equation}\label{eq:slitnext-compare}
 \begin{aligned}
 r^{-9/2}G_r^{\rm ev}(X)
 &=r^{-1}\big(a'Q_{7/2,e''}(X)-aQ_{7/2}(s+b_r,z)\big)\\
 &\quad+\widehat P_{9/2}'(X)-P_{9/2}(X+d_L/r)+O_A(r^\beta)
 \end{aligned}
\end{equation}
in $L^2(B_A)$ for every fixed $A>1$.
We claim that $|a'-a|+|e''-e|+|b_r|=O(r)$.
Otherwise divide \eqref{eq:slitnext-compare} by the ratio of
this sum to $r$, along a sequence on which the ratio tends to
infinity. Taking subsequences gives a nonnegative limit
\[
 A_0Q_{7/2}+a(7/2)(v\cdot y-b_0)Q_{5/2}
 \quad\text{with }|A_0|+|v|+|b_0|=1 .
\]
Here $v$ is tangential to the unit sphere of $L_p$ at $e$.
The sign argument of Lemma~\ref{lem:slit-signed} excludes this
possibility.

Take any limiting secant direction $d/r\to d_0$. Then $d_0$
belongs to the $y$-space, which we identify with $\R^5$.
Pass to a subsequence on which $(a'-a)/r$, $(e''-e)/r$ and
$b_r/r$ converge, as do the primed frames and coefficients. The
limiting polynomial factors of $\widehat P_{9/2}'$ give a homogeneous
mixed solution $\widetilde P_{9/2}$ on the original slit.
Equation \eqref{eq:slitnext-compare} gives a nonnegative function
on the whole upper half-space of the form
\[
 A_1Q_{7/2}+(v_1\cdot y-b_1)Q_{5/2}
 +\widetilde P_{9/2}(X)-P_{9/2}(X+d_0).
\]
By \eqref{eq:slitnext-polys} this is a sum of harmonic homogeneous
terms with degrees $9/2,7/2,5/2,3/2,1/2$. Its highest nonzero
degree is at most one. Indeed dilation to infinity makes the
highest term nonnegative in the upper half-space, whereas a positive
harmonic function there has at least linear growth from zero on
the normal ray by comparison in an interior tangent ball. In
particular, comparison of the degree-$7/2$ terms gives
\[
 \partial_{d_0}P_{9/2}=A_1Q_{7/2}+(v_1\cdot y)Q_{5/2}.
\]
The angular powers $1/2$ and $3/2$ in
\eqref{eq:slitnext-polys} therefore give
$\partial_{d_0}\mathfrak p_4=\partial_{d_0}\mathfrak p_3=0$.
At the fixed earlier pair in $\mathcal P_*$, choose
$i\in\{3,4\}$ with $\mathfrak p_i\ne0$. Since $\mathfrak p_i$
is homogeneous of positive degree, the map
$v\mapsto\partial_v\mathfrak p_i$ on $\R^5$ is nonzero.
Its kernel contains every limiting secant and has dimension at most four. The graph construction in
Section~\ref{sec:intro} gives the stated cover. Finally the modulus
$r^4\ell(r)$ in Proposition~\ref{prop:slit-time} gives a null image
on these graphs by \cite[Theorem 2]{AC25}.
\end{proof}

\subsection{The estimate of order \texorpdfstring{$11/2$}{11/2} on the slit}
\label{sec:slitfine}

Fix a pair in $\mathcal P\setminus\mathcal P_*$ and write
$Y=(y,s)$, $\lambda=7/2$, $q=aQ_\lambda$ and $P_{9/2}$ as in
\eqref{eq:slitnext-polys}. In particular the two terms indexed by
$i=3,4$ vanish. Use $H_4$ from Lemma~\ref{lem:slitnext} as the
fourth entry in \eqref{eq:odd-square}. For now take any homogeneous
harmonic quintic $H_5$ odd in $z$ as the fifth entry. Write $A_5,P_5$
for the resulting polynomials. Let $g(Y)$ be the graph defined by
$A_5(Y,g(Y))=0$ near zero and $g_2$ its homogeneous quadratic term.
Introduce coordinates $X=(Y,\zeta)$ and define
\[
 \Phi(Y,\zeta)=(Y,\zeta+g(Y)),\qquad
 \rho=(s^2+\zeta^2)^{1/2},\qquad
 S_0=\tfrac12(A_5\circ\Phi)^2 .
\]
In these coordinates the Laplacian is
\[
 \mathcal L=\operatorname{div}(B\nabla)
 =\Delta-2\nabla g\cdot\nabla_Y\partial_\zeta
 -(\Delta_Y g)\partial_\zeta+|\nabla g|^2\partial_{\zeta\zeta},
 \quad B=\begin{pmatrix}I_6&-\nabla g\\
 -\nabla g^{\mathsf T}&1+|\nabla g|^2\end{pmatrix}.
\]
We use $\zeta$ in place of $z$ in the slit profiles.
Define $B_5(s,\zeta)=-(a\lambda)^2\operatorname{Re}(s+i\zeta)^5/2$.
In $\zeta>0$ let
\[
 D_{9/2}=g_2(Y)\partial_\zeta q-H,
\]
where $H$ is a harmonic extension of
$-a\lambda g_2(Y)(-s)_+^{5/2}$, homogeneous of degree $9/2$.
We specify the extension. Put $S_\alpha=\rho^\alpha\sin(\alpha\theta)$,
$\theta=\arg(s+i\zeta)$, and write
$-a\lambda g_2(Y)=b_2(y)+s b_1(y)+s^2 b_0$.
Take
\[
 H=b_2 S_{5/2}-\tfrac1{14}(\Delta_y b_2)\rho^2 S_{5/2}
       +b_1 S_{7/2}+(b_0+\tfrac1{14}\Delta_y b_2)S_{9/2}.
\]
The stated trace follows from the signs of the sines at $\theta=\pi$,
and harmonicity follows from
$\Delta(\rho^2 S_{5/2})=14S_{5/2}$. Extend $D_{9/2}$ oddly in
$\zeta$, using its zero trace. Set
\begin{equation}\label{sf:exp}
 V=q+P_{9/2}+D_{9/2}+B_5,\qquad
 F=U\circ\Phi-S_0-V .
\end{equation}

\begin{proposition}\label{prop:slitfine}
For each $p\in\mathcal P\setminus\mathcal P_*$ one can choose
a homogeneous harmonic quintic $H_5$ odd in $z$ so that the
remainder $F$ in \eqref{sf:exp} satisfies
\[
 [F]_r\le C_{1401}r^{11/2}\ell(r)
 \quad\text{for all sufficiently small }r>0.
\]
\end{proposition}

The proof uses a nonnegative comparison function which vanishes on
a narrow region about the negative slit. The fifth-degree term
$B_5$ accounts for the value of the square on the two boundary
graphs of this region.

\begin{lemma}\label{sf:model}
For small $r>0$ there is a nonnegative $C^{1,1}$ function $G$
in $B_{8r}$ with the following properties.
\begin{align}
 [G-S_0-V]_{8r}&\le C_{1402}r^{23/4},\qquad
 \sup_{B_{8r}}|G-S_0-V|\le C_{1403}r^5,\label{sf:approx}\\
 |\mathcal L G-\ind_{\{G>0\}}|
 &\le C_{1404}(r^{7/2}+r^3\ind_{\{\rho<C_{1405}r^2\}})
 \quad\text{a.e. in }B_{8r}.\label{sf:lap}
\end{align}
For $s<-C_{1405}r^2$ the zero set in the ball is exactly the
region $h_-(Y)\le\zeta\le h_+(Y)$, where
$c_1|s|^{5/2}\le\pm h_\pm\le C_{1406}|s|^{5/2}$.
Near each such graph on its positive side $G$ is comparable to
$|\zeta-h_\pm|^2$, and $\pm\partial_\zeta G$ is comparable to
$|\zeta-h_\pm|$ for $|\zeta|<|s|/4$. On
$s>C_{1405}r^2$ one has $G\ge c_2s^{7/2}$.
\end{lemma}
\begin{proof}
Throughout $B_{10r}$, up to either side of the slit away from its
edge, one has for $0\le m\le5$
\[
 |\nabla^m q|\le C_{1407}\rho^{7/2-m},\qquad
 |\nabla^m(P_{9/2}+D_{9/2})|
          \le C_{1408}r^2\rho^{5/2-m}.
\]
These bounds follow from the displayed formulas and
\eqref{eq:slitnext-polys}. The fields extend smoothly across
the opening by their explicit formulas. In either open half-ball
$\Delta D_{9/2}=\Delta(g_2\partial_\zeta q)
=2\nabla_Y g_2\cdot\nabla_Y\partial_\zeta q
+(\Delta_Y g_2)\partial_\zeta q$.
These terms cancel the degree-$5/2$ part of
$(\mathcal L-\Delta)q$. The derivative bounds
therefore give $|\mathcal L V|\le C_{1409}r^{7/2}$.
Also $\mathcal L S_0=1+O(r^5)$ by \eqref{eq:odd-square}, and
$S_0=\tfrac12\zeta^2(1+O(r))$ with smooth multiplier.

Take a smooth cutoff $\chi=\chi_0(\rho/(Lr^2))$ with $0\le\chi_0\le1$,
zero on $[0,1]$ and one on $[2,\infty)$, where $L$ is a large
fixed constant. Start with $G_0=S_0+\chi V$. Differentiation of
the cutoff adds an error $O_L(r^3)$ to the equation in its transition
region. For $\rho\ge Lr^2$, the ratios of $P_{9/2}+D_{9/2}$
and their first derivatives to $\rho^{7/2}$ and $\rho^{5/2}$,
respectively, are bounded by $C_{1410}/L$. Thus on $s>0$,
$|\zeta|<c_3 s$ the correction $V$ is positive where $\chi>0$,
bounded below there by $c_4s^{7/2}$, for a sufficiently small
fixed $c_3$. When $|\zeta|\ge c_3\rho/2$ the square dominates
the corrections for small $r$. This proves the required bounds on
the opening and confines the adjustment to a neighbourhood of
the negative slit.

For $s<0$ write $b=|s|$. In $0\le\pm\zeta\le b/2$ use the
one-sided formula for $G_0$, denoted by $G_0^\pm$. At zero its
outward derivative equals
\[
 \pm\partial_\zeta G_0^\pm(Y,0)=
 \chi(Y,0)\{-a\lambda b^{5/2}+O(r^2 b^{3/2})\}.
\]
Here the derivative of the cutoff at zero vanishes. In the same
region $\partial_{\zeta\zeta}G_0^\pm=1+O_L(r)$.
For $b\ge Lr^2$ and $L$ large, there is a unique minimum in
the indicated interval at $\zeta=h_\pm(Y)$, satisfying
$\pm h_\pm\asymp\chi(Y,0)b^{5/2}$, with $h_\pm=0$ when
$\chi(Y,0)=0$. For $b<Lr^2$ set $h_\pm=0$, again giving the minimum.
Put $m_\pm(Y)=G_0^\pm(Y,h_\pm(Y))$.

We record the bounds, for $j=0,1,2$,
\begin{equation}\label{sf:min}
 |\nabla_Y^j h_\pm|\le C_{1411}b^{5/2-j},\qquad
 |\nabla_Y^j m_\pm|\le C_{1412} r^2 b^{4-j}.
\end{equation}
Fix $Y_0=(y_0,-b)\in B_{8r}^6$ with $b\ge Lr^2$. Write
$Y=Y_0+b\eta$, $|\eta|<1/8$, and $\zeta=b^{5/2}v$, $|v|\le C_{1413}$,
where $C_{1413}$ includes both minima. Continue each one-sided
formula smoothly across $\zeta=0$ using its own branch of the
angle near the negative axis. Put
\[
 G_b^\pm(\eta,v)=b^{-5}G_0^\pm(Y_0+b\eta,b^{5/2}v).
\]
For $b\ge4Lr^2$ the cutoff is one here and
\[
 G_b^\pm=\tfrac12\big(v\mp a\lambda(-s/b)^{5/2}\big)^2
                 +O(r^2/b)\quad\text{in } C^3 .
\]
Indeed the square $S_0$ contributes $v^2/2+O(r)$.
In the variables $(s/b,\zeta/b)$ the normal step is $b^{3/2}v$.
Taylor expansion of $q$ to first order and of $B_5$ to order
zero gives the linear and constant terms of the displayed square,
with errors $O(b^{3/2})$ and $O(b^3)$ respectively. The bounds
through five derivatives justify the same estimates after three
rescaled derivatives. Since $P_{9/2}+D_{9/2}$ vanishes at
$\zeta=0$, integration of its normal derivative gives $O(r^2/b)$
in this norm. All these errors are $O(r^2/b)$ since $b\le 8r$.

For $Lr^2\le b<4Lr^2$ the rescaled cutoff has bounded derivatives
through order three and $\|G_b^\pm\|_{C^3}=O(1)$. In both ranges the rescaled minima occur at
$v_\pm(\eta)=b^{-5/2}h_\pm(Y_0+b\eta)$, where
$\partial_{vv}G_b^\pm\ge1/2$. Differentiating
$\partial_vG_b^\pm(\eta,v_\pm(\eta))=0$ twice bounds $v_\pm$
in $C^2$, including at points where $v_\pm=0$. In the first
range $v_\pm$ differs from $\pm a\lambda(-s/b)^{5/2}$ by
$O(r^2/b)$ in $C^2$ by the same equation. Thus
$G_b^\pm(\eta,v_\pm(\eta))=O(r^2/b)$ in $C^2$ in both ranges,
using $r^2/b\ge1/(4L)$ in the second. For $b<Lr^2$ both
$h_\pm$ and $m_\pm$ vanish. Rescaling gives \eqref{sf:min}.

Choose a smooth cutoff $\kappa$ equal to one for $|v|\le1/4$
and zero for $|v|\ge1/2$, with values in $[0,1]$.
For $s<0$, set $G=0$ between the graphs, and set
$G=G_0^\pm-\kappa(\zeta/b)m_\pm$ above and below them, respectively.
Use $G_0$ elsewhere. The graphs join the zero region with zero
gradient. On the transition of $\kappa$ the correction is dominated
by the square and its second derivatives are $O(r^2 b^2)$ by
\eqref{sf:min}. Strict convexity in the normal direction gives
the stated quadratic and derivative comparisons. These definitions
give a $C^{1,1}$ function, since the one-sided second derivatives
are bounded and values and first derivatives agree on the interfaces.
They prove \eqref{sf:lap}, taking $C_{1405}$ sufficiently large.
Outside the graphs and the region between them, the change from
$S_0+V$ is $O(r^6)$, including the $O_L(r^7)$ cutoff error.
Between the graphs it is $O(r^5)$, on a region of relative volume
$O(r^{3/2})$. This proves \eqref{sf:approx}.
\end{proof}

\begin{lemma}\label{sf:linear}
Let $9/2\le b\le11/2$ and suppose $[F]_r=O(r^b)$ at small
radii, with $H_5$ fixed. For each sufficiently small $r>0$ there is
$M_r\in H^1(B_1^7)$ with zero trace on $\{s\le0,\ \zeta=0\}$
such that $\int_{B_1^7}\nabla M_r\cdot\nabla\phi=0$ for all
$\phi\in H^1_0(B_1^7)$ with zero trace on this slit. Moreover,
\begin{equation}\label{sf:improve}
 \|F(r\,\cdot)-M_r\|_{L^2(B_1)}
 \le C_{1414}r^{\min\{b+1/20,11/2\}}
 \quad\text{for small }r>0 .
\end{equation}
\end{lemma}
\begin{proof}
Take $G$ from Lemma~\ref{sf:model} at scale $r$ and put
$d=r^b$, $W=U\circ\Phi-G$. By \eqref{sf:approx} and the hypothesis
on $F$, $[W]_{8r}\le C_{1415}d$. Since $\det D\Phi=1$,
\eqref{eq:obstacle} gives $\mathcal L(U\circ\Phi)=
\ind_{\{U\circ\Phi>0\}}$ in $B_{8r}$. Subtracting the equation
for $G$ with $f_r=\ind_{\{G>0\}}-\mathcal L G$, we obtain
\begin{equation}\label{sf:W}
 \mathcal L W=\ind_{\{U\circ\Phi>0\}}-\ind_{\{G>0\}}+f_r,
 \qquad |f_r|\le C_{1404}(r^{7/2}+r^3\ind_{\{\rho<C_{1405}r^2\}})
 \quad\text{in } B_{8r}.
\end{equation}
Where the two indicators in \eqref{sf:W} differ, their
difference has the sign of $W=U\circ\Phi-G$. Thus $\mathcal L |W|\ge-|f_r|$, and testing the
equation against $W$ times a squared cutoff gives
\begin{equation}\label{sf:energy}
 \sup_{B_{5r}}|W|+r[\nabla W]_{4r}\le C_{1416}d.
\end{equation}
For details, $[f_r]_{8r}\le C_{1417}r^{7/2}$ since the narrow
tube has relative volume $O(r^2)$. The energy bound follows by
Cauchy--Schwarz and $r^2[f_r]_{8r}\le C_{1417}d$.
For the supremum return to physical coordinates, subtract the
Newtonian potential for $-\Delta$ of $|f_r|\circ\Phi^{-1}$ restricted to
$\Phi(B_{8r})$ from $|W|\circ\Phi^{-1}$ and apply the submean
inequality on balls of radius comparable to $r$. The potential
is $O(r^{11/2}+r^7\ell(r))$ since $\Phi$ is uniformly bi-Lipschitz
with determinant one. Indeed the kernel $|X|^{-5}$ has integral
$O(r^4)$ on balls of radius $r^2$, and each annulus of radius
$R\ge r^2$ meets the tube in volume at most $C_{1418}R^5r^4$.

Put $l=r^{5/4}$ and $D=d/l$. In $B_{2r}$, for $s<-2l$ and
$|\zeta|\le C_{1419}r^{5/2}$, we claim that
\begin{equation}\label{sf:strip}
 |W|\le C_{1420}(D^2+Dr^{5/2}).
\end{equation}
Here $C_{1419}$ is any fixed large constant. The two contact
sets in \eqref{sf:W} lie in $|\zeta|\le C_{1419}r^{5/2}$ with
this choice. For $G$ in the range $s<-2l$, this follows from
Lemma~\ref{sf:model} since $2l>C_{1405}r^2$ for small $r$.
For $U\circ\Phi$ use \eqref{eq:seven-gradient} with $j=3$,
$b=7/2$, which gives $|A_3|\le C_{1421}r^{5/2}$ on $K$
at this scale, as noted after \eqref{eq:slit-basic}. The graphs of $A_3$ and $A_5$
differ by $O(r^3)$.

First let $X_0=(Y_0,\zeta_0)\in B_{3r}$ be between the graphs,
with $s_0<-3l/2$. In the ball $B_L(X_0)$ with $L=l/16$ the
graphs are separated by at least $c_5 l^{5/2}$. We have
$D=o(l^{5/2})$ since $b\ge9/2$. Let $d_1=C_{1422}D$ and
$\mu=c_6d_1/L$, where $c_6>0$ is small and $C_{1422}$ is then
chosen large. Denote by $G^+$ the upper branch of $G$ extended
by zero for $\zeta\le h_+(Y)$, and by $G^-$ the lower branch
extended by zero for $\zeta\ge h_-(Y)$. Put
\[
 G_1(Y,\zeta)=G^+(Y,\zeta+d_1)+G^-(Y,\zeta-d_1).
\]
Both branches have zero gradient on their graphs, so the extensions
are $C^{1,1}$ locally and their equations have no surface measures.
The shifted positive regions remain disjoint since
$2d_1=o(l^{5/2})$. Since the coefficients
of $\mathcal L$ are independent of $\zeta$, the function
\[
 J=(1-\mu)G_1+\frac{\mu}{24}|Y-Y_0|^2
\]
is nonnegative and satisfies $\mathcal L J\le1$ in this ball.
Indeed the error $O(r^{7/2})$ in the equation for each positive
branch is absorbed by $\mu/2$ since $d/L^2\ge c_7r^3$.
In the ball we have $|\zeta|<|s|/4$ for small $r$.
Where $G>0$, let $v$ be the vertical distance to the corresponding
graph. By the derivative bounds of Lemma~\ref{sf:model},
$G_1-G\ge c_8d_1 v$ and $G\le C_{1423}v^2$.
Since $v\le 2L$, taking $c_6$ sufficiently small gives
$(1-\mu)G_1-G\ge c_8 d_1 v/2$. Where $G=0$ this lower bound
holds with $v=0$. On the sphere either $|Y-Y_0|\ge L/2$, or
$v\ge L/2$ since $r^{5/2}=o(L)$. Consequently
$J-G\ge c_9d_1L$ there. By the choice of $C_{1422}$ this
dominates $W$ by \eqref{sf:energy}. On $\{U\circ\Phi>J\}$
we have $U\circ\Phi>0$ since $J\ge0$, so
$\mathcal L(U\circ\Phi-J)=1-\mathcal L J\ge0$.
The maximum principle gives $U\circ\Phi\le J$, and evaluation
at $X_0$ gives $0\le W(X_0)\le C_{1424}D^2$.

For $X=(Y,\zeta)$ above the upper graph or below the lower one,
in the range of \eqref{sf:strip}, apply the boundary estimate
for $|W|$ near that graph. We detail the elementary barrier.
On a ball of radius $L$ centred at the graph point over $Y$ put
$v=\pm(\zeta-h_\pm(Y'))$ on the appropriate side, where $Y'$
denotes the varying coordinate. We have
$\mathcal L v=\mp\Delta_Y(g+h_\pm)$ and
$\nabla v\cdot B\nabla v=1+|\nabla_Y(g+h_\pm)|^2$.
In particular $|\mathcal L v|\le C_{1425}$ by \eqref{sf:min}.
With a fixed sufficiently large $C_{1426}$, the function
\[
 C_{1424}D^2+C_{1426}d
 \left(40\frac{v}{L}+\frac{|Y'-Y|^2}{L^2}
                  -10\frac{v^2}{L^2}\right)
\]
has $\mathcal L$ at most $-C_{1404}r^{7/2}$ for small $r$.
Indeed $0\le v\le2L$, so applying $\mathcal L$ to the parentheses
gives at most $(12-20+O(L))/L^2$, and $d/L^2\ge c_7r^3$.
On the graph the first term dominates $|W|$. On the spherical
boundary either $|Y'-Y|\ge L/2$ or $v\ge L/2$, since the graph
slopes tend to zero. Thus \eqref{sf:energy} gives the remaining
boundary comparison. Evaluating over $Y$ yields
$|W|\le C_{1427}(D^2+D|\zeta|)$ since $v\le|\zeta|$ there.
Together with the estimate between the graphs this proves
\eqref{sf:strip}. Repeating the comparison in a ball of radius $l/8$
gives $|W|\le C_{1427}(D^2+D|\zeta|)$ in the larger region
$\{|\zeta|\le l/16,\ s<-5l\}\cap B_{2r}$.

In $B_{2r}$ with $s>2l$, both functions are positive by
Lemma~\ref{sf:model} and \eqref{sf:energy}, since $l^{7/2}\gg d$.
Thus in $B_{2r}\cap\{\rho>4l\}$ every point of either contact set
lies in the strip of \eqref{sf:strip}, as $r^{5/2}=o(l)$. Set
$E=C_{1428}(D^2+Dr^{5/2})$ with $C_{1428}$ sufficiently large.
Then $E\le C_{1429}dr^{5/4}$.
Choose a smooth cutoff $\eta(\rho)$ zero up to $4l$ and one
above $5l$, with derivative bounded by $C_{1430}/l$.
Put $w_0=\eta(\rho)\big((W-E)_+-(-W-E)_+\big)$, with $\eta$ multiplying
the difference. It has zero trace on the slit by \eqref{sf:strip},
and $r[\nabla w_0]_{r}\le C_{1431}d$ by \eqref{sf:energy}
and the relative volume $O(l^2/r^2)$ of the cutoff region.

Let $M$ minimize $\int_{B_r}\nabla M\cdot B\nabla M$ among
functions in $H^1(B_r)$ of trace $w_0$ on the sphere and trace
zero on the slit. Thus $\mathcal L M=0$ off the slit. No symmetry
in $\zeta$ is imposed. By truncation $|M|\le C_{1416}d$. At points of the strip
in $B_r$ with $s<-6l$ one has
\begin{equation}\label{sf:msmall}
 |M|\le C_{1432} d|\zeta|/l .
\end{equation}
In fact on the spherical boundary near this part of the slit
$|w_0|\le C_{1427}D|\zeta|$ by the preceding graph bound
and the choice of $E$. Apply the same quadratic barrier separately
in the two half-balls of radius $l/16$ centred at $(Y,0)$,
now with $v=|\zeta|$ and without its constant term, intersecting
with $B_r$. On the part in $\partial B_r$ the linear term suffices,
on the slit the barrier is nonnegative and on the small hemisphere
it dominates the uniform bound. This proves \eqref{sf:msmall}.

For $\rho>8l$ set
\[
 Z= C_{1433}d (8l/\rho)^{1/4}\cos(\theta/3)
       + C_{1434}E+C_{1435}r^{7/2}(r^2-|X|^2).
\]
Here $\theta=\arg(s+i\zeta)\in(-\pi,\pi)$ off the slit. The first term is superharmonic for $\mathcal L$ there.
Its ordinary Laplacian is the term itself times
$(1/16-1/9)\rho^{-2}$ and the other terms in the operator
contribute a relative error $O(r)$ at this scale.
The last term absorbs the forcing in \eqref{sf:W}.
On the union of the contact sets and the slit in this region,
\eqref{sf:strip} and \eqref{sf:msmall} give $|W-M|\le C_{1434}E$.
On the outer sphere $|W-w_0|\le E$, and on $\rho=8l$ the first
term dominates the uniform bounds for $W,M$.
Comparison gives $|W-M|\le Z$ outside the tube. Equivalently one
may test the two inequalities with $(\pm(W-M)-Z)_+$, which vanish
on the slit and the contact sets. The tube itself has relative
volume $O((l/r)^2)$. Integrating the square of the first term in
the normal polar coordinates gives
\[
 [W-M]_r\le C_{1436}\bigl(d(l/r)^{1/4}+r^{11/2}\bigr).
\]

Finally let $M_0$ minimize the ordinary Dirichlet integral in
$B_r$ with trace $w_0$ on $\partial B_r$ and zero trace on the slit.
Thus $\Delta M_0=0$ off the slit. Testing the difference
of the equations with $M-M_0$, using $B-I=O(r)$ and the energy
bound furnished by $w_0$, gives
$[M-M_0]_r\le C_{1437}r d$ by Poincar\'e's inequality.
Taking $M_r=M_0(r\,\cdot)$ and using \eqref{sf:approx} and
$(l/r)^{1/4}=r^{1/16}$ proves \eqref{sf:improve}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:slitfine}]
Start with $H_5=0$. Then $[F]_r=O(r^{9/2})$ and
$[F^{\rm ev}]_r=o(r^{9/2})$, taking the even part in $\zeta$.
Indeed $P_5=P_3+H_4+O(|X|^5)$ and
$S_0=P_5\circ\Phi+O(|X|^7)$. Translation of $w=U-P_3$ by
$g(Y)$ costs $O(r^{9/2})$ by \eqref{eq:slit-basic}.
For its even component the error is $O(r^{7/2+5/4})$ in quadratic
mean by the proof of \eqref{eq:slitnext-even}, which uses only
the bound $\|g(r\,\cdot)/r\|_{C^1}=O(r)$. The shift in $H_4$
costs $O(r^5)$. Since $D_{9/2}$ is odd, \eqref{eq:slitnext}
proves both assertions.

The even part of $M_r$ in Lemma~\ref{sf:linear} has the expansion
in Lemma~\ref{lem:slit-modes}, and its odd part is harmonic by odd
reflection, so it has only integer degrees. If $[F]_r=O(r^b)$,
set $b'=\min\{b+1/20,11/2\}$. By \eqref{sf:improve},
\[
 \|M_{r/2}-M_r(\,\cdot/2)\|_{L^2(B_1)}\le C_{1438}r^{b'} .
\]
Project onto each degree $j<b'$ and divide by the radius to
power $j$. The successive differences along fixed dyadic radii
are $O(r^{b'-j})$ and hence summable. The limit vanishes for
$j<b$ by the growth bound and also at $j=9/2$ by evenness of
that mode and the improved estimate for $F^{\rm ev}$.
For a degree with vanishing limit the corresponding projection
is therefore $O(r^{b'})$. The sum of degrees $j\ge b'$ contracts
by $2^{-j_0}$ at each halving, with $j_0$ the smallest such degree.
Summing the errors from a fixed outer radius gives $O(r^{b'})$
if $j_0>b'$ and $O(r^{b'}\ell(r))$ if $j_0=b'$. Comparison
with a larger dyadic ball transfers each bound for the error in
$F$ to arbitrary radii.

Apply these estimates successively at $b=9/2+i/22$ for
$i=0,\ldots,10$. The last value gives $b'=5+1/220$.
The only possible nonzero limit is an odd harmonic quintic $H_5$,
and $[F-H_5]_r=O(r^{5+1/220})$. Use this $H_5$ in the recursion
and redefine $F$ by \eqref{sf:exp}. The graph $g$ changes by
$O(r^4)$ and $g_2$ stays fixed. In physical coordinates
$P_5$ changes by $H_5+O(r^6)$. The change in $U-P_5$ under
the graph shift costs $O(r^{13/2})$ by \eqref{eq:slit-basic},
and $H_5\circ\Phi-H_5=O(r^6)$. Thus the new $F$ satisfies
$[F]_r=O(r^{5+1/220})$. Applying the same estimates in steps of
$1/20$ up to $b'=11/2$, all limiting coefficients of smaller
degree vanish. The final geometric sum at degree $11/2$ gives
the claimed logarithm.
\end{proof}

\subsection{The parameter estimate on five-dimensional graphs}
\label{sec:slitfinish}

\begin{proposition}\label{prop:slitfinish}
On countably many pieces covering $\mathcal P\setminus\mathcal P_*$
there are $C_{1501},r_0>0$ such that
\[
 |t-t_0|\le C_{1501}r^5\ell(r)
 \quad\text{for }(x,t_0),(x',t)\text{ in the piece},\quad
 0<r=|x'-x|<r_0 .
\]
In particular $\LL^1(\pi_t\mathcal P)=0$.
\end{proposition}
\begin{proof}
The estimates in Proposition~\ref{prop:slitnext} before the
restriction to $\mathcal P_*$ apply on all of $\mathcal P$.
Keep the pieces in that proof, including their uniform bounds
in \eqref{eq:slit-cap} for $\chi=1/4$. Further bound the coefficients,
error constant and reciprocal radius of Proposition~\ref{prop:slitfine}.
For each fixed earlier point the $O(r)$ estimate following
\eqref{eq:slitnext-compare} holds for every sufficiently close
later point in the original piece. Bound that one constant and
reciprocal radius by integers as well. All these subdivisions
are countable. When reorienting the later normal,
reflect the normal coordinate in the harmonic terms, reverse the
sign of the corresponding $A_5$ and graph height, and use the
same formula for the odd correction in the new coordinates.
These changes preserve the expansion since the graph's quadratic
term changes sign. For $(x,t_0)$ and $(x',t)$ with $t\ge t_0$,
write $d=x'-x$, $r=|d|>0$ and $G_r(X)=(u^t-u^{t_0})(x'+rX)$
as in the proof of Proposition~\ref{prop:slitnext}. Let $d_y$ be
the projection of $d$ onto the five-dimensional space perpendicular
to $n,e$. By the
proof of Proposition~\ref{prop:slitnext},
\begin{equation}\label{eq:slitfinish-align}
 |n'-n|+|e''-e|+|a'-a|+|b_r|\le C_{1502}r,\qquad
 |d\cdot n|\le C_{1503}r^2,\qquad b_r=e\cdot d/r.
\end{equation}
We use estimates in $L^2$ on fixed bounded subsets of the rescaled
variables. Constants may depend on the subset.

Define the harmonic polynomial
\[
 J_r(X)=P_5'(rX)-P_5(d+rX).
\]
Then
\begin{equation}\label{eq:slitfinish-J}
 \sup_{B_A}|J_r|\le C_{1504}(A)r^{9/2}\ell(r),\qquad
 \sup_{B_A}|J_r^{\rm ev}|\le C_{1505}(A)r^{11/2}\ell(r)
 \quad\text{for each fixed }A>1 .
\end{equation}
Indeed, in Proposition~\ref{prop:slitfine} one can replace $A_5^2/2$
by $P_5$ at cost $O_A(r^7)$. The two translated leading profiles
differ by $O_A(r^{9/2})$ by \eqref{eq:slitfinish-align}, since
the graphs have height $O_A(r^2)$ and the profiles are locally
Lipschitz. All other terms besides the polynomials have $L^2(B_A)$
norm $O_A(r^{9/2})$. The increment $G_r$ itself is bounded there
by $C_{1506}(A)r^{9/2}\ell(r)$ as in the proof of
Proposition~\ref{prop:slitnext}. Subtracting the expansions and
using polynomial norm equivalence proves the first bound.
On a cap where $X\cdot n>1/2$, the sum $A_5'(rX)+A_5(d+rX)$
is at least $r/2$ for small $r$. The first bound and factorization
therefore give
\[
 \sup_{B_A}|A_5'(rX)-A_5(d+rX)|
      \le C_{1507}(A)r^{7/2}\ell(r).
\]
The sum is $O_A(r^2)$ on $L_p$ by \eqref{eq:slitfinish-align}.
This bounds the trace of $J_r$ and hence its even part as claimed.

Fix a compact subset of $\{X\cdot n>0\}$ and its reflection.
For the even part of each expansion on these sets we may use the
unshifted normal coordinate $z$ in the scaled profiles and keep
only the tangential changes of frame and translation, with error
$O(r^{11/2})$ for the explicit terms of degrees at least $7/2$.
Here are the details. For the earlier leading term the change of the
normal variable from $z$ is
$(d\cdot n-g(d_L+rY))/r$ with $Y=(y,s)$. This is $O(r)$,
independent of $z$. Its first variation multiplies the odd normal
derivative and cancels in the even part. At the later centre
$O^{-1}X=X+(v\cdot X)n-zv+O(r^2)$ with $v\in L_p$,
$|v|=O(r)$. In the rescaled graph displacement we may compute
the graph at the unrotated tangential coordinate up to an $O(r^2)$
error since the rescaled graph has slope $O(r)$. Both first
variations from the rotation are odd as well. The leading profiles
have bounded second derivatives on the indicated compact sets,
so Taylor's theorem gives error $O(r^{7/2}r^2)$. The analogous
changes in terms of degree $9/2$ and five cost at most $O(r^{11/2})$
by their bounded first derivatives away from $L_p$. Thus the odd
correction of degree $9/2$ drops out when taking even parts.
The even polynomial of degree five depends only on $a,s,z$.
Its two evaluations differ by $O(r^6)$ by
\eqref{eq:slitfinish-align}, including the shift by $b_r$.

Choose an additional tangential rotation of size $O(r)$ sending
$e$ to $e''$. Use it to identify the later term of degree $9/2$
with a mixed solution $\widetilde P_{9/2}'$ on the original slit,
again at cost $O(r^{11/2})$. In the earlier term of degree $9/2$
retain only the translation by $d_y/r$ since $b_r=O(r)$.
Finally expand the two leading profiles to first order in
$e''-e$, $a'-a$ and $b_r$. If $v_r$ is the projection of $e''-e$
on the $y$-space, then $\left|(e''-e)-v_r\right|=O(r^2)$.
We conclude from Proposition~\ref{prop:slitfine} and
\eqref{eq:slitfinish-J} that for every compact subset $K_0$
of the open upper half-space,
\begin{equation}\label{eq:slitfinish-modes}
 \begin{aligned}
 \|G_r^{\rm ev}-r^{9/2}Z_r\|_{L^2(K_0)}
    &\le C_{1508}(K_0)r^{11/2}\ell(r),\\
 Z_r(X)&=\frac{a'-a}{r}Q_{7/2}
       +\frac{7a}{2r}(v_r\cdot y-b_r)Q_{5/2}\\
 &\quad+\widetilde P_{9/2}'(X)-P_{9/2}(X+d_y/r).
 \end{aligned}
\end{equation}
Compact sets are expressed in the common coordinates at the earlier
point. All estimates on a given such set are uniform over the piece.

The functions $Z_r$ belong to a fixed finite-dimensional space of
sums of mixed solutions of degrees $9/2,7/2,5/2$.
Indeed $\mathfrak p_4=\mathfrak p_3=0$ at both points, so the
translation in the last term of \eqref{eq:slitfinish-modes} produces
only the first and second derivatives in the $y$ variables.
We claim that $\|Z_r\|_{L^2(B_1)}\le C_{1509}r\ell(r)$.
Otherwise normalize by that norm along a sequence for which its
ratio to $r\ell(r)$ tends to infinity. By finite dimensionality
a subsequence converges to a function of norm one in the same
space. By \eqref{eq:slitfinish-modes} and $G_r\ge0$, this limit
is nonnegative on the entire upper half-space. Its highest nonzero
term contradicts the sign property used in
Proposition~\ref{prop:slitnext}. This proves the claim.

Apply \eqref{eq:slitfinish-modes} on the closed ball of radius
$1/4$ centred at $n$. There $|d/r+X|\le9/4$ and
$(d/r+X)\cdot n\ge3/4-C_{1503}r>9/16$ for small $r$.
Thus the displacement from the earlier centre belongs to the
cap in \eqref{eq:slit-cap} with $\chi=1/4$, at a radius comparable
to $r$. By Lemma~\ref{lem:slit-barrier} and
$G_r^{\rm ev}\ge G_r/2$, the $L^2$ norm of $G_r^{\rm ev}$ on
this ball is bounded below by a fixed positive multiple of
$(t-t_0)r^{1/2}$. The bound on $Z_r$ and norm equivalence on
its finite-dimensional space give an upper bound of
$C_{1510}r^{11/2}\ell(r)$ by \eqref{eq:slitfinish-modes}.
This gives the stated modulus.
By Proposition~\ref{prop:slit-time} the graphs have dimension five,
so \cite[Theorem 2]{AC25} gives a null image since
$\int_0^{r_0}dr/(r\ell(r)^{1/5})=\infty$.
Proposition~\ref{prop:slitnext} handles $\mathcal P_*$.
\end{proof}

\subsection{Expansions in powers and logarithms}
\label{sec:pinning}

We give a sufficient condition for the parameter image of a
subset of a four-dimensional graph to have measure zero. The
condition involves an expansion of the even part of $U_p-P_{3,p}$
away from $L_p$. The exponents may depend on $p$.

Here we allow the full range $3<\lambda_3(p)<4$.
Fix $0<\gamma\le1$ and a piece of Corollary~\ref{cor:transfer}
with $l=3$ and $\dim \widehat T_p=4$. At $p=(x,s)$ on the piece take a
unit normal $n$ to $L_p$, and put $z=X\cdot n$,
$w_p=U_p-P_{3,p}$ and $E(r)=r^{4+\gamma}\ell(r)^4$.
Let $\mathcal C_\gamma$ consist of the pairs on that piece
satisfying the following two conditions.
\begin{enumerate}
\item There are $c_p,\rho_p>0$ such that
\begin{equation}\label{eq:pin-lower}
 \max_{\pm}(u^t-u^s)(x\pm rn)\ge c_p(t-s)r^\gamma
 \quad\text{for }s<t<1,\quad 0<r<\rho_p .
\end{equation}
\item For a finite set $D_p\subset(3,4+\gamma)$, an integer
$J_p\ge0$ and continuous functions $F_{p,\nu,j}$ on $\{z\ne0\}$,
the even part with respect to $L_p$ satisfies
\begin{equation}\label{eq:pin-expansion}
 w_p^{\rm ev}(rX)=\sum_{\nu\in D_p}\sum_{j=0}^{J_p}
 r^\nu\ell(r)^j F_{p,\nu,j}(X)+O(E(r))
 \quad\text{as }r\downarrow0
\end{equation}
uniformly on every compact subset of $\{z\ne0\}$.
\end{enumerate}
By \eqref{eq:intro-cap} the first condition holds for $\gamma=1$.
Lemma~\ref{lem:openinggain} also gives it for $\gamma=1-\eta$
with the dimensional constant in Corollary~\ref{cor:uniformopening}.

\begin{proposition}\label{prop:pinning}
For each fixed $\gamma\in(0,1]$ the parameter projection of
$\mathcal C_\gamma$ has Lebesgue outer measure zero.
\end{proposition}

\begin{proof}
Each $F_{p,\nu,j}$ is harmonic in the two open half-spaces.
Indeed $-\Delta w_p=\ind_{K_p}$ by \eqref{eq:obstacle} and
\eqref{eq:odd-square}. On any compact subset of $\{z\ne0\}$,
\eqref{eq:seven-gradient} excludes both $r^{-1}K_p$ and its
reflection for small $r$. Thus $w_p^{\rm ev}(r\,\cdot)$ is
harmonic in a neighbourhood of that compact set. Divide the expansion by the term $r^\nu\ell(r)^j$
with the smallest $\nu$ and the largest $j$ at that degree, and
pass to the limit. This proves harmonicity of the first coefficient.
Subtracting that term and repeating proves the assertion for all
coefficients. In particular all coefficients are smooth.
Moreover
\begin{equation}\label{eq:pin-odd}
 \sup_{B_r}|w_p^{\rm od}|\le C_{1601} r^4
 \quad\text{for small }r>0,
\end{equation}
where the odd part is taken across $L_p$. This and the corresponding
estimates for derivatives in the rescaled variables on compact
subsets of the two open half-spaces follow from
Lemma~\ref{lem:early-odd}.

Restrict to countably many pieces with uniform bounds on $|D_p|,J_p$,
on the constants and reciprocal radii in \eqref{eq:pin-lower}
and \eqref{eq:pin-odd}, and with $\inf D_p$ bounded away from
three. An empty set of degrees is allowed, with infimum $+\infty$.
For each integer $j\ge2$ record positive integer bounds for the
error constant and reciprocal radius in \eqref{eq:pin-expansion}
on $\{|X|\le j,\ |z|\ge1/j\}$. Add to the metric of
Section~\ref{sec:nonintegral} the product distance of these sequences
of integers, using the discrete metric with weights $2^{-j}$.
The resulting metric is separable. Along any sequence converging
to a fixed pair, each fixed compact set away from its plane has
uniform error bounds eventually, since the planes also converge.

Fix $p=(x,s)$ and let $p'=(x',t)$ with $t>s$ approach $p$ in
this metric. Write $d=x'-x$, $r=|d|$, $h=\Pi_{L_p}d/r$,
$T(X)=(u^t-u^s)(x+X)$ and $m=\max_\pm T(\pm rn)$.
For $X\cdot n>0$ let $\bar X=X-2(X\cdot n)n$ and define
\[
 g_r(k,X)=\tfrac12\big(T(d+2^k rX)+T(d+2^k r\bar X)\big)
 \quad\text{for integers }k\ge0
\]
whenever the evaluation points are in the domain.
For each $\epsilon>0$ and fixed $X$ we have
\begin{equation}\label{eq:pin-cap}
 0\le g_r(k,X)\le C_{1605}(X,\epsilon)2^{(1+\epsilon)k}m,
 \qquad g_r(0,n)\ge c_1m
\end{equation}
for all sufficiently small $2^kr$. Indeed use the cones in the
proof of \eqref{eq:mixed-M}, with first homogeneity less than
$1+\epsilon$, comparing along each axis from radius $2^kr$ to
radius $r$. Harnack chains at the larger scale connect the axial
points to the displaced points, since $|d\cdot n|=O(r^2)$ by
\eqref{eq:mixed-align}. For $k=0$ use the same chains in reverse.

We first remove the polynomials from this comparison. In the
variable $X$ put $J(X)=P_{3,p'}(rX)-P_{3,p}(d+rX)$.
The proof of \eqref{eq:mixed-compare} gives
$J^{\rm ev}=O(r^{\lambda_0+1})$ on fixed balls. The odd parts
about $L_p$ of both remainders are $O(r^4)$ there by
\eqref{eq:pin-odd}, since the rotation and normal translation
cost $O(r^{\lambda_0+1})$ by \eqref{eq:mixed-align} and
\eqref{eq:mixed-basic}. By \eqref{eq:mixed-fourth} and
\eqref{eq:mixed-M} the increment on any fixed rescaled ball
is $O(r^\omega)$ with $\omega>4$. Thus $J=O(r^4)$.
Factoring the two squares on a cap as in
\eqref{eq:mixed-compare}, we obtain a bound of order $r^3$
on the difference of the two $A_3$ polynomials throughout each
fixed ball. Their sum on $L_p$ is $O(r^2)$, so the trace of
$J$ there is $O(r^5)$. Since $J$ is harmonic and has bounded
degree, $J^{\rm ev}=O(r^5)$ on each fixed ball.

At the earlier point the normal displacement in $d/r$ is $O(r)$.
By \eqref{eq:pin-odd}, shifting the odd part and then averaging
costs $O(r^5)$ on compact subsets away from the plane. For the
even part the linear term in the normal shift cancels, and the
error is $O(r^{\lambda_0+2})$ by interior harmonic estimates and
\eqref{eq:mixed-basic}. At the later point the contribution of
the odd part to the same average is $O(r^5)$, since reflection
across $L_{p'}$ differs by $O(r)$ from reflection across $L_p$
on fixed compact sets. We retain the two evaluations of the
later even part at $X$ and $\bar X$.

Write $a=2^k$. For a real $\nu$ define
\[
 H_{\nu,r}(k,X)=r^\nu\sum_{j=0}^{J_p}
       \big(\ell(r)-k\log2\big)^j F_{p,\nu,j}(X)
 \quad\text{if }\nu\in D_p,
\]
and take $H_{\nu,r}=0$ otherwise. Applying \eqref{eq:pin-expansion}
at radius $ar$ at both points gives
\begin{equation}\label{eq:pin-comparison}
 g_r(k,X)=\sum_{\nu\in D_{p'}} a^\nu c_{\nu,r}(k,X)
          -\sum_{\nu\in D_p}a^\nu H_{\nu,r}(k,X+h/a)
          +O_{k,X}(E(r)).
\end{equation}
In fact
\[
 c_{\nu,r}(k,X)=\frac{r^\nu}{2}
   \sum_{j=0}^{J_{p'}}(\ell(r)-k\log2)^j
    \big(F_{p',\nu,j}(X)+F_{p',\nu,j}(\bar X)\big).
\]
For each fixed $k,X$ the evaluations lie on the compact sets
used in the localization once $r$ is small. The errors of order
$r^5$ are absorbed in $E(r)$ since $\gamma\le1$. In particular
$c_{\nu,r}$ is polynomial in $k$ of degree at most $J_{p'}$,
even when the later plane varies.

Here is the cancellation needed for terms whose degrees differ
by one. Put
\[
 D=(D_p\cap(3,4])\cup\{\nu-1:\nu\in D_p,\ \nu>4\}.
\]
For $\lambda\in D$ let $P=H_{\lambda,r}(k,\cdot)$ and
$Q=H_{\lambda+1,r}(k,\cdot)$, suppressing $k$ in the notation
for these polynomials and their derivatives. Write $\partial_h=h\cdot\nabla$ and set
\[
 A_{\lambda,r}=\partial_h P+\tfrac12\partial_h^2Q,\qquad
 B_{\lambda,r}=\partial_h^2 P,\qquad
 C_{\lambda,r}=\partial_h^3 Q .
\]
Grouping the two terms of degrees $\lambda,\lambda+1$ in the
second sum in \eqref{eq:pin-comparison}, Taylor's formula gives
\begin{align}
 &a^\lambda P(X+h/a)+a^{\lambda+1}Q(X+h/a)\notag\\
 &\quad=a^{\lambda+1}Q(X)+a^\lambda(P+\partial_h Q)(X)
       +a^{\lambda-1}A_{\lambda,r}(X)\notag\\
 &\qquad\quad +a^{\lambda-2}\int_0^1
 \left((1-v)B_{\lambda,r}
       +\tfrac12(1-v)^2 C_{\lambda,r}\right)(X+vh/a)\,dv .
 \label{eq:pin-taylor}
\end{align}
All three coefficient functions belong to a single finite-dimensional
space of polynomials in $k$ of degree at most $J_p$ whose
coefficients are in the span of the derivatives through order three
of the finitely many $F_{p,\nu,j}$ on $X\cdot n>0$. Fix any norm
$\|\cdot\|_*$ on that space and let
\[
 N_r=m+\sum_{\lambda\in D}
   \big(\|A_{\lambda,r}\|_*+\|B_{\lambda,r}\|_*+\|C_{\lambda,r}\|_*\big).
\]

Suppose there is a sequence with $m/E(r)\to\infty$.
Pass to a subsequence on which $h$ tends to $h_0$ and
$A_{\lambda,r},B_{\lambda,r},C_{\lambda,r}$ divided by $N_r$
converge to $A_\lambda,B_\lambda,C_\lambda$ in that space,
hence coefficientwise with smooth convergence on compact subsets. In particular
\begin{equation}\label{eq:pin-identity}
 \partial_{h_0}A_\lambda=B_\lambda+\tfrac12 C_\lambda .
\end{equation}
Pass to a further subsequence on which both $J_{p'}$ and
$|D_{p'}|$ are fixed and the elements of $D_{p'}$, listed in
increasing order, converge. For any fixed $X$ take a further subsequence so
that $g_r(k,X)/N_r$ converges for every integer $k\ge0$.
By \eqref{eq:pin-cap} its limit $g(k,X)$ is $O_X(2^{(1+\epsilon)k})$,
where we take $\epsilon>0$ so small that $1+\epsilon<\lambda-2$
for every $\lambda\in D$ and $1+\epsilon<2$.

Let $S$ be the shift $(Sf)(k)=f(k+1)$. Apply to
\eqref{eq:pin-comparison}, after division by $N_r$, the operator
\[
 \mathcal R_r(S)=
 \prod_{\nu\in D_{p'}}(I-2^{-\nu}S)^{J_{p'}+1}
 \prod_{\lambda\in D}
 \left((I-2^{-\lambda}S)(I-2^{-\lambda-1}S)\right)^{J_p+1}.
\]
For a polynomial $P_0(k)$, the factor $I-2^{-\nu}S$ sends
$2^{k\nu}P_0(k)$ to $2^{k\nu}(P_0(k)-P_0(k+1))$. Thus
$\mathcal R_r(S)$ annihilates the first sum in
\eqref{eq:pin-comparison} and the first two terms on the right
of \eqref{eq:pin-taylor}. Its coefficients converge to those of
a polynomial $\mathcal R$ whose roots all exceed $2^3$.
For each fixed $k$ the operator uses only finitely many shifts,
with bounded coefficients. Thus the normalized error tends to
zero since $E(r)/N_r\le E(r)/m\to0$.
In the limiting equation the integrals in
\eqref{eq:pin-taylor} can be replaced by
$B_\lambda(k,X)/2+C_\lambda(k,X)/6$ with an error bounded by
$C_{1606}(X)(1+k)^{J_p}/a$. This follows from the first derivative
bound on the finitely many coefficient functions along
$X+[0,1]h_0$, a compact subset of the upper half-space.
After multiplication by $a^{\lambda-2}$ this error is
$O_X((1+k)^{J_p}2^k)$, since $\lambda\le4$. The same bound holds
after applying $\mathcal R(S)$.

The exponents $\lambda-1\in(2,3]$ and $\lambda-2\in(1,2]$,
$\lambda\in D$, are all distinct. For a polynomial $P_0(k)$
and an exponent $d$ in this list, application of $\mathcal R(S)$
to $2^{kd}P_0(k)$ multiplies its leading polynomial coefficient
by $\mathcal R(2^d)\ne0$. By the growth estimate on $g$, the sum
of all these exponential terms after applying $\mathcal R(S)$ is
$O_X(2^{(1+\epsilon)k})$. Dividing by the largest exponential and
letting $k\to\infty$ shows that the corresponding polynomial
vanishes identically. Descending through the list proves
\[
 A_\lambda(k,X)=0,\qquad B_\lambda(k,X)/2+C_\lambda(k,X)/6=0
 \quad\text{for }\lambda\in D .
\]
The subsequence used to obtain $g$ may depend on $X$, but these
coefficient functions were fixed independently of $X$. Hence
the identities hold throughout the upper half-space. By
\eqref{eq:pin-identity} we also have $B_\lambda+C_\lambda/2=0$,
so $B_\lambda=C_\lambda=0$ for every $\lambda$. Thus the full
integrals in the limiting equation vanish at every $k$.

We conclude that $\mathcal R(S)g=0$. Each factor $I-2^{-\nu}S$
is invertible by the geometric series on sequences with finite
norm $\sup_{k\ge0}2^{-(1+\epsilon)k}|g(k)|$, since $\nu>3$.
Thus $g=0$. Take $X=n$ in \eqref{eq:pin-cap}. We obtain
$m/N_r\to0$ along the selected subsequence, although all the
other terms defining $N_r$ are $o(N_r)$. This contradiction proves
$m\le C_{1608}(p)E(r)$ in a neighbourhood of $p$ in the enlarged
metric for later pairs.

By \eqref{eq:pin-lower} we have
$t-s\le C_{1607}(p)r^4\ell(r)^4$ there. Bound these constants
from above and the neighbourhood radii from below on countably
many pieces, then divide each piece into countably many sets of
smaller diameter in the enlarged metric. Ordering each pair by
its parameters gives this modulus throughout each set. The
four-dimensional graph parametrizations of Corollary~\ref{cor:transfer}
and Theorem~\ref{lem:slice} with $d=k=4$ prove the assertion.
\end{proof}

\section{Homogeneous solutions in three variables}
\label{sec:three-dimensional}

\subsection{The set of degrees}

Recall that $\mathfrak L$ consists of the positive degrees of
nonzero homogeneous solutions of \eqref{eq:signorini} in $\R^3$
with thin plane $\{z=0\}$, even in $z$. We prove that
$\mathfrak L$ is finite in each bounded interval.
The difficulty is that different endpoints of the contact arcs
can approach the same point of the equator. We separate the
different scales by half-annuli. On each half-annulus, separation
of variables gives an explicit dependence on the ratio of the radii.

We use the o-minimality theorem of van den Dries, Macintyre and
Marker \cite[Corollary 5.13]{DMM94}. A subset of $\R$ definable with real parameters in
the real field with restricted analytic functions and the exponential
function is a finite union of intervals and points. Here a restricted
analytic function is the restriction to a closed box of a function
analytic on a neighbourhood of the box, extended by zero outside.
We denote this structure by $\R_{\mathrm{an},\exp}$ and
allow real parameters in all definitions.
In particular finite systems of equations and inequalities involving
restricted analytic functions, square roots and logarithms on
their domains define such sets, as do coordinate projections.

\begin{lemma}\label{lem:crit}
Let $D\subset\R^d\times\R$ be open and definable in
$\R_{\mathrm{an},\exp}$, and write its points as $(p,\mu)$.
Let $G:D\to\R$ be real analytic and
suppose that $G$ and its first derivatives are definable in
the same structure. The values of $\mu$ at points where
\[
 G=0,\qquad \partial_p G=0,\qquad \partial_\mu G\ne0
\]
form a finite set.
\end{lemma}
\begin{proof}
This set is definable by projection. By the implicit function
theorem, near each such point $G=0$ is a graph $\mu=g(p)$ with
$g$ analytic. At the point in question,
$\partial_p g=-\partial_p G/\partial_\mu G=0$. A countable subcover
therefore places all the indicated values of $\mu$ among the
critical values of countably many such functions $g$.
By Sard's theorem \cite{Sard42}, the critical values of each
$g$ form a Lebesgue null set. The indicated values of $\mu$
therefore form a definable null subset of $\R$, which is finite
by \cite[Corollary~5.13]{DMM94}.
\end{proof}

Let $S_+=\mathbb S^2\cap\{z>0\}$, $C=\partial S_+$ and let
$\nu$ be the outer conormal. Write $\nabla_S$ for the spherical
gradient. Let $q$ be a nonzero even solution of \eqref{eq:signorini}
in $\R^3$ with $L=\{z=0\}$, homogeneous of degree $\lambda>0$.
Put $u=q|_{S_+}$ and
$\Lambda=\lambda(\lambda+1)$. By \cite{AC06}, $u$ and its first
derivatives are continuous up to $C$. The spherical equation and
the Signorini conditions give
\begin{equation}\label{eq:count-stationary}
 \begin{gathered}
 \int_{S_+}(\nabla_Su\cdot\nabla_Sv-\Lambda uv)
     =\int_C v\partial_\nu u
       \quad\text{for }v\in H^1(S_+),\\
 u\ge0,\qquad \partial_\nu u\ge0,\qquad u\partial_\nu u=0
       \quad\text{on } C .
 \end{gathered}
\end{equation}
If $u=0$ on all of $C$, odd reflection gives a spherical harmonic.
If $\partial_\nu u=0$ on all of $C$, even reflection does so.
In either case $\lambda$ is an integer. In the other cases the zero set and the positivity set
of the trace both contain open arcs.

\begin{lemma}\label{lem:finite-arcs}
For each $M>0$, the number of connected components of
$\{u>0\}\cap C$ is bounded uniformly for $u=q|_{S_+}$,
where $q$ ranges over the nonzero even solutions of
\eqref{eq:signorini} in $\R^3$ with $L=\{z=0\}$, homogeneous
of degree $0<\lambda\le M$.
\end{lemma}
\begin{proof}
Suppose the trace has a zero. Choose any $n$ distinct positive arcs,
each a component of $\{u>0\}\cap C$. On each arc there are two
points, in order of increasing angle, at which the angular derivative
is respectively positive and negative. Indeed the trace is positive
between its zero endpoint values. Write $R_h$ for rotation through
$h$ about the $z$-axis. For small $h>0$, the function
$w=u\circ R_h-u$ has alternating strict signs at these $2n$ points.
By \eqref{eq:count-stationary} it satisfies
$-\Delta_S w=\Lambda w$ in $S_+$. On $C$ complementarity gives
$w\partial_\nu w=-(u\circ R_h)\partial_\nu u
-u(\partial_\nu u\circ R_h)\le0$.

Each nodal domain of $w$ gives a test function of Neumann Rayleigh
quotient at most $\Lambda$, by extending $w$ from that domain by
zero. To justify the test on a positive component, first truncate
to $(w-\epsilon)_+$ there, extended by zero, and let
$\epsilon\downarrow0$ in the weak identity. The truncations belong
to $H^1$ since they vanish near the interior boundary of the
component and have gradients bounded by $|\nabla_S w|$.
For a negative component use $-w$. These tests have disjoint
supports up to their zero sets, and the same upper bound holds
on their span. The variational principle therefore bounds the
number of nodal domains by the number of Neumann eigenvalues
at most $M(M+1)$, counted with multiplicity.

The $2n$ marked points lie in the closures of at least $n+1$
distinct nodal domains. This is the noncrossing partition bound
of Hur, Johnson and Martin~\cite[Lemma~3.5 and the proof of
Theorem~4.1]{HJM17}. For a direct proof, identify the closed
hemisphere with a closed disk. Group the
points by their adjacent nodal domains. Two groups cannot interlace
on the circle, since paths in the two domains joining alternating
endpoints would intersect. In each group join consecutive points
in their linear order from a fixed cut by straight chords. These
chords are disjoint except for common endpoints and form a forest.
Each chord connects points of the same sign. By boundary
intervals we mean the arcs between consecutive marked points.
If there are $N$ groups, there are $2n-N$ chords and $2n-N+1$
regions. Each region contains at least one boundary interval in
its boundary, since the forest has no cycles. Each has an even
number of such intervals, since the sign changes on traversing
a boundary interval and is preserved along a chord. Thus
$2n-N+1\le n$, proving the assertion.
\end{proof}

In consequence the contact set on $C$ consists of finitely many
closed arcs and isolated points. At an isolated zero the continuous
conormal derivative vanishes. We prescribe zero Dirichlet data on
the nondegenerate closed arcs and zero Neumann data on their
complement, including the isolated zeros. We call the endpoints
of the nondegenerate contact arcs the transition points.
Taking $v\in H^1(S_+)$ with zero trace on the nondegenerate
contact arcs in \eqref{eq:count-stationary} gives the weak
form of $-\Delta_S u=\Lambda u$ with these mixed conditions.

\subsection{The quadratic form on a half-annulus}

Fix $M>0$ and take $-1<\mu<M(M+1)+1$.
For $v\in H^1(S_+;\R)$ put
\[
 \mathcal E_\mu(v)=\int_{S_+} (|\nabla_S v|^2-\mu v^2).
\]
Use a complex stereographic coordinate $Z$ in which $S_+$ is the
upper half-plane and $C$ is the extended real line. With the origin
at angle $\theta_0$ the boundary coordinate is
$\tan((\theta-\theta_0)/2)$. The round metric is
$4|dZ|^2/(1+|Z|^2)^2$. For $0<a<b$ let
$\mathcal A_{a,b}=\{a<|Z|<b,\ \operatorname{Im}Z>0\}$.
On each straight side prescribe either zero Dirichlet or zero
Neumann data. In angular coordinates $0<\theta<\pi$, let
$\varphi_m$ be the real orthonormal eigenfunctions of
$-d^2/d\theta^2$ with these boundary conditions, with eigenvalues
$m^2$. The indices are $1,2,\ldots$ for two Dirichlet sides,
$0,1,\ldots$ for two Neumann sides and $1/2,3/2,\ldots$ otherwise.
Use the trace space $\mathcal X_{\rm tr}$ with squared norm
$\sum_m(1+m)|x_m|^2$ in this basis.

For traces $x,y\in\mathcal X_{\rm tr}$ on the inner and outer semicircles,
respectively, let $\mathcal Q_{a,b,\mu}(x,y)$ be the integral
of $|\nabla_S v|^2-\mu v^2$ on $\mathcal A_{a,b}$ for the weak
solution $v$ of $(-\Delta_S-\mu)v=0$ with these traces and the
prescribed conditions on the straight sides. To prove existence
and uniqueness, choose $b$ so that $(M(M+1)+1)b^2<1/2$. For a
radial coefficient $v$ with $v(b)=0$, Cauchy--Schwarz gives
\[
 \int_a^b r|v(r)|^2\,dr
 \le \int_a^b r\log(b/r)\,dr\int_a^b r|v'(r)|^2\,dr
 \le \frac{b^2}4\int_a^b r|v'(r)|^2\,dr .
\]
Since the spherical area density is at most four, the quadratic
form on functions with zero trace at both ends controls half
the Dirichlet integral. The same inequality controls the $L^2$
norm. Thus the Lax--Milgram theorem applies after extension of
the end traces. In the cylinder
coordinate $\log r$, extensions of each end trace are obtained by
multiplying its $m$th coefficient by $e^{-m d}$ and a smooth
cutoff, where $d$ is distance in this coordinate from that end.
The resulting squared $H^1$ norm on the cylinder is bounded by
a constant times the squared trace norm, for each fixed cylinder.
Conversely, on any collar of fixed positive width, traces of
$H^1$ functions satisfying the prescribed Dirichlet conditions
belong to $\mathcal X_{\rm tr}$. This follows by applying
\[
 (1+m)|v(0)|^2\le C_{2301}\int_0^l
       (|v'|^2+(1+m)^2|v|^2)\,dt
\]
on a collar of width $l>0$ and summing over the angular modes.
For this inequality average the fundamental theorem of calculus
on $[0,\min\{l,(1+m)^{-1}\}]$.

Put $s=a/b$ and define
\begin{equation}\label{eq:finite-extra}
 \tau=\sqrt{s},\qquad \chi=s^2\log(1/s),\qquad
 \sigma=1/\log(1/s) \quad\text{for }0<s<1 .
\end{equation}

\begin{lemma}\label{lem:finite-annulus}
For $b$ and $s$ sufficiently small, the form
$\mathcal Q_{a,b,\mu}$ is the restriction of a real analytic
family of bounded quadratic forms on $\mathcal X_{\rm tr}\times\mathcal X_{\rm tr}$
in the independent variables $(b,\tau,\chi,\sigma,\mu)$ near
$(0,0,0,0,\mu_0)$ for each $\mu_0\in[0,M(M+1)]$.
At $\tau=\chi=\sigma=0$ and sufficiently small $b\ge0$ the form
is nonnegative on the modes $m>0$.
\end{lemma}
\begin{proof}
The radial equation for index $m$ is
\[
 r^2h''+rh'+\left(\frac{4\mu r^2}{(1+r^2)^2}-m^2\right)h=0
 \quad\text{for }a<r<b .
\]
Let $h_m(r)=r^m A_m(r^2)$ be its solution regular at zero with
$A_m(0)=1$. For $A_m(t)=\sum_{j\ge0}A_{mj}t^j$ the recurrence is
\[
 j(j+m) A_{mj}
   =-\mu\sum_{k=1}^j(-1)^{k-1}k A_{m,j-k}
 \quad\text{for }j\ge1 .
\]
For complex $\mu$ in a bounded neighbourhood of $[0,M(M+1)]$,
choose $B>1$ so large that
$|\mu|\sum_{k\ge1}kB^{-k}\le1$ throughout. Induction gives
$|A_{mj}|\le B^j$. Thus on a smaller fixed complex disk each
$A_m$ is analytic, uniformly bounded and bounded away from zero.
The coefficients $c_{mj}$ of $A_m(t)^{-2}=\sum_{j\ge0}c_{mj}t^j$
satisfy $|c_{mj}|\le C_{2302}B_1^j$ for fixed $B_1>1$.

Write $D_m(r)=rh_m'(r)/h_m(r)=m+2r^2 A_m'(r^2)/A_m(r^2)$.
For real $\mu$ and small $b$ the functions $h_m$ are positive.
On writing a radial coefficient as $h_m v$ and integrating by
parts, its energy is the difference of the endpoint terms
$D_m(r)(h_m v)^2$ plus $\int_a^b r h_m^2|v'|^2\,dr$.
For the radial solution $h_m v$ with values $x_m$ at $a$ and
$y_m$ at $b$, the radial equation gives $(rh_m^2v')'=0$.
Integrating $v'$ from $a$ to $b$ gives
$rh_m^2v'=(v(b)-v(a))/\int_a^b(dr/(rh_m^2))$.
Substituting $v(a)=x_m/h_m(a)$ and $v(b)=y_m/h_m(b)$ gives
the contribution of the $m$th mode
\begin{equation}\label{eq:finite-mode}
 D_m(b)y_m^2-D_m(a)x_m^2+
 \frac{(x_m/A_m(a^2)-s^m y_m/A_m(b^2))^2}{J_m},
 \qquad J_m=a^{2m}\int_a^b\frac{dr}{r h_m(r)^2}.
\end{equation}
Integrating the power series gives
\begin{equation}\label{eq:finite-J}
 J_m=\sum_{j\ne m} c_{mj} b^{2j}
           \frac{s^{2j}-s^{2m}}{2m-2j}
       +c_{mm} b^{2m}s^{2m}\log(1/s),
\end{equation}
where the last term is present only for integral $m$ and the sum
ranges over nonnegative integers $j$.

For $m>0$ replace $s$ by $\tau^2$ and, for integral $m$, write
$s^{2m}\log(1/s)=\tau^{4m-4}\chi$. The expression for $mJ_m$
is analytic and uniformly close to $1/2$ in a sufficiently small
complex polydisk about zero in $(b,\tau,\chi)$. Indeed the $j=0$
term is $(1-\tau^{4m})/2$, and
$|m/(m-j)|\le1+2j$ for $j\ne m$. The coefficient bound above
therefore controls the remaining series by a convergent geometric
series with a linear factor in $j$. The resonance term is bounded
by $C_{2302}mB_1^m |b|^{2m}|\chi|$ for $|\tau|\le1$.
For $m=0$ the reciprocal is
\[
 J_0^{-1}=\sigma
 \left(1+\sigma\sum_{j\ge1}c_{0j}b^{2j}
            \frac{1-\tau^{4j}}{2j}\right)^{-1}.
\]
Shrink the common polydisk until $|mJ_m-1/2|<1/4$ for all
$m>0$ and the sum multiplied by $\sigma$ in the parentheses
has modulus less than $1/2$. Then $|J_m^{-1}|\le4m$ for $m>0$
and $|J_0^{-1}|\le2|\sigma|$. Here and below the zero mode
occurs only for two Neumann sides. In \eqref{eq:finite-mode}
we use $a=b\tau^2$ and $s^m=\tau^{2m}$, with $2m$ integral.
In the coordinates $(\sqrt{1+m}\,x_m,\sqrt{1+m}\,y_m)$ the
matrices of the resulting bilinear forms are therefore
holomorphic and uniformly bounded. The norm of their direct
sum is the supremum of the matrix norms. Cauchy's estimates
on the common polydisk give convergence of the Taylor series
in this norm on every smaller concentric polydisk.

At $\tau=\chi=\sigma=0$ the zero mode contributes just
$D_0(b)y_0^2$. For $m>0$ we have $J_m^{-1}=2m$ there, and
\eqref{eq:finite-mode} reduces to $mx_m^2+D_m(b)y_m^2$.
Since $D_m(b)=m+O(b^2)$ uniformly and $m\ge1/2$, this is at
least $m(x_m^2+y_m^2)/2$ for small real $b$.
\end{proof}

\subsection{Variation of the transition points}

\begin{proposition}\label{prop:degrees}
For every $M>0$ the set $\mathfrak L\cap(0,M]$ is finite.
\end{proposition}
\begin{proof}
Suppose there is a sequence of distinct nonintegral degrees
$\lambda_i\in\mathfrak L\cap(0,M]$. For each $i$ choose a
homogeneous Signorini solution $q_i$ of degree $\lambda_i$ as in
the definition of $\mathfrak L$, and put $u_i=q_i|_{S_+}$.
Pass to a subsequence
so that $\mu_i=\lambda_i(\lambda_i+1)$ converges to $\mu_0$.
By Lemma~\ref{lem:finite-arcs} we can assume the number of
transition points is fixed and positive, and the types of the
successive arcs are fixed. Pass to a further subsequence on which
the transition points converge and choose an angular cut away
from their limits. Suppressing the sequence index $i$, denote
the angles of the transition points in increasing order from
this cut by $\theta_1,\ldots,\theta_k$.

\paragraph{The choice of radii.}
Let $*$ be a formal root carrying the full ordered list of
indices, with $\theta_*=0$ and $\delta_*=1$. At a node $P$
with origin $\theta_P$ and scale $\delta_P$, pass to a
subsequence on which all the positions
$(\theta_j-\theta_P)/\delta_P$ in its list converge. Each
maximal consecutive group with equal limiting position gives
a child $J$ of $P$. We distinguish a child from its parent
even when the two carry the same list. This occurs at the
root if all the angles coalesce.

Let $\theta_J$ be the first angle of $J$ and put
$d_J=(\theta_J-\theta_P)/\delta_P$. A singleton is a leaf.
For a child with at least two indices let $\delta_J$ be the
last angle minus the first and put $t_J=\delta_J/\delta_P$.
Then $t_J\to0$. Repeating the construction on $J$, we now
have normalized first and last positions zero and one.
Consequently every such node splits into strictly shorter
lists. The construction terminates after finitely many steps.

For each nonsingleton group $J$ obtained in a step with list $P$,
let $Z_J$ be the stereographic coordinate with origin at $\theta_J$.
Separate $J$ from the other points in $P$ by the half-annulus
\[
 a_J<|Z_J|<b_J,\qquad
 a_J=2\delta_J,\qquad b_J=\epsilon\delta_P .
\]
Here $\epsilon>0$ is fixed and small. All the points of $J$ are
in $|Z_J|<2\delta_J$, since their angular distance from $\theta_J$
is at most $\delta_J$. The distinct limiting positions at each
step and the finiteness of the construction allow us to choose
$\epsilon$ so that the outer half-disks at that step have disjoint
closures inside the current piece, relative to the closed upper
hemisphere, and avoid its singleton points. This holds for all
large indices. We also require $\epsilon$ to be small enough for
Lemma~\ref{lem:finite-annulus}. The ratio $a_J/b_J=2t_J/\epsilon$
tends to zero. Thus each half-annulus has a fixed boundary condition
on each straight side. The half-annuli from all steps have disjoint
interiors.

\paragraph{The remaining domains.}
The initial domain is the upper hemisphere with the outer
half-disks of the first step removed. At every later step use
$W=Z_P/\delta_P$ on the piece for $P$. Its domain is the
half-disk $|W|<2$, $\operatorname{Im}W>0$, with the next outer
half-disks removed. All these domains have nondegenerate limits.
Let $p$ consist of $d_J$ for every child $J$ and $t_J$ for every
nonsingleton child. Write $p_i$ for these parameters in the
$i$th configuration and $p_0$ for their limit. We vary the
coordinates of $p$ independently near $p_0$, subject to $t_J>0$,
and reconstruct centres and scales by
\[
 \theta_J=\theta_P+\delta_P d_J,\qquad
 \delta_J=\delta_P t_J
 \quad\text{for nonsingleton }J .
\]
For a singleton use the first formula only. In these independent
variations the centres and scales are auxiliary parameters.
The actual angles are the positions of the leaves. Indeed, in
the coordinates of any nonroot node the position of a descendant
leaf is obtained by composing the affine maps $z\mapsto d_J+t_Jz$
along its path, starting with the last $d_J$. These expressions
extend continuously to $p_0$, where each lies in $[0,1]$.
In a small box they all belong to $(-1,2)$. In particular,
$|\tan(\delta_J z/2)|/\delta_J<3/2$ for each such position $z$
and small positive $\delta_J$. Thus the leaves lie strictly
inside the inner semicircle of their group. At every level
distinct children have separated limiting positions. By
shrinking the box we preserve their order and the separation
of the outer half-disks from one another and from the singletons.
We also impose $0<t_J<\epsilon/4$. This gives an open parameter
domain in which every coordinate admits variations of both signs.

We describe the identifications with the fixed limiting domains.
On a later piece, an outer semicircle at the next step, with
parameter $0\le\alpha\le\pi$, has equation
\begin{equation}\label{eq:finite-circle}
 W=\frac{\delta_P^{-1}\tan(\delta_P d_J/2)+
               \epsilon e^{{\rm i}\alpha}}
          {1-\delta_P\epsilon e^{{\rm i}\alpha}
                       \tan(\delta_P d_J/2)} .
\end{equation}
This follows from the change of stereographic coordinates, a
real M\"obius transformation determined by its values on the
equator. The expression is analytic at $\delta_P=0$ with the
removable quotient interpreted as $d_J/2$. The same formula with
$\epsilon e^{{\rm i}\alpha}$ replaced by $V$ gives the collar
map from $V=Z_J/\delta_P$ to $W$. For a singleton on this piece
use $V=0$ in the formula. On the initial piece the angle of each
child is $d_J$ in the chosen angular cut. Use rotations about the
$z$-axis from the limiting angle to $d_J$ in each neighbourhood.
This construction works also at the pole of any fixed boundary
stereographic chart.

In disjoint collars of the limiting semicircles compose the new
collar map with the inverse limiting map, so that $\alpha$ is
preserved on each interface. On the later pieces use translations
in the $W$ coordinate in disjoint neighbourhoods of the singleton points.
In fixed real analytic local coordinates with the equator straight, multiply
the displacements of these maps from the identity by smooth
cutoffs equal to one on smaller neighbourhoods. The maps preserve
the real boundary. Extended by the identity, they are
diffeomorphisms for parameters sufficiently close to $p_0$, since
they are small $C^1$ perturbations of the identity. They carry each
limiting domain and its Dirichlet portions to the required ones.
Their dependence on $p$ is real analytic in $W^{1,\infty}$ by
\eqref{eq:finite-circle} and the fixed cutoffs. In dimension two
the conformal factor of the metric cancels from the Dirichlet
integral before the pullback. In conformal coordinates the matrix
for the pulled back integral under a map $\Phi_p$ is
\[
 |\det D\Phi_p|\,(D\Phi_p)^{-1}(D\Phi_p)^{-\mathsf T}.
\]
This matrix is analytic in $p$ with values in $L^\infty$ and
uniformly elliptic, including at the limiting parameters, since
$D\Phi_p$ is close to the identity. For the integral of the square, the density on a later piece
before pullback is
\[
 \frac{4\delta_P^2}{(1+\delta_P^2 |W|^2)^2}.
\]
It is analytic even at $\delta_P=0$.

\paragraph{Elimination of the half-annuli.}
Let $H$ be the real Hilbert direct sum over the fixed domains
of the $H^1$ spaces with zero trace on the designated Dirichlet
portions, with the sum of the $H^1$ inner products. The traces
on each interface, parametrized by $\alpha$, are bounded in
the space $\mathcal X_{\rm tr}$ for that half-annulus. Indeed each fixed
interface has a collar of positive width with the same side
conditions, so the preceding trace estimate applies. The angular
coordinates on the two sides match those of the intervening
half-annulus by construction.

For $p$ in the open parameter domain with $t_J>0$, define
$L(p,\mu)$ on $H$ by the following symmetric form. Sum the pullbacks of
$\mathcal E_\mu$ on the remaining pieces and add the forms
$\mathcal Q_{a_J,b_J,\mu}$ of the two corresponding traces
over all the half-annuli. Use the $H$ inner product to represent
the form by a bounded self-adjoint operator. By
Lemma~\ref{lem:finite-annulus}, $L$ is the restriction of an
operator-valued real analytic map in $(p,\mu)$ and, for each
$J$, three additional variables from \eqref{eq:finite-extra}
with $s=2t_J/\epsilon$. All these additional variables tend to
zero. The outer radius $b_J$ is $\epsilon$ for children of $*$
and tends to zero at all later steps. We choose $\epsilon$ inside
the common interval of analyticity in Lemma~\ref{lem:finite-annulus}.
Let $L_0$ be the value of the extended operator at $(p_0,\mu_0)$
with the three extra variables for each half-annulus set to zero.

The operator $L_0$ is a compact perturbation of a coercive operator.
To see this, add the unweighted squared $L^2$ norm on each
fixed domain to the sum of the uniformly elliptic Dirichlet
integrals. Include also all the terms for $m>0$, which are
nonnegative by Lemma~\ref{lem:finite-annulus}. The resulting
form is coercive on $H$. The difference from $L_0$ consists of
mass terms and finitely many zero-mode terms. The former are
compact by the compact embeddings into $L^2$ on the fixed
Lipschitz domains, and the latter have finite rank.

Let $v_i\in H$ be the vector obtained from the restrictions of
$u_i$ to the remaining pieces at $p_i$, with the above pullbacks.
This vector is nonzero by interior unique continuation. Rescale
$u_i$ by a positive factor to have $\|v_i\|_H=1$.
On each half-annulus $u_i$ is the unique weak solution of
$(-\Delta_S-\mu_i)u_i=0$ with its two end traces and the prescribed
side conditions. We claim that \eqref{eq:count-stationary} implies
\begin{equation}\label{eq:finite-stat}
 L(p_i,\mu_i)v_i=0,\qquad
 \partial_p\langle L(p_i,\mu_i)v_i,v_i\rangle_H=0,\qquad
 \partial_\mu\langle L(p_i,\mu_i)v_i,v_i\rangle_H
          =-\int_{S_+}u_i^2<0 .
\end{equation}
To prove the first identity, transport a test vector in $H$ to
the pieces at $p_i$ and join its traces on each half-annulus by
the weak solution $v$ of $(-\Delta_S-\mu_i)v=0$ with these
end traces and the same homogeneous Dirichlet or Neumann
condition as $u_i$ on each straight side. The traces agree across each interface, so the
resulting function belongs to $H^1(S_+)$. It vanishes on the
contact arcs, while $\partial_\nu u_i=0$ on their complement. Hence the
boundary integral in \eqref{eq:count-stationary} vanishes.

For the derivatives in \eqref{eq:finite-stat}, keep $i$ and $v_i$
fixed and vary one coordinate of $(p,\mu)$ at $(p_i,\mu_i)$.
In each half-annulus vary $(\tau,\chi,\sigma)$ according to
\eqref{eq:finite-extra} with $s=2t_J/\epsilon$. On each half-annulus map the old interval
$[\log a_J,\log b_J]$ affinely onto the new one and keep the
angle $\alpha$ fixed in the respective stereographic coordinates.
At the outer end this agrees with \eqref{eq:finite-circle} or
the rotation on the initial piece. At the inner end it agrees
with the identification at $W_J=2e^{{\rm i}\alpha}$, where
$W_J=Z_J/\delta_J$. Thus the maps and their inverses agree across
each interface. Gluing the piecewise $W^{1,\infty}$ maps gives
a bi-Lipschitz map of the hemisphere preserving the equator.
For a coordinate increment $h$ it differs from the identity by
$O_i(|h|)$ in $W^{1,\infty}$. The implied constant may depend on the positive
separations between transition points in configuration $i$. The pullback coefficients of the energy are
differentiable in $L^\infty$ by the formulas for the maps.

On each varied half-annulus solve $(-\Delta_S-\mu)v=0$ with
the end traces prescribed by $v_i$ in the angular coordinate
$\alpha$ and the same conditions on the straight sides. Pull
$v$ back to the original cylinder and subtract a fixed lifting
of the end traces. The remaining equation has a coercive operator on the
space with zero end traces and the prescribed Dirichlet sides.
Differentiating its inverse shows that the pulled back stationary
extension differs from the old one by $O_i(|h|)$ in $H^1$.
The difference has zero end traces and vanishes on the Dirichlet
sides, so it is an admissible test in the new weak equation.
Its cross term with the new extension in the pulled back form
therefore vanishes. Replacing the transported function by the
new extension changes the energy only by the quadratic term in
the difference, which is $O_i(|h|^2)$.
For a change in $\mu$
the same argument leaves only the explicit derivative
$-\int_{S_+}u_i^2$.

For a variation in $p$ it therefore suffices to transport $u_i$
unchanged by the identifications. Let $U_h$ denote that transport
to the new configuration. It has nonnegative trace on $C$, and
$\|U_h-u_i\|_{L^2(S_+)}=O_i(|h|)$ by the $C^1$ bound for $u_i$.
By \eqref{eq:count-stationary},
\[
 \mathcal E_{\mu_i}(U_h)-\mathcal E_{\mu_i}(u_i)
 =2\int_C (U_h-u_i)\partial_\nu u_i+
           \mathcal E_{\mu_i}(U_h-u_i)
 \ge -\mu_i \|U_h-u_i\|_{L^2(S_+)}^2 .
\]
The boundary term is nonnegative since $U_h\ge0$ on $C$ and
$u_i\partial_\nu u_i=0$ there with $\partial_\nu u_i\ge0$.
Thus the negative part of the energy increment is $O_i(|h|^2)$.
Since the pulled back energy is differentiable and both signs of
$h$ are allowed, its derivative vanishes. The $O_i(|h|^2)$
change from the stationary extensions leaves this derivative
unchanged, proving the middle identity in \eqref{eq:finite-stat}.

\paragraph{Reduction to finitely many variables.}
As $i\to\infty$, $(p_i,\mu_i)\to(p_0,\mu_0)$ and the three
variables in \eqref{eq:finite-extra} tend to zero for each
half-annulus. Continuity of the analytic extension therefore
gives $L(p_i,\mu_i)\to L_0$ in operator norm.
Let $N=\ker L_0$ and let $P$ be orthogonal projection onto
$N^\perp$. Since $L_0$ is a compact perturbation of an
invertible operator, the Fredholm alternative gives a
finite-dimensional kernel and closed range. By self-adjointness
the range is $N^\perp$, so $P L_0|_{N^\perp}$ is invertible
on $N^\perp$. By \eqref{eq:finite-stat} and $\|v_i\|_H=1$,
$L_0v_i=(L_0-L(p_i,\mu_i))v_i\to0$ in $H$. Applying the inverse
on $N^\perp$ to $P L_0v_i$ gives $P v_i\to0$. Since $(I-P)v_i$
is bounded in the finite-dimensional space $N$, a subsequence
satisfies $v_i\to v_0\in N$ in $H$ with $\|v_0\|_H=1$. For $\xi\in N$ put
\begin{equation}\label{eq:finite-reduce}
 \begin{aligned}
 V(p,\mu,\xi)&=\xi-(P L(p,\mu)|_{N^\perp})^{-1}P L(p,\mu)\xi,\\
 G(p,\mu,\xi)&=\langle L(p,\mu)V(p,\mu,\xi),V(p,\mu,\xi)\rangle_H .
 \end{aligned}
\end{equation}
By the Neumann series for the inverse, both expressions are
analytic near $(p_0,\mu_0,v_0)$ when the additional variables are
treated as independent near zero. Choose a closed box in this
neighbourhood containing the limit in its interior. On a smaller
open box in $(p,\mu,\xi)$ with the conditions $t_J>0$, the actual
values of the additional variables stay in the chosen box. It
follows that $G$ in \eqref{eq:finite-reduce} and its first
derivatives there are definable,
by \eqref{eq:finite-extra} and restriction of the scalar analytic
function and its derivatives to the closed box. They are real
analytic on this open parameter set.

For all large $i$, the equation $P L(p_i,\mu_i)v_i=0$ determines
$P v_i$ uniquely from $(I-P)v_i$, so
$V(p_i,\mu_i,(I-P)v_i)=v_i$ by \eqref{eq:finite-reduce}.
At these triples the terms involving a derivative $\dot V$ in
the first variation of $G$ sum to
$2\langle L(p_i,\mu_i)v_i,\dot V\rangle_H=0$ by self-adjointness
and \eqref{eq:finite-stat}. Hence \eqref{eq:finite-stat} gives
\[
 G=0,\qquad \partial_{(p,\xi)}G=0,\qquad \partial_\mu G<0 .
\]
Applying Lemma~\ref{lem:crit} to the variables $(p,\xi)$ and
$\mu$ excludes the sequence of distinct $\mu_i$. The integer
degrees in $(0,M]$ are finite as well, which proves the proposition.
\end{proof}

\subsection{A condition on the first degree of the complement of the contact set}

We return to the increasing family $u^t$ of solutions of
\eqref{eq:obstacle} in $B_1\subset\R^7$ satisfying
\eqref{eq:boundary-increase}. Fix a piece of
Corollary~\ref{cor:transfer} with $l=3$ and $\dim \widehat T_p=4$.
For $p=(x,s)$ in this piece let $n$ be a unit
normal to $L_p$ and put $\lambda=\lambda_3(p)$. Each
$q\in\mathcal C_p$ depends only on the three variables in
$\widehat T_p^\perp$. Its restriction to $\widehat T_p^\perp$ is a $\lambda$-homogeneous
solution of \eqref{eq:signorini}, even across $L_p\cap \widehat T_p^\perp$.
In the original coordinates put
$\Omega_q=\mathbb S^6\setminus K(q)$ and define $b(q)\ge0$ by
\begin{equation}\label{eq:open-degree}
 b(q)(b(q)+5)=
 \inf_{0\ne v\in C^\infty_c(\Omega_q)}
 \frac{\displaystyle\int_{\Omega_q}|\nabla_{\mathbb S^6}v|^2}
      {\displaystyle\int_{\Omega_q}v^2}.
\end{equation}
The two open hemispheres are joined through the relatively open
part of $L_p\cap\mathbb S^6$ where $q>0$, so $\Omega_q$ is
connected. This definition allows isolated zero rays in the
three-dimensional restriction.

\begin{lemma}\label{lem:open-degree}
Fix $p=(x,s)\in\mathcal B_3$ on a piece of
Corollary~\ref{cor:transfer} with $\dim \widehat T_p=4$, and fix a unit
normal $n$ to $L_p$. For every $\kappa>\sup_{q\in\mathcal C_p}b(q)$
there are $c_p,r_p>0$, which may depend on $\kappa$, such that
\[
 u^t(x+rn)-u^s(x+rn)\ge c_p(t-s)r^\kappa
 \quad\text{for }s<t<1,\quad 0<r<r_p .
\]
\end{lemma}
\begin{proof}
For each $q\in\mathcal C_p$ choose a connected smooth domain
$\Omega\Subset\Omega_q$ containing $n$ whose first Dirichlet
eigenvalue is $b(b+5)$ with $0<b<\kappa$. Indeed a test function
in \eqref{eq:open-degree} has quotient less than
$\kappa(\kappa+5)$. A smooth connected subdomain containing its
support and $n$ suffices, by the Rayleigh principle. Choose also
a connected open $\Omega'$ with
$\overline\Omega\subset\Omega'\Subset\Omega_q$.
Every profile sufficiently close to $q$ in $\mathcal X$ is positive
on the compact set $\overline{\Omega'}\cap L_p$, by uniform
convergence there. By compactness of $\mathcal C_p$ we can keep
finitely many choices $(\Omega_j,\Omega'_j,b_j)$ so that for every
profile this positivity holds for at least one index $j$.

For each fixed $0<\tau<1/4$ and every sufficiently small $R>0$,
at least one of these indices satisfies
\begin{equation}\label{eq:open-annulus}
 K_p\cap\{\rho R\omega:\tau\le\rho\le2,\ 
                         \omega\in\overline{\Omega'_j}\}=\varnothing .
\end{equation}
Otherwise take $R_i\downarrow0$ on which every index fails.
By \eqref{eq:mixed-compact} a subsequence of
$w_p(R_i\,\cdot)/H_p(R_i)$ converges to some $q\in\mathcal C_p$.
Fix an index $j$ for which $q>0$ on $\overline{\Omega'_j}\cap L_p$
and take contact points $R_iP_i$ violating \eqref{eq:open-annulus}
for this $j$. After passage to a subsequence $P_i\to P$.
At these points \eqref{eq:seven-gradient} and \eqref{eq:odd-square}
give $|P_i\cdot n|=O(R_i)$ and
$|w_p(R_iP_i)|=O(R_i^{2\lambda_0-2}+R_i^5)$, where
$3<\lambda_0<4$ is the exponent in \eqref{eq:mixed-basic}.
In fact, $\nabla U_p=0$ at contact gives
$|A_3(R_iP_i)|=O(R_i^{\lambda_0-1})$ since $|\nabla A_3|\ge1/2$
near zero. Thus $P\in L_p$. Since $\lambda_+<4<2\lambda_0-2$,
the lower bound $H_p(R_i)\ge c_{10}R_i^{\lambda_+}$ in
\eqref{eq:mixed-basic} gives $w_p(R_iP_i)/H_p(R_i)\to0$.
Local uniform convergence and $P_i\to P$ now give $q(P)=0$. This contradicts homogeneity
and the choice of $j$, since $\tau\le |P|\le2$.

Write $g(X)=(u^t(x+X)-U_p(X))/(t-s)$ for $t>s$.
For each $j$ let $\psi_j$ be the positive first Dirichlet
eigenfunction on $\Omega_j$ with maximum one, so that
$-\Delta_{\mathbb S^6}\psi_j=b_j(b_j+5)\psi_j$ in $\Omega_j$
and $\psi_j=0$ on $\partial\Omega_j$. Whenever
\eqref{eq:open-annulus} holds, $u^s$ and $u^t$ are both positive
on the corresponding region translated by $x$, since $u^t\ge u^s$.
Thus $g$ is nonnegative and harmonic there in the $X$ coordinates.
Harnack's inequality gives
$g(R\omega)\ge c_j g(Rn)$ on $\overline{\Omega_j}$, with $c_j>0$
independent of $R,t,\tau$. Indeed the comparison uses only
$1/2<\rho<2$ and the fixed angular neighbourhood $\Omega'_j$.
The function
\[
 c_j g(Rn)
 \big(\rho^{b_j}-\tau^{5+2b_j}\rho^{-5-b_j}\big)\psi_j(\omega)
 \quad\text{for }\tau<\rho<1,\quad\omega\in\Omega_j
\]
is harmonic in $\rho\omega$ and is bounded above by $g(R\rho\omega)$
on the boundary. By the maximum principle the same holds inside.
Choose $0<\theta<1/2$ so small that
$c_j\psi_j(n)(1-\theta^{5+2b_j})\theta^{b_j}\ge\theta^\kappa$
for every $j$ and set $\tau=\theta^2$.
For each sufficiently small $R$, choose an index $j$ satisfying
\eqref{eq:open-annulus}. Evaluating the harmonic lower bound at
$\rho=\theta$ and $\omega=n$ gives
$g(\theta Rn)\ge\theta^\kappa g(Rn)$ at all sufficiently small
$R$, uniformly in $t$. Iteration from a fixed interval of radii
$[\theta R_0,R_0]$ proves the lemma. Indeed, for $R_0$ small
the segment $\{Rn:\theta R_0\le R\le R_0\}$ lies in $\{U_p>0\}$
by the annular exclusion above, since every $\Omega_j$ contains $n$.
The compact-set comparison of Section~\ref{sec:intro} gives a
positive lower bound for $g$ on this segment independent of $t$.
\end{proof}

Let $\mathcal D_{\rm open}$ consist of the pairs on this piece for
which $\sup_{q\in\mathcal C_p} b(q)<\lambda_3(p)-3$ and either
$\mathcal C_p$ is a singleton or \eqref{eq:window-height} holds.

\begin{proposition}\label{prop:open-null}
The parameter projection of $\mathcal D_{\rm open}$ has Lebesgue
outer measure zero.
\end{proposition}
\begin{proof}
For each $p\in\mathcal D_{\rm open}$ choose rational
$\kappa,\gamma$ such that
\[
 \sup_{q\in\mathcal C_p} b(q)<\kappa,\qquad
 4+\kappa<\gamma<1+\lambda_3(p).
\]
Group equal choices. On each group the estimate \eqref{eq:window}
holds after a countable subdivision, since the group lies in
$\mathcal W_\gamma$ and Proposition~\ref{prop:window} applies.

For two pairs $(x,s),(x',t)$ in such a piece with $s<t$ put
$r=|x'-x|$. Applying Lemma~\ref{lem:open-degree} at radius $r/2$
and using \eqref{eq:window} gives
$t-s\le C_{2231}(p)r^{\gamma-\kappa}$ for all sufficiently small
$r>0$. Bound the constants and reciprocal radii on countably many
subsets. Since $\gamma-\kappa>4$, the image estimate of
Section~\ref{sec:intro} on the four-dimensional Lipschitz graphs
of Corollary~\ref{cor:transfer} proves the assertion.
\end{proof}

\subsection{Projection onto the first eigenfunction of a cone}

Use orthogonal coordinates $(Y,X)\in\R^4\times\R^3$, with
$X=(x,z)\in\R^2\times\R$, and put $L=\{z=0\}$.
Let $q=q(X)$ be a nonzero solution of \eqref{eq:signorini}
in $\R^3$ with thin plane $\{z=0\}$, even in $z$ and homogeneous
of degree $\lambda\in(3,4)$. We also regard $q$ as
a function on $\R^7$ by making it independent of $Y$.
Put
\[
 K=\{x\in\R^2:q(x,0)=0\},\qquad
 E=\partial_{\R^2}K,\qquad D(x)=\operatorname{dist}(x,E).
\]
Assume that $K$ is a finite union of closed sectors of positive angle
with vertex zero, with disjoint angular closures on the unit circle, and that
both $K$ and its complement have nonempty interior. Thus $E$ is
a finite union of rays. For $x\ne0$ put $s=|x|$.
We assume that for some $c_1>0$ and $C_{2001}>0$,
\begin{equation}\label{eq:regular-sector}
 \begin{aligned}
 q(x,0)&\ge c_1s^\lambda(D(x)/s)^{3/2}
       &&\text{for }x\notin K,\\
 -\partial_zq(x,0+)&\ge c_1s^{\lambda-1}(D(x)/s)^{1/2}
       &&\text{for }x\in\operatorname{int}K,\\
 \sup_{B^3_{D(x)/4}((x,0))\cap\{z>0\}}|D^2q|
 &\le C_{2001}s^{\lambda-2}(D(x)/s)^{-1/2}
       &&\text{for }x\in\operatorname{int}K .
 \end{aligned}
\end{equation}
Here $B^3_a(P)$ is the ball of radius $a$ in $\R^3$ centred at $P$.

Let $S=\mathbb S^2\cap\{z>0\}$ and
$K_S=\{(x,0)\in\partial S:x\in K\}$. Let $\beta(\beta+1)$ be
the lowest eigenvalue of the Dirichlet integral on $S$ with form
domain $\{v\in H^1(S):v|_{K_S}=0\}$, and let $\psi$ be a
nonnegative first eigenfunction with $\int_S\psi^2=1$.
Thus $-\Delta_S\psi=\beta(\beta+1)\psi$ in $S$, with $\psi=0$
on $K_S$ and $\partial_\nu\psi=0$ on $\partial S\setminus K_S$
in the weak sense. Compact embedding gives a minimizer, and taking its absolute value
and applying the strong maximum principle gives positivity in $S$.
The trace condition excludes constants. The first Dirichlet
eigenvalue on the whole hemisphere is two, with eigenfunction $z$.
Equality in the upper comparison with two would make $z$ a minimizer
for the mixed problem, contradicting its nonzero normal derivative
on $\partial S\setminus K_S$. Thus we take $0<\beta<1$. Extend
$\psi$ evenly across the equator and put
\[
 \rho=|X|,\qquad d_E(X)=(D(x)^2+z^2)^{1/2},\qquad
 \phi(X)=\rho^\beta\psi(X/\rho)\quad\text{for }X\ne0,
 \qquad \phi(0)=0 .
\]
The angular equation gives $\Delta\phi=0$ in both open half-spaces.
Off $E\times\{0\}$ the upper boundary conditions are zero trace on
$K$ and zero normal derivative on its complement.

We will use the bounds
\begin{equation}\label{eq:projection-angular}
 |\phi(X)|\le C_{2002}\rho^\beta(d_E(X)/\rho)^{1/2},\qquad
 |\nabla\phi(X)|\le C_{2002}\rho^{\beta-1}(d_E(X)/\rho)^{-1/2}
 \quad\text{for }z\ne0 .
\end{equation}
To verify them, consider the upper hemisphere near an endpoint
of $K_S$. Stereographic projection from the antipodal point,
followed by a choice of planar axes, gives a complex coordinate
$\zeta$ in an upper half-disk centred at the endpoint. The
Dirichlet condition holds on the negative real half-axis and the
Neumann condition on the positive one. The conformal factor of
the metric is $2/(1+|\zeta|^2)$ in the usual stereographic
normalization. On writing $\zeta=w^2$, the pullback $v$ of $\psi$
to a quadrant solves
\[
 -\Delta v=16\beta(\beta+1)|w|^2(1+|w|^4)^{-2}v .
\]
Reflect evenly across the real axis and oddly across the imaginary
axis. The reflected function has finite Dirichlet integral by
conformal invariance. It belongs to local $L^2$ also at zero,
since the change of variables introduces a weight proportional to
$|\zeta|^{-1}$, and $H^1$ in two dimensions embeds into $L^p$
for all finite $p$. The point is removable in the weak equation
by logarithmic cutoffs of vanishing Dirichlet integral. To see
first that $v$ is locally in $H^1$ across zero, apply these
cutoffs to bounded truncations of $v$. The gradient norms of the
truncations are bounded by that of $v$ off zero, so weak
compactness and $L^2$ convergence give the assertion. Interior elliptic regularity now
gives a bounded gradient and $v(0)=0$ by oddness. Returning to
$\zeta$ gives the powers $1/2$ and $-1/2$ for the function and
its gradient. Away from the finitely many endpoints, ordinary
reflection across either boundary arc gives bounded derivatives.
Scaling proves \eqref{eq:projection-angular}.

For $f\in C^\infty_c(B_1)$ we write $\Delta_{\rm cl}(\phi f)$
for the classical Laplacian on $B_1\setminus L$, with $\phi$
extended constantly in $Y$. In particular
$\Delta_{\rm cl}(\phi f)=\phi\Delta f+2\nabla\phi\cdot\nabla f$
there. All integrals of this function below use seven-dimensional
Lebesgue measure.

\begin{lemma}\label{lem:projection}
Let $q$ be a nonzero $\lambda$-homogeneous solution of
\eqref{eq:signorini} in $\R^3$ with thin plane $\{z=0\}$,
even in $z$, with $3<\lambda<4$. Extend $q$ constantly in $Y$.
Assume the sector hypotheses on $K$ preceding
\eqref{eq:regular-sector} and the three bounds in that display.
Let $V,V'$ be even solutions of \eqref{eq:signorini} in
$B_4\subset\R^7$ with $L=\{z=0\}$ and
\[
 \max\{\|V-q\|_{L^\infty(B_4)},\|V'-q\|_{L^\infty(B_4)}\}\le d
 \quad\text{for }0<d<1 .
\]
Let $Z=V'-V$ or $Z=\partial_e V$ for a unit vector $e\in L$.
For each $0<\sigma<\min\{2/3,(1+\beta)/\lambda\}$ there is
$C_{2003}=C_{2003}(q,\sigma)$ such that
\[
 \left|\int_{B_1\setminus L}Z\,\Delta_{\rm cl}(\phi f)\right|
 \le C_{2003}d^\sigma\|Z\|_{L^2(B_4)}\|f\|_{C^2(B_1)}
 \quad\text{for }f\in C^\infty_c(B_1),\quad
              \partial_z f=0\text{ on }L\cap B_1 .
\]
\end{lemma}

\begin{proof}
Put $N=\|Z\|_{L^2(B_4)}$. The function $|Z|$ is subharmonic
in $B_4$. For the difference this follows by taking positive
parts, since $V'-V$ is subharmonic where $V'>V$ and the reverse
difference is subharmonic where $V>V'$. For a tangential derivative
apply the same argument to difference quotients, then pass to the
local $L^2$ limit. By \eqref{eq:mixed-cacc} and the one-sided regularity of
$V$ and $V'$ up to $L$, $Z$ belongs to $H^1_{\rm loc}(B_4)$
and has a continuous representative. In particular
\begin{equation}\label{eq:projection-sup}
 \sup_{B_3}|Z|\le C_{2004}N .
\end{equation}
In view of \eqref{eq:projection-angular} it suffices to consider
small $d$ and $\|f\|_{C^2(B_1)}\le1$.

\paragraph{The common boundary conditions.}
For $0<R\le1$ set $\tau_R=A R(d/R^\lambda)^{2/3}$, with a fixed
large $A$ depending on \eqref{eq:regular-sector}. At each point
$(Y,x,0)\in B_2$ with $R/2\le |x|\le 5R$ and $D(x)>\tau_R$,
$V$ and $V'$ have positive trace if $x\notin K$ and both vanish
if $x\in K$. Indeed, for $x\notin K$ the first inequality in
\eqref{eq:regular-sector} and $D(x)>\tau_R$ give $q(x,0)>d$
for $A$ sufficiently large. Both traces differ from $q(x,0)$
by at most $d$. For $x\in K$ put $P=(Y,x,0)$ and $b=D(x)$. By the last two
bounds of \eqref{eq:regular-sector} and evenness, there is a fixed
$0<c_2<1/8$ such that
\[
 q\le -c_3 R^{\lambda-3/2}b^{1/2}|z|
        \quad\text{in }B_{c_2 b}(P)
\]
for some $c_3>0$. Indeed the upper derivative keeps at least half
of its magnitude there, and the trace vanishes on the base of the
ball. For the same quadratic barrier argument with a half-plane
of contact, see Savin and Yu~\cite[proof of Lemma~3.1]{SYhalf}.
Let $\Pi_L$ be the orthogonal projection onto $L$. The
harmonic polynomial
\[
 P_0(W)=c_4 R^{\lambda-3/2} b^{-1/2}
      \big(|\Pi_LW-P|^2-6z^2\big)
 \quad\text{for }W=(Y',x',z)\in\R^7
\]
has nonnegative trace on $L$. Choose $c_4>0$ so small that
$7c_4 c_2\le c_3$. On $\partial B_{c_2 b}(P)$ we then have
$P_0-q\ge c_4 c_2^2 R^{\lambda-3/2} b^{3/2}>d$ by increasing
$A$. Since $V-P_0$ is harmonic on $\{V>P_0\}$, comparison
gives $V\le P_0$ in the ball and $V(P)=0$. The same argument
applies to $V'$. Thus $Z$ has zero trace in the indicated open
contact region, also for a tangential derivative. On the indicated
opening $Z$ is harmonic across $L$.

\paragraph{Decay at an edge.}
We claim that whenever $\tau_R/R$ is sufficiently small,
\begin{equation}\label{eq:projection-edge}
 |Z(Y,X)|\le C_{2005}N(\tau_R/R)^{1/2}
 \quad\text{in }B_1\cap\{R\le\rho\le4R,\ d_E(X)\le2\tau_R\}.
\end{equation}
Fix a point in this region and let $x_*$ be the orthogonal
projection of $x$ onto the nearest ray of $E$. There is just one
such ray since the angles between the rays are fixed and positive.
Let $e_*$ be the unit vector in $\R^2$ perpendicular to the ray
pointing into $K$. In a ball of radius $c_5R$ centred at
$P_*=(Y,x_*+2\tau_R e_*,0)$ the closed half-hyperplane
\[
 \mathcal D=\{(Y',x',0):(x'-x_*-2\tau_R e_*)\cdot e_*\ge0\}
\]
lies in the common contact region. In fact $c_5>0$ can be chosen
from the minimum angular separation so that the ball is contained
in $B_2$, all points of its base have $R/2\le|x'|\le5R$ and
the selected ray is nearest throughout the base. On $\mathcal D$
the distance to this ray is at least $2\tau_R$.

Let $H$ minimize the Dirichlet integral in this ball with spherical
data $|Z|$ and zero trace on $\mathcal D$. The datum $|Z|$ itself
is admissible. The first variation gives \eqref{eq:mixed-weak}
in $B_{c_5R}(P_*)$ with $\mathcal D$ in place of $K(q)$.
Reflection across $L$ preserves the data and
the Dirichlet integral, so uniqueness of the minimizer gives
evenness of $H$. Truncation and \eqref{eq:projection-sup} give
$0\le H\le C_{2004}N$. Subharmonicity gives $|Z|\le H$ by testing
with $(|Z|-H)_+$. We use the estimate
\[
 \left(\fint_{B_l(P_*)} H^2\right)^{1/2}
      \le C_{2006}N(l/R)^{1/2}
       \quad\text{for }0<l<c_5R .
\]
Indeed the positive harmonic function
$\operatorname{Re}(s_1+{\rm i}|z|)^{1/2}$, with
$s_1=-(x'-x_*-2\tau_R e_*)\cdot e_*$ and argument in $[0,\pi]$,
is homogeneous of degree $1/2$ about $P_*$ and solves
\eqref{eq:mixed-weak} in $B_{c_5R}(P_*)$ with zero trace on
$\mathcal D$ in place of $K(q)$. Its gradient
is square integrable at the edge and its weak equation follows by
logarithmic cutoffs there, first for bounded tests. Its angular part
is positive in the upper hemisphere, so orthogonality to the first
eigenfunction would be impossible. The first degree is therefore
$1/2$. After centring at $P_*$ and rescaling to the unit ball,
the expansion of $H$ in Lemma~\ref{lem:slit-modes} with $m=7$
gives the estimate. The chosen point is within $4\tau_R$
of $P_*$. The submean inequality for $|Z|$ on a ball of radius
$\tau_R$ about that point and the estimate for $H$ at $l=5\tau_R$
give \eqref{eq:projection-edge}.

\paragraph{Integration over the two half-balls.}
Choose a large fixed $A_0$ and put $R_0=A_0d^{1/\lambda}$ so that
$\tau_R/R$ is sufficiently small for the preceding argument whenever
$R_0\le R\le1$. Take $d$ small enough that $2R_0<1$.
Choose a smooth nondecreasing function $\zeta$ on $[0,\infty)$
equal to zero on $[0,1]$ and to one on $[2,\infty)$.
For $R=2^jR_0$, $j=0,1,\ldots$, put
\[
 \chi_R=\zeta(\rho/R)-\zeta(\rho/(2R)),\qquad
 \eta_R=\zeta(d_E(X)/\tau_R) .
\]
On $B_1$ only the terms with $R<1$ can contribute to
$\chi=\sum_R\chi_R\eta_R$. The product in each term is smooth
because on the support of $\chi_R$ the transition of $\eta_R$
occurs near a single straight ray. Also $\partial_z\chi=0$ on
$L$. On the support of $\chi f$ at $z=0$ we may use the common
boundary conditions proved above, with $A$ taken slightly larger
than required there. Where the trace is zero, $Z$ extends
harmonically from above by odd reflection and $\phi$ has zero
trace. On the opening both normal derivatives vanish. Integration
by parts in each half-ball thus gives
\[
 \int_{B_1\setminus L} Z\,\Delta_{\rm cl}(\chi\phi f)=0 .
\]
Here the Neumann boundary term vanishes also for $f$ because
$\partial_z f=0$ on $L$.

By telescoping,
$1-\chi=1-\zeta(\rho/R_0)+\sum_R\chi_R(1-\eta_R)$ on $B_1$.
The first term contributes at most $C_{2007}N R_0^{1+\beta}$
to the integral of $Z\Delta_{\rm cl}((1-\chi)\phi f)$.
Indeed the bounds \eqref{eq:projection-angular} imply
\[
 \int_{B_1\cap\{\rho<2R_0\}}|\phi|\le C_{2008}R_0^{3+\beta},
 \qquad
 \int_{B_1\cap\{\rho<2R_0\}}|\nabla\phi|
       \le C_{2008}R_0^{2+\beta} .
\]
The angular singularity is integrable on the two-sphere.
Apply the product rule, using \eqref{eq:projection-sup} and the
bounds $C_{2009}R_0^{-j}$ on cutoff derivatives of orders $j=1,2$.

For a term $g_R=\chi_R(1-\eta_R)f$, its support is contained
in the region of \eqref{eq:projection-edge} of volume at most
$C_{2010}R\tau_R^2$. The derivative bounds are
$|\nabla g_R|\le C_{2011}/\tau_R$ and
$|\Delta g_R|\le C_{2011}/\tau_R^2$. Integration in the two
variables orthogonal to each ray in $\R^3$ gives, by
\eqref{eq:projection-angular},
\[
 \int_{\operatorname{supp}g_R}|\phi|
       \le C_{2012}R^{1+\beta}(\tau_R/R)^{1/2}\tau_R^2,
 \qquad
 \int_{\operatorname{supp}g_R}|\nabla\phi|
       \le C_{2012}R^{1+\beta}(\tau_R/R)^{1/2}\tau_R .
\]
Consequently \eqref{eq:projection-edge} and the product rule give
\[
 \int_{B_1\setminus L}|Z\Delta_{\rm cl}(g_R\phi)|
 \le C_{2013}N R^{1+\beta}(\tau_R/R)
 = C_{2013}A N R^{1+\beta}(d/R^\lambda)^{2/3}.
\]
Replacing $2/3$ by $\sigma$ increases the bound since
$d/R^\lambda<1$. The dyadic sum converges uniformly as
$1+\beta-\lambda\sigma>0$. The contribution of $1-\zeta(\rho/R_0)$ is also bounded by
$C_{2014}N d^\sigma$, since $R_0=A_0d^{1/\lambda}$ and
$(1+\beta)/\lambda>\sigma$.
This proves the lemma.
\end{proof}

\begin{lemma}\label{lem:central}
Let $q,V,V',Z,d$ and the test function $f$ satisfy the
assumptions of Lemma~\ref{lem:projection}. Then the estimate
for $\int_{B_1\setminus L} Z\,\Delta_{\rm cl}(\phi f)$ in that
lemma holds with a constant depending only on $q$ and $\sigma$
throughout the larger range
\[
 0<\sigma<\min\{2/3,(1+2\beta)/\lambda\}.
\]
\end{lemma}

\begin{proof}
Keep $N=\|Z\|_{L^2(B_4)}$ and the notation of the preceding proof.
Choose $0<b<\beta$ so that $\lambda\sigma<1+\beta+b$.
We first show that for all sufficiently small $d>0$,
\begin{equation}\label{eq:central-decay}
 |Z(Y,X)|\le C_{2015}N\max\{\rho,d^{1/\lambda}\}^{b}
 \quad\text{for } |Y|\le 3/2,\quad |(Y,X)|<2.
\end{equation}

To this end, shorten each arc in $K_S$ at both ends by the same
small angle, and let $K'_S$ denote the resulting union of closed
arcs. We can arrange that the first mixed eigenvalue on $S$ for
$K'_S$ is $\beta'(\beta'+1)$ with $\beta'>b$. Indeed, as the
shortening decreases to zero, these eigenvalues increase to at most
$\beta(\beta+1)$ by the variational principle. The corresponding
normalized eigenfunctions have a weakly convergent subsequence
in $H^1(S)$ with strong convergence in $L^2(S)$. The limit has
zero trace on each compact subarc of the relative interior of
$K_S$ by weak continuity of the trace. Since the endpoints have
arclength measure zero, the limit is admissible for the original
mixed problem. Lower semicontinuity gives the reverse bound.

Put $\mathcal D'=\{(Y,t\theta):Y\in\R^4,\ t\ge0,\ \theta\in K'_S\}$.
The first mixed degree in $\R^7$ for $\mathcal D'$ is also $\beta'$.
In fact the positive homogeneous extension of the first eigenfunction
in the three active variables, independent of $Y$, solves \eqref{eq:mixed-weak}
in every ball centred at the origin in $\R^7$, with zero trace
on $\mathcal D'$ in place of $K(q)$. In three variables the equation follows by
separation of variables away from zero and by cutoff at zero,
since the gradient is locally square integrable and a point has
zero $H^1$ capacity. Integration in $Y$ gives the assertion in
seven variables by testing on almost every three-dimensional
slice. The restriction of this extension to the upper unit
hemisphere is positive, so it has nonzero inner product with a
nonnegative first eigenfunction. Orthogonality proves the claim.

By compact containment of $K'_S$ in the interior of the contact
arcs, $D(x)\ge c_6|x|$ on the corresponding planar sectors for
some $c_6>0$. The common boundary conditions in the proof of
Lemma~\ref{lem:projection} thus give $Z=0$ on
$\mathcal D'\cap B_2\cap\{\rho\ge h\}$, where
$h=C_{2016}d^{1/\lambda}$ and $C_{2016}$ is sufficiently large.
Fix $P=(Y_0,0)$ with $|Y_0|\le3/2$. Set
$M(R)=\sup_{B_R(P)}|Z|$ for $0<R\le1/4$. On this ball define
\[
 U=\big(|Z|-M(R)h/\rho\big)_+\ \text{for }\rho>0,
 \qquad U=0\ \text{for }\rho=0 .
\]
Since $\rho^{-1}$ is harmonic off the origin in three dimensions,
$U$ is subharmonic where $\rho>0$. It vanishes throughout
$\{\rho\le h\}$, so it is subharmonic in the ball and belongs to
$H^1(B_R(P))$. Its trace on $\mathcal D'$ is zero.

Let $H$ minimize the Dirichlet integral in $B_R(P)$ with boundary
data $U$ and zero trace on $\mathcal D'$. Since $(U-H)_+$ has
zero trace on both $\partial B_R(P)$ and $\mathcal D'$, testing
the subharmonic inequality for $U$ and the weak equation for $H$
with $(U-H)_+$ gives $U\le H$. Truncation at $M(R)$ gives
$H\le M(R)$. Reflection across $L$ preserves $U$, the slit
and the energy, so uniqueness of the minimizer makes $H$ even.
The first variation gives \eqref{eq:mixed-weak} in $B_R(P)$
with $\mathcal D'$ in place of $K(q)$. Since $\mathcal D'$ is
a cone about $P$, the separation of variables in the proof of
Lemma~\ref{lem:mixed-spectrum} applies with first degree $\beta'$.
It gives
\[
 \left(\fint_{B_{2\theta R}(P)} H^2\right)^{1/2}
 \le (2\theta)^{\beta'}M(R)
 \quad\text{for }0<\theta<1/4 .
\]
Here we used the invariance of $\mathcal D'$ under translations
in $Y$. Since $|Z|\le H+M(R)h/\rho$ almost everywhere, the
submean inequality for $|Z|$ on balls of radius $\theta R$ centred
in $B_{\theta R}(P)$ yields
\[
 M(\theta R)\le C_{2017}
 \left(\theta^{\beta'}+\frac{h}{\theta R}\right) M(R)
 \quad\text{for }0<R\le1/4 .
\]
Indeed the mean of $\rho^{-1}$ over $B_{2\theta R}(P)$ is a
dimensional constant times $(\theta R)^{-1}$. Choose $\theta$
so small that $C_{2017}\theta^{\beta'}\le\theta^b/2$, and then
$C_{2018}$ so large that $C_{2017}/(\theta C_{2018})\le\theta^b/2$.
Thus $M(\theta R)\le\theta^b M(R)$ whenever
$C_{2018}h\le R\le1/4$. Iterating from $1/4$ down to this
threshold and using monotonicity of $M$ between successive radii
gives \eqref{eq:central-decay} by \eqref{eq:projection-sup}, with
$Y_0=Y$. For $\rho\ge1/4$ the same bound follows directly from
\eqref{eq:projection-sup}.

Finally take $A_0$ in the preceding proof large enough that
$R_0=A_0 d^{1/\lambda}\ge h$. On the support of the central cutoff
$1-\zeta(\rho/R_0)$ in $B_1$, \eqref{eq:central-decay} improves the
bound for $|Z|$ to $C_{2019}N R_0^b$. In the proof of
\eqref{eq:projection-edge} the ball about $P_*$ has
$|Y|\le3/2$ and $\rho\le5R$ upon decreasing $c_5$.
Hence \eqref{eq:central-decay} gives the upper bound
$C_{2020}N R^b$ on the entire ball, and the same comparison
there yields \eqref{eq:projection-edge} with the extra factor
$R^b$. With these two improvements the cutoff integrals in
Lemma~\ref{lem:projection} are bounded, for $\|f\|_{C^2(B_1)}\le1$,
by
\[
 C_{2021}N\left(R_0^{1+\beta+b}
    +\sum_{\substack{R=2^jR_0<1\\ j\ge0}}
          R^{1+\beta+b}(d/R^\lambda)^{2/3}\right).
\]
Since $d/R^\lambda\le1$ in the sum, we may replace $2/3$ by
$\sigma$. The resulting geometric sum and the first term are
bounded by $C_{2022}N d^\sigma$ because
$1+\beta+b-\lambda\sigma>0$. This proves the lemma.
\end{proof}

\subsection{The parameter on four-dimensional graphs}

We give a criterion in terms of the trace of a single limit and
the rate at which it is attained. Work on the pieces of
Corollary~\ref{cor:transfer} with $l=3$ and $\dim \widehat T_p=4$.
Let $\mathcal R$ consist of the pairs $p$ admitting orthogonal
coordinates $(Y,X)\in \widehat T_p\times \widehat T_p^\perp$, where $X=(x,z)$ and
$L_p=\{z=0\}$, and a nonzero $\lambda$-homogeneous solution
$q$ of \eqref{eq:signorini} in $\widehat T_p^\perp$ with thin plane
$L_p\cap \widehat T_p^\perp$, even in $z$, where $\lambda=\lambda_3(p)$.
In \eqref{eq:sector-rate} we extend $q$ by $q(Y,X)=q(X)$.
We impose the sector
hypotheses preceding \eqref{eq:regular-sector} and all three bounds
in that display. We require that for some $0<a<1$,
\begin{equation}\label{eq:sector-rate}
 \sup_{B_R}|w_p^{\rm ev}-q|\le C_{2101}(p) R^{\lambda+a}
 \quad\text{for all sufficiently small }R>0 .
\end{equation}
With $\beta$ as in the definition of $\phi$, we also require
\begin{equation}\label{eq:sector-powers}
 2\lambda-2>4+\beta,\qquad
 \lambda+1+a\min\{2/3,(1+2\beta)/\lambda\}>4+\beta .
\end{equation}
The constants in the proof may depend on the earlier pair $p$.
We use countable subdivisions to obtain uniform parameter estimates.

\begin{lemma}\label{lem:sector-lower}
At each $p=(x_0,s)\in\mathcal R$ there are $c_p,r_p>0$ such that
\[
 (u^t-u^s)(x_0+Rn)\ge c_p(t-s)R^\beta
 \quad\text{for }s<t<1,\quad 0<R<r_p ,
\]
where $n$ is the unit normal to $L_p$ pointing in the positive
$z$-direction.
\end{lemma}
\begin{proof}
Put $P=(Y,X)$ and $R=|P|$. We first verify that for some $\eta>0$,
\begin{equation}\label{eq:sector-contact}
 \phi(X)\le C_{2102}R^{\beta+\eta}
 \quad\text{on }K_p\text{ near zero}.
\end{equation}
By \eqref{eq:seven-gradient} with $b=\lambda$ and
\eqref{eq:odd-square}, $|z|\le C_{2103}R^2$ on $K_p$ and
$|w_p|\le C_{2104}(R^5+R^{2\lambda-2})$ there. Here we use
\eqref{eq:odd-growth} at $\lambda$. Comparing the values of $w_p$
at $P$ and $(Y,x,0)$ by the gradient estimate, we obtain
$q(x,0)\le C_{2105}R^{\lambda+a}$ by \eqref{eq:sector-rate}.
Take $\tau=a/(2\lambda)$. For $|x|\le R^{1+\tau}$ the growth of
$\phi$ at the vertex gives the assertion. Otherwise, when
$x\notin K$, \eqref{eq:regular-sector} gives
$D(x)/|x|\le C_{2106}R^{a/3}$. The distance of $X/|X|$ to
$K_S$ is thus at most $C_{2107}(R^{a/3}+R^{1-\tau})$, also when
$x\in K$. The square-root estimate at the endpoints and the
bounded derivatives away from them give a $1/2$-H\"older bound for
$\psi$ on the closed hemisphere. This follows also by the change
of variables in the proof of \eqref{eq:projection-angular}.
Since $\psi$ vanishes on $K_S$, we obtain \eqref{eq:sector-contact}.

On the complement of the slit $\{x\in K,z=0\}$ we have
$|\nabla\phi|\ge c_1 |X|^{\beta-1}$. Indeed, on the sphere use
homogeneity where $\phi>0$, and Hopf's lemma at interior points
of the Dirichlet arcs. In the square-root coordinates used for
\eqref{eq:projection-angular}, the even reflection is positive on
the right half-disk and zero on its diameter. Hopf's lemma there
gives a nonzero gradient at the origin, and the change back gives
the lower bound near the endpoints.

Choose $0<\epsilon<\min\{\eta,\beta\}$ and set
\[
 B(P)=\phi(X)-R^{\beta+\epsilon}
       +A R^\epsilon\phi(X)+D R^{\epsilon-\beta}\phi(X)^2 .
\]
We take $B(0)=0$. Away from the slit,
\[
 \begin{aligned}
 \Delta B={}&-(\beta+\epsilon)(\beta+\epsilon+5)R^{\beta+\epsilon-2}
 +A\epsilon(\epsilon+2\beta+5)R^{\epsilon-2}\phi\\
 &+2D R^{\epsilon-\beta}|\nabla\phi|^2
 +D(\epsilon-\beta)(\epsilon+3\beta+5)R^{\epsilon-\beta-2}\phi^2 .
 \end{aligned}
\]
Since $|X|\le R$, choose $D>0$ large enough that the third term
dominates the first. As $\phi\le C_{2108}R^\beta$, the second
dominates the absolute value of the fourth for large $A>0$.
By \eqref{eq:sector-contact}, $B<0$ on $K_p\setminus\{0\}$ near
zero. On the slit $B=-R^{\beta+\epsilon}$, so $B$ is subharmonic
on $\{B>0\}$ near zero. There $U_p(P)=u^s(x_0+P)>0$.
Since $u^t\ge u^s$, both solutions have Laplacian one there by
\eqref{eq:obstacle}. Hence $(u^t-u^s)(x_0+P)/(t-s)$ is
nonnegative and harmonic in $P$ on this set.
On a fixed small sphere the set $\{B\ge0\}$ is a compact subset
of the positive phase. The comparison in Section~\ref{sec:intro}
and the maximum principle bound this quotient below by a positive
multiple of $B$ on $\{B>0\}$ inside the sphere. On the normal
ray $B(Rn)/R^\beta\to\psi(n)>0$ as $R\downarrow0$, which gives
the stated lower bound.
\end{proof}

\begin{lemma}\label{lem:sector-flat}
Except for a set with null parameter image, $\mathcal R$ admits
a countable subdivision with exponents $b,\gamma,\sigma$ satisfying
\begin{equation}\label{eq:sector-choices}
 \begin{gathered}
 3<b<\lambda,\qquad b+1>\lambda+a,\qquad
 k:=\min\{5,2b-2\}>4+\beta,\\
 0<\sigma<\min\{2/3,(1+2\beta)/\lambda\},\\
 4<\gamma<b+1,\qquad \gamma-\lambda>a,\qquad
 \gamma+a\sigma>4+\beta .
 \end{gathered}
\end{equation}
For $p$ in a piece we have
\begin{equation}\label{eq:sector-flat}
 [\partial_v\widehat V_{p,R}]_R\le C_{2109}(p)R^{\gamma-1}
 \quad\text{for }v\in \widehat T_p,\quad |v|=1,\quad 0<R<R_p .
\end{equation}
On each piece \eqref{eq:window} holds with the same $\gamma$.
For $p=(x_0,s)$ and $p'=(x',t)$ in the piece with $s\le t$, use
$r=|x'-x_0|$ and the projected directions $e,e'$ of
Section~\ref{sec:mixed-pairs}. For each fixed $A\ge1$ the bound
in \eqref{eq:window} also holds with $h_{p,e}(Ar)$ in place of
$h_{p,e}(r)$ for all sufficiently small $r>0$, with a constant
depending on $p,A$.
\end{lemma}

\begin{proof}
By \eqref{eq:sector-powers} we can first choose $\sigma$, then $b$
close to $\lambda$ and $\gamma$ close to $b+1$ so that all the
strict inequalities hold. We may decrease $a$ slightly. In making
the choices take a rational $m\in(\gamma-1,b)$ such that the
closed interval $[m,\gamma'-1]$ contains no mixed degree at $q$
for some $\gamma'\in(1+m,b+1)$. This is possible by discreteness.
Take all the auxiliary exponents rational and group equal choices.
Take $b$ at least as large as the original lower exponent
$\lambda_0$ in \eqref{eq:mixed-basic}. Retain the replacements
$V_{p,R}$ chosen at exponent $\lambda(p)$ in
Section~\ref{sec:nonintegral}. Since $b<\lambda(p)$, they satisfy
\eqref{eq:mixed-replacement} with exponent $1+b$. Refine the
pieces for \eqref{eq:mixed-basic} at exponent $b$, retaining
$\widehat T_p$ defined on the original piece. When both metrics are
needed, their sum is separable by the diagonal embedding into
the product of the two metric spaces.
By \eqref{eq:sector-rate} and \eqref{eq:early-odd},
$R^{-\lambda}w_p(R\,\cdot)\to q$ locally uniformly. Thus
$R^{-\lambda}H_p(R)\to\|q\|_{L^2(\mathbb S^6)}>0$ and
$\mathcal C_p=\{q/\|q\|_{L^2(\mathbb S^6)}\}$ by
\eqref{eq:mixed-compact}.
Since $\gamma'-1<b<\lambda$, we may intersect our pieces with
those of Proposition~\ref{prop:window} at exponent $\gamma'$.

At the fixed centre $p$, uniformly in unit directions $e\in L_p$,
we have
\begin{equation}\label{eq:sector-step}
 h_{p,e}(2R)\le 2^{1+m}h_{p,e}(R)+C_{2110}(p)R^{\gamma'}
 \quad\text{for all sufficiently small }R>0 .
\end{equation}
Indeed, if this fails, maximize $h_{p,e_i}(u)/u^{\gamma'}$
over dyadic multiples $u\ge2R_i$ up to a fixed small outer radius,
starting at violating radii $R_i\downarrow0$ with excess greater
than $i R_i^{\gamma'}$. The maximizing radii tend to zero, since
the maxima diverge while the quotients stay uniformly bounded
on every fixed closed interval of positive radii in the range
of maximization. At a maximizing radius $u_i$ put
$a_i=h_{p,e_i}(u_i)$. Then $u_i^{b+1}/a_i\to0$ since
$\gamma'<b+1$ and $a_i/u_i^{\gamma'}\to\infty$. Thus, as in
the proof of \eqref{eq:window-out}, changing the replacement
from scale $u_i$ to $2^ju_i$ for fixed $j\ge0$ costs $o(1)$
in $L^2(B_1)$ for $a_i^{-1}\partial_{e_i}[V_{p,u_i}(u_i\,\cdot)]$.
The same comparison on successive balls and a diagonal subsequence
give convergence in $L^2_{\rm loc}(\R^7)$ to an even function
$Z$ with zero trace on $K(q)$ satisfying \eqref{eq:mixed-weak}
in every ball centred at the origin. Here
$\mathcal C_p$ consists only of the normalization of $q$, which
has the same contact set. The norms of $Z$ satisfy $N_Z(1)=1$, $N_Z(1/2)\le2^{-m}$ and
$N_Z(2^j)\le2^{j(\gamma'-1)}$ for all integers $j\ge0$.
The bounds at $2^j$ restrict every degree in the homogeneous
expansion of $Z$ to at most $\gamma'-1$. Since $[m,\gamma'-1]$
contains no mixed degree at $q$, all these degrees are strictly
below $m$. Orthogonality then gives $N_Z(1/2)>2^{-m}N_Z(1)$,
a contradiction.

Iteration of \eqref{eq:sector-step} from \eqref{eq:window} yields
$h_{p,e}(2^j r)\le C_{2111}(p)(2^jr)^{\gamma'}$ up to a fixed
small radius. The comparison of consecutive replacements by
\eqref{eq:mixed-cacc} and \eqref{eq:mixed-replacement} gives the
same estimate at intermediate scales, as in the proof of
Corollary~\ref{cor:transfer}. At each fixed small $R$, pass
to the limit in the projected secant directions as $r\downarrow0$.
Since $\gamma'>\gamma$, the resulting $O(R^{\gamma'-1})$ bound
places every limiting direction of secants at $p$ in the space
\[
 F_p^\gamma=\{v\in L_p:[\partial_v V_{p,R}]_R=O(R^{\gamma-1})
                                        \text{ as }R\downarrow0\}.
\]
The limits of secants here are taken within the subdivided piece.
This space is contained in the space of translation invariance of
$q$ on $L_p$, by rescaling. The latter is exactly $\widehat T_p$.
In fact, invariance under another direction would reduce $q$ to
two variables, so its nonzero trace would be a multiple of the
positive part of a linear function raised to degree $\lambda$,
by homogeneity and the existence of an open contact region.
This contradicts the first bound of \eqref{eq:regular-sector}
near a nonzero edge point.

Where $\dim F_p^\gamma\le3$, the graph argument in
Section~\ref{sec:intro} and the parameter estimate in
Corollary~\ref{cor:uniformopening} give a null parameter image.
At the remaining points $F_p^\gamma=\widehat T_p$. A basis gives the
bound uniformly over unit vectors in $\widehat T_p$. By
Remark~\ref{rem:curved-transfer} the change to the replacements
$\widehat V_{p,R}$ costs $O(R^b)$ in the derivative norm. This
proves \eqref{eq:sector-flat} and the other assertions.
\end{proof}

\begin{proposition}\label{prop:sector-null}
The parameter projection of $\mathcal R$ has Lebesgue outer
measure zero.
\end{proposition}
\begin{proof}
Work on the pieces of Lemma~\ref{lem:sector-flat} and keep the
earlier pair $p=(x_0,s)$ fixed. Constants may depend on $p$.
Write $p'=(x',t)$, $t>s$, $r=|x'-x_0|$ and use the rotation $O$
in \eqref{eq:curved-compare}. By Lemma~\ref{lem:curved}, $\widehat V_{p,8R}$ and
$\widehat V_{p',8R}\circ O$ are even solutions of
\eqref{eq:signorini} in $B_{32R}$ with the same thin plane $L_p$.
We abbreviate
\[
 U_R=\widehat V_{p,8R},\qquad
 D_R=\widehat V_{p',8R}\circ O-U_R,\qquad R_*=8r .
\]
All estimates involving $p'$ apply to a sufficiently small metric
neighbourhood of $p$ in the piece. For $P=(Y,X)$ we have
\begin{equation}\label{eq:sector-approx}
 \|R^{-\lambda}U_R(R\,\cdot)-q\|_{L^\infty(B_4)}
       \le C_{2112}R^a .
\end{equation}
Indeed the graph displacement in $v_p$ costs at most
$C_{2113}R^{b+1}$ by \eqref{eq:mixed-basic}. Apply
\eqref{eq:curved}, \eqref{eq:sector-rate} and
\eqref{eq:sector-choices}.

\paragraph{Averages in the four directions of invariance.}
Take a nonnegative smooth radial function $\zeta$ supported in
$B_{1/8}$ and strictly positive on $B_{1/16}$. For $H\in \widehat T_p$
identify $H$ with $(H,0)$ and put
\[
 \mathcal A_R(Z,H)=R^{-\beta}\int_{\R^7}Z(H+RP)\phi(X)\zeta(P)\,dP .
\]
We use this notation only when the support of the integral lies
in the domain of $Z$. For $|H|\le R/2$ the change of variables
$P\mapsto H+RP$ and homogeneity give
\begin{equation}\label{eq:moment-diff}
 \mathcal A_{2R}(Z,H)-\mathcal A_R(Z,H)
  =R^{-\beta}\int Z(RP)\Delta_{\rm cl}
                  \big(\phi(X)f(P-H/R)\big)\,dP
\end{equation}
for a fixed radial $f\in C^\infty_c(B_{1/3})$.
In fact, let $J(u)=2^{-7-2\beta}\zeta(u/2)-\zeta(u)$, denoting
a radial function and its radial expression by the same symbol.
Then $\int_0^\infty J(u)u^{6+2\beta}\,du=0$. Set
\[
 f'(u)=u^{-6-2\beta}\int_0^u J(v)v^{6+2\beta}\,dv,\qquad
 f(u)=-\int_u^\infty f'(v)\,dv
 \quad\text{for }u>0 .
\]
The integral identity gives compact support, and writing
$f'(u)=u\int_0^1J(uv)v^{6+2\beta}\,dv$ gives smoothness at zero.
Since $H\in \widehat T_p$ and $\phi$ depends only on $X$, homogeneity
gives $(P-H/R)\cdot\nabla\phi=\beta\phi$. Thus the radial
operator on $f$ is $f''+(6+2\beta)f'/u$, and we get
$\Delta_{\rm cl}(\phi(X)f(P-H/R))=\phi(X)J(|P-H/R|)$.
This proves \eqref{eq:moment-diff}. Each differentiation in $H$
costs a factor $R^{-1}$ in the test function, and preserves the
zero normal derivative condition of Lemma~\ref{lem:projection}.

Fix a unit vector $v\in \widehat T_p$ and put
$A_R(H)=\mathcal A_R(\partial_v U_R,H)$.
For $j=0,1,2,3$, Lemma~\ref{lem:central} applied to
\eqref{eq:sector-approx} and \eqref{eq:moment-diff} yields
\begin{equation}\label{eq:moment-derivatives}
 \sup_{|H|\le R/2}|\nabla_H^j(A_{2R}-A_R)(H)|
 \le C_{2114}\left(R^{\gamma-1-\beta+a\sigma-j}
                    +R^{k-1-\beta-j}\right).
\end{equation}
For the first term apply the lemma to the derivative of
$R^{-\lambda}U_R(R\,\cdot)$, which is
$R^{1-\lambda}(\partial_v U_R)(R\,\cdot)$. The factor
$R^{1-\lambda}$ cancels from the two sides, and
\eqref{eq:sector-flat} at $8R$ gives
$\|(\partial_v U_R)(R\,\cdot)\|_{L^2(B_4)}\le C_{2115}R^{\gamma-1}$.
For the second, \eqref{eq:curved} gives
$\|U_{2R}-U_R\|_{L^\infty(B_{8R})}\le C_{2116} R^k$.
Thus \eqref{eq:mixed-cacc} bounds the quadratic mean of the
gradient of the difference on $B_{4R}$ by $C_{2117} R^{k-1}$.
The derivatives in $H$ fall on the smooth translated kernel.

Both exponents in \eqref{eq:moment-derivatives} strictly exceed
$3-j$. For $j\le2$ the bound
$|\nabla_H^j A_R(0)|\le C_{2118}R^{\gamma-1-\beta-j}$
tends to zero. Summing \eqref{eq:moment-derivatives} downwards
from $R$ therefore gives $|\nabla_H^j A_R(0)|\le C_{2119}R^{3-j}$.
For $j=3$ sum towards a fixed interval of small outer radii,
keeping the same $H$ with $|H|\le R/2$. The sum is bounded
independently of $R$. Taylor's formula now yields
\begin{equation}\label{eq:moment-flat}
 |\mathcal A_R(\partial_v U_R,H)|\le C_{2120}R^3
 \quad\text{for }v\in \widehat T_p,\quad |v|\le1,\quad |H|\le R/2 .
\end{equation}

\paragraph{The difference at the two centres.}
For $R=2^{-j}R_*$, $j=0,1,\ldots$, we claim
\begin{equation}\label{eq:moment-centres}
 \|D_R(R\,\cdot)\|_{L^\infty(B_4)}
       \le C_{2121} r^{\gamma-3} R^3 .
\end{equation}
At any fixed multiple of $r$ at least $r$, the centred difference
of the original replacements has quadratic mean $O(r^\gamma)$
on the ball of the corresponding radius. Indeed in
\eqref{eq:mixed-compare} use \eqref{eq:mixed-M}, \eqref{eq:window}
and the segment estimate following \eqref{eq:mixed-G}, together
with the last assertion of Lemma~\ref{lem:sector-flat}.
Starting at $8R_*$, iterate \eqref{eq:mixed-inward} for the
difference with exponent $\gamma$. Its proof works for every
$4<\gamma<b+1$ in a sufficiently small metric neighbourhood of $p$.
As $\gamma>3$, the errors sum to at most $C_{2122}r^{\gamma-3}R^3$.
Changing to the curved replacements costs $O(R^{b+1})$ by
Remark~\ref{rem:curved-transfer}. The submean inequality for
$D_R^2$ on $B_{8R}$ proves \eqref{eq:moment-centres}.

By \eqref{eq:sector-approx} and \eqref{eq:moment-centres}, both
$R^{-\lambda}U_R(R\,\cdot)$ and
$R^{-\lambda}\widehat V_{p',8R}(OR\,\cdot)$ are within
$C_{2123}(R^a+r^{\gamma-3}R^{3-\lambda})$ of $q$ in
$L^\infty(B_4)$. Apply \eqref{eq:moment-diff} with $H=0$ and use
Lemma~\ref{lem:central}. When the bound for the distance exceeds
one, use the direct integral estimate from
\eqref{eq:projection-angular}. As changing the replacements
between the two scales costs $O(R^k)$, we obtain
\[
 \begin{aligned}
 |\mathcal A_{2R}(D_{2R},0)-\mathcal A_R(D_R,0)|
 &\le C_{2124}R^{k-\beta}\\
 &\quad+C_{2125} r^{\gamma-3} R^{3-\beta}
                 (R^a+r^{\gamma-3}R^{3-\lambda})^\sigma .
 \end{aligned}
\]
For fixed $r$, \eqref{eq:moment-centres} bounds
$|\mathcal A_R(D_R,0)|$ by a constant times
$r^{\gamma-3}R^{3-\beta}$, which tends to zero as $R\downarrow0$.
Since $3-\beta-(\lambda-3)\sigma>0$, summing up to $R_*$ gives
\begin{equation}\label{eq:moment-d}
 |\mathcal A_{R_*}(D_{R_*},0)|\le C_{2126}
 \left(r^{k-\beta}+r^{\gamma-\beta+a\sigma}
       +r^{\gamma-\beta+(\gamma-\lambda)\sigma}\right)
 \le C_{2127}r^4
\end{equation}
by \eqref{eq:sector-choices}.

\paragraph{Translation of the Signorini replacement $U_R$.}
In the rest of the proof write $R=R_*$, $d_L=|d_L|e$ and
$e=e_Y+e_X$ in the flat and transverse coordinates. By
Lemma~\ref{lem:sector-flat} and Remark~\ref{rem:curved-transfer},
\[
 [\partial_e U_R]_{8R}\le C_{2128}r^{\gamma-1},\qquad
 [\nabla\partial_e U_R]_{4R}\le C_{2129}r^{\gamma-2}.
\]
For the second estimate use \eqref{eq:mixed-cacc} for tangential
difference quotients. Subtracting the derivative in direction $e_Y$
using \eqref{eq:sector-flat} gives
$[\partial_{e_X}U_R]_{8R}\le C_{2130}r^{\gamma-1}$.
On the other hand the derivatives of $R^{-\lambda}U_R(R\,\cdot)$
converge in $L^2(B_1)$ to those of $q$, by
\eqref{eq:sector-approx} and \eqref{eq:mixed-cacc}.
The map $h\mapsto\partial_h q$ is injective on the two-dimensional
thin transverse plane by the invariance argument in
Lemma~\ref{lem:sector-flat}. Compactness of its unit circle gives
\begin{equation}\label{eq:moment-tilt}
 |e_X|\le C_{2131} r^{\gamma-\lambda}.
\end{equation}

Put $F(P)=U_R(P+d_L)-U_R(P)$. Integration along the segment gives
\[
 \mathcal A_R(F,0)=\int_0^{|d_L|}\mathcal A_R(\partial_e U_R,t'e_Y)\,dt'
                 +O(r^{2\gamma-\lambda-\beta}).
\]
By the Sobolev translation estimate and Cauchy--Schwarz,
omitting the transverse displacement $t'e_X$ introduces an error
bounded by $C_{2132}R^{-\beta}r^2|e_X|[\nabla\partial_e U_R]_{4R}$. By \eqref{eq:sector-choices} the exponent
$2\gamma-\lambda-\beta$ exceeds four.
The contribution of $e_Y$ is $O(r^4)$ by \eqref{eq:moment-flat}.
For $e_X$, the average of $\partial_{e_X}q$ at every flat shift
is zero. In fact tangential difference quotients and
\eqref{eq:mixed-cacc} show that $\partial_{e_X}q$ solves
\eqref{eq:mixed-weak} in the three $X$-variables with zero trace
on $K\times\{0\}$, by the compactness argument preceding
Lemma~\ref{lem:mixed-spectrum}. Its degree $\lambda-1$ differs from
$\beta$. Orthogonality on the transverse sphere and integration
first in the angular variables of $X$ give the assertion.
Integrate by parts in $X$ in the remaining average of
$\partial_{e_X}(U_R-q)$. The first derivatives in $X$ of $\phi(X)\zeta(P)$ are
integrable by \eqref{eq:projection-angular}. Thus by
\eqref{eq:sector-approx} and \eqref{eq:moment-tilt} the integral
over $t'$ is at most
\[
 C_{2133}r R^{-\beta-1}|e_X|R^{\lambda+a}
       \le C_{2134}r^{\gamma+a-\beta}.
\]
Since $\gamma+a-\beta>4$, we obtain
\[
 |\mathcal A_R(F,0)|\le C_{2135} r^4 .
\]

In \eqref{eq:curved-compare} at radius $8R$, the error
$O(E_b(8R))=O(R^k)$ contributes $O(R^{k-\beta})=o(r^4)$
to the average since $R=8r$ and $k>4+\beta$. Combining the
bound for $\mathcal A_R(F,0)$ with \eqref{eq:moment-d} and
$\widehat G\ge0$, we infer
$0\le\mathcal A_R(\widehat G,0)\le C_{2136} r^4$.
For the lower bound take a fixed small ball about $n/32$ in
$B_{1/16}$. On it $\phi\zeta$ is bounded below by a positive
constant. The points $d+\Psi_{p'}(ORP)$ for $P$ in this ball
have normal coordinate at least $R/64$ for small $r$, by
\eqref{eq:mixed-align}. They can be joined to $Rn$ by a uniform
Harnack chain in the earlier positive phase, since
$|z|\le C_{2137}|P|^2$ on $K_p$ near zero. By nonnegativity of
the other term in the even average and Lemma~\ref{lem:sector-lower},
$\mathcal A_R(\widehat G,0)\ge c_2(p)(t-s)$. This proves
$t-s\le C_{2138}(p)r^4$ for every sufficiently close later pair.
Bounding the constants and reciprocal neighbourhood radii on
countably many subsets and using separability as in
Proposition~\ref{prop:window} gives a uniform fourth-order
modulus on each piece. The four-dimensional graph coverings of
Corollary~\ref{cor:transfer} and Theorem~\ref{lem:slice} now give
the conclusion.
\end{proof}

\subsection{The spherical Dirichlet problem}\label{sec:spherical-form}

Let $Z=(x_1,x_2,z)\in\R^3$ and write $x_1+{\rm i}x_2=\rho e^{{\rm i}\theta}$.
Let $R_\vartheta$ be rotation through $\vartheta$ about the $z$-axis.
For $3<\lambda<4$ let $q$ be a nonzero solution of
\eqref{eq:signorini} in $\R^3$ with thin plane $\{z=0\}$.
Assume that $q$ is even in $z$ and homogeneous of degree $\lambda$.
Put $K(q)=\{(x_1,x_2,0):q(x_1,x_2,0)=0\}$.
Examples with three congruent contact sectors are given by
Franceschini and Savin \cite[Theorem 1]{FScones} with $m=3$.
With $K(q)$ fixed, a mixed solution is an even function in
$H^1_{\rm loc}(\R^3)$ with zero trace on $K(q)$ satisfying
\eqref{eq:mixed-weak} in every ball centred at zero. On the upper
half-space this imposes the homogeneous Neumann condition on
$\{z=0\}\setminus K(q)$.
Let $S_+=\mathbb S^2\cap\{z>0\}$, $C=\partial S_+$ and
$\Lambda=\lambda(\lambda+1)$. We identify $C$ with the circle
parametrized by $\theta$. For $f\in H^{1/2}(C;\mathbb C)$ let
$U_f\in H^1(S_+;\mathbb C)$ solve
$-\Delta_{\mathbb S^2}U_f=\Lambda U_f$ in $S_+$ with trace $f$
on all of $C$.
Existence and uniqueness follow from the trace theorem and the
Fredholm alternative, since the Dirichlet eigenfunctions extend
oddly to spherical harmonics and $\lambda$ is nonintegral.
Use the Hermitian form
\[
 B_\lambda(f,g)=\frac{1}{2\pi}\int_{S_+}
  \big(\nabla_{\mathbb S^2}U_f\cdot\overline{\nabla_{\mathbb S^2}U_g}
           -\Lambda U_f\overline{U_g}\big).
\]
If $f_k=(2\pi)^{-1}\int_0^{2\pi} f(\theta)e^{-{\rm i}k\theta}\,d\theta$
for $k\in\mathbb Z$, rotational invariance and reflection give
\[
 B_\lambda(f,g)=\sum_{k\in\mathbb Z} c_k(\lambda) f_k\overline{g_k},
 \qquad c_{-k}(\lambda)=c_k(\lambda)\in\R .
\]
The form is bounded on $H^{1/2}$, so $|c_k(\lambda)|\le
C_{2201}(1+|k|)$. By the weak equation, the traces of the mixed
solutions of degree $\lambda$ are precisely the kernel of this form
restricted to the subspace of traces vanishing on $C\cap K(q)$.
Indeed, radial separation gives the spherical equation, and a test
with admissible trace $g$ is the sum of $U_g$ and a zero-trace test.
The trace map is injective on the mixed eigenspace.

To determine the sign of $c_k=c_k(\lambda)$ we compare the
Neumann and Dirichlet eigenvalue counts in each Fourier mode.
For the corresponding counting identity, see Friedlander
\cite{Friedlander91} and Safarov \cite[Introduction, $(*)$]{Safarov08}.
We give the calculation on the hemisphere.
In the $k$th Fourier mode the Neumann degrees are $|k|,|k|+2,\ldots$ and the Dirichlet
degrees are $|k|+1,|k|+3,\ldots$, each simple. This follows by
even and odd reflection and the spherical harmonic decomposition.
Equivalently, for $k\ge0$ a homogeneous polynomial of degree $l$
in that mode is a linear combination of
$(x_1+{\rm i}x_2)^k\rho^{2j}z^{l-k-2j}$ for $0\le2j\le l-k$.
Harmonicity fixes all coefficients from the first, and reflection
in $z$ has parity $(-1)^{l-k}$. Subtracting the solution with the prescribed boundary trace
decomposes the $k$th Fourier mode of $H^1(S_+;\mathbb C)$ into
its zero-trace subspace and the line spanned by $U_{\exp({\rm i}k\theta)}$. The two
summands are orthogonal for the shifted Dirichlet form by the
weak equation for $U_{\exp({\rm i}k\theta)}$. The negative index
of the form on the entire mode counts the Neumann degrees below
$\lambda$. The negative index on the zero-trace subspace counts the
Dirichlet degrees below $\lambda$. The difference of these indices
is one if $c_k<0$ and zero if $c_k\ge0$. Equality $c_k=0$
would yield a Neumann eigenfunction of degree $\lambda$. Thus
\begin{equation}\label{eq:spherical-sign}
 c_k<0\ \text{for }|k|=1,3,\qquad
 c_k>0\ \text{for all other }k\in\mathbb Z .
\end{equation}

For each integer $k$ extend $U_{\exp({\rm i}k\theta)}$ homogeneously
with degree $\lambda$ to the upper half-space. The extension is
harmonic, with trace $\rho^\lambda e^{{\rm i}k\theta}$ and negative
upper normal derivative $c_k\rho^{\lambda-1}e^{{\rm i}k\theta}$
for $\rho>0$, by Green's identity. Apply $\partial_{x_1}+{\rm i}
\partial_{x_2}$ to this extension and $\partial_{x_1}-{\rm i}
\partial_{x_2}$ to the extension for $k+2$. The traces of the
derivatives are $(\lambda-k)\rho^{\lambda-1}e^{{\rm i}(k+1)\theta}$
and $(\lambda+k+2)\rho^{\lambda-1}e^{{\rm i}(k+1)\theta}$.
After division by $\lambda-k$ and $\lambda+k+2$, respectively,
the derivatives have the same trace. Since $\lambda-1$ is
nonintegral, uniqueness for the spherical Dirichlet problem at
degree $\lambda-1$ gives equality of the normalized derivatives. Comparing their normal
derivatives gives
\begin{equation}\label{eq:spherical-recurrence}
 c_{k+2}=\frac{(k+2+\lambda)(k+1-\lambda)}
                  {(k-\lambda)(k+1+\lambda)}c_k
 \quad\text{for }k\in\mathbb Z .
\end{equation}

Now take $f=q|_C$. Both $q$ and $\partial_\theta q$ are mixed
solutions of degree $\lambda$. For the second assertion, rotation
difference quotients satisfy \eqref{eq:mixed-cacc} and are locally
bounded in $L^2$ by the local $H^1$ bound for $q$. Their limit has
zero trace on $K(q)$ by tangential differentiability and nonnegativity
of the trace of $q$. The weak equation follows by the compactness
argument preceding Lemma~\ref{lem:mixed-spectrum}. In particular
$\partial_\theta f\in H^{1/2}(C)$ and
\begin{equation}\label{eq:spherical-cancel}
 \sum_k c_k|f_k|^2=\sum_k k^2c_k|f_k|^2=0 .
\end{equation}

For $t\in(0,1)\cup(2,3)\cup(3,4)$ use $B_t$ and $c_k(t)$
for the same Dirichlet form and its coefficients with $t$ in
place of $\lambda$. Formula \eqref{eq:spherical-recurrence} holds
on each of these intervals by the same differentiation argument.
For $0<t<1$ the shifted parameter $(t-1)t$ is negative, so
uniqueness of the differentiated extension holds in that case
as well. Each $c_k(t)$ decreases strictly on each interval.
Indeed the extension with trace
$\exp({\rm i}k\theta)$ depends differentiably on $t$ by the
Dirichlet resolvent. Its derivative has zero trace, so differentiation
of the form gives
\[
 c_k'(t)=-\frac{2t+1}{2\pi}\int_{S_+}
           |U_{\exp({\rm i}k\theta)}|^2<0 ,
\]
where the extension is taken at $t$. Put $y=t(t+1)$. For $k>0$
with $k^2>y$ we have
\begin{equation}\label{eq:three-high}
 k-y/k<\sqrt{k^2-y}\le c_k(t)<k .
\end{equation}
In fact, writing $z=\tanh u$ on the hemisphere, the metric is
$(\cosh u)^{-2}(du^2+d\theta^2)$. In this Fourier mode $c_k(t)$
is the minimum of
\[
 \int_0^\infty\left(|v'|^2+
       (k^2-y(\cosh u)^{-2})|v|^2\right)du
 \quad\text{over }v\in H^1(0,\infty),\ v(0)=1 .
\]
Replacing the coefficient of $|v|^2$ by $k^2-y$ gives a lower
bound. With $a=\sqrt{k^2-y}$ the resulting integral equals
$a+\int_0^\infty|v'+av|^2\,du$ since $v(0)=1$ and
$v(u)\to0$ as $u\to\infty$. Testing with $e^{-ku}$ gives
the upper bound.

We shall also use the product identity
\begin{equation}\label{eq:sph-product}
 c_j(t)c_{j+1}(t)=j(j+1)-y
 \quad\text{for integers }j\ge0,\quad y=t(t+1).
\end{equation}
By \eqref{eq:spherical-recurrence} the quotient of the two sides
is independent of $j$. By \eqref{eq:three-high} it tends to one
as $j\to\infty$, proving \eqref{eq:sph-product}.
\subsection{An interval containing the possible degrees between three and four}

For the solution $q$ in Section~\ref{sec:spherical-form} put
$f=q|_C$ and $g=\partial_\nu q|_C$, with the outward conormal of
$S_+$. By Green's formula and the definition of $B_\lambda$,
$g_k=c_k(\lambda)f_k$ in the notation of \eqref{eq:intro-angular}.
Both $f,g$ are nonnegative, and neither vanishes identically
by reflection. By complementarity,
\begin{equation}\label{eq:interval-two}
 \sum_{k\in\mathbb Z} c_k(\lambda)|f_k|^2=0,\qquad
 \sum_{k\in\mathbb Z} c_k(\lambda)^{-1}|g_k|^2=0 .
\end{equation}
The sums converge absolutely by Cauchy--Schwarz applied to
$(f_k)$ and $(g_k)$. By Section~\ref{sec:spherical-form} each
$c_k$ decreases strictly on $(3,4)$ and has constant sign there.
Its reciprocal therefore increases strictly.

\begin{lemma}\label{lem:interval}
Every $\lambda\in\mathfrak L\cap(3,4)$ satisfies
$\tfrac{436}{125}<\lambda<\tfrac{357}{100}$.
\end{lemma}
\begin{proof}
We compare the two forms in \eqref{eq:interval-two} with averages
of products of translates. For $k\ge0$ let $T_k$ be the polynomial
given by $T_k(\cos\theta)=\cos(k\theta)$. For every real
nonnegative $h\in L^2(C)$ we have
\begin{equation}\label{eq:interval-translation}
 \sum_{k\in\mathbb Z} T_{|k|}(\cos\theta)|h_k|^2
   =\frac1{2\pi}\int_0^{2\pi}h(\alpha)h(\alpha+\theta)\,d\alpha
   \ge0
 \quad\text{for }\theta\in\R .
\end{equation}

\emph{Lower bound.}
Put $t_- =436/125$, $y=t_-(t_-+1)$ and $a=417/100$. We compare
$c_k(t_-)$ with the coefficients
\[
 p_k=\frac{7T_k(3/5)+193T_k(-239/250)}{48}
 \quad\text{for integers }k\ge0 .
\]
By \eqref{eq:sph-product} and \eqref{eq:three-high},
\[
 c_0(t_-)\ge\sqrt{100-y}
 \prod_{j=0,2,4,6,8}
   \frac{j(j+1)-y}{(j+1)(j+2)-y}>a .
\]
The last inequality follows by squaring the positive expressions
and using $y=436\cdot561/125^2$. To compare the low modes, use
$T_2(x)=2x^2-1$, $T_3(x)=4x^3-3x$, $T_4=2T_2^2-1$ and
$T_5=2T_2T_3-T_1$. Substitution gives
\[
 \begin{aligned}
 p_0&=25/6<a, &
 p_1&<-751/200<-y/a,\\
 p_2&<10/3<(y-2)a/y, &
 p_3&<-332/125<-\frac{(y-6)y}{(y-2)a},\\
 p_4&<11/8<\frac{(y-12)(y-2)a}{(y-6)y}, &
 p_5&<0 .
 \end{aligned}
\]
By \eqref{eq:sph-product} the bounds on the right for $k=0,\ldots,4$
are strictly below $c_k(t_-)$. Also $c_5(t_-)>0$ by
\eqref{eq:spherical-sign}. For $k\ge6$,
$p_k\le25/6<\sqrt{36-y}\le c_k(t_-)$ by \eqref{eq:three-high}.
It follows from \eqref{eq:interval-translation} that
\begin{equation}\label{eq:sph-positive}
 B_{t_-}(h,h)>\sum_{k\in\mathbb Z}p_{|k|}|h_k|^2\ge0
 \quad\text{for every nonzero }h\in H^{1/2}(C;\R),\ h\ge0 .
\end{equation}
If $\lambda\le t_-$, monotonicity and \eqref{eq:sph-positive}
give $B_\lambda(f,f)>0$, contrary to \eqref{eq:interval-two}.

\emph{Upper bound.}
Put $t_+=357/100$, $Y=t_+(t_++1)$ and $a_j=c_j(t_+)$ for
$j\ge0$. We first bound $a_6$ from above. In the variational
formula for $a_8$, use $e^{-7u}$ and the inequality
$(\cosh u)^{-2}=1-\tanh^2u\ge1-u^2$ for $u\ge0$. By
\eqref{eq:sph-product},
\[
 a_6=\frac{42-Y}{56-Y}a_8
 \le\frac{42-Y}{56-Y}
   \left(\frac{113-Y}{14}+\frac{Y}{4\cdot7^3}\right)
 <\frac{112}{25}.
\]
Since $a_4=(20-Y)a_6/(30-Y)$, $a_2=(6-Y)a_4/(12-Y)$ and
$a_0=Ya_2/(Y-2)$, substitution yields
\[
 a_0<125/38,\quad a_2<3,\quad a_4<2,\quad
 \frac1{a_1}=-\frac{a_0}{Y}>-\frac{21}{100},\quad
 \frac1{a_3}=-\frac{a_4}{Y-12}>-\frac7{25}.
\]

Set $b=13/80$ and $p=38/125$. Average
\eqref{eq:interval-translation} for $h=g$ at the angles
$\pi+u+v$ and $\pi/3+u+v$, with respective weights $4p/5$ and
$p/5$, using the uniform probability measure on $[-b,b]^2$
for $(u,v)$. Since the mean of $e^{{\rm i}ku}$ on $[-b,b]$
is $\sin(kb)/(kb)$, we obtain
\begin{equation}\label{eq:sph-average}
 \sum_{k\in\mathbb Z}d_{|k|}|g_k|^2\ge0,\qquad
 d_k=p(-1)^k w_k\left(\frac{\sin(kb)}{kb}\right)^2,\quad
 w_k=\begin{cases}1&\text{if }3\mid k,\\
                  7/10&\text{otherwise}.
       \end{cases}
\end{equation}
Here the quotient at zero is one. The weights follow from
$(-1)^k\cos(k\pi/3)=\cos(2k\pi/3)$.

We claim $d_k<1/a_k$ for $k\ge0$. For $k=0,2,4$ this follows
from $d_k\le p$ and the bounds above. For $0\le x\le 8b$ the
alternating series for $\sin x$ gives
\[
 1-x^2/6\le\sin x/x\le1-x^2/6+x^4/120 .
\]
Consequently
\[
 \begin{aligned}
 -d_1&\ge (7p/10)(1-b^2/6)^2>21/100,\\
 -d_3&\ge p(1-9b^2/6)^2>7/25,\\
 d_6&\le p(1-6b^2+(6b)^4/120)^2<2/9<1/a_6,\\
 d_8&\le (7p/10)(1-(8b)^2/6+(8b)^4/120)^2<1/8<1/a_8 .
 \end{aligned}
\]
For odd $k\ge5$ we have $d_k\le0<1/a_k$. For even $k\ge10$,
the bounds $7p/(10b^2)<10$ and $p/b^2<12$ give
$d_k\le p w_k/(kb)^2<1/k<1/a_k$, by \eqref{eq:three-high}.
This proves the claim. If $\lambda\ge t_+$, monotonicity of the
reciprocals and \eqref{eq:sph-average} give
\[
 \sum_{k\in\mathbb Z}\frac{|g_k|^2}{c_k(\lambda)}
 \ge\sum_{k\in\mathbb Z}\frac{|g_k|^2}{a_{|k|}}
 >\sum_{k\in\mathbb Z}d_{|k|}|g_k|^2\ge0 ,
\]
contradicting \eqref{eq:interval-two}.
\end{proof}

Let $\beta\ge0$ be defined by
\[
 \beta(\beta+1)=
 \inf_{\substack{0\ne u\in H^1(S_+)\\
             u|_{C\cap K(q)}=0}}
 \frac{\int_{S_+}|\nabla_S u|^2}{\int_{S_+}u^2}.
\]
The trace constraint is understood almost everywhere on the
contact arcs.

\begin{lemma}\label{lem:first-degree-sharp}
For each nonzero even homogeneous solution $q$ of
\eqref{eq:signorini} in $\R^3$ with $L=\{z=0\}$ and degree
$\lambda\in(3,4)$, the first mixed degree $\beta$ for
$C\cap K(q)$ satisfies
\begin{equation}\label{eq:first-degree-sharp}
 \beta<\min\left\{\frac78,\lambda-\frac{21}8\right\}.
\end{equation}
\end{lemma}
\begin{proof}
Put $t_-=436/125$, $v_-=863/1000=t_--21/8$ and
$v=\min\{7/8,\lambda-21/8\}$. By Lemma~\ref{lem:interval},
$v_-\le v\le7/8$. We shall prove a comparison of the form
\begin{equation}\label{eq:first-sharp-symbol}
 c_k(v)<(a+bk^2)c_k(\lambda)-p_k
 \quad\text{for all integers }k\ge0,
\end{equation}
where $p_k$ is a positive linear combination of the coefficients
$T_k(x)$ in \eqref{eq:interval-translation}, with $x\in[-1,1]$.
Indeed, multiply by $|f_k|^2$ and sum over $\mathbb Z$, extending
$p_k$ evenly. The two sums multiplying $a$ and $b$ vanish by
\eqref{eq:spherical-cancel}, and the sum with $p_k$ is nonnegative.
Thus $B_v(f,f)<0$. Let $U$ solve
$-\Delta_S U=v(v+1)U$ in $S_+$ with trace $f=q|_C$ on $C$.
By the definition of $B_v$, the Rayleigh quotient of $U$ is
less than $v(v+1)$. Its trace vanishes on $C\cap K(q)$. This proves \eqref{eq:first-degree-sharp}.

\emph{Bounds for the low modes.}
For $y=t(t+1)$, the trial function $e^{-ku}$ in the variational
formula for \eqref{eq:three-high} and the inequality
$(\cosh u)^{-2}\ge1-u^2$ give
\[
 \sqrt{k^2-y}\le c_k(t)\le k-\frac y{2k}+\frac y{4k^3}
 \quad\text{for }k>0,\ k^2>y.
\]
To use these inequalities at $k=12$ put
\[
 P(y)=\prod_{j=0,2,\ldots,10}
       \frac{j(j+1)-y}{(j+1)(j+2)-y},\qquad
 A(t)=|P(y)|\sqrt{144-y}.
\]
By \eqref{eq:sph-product}, $c_0(t)=P(y)c_{12}(t)$, so
\[
 A(t)\le |c_0(t)|
 \le |P(y)|\left(12-\frac y{24}+\frac y{4\cdot12^3}\right).
\]
For use below, substituting $y=t(t+1)$ and squaring gives
\[
\begin{aligned}
 \frac{4171}{1000}<A(t_-)<\frac{21}5,\qquad
 &A(7/2)>\frac{4029}{1000},\\
 A(v_-)>\frac{6583}{1000},\qquad
 &A(7/8)>\frac{729}{100}.
\end{aligned}
\]
For the other low modes use
\[
 c_1=-\frac y{c_0},\qquad c_2=\frac{y-2}{y}c_0,\qquad
 c_3=\frac{6-y}{c_2},\qquad c_4=\frac{y-12}{y-6}c_2 .
\]
At $t=7/2$, using $y=63/4$ in these formulas yields
\begin{equation}\label{eq:first-sharp-large}
 c_1>-\frac{391}{100},\qquad
 \frac{3517}{1000}<c_2<\frac{353}{100},\qquad
 c_3>-\frac{2773}{1000},\qquad
 c_4>\frac{1352}{1000}.
\end{equation}
At $t=v_-$ we have $y=863\cdot1863/10^6$ and
$16059/10000<c_2<16062/10000$. Thus by monotonicity
\begin{equation}\label{eq:first-sharp-small}
 c_1(v)<\frac{245}{1000},\quad
 c_2(v)<\frac{1607}{1000},\quad
 c_3(v)<\frac{2736}{1000},\quad
 c_4(v)<\frac{3801}{1000}.
\end{equation}
We also have $c_1(7/8)<113/500$ by the bound on $A(7/8)$.

\emph{The range $\lambda\le7/2$.}
Take $a=4$, $b=0$ and put
\[
 r=\frac{19}{39},\qquad s=-\frac{79}{84},\qquad
 p_k=\frac{21}5T_k(r)+\frac{286}{15}T_k(s).
\]
For $k=0$ the two arguments of $c_0$ vary together. Write
$D_j(y)=(j(j+1)-y)^{-1}-((j+1)(j+2)-y)^{-1}$.
Logarithmic differentiation gives
\[
 \frac{A'(t)}{A(t)}
 =-(2t+1)\left(\sum_{j=0,2,\ldots,10}D_j(y)
                         +\frac1{2(144-y)}\right).
\]
On $[t_-,7/2]$ each $D_j$ is positive. The first two decrease
in $y$, while all the others increase. Consequently, with
$l=t_-(t_-+1)$ and $h=63/4$,
\[
 0<-\frac{A'(t)}{A(t)}
 \le8\left(D_0(l)+D_2(l)+\sum_{j=4,6,8,10}D_j(h)
                          +\frac1{2(144-h)}\right)<3.
\]
On $[v_-,7/8]$, $-D_0$ is positive and increasing, as are
$D_j$ for $j\ge2$. With $l=v_-(v_-+1)$ and $h=105/64$ we obtain
\[
 \frac{A'(t)}{A(t)}
 \ge(2v_-+1)\left(-D_0(l)-\sum_{j=2,4,\ldots,10}D_j(h)
                              -\frac1{2(144-h)}\right)>8.
\]
Thus the derivative of $4A(\lambda)+A(\lambda-21/8)$ is
greater than $-12A(\lambda)+8A(\lambda-21/8)$, which is at
least $-12A(t_-)+8A(v_-)>0$. The signs of $P$ on the two intervals
give
\[
 4c_0(\lambda)-c_0(v)
 \ge 4A(t_-)+A(v_-)>\frac{4\cdot4171+6583}{1000}
 >\frac{349}{15}=p_0 .
\]

For $k\ge1$ we can use $c_k(\lambda)\ge c_k(7/2)$ throughout.
Using $T_2(x)=2x^2-1$, $T_3(x)=4x^3-3x$ and $T_4=2T_2^2-1$ gives
\[
 p_1<-\frac{3177}{200},\qquad p_2<\frac{623}{50},\qquad
 p_3<-\frac{346}{25},\qquad p_4<\frac{321}{200}.
\]
These are at most the respective lower bounds for
$4c_k(7/2)-c_k(v)$ from
\eqref{eq:first-sharp-large} and \eqref{eq:first-sharp-small}.
Next, $T_{2j}=2T_j^2-1$ and $T_{2j+1}=2T_jT_{j+1}-T_1$ give
\[
 p_5<11/2,\qquad p_6<0,\qquad p_7<129/8,\qquad p_8<0 .
\]
By \eqref{eq:three-high},
$4c_k(7/2)-c_k(v)>4\sqrt{k^2-63/4}-k$, which is increasing
for $k\ge5$, exceeds $11/2$ at five and exceeds $349/15$
at nine. This proves the comparison for $k=5,6,8$ and all
$k\ge9$. For $k=7$ the trial function bound gives $c_7(v)<69/10$,
and $4\sqrt{49-63/4}-69/10>129/8$.

\emph{The range $\lambda\ge7/2$.}
Now $v=7/8$. Set $Y=\lambda(\lambda+1)$, $Y_0=63/4$ and
$\delta=Y-Y_0$, so $0\le\delta<7/12$ by Lemma~\ref{lem:interval}.
Write $x=-c_3(\lambda)$ and $x_0=69/25$. We use
\begin{equation}\label{eq:first-sharp-x}
 x_0+\delta<x<37/10,\qquad
 c_4(\lambda)>\frac{131}{100}-\frac6{25}\delta .
\end{equation}
Indeed $c_6(\lambda)\ge\sqrt{36-Y}>22/5$. By monotonicity
and the trial $e^{-7u}$ at mode eight,
\[
 c_6(\lambda)\le c_6(7/2)
 \le\frac{42-Y_0}{56-Y_0}
       \left(\frac{113-Y_0}{14}+\frac{Y_0}{4\cdot7^3}\right)
 <\frac{91}{20}.
\]
Now $c_4(\lambda)=c_6(\lambda)(20-Y)/(30-Y)$.
The function $(22/5)(20-Y)/(30-Y)$ exceeds $131/100$ at $Y_0$
and has derivative greater than $-6/25$ up to $Y=49/3$.
Also $x=J(Y)/c_6(\lambda)$, where
\[
 J(Y)=\frac{(Y-12)(30-Y)}{20-Y},\qquad
 J'(Y)=1+\frac{80}{(20-Y)^2}.
\]
Since $J(Y_0)>(91/20)x_0$, $J'(Y_0)>91/20$ and
$J(49/3)<(22/5)(37/10)$, this proves \eqref{eq:first-sharp-x}.

Use the same $r=19/39$ and choose
\[
 a+bk^2=\frac{5k^2-26}{35},\qquad
 p_k=d(x)T_k(r),\qquad d(x)=\frac{273}{100}+\frac{11}{20}x .
\]
For the constant mode, $xc_0(\lambda)=H(Y)$ where
$H(Y)=Y(Y-6)/(Y-2)$. We have $H'(Y)=1+8/(Y-2)^2<11/10$.
In fact $J'(Y_0)>(11/10)(91/20)$, so the preceding argument
gives $x>x_0+(11/10)\delta$ and $H(Y)<H(Y_0)+x-x_0$.
Consequently
\[
 \frac{26}{35}c_0(\lambda)+p_0
 <\frac{26}{35}\frac{H(Y_0)+x-x_0}{x}+d(x)
 <\frac{729}{100}<-c_0(7/8).
\]
For the middle inequality the expression is convex in $x$ and
is less than $729/100$ at both $x=x_0$ and $x=37/10$.

For the next modes write $L_k=(a+bk^2)c_k(\lambda)-p_k$.
Since $-c_1(\lambda)=x(Y-2)/(Y-6)\ge43x/31$, we have
\[
 L_1\ge \frac35\frac{43}{31}x-rd(x)
 \ge\frac35\frac{43}{31}x_0-rd(x_0)>\frac{113}{500}.
\]
Using $T_2(r)<-21/40$, $T_3(r)<-999/1000$,
$T_4(r)<-4/9$ and \eqref{eq:first-sharp-x}, we get
\[
\begin{aligned}
 L_2&>-\frac6{35}\frac{353}{100}+\frac{21}{40}d(x_0)
            >\frac{1607}{1000},\\
 L_3&>-\frac{19}{35}x+\frac{999}{1000}d(x)
            >\frac{2736}{1000},\\
 L_4&>\frac{54}{35}\left(\frac{131}{100}-\frac6{25}\delta\right)
                +\frac49 d(x_0+\delta)>\frac{3801}{1000}.
\end{aligned}
\]
The affine lower bound for $L_3$ increases in $x$, and that for
$L_4$ decreases in $\delta$, so it suffices to substitute $x_0$
and $7/12$, respectively. This proves \eqref{eq:first-sharp-symbol}
for $1\le k\le4$ by \eqref{eq:first-sharp-small}.
Finally $d(x)<5$, $T_5(r)<4/7$ and
$c_5(\lambda)>\sqrt{25-49/3}>29/10$, giving
$L_5>(99/35)(29/10)-20/7>5$.
For $k\ge6$ we have $c_k(\lambda)>2k/3$ by
\eqref{eq:three-high}. Hence $L_k>(154/35)(2k/3)-5>k$.
This proves the comparison in all modes.
\end{proof}

For a homogeneous Signorini solution $q$ in three variables set
$q^\uparrow(Y,X)=q(X)$ for $Y\in\R^4$, $X\in\R^3$.
For $\lambda\in\mathfrak L_{3,4}$ write
$v_\lambda=\min\{7/8,\lambda-21/8\}$. Let $\mathcal U_\lambda$
be the set of $\lambda$-homogeneous solutions of \eqref{eq:signorini}
in $\R^3$ with thin plane $\{z=0\}$, even in $z$ and normalized
by $\|q\|_{L^2(\mathbb S^2)}=1$.

\begin{corollary}\label{cor:first-lift}
For every $\lambda\in\mathfrak L_{3,4}$,
\[
 \max_{q\in\mathcal U_\lambda} b(q^\uparrow)<v_\lambda .
\]
\end{corollary}
\begin{proof}
Take $q\in\mathcal U_\lambda$ and put $v=v_\lambda$.
By the proof of Lemma~\ref{lem:first-degree-sharp}, the
extension of $f=q|_C$ at degree $v$ has Rayleigh quotient
strictly below $v(v+1)$ on $S_+$.
Its even extension belongs to $H^1_0(\mathbb S^2\setminus K(q))$.
Indeed it has zero trace on the contact arcs, and the zero set
has finitely many components by Lemma~\ref{lem:finite-arcs}. After truncation
to bounded functions one can cut off the finitely many endpoints
and isolated zeros with logarithmic cutoffs of arbitrarily small
Dirichlet energy. Away from these points apply zero-trace density
on the two sides of each arc and ordinary smooth approximation
elsewhere. Hence there exists
$\psi\in C_c^\infty(\mathbb S^2\setminus K(q))$ with Rayleigh
quotient $\mathcal R_2(\psi)<v(v+1)$. Here $\mathcal R_j$ is
the quotient of the Dirichlet integral by the squared $L^2$ norm
on $\mathbb S^j$.

On $\mathbb S^6$ put $\Phi(Y,X)=|X|^v\psi(X/|X|)$ for $X\ne0$
and set it equal to zero for $X=0$. It belongs to
$H^1_0(\Omega_{q^\uparrow})$. In fact a cutoff removing
$|X|<\epsilon$ costs $O(\epsilon^{2v+1})$ in squared $H^1$ norm.
Writing $|X|=\sin\alpha$, $|Y|=\cos\alpha$, the surface element
is the product of the two angular elements and
$\sin^2\alpha\cos^3\alpha\,d\alpha$. Put
$I_h=\int_0^{\pi/2}\sin^h\alpha\cos^3\alpha\,d\alpha$ for $h>-1$.
For the Rayleigh quotient $\mathcal R_6$ on this sphere we obtain
\[
 \mathcal R_6(\Phi)
 =\frac{v^2(I_{2v}-I_{2v+2})+\mathcal R_2(\psi)I_{2v}}{I_{2v+2}}
 =v(v+5)+\frac{I_{2v}}{I_{2v+2}}
                   \big(\mathcal R_2(\psi)-v(v+1)\big).
\]
Here the second equality follows from
$I_h=2/((h+1)(h+3))$. By \eqref{eq:open-degree},
$b(q^\uparrow)<v$.

For fixed $\lambda$, $\mathcal U_\lambda$ is compact for local uniform
convergence. Indeed homogeneity and subharmonicity of $q^2$
give uniform local bounds, and the one-sided estimates of
\cite{AC06} give compactness and passage of the boundary conditions
to the limit. Each fixed compactly supported test in
\eqref{eq:open-degree} remains admissible for all nearby profiles,
since on its support in the thin space the limiting trace is
strictly positive. Hence $b(q^\uparrow)$ is upper semicontinuous.
Its maximum on any nonempty such family is strictly less than $v$.
\end{proof}

\subsection{A criterion for a half-plane of contact}

Let $q$ be a nonzero solution of \eqref{eq:signorini} in
$\R^3$ with thin plane $\{z=0\}$. Assume that $q$ is even in
$z$ and homogeneous of degree $\lambda\in(3,4)$. As in
Section~\ref{sec:spherical-form}, let $f$ be the trace of $q$ on the
equatorial circle, and let $f_k$ be its complex Fourier coefficients.

\begin{lemma}\label{lem:disk}
If $13|f_3|\le5|f_1|$, then $\lambda=7/2$ and, after a rotation
of the thin plane, $q$ is either a positive multiple of $Q_{7/2}$
or a profile \eqref{eq:profile3} with both forms in
\eqref{eq:profile3-forms} positive definite. The strict inequality
$13|f_3|<5|f_1|$ implies the latter alternative.
\end{lemma}

\begin{proof}
We first show that $f_1$ and $f_3$ determine $q$ and its degree
throughout the range $(3,4)$, without a size restriction on
these coefficients. Suppose two nonzero even homogeneous
Signorini solutions in $\R^3$ with traces $f,g$ on $C$ and degrees
$\lambda,\mu\in(3,4)$ satisfy $f_1=g_1$ and $f_3=g_3$.
Interchanging them if necessary, take $\lambda\ge\mu$.
Since the traces are real, their negative Fourier coefficients
also agree at indices $-1,-3$. By \eqref{eq:spherical-sign},
$B_\lambda(f-g,f-g)\ge0$, with equality only if $f=g$.
On the other hand, complementarity gives $B_\lambda(f,f)=0$
and $B_\mu(g,g)=0$. Green's identity gives $B_\lambda(f,g)\ge0$,
since the trace $g$ and the outward derivative of the spherical
restriction of the first solution are nonnegative. The strict
decrease of $B_t(g,g)$ for $3<t<4$, proved by differentiation
in Section~\ref{sec:spherical-form}, therefore yields
\[
 0\le B_\lambda(f-g,f-g)
    =B_\lambda(g,g)-2B_\lambda(f,g)
    \le B_\mu(g,g)=0 .
\]
Thus $\lambda=\mu$ and $f=g$. Uniqueness of the angular Dirichlet
problem and homogeneity give equality of the solutions.

We now construct a profile with the prescribed coefficients.
For real $A,b,c$ put $a=A+c/5$. In the coordinates of
\eqref{eq:profile3} the equatorial trace of $q_{a,b,c}$ is
\[
 g(\vartheta)=(\cos\vartheta)_+^{3/2}
     \big(A\cos^2\vartheta+b\sin\vartheta\cos\vartheta
                         +c\sin^2\vartheta\big)
 \quad\text{for }\vartheta\in\R .
\]
Write $I_j=(2\pi)^{-1}\int_{-\pi/2}^{\pi/2}
\cos^j\vartheta\,d\vartheta$ for $j>-1$ and $I=I_{5/2}$.
Integration by parts gives $I_{j+2}=(j+1)I_j/(j+2)$.
In particular $I_{9/2}=7I/9$ and $I_{13/2}=77I/117$.
Using $\cos(3\vartheta)=4\cos^3\vartheta-3\cos\vartheta$ and
$\sin(3\vartheta)=\sin\vartheta(4\cos^2\vartheta-1)$, we obtain
\begin{equation}\label{eq:disk-coeff}
 g_1=\frac I9(7A+2c-2{\rm i}b),\qquad
 g_3=\frac I{117}(35A-22c-30{\rm i}b).
\end{equation}

The hypothesis implies $f_1\ne0$, since otherwise $f_3=0$ and
\eqref{eq:spherical-sign} would give $f=0$ by complementarity.
After a rotation and multiplication by a positive constant we may
therefore assume $f_1=I/9$. Put $w=9f_3/I$, so $13|w|\le5$.
By continuity there exists $\theta\in[-\arcsin(1/3),\arcsin(1/3)]$
such that
\[
 15\sin\theta=13\operatorname{Im}(e^{3{\rm i}\theta}w).
\]
Indeed the left side takes the values $-5$ and $5$ at the two
endpoints, and the absolute value of the right side is at most five.
Set
\[
 X=\frac{13\operatorname{Re}(e^{3{\rm i}\theta}w)}{\cos\theta},
 \qquad c=\frac{(5-X)\cos\theta}{32},\qquad
 A=\frac{(11+X)\cos\theta}{112},\qquad b=-\frac{\sin\theta}{2}.
\]
Then $7A+2c=\cos\theta$ and $35A-22c=X\cos\theta$.
By \eqref{eq:disk-coeff}, the coefficients of
$g(\cdot-\theta)$ at indices one and three are $f_1$ and $f_3$.

It remains to verify the two sign conditions. By the choice of
$\theta$,
\[
 X^2+225\tan^2\theta
 =169|w|^2(1+\tan^2\theta)\le25(1+\tan^2\theta).
\]
Hence $|X|\le5$ and $b^2/\cos^2\theta\le(5-X)(5+X)/800$.
If $X<5$, then $A,c>0$. The two determinant conditions for
positive definiteness in \eqref{eq:profile3-forms} are
$b^2<4Ac$ and $b^2<(24c/25)(7A/2+2c/5)$.
Both follow from
\[
 \begin{aligned}
 \frac{5+X}{800}&<\frac{11+X}{896}
       =\frac{4Ac}{(5-X)\cos^2\theta},\\
 \frac{5+X}{800}&<\frac{9X+195}{16000}
       =\frac{24c(7A/2+2c/5)}{25(5-X)\cos^2\theta}
 \end{aligned}
 \quad\text{for }-5\le X<5 .
\]
If $X=5$, then $\theta=0$, $c=b=0$, $A>0$ and $13|w|=5$.
The resulting profile is a positive multiple of $Q_{7/2}$.
Thus in either case the rotated profile solves the Signorini
problem. The uniqueness just proved identifies it with the
normalized solution. Undoing the rotation and the positive
rescaling proves the lemma.
\end{proof}

\subsection{The largest degree between three and four}

Consider a nonzero solution $q$ of \eqref{eq:signorini} in
$\R^3$ with thin plane $\{z=0\}$, even in $z$ and homogeneous
of degree $\lambda\in(3,4)$. Write $f_k$ for the Fourier
coefficients of $q|_C$.
By \cite[Theorem 1]{FScones} with $m=3$, a solution of degree
$\lambda_{\rm s}\in(3,4)$ exists with three congruent contact sectors
invariant as a set under rotation by $2\pi/3$. Averaging over the
three rotations gives an invariant solution. Indeed the three
summands have the same contact set and positive trace on its
complement, and each of their Laplacians is supported on that
set. We denote the equatorial trace of the average by $F$.

\begin{proposition}\label{prop:extremal}
The maximum of $\mathfrak L\cap(3,4)$ is
$\lambda_*=\lambda_{\rm s}$, and $\tfrac{3557}{1000}<\lambda_{\rm s}<\tfrac{357}{100}$. Up to rotation of the thin plane
and multiplication by a positive constant, there is exactly one
nonzero even homogeneous solution of \eqref{eq:signorini} in
$\R^3$ with $L=\{z=0\}$ and degree $\lambda_{\rm s}$.
For a nonzero even homogeneous solution $q$ of the same problem
with degree $\lambda\in(3,4)$, the equality
$\lambda=\lambda_{\rm s}$ holds if and only if the equatorial
trace of $q$ has $f_1=0$.
\end{proposition}
\begin{proof}
The invariant trace $F$ has $F_1=0$. For any nonzero solution
in the stated range, \eqref{eq:spherical-cancel} and
\eqref{eq:spherical-sign} imply that $f_1=0$ forces $f_3\ne0$,
since the trace is nonzero. Any two solutions with $f_1=0$ can
therefore be rotated
and scaled to have identical coefficients of orders one and three.
The uniqueness argument of Lemma~\ref{lem:disk} gives equality
of the solutions, including their degrees. Thus it suffices to
exclude solutions with $f_1\ne0$ and $\lambda\ge\lambda_{\rm s}$.

Here $g$ denotes a comparison trace. We use the following
consequence of complementarity. If $g\in H^{1/2}(C)$ is nonnegative and $g_1=f_1$, $g_3=f_3$, then
\begin{equation}\label{eq:extremal-competitor}
 B_\lambda(g,g)=B_\lambda(g-f,g-f)+2B_\lambda(f,g)\ge0 .
\end{equation}
Indeed the first term is nonnegative by \eqref{eq:spherical-sign}
and the second by Green's identity. Since $B_t$ decreases with $t$,
we seek such a $g$ with $B_{\lambda_{\rm s}}(g,g)<0$.

\paragraph{Bounds for the degree.}
We shall use the variational formula preceding \eqref{eq:sph-product}.
Write $y=t(t+1)$ and take $k^2>y$, $k>0$. Testing with $e^{-bu}$
and using $\tanh^2 u\le u^2$ gives
\begin{equation}\label{eq:extremal-test}
 c_k(t)\le \frac{b^2+k^2-y}{2b}+\frac{y}{4b^3}
 \quad\text{for }b>0.
\end{equation}
For $16<y<17$ set
\[
 P(y)=\frac{y(y-6)}{y-2},\qquad
 R(y)=\frac{y}{y-2}\frac{y-6}{y-12}\frac{20-y}{30-y}.
\]
By \eqref{eq:sph-product}, $-c_0(t)c_3(t)=P(y)$ and
$c_0(t)=R(y)c_6(t)$. Each factor of $R$ decreases in $y$.

Put $t_0=3557/1000$ and $y_0=t_0(t_0+1)=16209249/10^6$.
Using \eqref{eq:extremal-test} for $(k,b)=(9,8),(8,7)$ gives
\[
 c_9(t_0)\le U_9:=\frac{145-y_0}{16}+\frac{y_0}{2048},
 \qquad
 c_8(t_0)\le U_8:=\frac{113-y_0}{14}+\frac{y_0}{1372}.
\]
The product identity then gives
\[
 \frac{359}{80}
 <\frac{(42-y_0)(72-y_0)}{(56-y_0)U_9}
 \le c_6(t_0)
 \le\frac{42-y_0}{56-y_0} U_8<\frac{449}{100}.
\]
For clarity, substitution of $y_0$ and multiplication by the
positive denominators give
\[
 \frac{1521}{2000}<R(y_0)<\frac{761}{1000},\qquad
 P(y_0)<\frac{23293}{2000}
 <\left(\frac{1521}{2000}\frac{359}{80}\right)^2 .
\]
It follows that $c_0(t_0)^2>P(y_0)$, so $c_3(t_0)>-c_0(t_0)$.
Also $c_6(t_0)>c_0(t_0)$ and $c_{3j}(t_0)>6$ for $j\ge3$
by \eqref{eq:three-high}. Thus
$c_{3j}(t_0)>(-1)^jc_0(t_0)$ for all $j\ge1$.
Only modes in $3\mathbb Z$ occur in $F$ and $F_3\ne0$.
By \eqref{eq:interval-translation},
\[
 B_{t_0}(F,F)>\frac{c_0(t_0)}{2\pi}
        \int_0^{2\pi}F(\theta)F(\theta+\pi)\,d\theta\ge0.
\]
Since $B_{\lambda_{\rm s}}(F,F)=0$, strict decrease gives
$\lambda_{\rm s}>t_0$. The upper bound follows from
Lemma~\ref{lem:interval}.

\paragraph{Estimates for the Fourier modes.}
From now on put $y=\lambda_{\rm s}(\lambda_{\rm s}+1)$,
$c_j=c_j(\lambda_{\rm s})$, $d=-c_1$, $e=-c_3$ and $h=c_0$.
We have $81/5<y_0<y<49/3$. Monotonicity and the preceding estimates
give
\[
 h<c_0(t_0)<\frac{761}{1000}\frac{449}{100}<\frac{171}{50},
 \qquad d=\frac yh>\frac{473}{100},\qquad
 e=\frac{P(y)}h>\frac{17}{5},
\]
where $P(y)=y-4-8/(y-2)$ increases. Similarly, using
\eqref{eq:sph-product} at $t_0$,
\[
 \begin{aligned}
 c_2&<\frac{y_0-2}{y_0}\frac{171}{50}<3,\qquad
 c_4<\frac{20-y_0}{30-y_0}\frac{449}{100}<\frac54,\\
 3&<\frac{30-y}{449/100}< c_5
      <\frac{30-y_0}{359/80}<\frac{31}{10}.
 \end{aligned}
\]
In particular
\[
 \frac{21}{5}<3+\frac{20-y}{3}
    <c_5+\frac{20-y}{c_5}=c_4+c_5<\frac{87}{20},
\]
as $v+(20-y)/v$ increases for $v\ge3$.

We need two further inequalities,
\begin{equation}\label{eq:extremal-modes}
 \begin{aligned}
 c_j&\le \tfrac{171}{50}+\tfrac{29}{500}j^2 &&\text{for even }j,\\
 c_{m-i}+c_{m+i}&\le \tfrac{21}{10}\,c_m
    &&\text{for }m\in3\mathbb Z,\ m\ge6,\ i=1,2 .
 \end{aligned}
\end{equation}
For the first, the low modes through six were bounded above.
For $j\ge8$, use $b=\sqrt{j^2-y}$ in \eqref{eq:extremal-test}.
Completing the square gives
\[
 c_j\le b+\frac{y}{4b^3}
 \le \frac{29}{500}(j^2-y)+\frac{125}{29}
                          +\frac{17}{4\cdot47^{3/2}}
 <\frac{29}{500}j^2+\frac{171}{50}.
\]
For the second, if $m\ge9$, the same test and concavity of
$v\mapsto\sqrt{v^2-y}$ for $v\ge7$ give
\[
 c_{m-i}+c_{m+i}\le2\sqrt{m^2-y}
       +\frac{17}{2\cdot32^{3/2}}
 <\frac{21}{10}c_m .
\]
For $m=6$ the same test gives $c_7<6$ and $c_8<7$.
Thus both sums are less than $91/10<(21/10)\sqrt{19}$.

\paragraph{The case $|f_3|\le\tfrac32|f_1|$.}
Put $H(\theta)=2\operatorname{Re}(f_1 e^{{\rm i}\theta}
+f_3 e^{3{\rm i}\theta})$ and $g=H+|H|$. The function $|H|$ is
$\pi$-periodic, so $g$ has the desired odd coefficients.
The $L^2$ norms of $H$ and $|H|$ agree, as do the $L^2$ norms of
their weak derivatives. By \eqref{eq:extremal-modes} and Parseval's
identity,
\[
 \begin{aligned}
 \tfrac12 B_{\lambda_{\rm s}}(g,g)
 &\le (\tfrac{171}{50}+\tfrac{29}{500}-d)|f_1|^2
        +(\tfrac{171}{50}+9\cdot\tfrac{29}{500}-e)|f_3|^2\\
 &\le \left(-\tfrac{313}{250}
         +\tfrac{271}{500}\cdot\tfrac94\right)|f_1|^2<0 .
 \end{aligned}
\]
This contradicts \eqref{eq:extremal-competitor}.

\paragraph{A family of nonnegative traces with the same third coefficient.}
Rotate and scale $F$ so that $F_0=1$ and $s=F_3>0$.
Reflection preserves these two coefficients and the zero first
coefficient, so the uniqueness argument above gives
$F(-\theta)=F(\theta)$. Put $r_j=F_{3j}$ for integers $j$,
$x=s^2$ and $S=\sum_{j\ge2}c_{3j}r_j^2$. In particular
$r_{-j}=r_j\in\R$. By \eqref{eq:spherical-cancel},
\begin{equation}\label{eq:extremal-S}
 S=ex-h/2,\qquad
 \sum_{j\ge2}(j^2-1)c_{3j}r_j^2=h/2,\qquad
 S\le h/6<\tfrac{57}{100}.
\end{equation}
At angle $\pi$, \eqref{eq:interval-translation} gives
\[
 x\le\frac12+\sum_{j\ge2}r_j^2\le\frac12+\frac{S}{c_6}
 \le\frac12+\frac{R(y)}6<\frac{63}{100}.
\]
Indeed $c_{3j}>6>c_6$ for $j\ge3$, and $R(y)<R(y_0)<761/1000$.
In particular $s<39/49<4/5$.

Let $A=\tfrac{13}{20}$, $D=\tfrac{3}{20}$ and, for real $\alpha$, put
\[
 p_\alpha(\theta)=2A\cos(\theta+\alpha)+2D\cos(2\theta+2\alpha).
\]
Writing $u=\cos(\theta+\alpha)$, we have
$1+p_\alpha=(1+u)(\tfrac{7}{10}+\tfrac{3}{5}u)\ge0$. We show that
\begin{equation}\label{eq:extremal-negative}
 B_{\lambda_{\rm s}}(Fp_\alpha,Fp_\alpha)<0
 \quad\text{for every }\alpha\in\R .
\end{equation}
Let $M$ be the Hermitian matrix of $B_{\lambda_{\rm s}}$ on the ordered
pair $F e^{{\rm i}\theta},F e^{-2{\rm i}\theta}$. These two
functions have frequencies congruent to one modulo three. Their
complex conjugates have frequencies congruent to two. The two
subspaces are therefore orthogonal for $B_{\lambda_{\rm s}}$. Since
the $r_j$ are real, direct summation gives
\[
 \begin{aligned}
 M_{11}&=-d+(c_2+c_4)x+
       \sum_{j\ge2}(c_{3j-1}+c_{3j+1})r_j^2,\\
 M_{22}&=c_2+(c_5-d)x+
       \sum_{j\ge2}(c_{3j-2}+c_{3j+2})r_j^2,\\
 M_{12}&=s\big(-d+c_2+(c_4+c_5)r_2\big)
          +\sum_{j\ge2}(c_{3j+1}+c_{3j+2})r_j r_{j+1}.
 \end{aligned}
\]
The diagonal tails are at most $(21/10)S$ by
\eqref{eq:extremal-modes}.
To estimate the last sum in $M_{12}$, use
\[
 \frac{c_{m+1}+c_{m+2}}{\sqrt{c_m c_{m+3}}}
 \le\frac{2m+3}{\big((m^2-17)((m+3)^2-17)\big)^{1/4}}<\tfrac{13}{5}
 \quad\text{for }m\ge6 .
\]
Indeed the right hand quotient decreases with $m$ after dividing
its numerator and denominator by $\sqrt{m(m+3)}$. By
\eqref{eq:extremal-S},
$\sum_{j\ge3}c_{3j}r_j^2\le(h/2-3S)/5$. Cauchy--Schwarz therefore
bounds the absolute value of the last sum in $M_{12}$ by
$\tfrac{13}{5}\sqrt{S(h/2-3S)/5}\le\tfrac{13}{5}h/(4\sqrt{15})<\tfrac{29}{50}$.
Moreover $|r_2|\le\sqrt{S/c_6}\le\sqrt{R(y)/6}<\tfrac{9}{25}$, while $r_2\ge2x-1$
by the variance inequality for $\cos(3\theta)$ with respect
to $F\,d\theta/(2\pi)$. Since
\[
 (c_4+c_5)r_2<\frac{87}{20}\frac9{25}
      <\frac{173}{100}<d-c_2,
\]
the leading term in $M_{12}$ is negative. Hence
\[
 |M_{12}|\le s\big(d-c_2+(c_4+c_5)(1-2x)\big)+\frac{29}{50}.
\]
Put $k=D/A=3/13$. By orthogonality of the residue classes,
\[
 \frac{B_{\lambda_{\rm s}}(Fp_\alpha,Fp_\alpha)}{2A^2}
 \le M_{11}+2k|M_{12}|+k^2 M_{22}.
\]
After the preceding estimate for $|M_{12}|$ the coefficients of
$d$ and $c_2$ in this upper bound are $-(1-ks)^2$ and $(s-k)^2$,
respectively. We may therefore replace $d$ by $473/100$ and $c_2$
by $3$. Using
$(c_4+c_5)(1-2x)\le87/20-(42/5)x$ and $s<4/5$, we obtain
\[
 \begin{aligned}
 M_{11}+2k|M_{12}|+k^2 M_{22}
 &\le -\tfrac{473}{100}+\tfrac{17}4x
      +k^2(3-\tfrac{163}{100}x)
      +(1+k^2)\tfrac{21}{10}\tfrac{57}{100}\\
 &\quad+2k\left[\tfrac45
     \left(\tfrac{173}{100}+\tfrac{87}{20}-\tfrac{42}5 x\right)
       +\tfrac{29}{50}\right].
 \end{aligned}
\]
The expression in the inner parentheses is positive for
$0\le x\le16/25$. The affine upper bound increases on this interval
and equals $-954/8125$ at $x=16/25$.
This proves \eqref{eq:extremal-negative}.

\paragraph{The case $|f_3|>\tfrac32|f_1|$.}
Rotate and scale the proposed solution so that $f_3=s$. Since
$s<39/49$, we have $0<|f_1|<2s/3<A-sD$. For $0<\tau\le1$ let
$g=F(1+\tau p_\alpha)$. This function is nonnegative and
\[
 g_3=s,\qquad
 g_1=\tau\big(Ae^{{\rm i}\alpha}+sD e^{-2{\rm i}\alpha}\big).
\]
The expression in parentheses takes every argument and has
modulus at least $A-sD$. Indeed it is
$e^{{\rm i}\alpha}(A+sD e^{-3{\rm i}\alpha})$, and the second
factor lies in the right half-plane, with a continuous periodic
argument. Thus we can choose $\alpha$ and $\tau$ so that
$g_1=f_1$. By orthogonality of the residue classes and
\eqref{eq:extremal-negative},
\[
 B_{\lambda_{\rm s}}(g,g)=\tau^2 B_{\lambda_{\rm s}}(Fp_\alpha,Fp_\alpha)<0.
\]
This contradicts \eqref{eq:extremal-competitor}. We conclude
that every solution with $f_1\ne0$ has degree strictly below
$\lambda_{\rm s}$. The uniqueness proved at the start for
$f_1=0$ now gives $\lambda_{\rm s}=\lambda_*$ and completes
the proof.
\end{proof}

\subsection{Solutions invariant under a rotation through $2\pi/3$}
\label{sec:threefold}

Use the notation of Section~\ref{sec:spherical-form}. Let $q$
be a nonzero solution of \eqref{eq:signorini} in $\R^3$ with
thin plane $\{z=0\}$, even in $z$ and homogeneous of degree
$\lambda\in(3,4)$. Put $f=q|_C$. In Lemmas~\ref{lem:spherical-multiplicity}
and~\ref{lem:threebounds} we also assume $q\circ R_{2\pi/3}=q$.

\begin{lemma}\label{lem:spherical-multiplicity}
Suppose $q\circ R_{2\pi/3}=q$. The real vector space of even
$\lambda$-homogeneous solutions of \eqref{eq:mixed-weak} in
$\R^3$ with zero trace on $K(q)$ is
$\operatorname{span}\{q,\partial_\theta q\}$.
\end{lemma}
\begin{proof}
By the argument for \eqref{eq:spherical-cancel}, both functions
are mixed solutions of degree $\lambda$. If they were dependent,
$f'=\alpha f$ for some constant $\alpha$. This contradicts the
existence of an open zero arc and an open positivity arc.

The trace
\[
 g=e^{2{\rm i}\theta}(\lambda f+{\rm i}\partial_\theta f)
\]
belongs to $H^{1/2}(C)$ and vanishes on $C\cap K(q)$. By
\eqref{eq:spherical-recurrence},
\[
 B_\lambda(g,g)=\sum_k c_k |f_k|^2
 \left((k-\lambda)(k+2-\lambda)-2\lambda
       +\frac{2\lambda(2\lambda+1)}{k+1+\lambda}\right).
\]
All sums converge absolutely by the trace bound on $\partial_\theta f$.
Pairing the terms for $k$ and $-k$, and using
\eqref{eq:spherical-cancel}, we obtain
\[
 B_\lambda(g,g)=2\lambda(2\lambda+1)(\lambda+1)
 \sum_{k\in3\mathbb Z}\frac{c_k|f_k|^2}{(\lambda+1)^2-k^2}.
\]
Here threefold symmetry gives $f_k=0$ outside $3\mathbb Z$.
Subtracting $(\lambda+1)^{-2}\sum_k c_k|f_k|^2=0$ from the sum
on the right shows that it is strictly negative. Indeed the term
at zero cancels, the change of weight is positive at $|k|=3$
and negative for $|k|\ge6$, and the signs are given by
\eqref{eq:spherical-sign}.

The frequencies of $g$ and $\bar g$ lie in distinct residue classes
modulo three. They therefore span a two-dimensional complex subspace
on which $B_\lambda$ is negative definite. Its direct sum with the
kernel of the restricted form is nonpositive. By
\eqref{eq:spherical-sign}, projection onto the four coefficients of
indices $\pm1,\pm3$ is injective on every nonpositive subspace.
The complex kernel thus has dimension at most two. Since the
form on real traces is real, this kernel is the complexification
of the real kernel. The two independent real solutions above
therefore span the mixed eigenspace by injectivity of the trace.
\end{proof}

Let $t_\circ>0$ satisfy $t_\circ(t_\circ+1)=16$ and set
$v_\circ=(t_\circ-1)/3$, so that $v_\circ(v_\circ+1)=14/9$.
Let $\beta(\beta+1)$ be the first mixed eigenvalue for $K(q)$,
with $\beta>0$.

\begin{lemma}\label{lem:threebounds}
If $q\circ R_{2\pi/3}=q$, then
$\lambda>1771/500>t_\circ$ and $\beta<v_\circ<423/500$.
Under the same symmetry assumption on $q$, every nonzero even
homogeneous solution of \eqref{eq:mixed-weak} in $\R^3$ with zero
trace on $K(q)$ and degree $d\in(0,4]$ satisfies $d\le\lambda$.
\end{lemma}
\begin{proof}
Consider the form
$\int_{S_+}(|\nabla_{\mathbb S^2}U|^2-\lambda(\lambda+1)|U|^2)$
on the mixed form domain. The Dirichlet modes of degrees one, two and
three give $1+2+3=6$ negative directions. They are orthogonal for
this form to the extensions $U_g,U_{\bar g}$ used in
Lemma~\ref{lem:spherical-multiplicity}. The latter give two more
negative directions, and the kernel has dimension two by that lemma.
Thus at least ten mixed eigenvalues, counted with multiplicity, are
at most $\lambda(\lambda+1)$. The Neumann modes of degrees zero
through three have total multiplicity $1+2+3+4=10$.
If the eleventh mixed eigenvalue were at most $20$, the span
of the first eleven mixed eigenfunctions would contain a nonzero
function orthogonal to these ten Neumann modes. Its Rayleigh
quotient would equal $20$ by the Neumann expansion, so it would
itself be a Neumann spherical harmonic of degree four. Its trace
vanishes on a nonempty open contact arc. Even reflection across
the equator and uniqueness for the analytic Cauchy problem give
a contradiction. Thus the eleventh eigenvalue is greater than
$20$. This proves the assertion about mixed degrees.

Normalize $f_0=1$. Only indices in $3\mathbb Z$ occur in
$f$. Applying \eqref{eq:interval-translation} to $f$ at angle
$\pi$ gives
\begin{equation}\label{eq:symmetric-translation}
 1+2\sum_{j\ge1}(-1)^j|f_{3j}|^2\ge0 .
\end{equation}
By Proposition~\ref{prop:extremal}, $\lambda=\lambda_*>3557/1000$.
In particular, $\lambda>1771/500>t_\circ$.

Write $c_j=c_j(\lambda)$ and $y=\lambda(\lambda+1)$. All three
factors in the formula
\[
 r:=\frac{c_0}{c_6}=
 \frac{y}{y-2}\frac{y-6}{y-12}\frac{20-y}{30-y}
\]
are positive and decreasing for $16<y<20$, whence $r<40/49$.
Subtracting the first cancellation in \eqref{eq:spherical-cancel}
from one ninth of the second gives
\[
 2\sum_{j\ge2}(j^2-1)c_{3j}|f_{3j}|^2=c_0 .
\]
For $j\ge3$ we have $c_{3j}\ge\sqrt{81-y}>6>c_6$.
Consequently
\[
 2\sum_{j\ge2}(j^2-1)|f_{3j}|^2\le r,\qquad
 2|f_3|^2\le 1+2\sum_{j\ge2}|f_{3j}|^2\le 1+r/3 ,
\]
where the second estimate uses \eqref{eq:symmetric-translation}.

At $t=v_\circ$, \eqref{eq:sph-product} and \eqref{eq:three-high}
give $-c_0(v_\circ)=7c_2(v_\circ)/2\ge7\sqrt{22}/6$.
Since $c_{3j}(v_\circ)<3j$ for every $j\ge1$ and
$3j\le2(j^2-1)$ for $j\ge2$, we conclude that
\[
 B_{v_\circ}(f,f)
 <-\frac{7\sqrt{22}}6+3(1+r/3)+2r
 <-\frac{7\sqrt{22}}6+3+\frac{120}{49}<0 .
\]
The solution of $-\Delta_S U=v_\circ(v_\circ+1)U$ in $S_+$
with trace $f$ on $C$ vanishes on $C\cap K(q)$ in the trace sense.
Since $B_{v_\circ}(f,f)<0$, its Rayleigh quotient is less than
$v_\circ(v_\circ+1)$, proving $\beta<v_\circ$.
\end{proof}

Fix a piece of Corollary~\ref{cor:transfer} with $l=3$ and
$\dim \widehat T_p=4$. Let $\mathcal D_3$ consist of the pairs on this piece
for which some $q_0\in\mathcal C_p$, in coordinates
$(Y,Z)\in \widehat T_p\times\R^3$ with $z$ normal to $L_p$, is invariant
under $R_{2\pi/3}$ in $Z$. By the definition of $\widehat T_p$, $q_0$
is independent of $Y$.

\begin{proposition}\label{prop:threefold}
For every $p\in\mathcal D_3$ and every $q_0\in\mathcal C_p$
satisfying $q_0(Y,R_{2\pi/3}Z)=q_0(Y,Z)$ in the coordinates
above, there exist $a_*>0$ and $\alpha>0$ such that
\[
 \sup_{B_r}|w_p^{\rm ev}-a_*q_0|
       \le C_{2202}r^{\lambda_3(p)+\alpha}
 \quad\text{for all sufficiently small }r>0 .
\]
\end{proposition}
\begin{proof}
Write $\lambda=\lambda_3(p)$ and $F(Z)=w_p^{\rm ev}(0,Z)$.
For each sufficiently small $r$, let $W_r$ be the even solution
of \eqref{eq:signorini} in $B_{2r}^3$ with thin plane $\{z=0\}$
and boundary values $F_r$ on $\partial B_{2r}^3$, where
$F_r(Z)=\int_{B_r^4}\eta_r(Y)V_{p,4r}(Y,Z)\,dY$ as in the proof
of \eqref{eq:profile3-disk}.
The proof of \eqref{eq:profile3-disk} uses only $\omega>4$,
the derivative bound defining $\widehat T_p$ and \eqref{eq:mixed-replacement}.
It therefore gives $|W_r(Z)-w_p^{\rm ev}(Y,Z)|\le C_{2203}r^4$
for $|Y|\le r$ and $|Z|<2r$ also at $\lambda=\lambda_3(p)$. In $L^2(B_1^3)$, with norm $\|\cdot\|$, put
$q_*=q_0(0,\cdot)/\|q_0(0,\cdot)\|$ and consider
\[
 \mathcal M=\{a\,q_*\circ R_\vartheta:
                 (a-1)^2+\vartheta^2\le \epsilon_0^2\}
\]
for $\epsilon_0>0$ small. The map of the two parameters into
$L^2$ is continuously differentiable since the angular derivative
belongs to $L^2$. Its derivative is injective at $(1,0)$ by
Lemma~\ref{lem:spherical-multiplicity}. Projection onto its tangent
space there and the inverse function theorem give a Lipschitz
inverse on the image after decreasing $\epsilon_0$. At each
interior point the tangent space is exactly the mixed eigenspace
of degree $\lambda$ by the same lemma.

Every even homogeneous Signorini solution of degree $\lambda$
sufficiently close to $q_*$ in $L^2(B_1^3)$ belongs to the interior
of this parameter patch. Indeed, otherwise take a sequence tending
to $q_*$ outside the patch. Subtract a nearest element of the patch
and normalize the difference to have norm one. The nearest parameters
tend to $(1,0)$, so these differences are orthogonal to the tangent
spaces at the nearest elements. The original solutions and their
nearest elements converge locally uniformly to $q_*$ by homogeneity
and subharmonicity of the squares of their differences from $q_*$.
By \eqref{eq:mixed-cacc} and mixed compactness, a subsequence of
the normalized differences converges to a homogeneous mixed
solution for $K(q_*)$. Strong $L^2$ convergence on $B_{1/2}^3$
and homogeneity show that the limit has norm one on $B_1^3$. Weak $L^2$
convergence on $B_1^3$ and continuity of the tangent spaces give
orthogonality to the entire degree-$\lambda$ eigenspace. This contradiction proves the assertion.

For $r_i=2^{-i}$ write
\[
 f_i=r_i^{-\lambda}F(r_i\,\cdot),\quad a_i=\|f_i\|,\quad
 g_i=f_i/a_i,\quad d_i=\operatorname{dist}(g_i,\mathcal M),
 \qquad \gamma=(4-\lambda)/2 .
\]
By \eqref{eq:mixed-compact}, all normalized limits at $p$ are
independent of $Y$ and nonzero on restriction to the three active
variables. Hence $a_i$ is comparable to $r_i^{-\lambda}H_p(r_i)$
for large $i$. From \eqref{eq:odd-growth} and
\eqref{eq:odd-low-growth} it follows that
$c_1r_i^\gamma\le a_i\le C_{2204}$. Each subsequence of $g_i$
has a further subsequence converging locally uniformly to a
homogeneous Signorini solution of degree $\lambda$ and norm one.
By $f_{i+1}=2^\lambda f_i(\cdot/2)$, this gives
$a_{i+1}/a_i\to1$ and $\|g_{i+1}-g_i\|\to0$. Moreover $q_*$
is a subsequential limit. Indeed, enlarging the defining radii
for $q_0$ to adjacent dyadic radii preserves the normalized limit
by homogeneity, after passage to a subsequence on which the ratios
of radii converge.

Choose $\epsilon>0$ so small that in the $3\epsilon$-ball about
$q_*$ the preceding characterization of homogeneous solutions holds.
We may require all nearest parameters there to lie in the concentric
parameter ball of radius $\epsilon_0/2$, since every nearest element
is within $6\epsilon$ of $q_*$ and the inverse is Lipschitz.
Along the indices with $\|g_i-q_*\|\le 2\epsilon$, we have
$d_i\to0$. Indeed, every subsequence has a further subsequence
converging in $L^2(B_1^3)$ to a degree-$\lambda$ Signorini solution
within $2\epsilon$ of $q_*$, hence to an element of $\mathcal M$.
Let $Q_i$ be a nearest element of $\mathcal M$ on these indices.
On $S_+$ the embedding of the $H^1$ form domain with zero trace
on $C\cap K(q_*)$ into $L^2(S_+)$ is compact. Thus the positive
mixed degrees $b$ for $K(q_*)$, corresponding to eigenvalues
$b(b+1)$, form a discrete set as in the proof of
Lemma~\ref{lem:mixed-spectrum}.
Choose $\sigma>0$ so that every degree other than $\lambda$ differs
from $\lambda$ by at least $\sigma$, and fix
\[
 \left(\frac{2}{2^{2\sigma}+2^{-2\sigma}}\right)^{1/2}
     <\eta<1 .
\]
This gap holds at every member of the patch by rotation. We claim
that, for all large $i$ with $g_i,g_{i+1},g_{i+2}$ in the
$2\epsilon$-ball,
\begin{equation}\label{eq:spherical-decay}
 d_{i+1}\le \eta\max(d_i,d_{i+2})+C_{2205}r_i^\gamma .
\end{equation}
Otherwise choose violating triples with $d_{i+1}/r_i^\gamma\to\infty$.
Pass to a common limit $Q$ of the three normalized functions and
their nearest elements. By \eqref{eq:profile3-disk} the function
$r_i^{-\lambda} W_{r_i}(r_i\,\cdot)/a_i$ differs from $g_i$ by
$O(r_i^{4-\lambda}/a_i)=O(r_i^\gamma)$ on $B_1^3$.
Put $Z_i=(g_i-Q_i)/d_{i+1}$. By the preceding estimate,
\[
 \left\|Z_i-
 \frac{r_i^{-\lambda}W_{r_i}(r_i\,\cdot)/a_i-Q_i}{d_{i+1}}
 \right\|_{L^\infty(B_1^3)}\to0 .
\]
The quotient in this display is a scaled difference of two
Signorini solutions and is bounded in $L^2(B_1^3)$ by the
violating inequality. Hence \eqref{eq:mixed-cacc} and mixed
compactness give a subsequence of $Z_i$ converging weakly in
$L^2(B_1^3)$ and strongly in $L^2$ on smaller balls to an
even solution $Z$ of \eqref{eq:mixed-weak} in $B_1^3$ with zero
trace on $K(Q)$.
The limit $Z$ belongs locally to $H^1$, including at zero.
Since $Q_i$ minimizes the distance to $g_i$ at an interior
parameter, $Z_i$ is orthogonal to the tangent space at $Q_i$.
Passing to the weak limit and using continuity of the tangent
spaces gives orthogonality of $Z$ to the degree-$\lambda$
eigenspace for $K(Q)$.

Set $\mathcal R v=2^\lambda v(\cdot/2)$. We have
\[
 \|Z\|\le\eta^{-1},\qquad \|\mathcal R Z\|\ge1,\qquad
 \|\mathcal R^2 Z\|\le\eta^{-1}.
\]
The first bound follows by weak lower semicontinuity and the second
by testing the distance at $i+1$ with $(a_i/a_{i+1})Q_i$.
This element belongs to the patch for large $i$, since the nearest
parameters stay in the smaller ball and $a_i/a_{i+1}\to1$.
Indeed $\|\mathcal R Z_i\|\ge a_{i+1}/a_i$, and
$\mathcal R Z_i\to\mathcal R Z$ strongly in $L^2(B_1^3)$.
For the third use
\[
 \mathcal R^2Z_i=\frac{a_{i+2}}{a_i}
       \frac{g_{i+2}-Q_{i+2}}{d_{i+1}}
       +\frac{(a_{i+2}/a_i)Q_{i+2}-Q_i}{d_{i+1}} .
\]
Since $\mathcal R^2 Z_i$ is bounded, $a_{i+2}/a_i\to1$ and
$d_{i+2}/d_{i+1}\le\eta^{-1}$, the second term is bounded.
The Lipschitz inverse places the parameters of
$(a_{i+2}/a_i)Q_{i+2}$ and $Q_i$ within $O(d_{i+1})$ of one another. Since both tend to the parameters of $Q$, continuous
differentiability makes the component normal to the tangent
space at $Q$ tend to zero after division by $d_{i+1}$.
Projecting onto that normal space gives the third bound, since
dilation preserves the absence of a degree-$\lambda$ component
in $Z$. In fact the spherical
expansion of $Z$ contains only its positive degrees, as local
$H^1$ at zero excludes every radial power $r^{-1-b}$ with
$b>0$. By the choice of $\sigma$,
summing over those degrees gives
\[
 \|Z\|^2+\|\mathcal R^2Z\|^2
 \ge (2^{2\sigma}+2^{-2\sigma})\|\mathcal R Z\|^2 .
\]
This contradicts the choice of $\eta$ and proves
\eqref{eq:spherical-decay}.

For $\max(\eta,2^{-\gamma})<\tau<1$, the comparison on a finite
interval $m\le i\le N$ in the $2\epsilon$-ball yields
\[
 d_i\le(d_m+C_{2206}r_m^\gamma)\tau^{i-m}+d_N\tau^{N-i}
 \quad\text{for }m\le i\le N .
\]
Indeed the two neighbours of this upper bound are at most
$\tau^{-1}$ times its value, so a sufficiently large $C_{2206}$
absorbs the forcing in \eqref{eq:spherical-decay}. A positive
maximum of $d_i$ minus the proposed bound would occur at an
interior index and would be at most $\eta$ times itself.
As $\mathcal R Q_i=Q_i$ and $\mathcal R f_i=f_{i+1}$, we also have
$|a_{i+1}/a_i-1|+\|g_{i+1}-g_i\|\le C_{2207}d_i$.
Take $m\to\infty$ along a subsequence with $g_m\to q_*$.
If $N>m$ is the first exit from the $\epsilon$-ball, the whole
interval stays in the $2\epsilon$-ball for large $m$ by convergence
of the consecutive differences to zero. Summation then gives
$\|g_N-g_m\|\le C_{2208}(d_m+d_N+r_m^\gamma)\to0$, contradicting
the exit. Thus for some fixed $m$ we may let $N\to\infty$, obtaining
$d_i=O(\tau^i)$. Summing the consecutive differences gives
convergence of $g_i$ in $L^2$ with error $O(\tau^i)$, and the
subsequence converging to $q_*$ identifies the limit. Likewise
$|\log a_{i+1}-\log a_i|=O(\tau^i)$, so $\log a_i$ converges
to a finite limit and $a_i=a_\infty+O(\tau^i)$ with $a_\infty>0$.

Finally the same $L^2$ estimate holds for the difference between
$r_i^{-\lambda}W_{r_i}(r_i\,\cdot)$ and $a_\infty q_*$. Its
square is subharmonic, giving a uniform bound $C_{2209}\tau^i$
on $B_{1/2}^3$. By \eqref{eq:profile3-disk} this proves the
assertion with $a_*=a_\infty/\|q_0(0,\cdot)\|$ and
$\alpha=-\log_2\tau$, using adjacent dyadic radii.
\end{proof}

\begin{lemma}\label{lem:threepow}
For $p\in\mathcal D_3$ and $a_*,q_0$ as in
Proposition~\ref{prop:threefold}, we have
\[
 \sup_{B_r}|w_p^{\rm ev}-a_*q_0|\le C_{2210}r^4
 \quad\text{for all sufficiently small }r>0 .
\]
\end{lemma}
\begin{proof}
Put $\lambda=\lambda_3(p)$, $F(Z)=w_p^{\rm ev}(0,Z)$ and
$Q(Z)=a_*q_0(0,Z)$. Let $W_r$ be the even solution of
\eqref{eq:signorini} in $B_{2r}^3$ with thin plane $\{z=0\}$
and spherical data $F_r$ from the proof of
Proposition~\ref{prop:threefold}. Set $G=F-Q$ and
$E(t)=\|G(t\,\cdot)\|_{L^2(B_1^3)}$. Choose
$\lambda<b<\min\{4,\lambda+\alpha\}$, where $\alpha$ is given
by that proposition. Thus $t^{-b}E(t)\to0$ as $t\downarrow0$.

Suppose $t^{-4}E(t)$ is unbounded near zero. Fix a small $t_*>0$.
Maximizing on compact intervals $[\epsilon_i,t_*]$ with
$\epsilon_i\downarrow0$ gives $t_i\to0$ such that
$E(t_i)/t_i^4\to\infty$ and
$E(t)/t^4\le E(t_i)/t_i^4$ for $t_i\le t\le t_*$.
Take $s_i$ maximizing $E(s)/s^b$ on $(0,t_i]$. We have
$E(s_i)/s_i^4\ge E(t_i)/t_i^4$ and
\[
 E(Rs_i)\le E(s_i)\max\{R^b,R^4\}
 \quad\text{for }0<R\le t_*/s_i .
\]
For $Rs_i\le t_i$, maximality of $E(s_i)/s_i^b$ gives
$E(Rs_i)\le R^b E(s_i)$. For $Rs_i>t_i$, use
$E(Rs_i)/(Rs_i)^4\le E(t_i)/t_i^4\le E(s_i)/s_i^4$.

For each fixed integer $j\ge1$, the functions
\[
 \frac{W_{js_i}(s_i\,\cdot)-Q(s_i\,\cdot)}{E(s_i)}
 \quad\text{in }B_{2j}^3
\]
differ from $G(s_i\,\cdot)/E(s_i)$ by $O_j(s_i^4/E(s_i))=o(1)$
by \eqref{eq:profile3-disk}. The two terms in the numerator,
divided by $s_i^\lambda$, converge locally uniformly to $Q$ by
Proposition~\ref{prop:threefold}. Thus the mixed compactness
argument preceding Lemma~\ref{lem:mixed-spectrum} applies on each
ball. A diagonal subsequence gives an even solution $Z$ of
\eqref{eq:mixed-weak} in $\R^3$ with zero trace on
$K(Q)=\{(x,0):x\in\R^2,\ q_0(0,(x,0))=0\}$ such that $G(s_i\,\cdot)/E(s_i)\to Z$
strongly in $L^2_{\rm loc}(\R^3)$ along that subsequence. In particular
\[
 \|Z\|_{L^2(B_1^3)}=1,\qquad
 \|Z(R\,\cdot)\|_{L^2(B_1^3)}\le\max\{R^b,R^4\}
 \quad\text{for }R>0 .
\]
By the orthogonal expansion, local $H^1$ excludes negative
radial powers and the two growth estimates confine every degree to
$[b,4]$. Lemma~\ref{lem:threebounds} excludes this interval, a
contradiction. Hence $E(t)\le C_{2211}t^4$. The square of
$W_r-Q$ is subharmonic. Applying the submean inequality in
$B_{2r}^3$ and \eqref{eq:profile3-disk} gives a uniform bound
$C_{2212}r^4$ in $B_r^3$ for $|W_r-Q|$. Another application of
\eqref{eq:profile3-disk} proves the assertion.
\end{proof}

\subsection{The first Fourier coefficient and the contact set}
\label{sec:regular3}

Let $q$ be any nonzero solution of \eqref{eq:signorini} in
$\R^3$ with thin plane $\{z=0\}$, even in $z$ and homogeneous
of degree $\lambda\in(3,4)$. Let $f=q|_C$ and identify $K(q)$
with its projection onto the thin plane.

\begin{lemma}\label{lem:regular3}
The condition $f_1=0$ is equivalent to $q\circ R_{2\pi/3}=q$.
Under this condition, after a rotation in the thin plane,
$q$ is even in $\theta$ and $\partial_\theta q>0$ for
$0<\theta<\pi/3$, $\rho>0$, $z>0$. For some $0<\sigma<1$,
\[
 K(q)=\{0\}\cup\big\{\rho(\cos\theta,\sin\theta):
       \rho>0,\ \operatorname{dist}(3\theta,2\pi\mathbb Z)
                               \le \sigma\pi\big\}.
\]
Moreover, $q$ satisfies \eqref{eq:regular-sector}.
\end{lemma}

\begin{proof}
Set $f^\sharp(\theta)=f(\theta+2\pi/3)$ and $h=f^\sharp-f$.
By Green's identity $B_\lambda(f,f^\sharp)\ge0$, since the outward
normal derivative of $q|_{S_+}$ on $C$ and the trace $f^\sharp$
are nonnegative. Both diagonal terms vanish by complementarity.
Hence $B_\lambda(h,h)\le0$. If $f_1=0$, then $h_{\pm1}=h_{\pm3}=0$,
so \eqref{eq:spherical-sign} gives $h=0$. Uniqueness of the
spherical Dirichlet problem gives the rotational symmetry. The
converse follows by taking the first Fourier coefficient.

Assume henceforth that $q\circ R_{2\pi/3}=q$.
Fix a latitude in the open upper hemisphere distinct from the pole.
Rotate so that on this latitude $q$ has a minimum at $\theta=0$.
Write $\Omega=S_+\cap\{0<\theta<\pi/3\}$ and let $w$ denote
$q$ minus its reflection in $\theta=0$. By threefold symmetry
$w$ has zero trace on both meridians bounding $\Omega$.
In $\Omega$ the difference satisfies $-\Delta_S w=\lambda(\lambda+1)w$
by reflection invariance. On the equator $w\partial_\nu w\le0$
by complementarity, where $\nu$ is the outward unit normal to
the hemisphere. Testing this equation with the positive and
negative parts of $w$ shows
that each nonzero part has Rayleigh quotient at most
$\lambda(\lambda+1)$. With Neumann condition on the whole
equatorial arc and Dirichlet conditions on the meridians, the
first two degrees are $3$ and $5$. Indeed odd reflections at the
meridians give the sine modes $\sin(3j\theta)$ for integers $j\ge1$,
and even reflection at the equator gives degrees $3j+2l$ for
integers $l\ge0$. Thus the variational principle excludes two
nonzero parts, since they have disjoint supports. If $w$ has a
strict sign inside the wedge, Hopf's lemma at the chosen minimum
on its side contradicts $\partial_\theta w=0$ there. It follows
that $q$ is even in $\theta$.

By the proof of \eqref{eq:spherical-cancel}, $v=\partial_\theta q$
satisfies $-\Delta_S v=\lambda(\lambda+1)v$ in $\Omega$.
It vanishes on both meridians and on $C\cap K(q)$ in the wedge,
and has zero conormal derivative on the remaining equatorial arcs.
The function $v$ is nonzero,
since the thin trace has both an open zero set and an open positive
set. Imposing the additional Dirichlet condition on the contact
set cannot lower the second degree, so it is at least five.
Since $\lambda<4$, $v$ is a first eigenfunction and has a strict
sign in $\Omega$. A negative sign would make $q$ decrease from
its minimum on the chosen latitude, so $v>0$. Monotonicity
on the equatorial arc now gives the stated description of $K(q)$ with
$0<\sigma<1$ since both phases have nonempty interior.
In the construction of Franceschini and Savin
\cite[\S 2.2]{FScones} with $m=3$, the angular derivative is
chosen as a positive first eigenfunction on the corresponding
slit wedge. On the opening $v$ is strictly
positive inside the wedge by even reflection. In the interior of
the contact arc $\partial_z v>0$ by Hopf's lemma.

Hence the outward derivative of $q$ decreases strictly towards
the endpoint of the contact arc. In particular this derivative
remains positive at the midpoint of the arc.

Write $\theta_0=\sigma\pi/3$ and use the stereographic coordinate
$\zeta$ from the proof of \eqref{eq:projection-angular}, centred at
the endpoint $\theta_0$, with positive real direction pointing into
the opening. Under $\zeta=\xi^2$, the pullback of $v$ extends evenly
across the real axis and oddly across the imaginary axis. As in
that proof the extension is smooth near zero and solves the equation
with coefficient $16\lambda(\lambda+1)|\xi|^2/(1+|\xi|^4)^2$ in
place of the corresponding coefficient for $\beta$. It is positive
for $\operatorname{Re} \xi>0$ near zero. The boundary point lemma
therefore gives a strictly positive derivative in the positive
real direction at zero. Returning to $\zeta$ yields, for small $t>0$,
\[
 v(\theta_0+t,0)\ge c_1 t^{1/2},\qquad
 -\partial_\nu v(\theta_0-t,0)\ge c_1 t^{-1/2},
\]
where the arguments indicate angle and height on the sphere.
Since rotation commutes with the equatorial normal derivative,
integration in $\theta$ from the endpoint, where $q=\partial_\nu
q=0$, gives the first two estimates of \eqref{eq:regular-sector}
on the unit circle by symmetry and compactness. Homogeneity gives
both estimates at every radius.

Finally take $x\in\operatorname{int}K(q)$ with $|x|=1$, and put
$D(x)=\operatorname{dist}(x,\partial_{\R^2}K(q))$. By odd
reflection across the contact plane in $B^3_{D(x)/2}((x,0))$
we obtain a harmonic function. Its gradient has a uniformly
bounded $1/2$-H\"older seminorm by the one-sided estimate
\cite{AC06}, since the tangential derivatives vanish on that
portion of the plane. The interior gradient estimate applied to
each first derivative after subtraction of its value at the centre
gives the bound $C_{2214}D(x)^{-1/2}$ for the Hessian on
$B^3_{D(x)/4}((x,0))$. Scaling gives the final estimate in
\eqref{eq:regular-sector}.
\end{proof}

\begin{lemma}\label{lem:separated}
Let $q$ solve \eqref{eq:signorini} in $\R^3$ with thin plane
$\{z=0\}$. Suppose that $q$ is even in $z$, homogeneous of degree
in $(3,4)$ and normalized by $\int_{\mathbb S^2}q^2=1$.
There is a constant $c_*>0$, independent of $q$, such that the
first Fourier coefficient $f_1$ of the trace $f=q|_C$ satisfies
either $f_1=0$ or $|f_1|\ge c_*$.
\end{lemma}
\begin{proof}
Suppose there are such solutions $q_i$ with degrees $\lambda_i$
and first coefficients tending to zero through nonzero values.
By Proposition~\ref{prop:degrees} we may assume that the degrees
all equal the same $\lambda\in(3,4)$.
Homogeneity bounds the local $L^2$ norms, so subharmonicity of
$q_i^2$ bounds the local uniform norms. By the one-sided estimates
of \cite{AC06}, a further subsequence converges in $C^1$ on compact
subsets of the closed upper half-space away from zero. The
Signorini conditions pass to the limit in this topology, so
the even extension $q$ of the limit is a homogeneous Signorini
solution of degree $\lambda$ with unit spherical norm.

Write $u=q|_{S_+}$, $f=u|_C$ and $g=\partial_\nu u$. By
Lemma~\ref{lem:regular3}, $q$ is invariant under $R_{2\pi/3}$
since $f_1=0$. As $f_3\ne0$, rotations tending to the identity
and positive rescalings tending to one give profiles with
hemispherical restrictions $u_i$ and traces $f_i$ satisfying
$(f_i)_3=f_3$. In fact if the original third coefficient is $z_i$,
choose the complex factor $f_3/z_i$ by taking the scale equal
to its modulus and the angle equal to one third of its argument
near zero. The coefficients $(f_i)_1$ remain nonzero.

Put $g_i=\partial_\nu u_i$ and $v_i=(u_i-u)/\|u_i-u\|_{L^2(S_+)}$.
By \eqref{eq:count-stationary} and complementarity,
\[
 \int_{S_+}|\nabla_S v_i|^2-\Lambda
 =-\frac{\int_C(f_i g+f g_i)}{\|u_i-u\|_{L^2(S_+)}^2}\le0 ,
 \qquad \Lambda=\lambda(\lambda+1).
\]
Thus a subsequence converges weakly in $H^1(S_+)$ and strongly
in $L^2(S_+)$ to a function $v$ of norm one. By the strict
signs in \eqref{eq:regular-sector}, $g_i>0$ on every compact
subarc of the interior of the contact set for all large $i$.
Consequently $v$ has zero trace there. Likewise $f_i>0$ on
compact subarcs of the opening for all large $i$. It follows
from \eqref{eq:count-stationary} that $v$ solves the mixed
equation with eigenvalue $\Lambda$ against tests whose trace
vanishes on the contact arcs and whose support avoids their
endpoints. Truncating the tests and using logarithmic cutoffs
of vanishing Dirichlet integral at the finitely many endpoints
gives the full mixed equation.

The even extension of $r^\lambda v(\omega)$ from $r>0$,
$\omega\in S_+$ satisfies \eqref{eq:mixed-weak} in $\R^3$ with
zero trace on $K(q)$ by separation of variables. At the origin
the weak equation follows by cutoff since $\lambda>3$.
Lemma~\ref{lem:spherical-multiplicity} therefore gives
$v=A u+B\partial_\theta u$ for some real $A,B$. Since $(f_i)_3=f_3$, the third Fourier
coefficient of the trace of each $v_i$ vanishes. This coefficient
is a continuous linear functional on $H^1(S_+)$, so it also
vanishes for the weak limit $v$. Thus $(A+3{\rm i}B)f_3=0$, whence $A=B=0$.
This contradicts the unit norm of $v$.
\end{proof}
\begin{proposition}\label{prop:three-null}
On each piece defining $\mathcal D_3$, the set $\pi_t\mathcal D_3$
has Lebesgue outer measure zero.
\end{proposition}
\begin{proof}
Fix $p\in\mathcal D_3$, put $\lambda=\lambda_3(p)$ and take
$a=4-\lambda$. Lemmas~\ref{lem:threepow} and \ref{lem:regular3}
give \eqref{eq:sector-rate} and \eqref{eq:regular-sector}
for $q=a_*q_0$. By Lemma~\ref{lem:threebounds},
$\lambda>t_\circ>7/2$ and $\beta<v_\circ<1$. Thus
$2\lambda-2>4+\beta$. Moreover,
\[
 \lambda+1+\tfrac23(4-\lambda)-(4+\beta)
   =(\lambda-1)/3-\beta>0 .
\]
For the other term of the minimum in \eqref{eq:sector-powers},
write
\[
 \lambda+1+(4-\lambda)(1+2\beta)/\lambda-(4+\beta)
   =\lambda-4+4/\lambda+\beta(8/\lambda-3).
\]
This expression increases in $\lambda$ and decreases in $\beta$
on $7/2<\lambda<4$, $0<\beta<1$, since
$\lambda^2>4(1+2\beta)$. Its value at $(t_\circ,v_\circ)$
is $(4-t_\circ)/(3t_\circ)>0$. Thus \eqref{eq:sector-powers}
holds, and Proposition~\ref{prop:sector-null} gives the result.
\end{proof}

\subsection{The smallest degree between three and four}

We minimize the angular energy under a sign condition on the trace.
Write $\lambda_{\rm min}=\min\mathfrak L_{3,4}$, which exists by
Proposition~\ref{prop:degrees} and the example $Q_{7/2}$.
For a real function $h$ on the equator $C$ put
$\|h\|_2^2=(2\pi)^{-1}\int_C h^2$. Let
\[
 \mathcal A=\{h\in H^{1/2}(C;\R):h\ge0\ \text{a.e.},\
                                           \|h\|_2=1\},\qquad
 m(t)=\inf_{h\in\mathcal A}B_t(h,h)
 \quad\text{for }\tfrac{436}{125}\le t\le 7/2 .
\]

\begin{lemma}\label{lem:minimum-sign}
The infimum defining $m(t)$ is attained. The function $m$ is
continuous and strictly decreasing, and
\[
 m(\tfrac{436}{125})>0,\qquad m(7/2)<0 .
\]
\end{lemma}
\begin{proof}
By \eqref{eq:three-high} and continuity of the finitely many
multipliers of low order, there are constants $c_1,C_1>0$ with
\[
 B_t(h,h)\ge c_1\|h\|_{H^{1/2}(C)}^2-C_1\|h\|_2^2
 \quad\text{for }h\in H^{1/2}(C;\R),\quad \tfrac{436}{125}\le t\le7/2 .
\]
A minimizing sequence therefore has a weakly convergent
subsequence in $H^{1/2}(C)$, with strong convergence in $L^2(C)$.
The limit belongs to $\mathcal A$. The finitely many negative
terms in the Fourier representation converge, and Fatou's lemma
applies to the positive terms. This gives attainment.

For $s,t\in[\tfrac{436}{125},7/2]$ we have
\[
 |m(s)-m(t)|\le\sup_{k\in\mathbb Z}|c_k(s)-c_k(t)|.
\]
By \eqref{eq:three-high} the terms with $|k|\ge5$ are bounded
by $20/|k|$. Continuity of each coefficient thus gives continuity
of $m$. If $s<t$, evaluating $B_t$ at a minimizer for $m(s)$
gives $m(t)<m(s)$ by strict decrease of the multipliers. The
comparison with \eqref{eq:interval-translation} in the proof
of Lemma~\ref{lem:interval} gives $m(\tfrac{436}{125})>0$.

For the opposite sign, take $a=5/4$, $b=2$, $c=1$ in the
harmonic expression \eqref{eq:profile3}. Let $f$ be its equatorial
trace and $g$ its outward conormal derivative on $S_+$. At the
point $(s,\xi,0)\in C$ with $s>0$, the first form in
\eqref{eq:profile3-forms} gives
\[
 f(s,\xi,0)=s^{3/2}\big((\xi+s)^2+s^2/20\big),\qquad
 g(s,\xi,0)=0 .
\]
At the reflected point $(-s,\xi,0)$ we have
\[
 f(-s,\xi,0)=0,\qquad
 g(-s,\xi,0)=s^{1/2}
 \left(\frac{163}{40}s^2-5s\xi+\frac32\xi^2\right).
\]
In particular $f\ge0$ and $fg=0$. By uniqueness of the spherical
Dirichlet problem at $7/2$, Green's formula gives $B_{7/2}(f,f)=0$.
At $\xi=5s/3$ the expression in parentheses equals
$-11s^2/120$. Choose $h\in C^\infty(C)$, nonnegative and nonzero,
supported on an open arc where $g<0$. It follows that
\[
 B_{7/2}(f,h)=\frac1{2\pi}\int_C gh<0 .
\]
Thus $B_{7/2}(f+\epsilon h,f+\epsilon h)<0$ for all sufficiently
small $\epsilon>0$. Dividing $f+\epsilon h$ by its norm gives a
member of $\mathcal A$ and proves the assertion.
\end{proof}

\begin{proposition}\label{prop:minimal}
The degree $\lambda_{\rm min}$ is the unique zero of $m$. In
particular,
\[
 \mathbox{\tfrac{436}{125}<\lambda_{\rm min}<7/2.}
\]
A function $f\in\mathcal A$ attains $m(\lambda_{\rm min})$
if and only if $f=q|_C$ for a $\lambda_{\rm min}$-homogeneous
solution $q$ of \eqref{eq:signorini} in $\R^3$ with thin plane
$\{z=0\}$, even in $z$.
\end{proposition}
\begin{proof}
Let $t$ be the zero given by Lemma~\ref{lem:minimum-sign} and
let $f\in\mathcal A$ be a minimizer. For each nonnegative real
$h\in H^{1/2}(C)$ and $\epsilon>0$, normalizing $f+\epsilon h$
by $\|f+\epsilon h\|_2$ gives an element of
$\mathcal A$. Hence $B_t(f+\epsilon h,f+\epsilon h)\ge0$
by homogeneity. Since $B_t(f,f)=m(t)=0$, the right derivative
at $\epsilon=0$ is nonnegative. Thus
\begin{equation}\label{eq:min-trace}
 B_t(f,h)\ge0,\qquad B_t(f,f)=0 .
\end{equation}
Let $u\in H^1(S_+)$ solve
$-\Delta_{\mathbb S^2}u=t(t+1)u$ in $S_+$ with trace $f$ on $C$. Define $q(r\omega)=r^t u(\omega)$ for $r>0$ and
$\omega\in S_+$, and extend evenly across the thin plane.
By homogeneity and $u\in H^1(S_+)$ we have
$q\in H^1_{\rm loc}(\R^3)$, with nonnegative thin trace.

We verify the variational inequality in the upper half-space
$\R^3_+=\{z>0\}$. For any real $\zeta\in H^1(\R^3_+)$ with
compact support in the closed half-space, write $\zeta_r$ for
$\zeta(r\,\cdot)$ on $S_+$. Integration in polar coordinates
and the weak angular equation give
\begin{equation}\label{eq:min-polar}
 \begin{aligned}
 \int_{\R^3_+}\nabla q\cdot\nabla\zeta
 &=\int_0^\infty r^t\int_{S_+}
     \big(\nabla_S u\cdot\nabla_S\zeta_r-t(t+1)u\zeta_r\big)\,dr\\
 &=2\pi\int_0^\infty r^t B_t(f,\zeta_r|_C)\,dr .
 \end{aligned}
\end{equation}
For smooth tests the first identity follows by integrating
$t r^{t+1}\partial_r\zeta_r$ by parts. For tests supported in
$\overline B_R^3$, the integral
$\int_0^R r^t\|\zeta_r\|_{H^1(S_+)}\,dr$ is bounded by
$C_2(R,t)\|\zeta\|_{H^1(\R^3_+)}$ by Cauchy--Schwarz, since
$t>1/2$. Approximation gives the identity for general tests.
In the second identity one can replace $\zeta_r$ by the angular
extension of its trace since their difference has zero trace.

If $q+\zeta$ has nonnegative thin trace, then
$r^t f+\zeta_r|_C\ge0$ for almost every $r>0$. The trace
identity used here follows by approximation on closed half-annuli
and Fubini's theorem. By \eqref{eq:min-trace},
$B_t(f,\zeta_r|_C)=B_t(f,r^t f+\zeta_r|_C)\ge0$ for almost
every $r>0$. Hence the last integral in \eqref{eq:min-polar}
is nonnegative.
Consequently $q$ minimizes the Dirichlet integral locally under
the thin obstacle constraint. By one-sided regularity \cite{AC06}
it has a continuous representative. Even reflection and the
variational inequality give $\Delta q\le0$ in distributions.
Testing with both signs away from the contact set gives harmonicity
there. Thus $t$ belongs to $\mathfrak L_{3,4}$.

Conversely, any nonzero even homogeneous Signorini solution in
$\R^3$ of degree $\lambda\in\mathfrak L_{3,4}$ has nonzero
equatorial trace, since odd reflection in the zero-trace case
would force $\lambda$ to be integral. Upon normalization the first
identity in \eqref{eq:interval-two} shows that $m(\lambda)\le0$
whenever $\lambda\le7/2$, since $\lambda>\tfrac{436}{125}$ by
Lemma~\ref{lem:interval}. By Lemma~\ref{lem:minimum-sign} we have
$\lambda\ge t$, with the stated characterization at equality.
\end{proof}

For a nonzero even homogeneous Signorini solution $q$ in $\R^3$
of degree in $(3,4)$ put $D_0=K(q)\cap C$ and
\[
 \mathcal V_{D_0}=\{v\in H^1(S_+;\R): v|_{D_0}=0
                                \text{ in the trace sense}\}.
\]
By the mixed eigenvalues for $D_0$ we mean those of the spherical
Dirichlet integral with form domain $\mathcal V_{D_0}$ and the
$L^2(S_+)$ inner product. By Lemma~\ref{lem:finite-arcs}, $D_0$
consists of finitely many closed arcs and isolated points. Removing
the isolated points leaves the almost everywhere trace condition
unchanged.

\begin{corollary}\label{cor:minimal-spectrum}
If $q$ has degree $\lambda_{\rm min}$, then
\[
 B_{\lambda_{\rm min}}(h,h)\ge0
 \quad\text{for }h\in H^{1/2}(C;\R),\quad h|_{D_0}=0 .
\]
Exactly six mixed eigenvalues for $D_0$, counted with multiplicity,
are strictly below $\lambda_{\rm min}(\lambda_{\rm min}+1)$.
The eigenvalue $\lambda_{\rm min}(\lambda_{\rm min}+1)$ has
multiplicity between two and four.
\end{corollary}
\begin{proof}
Take the normalized trace $f$ of $q$. If $h$ is smooth and
compactly supported in $C\setminus D_0$, then $f+\epsilon h\ge0$
for both signs of sufficiently small $\epsilon$. By
Proposition~\ref{prop:minimal} its energy is nonnegative, with
equality at $\epsilon=0$. The coefficient of $\epsilon^2$ must
therefore be nonnegative. For general $h$ lift the trace to
$\mathcal V_{D_0}$, truncate the lift to bounded functions, and cut
off at the finitely many endpoints and isolated zeros with
logarithmic cutoffs. More precisely, in a local coordinate of
radius $r$ about each such point use zero for $r\le\epsilon^2$,
one for $r\ge\epsilon$ and $\log(r/\epsilon^2)/\log(1/\epsilon)$
in between. The Dirichlet integrals of these cutoffs tend to
zero, so the products converge in $H^1$ for each bounded lift.
Away from these points use zero-trace approximation on the
Dirichlet arcs and smooth approximation up to the complementary
arcs. The approximations converge in $H^1(S_+)$, so their traces
converge to $h$ in $H^{1/2}(C)$. This proves the first assertion.

With $\Lambda=\lambda_{\rm min}(\lambda_{\rm min}+1)$ the
quadratic form $\int_{S_+}(|\nabla_S v|^2-\Lambda v^2)$ splits
orthogonally into its restriction to $H^1_0(S_+)$ and the
form $2\pi B_{\lambda_{\rm min}}$ on the allowed traces.
The second form is nonnegative, and the first has exactly
$1+2+3=6$ negative eigenvalues by odd reflection. By the
argument for \eqref{eq:spherical-cancel}, $q$ and $\partial_\theta q$
on the hemisphere are mixed eigenfunctions. Dependence of their
traces would give $f'=\alpha f$ for some real constant $\alpha$.
By \eqref{eq:count-stationary} and the reflection argument
following it, $f$ vanishes on an open arc. The differential
equation would therefore force $f\equiv0$.
Finally, projection onto the coefficients of indices $\pm1,\pm3$
is injective on the real kernel of the restricted trace form by
\eqref{eq:spherical-sign}, so the multiplicity is at most four.
\end{proof}

\paragraph{Reflection symmetry.}

Let $\mathcal A_{\rm e}$ be the subset of $\mathcal A$ consisting of
functions invariant under $\theta\mapsto-\theta$, and set
\[
 m_{\rm e}(t)=\inf_{h\in\mathcal A_{\rm e}}B_t(h,h)
 \quad\text{for }\tfrac{436}{125}\le t\le7/2 .
\]

\begin{proposition}\label{prop:reflection-min}
There is a nonzero solution $q$ of \eqref{eq:signorini} in $\R^3$
with $L=\{z=0\}$, even in both $z$ and $x_2$ and homogeneous
of degree $\lambda_{\rm e}\in(\tfrac{436}{125},7/2)$. The smallest such degree in
$(3,4)$ is the unique zero of $m_{\rm e}$.
\end{proposition}
\begin{proof}
The compactness and monotonicity argument of
Lemma~\ref{lem:minimum-sign} applies to $\mathcal A_{\rm e}$,
since reflection acts continuously on $L^2(C)$. In particular
$m_{\rm e}(\tfrac{436}{125})\ge m(\tfrac{436}{125})>0$. To prove $m_{\rm e}(7/2)<0$,
let $0<\delta<1$ and take $a=1+\delta^2/5$, $b=2\delta$ and
$c=\delta^2$ in \eqref{eq:profile3}. The trace $F_\delta$ and
its reflection $F_\delta^*$ are
\[
 F_\delta(\theta)=(\cos\theta)_+^{3/2}
                  (\cos\theta+\delta\sin\theta)^2,\qquad
 F_\delta^*(\theta)=F_\delta(\delta-\theta)
 \quad\text{for }\theta\in\R .
\]
Both have zero energy at degree $7/2$. The outward conormal
derivative $G_\delta$ corresponding to $F_\delta$ has support
in $\{\cos\theta\le0\}$, so
\[
 2\pi B_{7/2}(F_\delta,F_\delta^*)
 =\delta\int_0^1 G_\delta(\pi/2+\delta x)
                     F_\delta^*(\pi/2+\delta x)\,dx .
\]
By \eqref{eq:profile3-forms} and the trace formula above,
as $\delta\downarrow0$ we have uniformly for $0\le x\le1$
\[
 \begin{aligned}
 \delta^{-5/2}G_\delta(\pi/2+\delta x)
   &\to x^{1/2}\left(\tfrac72 x^2-5x+\tfrac32\right),\\
 \delta^{-7/2}F_\delta^*(\pi/2+\delta x)
   &\to (1-x)^{3/2}x^2 .
 \end{aligned}
\]
Consequently
\[
 \lim_{\delta\downarrow0}2\pi\delta^{-7}
               B_{7/2}(F_\delta,F_\delta^*)
 =\int_0^1 x^{5/2}(1-x)^{3/2}
                 \left(\tfrac72x^2-5x+\tfrac32\right)\,dx
 =-\frac{5\pi}{4096}.
\]
The last equality follows by the beta integral. Thus for all
sufficiently small $\delta$, the sum $F_\delta+F_\delta^*$ has
negative energy. Rotating its axis of symmetry by $-\delta/2$
and normalizing gives the required test in $\mathcal A_{\rm e}$.

Let $f$ be a minimizer at the unique zero $\lambda_{\rm e}$ of
$m_{\rm e}$. For any nonnegative $h\in H^{1/2}(C;\R)$, use the
variation with $(h(\theta)+h(-\theta))/2$ in the proof of
\eqref{eq:min-trace}. Since $f$ is invariant under reflection,
this gives $B_{\lambda_{\rm e}}(f,h)\ge0$. By \eqref{eq:min-polar}
the even homogeneous extension of the angular Dirichlet solution
with trace $f$ at degree $\lambda_{\rm e}$ solves the Signorini
problem. It is invariant under $x_2\mapsto-x_2$ by uniqueness
for the angular Dirichlet problem. Conversely, the normalized
equatorial trace of every nonzero even homogeneous Signorini
solution in $\R^3$ of degree in $(3,4)$ with this symmetry belongs
to $\mathcal A_{\rm e}$ and has zero energy at its degree. The minimality assertion follows from
Lemma~\ref{lem:interval} and strict decrease of $m_{\rm e}$.
\end{proof}

\subsection{The number of contact arcs}

Fix a nonzero even homogeneous Signorini solution $q$ in $\R^3$
of degree $\lambda\in(3,4)$. Use the upper hemisphere $S_+$, its
equator $C$ and the outer conormal $\nu$ as in
\eqref{eq:count-stationary}. Write $u=q|_{S_+}$, $f=u|_C$ and
$g=\partial_\nu u|_C$. Let $D$ be the union of the maximal nondegenerate
closed arcs of $\{f=0\}$ on $C$, and put $O=C\setminus D$.
By Lemma~\ref{lem:finite-arcs}, $D$ consists of finitely many
closed arcs with pairwise disjoint closures. We denote their
number by $m$. Both $D$ and $O$ contain open arcs by reflection.
The isolated zeros of $f$ in $O$ have $g=0$ by continuity, so
$g=0$ throughout $O$.

Let $V_D=\{v\in H^1(S_+):v|_D=0\}$, with the trace understood
almost everywhere on $D$. We number the eigenvalues of the
Dirichlet integral on $V_D$ from one and count multiplicities.
We write the $j$th eigenvalue as $\ell_j(D)(\ell_j(D)+1)$ with
$\ell_j(D)\ge0$. For each integer $k\ge0$ we have
\begin{equation}\label{eq:arc-index}
 k\le\ell_j(D)\le k+1
 \quad\text{for }\frac{k(k+1)}2<j\le\frac{(k+1)(k+2)}2 .
\end{equation}
Indeed, even and odd reflection on the hemisphere give Neumann
and Dirichlet degrees $k$ and $k+1$, respectively, each of
multiplicity $k+1$ in the indicated range of indices. The result
then follows by the variational principle.

For a closed semicircle $D_0=\{s\le0\}\cap C$ let $\xi$ be the
coordinate along the edge, $\rho^2=s^2+z^2$ and
$Q_\kappa=\operatorname{Re}(s+{\rm i}z)^\kappa$ for $z\ge0$,
with argument in $[0,\pi]$. We claim that $\ell_j(D_0)=k+1/2$
throughout the range in \eqref{eq:arc-index}. For each $0\le i\le k$
set $\kappa=i+1/2$, $d=k-i$, and form
\[
 Q_\kappa\sum_{a=0}^{\lfloor d/2\rfloor}b_a\xi^{d-2a}\rho^{2a},
 \qquad b_0=1,\qquad
 b_{a+1}=-\frac{(d-2a)(d-2a-1)}{4(a+1)(a+1+\kappa)}\,b_a
 \quad\text{for }2a+2\le d.
\]
These functions are harmonic by the formula for
$\Delta(\rho^{2a}Q_\kappa)$ in Lemma~\ref{lem:slit-modes}.
They have the required mixed conditions, and their gradients are
$O(\rho^{\kappa-1})$ near the edge on the unit sphere. Thus they
belong to $H^1(S_+)$ there and logarithmic cutoffs at the two
endpoints give the weak mixed equation. The angular factors
$\cos(\kappa\arg(s+{\rm i}z))$ are mutually orthogonal at fixed
$\xi$, so we obtain $k+1$ independent eigenfunctions of degree
$k+1/2$. By \eqref{eq:arc-index} there are only $k+1$ possible
indices for this degree, proving the claim.

\begin{lemma}\label{lem:semicircle}
If either $f$ or $g$ vanishes on an open semicircle, then
$\lambda=7/2$ and $D$ is a closed semicircle. After a rotation
of the thin plane, $q$ has the form \eqref{eq:profile3} with
both forms in \eqref{eq:profile3-forms} positive semidefinite.
\end{lemma}
\begin{proof}
For a unit vector $e\in\R^2$ set $s=x\cdot e$, $s_\pm=\max\{\pm s,0\}$ and write
$s+{\rm i}z=\rho e^{{\rm i}\vartheta}$ for $z\ge0$,
$0\le\vartheta\le\pi$. The function
\[
 H_e(x,z)=\rho^\lambda
       \frac{\sin(\lambda(\pi-\vartheta))}{\sin(\pi\lambda)}
 \quad\text{for }z\ge0,\quad \rho>0
\]
extends by zero to $\rho=0$. It is harmonic for $z>0$ and has
the same degree as $q$. On $C$ its trace is $s_+^\lambda$ and
its outer conormal derivative is
$\lambda\cot(\pi\lambda)s_+^{\lambda-1}
-\lambda\csc(\pi\lambda)s_-^{\lambda-1}$.
Green's identity on $S_+$ therefore gives
\begin{equation}\label{eq:arc-green}
 \int_C g\,s_+^\lambda
  =\lambda\cot(\pi\lambda)\int_C f\,s_+^{\lambda-1}
    -\lambda\csc(\pi\lambda)\int_C f\,s_-^{\lambda-1}.
\end{equation}

Suppose first that $f=0$ for $s<0$, choosing $e$ accordingly.
Then the last integral vanishes, whereas the first integral
on the right is positive. By \eqref{eq:arc-green} we have
$\cot(\pi\lambda)\ge0$, or $\lambda\le7/2$. On the other hand,
$D$ contains $D_0=\{s\le0\}\cap C$. As $\lambda$ is a mixed
degree for $D$, \eqref{eq:arc-index} gives $\lambda=\ell_j(D)$
with $7\le j\le10$. The inclusion $V_D\subset V_{D_0}$ yields
$\lambda\ge\ell_j(D_0)=7/2$. Equality in \eqref{eq:arc-green}
now gives $g=0$ for $s>0$.

Suppose next that $g=0$ for $s>0$. Uniqueness for the harmonic
Cauchy problem excludes any open contact arc there. Thus
$D\subset D_0$, and the reverse inclusion of the form domains
gives $\lambda\le7/2$. Both terms on the right of
\eqref{eq:arc-green} are nonnegative, since $\sin(\pi\lambda)<0$
and $\cot(\pi\lambda)\ge0$. As their sum is zero and $f$ is
positive somewhere on $s>0$, we obtain $\lambda=7/2$ and $f=0$
for $s<0$.

In either case $D=D_0$ by uniqueness for the Cauchy problem.
At degree $7/2$ the four mixed modes are the three in
\eqref{eq:profile3} and $(\xi^3-\xi\rho^2)Q_{1/2}$, as in
Savin and Yu~\cite[(2.15)]{SYhalf}. The latter
has zero coefficient by the one-sided $C^1$ regularity at the
edge. The nonnegativity of $f$ and $g$ on their respective
semicircles gives the two stated signs by homogeneity of the
quadratic forms.
\end{proof}

Number the endpoints of $D$ cyclically by angles
$\theta_0,\ldots,\theta_{2m-1}$. Put
$t_j=(-\sin\theta_j,\cos\theta_j)$ and let $\epsilon_j=1$
if increasing the angle at $\theta_j$ enters $O$,
$\epsilon_j=-1$ otherwise. In a stereographic coordinate
$\zeta$ centred at $\theta_j$ as in Lemma~\ref{lem:finite-annulus},
orient the real axis into $O$ and the imaginary axis into $S_+$.
Thus the boundary coordinate is
$\tan(\epsilon_j(\theta-\theta_j)/2)$.
For some $a_j>0$ and an integer $k_j\ge0$ we have
\begin{equation}\label{eq:arc-leading}
 u=a_j\operatorname{Re}\zeta^{\nu_j}
       +O(|\zeta|^{\nu_j+1}),\qquad
 \nu_j=3/2+2k_j
 \quad\text{as }\zeta\to0,\quad\operatorname{Im}\zeta\ge0 .
\end{equation}
Indeed, under $\zeta=\xi^2$ the pullback extends evenly across
the real axis and oddly across the imaginary axis. Away from zero the reflected function $U(\xi)$ satisfies
$-\Delta_\xi U=16\lambda(\lambda+1)|\xi|^2(1+|\xi|^4)^{-2}U$
in a punctured disk.
Conformal invariance of the Dirichlet integral gives finite
energy near zero. Since the reflected pullback of $u$ is bounded,
logarithmic cutoffs about zero extend its weak equation across
the origin. Analytic elliptic regularity makes the reflected
pullback analytic in $\xi$, and its first nonzero homogeneous
term is harmonic. The two
symmetries make this term $a_j\operatorname{Re}\xi^{2l+1}$ for
an integer $l\ge0$, and the next possible degree is $2l+3$.
The sign of $f$ gives $a_j>0$, and the sign of $g$ on the
negative real axis gives $-\sin((l+1/2)\pi)>0$. This proves
\eqref{eq:arc-leading}, including the corresponding estimates
after differentiation, with each derivative in $\zeta$ lowering
the exponent by one. Let $J=\{j:\nu_j=3/2\}$.

\begin{lemma}\label{lem:arc-balance}
The endpoint coefficients satisfy
\[
 \sum_{j\in J}\epsilon_j a_j^2\,t_j\otimes t_j=0 .
\]
\end{lemma}
\begin{proof}
We use a Rellich identity on the hemisphere. For the analogous
contribution of a Dirichlet--Neumann junction in the plane, see
Cornilleau, Loh\'eac and Osses~\cite[\S 2.2]{CLO10}.
For $v\in\R^2$ let $h=(\partial_v q)|_{S_+}$ and
$\mu=(\lambda-1)\lambda$. Let $Y$ be the vector field of rotations
about the $z$-axis, with $Y=\partial_\theta$ on $C$. Since $Y$
is Killing and $-\Delta_S h=\mu h$, the spherical vector field
\[
 \big(|\nabla_S h|^2-\mu h^2\big)Y
               -2Y(h)\nabla_S h
\]
has zero divergence in $S_+$. Its normal component on the open
arcs is zero by the mixed conditions on $h$. Apply the divergence
theorem after deleting the half-disks $|\zeta|<r$ at each endpoint.

For $j\in J$, writing $\zeta=r e^{{\rm i}\varphi}$, we obtain
from \eqref{eq:arc-leading}
\[
 h=b_j\sqrt r\cos(\varphi/2)+O(r^{3/2}),\qquad
 b_j=\tfrac34\epsilon_j a_j(v\cdot t_j)
 \quad\text{for }0\le\varphi\le\pi .
\]
Indeed the tangential component of $v$ at the centre of the
chart acts as $\epsilon_j(v\cdot t_j)\partial_{\operatorname{Re}\zeta}/2$,
and the radial part of the derivative contributes $O(r^{3/2})$
by homogeneity. For $j\notin J$ take $b_j=0$. The conformal
factors cancel in the integral of the gradient terms of the
normal component. In the planar coordinate,
$Y=(\epsilon_j/2,0)+O(r)$, and the outer normal to the punctured
domain is minus the radial vector. Hence the flux at the $j$th
semicircle tends to
\[
 \frac{\epsilon_j b_j^2}{8}
 \int_0^\pi\big(-\cos\varphi+2\cos^2(\varphi/2)\big)\,d\varphi
 =\frac{\pi\epsilon_j b_j^2}{8}.
\]
Summing and polarizing in $v$ proves the identity.
\end{proof}

\begin{proposition}\label{prop:arcs}
Either $q$ has the form in Lemma~\ref{lem:semicircle}, or
$m\ge3$ and every arc of $D$ and $O$ has length strictly less
than $\pi$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:semicircle} it suffices to consider the case
in which all arc lengths are less than $\pi$. Then $m\ge2$.
Suppose $m=2$. Choose two successive arc lengths whose sum
is at most $\pi$, which is possible by averaging. Rotate and
relabel to have
\[
 0=\theta_0<\theta_1<\theta_2\le\pi,\qquad
 \pi<\theta_3<\theta_2+\pi .
\]
The second pair of inequalities follows from the strict bound on
the last two arc lengths. Taking the trace and the two independent
traceless entries in Lemma~\ref{lem:arc-balance} gives
\[
 \sum_{j\in J}\epsilon_j a_j^2=0,\qquad
 \sum_{j\in J}\epsilon_j a_j^2 e^{2{\rm i}\theta_j}=0 .
\]
If $J$ is nonempty, the first identity gives equal positive
sums of $a_j^2$ over the even and odd indices in $J$, since
$\epsilon_j$ alternates. Dividing the second identity by this
common sum gives a point common to the two
segments joining the even and the odd pairs of doubled angles,
respectively. Yet both $\theta_1$ and
$\theta_3-\pi$ belong to $(0,\theta_2)$. Thus both odd points
are strictly on one side of the line through the even points,
using the tangent line at $1$ if $\theta_2=\pi$. This proves
$J=\varnothing$.

Now every $\nu_j$ is at least $7/2$. The three second derivatives
in the thin variables are homogeneous of degree $\lambda-2$ and
are harmonic in the upper half-space. On each open arc they
inherit the mixed condition by differentiation on the thin plane,
using odd reflection across the interior of $D$ and even reflection
across $O$. By \eqref{eq:arc-leading} the spherical restrictions
are $O(r^{3/2})$ and their first spherical derivatives $O(r^{1/2})$
at distance $r$ from an endpoint. They therefore belong to $V_D$.
The weak mixed equation holds first for tests supported away from
the endpoints, then for bounded tests by logarithmic cutoffs as in
Lemma~\ref{lem:slit-modes}, and finally by truncation for all tests
in $V_D$. By \eqref{eq:arc-index} the multiplicity of
$\lambda-2\in(1,2)$ is at most two. Consequently there is a
nonzero real symmetric $2\times2$ matrix $A$ with
$\operatorname{tr}(A D_x^2q)=0$. By \eqref{eq:arc-leading},
the term of order $r^{\nu_j-2}$ on the opening side of each
endpoint has coefficient
$a_j\nu_j(\nu_j-1)t_j^{\mathsf T} A t_j/4$.
Thus the quadratic form of $A$ vanishes on every $t_j$.
It has at most two distinct zero lines, so the four endpoints
form two antipodal pairs.

In this configuration rotation through $\pi$ preserves $D$.
Hence $q+q\circ R_\pi$ is a nonzero even homogeneous Signorini
solution. In fact the trace vanishes on $D$, the flux vanishes
on $O$ and the trace is positive at some point. Its trace has
only even Fourier coefficients, contradicting
\eqref{eq:spherical-sign} and complementarity.
\end{proof}

\subsection{A tangential derivative with zero mean}\label{sec:latitude-upper}

For this subsection and Section~\ref{sec:count-boundary}, keep
the nonzero even homogeneous solution $q$ of \eqref{eq:signorini}
in $\R^3$ with thin plane $\{z=0\}$ and $3<\lambda<4$.
Assume that its equatorial contact set has $m\ge3$ nondegenerate
arcs. Write $n_\theta=(\cos\theta,\sin\theta)$ and
$t_\theta=(-\sin\theta,\cos\theta)$. Choose a unit vector $e\in\R^2$
orthogonal to $\int_C n_\theta f(\theta)\,d\theta$, taking any unit
vector if this integral vanishes. Put
\[
 v=\partial_e q,\quad \mu=\lambda-1,\quad L=\mu(\mu+1),\quad
 V(\theta,y)=v((\cosh y)^{-1}n_\theta,\tanh y)
 \quad\text{for }y\ge0 .
\]
Here $\theta$ belongs to $\R/(2\pi\mathbb Z)$. With
$a(\theta)=e\cdot n_\theta$ and $b(\theta)=e\cdot t_\theta$,
the trace $h$ and outer conormal derivative $k$ of $v$ satisfy
\begin{equation}\label{eq:derivative-data}
 h=\lambda a f+b f',\qquad k=(\lambda-1)a g+b g'
 \quad\text{on the open arcs}.
\end{equation}
Indeed, the two boundary data of $q$ are homogeneous of degrees
$\lambda$ and $\lambda-1$. Since $b'=-a$, integration by parts
gives $\int_C h=(\lambda+1)\int_C af=0$.
Moreover, $v$ is nonzero. Otherwise the trace of $q$ would depend
on just one linear coordinate and its nondegenerate contact arcs
could not number three or more.

Let $w$ solve $w''+L(\cosh y)^{-2}w=0$ with $w(0)=1$ and
$w'(0)=0$. Denote its first positive zero by $\tau$. While $w>0$,
its derivative decreases strictly, so $\tau$ is finite and
$w'(\tau)<0$. We shall count the zeros of $V(\cdot,\tau)$.
The choice of $e$ removes the constant term from the boundary
energy. At degree $\mu\in(2,3)$ only the second Fourier mode
can then contribute negative energy.

For $j\ge1$ write $U(\theta,y)=A_j(y)e^{{\rm i}j\theta}$ for
the solution of $-\Delta_S U=LU$ in $S_+$ with trace
$e^{{\rm i}j\theta}$ on $C$.
The factor $A_j$ is regular at the pole and satisfies
\[
 A_j''=(j^2-L(\cosh y)^{-2})A_j,\qquad A_j(0)=1,
 \qquad c_j=-A_j'(0).
\]
Thus $c_j=c_j(\mu)$ in the notation of \eqref{eq:spherical-recurrence}.
Existence and uniqueness follow from the spherical Dirichlet problem
since $\mu$ is nonintegral. The $j$th Fourier coefficient of
$V(\cdot,y)$ is $A_j(y)h_j$, where
$h_j=(2\pi)^{-1}\int_C h(\theta)e^{-{\rm i}j\theta}\,d\theta$.
Since $\int_C h=0$, the constant Fourier mode of $V$ has zero
boundary value at $y=0$. Uniqueness for the spherical Dirichlet
problem at degree $\mu$ makes this mode zero for every $y\ge0$.

\begin{lemma}\label{lem:derivative-energy}
We have $h_2\ne0$ and, with $d=-c_2$,
\begin{equation}\label{eq:derivative-energy}
 \sum_{j\ge1,\ j\ne2}c_j|h_j|^2=d|h_2|^2,\qquad
 d>0,\qquad c_j>0\quad\text{for } j\ge1,\ j\ne2 .
\end{equation}
\end{lemma}
\begin{proof}
The differentiated expansion \eqref{eq:arc-leading} gives
$v=O(r^{1/2})$ and $|\nabla_S v|=O(r^{-1/2})$ at spherical
distance $r$ from an endpoint. Thus $v|_{S_+}\in H^1(S_+)$.
Integration by parts outside half-disks of radius $r$ gives
$\int_{S_+}(|\nabla_S v|^2-Lv^2)=0$ in the limit, since
$hk=0$ on the open arcs and each circular boundary integral is
$O(r)$. Fourier expansion gives the equality in
\eqref{eq:derivative-energy}. As in the proof of
\eqref{eq:spherical-sign}, comparison of the Neumann degrees
$j+2l$ and Dirichlet degrees $j+1+2l$, $l\ge0$, with $\mu$
gives the stated signs. If $h_2=0$, all coefficients vanish,
and Dirichlet uniqueness gives $v=0$.
\end{proof}

\begin{lemma}\label{lem:latitude-est}
For $i=0,1$ we have
\begin{equation}\label{eq:latitude-est}
 \sum_{j\ge1,\ j\ne2}\left(\frac j2\right)^{2i}
 \frac{A_j(\tau)^2}{c_j}<\frac34<\frac{A_2(\tau)^2}{d}.
\end{equation}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:interval},
$L_-<L<L_+$, where $L_-=867/100$ and $L_+=459/50$.
For $j^2>L$ the variational argument of \eqref{eq:three-high}
and the trial function $e^{-jy}$ give
\[
 \sqrt{j^2-L}\le c_j\le j-\frac{L}{2j}+\frac{L}{4j^3}.
\]
Indeed $(\cosh y)^{-2}\ge1-y^2$. By \eqref{eq:sph-product} at
$t=\mu$ we have $c_j c_{j+1}=j(j+1)-L$. In particular, writing
$p=c_1$, we have
\[
 c_3=\frac{(12-L)(30-L)}{(20-L)(42-L)}c_7,\quad
 p=\frac{L-2}{L-6}c_3,\quad d=\frac{L-6}{c_3}.
\]
Both factors in the quotient for $c_3$ decrease in $L$.
Using the lower estimate for $c_7$ at $L_+$ and the upper
estimate at $L_-$ therefore gives
\begin{equation}\label{eq:lat-c}
 \frac{26}{25}<c_3<\frac{121}{100},\qquad
 2<p<\frac{76}{25},\qquad d>\frac{11}{5}.
\end{equation}

\paragraph{The first zero.}
For $s=\tanh y$ write $B_j(s)=(1-s^2)^{j/2}A_j(y)$. Then
\[
 (1-s^2)B_j''+2(j-1)sB_j'+(L-j(j-1))B_j=0.
\]
Consequently the coefficients of $B_j(s)=\sum_{n\ge0}b_ns^n$ satisfy
\begin{equation}\label{eq:lat-rec}
 b_0=1,\quad b_1=-c_j,\quad
 b_{n+2}=\frac{(n-j)(n-j+1)-L}{(n+2)(n+1)}b_n
 \quad\text{for }n\ge0 .
\end{equation}
This follows by substitution, and the series converges for $|s|<1$.
For $w$ take $j=0$ and $b_1=0$. Write $x=Ls^2$,
$x_-=53/25$, $x_+=54/25$. At both test values $x=x_\pm$
we have $s^2<1/4$. The terms from degree four onwards are
positive and each successive ratio is at most $1/4$. Hence
\[
 1-\frac x2+\frac{x^2}{24}(1-6/L)
 \left(1+\frac{x}{30}(20/L-1)\right)
 \le w(y)\le
 1-\frac x2+\frac{x^2}{24}(1-6/L)
 \left(1+\frac{2x}{45}(20/L-1)\right).
\]
The lower bound is positive at $x_-$ even with $L_-$ in the
first parenthesis and $L_+$ in the second. The upper bound is
negative at $x_+$ with the reverse choices. By Sturm comparison,
successive zeros are separated by at least $\pi/\sqrt{L_+}$,
which exceeds $\operatorname{arctanh}(1/2)$. From now on put
$s=\tanh\tau$ and $x=Ls^2$. We have proved
\begin{equation}\label{eq:lat-s}
 x_-<x<x_+,\qquad s_-:=\frac{12}{25}<s<\frac12 .
\end{equation}

\paragraph{The first two modes.}
Write $(1-s^2)^{1/2}A_1(\tau)=E-pB$, separating the even and
odd terms of \eqref{eq:lat-rec}. For $j=1$ the even terms
from degree four and the terms of $B$ from degree five are
positive, with successive ratios bounded by $1/4$. Thus
\[
\begin{aligned}
 1-\frac{x}{2}+\frac{x(x-2s^2)}{24}
 &\le E\le 1-\frac{x}{2}+\frac{x(x-2s^2)}{18},\\
 s(1-x/6)&\le B\le s\left(1-\frac x6+\frac{x(x-6s^2)}{90}\right).
\end{aligned}
\]
By \eqref{eq:lat-s} these bounds give
$3/50<E<1/5$ and $3/10<B<167/500$.
In particular $pB>E$. Since $(167p/500-3/50)^2/p$
is increasing for $p>2$, \eqref{eq:lat-c} yields
\[
 \frac{A_1(\tau)^2}{p}\le
 \frac{4}{3p}\left(\frac{167p}{500}-\frac3{50}\right)^2
 <\frac{41}{100}.
\]
For $j=2$ the even terms from degree six are negative, and
the odd terms from degree five are positive. Indeed the numerator
in \eqref{eq:lat-rec} is negative for $0\le n\le4$ and positive
for $n\ge5$. In the negative tail the ratios of successive absolute
terms are bounded by $s^2<1/4$. Bounding its absolute sum by $4/3$
times its first absolute term gives
\[
\begin{aligned}
 (1-s^2)A_2(\tau)
 &\ge 1-\frac x2+\frac xL+
 \frac{x(x-2s^2)}{24}\left(1-\frac{2(x-6s^2)}{45}\right)\\
 &\hspace{12mm}{}+ds\left(1-\frac x6+\frac{x(x-2s^2)}{120}\right)
 >\frac{29}{100}+\frac8{25}d .
\end{aligned}
\]
For the last inequality use $1-x/2+x/L\ge1-x_+/2+x_+/L_+$,
$x(x-2s^2)\ge x_-(x_--1/2)$ and $x-6s^2\le x_+-6s_-^2$.
Since $1-s^2<77/100$, we obtain
\[
 \frac{A_2(\tau)^2}{d}>
 \frac{(29+32d)^2}{77^2 d}>\frac34
 \quad\text{for }d>11/5 .
\]

\paragraph{The higher modes.}
For $j\ge3$ the function $A_j$ is positive. Otherwise cutting
it off below its first zero would give a nonzero function in
mode $j$ of Neumann Rayleigh quotient $L<j(j+1)$.
For positive numbers $\alpha,\beta$ with $\beta+\beta^2<L_+$ set
$U(y)=e^{-\alpha y}(\cosh y)^{-\beta}$. The inequality
\[
 \alpha^2\le(j^2-L_++\beta)
 \left(1-\frac{\beta^2}{L_+-\beta}\right)
\]
implies $U''+(L(\cosh y)^{-2}-j^2)U\le0$.
Indeed, division by $U$ and replacement of $L$ by $L_+$
give the quadratic
$(\alpha+\beta t)^2+(L_+-\beta)(1-t^2)-j^2$ in $t=\tanh y$,
whose maximum is nonpositive. Thus $UA_j'-U'A_j$ increases to
zero, since $A_j$ and $A_j'$ decay at the pole. It follows that
$A_j\le U$ since $(A_j/U)'\le0$ and $A_j(0)=U(0)=1$.
Take $(\alpha,\beta)=(93/100,19/10)$ for $j=3$ and
$(13/5,27/25)$ for $j=4$. The right side of the displayed
inequality minus $\alpha^2$ is respectively $1991/910000$
and $3/1250$.
By \eqref{eq:lat-s}, $\tau>13/25$ and
$\log\cosh\tau>13/100$, using the first three positive terms
of the series for $\operatorname{arctanh}s$ and
$-\tfrac12\log(1-s^2)$, respectively. Consequently
\[
 A_3(\tau)<\frac{241}{500},\qquad A_4(\tau)<\frac9{40}.
\]
For example, in both comparisons one may bound $e^z$ below by
$\sum_{l=0}^8z^l/l!$ at $z=13\alpha/25+13\beta/100$.

For $j\ge4$ we also have $A_j(y)\le e^{-(j-4)y}A_4(y)$.
Indeed $(e^{-4y}(A_4'+4A_4))'=-L e^{-4y}(\cosh y)^{-2}A_4$
gives $A_4'+4A_4\ge0$ by integration to infinity.
Thus $e^{-(j-4)y}A_4$ satisfies the same differential inequality
as $U$ above. Since $e^{-2\tau}=(1-s)/(1+s)<r:=13/37$
and $c_j\ge13j/20$ for $j\ge4$, it follows that
\[
 \sum_{j\ge4}\frac{j^2 A_j(\tau)^2}{4c_j}
 \le\frac5{13}\left(\frac9{40}\right)^2
 \left(\frac4{1-r}+\frac{r}{(1-r)^2}\right)<\frac7{50}.
\]
For $i=0$ the tail is at most one quarter of this bound.
Adding the terms of indices one and three gives, for $i=0,1$,
\[
 \frac{41}{100\cdot4^i}+
 \frac{25}{26}\left(\frac32\right)^{2i}\left(\frac{241}{500}\right)^2
 +\frac7{50}\,4^{i-1}<\frac34 .
\]
This proves \eqref{eq:latitude-est}.
\end{proof}

\begin{proposition}\label{prop:latitude-upper}
The function $V(\cdot,\tau)$ has exactly four zeros on
$\R/(2\pi\mathbb Z)$, all simple. This count and simplicity
persist when $\partial_e q$ is replaced by $\partial_{e'}q$
for any unit vector $e'\in\R^2$ sufficiently close to $e$.
\end{proposition}
\begin{proof}
Set $P(\theta)=2A_2(\tau)\operatorname{Re}(h_2e^{2{\rm i}\theta})$
and $R=V(\cdot,\tau)-P$. For any real $\xi,\eta$ with
$\xi^2+\eta^2=1$, Cauchy--Schwarz and \eqref{eq:derivative-energy}
give
\[
 \left|\xi R+\tfrac12\eta R'\right|
 \le 2\sqrt d\,|h_2|
 \left(\sum_{j\ge1,\ j\ne2}
 \left(\xi^2+\frac{j^2}{4}\eta^2\right)\frac{A_j(\tau)^2}{c_j}\right)^{1/2}
 <2A_2(\tau)|h_2|.
\]
Indeed the multiplier before taking real parts is
$\xi+{\rm i}j\eta/2$, and the strict bound follows from
\eqref{eq:latitude-est}. Taking the maximum over the unit circle
shows that $(R,R'/2)$ has smaller norm than $(P,P'/2)$ at
every angle. Hence $P+tR$ has only simple zeros for $0\le t\le1$.
The implicit function theorem and compactness of the circle give
a constant number of zeros, namely the four of $P$.
Since $\tau>0$, the latitude restriction depends continuously
in $C^1$ on the direction, so the last assertion follows.
\end{proof}

\subsection{Counting the boundary zeros}\label{sec:count-boundary}

Mark the $2m$ endpoints of $D$, the isolated zeros of $f$ in
$O$ and the isolated zeros of $g$ in $\operatorname{int}D$.
Reflection makes $f$ analytic on $O$ and $g$ analytic on
$\operatorname{int}D$. Cauchy uniqueness rules out an open arc
of simultaneous vanishing, and \eqref{eq:arc-leading} excludes
accumulation of these isolated zeros at the endpoints. Thus both
sets of isolated zeros are finite. Denote their cardinalities
by $n_f,n_g$ and list the orders of these isolated zeros together
as $2l_i$, $1\le i\le n_f+n_g$. The orders are even by
nonnegativity. With $k_j$ as in \eqref{eq:arc-leading}, set
\[
 M=m+\sum_{j=0}^{2m-1} k_j+\sum_{i=1}^{n_f+n_g}l_i .
\]
By Proposition~\ref{prop:latitude-upper} we may now replace $e$
by a nearby direction for which neither $e$ nor $-e$ is marked.
We keep the notation $v,V,h,k,a,b$ for this direction.
Only the four simple zeros on the latitude will be used below.

Put $G=w'V-wV_y$ and $H=wV_\theta+{\rm i}G$.
The spherical equation gives
\begin{equation}\label{eq:latitude}
 V_{yy}+V_{\theta\theta}+L(\cosh y)^{-2}V=0,\qquad
 G_y=wV_{\theta\theta}\quad\text{for }y>0 .
\end{equation}
In particular $G(\cdot,\tau)=w'(\tau)V(\cdot,\tau)$, so
$G(\cdot,y)$ has exactly four simple zeros for $y$ close to $\tau$.

\begin{lemma}\label{lem:latitude-complex}
On the cylinder $|y|<\tau$ away from the marks, put
$F(\theta,y)=H(\theta,y)^2$ for $y\ge0$ and
$F(\theta,y)=\overline{H(\theta,-y)^2}$ for $y<0$.
The zeros of $F$ there are isolated and have positive winding
numbers. At an endpoint of order $3/2+2k_j$ the local winding
number is $4k_j-1$. At an isolated zero of order $2l_i$ of
$f$ or $g$ it is $4l_i-4$ or $4l_i-2$, respectively.
\end{lemma}
\begin{proof}
For $\zeta=\theta+{\rm i}y$ write
$\partial_{\bar\zeta}=(\partial_\theta+{\rm i}\partial_y)/2$.
By \eqref{eq:latitude},
\[
 \partial_{\bar\zeta}H={\rm i}(w'/w)\operatorname{Re}H
 \quad\text{for }0<y<\tau.
\]
On the unmarked equator $H=h'+{\rm i}k$ is real on $O$
and purely imaginary on $\operatorname{int}D$.
The reflected square $F$ is continuous across each open arc.
Thus its distributional derivative has no boundary term, and
$|\partial_{\bar\zeta}F|\le C_1|F|$ on each compact disk
avoiding the marks. We use the local factorization in the
Bers similarity principle, as in Baratchart, Borichev and
Chaabi~\cite[Lemma~3.1]{BBC16}. On such a disk extend
$A=(\partial_{\bar\zeta}F)/F$ by zero at zeros and outside the disk.
The convolution $B=(\pi\zeta)^{-1}*A$ is continuous by local
integrability and translation continuity of the kernel, and
$\partial_{\bar\zeta}B=A$. Both $F$ and $B$ belong locally to
$H^1$ in the disk by localization and the Fourier symbol of
$\partial_{\bar\zeta}$, of modulus $|\xi|/2$.
Thus $e^{-B}F$ is holomorphic by the weak product rule.
Identical vanishing would propagate along overlapping disks and
contradict the nonzero values of $G$ near $\tau$.
The factor $e^B$ has local winding number zero, proving the
first assertion.

At a mark of angle $\theta_*$ put $\zeta=\theta-\theta_*+{\rm i}y$.
The first term of the spherical restriction of $q$ is a nonzero
multiple of $\operatorname{Re}\zeta^\delta$ or
$\operatorname{Im}\zeta^\delta$, with
$\delta=3/2+2k_j$, $2l_i$ or $2l_i+1$ at an endpoint, a zero
of $f$ in $O$ or a zero of $g$ in $\operatorname{int}D$,
respectively. In fact, the endpoint chart in \eqref{eq:arc-leading}
is $\tan(\zeta/2)$ for $\epsilon_j=1$ and
$-\overline{\tan(\zeta/2)}$ for $\epsilon_j=-1$.
For a half-integer $\delta$ the real part of
$(-\bar\zeta)^\delta$ is $\sin(\pi\delta)\operatorname{Im}\zeta^\delta$
in the upper half-plane. At the other marks use even or odd
reflection across the equator. The first harmonic polynomial is
determined by the trace in the even case and by its normal
derivative in the odd case.

At the mark the tangential part of $e$ on the sphere is
$b(\theta)t_\theta$, with $b(\theta)\ne0$. The radial derivative
of $q$ on the sphere is $\lambda q$. Consequently the leading
term of $V$ is $b(\theta)$ evaluated at the mark times the
$\theta$ derivative of the preceding harmonic term. All other
terms have order at least $\delta$, with first derivatives
of order at least $\delta-1$ by the differentiated expansions.
Since $w=1+O(y^2)$ and $w'=O(y)$, the leading part of $H$
is obtained by applying $\partial_\theta-{\rm i}\partial_y$
to the leading part of $V$. Thus on the upper half-disk
\[
 H=c\,\zeta^{\delta-2}+O(|\zeta|^{\delta-1}),\qquad
 c\in(\R\cup{\rm i}\R)\setminus\{0\}.
\]
Indeed the two differentiations give the nonzero factor
$b(\theta_*)\delta(\delta-1)$ times the leading coefficient,
with a further factor $-{\rm i}$ for an imaginary part.
As $2\delta-4$ is integral and $c^2$ is real, conjugate reflection
gives
\[
 F(\zeta)=c^2\zeta^{2\delta-4}
              +O(|\zeta|^{2\delta-3})
\]
on the full punctured disk.
This gives the asserted indices, including the index $-1$
at an endpoint of order $3/2$.
\end{proof}

\begin{proposition}\label{prop:latitude}
If the contact set of $q$ has $m\ge3$ nondegenerate arcs on $C$,
then the sum $M=m+\sum_j k_j+\sum_i l_i$ satisfies $M\le3$.
\end{proposition}
\begin{proof}
There are $m+n_f$ components of $\{f>0\}$ and $m+n_g$
components of $\{g>0\}$. The only zeros of $b$ are the two
unmarked directions $e$ and $-e$. At both ends of each component of $\{f>0\}$ we have
$f=f'=0$, so $h=0$ by \eqref{eq:derivative-data}. On each such component $h$ is nonzero somewhere since
otherwise both Cauchy data of $v$ would vanish on an open arc.
Thus it has at least one interior extremum. If $b$ has no zero
on that component, \eqref{eq:derivative-data} gives opposite
signs of $h$ near the ends. Indeed $f'/f$ tends to $+\infty$
at the left end and to $-\infty$ at the right end by the local
expansions. Hence there are at least two interior extrema.
Similarly, on each component of $\{g>0\}$ containing no zero
of $b$, the function $k$ has opposite signs near the ends
and has at least one interior zero.

Each extremum or zero just counted gives a zero of $H$ on the
equator. Its square has winding number at least two, since
$H$ itself extends continuously by conjugate reflection on a
real arc and by negative conjugate reflection on an imaginary
arc. By Lemma~\ref{lem:latitude-complex}, the sum of the local
indices along the equator, including the marks, is at least
\[
 -2m+4\sum_j k_j+4\sum_i l_i-4n_f-2n_g
 +4(m+n_f)+2(m+n_g)-4=4M-4 .
\]
Here the two zeros of $b$ cost at most one counted point each.

Choose $0<y<\tau$ sufficiently close to $\tau$ that $G(\cdot,y)$
has four simple zeros. At each of them $V_\theta$ is nonzero,
since at $y=\tau$ we have $G_\theta=w'(\tau)V_\theta$ and the
four zeros are simple. Thus $H(\cdot,y)$ never vanishes, as
$w(y)>0$. Let $d_y$ be its winding number for increasing $\theta$.
Consider the cylinder between the latitudes $-y$ and $y$.
Along the upper boundary the positive orientation takes
$\theta$ in decreasing order, so $F=H^2$ contributes $-2d_y$.
Along the lower boundary $\theta$ increases, but conjugation
reverses the winding number. Thus the total is $-4d_y$.
Removing small disks about the marks and zeros and adding the
local indices gives $-4d_y\ge4M-4$, since the off-equator
indices are positive. A continuous argument of $H$ changes by
$2\pi d_y$ in one turn. Starting away from the real axis,
it must therefore meet $\pi\mathbb Z$ at least $2|d_y|$ times.
Each meeting gives a zero of $G$. Thus $2M-2\le4$.
\end{proof}

\begin{corollary}\label{cor:three-arcs-only}
Let $q$ be a nonzero solution of \eqref{eq:signorini} in $\R^3$
with thin plane $\{z=0\}$, even in $z$ and homogeneous of degree
in $(3,4)$. If the contact set of $q$ contains no half-plane,
then $q$ has exactly three contact arcs. All six endpoints have order $3/2$.
The trace is strictly positive in $O$ and the outward conormal
derivative is strictly positive in the interior of $D$.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:arcs} gives $m\ge3$. By
Proposition~\ref{prop:latitude}, $3\ge M\ge m\ge3$.
Thus all $k_j$ vanish and there are no isolated zeros of either
boundary datum on the specified open arcs.
\end{proof}

\section{Convergence and variation of the parameter}\label{sec:varlimits}

\subsection{Minimization with two prescribed complex Fourier coefficients}
\label{sec:reduced}

Fix $3<\lambda<4$ and put $\Lambda=\lambda(\lambda+1)$. In this
subsection $q$ is a nonzero $\lambda$-homogeneous solution of
\eqref{eq:signorini} in $\R^3$ with thin plane $\{z=0\}$,
even in $z$. Write $f^0=q|_C$, where $C=\partial S_+$
is the equator of the upper hemisphere. All the function spaces
below are real. Let $\gamma:H^1(S_+)\to H^{1/2}(C)$ be the trace.
For $f\in H^{1/2}(C)$ let $U_f\in H^1(S_+)$ be the unique
solution of $-\Delta_S U_f=\Lambda U_f$ in $S_+$ with
$\gamma U_f=f$ on $C$, as in Section~\ref{sec:spherical-form}.
For $u,v\in H^1(S_+)$ and
$f,h\in H^{1/2}(C)$ write
\[
 A(u,v)=\int_{S_+}(\nabla_Su\cdot\nabla_Sv-\Lambda uv),\qquad
 B(f,h)=A(U_f,U_h)=2\pi B_\lambda(f,h).
\]
Thus $A(u,u)=\mathcal E_\Lambda(u)$. Define $P:H^{1/2}(C)\to\R^4$
and $\zeta^0\in\R^4$ by
\[
 Pf=(\operatorname{Re} f_1,\operatorname{Im} f_1,
         \operatorname{Re} f_3,\operatorname{Im} f_3),
 \qquad \zeta^0=Pf^0 .
\]
Let $\mathcal K=\{f\in H^{1/2}(C): f\ge0\text{ a.e. on }C\}$.
For $\zeta$ near $\zeta^0$ put
\begin{equation}\label{eq:reduced-m}
 m(\zeta)=\inf\{\tfrac12 B(f,f):f\in\mathcal K,\ Pf=\zeta\}.
\end{equation}
By \eqref{eq:spherical-sign}, the only negative coefficients in
the Fourier representation of $B$ are those at $\pm1,\pm3$. Since $f$ is
real, $Pf$ determines $f_{\pm1}$ and $f_{\pm3}$.

\begin{lemma}\label{lem:reduced-min}
On a neighbourhood of $\zeta^0$, the infimum in
\eqref{eq:reduced-m} is attained at a unique $f^\zeta$, with
$f^{\zeta^0}=f^0$. The map $\zeta\mapsto f^\zeta$ is Lipschitz
in $H^{1/2}(C)$ and $m$ is of class $C^{1,1}$. For
$\eta^\zeta=\nabla m(\zeta)$ we have
\begin{equation}\label{eq:reduced-VI}
 B(f^\zeta,h-f^\zeta)\ge
     \eta^\zeta\cdot P(h-f^\zeta)
 \quad\text{for every } h\in\mathcal K .
\end{equation}
Moreover $m(\zeta^0)=0$, $\eta^{\zeta^0}=0$, and
$U_{f^\zeta}\to q|_{S_+}$ in $C^1(\overline{S_+})$ as
$\zeta\to\zeta^0$.
\end{lemma}
\begin{proof}
By \eqref{eq:spherical-sign} and \eqref{eq:three-high} there are
$K>0$ and $c_1>0$ with
\begin{equation}\label{eq:reduced-coercive}
 B(h,h)+K|Ph|^2\ge c_1\|h\|_{H^{1/2}(C)}^2
 \quad\text{for }h\in H^{1/2}(C).
\end{equation}
Fix an open arc $J_0$ with closure contained in $\{f^0>0\}$.
There is a linear map $T:\R^4\to C^\infty_c(J_0)$ with $PT=I$.
Indeed the four functions $\cos\theta,-\sin\theta,\cos3\theta,
-\sin3\theta$ are linearly independent on $J_0$. Consequently
$f^0+T(\zeta-\zeta^0)$ is admissible for $\zeta$ near $\zeta^0$.
On the nonempty closed convex set $\{f\in\mathcal K:Pf=\zeta\}$,
the coercive quadratic form in \eqref{eq:reduced-coercive} has a
unique minimizer. Since $K|Pf|^2=K|\zeta|^2$ on this set, the
same function uniquely minimizes $B(f,f)$ there.
By \eqref{eq:count-stationary} we have $B(f^0,h)\ge0$ for
$h\in\mathcal K$ and $B(f^0,f^0)=0$. Thus $f^{\zeta^0}=f^0$
and $m(\zeta^0)=0$. Since $Tb$ is supported where $f^0>0$,
the conormal derivative of $q$ vanishes on its support, giving
$B(f^0,Tb)=0$ for $b\in\R^4$. Comparing with $f^0+T(\zeta-\zeta^0)$
and using $B(f^0,f^\zeta)\ge0$, we obtain
$B(f^\zeta-f^0,f^\zeta-f^0)\le B(T(\zeta-\zeta^0),T(\zeta-\zeta^0))$.
Thus \eqref{eq:reduced-coercive} gives
\[
 \|f^\zeta-f^0\|_{H^{1/2}(C)}\le C_{2401}|\zeta-\zeta^0|
 \quad\text{near }\zeta^0.
\]

The function $m(\zeta)+K|\zeta|^2/2$ is convex, since it is the
minimum of a jointly convex functional subject to a convex
constraint. It is finite near $\zeta^0$. Taking a supporting
vector there or at any nearby $\zeta$, and subtracting $K\zeta$
from that vector, gives a vector $\eta$ satisfying
\eqref{eq:reduced-VI} in place of $\eta^\zeta$. Indeed, at $\zeta_t=(1-t)\zeta+tPh$ the supporting plane gives
a lower bound for $m(\zeta_t)+K|\zeta_t|^2/2$, while
$f_t=(1-t)f^\zeta+th$ gives the upper bound
$B(f_t,f_t)/2+K|\zeta_t|^2/2$. These bounds agree at $t=0$,
so comparison of their right derivatives gives the inequality.
The supporting vectors are locally bounded by convexity, so the
same holds for $\eta$. Since $f^\zeta\to f^0$ in $H^{1/2}(C)$,
every subsequential limit of $\eta$ as $\zeta\to\zeta^0$ satisfies
\eqref{eq:reduced-VI} at $f^0$. Testing with $f^0\pm T b$ for
small $b$ and using $B(f^0,Tb)=0$ and $PTb=b$ shows that the
limit is zero. Thus $\eta\to0$ as $\zeta\to\zeta^0$.

We describe the boundary condition in \eqref{eq:reduced-VI}.
For $\eta\in\R^4$ let
\[
 a_\eta(\theta)=\frac1{2\pi}
    \eta\cdot(\cos\theta,-\sin\theta,\cos3\theta,-\sin3\theta).
\]
Choose a smooth function $Y_\eta$ on $\overline{S_+}$, linear
in $\eta$, satisfying
\begin{equation}\label{eq:reduced-Y}
 Y_\eta=0,\quad \partial_\nu Y_\eta=a_\eta
     \quad\text{on }C,\qquad
 (-\Delta_S-\Lambda)Y_\eta=0
     \quad\text{in a fixed collar of } C.
\end{equation}
For each of the four modes, solve the ordinary differential
equation in spherical latitude with the given value and conormal
derivative at the equator, and multiply by a fixed cutoff equal
to one in the collar and zero near the pole. Put
$V^\zeta=U_{f^\zeta}-Y_\eta$. Thus $\gamma V^\zeta=f^\zeta$ on $C$
and $(-\Delta_S-\Lambda)V^\zeta=0$ in the collar of
\eqref{eq:reduced-Y}.
By \eqref{eq:reduced-VI}, the functional
$h\mapsto B(f^\zeta,h)-\eta\cdot Ph$ is nonnegative on $\mathcal K$
and vanishes on $f^\zeta$, as follows by testing with $0$ and
$2f^\zeta$. This is precisely the conormal derivative of
$V^\zeta$ on $C$ in the weak sense. In particular the even
extension of $|X|^\lambda V^\zeta(X/|X|)$ solves the variational
thin obstacle problem in the cone over a smaller collar, away
from zero. Indeed the polar Laplacian gives the interior equation
by \eqref{eq:reduced-Y}. For an $H^1$ variation $D$ compactly supported
in this cone away from zero, with nonnegative perturbed trace,
the integral of the gradient of the homogeneous extension against
$\nabla D$ in the upper half is
\[
 \int_0^\infty r^\lambda
 \langle\partial_\nu V^\zeta,\gamma D(r,\cdot)\rangle\,dr\ge0 .
\]
In fact integration by parts in $r$ changes the radial term
$\lambda r^{\lambda+1} V^\zeta\partial_r D$ to
$-\Lambda r^\lambda V^\zeta D$ under the integral. Thus the
angular pairing is $r^\lambda A(V^\zeta,D(r,\cdot))$, where
$D(r,\cdot)$ is the angular slice extended by zero outside
the collar. The traces of the slices agree almost everywhere
with the slices of the trace by density and Fubini's theorem.
The inequality follows by applying the conormal
functional to $r^\lambda f^\zeta+\gamma D(r,\cdot)\ge0$ for
almost every $r>0$ and using its vanishing on $f^\zeta$.

The one-sided estimates of \cite{AC06} now imply $C^1$ compactness
up to the equator on a smaller collar. Here the local $L^2$ bounds
follow from the bounded extension map $f\mapsto U_f$ and boundedness
of $\eta$. Local uniform bounds also follow from subharmonicity
of the square of the even extension. Since $Y_\eta\to0$ in $C^1$ as $\eta\to0$, the collar estimates
and interior elliptic estimates on the rest of $S_+$ give
$C^1(\overline{S_+})$ compactness of $U_{f^\zeta}$. Boundedness
of the extension map gives $U_{f^\zeta}\to q|_{S_+}$ in
$H^1(S_+)$, so the only possible $C^1$ limit is $q|_{S_+}$.
Thus $U_{f^\zeta}\to q|_{S_+}$ in $C^1(\overline{S_+})$.
The conormal inequalities obtained above hold pointwise, with
\begin{equation}\label{eq:reduced-sign}
 f^\zeta\ge0,\qquad \partial_\nu V^\zeta\ge0,\qquad
 f^\zeta\partial_\nu V^\zeta=0 \quad\text{on } C .
\end{equation}

After shrinking the neighbourhood, $f^\zeta$ is uniformly positive
on $\overline{J_0}$. Testing with $f^\zeta\pm T b$ for small $b$
shows that $\eta\cdot b=B(f^\zeta,T b)$ for all $b\in\R^4$,
which gives uniqueness. For two nearby vectors $\zeta,\zeta'$
write $d=\zeta'-\zeta$ and $h=f^{\zeta'}-f^\zeta$.
The admissible comparisons $f^{\zeta'}-T d$ and $f^\zeta+T d$
in the two inequalities \eqref{eq:reduced-VI} give
$B(h,h)\le B(h,Td)$. By \eqref{eq:reduced-coercive},
$\|h\|_{H^{1/2}}\le C_{2402}|d|$. The formula
$\eta\cdot b=B(f^\zeta,Tb)$ then gives Lipschitz dependence
of $\eta$ on $\zeta$. For the lower bound on $m(\zeta')-m(\zeta)$
use $B(f^\zeta,h)\ge\eta\cdot d$ and $B(h,h)\ge-K|d|^2$.
For the upper bound compare with $f^\zeta+Td$. Together these give
\[
 |m(\zeta')-m(\zeta)-\eta\cdot d|\le C_{2403}|d|^2 .
\]
This proves the lemma.
\end{proof}

\begin{lemma}\label{lem:reduced-arcs}
For all $\zeta$ sufficiently close to $\zeta^0$, the number of
components of $\{f^\zeta>0\}$ on $C$ is bounded by a constant
depending on $q$.
\end{lemma}
\begin{proof}
Write $\vartheta$ for latitude, with $\vartheta=0$ at $C$.
Choose $l>0$ so small that $0\le\vartheta\le 2l$ lies in the
collar of \eqref{eq:reduced-Y} and the Dirichlet integral on
$0<\vartheta<l$ exceeds $\Lambda$ times the squared $L^2$ norm
for every nonzero function with zero trace at $\vartheta=l$.
Indeed for $\phi(l)=0$, Cauchy--Schwarz gives
\[
 \int_0^l|\phi|^2\cos\vartheta\,d\vartheta
 \le \frac{l^2}{2\cos l}\int_0^l|\phi'|^2\cos\vartheta\,d\vartheta
 \quad\text{for }\phi\in H^1(0,l).
\]
It suffices to take $\Lambda l^2<2\cos l$.
By Lemma~\ref{lem:reduced-min}, a fixed arc with positive conormal
derivative for $q$ retains this sign for $V^\zeta$ after shrinking
the neighbourhood and taking a smaller closed subarc.
Choose $l$ also so that $\partial_\theta q$ on
$\vartheta=l$ is nonzero as a function of $\theta$. Indeed
$\partial_\theta q$ is nonzero somewhere on $C$, since by
reflection the nonintegral degree forces both an open contact
arc and an open positivity arc.

Let $R_h$ denote rotation through $h$ about the $z$-axis. For small $h>0$ put $w_h=(V^\zeta\circ R_h-V^\zeta)/h$.
In the collar we have $-\Delta_S w_h=\Lambda w_h$, and
$w_h\partial_\nu w_h\le0$ on $C$ by \eqref{eq:reduced-sign}.
Every nodal domain of $w_h$ in $0<\vartheta<l$ is adjacent to
an interval of strict sign on $\vartheta=l$. Otherwise its
zero extension from the domain would have zero trace on that
circle. The argument of Lemma~\ref{lem:finite-arcs} would give a
Rayleigh quotient at most $\Lambda$, contrary to the choice of $l$.
Distinct domains meet distinct components of the nonzero set
on the inner circle. Indeed a closed subarc joining two points
of one such component has a connected strip of the same sign
on its collar side, by continuity.

On $\vartheta=l$ we have
\[
 w_h(\theta,l)=\int_0^1\partial_\theta V^\zeta(\theta+th,l)\,dt
 \quad\text{for }\theta\in\R .
\]
As $\zeta\to\zeta^0$ and $h\downarrow0$, interior regularity
therefore gives convergence to $\partial_\theta q$ in every
$C^j$ norm on that circle. The limit is a nonzero analytic function
and hence has finitely many zeros, each of finite order. Near
a zero of order $j$ its $j$th derivative is bounded away from
zero on a smaller interval. By Rolle's theorem $w_h(\cdot,l)$ has at most $j$ zeros on that interval for
$\zeta$ close to $\zeta^0$ and $h$ small. On the compact
complement of the intervals about the zeros, uniform convergence
excludes further zeros. The number of sign intervals on
$\vartheta=l$, and hence the number of nodal domains in the
collar, is therefore uniformly bounded. Now mark two points of
opposite successive signs on each of any finite collection of
positivity arcs, using the angular derivative of $f^\zeta$ as
in Lemma~\ref{lem:finite-arcs}, and take $h$ small enough to
preserve the signs. For $n$ chosen arcs the $2n$ marked points meet at least $n+1$
nodal domains by the same noninterlacing argument, since paths
in the collar are also paths in the disk. The uniform bound on
the number of domains therefore bounds $n$.
\end{proof}

\begin{lemma}\label{lem:reduced-def}
The function $m$ in \eqref{eq:reduced-m} is definable in
$\R_{\mathrm{an},\exp}$ on an open ball about $\zeta^0$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:reduced-min} and \eqref{eq:reduced-sign},
the traces $f^\zeta$ are positive on $\overline{J_0}$ and vanish on
a fixed open arc where $\partial_\nu V^\zeta>0$, after shrinking
the ball about $\zeta^0$. By Lemma~\ref{lem:reduced-arcs} their
zero sets are unions of uniformly bounded numbers of closed arcs
and isolated points. At each isolated zero of $f^\zeta$, continuity and
\eqref{eq:reduced-sign} give $\partial_\nu V^\zeta=0$.
Thus $V^\zeta=U_{f^\zeta}-Y_{\eta^\zeta}$ solves
$(-\Delta_S-\Lambda)V^\zeta=(\Delta_S+\Lambda)Y_{\eta^\zeta}$
in $S_+$, with zero trace on the nondegenerate contact arcs and
zero outward normal derivative on their complement in $C$. Only the endpoints of the nondegenerate arcs enter
the construction.

\paragraph{The functional and its first variations.}
For $v\in H^1(S_+)$,
$\eta\in\R^4$ and $F_\eta=(-\Delta_S-\Lambda)Y_\eta$ set
\begin{equation}\label{eq:reduced-lag}
 \begin{aligned}
 \mathcal J_\zeta(v,\eta)
  &=\tfrac12\mathcal E_\Lambda(v+Y_\eta)
                      -\eta\cdot(P\gamma v-\zeta)\\
  &=\tfrac12\mathcal E_\Lambda(v)+\int_{S_+}F_\eta v
        +\tfrac12\mathcal E_\Lambda(Y_\eta)+\eta\cdot\zeta .
 \end{aligned}
\end{equation}
Integration by parts gives the second line because
$\int_C a_\eta\gamma v=\eta\cdot P\gamma v$. By
\eqref{eq:reduced-Y}, all the $F_\eta$ vanish in the same collar.
Fix $\zeta$ and write $V=V^\zeta$, $\eta_0=\eta^\zeta$ and
$g=\partial_\nu V$. Then $V+Y_{\eta_0}=U_{f^\zeta}$,
$\gamma V=f^\zeta$ and $Pf^\zeta=\zeta$. Hence
$\mathcal J_\zeta(V,\eta_0)=m(\zeta)$. Since $U_{f^\zeta}$ solves
$(-\Delta_S-\Lambda)U_{f^\zeta}=0$ in $S_+$ and $\gamma Y_b=0$,
we obtain
\[
 D_\eta\mathcal J_\zeta(V,\eta_0)[b]
 =A(U_{f^\zeta},Y_b)-b\cdot(Pf^\zeta-\zeta)=0
 \quad\text{for }b\in\R^4 .
\]
For $D\in H^1(S_+)$, Green's identity gives
\[
 A(V,D)=-\int_{S_+}F_{\eta_0}D+\int_C g\,\gamma D,\qquad
 D_v\mathcal J_\zeta(V,\eta_0)[D]=\int_C g\,\gamma D .
\]
By \eqref{eq:reduced-sign}, $g\ge0$ and $gf^\zeta=0$ on $C$.
Thus this derivative vanishes whenever $\gamma D$ vanishes
on the Dirichlet arcs.

Consider any of the parameter domains constructed in the proof
of Proposition~\ref{prop:degrees} for which the half-annuli and
the displacements lie in a smaller collar disjoint from the
supports of all $F_b$. Fix an endpoint configuration with positive gaps and let $p$
collect the positions $d_J$ and scale ratios $t_J$ of
Proposition~\ref{prop:degrees}. For an increment $h$ in one
coordinate of $p$, let $\Phi_h$ be the map of $S_+$ carrying
the original configuration to the perturbed one as in that proof, and
put $V_h=V\circ\Phi_h^{-1}$.
The maps preserve $C$, so $\gamma V_h\ge0$. The $C^1$ bound
for $V$ gives $\|V_h-V\|_{L^2(S_+)}=O_p(|h|)$. Keeping the
multiplier fixed in \eqref{eq:reduced-lag} gives
\begin{equation}\label{eq:reduced-transport}
 \begin{aligned}
 \mathcal J_\zeta(V_h,\eta_0)-\mathcal J_\zeta(V,\eta_0)
 &=\int_C g\,\gamma V_h+\tfrac12\mathcal E_\Lambda(V_h-V)\\
 &\ge -\tfrac{\Lambda}{2}\|V_h-V\|_{L^2(S_+)}^2 .
 \end{aligned}
\end{equation}
In particular the variation is allowed to change $P\gamma V_h$.
After change of variables, the energy of $V_h$ is differentiable
in $h$ by differentiability of the metric coefficients in
$L^\infty$. The integral of $F_{\eta_0}V_h$ is constant since $\Phi_h$ is
the identity on the support of $F_{\eta_0}$. The lower bound in
\eqref{eq:reduced-transport} is $O_p(|h|^2)$ for both
signs of $h$, so $\mathcal J_\zeta(V_h,\eta_0)$ has derivative
zero at $h=0$. Since $F_{\eta_0}=0$ on the half-annuli, replacing
$V_h$ there by the stationary extensions of its end traces changes
$\mathcal J_\zeta$ by $O_p(|h|^2)$, as proved after
\eqref{eq:finite-stat}. Thus stationarity in $p$ holds at each
actual configuration. The constants in the remainder estimates
may depend on the positive gaps of that configuration.

\paragraph{Finitely many parameter domains.}
We explain why the construction in Proposition~\ref{prop:degrees}
covers the endpoint configurations by finitely many parameter
domains, including configurations with arbitrarily small gaps.
Choose a cut strictly inside $J_0$. Since $f^\zeta>0$ on
$\overline{J_0}$, all endpoints lie in a fixed compact subinterval
of the resulting open interval of length $2\pi$. Fix the number
$k$ of endpoints and the successive boundary conditions. Write
$\alpha_1<\cdots<\alpha_k$ for their angles. Retain
$r_j^*=\alpha_j$ and adjoin the coordinates
\[
 r_j^{[a,b]}=\frac{\alpha_j-\alpha_a}{\alpha_b-\alpha_a}
 \quad\text{for }1\le a\le j\le b\le k,\quad a<b .
\]
Let $K$ be the closure of the tuples so obtained from actual
configurations. It is compact since there are finitely many
coordinates and all the added coordinates belong to $[0,1]$.

Fix $\kappa\in K$. At the root $*$ use the limiting angles
$r_j^*(\kappa)$. At each node $\mathcal P$, the maximal
consecutive groups with equal $r_j^{\mathcal P}(\kappa)$ form
its children. A singleton is a leaf. For a nonsingleton child
$J=[c,d]$ continue with the coordinates $r_j^{[c,d]}(\kappa)$
recorded in $K$, even when the limiting angles coincide.
In particular, if all the angles coincide at $\kappa$, the
root has a single child $[1,k]$ distinct from the root.
The first and last normalized coordinates of each nonsingleton
child are zero and one, so its own children have strictly shorter
lists. This gives the finite tree of Proposition~\ref{prop:degrees}. Keep this tree fixed in a
neighbourhood of $\kappa$. For a child $J=[c,d]$ of $\mathcal P$ use
\[
 d_J=r_c^{\mathcal P},\qquad t_J=r_d^{\mathcal P}-r_c^{\mathcal P}\quad\text{if }c<d ,
\]
and use only $d_J=r_c^{\mathcal P}$ if $c=d$. These are continuous coordinate
functions on $K$. Every $t_J$ vanishes at $\kappa$ and is positive
on actual configurations. For such configurations
$r_j^{\mathcal P}=d_J+t_Jr_j^J$ whenever $c\le j\le d$ and $c<d$.
Recursion therefore recovers the actual angles exactly.

Choose $\epsilon$ and the supports of the initial identifications
small enough that their displacements and all the removed
half-disks lie in the smaller collar used above. All later
pieces are contained in these half-disks. By the separation proved before \eqref{eq:finite-circle}, we
may vary the $d_J$ and $t_J$ independently in a box about their
limiting values subject to $t_J>0$. The coordinate map on $K$
is continuous and all $t_J$ are positive at actual configurations.
Hence after any shrinking of the box about its centre, the
resulting open domain still represents every actual configuration
in a sufficiently small relative neighbourhood of $\kappa$.

\paragraph{Critical values.}
Fix a box and use the Hilbert space $H$ and operator
$L=L(p,\Lambda)$ from the proof of Proposition~\ref{prop:degrees}.
After stationary extension across the intervening half-annuli,
the second line of \eqref{eq:reduced-lag} becomes
\begin{equation}\label{eq:reduced-H}
 \tfrac12\langle Lw,w\rangle_H+\langle b_\eta,w\rangle_H
      +\tfrac12\mathcal E_\Lambda(Y_\eta)+\eta\cdot\zeta
      \quad\text{for }w\in H .
\end{equation}
Here $b_\eta\in H$ represents integration against $F_\eta$ on
the initial piece. It is linear in $\eta$ and independent of
$p$ because the identifications are the identity on the support
of $F_\eta$. For the vector $w$ representing $V^\zeta$, the first
variations above give $Lw+b_{\eta^\zeta}=0$ and stationarity of
\eqref{eq:reduced-H} in $p$ and $\eta$. Indeed, every test
vector in $H$ can be joined across the half-annuli by stationary
extension, with zero trace on the Dirichlet arcs. The derivatives
in $p$ include the full dependence of \eqref{eq:finite-extra}
on the radii.

For each nonsingleton child $J$, replace the three functions
of the radius ratio $s=2t_J/\epsilon$ in \eqref{eq:finite-extra}
by a triple $\omega_J$ of independent real variables. Write
$\omega$ for the collection of these triples.
By Lemma~\ref{lem:finite-annulus} and the fixed-domain construction,
the operator $\widehat L(p,\omega)$ so obtained is analytic
in operator norm near $(p_0,0)$, where $p_0$ is the parameter
at $\kappa$. Put $L_0=\widehat L(p_0,0)$, $N=\ker L_0$, and let
$\Pi$ be orthogonal projection onto $N^\perp$. As in the proof
of Proposition~\ref{prop:degrees}, $L_0$ is self-adjoint and
Fredholm. Thus $N$ has finite dimension and
$B_0=\Pi L_0|_{N^\perp}$ is an isomorphism of $N^\perp$.
For $\widehat B=\Pi\widehat L|_{N^\perp}$ take a closed box
about $(p_0,0)$ so small that
$\|B_0^{-1}(\widehat B-B_0)\|<1/2$ on a neighbourhood of the box.
The Neumann series gives an analytic inverse there.

For $\xi\in N$ define
\[
 \widehat w=\xi-\widehat B^{-1}\Pi(\widehat L\xi+b_\eta).
\]
This is the unique vector with $(I-\Pi)\widehat w=\xi$ and
$\Pi(\widehat L\widehat w+b_\eta)=0$. Substitute $\widehat w$
and $\widehat L$ in \eqref{eq:reduced-H} and denote the scalar
value by $\widehat G(p,\omega,\xi,\eta,\zeta)$. In a fixed basis
of $N$ it is a polynomial of degree at most two in $(\xi,\eta,\zeta)$.
Indeed $\widehat w$ is linear in $(\xi,\eta)$, and each scalar
coefficient is obtained by continuous bilinear operations on
analytic maps. These finitely many coefficients are analytic
on a neighbourhood of the closed box.

Let $\omega(p)$ be given by \eqref{eq:finite-extra} with
$s=2t_J/\epsilon$ for each $J$. All three entries tend to zero
as $t_J\downarrow0$. Shrink the open box in $p$ about $p_0$ and intersect it with
$0<t_J<\epsilon/4$ for all nonsingleton children, so that
$(p,\omega(p))$ lies in the interior of the closed box whenever
all $t_J>0$. It follows that
\[
 G(p,\xi,\eta,\zeta)=\widehat G(p,\omega(p),\xi,\eta,\zeta)
\]
is definable by restriction of the scalar coefficients followed
by composition. It is analytic on this open domain, and its
first derivatives there are definable as well. For the vector $w$ representing $V^\zeta$, take
$\xi=(I-\Pi)w$ and $\eta=\eta^\zeta$. After inserting $\omega(p)$,
the equation $Lw+b_\eta=0$ and uniqueness in the projected
equation give $\widehat w=w$. Differentiate $G$ in $(p,\xi,\eta)$
at fixed $\zeta$. Each derivative of $\widehat w$ pairs with
$Lw+b_\eta=0$. The remaining terms are the derivatives of
\eqref{eq:reduced-H} in $p$ and $\eta$ at fixed $w$, which
vanish by stationarity. Thus
\begin{equation}\label{eq:reduced-critical}
 G(p,\xi,\eta,\zeta)=m(\zeta),\qquad
 D_{(p,\xi,\eta)}G(p,\xi,\eta,\zeta)=0
 \quad\text{at the parameters of }V^\zeta .
\end{equation}
In particular the derivative here is taken after inserting
$\omega(p)$, at positive gaps.

Choose a finite subcover of $K$ by the relative neighbourhoods
obtained after these shrinkings. By Lemma~\ref{lem:reduced-arcs}
there are only finitely many choices of $k$ and the successive
conditions. For each of the resulting functions $G$, project
the set given by $y=G(p,\xi,\eta,\zeta)$ and
$D_{(p,\xi,\eta)}G=0$ onto $(\zeta,y)$. Let $\mathcal S$ be the
union of these projections over the full open parameter domains,
restricted to $\zeta$ in the ball under consideration.
This construction does not require the set of actual endpoint
configurations to be definable. Since $G$ and its derivatives
are definable on the full open domain, each projection is
definable, and so is their finite union $\mathcal S$. By \eqref{eq:reduced-critical}, the graph
of $m$ lies in $\mathcal S$.

Fix $\zeta$ in the ball. For each $G$ the function
$(p,\xi,\eta)\mapsto G(p,\xi,\eta,\zeta)$ is analytic on its
open domain. Its critical values have Lebesgue measure zero by
Sard's theorem \cite{Sard42}. The fibre
$\mathcal S_\zeta=\{y:(\zeta,y)\in\mathcal S\}$ is a finite
union of these null sets. Since it is definable, it is finite
by \cite[Corollary~5.13]{DMM94}.
Cylindrical cell decomposition with $y$ last
\cite[Chapter 3]{vdD98} partitions the ball into finitely many
connected cells. Over each such cell only graphs can occur in
$\mathcal S$, since a strip would give an infinite fibre. The
values are thus given by strictly ordered continuous definable
functions on the cell.
By Lemma~\ref{lem:reduced-min}, $m$ is continuous. At each point
of a cell, the strict separation of the finitely many values
forces the index of $m$ in their ordering to be locally constant
on that cell. By connectedness the index is constant, proving
definability of $m$ on the ball.
\end{proof}

Colombo, Spolaor and Velichkov \cite{CSVpar} proved a constrained
\L{}ojasiewicz inequality for the spherical thin obstacle energy
at even integer homogeneities. For $3<\lambda<4$ we estimate
the gradient of the minimum $m$ in \eqref{eq:reduced-m} in terms
of the forcing on the hemisphere.

Let $u\in H^1(S_+)$ have continuous trace $g=\gamma u$. For
$R\in L^2(S_+)$ and $k\in C(C)$ consider the conditions
\begin{equation}\label{eq:reduced-forcing}
 \begin{gathered}
 A(u,v)=\int_{S_+}Rv+\int_C k\,\gamma v
        \quad\text{for } v\in H^1(S_+),\\
 g\ge0,\qquad k\ge0,\qquad gk=0
        \quad\text{on } C .
 \end{gathered}
\end{equation}
Write $\zeta=Pg$. We use the Euclidean norm for the gradient
of $m$.

\begin{proposition}\label{prop:angular-gradient}
There are $\rho>0$ and $\epsilon>0$ such that every solution
$u$ of \eqref{eq:reduced-forcing} with $\|g-f^0\|_{C(C)}<\rho$
satisfies, for $\zeta=Pg$,
\begin{equation}\label{eq:gradient-transfer}
 \begin{aligned}
 |m(\zeta)-\tfrac12\mathcal E_\Lambda(u)|
          &\le C_{2404}\|R\|_{L^2(S_+)}^2,\\
 |\nabla m(\zeta)|&\le C_{2405}\|R\|_{L^2(S_+)} .
 \end{aligned}
\end{equation}
There is an increasing concave function
$\varphi:[0,\epsilon)\to[0,\infty)$, continuous at zero and
$C^1$ on $(0,\epsilon)$, such that $\varphi(0)=0$,
$\lim_{s\downarrow0}s\varphi'(s)=0$ and
\begin{equation}\label{eq:gradient-KL}
 \varphi'(m(\zeta))|\nabla m(\zeta)|\ge1
       \quad\text{for }0<m(\zeta)<\epsilon
       \text{ and }|\zeta-\zeta^0|<\rho .
\end{equation}
\end{proposition}
\begin{proof}
First choose $\rho$ small enough that $g>0$ on $\overline{J_0}$
and $Pg$ lies in the ball of Lemma~\ref{lem:reduced-def}.
By Parseval, $|P(g-f^0)|\le\|g-f^0\|_{C(C)}$.
Set $w=u-U_g\in H^1_0(S_+)$. By \eqref{eq:reduced-forcing},
$(-\Delta_S-\Lambda)w=R$ in $S_+$. Since $\Lambda$ lies outside
the Dirichlet spectrum, we obtain
$\|w\|_{H^1(S_+)}\le C_{2406}\|R\|_{L^2(S_+)}$. Moreover,
$A(w,U_h)=0$ for every $h\in H^{1/2}(C)$, so
\eqref{eq:reduced-forcing} yields
\begin{equation}\label{eq:reduced-test}
 B(g,h)=\int_{S_+}R U_h+\int_C k h
      \quad\text{for }h\in H^{1/2}(C).
\end{equation}
Take $h=g-f^\zeta$. Since $g\in\mathcal K$ and $Ph=0$,
testing \eqref{eq:reduced-VI} with $g$ gives $B(f^\zeta,h)\ge0$. Also
$kh=-kf^\zeta\le0$ on $C$. Hence by
\eqref{eq:reduced-coercive} and \eqref{eq:reduced-test},
\[
 c_1\|h\|_{H^{1/2}(C)}^2\le B(h,h)\le B(g,h)
   \le C_{2407}\|R\|_{L^2(S_+)}\|h\|_{H^{1/2}(C)} .
\]
In particular
\[
 0\le B(g,g)-2m(\zeta)=2B(g,h)-B(h,h)
                  \le C_{2408}\|R\|_{L^2(S_+)}^2 .
\]
Since $\mathcal E_\Lambda(u)=B(g,g)+A(w,w)$, the first estimate
in \eqref{eq:gradient-transfer} follows. On $J_0$ we have $k=0$.
Consequently the formula for the multiplier in the proof of
Lemma~\ref{lem:reduced-min} and \eqref{eq:reduced-test} give
\[
 \nabla m(\zeta)\cdot b
   =B(f^\zeta,Tb)=\int_{S_+}R U_{Tb}-B(h,Tb)
       \quad\text{for } b\in\R^4 .
\]
The $H^{1/2}(C)$ bound for $h$ and boundedness of $b\mapsto Tb$
and $Tb\mapsto U_{Tb}$ give the second estimate in
\eqref{eq:gradient-transfer} upon taking the supremum over $|b|=1$.

We adapt the proof of Kurdyka's gradient inequality
\cite[Theorem~1]{Kurdyka98} to obtain \eqref{eq:gradient-KL}
with a concave function $\varphi$. Take a closed ball
$D$ about $\zeta^0$ inside the definability neighbourhood and
decrease $\rho$ so that both $\zeta$ in \eqref{eq:gradient-KL}
and $Pg$ in \eqref{eq:gradient-transfer} belong to $D$.
The gradient is definable by \cite[Lemma 3]{Kurdyka98}.
The set of values taken by $m$ on
$\{\zeta\in D:\nabla m(\zeta)=0\}$ is definable and finite.
Indeed, if infinite, it contains an open interval. For each value
$s$ in that interval take the lexicographically first critical point
$\zeta(s)$ of value $s$ in $D$. This point exists by compactness
and is definable by successive minimization of its four coordinates.
On some open subinterval the curve is $C^1$ by
\cite[Lemma 2]{Kurdyka98}. Differentiating $m(\zeta(s))=s$
would then give $0=1$. Thus one can choose $\epsilon>0$ so that
every $s\in(0,\epsilon)$ is a regular value in $D$. If $m$ takes only
nonpositive values on $D$, take $\varphi(s)=s$. Otherwise
$m(\zeta^0)=0$ and connectedness allow us to choose $\epsilon$
so that each such $s$ is attained in $D$.

In the latter case put
\[
 a(s)=\min\{|\nabla m(\zeta)|:\zeta\in D,\ m(\zeta)=s\}
             \quad\text{for }0<s<\epsilon .
\]
This positive function is definable. As above choose the
lexicographically first minimizer $\zeta(s)$. By
\cite[Lemma 2]{Kurdyka98} we can decrease $\epsilon$ so that
each coordinate of $\zeta(s)$ is $C^1$ and monotone.
The length is bounded by the sum of the variations of the four
bounded monotone coordinates. Differentiating $m(\zeta(s))=s$
gives $1/a(s)\le|\zeta'(s)|$, so $1/a$ is integrable at zero. After a further
decrease of $\epsilon$, $1/a$ is continuous and monotone.
If $1/a$ is nonincreasing, take $b=1/a$. Otherwise, fix
$s_0\in(0,\epsilon)$, decrease $\epsilon$ to $s_0$ and put
$b(s)=1/a(s_0)$ for $0<s<\epsilon$. In either case $b$ is a
positive continuous nonincreasing integrable majorant of $1/a$. Then
$\varphi(s)=\int_0^s b(\sigma)\,d\sigma$ satisfies
\eqref{eq:gradient-KL}, and concavity gives
$0\le s\varphi'(s)\le\varphi(s)$.
\end{proof}

For a compact family of equatorial traces of nonzero even
$\lambda$-homogeneous solutions of \eqref{eq:signorini} in $\R^3$
with thin plane $\{z=0\}$, the estimates in
Proposition~\ref{prop:angular-gradient} hold near the family with common
constants and a common function $\varphi$. Indeed, take a finite
subcover of the trace neighbourhoods, reduce $\epsilon$ to the
smallest of the corresponding values, and sum their functions
$\varphi$. All the neighbourhoods use the same $P$ and the same infimum
in \eqref{eq:reduced-m} at the fixed degree.

\subsection{Convergence after division by the homogeneous power}
\label{sec:length}

We apply Proposition~\ref{prop:angular-gradient} to spherical
slices of three-dimensional solutions of \eqref{eq:signorini}.
Kurdyka \cite[Theorem~2]{Kurdyka98} uses a gradient inequality
to bound the length of gradient trajectories. Here we estimate
the sum of the distances between successive normalized traces
at dyadic scales. We correct the frequency to account for the error
between the solutions at successive scales.

Fix $p=(x_0,t)\in\mathcal B_3$ on a piece of Corollary~\ref{cor:transfer}
with $\dim \widehat T_p=4$, where $\widehat T_p$ is defined in
Section~\ref{sec:two-dimensional-reduction}. Write
$w_p=U_p-P_{3,p}$, $\lambda=\lambda_3(p)\in(3,4)$ and
$\Lambda=\lambda(\lambda+1)$. Since $U_p=u^t(x_0+\cdot)$ solves
\eqref{eq:obstacle} in $B_1-x_0$ and $\Delta P_{3,p}=1$ by
\eqref{eq:odd-square}, we have $-\Delta w_p=\ind_{K_p}$ there.
Use coordinates $(Y,Z)\in \widehat T_p\times \widehat T_p^\perp$, identifying
$\widehat T_p^\perp$ with $\R^3$ and its last coordinate with the normal
coordinate $z$ to $L_p$. For $s>0$ put
$B_s^+=B_s^3\cap\{z>0\}$ and $S_+=\partial B_1^3\cap\{z>0\}$.
Use $\|\cdot\|_2$ for the norm on $L^2(S_+)$.
For all large integers $i$ let
\[
 r_i=2^{-i},\qquad V_i(Z)=W_{8r_i}(r_iZ)
       \quad\text{for } Z\in B_{16}^3 ,
\]
where $W_r$ is the even solution of \eqref{eq:signorini} in
$B_{2r}^3$ with thin plane $\{z=0\}$ and boundary values
$F_r(Z)=\int_{B_r^4}\eta_r(Y)V_{p,4r}(Y,Z)\,dY$ on $\partial B_{2r}^3$.
Here $\eta_r$ is the averaging kernel used in the proof of
\eqref{eq:profile3-disk}, and $V=V_{p,4r}$ is the even solution
of \eqref{eq:signorini} in $B_{16r}$ with thin plane $L_p$
chosen in \eqref{eq:mixed-replacement}.
The definition of $\widehat T_p$ and the submean inequality
for squared tangential derivatives give
$\sup_{B_{3r}}|\nabla_Y V|=O(r^{\omega-1})$. Here $\omega>4$
and the replacement error in \eqref{eq:mixed-replacement} is
$O(r^{\lambda_0+1})$ with $\lambda_0>3$. Thus the averaging
and comparison in the proof of \eqref{eq:profile3-disk} give
the error $O(r^4)$ throughout $3<\lambda<4$.

Put $H_i=\|V_i|_{S_+}\|_2$ and $\alpha=(4-\lambda)/2$. Then
\begin{equation}\label{eq:length-height}
 C_{2451}^{-1}H_p(r_i)\le H_i\le C_{2451}H_p(r_i),
 \qquad r_i^4/H_i\le C_{2452}r_i^\alpha .
\end{equation}
Indeed, by \eqref{eq:mixed-compact}, every subsequence of
$w_p(r_i\,\cdot)/H_p(r_i)$ has a further subsequence converging
to a nonzero $\lambda$-homogeneous solution $Q$ of
\eqref{eq:signorini} in $\R^7$ with thin plane $L_p$, invariant
along $\widehat T_p$. Its odd part vanishes by Lemma~\ref{lem:early-odd}
and \eqref{eq:odd-low-growth}. Testing $\Delta Q$ against
$\chi(Y)\psi(Z)$ with $\chi\in C_c^\infty(\widehat T_p)$ nonnegative
of integral one and $\psi\in C_c^\infty(\widehat T_p^\perp)$ shows that
$Q(0,\cdot)$ solves \eqref{eq:signorini} in $\R^3$ with thin
plane $\{z=0\}$. By
\eqref{eq:odd-low-growth} with $\delta=\alpha$,
$r_i^4/H_p(r_i)=o(r_i^\alpha)$. Thus \eqref{eq:profile3-disk}
gives, along this subsequence,
\[
 V_i/H_p(r_i)\to Q(0,\cdot)
       \quad\text{uniformly on }\overline{B_{12}^3},\qquad
 H_i/H_p(r_i)\to\|Q(0,\cdot)\|_2>0 .
\]
The strict inequality follows from homogeneity, evenness and
invariance along $\widehat T_p$. Since we started with an arbitrary
subsequence, this proves \eqref{eq:length-height}.
For large $i$, $H_i>0$ by \eqref{eq:length-height}. Thus
$U_i=V_i/H_i$ is an even solution of \eqref{eq:signorini} in
$B_{16}^3$ with thin plane $\{z=0\}$. The sequence is
precompact in $C^1(\overline{B_8^+})$ by the one-sided estimates
of \cite{AC06}, with all limits homogeneous of degree $\lambda$
and of norm one on $S_+$.

For $1/8\le s\le4$ define
\begin{equation}\label{eq:length-frequency}
 B_i(s)=\|U_i(s\,\cdot)\|_2,\qquad
 z_i(s)=\frac{U_i(s\,\cdot)}{B_i(s)},\qquad
 N_i(s)=\frac{\int_{B_s^+}|\nabla U_i|^2}{s B_i(s)^2}.
\end{equation}
Every subsequential $C^1$ limit $U$ of $U_i$ satisfies
$\|U(s\,\cdot)\|_{L^2(S_+)}=s^\lambda$ and has frequency $\lambda$.
Since $s^\lambda$ is bounded below by a positive constant on
$[1/8,4]$, precompactness gives $B_i(s)\to s^\lambda$ and
$N_i(s)\to\lambda$ uniformly on this interval. Write $n_i=N_i(1)$. By the proof of
\eqref{eq:window-almgren}, applied to the even extension in three
variables and dividing both integrals by two, we have
\begin{equation}\label{eq:length-almgren}
 s(\log B_i)'(s)=N_i(s),\qquad
 sN_i'(s)=2\|s z_i'(s)\|_2^2
 \quad\text{for a.e. }1/8<s<4 .
\end{equation}
Both $B_i$ and $N_i$ are absolutely continuous on this interval.

\begin{lemma}\label{lem:length-dyadic}
For some $A>0$ the numbers
$e_i=n_i-\lambda+A r_i^\alpha$ decrease to zero and
$e_i-e_{i+1}\ge r_i^\alpha$ for all large $i$. Put
$d_i=e_{i-2}-e_{i+2}$. Then
\begin{align}
 \sup_{1/4\le s\le4}|N_i(s)-n_i|
  +\int_{1/4}^4\|s z_i'(s)\|_2^2\,\frac{ds}{s}
   &\le C_{2453}d_i , \label{eq:length-window}\\
 \|z_{i+1}(1)-z_i(1)\|_2
   &\le C_{2454}\sqrt{d_i}, \label{eq:length-change}\\
 \left|\log\frac{H_{i+1}}{2^{-\lambda}H_i}\right|
   &\le C_{2455}(e_i+d_i). \label{eq:length-log}
\end{align}
\end{lemma}
\begin{proof}
From \eqref{eq:profile3-disk} at $Y=0$ we have
$\|V_{i+1}-V_i(\cdot/2)\|_{L^\infty(B_8^3)}\le C_{2456}r_i^4$.
Both functions solve \eqref{eq:signorini} in $B_8^3$ with
thin plane $\{z=0\}$. Applying \eqref{eq:mixed-cacc} to their
difference with a cutoff equal to one on $B_6^3$ gives the same
bound in $H^1(B_6^3)$ with a different constant. Divide both
functions by $H_i$.
By \eqref{eq:length-height} their distance is at most
$C_{2457}r_i^\alpha$ in both norms on the smaller ball.
For $1/4\le s\le4$ the norm $B_i(s/2)$ is uniformly bounded
below since $s/2\in[1/8,2]$. The same holds for
$H_{i+1}B_{i+1}(s)/H_i$ by the uniform error bound.
Multiplication by $H_{i+1}/H_i$ leaves both the frequency and
the normalized trace of $U_{i+1}$ unchanged. Comparing the quotients in
\eqref{eq:length-frequency} therefore gives
\begin{equation}\label{eq:length-glue}
 \begin{aligned}
 &|N_{i+1}(s)-N_i(s/2)|+\|z_{i+1}(s)-z_i(s/2)\|_2\\
 &\hspace{12mm}
  +\left|\log\frac{H_{i+1}B_{i+1}(s)}{H_iB_i(s/2)}\right|
 \le C_{2458}r_i^\alpha
 \quad\text{for }1/4\le s\le4 .
 \end{aligned}
\end{equation}
In particular $n_{i+1}\le n_i+C_{2458}r_i^\alpha$ by
\eqref{eq:length-almgren}. Choose $A$ with
$A(1-2^{-\alpha})\ge1+C_{2458}$. This proves the assertions
about $e_i$, since $n_i\to\lambda$.

Applying \eqref{eq:length-glue} twice at each end of $[1/4,4]$
gives
\[
 |N_i(4)-n_{i-2}|+|N_i(1/4)-n_{i+2}|
       \le C_{2459}r_{i-2}^{\alpha}.
\]
Since $r_{i-2}^\alpha\le d_i$, integration of
\eqref{eq:length-almgren} yields \eqref{eq:length-window}.
The Cauchy--Schwarz inequality on $[1/2,1]$ and
\eqref{eq:length-glue} at $s=1$ give \eqref{eq:length-change}.
Finally, by \eqref{eq:length-glue} at $s=1$ and
\eqref{eq:length-almgren},
\[
 \log\frac{H_{i+1}}{2^{-\lambda}H_i}
 =-\int_{1/2}^1(N_i(s)-\lambda)\,\frac{ds}{s}
     +O(r_i^\alpha).
\]
Since $|n_i-\lambda|\le e_i+A r_i^\alpha$ and
$r_i^\alpha\le d_i$, \eqref{eq:length-window} gives
\eqref{eq:length-log}.
\end{proof}

We use $m$ and $P$ from \eqref{eq:reduced-m} at the fixed
degree $\lambda$, with $C=\partial S_+$. For $s\in[3/4,5/4]$
let $g_i(s)=z_i(s)|_C$. All limits of the functions $z_i(s)$
as $i\to\infty$, allowing $s$ to vary in this interval, belong
to the compact family of restrictions to $S_+$ of the limits
of $U_i$. This follows from homogeneity and the normalization.
Hence Proposition~\ref{prop:angular-gradient} applies in a
neighbourhood of the traces of this family with common constants
and a common function $\varphi$.

\begin{lemma}\label{lem:length-slice}
For every sufficiently large $i$ there is $s_i\in[3/4,5/4]$
such that
\begin{equation}\label{eq:length-slice}
 \begin{aligned}
 \left|m(Pg_i(s_i))-\tfrac{2\lambda+1}{2}e_i\right|
    &\le C_{2460}(d_i+e_i^2),\\
 |\nabla m(Pg_i(s_i))|&\le C_{2461}(\sqrt{d_i}+e_i).
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Write $\mathcal R=Z\cdot\nabla_Z$ and
$D_i=(\mathcal R-n_i)U_i$. Since
\[
 D_i(s\,\cdot)=B_i(s)
 \big(s z_i'(s)+(N_i(s)-n_i)z_i(s)\big)
 \quad\text{for a.e. }1/4<s<4 ,
\]
\eqref{eq:length-window} and the boundedness of $B_i$ give
$\|D_i\|_{L^2(B_4^3\setminus B_{1/4}^3)}
       \le C_{2462}\sqrt{d_i}$. Here we used evenness and
$d_i\to0$. For $h$ near zero the functions
$e^{-n_i h}U_i(e^h\,\cdot)$ solve \eqref{eq:signorini}
in $B_4^3$ with thin plane $\{z=0\}$, since both the dilation
and the positive factor preserve the Signorini conditions. By one-sided $C^1$ regularity, their difference quotients at
$h=0$ converge to $D_i$ in $L^2(B_4^3\setminus B_{1/4}^3)$.
Apply \eqref{eq:mixed-cacc} to the quotients with a cutoff
supported in this annulus and equal to one on
$B_2^3\setminus B_{1/2}^3$. The quotients are then bounded in $H^1$
on the smaller annulus. Their $L^2$ convergence identifies every
weak $H^1$ limit with $D_i$. Weak lower semicontinuity and
the preceding $L^2$ bound for $D_i$ give
\begin{equation}\label{eq:length-radial}
 \|D_i\|_{H^1(B_2^3\setminus B_{1/2}^3)}
          \le C_{2463}\sqrt{d_i}.
\end{equation}

For almost every $1/2<s<2$ the function $u=z_i(s)$ satisfies
\eqref{eq:reduced-forcing} with
\begin{equation}\label{eq:length-residual}
 \begin{aligned}
 R&=\frac{[(\mathcal R+n_i+1)D_i](s\,\cdot)}{B_i(s)}
            +(n_i(n_i+1)-\Lambda)z_i(s),\\
 k&=-\frac{s}{B_i(s)}\,\partial_z U_i(s\,\cdot)\big|_C .
 \end{aligned}
\end{equation}
To verify the weak equation, put $F(s)=U_i(s\,\cdot)$.
By \eqref{eq:length-radial} the function
$s^2 F'(s)=s(D_i(s\,\cdot)+n_i F(s))$ belongs to
$H^1((1/2,2);L^2(S_+))$. Test the harmonic equation in the
upper half-annulus with $\psi(s)v(\theta)$ for
$\psi\in C^\infty_c((1/2,2))$ and $v\in C^\infty(\overline{S_+})$.
Integration by parts up to the flat boundary is justified by the
one-sided $C^1$ regularity. In polar coordinates this gives
\[
 \int_{1/2}^2\!\int_{S_+}
   \big(s^2 F'\psi' v+\psi\nabla_S F\cdot\nabla_S v\big)\,ds
 =-\int_{1/2}^2\!\int_C s\psi\,\partial_z U_i(s\,\cdot)\,v\,ds .
\]
Integrate the first term by parts in $s$ and use
\[
 (s^2 F')'=\big[(\mathcal R+n_i+1)D_i\big](s\,\cdot)
                   +n_i(n_i+1)F(s).
\]
A countable dense set of angular tests gives the resulting
identity for every $v\in H^1(S_+)$ at almost every radius.
Dividing by $B_i(s)$ and subtracting the term with $\Lambda$
proves \eqref{eq:length-residual}.
The continuous conormal $k$ and the trace satisfy the signs and
complementarity in \eqref{eq:reduced-forcing} by the Signorini
conditions on $U_i$.

At almost every such radius the radial first variation used in
\eqref{eq:window-almgren} gives
\[
 s\int_{\partial B_s^3\cap\{z>0\}}|\nabla U_i|^2
 =\int_{B_s^+}|\nabla U_i|^2
      +2s\int_{\partial B_s^3\cap\{z>0\}}|\partial_s U_i|^2 .
\]
Divide by $s B_i(s)^2$ and split the gradient into its radial
and spherical components. Since
$\mathcal R U_i(s\,\cdot)/B_i(s)=N_i(s)z_i(s)+s z_i'(s)$
and $\langle z_i(s),z_i'(s)\rangle_{L^2(S_+)}=0$, we obtain
\begin{equation}\label{eq:length-energy}
 \mathcal E_\Lambda(z_i(s))
    =N_i(s)(N_i(s)+1)-\Lambda+\|s z_i'(s)\|_2^2 .
\end{equation}
By \eqref{eq:length-window}, \eqref{eq:length-radial} and
polar integration, the sum of the squares of the two norms
below has integral $O(d_i)$ on $[3/4,5/4]$. Averaging on
this fixed interval gives a radius $s_i$ where both
\eqref{eq:length-residual} and \eqref{eq:length-energy} hold and
\[
 \|s_i z_i'(s_i)\|_2+
 \|[(\mathcal R+n_i+1)D_i](s_i\,\cdot)\|_2
             \le C_{2464}\sqrt{d_i}.
\]
In view of $r_i^\alpha\le d_i$ we have
$N_i(s_i)-\lambda=e_i+O(d_i)$ and $n_i-\lambda=e_i+O(d_i)$.
As $B_i(s_i)$ stays bounded below, it follows that
\[
 \|R\|_2\le C_{2465}(\sqrt{d_i}+e_i),\qquad
 \mathcal E_\Lambda(z_i(s_i))=(2\lambda+1)e_i+O(d_i+e_i^2).
\]
Applying \eqref{eq:gradient-transfer} at this radius proves
\eqref{eq:length-slice}.
\end{proof}

\begin{proposition}\label{prop:length}
Let $p\in\mathcal B_3$ lie on a piece of Corollary~\ref{cor:transfer}
with $\dim \widehat T_p=4$, and put $w_p=U_p-P_{3,p}$. There is a
nonzero $\lambda_3(p)$-homogeneous solution $Q_p$ of
\eqref{eq:signorini} in $\R^7$ with thin plane $L_p$, even
across $L_p$ and invariant under translation
along $\widehat T_p$, such that
\begin{equation}\label{eq:length-limit}
 r^{-\lambda_3(p)}w_p(r\,\cdot)\to Q_p
 \quad\text{locally uniformly and strongly in } H^1_{\rm loc}(\R^7)
 \text{ as }r\downarrow0 .
\end{equation}
\end{proposition}
\begin{proof}
We first show that
\begin{equation}\label{eq:length-sum}
 \sum_{i\ge i_0}(\sqrt{d_i}+e_i)<\infty
\end{equation}
for $i_0$ large enough. Put $a=(2\lambda+1)/2$, and fix
$0<\theta<1$ with $C_{2460}\theta<a/4$. For indices with
$d_i\ge\theta e_i$ we have $e_{i-2}\le(1+\theta^{-1})d_i$.
Consequently
\begin{equation}\label{eq:length-large}
 \sqrt{d_i}\le2\sqrt{1+\theta^{-1}}\,
       (\sqrt{e_{i-2}}-\sqrt{e_{i+2}}),
 \qquad e_i\le\theta^{-1}d_i .
\end{equation}

For the remaining indices put $m_i=m(Pg_i(s_i))$ and
$c_2=a/(2(1+\theta))$. By \eqref{eq:length-slice}, for large $i$
we have
\[
 m_i\ge(a/2)e_i\ge c_2 e_{i-2}>0,\qquad m_i\to0 ,
\]
where $e_{i-2}\le e_i+d_i$ gives the second inequality.
Since $\varphi'$ is nonincreasing, \eqref{eq:gradient-KL}
and \eqref{eq:length-slice} imply
\[
 1\le C_{2461}\varphi'(c_2 e_{i-2})(\sqrt{d_i}+e_i).
\]
By concavity and $0\le e_i\le e_{i-2}$,
\[
 0\le e_i\varphi'(c_2e_{i-2})
 \le \varphi(c_2e_{i-2})/c_2\to0 .
\]
Thus for large $i$ we obtain
$1\le 2C_{2461}\varphi'(c_2 e_{i-2})\sqrt{d_i}$.
Multiplication by $\sqrt{d_i}$ and concavity yield
\begin{equation}\label{eq:length-small}
 \sqrt{d_i}\le\frac{2C_{2461}}{c_2}
       \big(\varphi(c_2 e_{i-2})-\varphi(c_2 e_{i+2})\big).
\end{equation}
Multiplying instead by $e_i$ and using
$s\varphi'(s)\le\varphi(s)$ gives
\[
 e_i\le\frac{2C_{2461}}{c_2}\varphi(c_2 e_{i-2})\sqrt{d_i}.
\]
Both differences on the right of \eqref{eq:length-large} and
\eqref{eq:length-small} are nonnegative. We may therefore
bound either partial sum of differences by the sum over all
large indices, which telescopes in each residue class modulo
four. This gives $\sum_i\sqrt{d_i}<\infty$. Since $\sum_i d_i$
also telescopes and $\varphi(c_2e_{i-2})$ is bounded, the two
estimates for $e_i$ prove \eqref{eq:length-sum}.

By \eqref{eq:length-change} and \eqref{eq:length-log}, the
sequence $z_i(1)$ converges in $L^2(S_+)$ and
$\log(H_i/r_i^\lambda)$ converges in $\R$. In particular
$H_i/r_i^\lambda\to b_0$ for some $b_0>0$. Since $B_i(1)=1$, every subsequential limit of $U_i$ on
$\overline{B_8^+}$ has trace $\lim_{i\to\infty}z_i(1)$ on $S_+$.
Homogeneity of degree $\lambda$ determines the limit throughout
the half-ball from this trace. Thus $C^1$ precompactness gives
convergence of the full sequence in $C^1(\overline{B_8^+})$ to
the restriction of a single homogeneous Signorini solution $q$
in $\R^3$ with $\|q|_{S_+}\|_2=1$.

It remains to pass to the original functions. Since $H_i/r_i^\lambda\to b_0>0$, \eqref{eq:length-height}
bounds $H_p(r_i)/r_i^\lambda$ above and away from zero.
From any subsequence of dyadic radii we can thus extract one
on which this ratio converges to a positive number and
\eqref{eq:mixed-compact} holds. Along this subsequence
$r_i^{-\lambda}w_p(r_i\,\cdot)$ converges in $\mathcal X$ to a
positive multiple of a member of $\mathcal C_p$. By
\eqref{eq:profile3-disk} and \eqref{eq:early-odd}, its restriction
to $Y=0$ on $S_+$ is $b_0 q|_{S_+}$. Translation invariance along
$\widehat T_p$, evenness and homogeneity therefore identify the limit as
$Q_p(Y,Z)=b_0 q(Z)$ throughout $\R^7$. This proves convergence
along the full dyadic sequence. For arbitrary $r\downarrow0$ write
$r=\tau r_i$ with $1/2<\tau\le1$. The operators
$v\mapsto\tau^{-\lambda}v(\tau\,\cdot)$ are uniformly bounded
on each ball in both the uniform and $H^1$ norms and fix $Q_p$.
This proves \eqref{eq:length-limit}.
\end{proof}

\begin{corollary}\label{cor:length-thin}
Let $r_0>0$ and let $w$ be a nonzero even
solution of \eqref{eq:signorini} in $B_{r_0}^3$ with thin
plane $\{z=0\}$. Suppose the spherical
norm $H(s)=\|w(s\,\cdot)\|_2$ is positive for $0<s<r_0$. Write
\[
 N(s)=\frac{\int_{B_s^+}|\nabla w|^2}{s H(s)^2}
    \quad\text{for }0<s<r_0,\qquad
 \lambda=\lim_{s\downarrow0}N(s).
\]

If $3<\lambda<4$, there is a nonzero even $\lambda$-homogeneous
solution $Q$ of \eqref{eq:signorini} in $\R^3$ with thin plane
$\{z=0\}$ such that
\[
 r^{-\lambda} w(r\,\cdot)\to Q
 \quad\text{locally uniformly and strongly in }H^1_{\rm loc}(\R^3)
 \text{ as }r\downarrow0 .
\]
\end{corollary}
\begin{proof}
Set $r_i=2^{-i}$, $V_i=w(r_i\,\cdot)$, $H_i=H(r_i)$ and $U_i=V_i/H_i$
for $r_i<r_0$. Both $V_i$ and $U_i$ solve \eqref{eq:signorini}
in $B_{r_0/r_i}^3$ with thin plane $\{z=0\}$.
By \eqref{eq:length-almgren} applied to $w$, the frequency $N$
is nondecreasing. Fix $s_0\in(0,r_0)$. Integration of the height
identity gives
\[
 \frac{H(tr_i)}{H_i}\le
 \begin{cases}
 t^\lambda &\text{for }0<t\le1,\\
 t^{N(s_0)}&\text{for }1<t\le s_0/r_i
 \end{cases}
 \quad\text{when }r_i<s_0 .
\]
Thus the $U_i$ are uniformly bounded in $L^2$ on every fixed
ball for all large $i$. Subharmonicity of $U_i^2$ gives local
uniform bounds. By the one-sided estimates of \cite{AC06} and
evenness, each subsequence has a further subsequence converging
locally in $C^1$ on the closed upper half-space and strongly
in $H^1_{\rm loc}(\R^3)$. The limit satisfies the Signorini
conditions. The height identity and $N(s)\to\lambda$ give
$H(tr_i)/H_i\to t^\lambda$ for each $t>0$. Hence the limit has
norm one on $S_+$ and constant frequency $\lambda$, since
$N_i(t)=N(tr_i)$. By the second identity in
\eqref{eq:length-almgren} it is homogeneous of degree $\lambda$.

In these variables $V_{i+1}=V_i(\cdot/2)$, so the left side
of \eqref{eq:length-glue} vanishes. The proof of
Lemma~\ref{lem:length-dyadic} thus applies with the same positive
correction $A r_i^\alpha$. The compactness just proved supplies
the common neighbourhood and function $\varphi$ used in
Lemma~\ref{lem:length-slice}. Consequently \eqref{eq:length-sum}
and its proof apply without change. As in the proof of
Proposition~\ref{prop:length}, $H_i/r_i^\lambda$ tends to a
positive finite number and $z_i(1)$ has a single $L^2(S_+)$ limit.
Homogeneity identifies every subsequential limit of $U_i$ on
all of $\R^3$ from this trace. Multiplying by the limiting height
ratio and passing from dyadic to arbitrary radii gives the claim.
\end{proof}

\subsection{The angular minimum at the two-variable profile}\label{sec:reduced-cusp}

Set $\lambda=7/2$ in \eqref{eq:reduced-m}. For a real trace
$h$ with $h_1\ne0$ set
\[
 W(h)=13h_3\overline{h_1}^{\,3}/|h_1|^4 .
\]
Rotations and positive rescalings preserve $W(h)$.
Reflection replaces $W(h)$ by its complex conjugate.
Two such traces have the same value of $W$ if and only
if a rotation and a positive rescaling of one of them make its
first and third coefficients equal to those of the other.

\begin{lemma}\label{lem:cusp-min}
If $f^0$ is the trace of a positive multiple of a rotation of
$Q_{7/2}$, then $m(\zeta)\le0$ in a neighbourhood of $Pf^0$.
\end{lemma}
\begin{proof}
By \eqref{eq:disk-coeff} we have $W(f^0)=5$.
It suffices to realize every complex number near $5$ as
$W(h)$ with $h\ge0$ and $B_{7/2}(h,h)\le0$. Indeed
the rotation and rescaling that match the prescribed coefficients
preserve both inequalities.

For real $u,v$ near zero put
\[
 h_{u,v}(\theta)=(\cos\theta)_+^{3/2}
   \big((\cos\theta+u\sin\theta)^2+v\sin^2\theta\big).
\]
This is the trace in \eqref{eq:profile3} with
$c=u^2+v$, $b=2u$, $a=1+c/5$. For these coefficients the
restriction of $q_{a,b,c}$ to $S_+$ is the Dirichlet extension
of $h_{u,v}$ by harmonicity in the upper half-space and
uniqueness at degree $7/2$. The conormal derivative vanishes
on $\{\cos\theta>0\}$ and the trace vanishes on the complementary
semicircle. Their product is therefore zero regardless of the
sign of the conormal derivative. By Green's identity,
$B_{7/2}(h_{u,v},h_{u,v})=0$, and $h_{u,v}\ge0$ for $v\ge0$.
By \eqref{eq:disk-coeff},
\[
 \Psi(u,v):=W(h_{u,v})
   =\frac{B\overline A^{\,3}}{|A|^4},\qquad
 A=7+2(u^2+v)-4{\rm i}u,\qquad
 B=35-22(u^2+v)-60{\rm i}u .
\]
Here $\Psi(-u,v)=\overline{\Psi(u,v)}$. Expansion at zero gives
\[
 \begin{aligned}
 \operatorname{Re} \Psi(u,v)
   &=5+\frac{96}{49}u^2-\frac{32}{7}v
                      +O((u^2+|v|)^2),\\
 \operatorname{Im} \Psi(u,v)
   &=-\frac{128}{343}u(u^2+21v)
                      +O(|u|(u^2+|v|)^2).
 \end{aligned}
\]
Since $\partial_v\operatorname{Re}\Psi(0,0)=-32/7$, the
analytic implicit function theorem gives a unique small
$v=V(u,x)$ with $\operatorname{Re}\Psi(u,v)=5+x$ for small
$u,x$. Substitution in the expansions gives
$V(u,0)=3u^2/7+O(u^4)$ and
\[
 \operatorname{Im} \Psi(u,V(u,0))
          =-\frac{1280}{343}u^3+O(u^5).
\]
Fix $u_0>0$ sufficiently small. By continuity, the values of
$\operatorname{Im}\Psi(u,V(u,x))$ at $u=\pm u_0$ have opposite
signs and stay bounded away from zero uniformly for all
sufficiently small $|x|$.

Since $\partial_v\operatorname{Re}\Psi<0$ near zero, the condition
$V(u,x)\ge0$ is equivalent to $x\le\operatorname{Re} \Psi(u,0)-5$.
The right side is even in $u$ and strictly increasing for small
$u>0$. When $x\le0$, the admissible values include all of
$[-u_0,u_0]$, and continuity gives the claim on that vertical
line near $5$. For $x>0$ small the admissible intervals are
$[-u_0,-u_x]$ and $[u_x,u_0]$, where
$\operatorname{Re}\Psi(u_x,0)=5+x$. We connect the two inner values
on the same vertical line.

Take $F_\delta,F_\delta^*$ from Proposition~\ref{prop:reflection-min}
and put $H_{\delta,t}=(1-t)F_\delta+tF_\delta^*$ for $0\le t\le1$.
Both diagonal terms vanish, so
$B_{7/2}(H_{\delta,t},H_{\delta,t})
=2t(1-t)B_{7/2}(F_\delta,F_\delta^*)\le0$
by the sign of the cross term computed there for all sufficiently
small $\delta>0$. Also $H_{\delta,t}\ge0$. In the formula for
$\Psi(\delta,0)$ replace $A,B$ respectively by
\[
 (1-t)A+t e^{-{\rm i}\delta}\overline A,\qquad
 (1-t)B+t e^{-3{\rm i}\delta}\overline B .
\]
This gives $W(H_{\delta,t})$ by the reflection formula
for Fourier coefficients. In particular the first coefficient
stays nonzero uniformly in $t$ for small $\delta$, since the
first expression tends uniformly to $7$. To expand the real
part, denote the two expressions by $A_t,B_t$. Then
\[
 \begin{aligned}
 A_t&=7-{\rm i}(4-t)\delta+(2+t/2)\delta^2+O(\delta^3),\\
 B_t&=35-15{\rm i}(4-t)\delta+(-22+45t/2)\delta^2+O(\delta^3).
 \end{aligned}
\]
Replacing $\delta$ by $-\delta$ conjugates both expressions.
Substituting in $B_t\overline{A_t}^{\,3}/|A_t|^4$ gives
\[
 \operatorname{Re}W(H_{\delta,t})
    =5+\frac{4(24-5t+5t^2)}{49}\delta^2+O(\delta^4)
    \quad\text{uniformly for }0\le t\le1 .
\]
As a function of $(\delta^2,t)$ the real part is analytic,
with derivative in the first variable at least $13/7$ at
$(0,t)$ for every $t\in[0,1]$. By compactness this derivative
stays positive on a neighbourhood of $\{0\}\times[0,1]$.
The implicit function theorem therefore gives, for all small
$x>0$, a unique small $\delta(t,x)>0$ depending continuously
on $t$ such that the real part is $5+x$. At $t=0,1$ the two values of
$\delta(t,x)$ both equal $u_x$. The resulting complex values
are $\Psi(u_x,0)$ and $\Psi(-u_x,0)$, since reflection followed by a
rotation conjugates $W$. The continuous image therefore
joins the two inner values. Together with the two admissible
intervals it attains every intervening imaginary part between
the values at $\pm u_0$. This proves the claim on a fixed
neighbourhood of $5$ and hence the lemma.
\end{proof}

\begin{proposition}\label{prop:purelimit}
For each $p\in\mathcal Z_0$ on a piece of
Corollary~\ref{cor:transfer} with $\dim \widehat T_p=4$, there are $\epsilon>0$ and $C_{2961}>0$ such that
\[
 \sup_{B_r}|w_p^{\rm ev}-Q_p|\le C_{2961}r^{7/2+\epsilon}
       \quad\text{for all sufficiently small }r>0 .
\]
For the solution $w$ of \eqref{eq:signorini} and the limit $Q$
in Corollary~\ref{cor:length-thin}, suppose that $Q$ is a
positive multiple of $Q_{7/2}$ after a rotation of the thin plane.
Then $\sup_{B_r^3}|w-Q|=O(r^{7/2+\epsilon})$ as $r\downarrow0$
for some $\epsilon>0$.
\end{proposition}
\begin{proof}
Use the notation of Section~\ref{sec:length}. In seven dimensions
let $e\in L_p$ be the lift of the rotated $x_1$-direction in
the definition of $\mathcal Z_0$. Then $e\perp \widehat T_p$, since
the thin trace of $Q_p$ is a positive
multiple of $(X\cdot e)_+^{7/2}$ and is invariant along $\widehat T_p$.
Thus in either problem the limit on $\widehat T_p^\perp$ or $\R^3$,
respectively, is a positive multiple of a rotation of $Q_{7/2}$.
By Proposition~\ref{prop:length} or Corollary~\ref{cor:length-thin},
$U_i$ converges on $\overline{B_8^+}$ to this profile normalized
on $S_+$, denoted by $q_0$. Since $s_i\in[3/4,5/4]$ and
$B_i(s_i)=s_i^{7/2}+o(1)$, homogeneity gives uniform convergence
of $g_i(s_i)$ to the trace of $q_0$.
By Lemma~\ref{lem:cusp-min}, $m(Pg_i(s_i))\le0$ for all large
$i$. At $\lambda=7/2$ the coefficient $(2\lambda+1)/2$ is $4$.
Applying the first inequality in \eqref{eq:length-slice} and
then using $C_{2460}e_i\le2$ for large $i$ gives
\[
 4 e_i\le C_{2460}(d_i+e_i^2),\qquad
 e_i\le (C_{2460}/2)d_i
       \quad\text{for all sufficiently large }i .
\]
Since $e_{i-2}\le e_i+d_i$ and $d_i=e_{i-2}-e_{i+2}$, it follows
that $e_{i+2}\le\rho e_{i-2}$, where
$\rho=C_{2460}/(2+C_{2460})<1$. Iteration in each residue class
modulo four gives $e_i+d_i\le C_{2962}r_i^\eta$ with
$\eta=-\log_2(\rho)/4>0$. Summing \eqref{eq:length-change}
and \eqref{eq:length-log} from $i$ to infinity, we conclude that
\[
 \|r_i^{-7/2}V_i|_{S_+}-b_0 q_0|_{S_+}\|_2
       \le C_{2963} r_i^{\eta/2},
 \qquad b_0=\lim_{i\to\infty}H_i/r_i^{7/2}>0 .
\]
By evenness, the preceding bound controls the $L^2$ norm of
$r_i^{-7/2}V_i-b_0q_0$ on the whole sphere up to a factor
$\sqrt{2}$. By \eqref{eq:shadow-poisson}, the absolute value of
this difference in the unit ball is bounded by the Poisson
extension of its absolute boundary values.
The Poisson kernel is bounded on $B_{1/2}^3\times\mathbb S^2$,
so the same rate holds uniformly on $B_{1/2}^3$. For the original
seven-dimensional functions, \eqref{eq:profile3-disk} adds a
rescaled error of order $r_i^{1/2}$. Taking $r_i$ with
$2r\le r_i<4r$ proves the estimate with
$\epsilon=\min\{\eta/2,1/2\}$. In three dimensions use
$V_i=w(r_i\,\cdot)$ directly.
\end{proof}

\subsection{The contact set of the three-dimensional comparisons}

Fix $p\in\mathcal B_3$ on a piece of Corollary~\ref{cor:transfer}
with $\dim \widehat T_p=4$. Write $(Y,X)\in \widehat T_p\times \widehat T_p^\perp$,
$X=(x,z)$, and put $\lambda=\lambda_3(p)$. By
Proposition~\ref{prop:length}, $R^{-\lambda}w_p(R\,\cdot)$
converges locally uniformly to $Q_p(Y,X)=q(X)$, where $q$ is an
even solution of \eqref{eq:signorini} in $\R^3$ with thin plane
$\{z=0\}$. Assume that its contact set $K=\{x:q(x,0)=0\}$
satisfies the sector hypotheses preceding \eqref{eq:regular-sector},
that $q$ satisfies \eqref{eq:regular-sector} and that
\eqref{eq:sector-flat} holds with $3<b<\lambda$ and $4<\gamma<b+1$. Use
\eqref{eq:mixed-basic} with lower exponent $b$ and the
corresponding replacements in \eqref{eq:curved}. Put
$U_R=\widehat V_{p,8R}$. By Lemma~\ref{lem:curved}, $U_R$
solves \eqref{eq:signorini} in $B_{32R}$ with thin plane
$L_p$. We shall compare the thin traces at
all small radii with a single closed set in $\R^2$.

For a closed set $D\subset\R^2$ put $D_3=D\times\{0\}$ and
$D_7=\R^4\times D_3$. Near a ray of $E=\partial K$ write $(w,a)$
for orthonormal coordinates in the thin plane, with $w$ increasing
along the ray and $a$ increasing into the opening $\R^2\setminus K$.

\begin{lemma}\label{lem:curvedslit}
For each $0<\tau<2/3$ there is a closed set $D\subset\R^2$
containing zero with the following properties. The sets $r^{-1}D$
agree with $K$ on every compact subset of $\R^2\setminus E$ for
all sufficiently small $r>0$. Near zero, in a conical neighbourhood
of each ray, $D$ is given by $a\le g(w)$, where $g(0)=0$ and
$\operatorname{Lip}(g|_{[0,r]})\to0$ as $r\downarrow0$.

For $R>0$ small let $V$ be any even solution of
\eqref{eq:signorini} in $B_{4R}$ with thin plane $L_p$ satisfying $\|V-U_R\|_{L^\infty(B_{4R})}\le d R^\lambda$ and
$d\ge R^{\gamma-\lambda}$. At $(Y,x,0)\in B_{2R}$ put $s=|x|/R$.
Then
\begin{equation}\label{eq:curvedslit-good}
 \begin{gathered}
 V(Y,x,0)=0\ \Longleftrightarrow\ x\in D\\
 \text{if }\quad s\ge C_{2501}d^{1/\lambda},\qquad
 \operatorname{dist}(x,\partial D)>
         C_{2501} R s(d/s^\lambda)^\tau .
 \end{gathered}
\end{equation}
Moreover, with $\eta=(\gamma-\lambda)\min\{\tau,1/\lambda\}$,
\begin{equation}\label{eq:curvedslit-physical}
 \operatorname{dist}(X,D_3)\le C_{2502} R^{1+\eta}
       \quad\text{for }(Y,X)\in K_p\cap B_{2R}.
\end{equation}
\end{lemma}
\begin{proof}
Put $F(X)=w_p^{\rm ev}(0,X)$. By \eqref{eq:sector-flat}
and subharmonicity of the squares of the tangential derivatives
we have $\sup_{B_{6R}}|\nabla_Y U_R|\le C_{2503}R^{\gamma-1}$.
Since $\min\{5,2b-2\}>b+1>\gamma$, \eqref{eq:curved} and
\eqref{eq:mixed-basic} give
\begin{equation}\label{eq:curvedslit-osc}
 \sup_{B_{6R}}|U_R(Y,X)-F(X)|\le C_{2504} R^\gamma .
\end{equation}
Here moving the argument in the normal direction by $O(R^2)$
costs $O(R^{b+1})$. For each small $l>0$, average $U_{4l}$ in
$Y$ against $\varrho_l(Y)=l^{-4}\varrho(Y/l)$, where
$\varrho\in C_c^\infty(B_1^4)$ is fixed, nonnegative and of integral one. Let $J_l$ be the even solution of
\eqref{eq:signorini} in $B_{8l}^3$ with thin plane $\{z=0\}$
and this average as its boundary data on $\partial B_{8l}^3$.
The comparison in the proof of \eqref{eq:profile3-disk} gives
\begin{equation}\label{eq:curvedslit-J}
 \|J_l-F\|_{L^\infty(B_{8l}^3)}\le C_{2505}l^\gamma .
\end{equation}
Indeed the Laplacian of the scaled averaging kernel has integral
zero and $L^1$ norm $O(l^{-2})$. Subtracting $F(X)$ from $U_{4l}$
under this integral gives $O(l^{\gamma-2})$ by
\eqref{eq:curvedslit-osc}. Where the projected measure is supported,
$U_{4l}$ vanishes for some $Y$ in the support of the kernel, so
the same oscillation bound gives an average at most $C_{2506}l^\gamma$
on the thin plane. The two barriers in that proof now use
$C_{2507}l^{\gamma-2}(65l^2-|X|^2)$. By \eqref{eq:curvedslit-J}
and \cite{AC06}, $j_l(X)=l^{-\lambda}J_l(lX)$ converges to $q$
in $C^1$ on the closed upper half of $B_7^3$.

\paragraph{Monotonicity near a ray.}
In the coordinates $(w,a,z)$ near the ray, uniformly on
$1/8\le w\le 5$, we have
\begin{equation}\label{eq:curvedslit-tangent}
 \partial_a q=\big(c(w)+O(|a+{\rm i}z|)\big)\operatorname{Re}
           \sqrt{a+{\rm i}z},\qquad
 |\partial_w q|\le C_{2508}|a+{\rm i}z|\operatorname{Re}
           \sqrt{a+{\rm i}z}
\end{equation}
for $z\ge0$ and $|a+{\rm i}z|$ small, with $\min c>0$.
Indeed, use the stereographic coordinate
$(a+{\rm i}z)/(|X|+w)$ and the square root as in
the proof of \eqref{eq:projection-angular}. Here the angular
function is $q|_{S_+}$, which satisfies
$-\Delta_S(q|_{S_+})=\lambda(\lambda+1)q|_{S_+}$.
After reflection the pullback is smooth, odd in the real part
of the square root and even in
its imaginary part. The linear term vanishes since $q$ is $C^1$
from above. The cubic term is harmonic by the equation in those
coordinates, and \eqref{eq:regular-sector} gives a strictly
positive coefficient of the real part of the cube. In the
variable $u+{\rm i}v=\sqrt{a+{\rm i}z}$, homogeneity therefore
gives a positive smooth multiple, depending on $w$, of
$\operatorname{Re}(u+{\rm i}v)^3$, with a smooth remainder of
order five and the same parity. Applying
$\partial_a=(u\partial_u-v\partial_v)/(2(u^2+v^2))$
and using oddness in $u$ proves \eqref{eq:curvedslit-tangent}.

Fix a small $\delta>0$. For every thin unit vector $e$ with
$e\cdot e_a\ge\delta$, where $e_a$ is the unit $a$-direction,
\eqref{eq:curvedslit-tangent} gives $\partial_e q\ge0$ in a
fixed neighbourhood of the ray segment and $\partial_e q>0$
there for $z>0$. These signs hold for $j_l$ in a smaller
neighbourhood for all sufficiently small $l$. We use the
quadratic barrier of Athanasopoulos, Caffarelli and Salsa
\cite[proof of Lemma~4]{ACS08}. Centre a cylinder $|x-x_0|\le h$, $|z|\le h/4$ at each thin
point of the smaller neighbourhood with $1/5\le w\le9/2$,
taking $h>0$ fixed so that all cylinders stay in the first
neighbourhood. For a small constant $c_1>0$ consider
\[
 \partial_e j_l+c_1(|x-x_0|^2-2z^2).
\]
On the top and bottom, $\partial_e q$ has a uniform positive
lower bound by compactness, so the expression is nonnegative
for small $c_1$ and $l$. On the lateral boundary the quadratic
term is at least $7c_1h^2/8$, so uniform convergence of
$\partial_e j_l$ to $\partial_e q\ge0$ gives the same sign.
On the contact set $\partial_e j_l=0$ and $z=0$. Elsewhere the expression is harmonic, so the
minimum principle on the complement of the contact set gives
$\partial_e j_l(x_0,z)\ge2c_1z^2$ for $|z|\le h/4$.

On compact subsets of the open contact sectors the conormal of
$q$ is strictly positive, and on compact subsets of the opening
its trace is strictly positive. Thus for small $l$ the contact
set of $j_l$ in a strip about the ray is $a\le g_l(w)$ for
$1/5\le w\le9/2$, with $g_l\to0$ uniformly. Indeed the trace is
nondecreasing in $a$ and the two sides of the strip belong to
opposite phases. The same monotonicity along
$e=\delta e_a\pm\sqrt{1-\delta^2}\,e_w$, with $e_w$ the unit
$w$-direction, gives $\operatorname{Lip}g_l\le
\delta/\sqrt{1-\delta^2}$ by comparing points on each graph.
Since the strip may be narrowed for every fixed $\delta$,
$\operatorname{Lip}g_l\to0$.

\paragraph{Lower bounds on either side of the graph.}
Choose $\epsilon>0$ with $\tau(3/2+3\epsilon)<1$.
For $1/4\le w\le4$ put $P=(w,g_l(w),0)$. We claim that,
uniformly for $0<t<t_0$ and all sufficiently small $l$,
\begin{equation}\label{eq:curvedslit-both}
 j_l(P+te_a)\ge c_2 t^{3/2+\epsilon},\qquad
 -\partial_z j_l(P-te_a)\ge c_2 t^{1/2+\epsilon}.
\end{equation}
Here and below the normal derivative at a thin point is taken
from above. In the unit sphere of the three variables let
$\Omega$ be a smooth connected domain compactly contained in
the complement of $\{a\le0,z=0\}$, containing $e_a$ and the
positive vertical unit vector $n$. We may choose $\Omega$ with
first Dirichlet eigenvalue $\nu(\nu+1)$, $0<\nu<1/2+\epsilon$.
Indeed the restriction of $\operatorname{Re}\sqrt{a+{\rm i}|z|}$
to the sphere has Rayleigh quotient $3/4$. It is approximable
in $H^1$ by functions supported away from the slit by truncating
at small positive levels and smoothing. A connected smooth
domain containing the support of a sufficiently close approximation
and both indicated vectors suffices.

For a fixed small $t_0>0$ the function $\partial_a j_l$ is
nonnegative on $B_{2t_0}^3(P)$ and harmonic in the cone
$P+t\Omega$ for $0<t<2t_0$. In fact the directions in
$\overline\Omega$ on the thin plane have $a$ bounded below
by a positive constant, whereas $\operatorname{Lip}g_l\to0$.
On the cap $P+t_0\overline\Omega$ the derivative has a uniform
positive lower bound by \eqref{eq:curvedslit-tangent} and
$C^1$ convergence, taking $t_0$ small. Comparison with
$c_3 t^\nu$ times the positive first eigenfunction of $\Omega$
therefore bounds $\partial_a j_l(P+te_a)$ and
$\partial_a j_l(P+tn)$ below by $c_4t^{1/2+\epsilon}$
for $0<t<t_0$. Integration along $e_a$ proves the trace bound.

The ball of radius $t/4$ centred at $P-te_a+tn/4$ is tangent to
the plane at a point of the open contact region. By Harnack's
inequality in the upper half-ball, $\partial_a j_l$ is bounded
below on the concentric sphere of radius $t/8$ by
$c_5 t^{1/2+\epsilon}$, in view of the bound at $P+tn$.
Comparison with the radial harmonic function on this annulus
with that inner value and outer value zero gives
$\partial_z\partial_a j_l(P-te_a)\ge c_6t^{-1/2+\epsilon}$.
The derivative exists by odd reflection of $j_l$ from above on
the open contact set. Integrating in $a$ from $g_l(w)-t$ to
$g_l(w)-t/2$ and using the conormal sign at the latter point
proves \eqref{eq:curvedslit-both}.

The following consequence applies also to solutions with four
additional variables. Extend $j_l$ constantly in these variables
and write $P_-$ for a thin point projecting to $P-te_a$.
By the uniform one-sided $C^{1,1/2}$ bound of \cite{AC06} and
\eqref{eq:curvedslit-both}, for $h=c_7t^{1+2\epsilon}$ with
$c_7>0$ small, the thin base of $B_h(P_-)$ is in contact and
\[
 j_l\le -c_8t^{1/2+\epsilon}|z|
           \quad\text{in }B_h(P_-) .
\]
For $m\in\{3,7\}$, let $v$ solve \eqref{eq:signorini} in
$B_h(P_-)\subset\R^m$ with thin plane $\{z=0\}$. If
$\|v-j_l\|_{L^\infty(B_h(P_-))}<c_9t^{3/2+3\epsilon}$, then
$v(P_-)=0$. Indeed the harmonic
polynomial
\[
 c_{10} t^{1/2+\epsilon} h^{-1}
     \big(|\Pi_L Z-P_-|^2-(m-1)z^2\big)
      \quad\text{for }Z\in\R^m
\]
dominates $j_l$ by at least $c_9t^{3/2+3\epsilon}$ on the sphere
if $mc_{10}\le c_8$ and $c_9<c_7c_{10}$. Here $\Pi_L$ denotes
orthogonal projection onto the thin plane in the indicated
dimension. The comparison in the proof of
Lemma~\ref{lem:projection} gives the assertion. On the opening
side the same uniform error preserves positivity by
\eqref{eq:curvedslit-both}. On compact subsets away from the
rays both conclusions hold with a fixed small tolerance, using
the strict signs of the trace or conormal of $q$ and the same
ball comparison. Since $\tau(3/2+3\epsilon)<1$, we have
$\xi<c_9 t^{3/2+3\epsilon}$ whenever $t\ge\xi^\tau$ and
$\xi>0$ is sufficiently small. Thus on the annulus
$1/2\le |x|\le 2$ a uniform error $\xi$ preserves the phase outside
the strips $|a-g_l(w)|\le C_{2509}\xi^\tau$. The comparison
requires the error bound only on a fixed small ball about
the point in question, which may be chosen of radius $1/8$.

\paragraph{One graph for all radii.}
For each ray use dyadic $l=2^{-j}$ and choose smooth nonnegative weights
$\chi_l(w)$ with sum one near $0$ on $w>0$, supported in
$l/2<w<2l$, with bounded overlap and $|\chi_l'|\le C_{2510}/l$.
Set
\[
 g(w)=\sum_l\chi_l(w)\,l g_l(w/l),\quad g(0)=0 .
\]
Then $g(w)=o(w)$ and $\operatorname{Lip}(g|_{[0,r]})\to0$ as
$r\downarrow0$ by the uniform convergence of $g_l$ to zero and
the bounds on their Lipschitz constants. In disjoint conical
neighbourhoods of the rays use $a\le g(w)$ to define $D$ near
zero, keeping $K$ elsewhere and including the origin. On a
sufficiently small closed disk this gives a closed set, which
we take as $D$.

For any small $l'>0$ and $3l'/4\le w\le5l'/4$ we have
\begin{equation}\label{eq:curvedslit-match}
 |g(w)-l'g_{l'}(w/l')|
       \le C_{2511}l'(l'^{\gamma-\lambda})^\tau .
\end{equation}
Indeed $l$ with $\chi_l(w)>0$ is comparable to $l'$, and by
\eqref{eq:curvedslit-J} the two functions $J_l,J_{l'}$ differ by
at most $C_{2512}l'^\gamma$ on balls of radius $l'/4$ about
points of the two graphs there. These balls lie in both domains,
since $l>3l'/8$ and both graph heights are $o(l')$. At each
thin point in the concentric balls of radius $l'/16$ we thus
have the comparison on a full ball of radius $l'/8$. After scaling lengths by $l'$ and dividing the functions by
$l'^\lambda$, the error is at most $C_{2512}l'^{\gamma-\lambda}$.
The phase comparison with $j_{l'}$ therefore places the rescaled
graph of the contact boundary of $J_l$ within
$C_{2513}(l'^{\gamma-\lambda})^\tau$ of the graph of $g_{l'}$. Indeed a boundary point strictly outside this
strip would have a neighbourhood in a single phase. Taking the
weighted sum gives \eqref{eq:curvedslit-match}.

For \eqref{eq:curvedslit-good} take $l'=|x|=Rs$. On the ball of
radius $l'/8$ about $(Y,x,0)$, \eqref{eq:curvedslit-osc} and
\eqref{eq:curvedslit-J} yield
\[
 |V-J_{l'}|\le C_{2514}dR^\lambda
              = C_{2514}(d/s^\lambda)l'^\lambda .
\]
The error after division by $l'^\lambda$ is small by the lower
bound on $s$, taking $C_{2501}$ large. Near a ray, $w/l'$ is
in $[3/4,5/4]$ and $l'^{\gamma-\lambda}\le
2^\gamma d/s^\lambda$. Thus \eqref{eq:curvedslit-match} and
the phase comparison give \eqref{eq:curvedslit-good}. Away
from the rays the fixed tolerance applies.

Finally, for $(Y,x,z)\in K_p\cap B_{2R}$, \eqref{eq:seven-gradient}
and \eqref{eq:odd-square} give $|z|\le C_{2515}R^2$ and
$|w_p(Y,x,z)|\le C_{2516}(R^5+R^{2b-2})$. Moving to $(Y,x,0)$
costs $O(R^{b+1})$ by \eqref{eq:mixed-basic}. Hence
\eqref{eq:curvedslit-osc} and \eqref{eq:curved} with the same
displacement estimate show that $|F(x,0)|\le C_{2517}R^\gamma$.
Take $d=R^{\gamma-\lambda}$. If $s\ge C_{2501}d^{1/\lambda}$,
the lower bound on the trace in \eqref{eq:curvedslit-both},
\eqref{eq:curvedslit-J} and \eqref{eq:curvedslit-match} show
that $\operatorname{dist}(x,D)\le C_{2518}Rs(d/s^\lambda)^\tau$.
Otherwise use $0\in D$ and $|x|< C_{2501} R d^{1/\lambda}$.
In the first case maximizing $s^{1-\lambda\tau}$ over the
indicated interval gives the bound
$C_{2519}R d^{\min\{\tau,1/\lambda\}}$. Since $\eta<1$, these
estimates and the bound for $|z|$ prove \eqref{eq:curvedslit-physical}.
\end{proof}

\subsection{Two positive harmonic functions on a cylindrical slit}
\label{sec:kernel}

Use the coordinates $P=(Y,X)$, $X=(x,z)$, and the sectors $K$
specified before \eqref{eq:regular-sector}. Let $\psi$ be the
positive first eigenfunction on the upper hemisphere with zero
trace on $K_S$ and zero normal derivative on its complement
in the equator. As in the construction preceding
\eqref{eq:projection-angular}, normalize $\psi$ in $L^2$, denote
its eigenvalue by $\beta(\beta+1)$ with $0<\beta<1$, and write
$\phi$ for its even $\beta$-homogeneous extension. Write $n$ for the
positive unit vector in the $z$ direction in either dimension.
Let $D\subset\R^2$ be closed, with $0\in D$, and put
\[
 D_3=\{(x,0):x\in D\},\qquad D_7=\R^4\times D_3 .
\]
We assume that each compact subset of $\operatorname{int}K$ lies
in $R^{-1}D$ for all sufficiently small $R>0$, and that each compact
subset of $\R^2\setminus K$ is then disjoint from $R^{-1}D$.
Here $K$ is the union of closed sectors used to define $\phi$.
For $d=3,7$ and $0<a<b$ write
$\mathcal A^d_{a,b}=\{P\in\R^d:a<|P|<b\}$, using $P=X$ in
dimension three. On an open set $\Omega\subset\R^d$ symmetric
about $\{z=0\}$, a mixed solution for $D_d$ is a function
$U\in H^1_{\rm loc}(\Omega)$ even in $z$, with zero trace on
$D_d\cap\Omega$, satisfying \eqref{eq:mixed-weak} with
$(B,Z,K(q))$ replaced by $(\Omega,U,D_d\cap\Omega)$. Put
\[
 \Phi(X)=\frac{\phi(X)}{\phi(n)},\qquad
 \Gamma(P)=|P|^{-5-2\beta}\Phi(X)
        \quad\text{for }P=(Y,X)\ne0 .
\]

\begin{lemma}\label{lem:kernel}
There are even solutions $H=H(X)$ and $G=G(Y,X)$ of
\eqref{eq:mixed-weak} in $B_1^3$ and $B_1^7\setminus\{0\}$,
respectively, with $D_3$ and $D_7$ as the respective slits.
Both have zero trace on their slits and are positive for
$z\ne0$. They satisfy
\begin{equation}\label{eq:kernel-limits}
 \frac{H(R\,\cdot)}{H(Rn)}\to\Phi,\qquad
 \frac{G(R\,\cdot)}{G(Rn)}\to\Gamma
       \quad\text{as }R\downarrow0 .
\end{equation}
Convergence holds in $H^1(\mathcal A^d_{a,b})$ for every
$0<a<b<\infty$ in the respective dimensions, and locally in
$C^\infty$ off the limiting slit. Moreover,
\begin{equation}\label{eq:kernel-flux}
 \lim_{R\downarrow0} R^5 H(Rn)G(Rn)\in(0,\infty).
\end{equation}
For $j=0,\ldots,4$ each component of $\nabla_Y^jG$ is a mixed
solution for $D_7$ in $B_1^7\setminus\{0\}$. For all sufficiently
small $R>0$ we have
\begin{equation}\label{eq:kernel-y}
 \|\nabla_Y^j G\|_{L^\infty(\mathcal A^7_{R,2R})}
 +R^{-5/2}\|\nabla\nabla_Y^jG\|_{L^2(\mathcal A^7_{R,2R})}
 \le C_{2601}R^{-j}G(Rn).
\end{equation}
In particular, for every $\epsilon>0$ and all sufficiently small
$R>0$ we have
\begin{equation}\label{eq:kernel-powers}
 \begin{aligned}
 C_{2602}^{-1} R^{\beta+\epsilon}
    &\le H(Rn)\le C_{2602} R^{\beta-\epsilon},\\
 C_{2602}^{-1} R^{-5-\beta+\epsilon}
    &\le G(Rn)\le C_{2602} R^{-5-\beta-\epsilon},
 \end{aligned}
\end{equation}
where $C_{2602}$ may depend on $\epsilon$.
\end{lemma}

\begin{proof}
We begin with bounds on annuli.
For any mixed solution $U$, the functions $|U|$ and $U^2$ are
subharmonic. Indeed, testing with $\eta U$, for a smooth compactly
supported function $\eta$, gives
\begin{equation}\label{eq:kernel-energy}
 \int\eta|\nabla U|^2=\tfrac12\int U^2\Delta\eta .
\end{equation}
For the absolute value use instead
$\eta U/(U^2+\delta^2)^{1/2}$ with $\eta\ge0$, and let
$\delta\downarrow0$. The same tests with cutoffs give
\eqref{eq:mixed-cacc}.

We claim that for each $0<a<1<b$ and every nonnegative mixed
solution on $\mathcal A^d_{a/2,2b}$,
\begin{equation}\label{eq:kernel-annulus}
 \|U\|_{L^\infty(\mathcal A^d_{a,b})}\le C_{2603}(a,b)U(n).
\end{equation}
The estimate holds uniformly for all closed subsets of the thin
plane as slits. We adapt the Harnack chain and $L^p$ argument
of De Silva and Savin \cite[Section~2, Step~2]{DS20}.
On $\mathcal A^d_{3a/4,3b/2}$ Harnack's
inequality and evenness give $U(P)\le C_{2604}|z|^{-M}U(n)$ for
$z\ne0$ and some $M>0$. For small $|z|$, one first moves vertically
by doubling $|z|$ until reaching a fixed small height, at a cost
of a bounded number of Harnack balls per doubling. The remaining
points lie in compact subsets of the two open half-annuli.
For $0<p<\min\{1,1/M\}$, integrability of $|z|^{-Mp}$ gives
an $L^p(\mathcal A^d_{3a/4,3b/2})$ bound by a constant times
$U(n)$. The submean inequality now gives \eqref{eq:kernel-annulus}.
More explicitly, interpolate the integral on each ball between
the integral of $U^p$ and the supremum to power $1-p$. On nested
annuli expanding from $\mathcal A^d_{a,b}$ to
$\mathcal A^d_{3a/4,3b/2}$ with successive gaps comparable to
$2^{-i}$, the suprema $M_i$ satisfy
$M_i\le C_{2605}2^{di} M_{i+1}^{1-p}U(n)^p$. Iteration gives
the claim, since the suprema are bounded for each fixed $U$ by
local subharmonicity.

\paragraph{Construction.}
For $H$ minimize the Dirichlet integral on $B^3_1$ with zero trace
on $D_3$ and fixed smooth nonnegative even spherical data supported
in two caps about $\pm n$, strictly positive at $\pm n$.
For $0<\delta<1/8$ minimize the Dirichlet integral on
$\mathcal A^7_{\delta,1}$ with zero trace on $D_7$ and on the
outer sphere, prescribing data of the same kind on the inner
sphere. The admissible classes contain smooth extensions supported
away from the thin plane. The direct method, strict convexity
with fixed spherical traces, and truncation give unique nonnegative
minimizers. Both are even by reflection, and strictly positive on
each open half of their domains by the strong maximum principle.
We have $H$ bounded by the maximum of its data. Divide the second
minimizer by its value at $n/2$ to obtain $G_\delta$.

Fix $0<r<1/4$ and take $0<\delta<r/4$. Apply
\eqref{eq:kernel-annulus} to $G_\delta(r\,\cdot)$ with
$a=3/4$ and $b=3/2$. The required annulus has radii
$3r/8$ and $3r$ in the original variables, so it lies in
$\mathcal A^7_{\delta,1}$. In particular the trace on $\partial B_r^7$
is bounded above by $C_{2606}G_\delta(rn)$. Comparing with the
radial harmonic function with this value at radius $r$ and
vanishing at infinity gives
\begin{equation}\label{eq:kernel-outer-delta}
 G_\delta(P)\le C_{2606}G_\delta(rn)(r/|P|)^5
 \quad\text{for }r<|P|<1 .
\end{equation}
Indeed the positive part of the difference has zero trace on
both spheres and on the slit. Using it in the two weak equations
and subtracting gives zero Dirichlet integral for that positive part.

For any $0<a<b<1$ choose $r<\min\{a/2,1/4\}$. The segment
from $rn$ to $n/2$ admits a fixed Harnack chain in the upper
half of $\mathcal A^7_{r/4,1}$. Thus $G_\delta(rn)$ is bounded
independently of $\delta<r/4$ since $G_\delta(n/2)=1$. By
\eqref{eq:kernel-outer-delta} the same holds on a neighbourhood
of $\overline{\mathcal A^7_{a,b}}$. Now \eqref{eq:mixed-cacc}
gives a uniform $H^1$ bound on $\mathcal A^7_{a,b}$.
Along a diagonal subsequence as $\delta\downarrow0$ we obtain
a limit $G$ locally weakly in $H^1$ and strongly in $L^2$ in
the punctured ball. The trace constraint is weakly closed,
and each compactly supported mixed test is admissible for all
sufficiently small $\delta$. Hence $G$ satisfies the mixed equation.
Interior convergence gives $G(n/2)=1$, and the strong maximum
principle and evenness give positivity off the thin plane.
Passing to the limit in \eqref{eq:kernel-outer-delta} for fixed
$r$ yields
\begin{equation}\label{eq:kernel-outer}
 G(P)\le C_{2606}G(rn)(r/|P|)^5
 \quad\text{for } r<|P|<1,\quad 0<r<1/4 .
\end{equation}

\paragraph{Limits at zero.}
For either normalized family in \eqref{eq:kernel-limits},
\eqref{eq:kernel-annulus} and \eqref{eq:mixed-cacc} give local
weak $H^1$ and strong $L^2$ compactness away from zero.
Put $K_3=K\times\{0\}\subset\R^3$ and
$K_7=\R^4\times K_3$. For $d=3,7$, every limit $U$ in
$\R^d\setminus\{0\}$ is even in $z$, has zero trace on
$K_d\setminus\{0\}$ and satisfies \eqref{eq:mixed-weak}
in $\R^d\setminus\{0\}$
with $K(q)$ replaced by $K_d$. Interior harmonic estimates near
$n$ give $U(n)=1$.
Indeed, on compact parts of the relative interior of the limiting
slit, weak trace convergence gives zero trace for $U$. Tests
with zero trace there are admissible locally for all sufficiently
small scales. Across compact subsets of the opening we have
harmonicity on a fixed neighbourhood for all sufficiently small
scales. The edges lie in finitely many codimension-two planes.
Their locally vanishing $H^1$ capacity permits removal by
logarithmic cutoffs as in the argument preceding
Lemma~\ref{lem:mixed-spectrum}, first for bounded tests and
then by truncation. In particular \eqref{eq:kernel-energy}
holds for $U$. With a nonnegative smooth cutoff $\eta$ equal
to one on the closed annulus in question and supported on a
larger compact annulus, strong local $L^2$ convergence gives
convergence of the right side of \eqref{eq:kernel-energy}.
Along the chosen subsequence the gradients multiplied by
$\sqrt\eta$ thus converge weakly to $\sqrt\eta\,\nabla U$ in
$L^2$, and their norms converge to $\|\sqrt\eta\,\nabla U\|_{L^2}$.
This gives strong $H^1$ convergence on the smaller annulus.
Interior estimates give smooth convergence off the limiting slit.

For the family formed from $H$, the submean maximum principle
inside $B_R^3$ and \eqref{eq:kernel-annulus} give a uniform bound
for $H(R\,\cdot)/H(Rn)$ on $B_1^3$. For the family formed from
$G$, \eqref{eq:kernel-outer} gives $U(P)\le C_{2606}|P|^{-5}$
for $|P|>1$. To identify the limits, the first spherical mixed
eigenfunction in either dimension is the restriction of $\Phi$,
up to normalization. In dimension seven this follows by testing
the mixed equation for $\Phi$ on almost every three-dimensional
slice and integrating in $Y$, as in Lemma~\ref{lem:central}.
Positivity and the variational principle give simplicity. For
the spherical projection of $U$ onto this positive eigenfunction,
the radial equation in Lemma~\ref{lem:mixed-spectrum} gives
\[
 A_1 r^\beta + A_2 r^{2-d-\beta}
       \quad\text{for }r>0 .
\]
For limits of $H(R\,\cdot)/H(Rn)$ the bound near zero gives
$A_2=0$. For limits of $G(R\,\cdot)/G(Rn)$ the decay at infinity
gives $A_1=0$. Every other spherical coefficient is bounded
in absolute value by a constant times this first projection.
In fact, on each sphere the supremum of $U$ is bounded by a
multiple of $U(rn)$ by \eqref{eq:kernel-annulus}, whereas the
positive projection dominates a fixed multiple of $U(rn)$ by
Harnack's inequality in a cap about $rn$. For any degree
$\alpha>\beta$, the terms $r^\alpha$ and $r^{2-d-\alpha}$
are therefore excluded at infinity and at zero, respectively.
This proves \eqref{eq:kernel-limits}, since $U(n)=1$ and the
limits are independent of the subsequence. Evaluating the limits at $n/2$ gives
$H(Rn/2)/H(Rn)\to2^{-\beta}$ and
$G(Rn/2)/G(Rn)\to2^{5+\beta}$ as $R\downarrow0$.
Bounding each ratio within a factor $2^\epsilon$ of its limit,
iterating, and applying Harnack's inequality at intermediate
radii gives \eqref{eq:kernel-powers}.

\paragraph{Flux and tangential derivatives.}
Regard $H$ also as a mixed solution in seven dimensions by
extension in $Y$. Take a smooth function $\eta$ on $[0,\infty)$
equal to one near zero and zero on $[1,\infty)$, and set
$\eta_R(P)=\eta(|P|/R)$. The integral
\[
 I=\int_{B_1^7}(H\nabla G-G\nabla H)\cdot\nabla\eta_R
\]
is independent of $0<R<1$. Indeed, with $0<S<R$ the functions
$H(\eta_R-\eta_S)$ and $G(\eta_R-\eta_S)$ are admissible tests
for $G$ and $H$, respectively. Subtract the two weak identities.
To rescale this integral, the first convergence in
\eqref{eq:kernel-limits} holds also in $H^1$ on each fixed ball
after extension to dimension seven. In fact, in dimension three
the uniform bound near zero gives strong $L^2$ convergence there
by dominated convergence along subsequences. Applying
\eqref{eq:kernel-energy} across zero yields strong $H^1$ convergence
on balls, and integration in $Y$ then gives the assertion.
Since $\Phi$ and $\Gamma$ have degrees $\beta$ and $-5-\beta$,
respectively, the radial component of $\Phi\nabla\Gamma-\Gamma\nabla\Phi$
is $-(5+2\beta)|P|^{-6}\Phi(P/|P|)^2$, where $\Phi$ is extended
in $Y$. Thus \eqref{eq:kernel-limits} and polar integration give
\[
 \lim_{R\downarrow0}\frac{I}{R^5H(Rn)G(Rn)}
   =\int_{\R^7}(\Phi\nabla\Gamma-\Gamma\nabla\Phi)
                         \cdot\nabla\eta_1
   =(5+2\beta)\int_{\mathbb S^6}\Phi^2>0 .
\]
This proves \eqref{eq:kernel-flux}.

Finally, translations in $Y$ preserve $D_7$. On compact annuli
the difference quotients of $G$ in these directions are therefore
mixed solutions on slightly smaller annuli for sufficiently small
increments. Their $L^2$ norms are bounded by the corresponding
gradient norms before shrinking. By \eqref{eq:mixed-cacc} the
quotients are bounded locally in $H^1$, so the differentiated
functions are mixed solutions as well. Iterating on fixed nested
annuli for $G(R\,\cdot)/G(Rn)$ gives uniform $H^1$ bounds up to
four differentiations in $Y$. The submean inequality for their
squares and scaling prove \eqref{eq:kernel-y}.
\end{proof}

\subsection{Integration by parts near a varying slit}

Use $K$, $\beta$, $D$ and $D_7$ as in Section~\ref{sec:kernel}
and assume the graph conditions on $D$ in
Lemma~\ref{lem:curvedslit}. Here $\lambda\in(3,4)$ is the degree
of $q$ in \eqref{eq:regular-sector}, and $L=\{z=0\}\subset\R^7$. For $R>0$ put $D_R^{\,\prime}=R^{-1}D$ and
\[
 \mathcal E_R=\{(x,0):x\in\partial_{\R^2}D_R^{\,\prime}\},
 \qquad b_R(X)=\operatorname{dist}(X,\mathcal E_R)
 \quad\text{for }X=(x,z)\in\R^3 .
\]
Fix $A\ge1$, $0<\tau<2/3$, $0<d<1$ and $0<\delta<1/4$.
Let $Z\in H^1_{\rm loc}(B_4)\cap L^2(B_4)$ be even in $z$, harmonic
off $L$, with $|Z|$ subharmonic in $B_4$ and satisfying
\eqref{eq:mixed-cacc} for interior cutoffs. At each point
$(Y,x,0)\in B_2$ satisfying
\begin{equation}\label{eq:var-good}
 s=|x|> A d^{1/\lambda},\qquad
 b_R(x,0)> A s(d/s^\lambda)^\tau ,
\end{equation}
assume that $Z$ has zero trace if $x\in D_R^{\,\prime}$ and is
harmonic across $L$ otherwise. We understand the trace condition
almost everywhere in the indicated open set.
For $f\in C_c^\infty(B_1)$ even in $z$, put
$\Omega_u=\{P:\operatorname{dist}(P,\operatorname{supp}f)<u\}$
for $0<u\le\delta$. Let $W$ be a mixed solution for $R^{-1}D_7$
in $\Omega_\delta$ with $W\in L^2(\Omega_\delta)$, as in the definition preceding
Lemma~\ref{lem:kernel}, and put $N=\|Z\|_{L^2(B_4)}$,
$M=\|W\|_{L^2(\Omega_\delta)}$. Extend the product $fW$ by
zero to $B_1$. Bounds on $|Z|$ and $|W|$ are understood almost
everywhere.

\begin{lemma}\label{lem:varcut}
Let $Z$ satisfy the preceding assumptions, including the trace
and harmonicity conditions at the points in \eqref{eq:var-good}.
Let $W\in L^2(\Omega_\delta)$ solve the mixed problem
\eqref{eq:mixed-weak} in $\Omega_\delta$ with slit $R^{-1}D_7$
as above. For each $0<\sigma<\min\{\tau,(1+2\beta)/\lambda\}$ and
all sufficiently small $R>0$ we have
\begin{equation}\label{eq:varcut}
 \left|\int_{B_1\setminus L} Z\,\Delta_{\rm cl}(fW)\right|
       \le C_{2701} d^\sigma N M \|f\|_{C^2(B_1)} .
\end{equation}
The constant and the upper bound for $R$ can be chosen independently
of $d$, $f$, $W$ and $Z$.
\end{lemma}
\begin{proof}
We may take $N=M=\|f\|_{C^2(B_1)}=1$. By hypothesis $|Z|$ is subharmonic in $B_4$, and the proof
of \eqref{eq:kernel-energy} gives subharmonicity of $|W|$ in
$\Omega_\delta$. The submean inequality therefore bounds both
functions on $\Omega_{3\delta/4}$ by a constant depending only
on $\delta$. The integral in \eqref{eq:varcut} is bounded by
such a constant by the product formula and \eqref{eq:mixed-cacc}.
Thus it suffices to consider small $d$. Fix $0<b<\beta$ and
$0<a<1/2$ such that
\begin{equation}\label{eq:var-degrees}
 1+2b>\lambda\sigma,\qquad 2a\tau>\sigma .
\end{equation}

\paragraph{Decay near the vertex and the edges.}
For $U=Z,W$ we have
\begin{equation}\label{eq:var-centre}
 |U(Y,X)|\le C_{2702}\max\{|X|,d^{1/\lambda}\}^{b}
       \quad\text{on }\Omega_{\delta/2}.
\end{equation}
Indeed choose shortened arcs inside the Dirichlet arcs of $K_S$
as in Lemma~\ref{lem:central}, with first mixed degree larger
than $b$. For small $R$, the graphs lie so close to the rays of
$\partial K$ that the corresponding sectors for $0<|x|<2$ lie
inside $D_R^{\,\prime}$ at distance at least $c_1|x|$ from its
boundary. By \eqref{eq:var-good} both functions have zero trace
on these sectors for $|x|\ge h=C_{2703}d^{1/\lambda}$, with
$C_{2703}$ sufficiently large. In the proof of
\eqref{eq:central-decay} the only properties used of the function
are this zero trace, local $H^1$ regularity, the uniform bound
and subharmonicity of its absolute value. For
$P=(Y,X)\in\Omega_{\delta/2}$ with $|X|<\delta/16$, start the
comparison on $B_{\delta/8}((Y,0))\subset\Omega_{3\delta/4}$.
For a fixed $0<\theta<1$, each reduction of the radius by
a factor $\theta$ bounds the new supremum by $\theta^b$ times
the old one. Iterate down to a radius
comparable to $h$. Below that radius use the bound at the
last step. This proves \eqref{eq:var-centre}. For larger $|X|$ use the
uniform bound.

Take constants $A_1,A_0$ large, in that order, and put
\[
 l_0=A_0d^{1/\lambda},\qquad
 w_l=A_1 l(d/l^\lambda)^\tau
       \quad\text{for }l_0\le l\le1 .
\]
For $l/2\le |x|\le 5l$, the second threshold in
\eqref{eq:var-good} is at most $w_l/2$ by the choice of $A_1$.
The ratio $w_l/l$ can be made uniformly small by increasing
$A_0$. We claim that for $U=Z,W$,
\begin{equation}\label{eq:var-edge}
 |U(Y,X)|\le C_{2704} l^b(w_l/l)^a
 \quad\text{on }\Omega_{\delta/4}\cap
  \{3l/4\le |X|\le 9l/2,\ b_R(X)\le 4w_l\}.
\end{equation}
For a point in this set choose a nearest boundary point $(x_*,0)$
in $\mathcal E_R$. On a disk of radius $c_2l$ about $x_*$ the
boundary is one graph, in coordinates $(u,v)$ along and normal
to the corresponding ray, with the positive $v$ direction into
$D_R^{\,\prime}$. Here $c_2$ can be chosen small in terms of
$\delta$ and the angular separations. Increasing $A_0$ if
necessary, we may require $8w_l<c_2l/4$ for all the indicated
scales. In relative coordinates
centred at $x_*$ this graph is $v=g(u)$ with $g(0)=0$ and
$\operatorname{Lip}(g)\le\epsilon$ for an arbitrarily small
fixed $\epsilon>0$, by decreasing the upper bound on $R$.
The sector
\[
 v\ge 3w_l+\epsilon |u|,\qquad z=0
\]
is inside the slit at distance at least $w_l$ from the boundary
on a concentric disk of half the radius. This follows from
$v-g(u)\ge3w_l$ and the Lipschitz bound. Thus both traces vanish
on the product of this sector with the $Y$ directions within
a ball of radius $c_2l/4$ centred at its translated vertex with
the given $Y$ coordinate. The ball is contained in
$\Omega_{\delta/2}$, and its base has $l/2\le |x|\le5l$.

As $\epsilon\downarrow0$ the first mixed degree for this product
increases to $1/2$. Indeed the convergence of the eigenvalues
and the extension in the four inactive directions follow from
the variational argument for shortened arcs in
Lemma~\ref{lem:central}. The value for a half-plane follows
from the positive square root solution used in
\eqref{eq:projection-edge}. Fix $\epsilon$ so that this degree
exceeds $a$. On the indicated ball $|U|$ is bounded by
$C_{2705}l^b$ by \eqref{eq:var-centre}. Compare it with the
Dirichlet integral minimizer having the same spherical values
and zero trace on the product sector. Writing $J$ for this minimizer, we see that $(|U|-J)_+$ has
zero trace on the sphere and on the product sector. It is thus
an admissible test for both the subharmonic inequality and the
mixed equation. As in
\eqref{eq:projection-edge}, the spherical expansion bounds the
quadratic mean of the minimizer on the concentric ball of radius
$8w_l$ by $C_{2706}l^b(w_l/l)^a$. This last ball contains the ball
of radius $w_l$ about the original point. The submean inequality
therefore proves \eqref{eq:var-edge}.

\paragraph{The integral identity.}
For a Lipschitz function $\chi$ on $B_1$, put
\[
 J(\chi)=\int_{\Omega_\delta\cap B_1}
         \nabla(\chi f)\cdot(Z\nabla W-W\nabla Z).
\]
Locally on $\Omega_\delta\cap B_1$ both functions are bounded
and in $H^1$, so $ZW\in H^1_{\rm loc}$. Integrating by parts
against $\nabla f$ on the full open set gives
\[
 \int_{B_1\setminus L} Z\Delta_{\rm cl}(fW)
 =\int_{\Omega_\delta\cap B_1}
       \big(ZW\Delta f+2Z\nabla W\cdot\nabla f\big)=J(1).
\]
Here all derivatives of $f$ vanish off its support and $L$ has
zero volume. In particular this calculation uses only first
weak derivatives of $Z,W$ across $L$.

Suppose $\operatorname{supp}(\chi f)\cap L$ satisfies
\eqref{eq:var-good}. This compact set is covered by neighbourhoods
where the same strict inequalities hold and the phase is fixed.
The test $\chi f Z$ has zero trace on the slit and is admissible
for $W$. For $Z$ use $\chi f W$. On each Dirichlet neighbourhood
this test has zero trace on the plane, so after localization its
two restrictions can be approximated by tests compactly supported
in the open half-balls. On the opening $Z$ is harmonic across the
plane. Thus a partition of unity gives
\[
 \int\nabla W\cdot\nabla(\chi f Z)
   =\int\nabla Z\cdot\nabla(\chi f W)=0
\]
on $\Omega_\delta\cap B_1$. Subtraction gives $J(\chi)=0$.

Take a smooth nondecreasing function $\zeta$ equal to zero on
$[0,1]$ and one on $[2,\infty)$. Write $\rho=|X|$ and put
\[
 \chi_0=1-\zeta(\rho/l_0),\qquad
 \chi_l=\big(\zeta(\rho/l)-\zeta(\rho/(2l))\big)
                  \big(1-\zeta(b_R(X)/w_l)\big)
 \quad\text{for }l=2^j l_0<1,\quad j\ge0 .
\]
The last scale satisfies $2l\ge1$. Thus on $B_1$ telescoping gives
\[
 \left(1-\chi_0-\sum_l\chi_l\right)f
 =f\sum_l\big(\zeta(\rho/l)-\zeta(\rho/(2l))\big)
                     \zeta(b_R(X)/w_l).
\]
On $L$ each summand is supported where $l\le s\le4l$ and
$b_R(X)\ge w_l$. Since $A_0>2A$ and the second threshold in
\eqref{eq:var-good} is at most $w_l/2$, both strict inequalities
in \eqref{eq:var-good} hold on this support. Consequently
$J(1)=J(\chi_0)+\sum_l J(\chi_l)$.

We record both estimates using the same argument. For $\chi=\chi_0$
let $w=l_0$ and $B=C_{2707}l_0^b$, and for $\chi=\chi_l$ let
$w=w_l$ and $B=C_{2707}l^b(w_l/l)^a$. Let $V$ be the volume of
the $w$-neighbourhood of $\operatorname{supp}(\chi f)$.
By \eqref{eq:var-centre} and \eqref{eq:var-edge} both functions
have absolute value at most $B$ on this neighbourhood. Here $w_l/l$
is sufficiently small, $l_0<\delta/8$ and $w_l<\delta/8$.
The Caccioppoli estimate \eqref{eq:mixed-cacc} with a cutoff
on this neighbourhood gives
\[
 \int_{\operatorname{supp}(\chi f)}(|\nabla Z|^2+|\nabla W|^2)
 \le C_{2708}w^{-2}B^2 V .
\]
Since $|\nabla(\chi f)|\le C_{2709}/w$ almost everywhere,
Cauchy--Schwarz yields $|J(\chi)|\le C_{2710}w^{-2}B^2V$.
For $\chi_0$ we have $V\le C_{2711}l_0^3$. For $\chi_l$ the
graphs in the relevant annulus have total length at most
$C_{2712}l$, so their $3w_l$-neighbourhood in $\R^3$ is covered
by at most $C_{2713} l/w_l$ balls of radius $5w_l$.
Thus $V\le C_{2714}l w_l^2$. It follows that
\[
 |J(1)|\le C_{2715}\left(
 l_0^{1+2b}+\sum_l l^{1+2b}(d/l^\lambda)^{2a\tau}\right)
 \le C_{2716}d^\sigma .
\]
Indeed \eqref{eq:var-degrees} gives
$l_0^{1+2b}=O(d^\sigma)$. Since $d/l^\lambda<1$ and
$2a\tau>\sigma$, the sum is bounded by
$d^\sigma\sum_l l^{1+2b-\lambda\sigma}$, a geometric sum with
positive exponent by \eqref{eq:var-degrees}. This proves \eqref{eq:varcut}.
\end{proof}

\subsection{The parameter estimate at regular endpoints}

Consider the pairs $p\in\mathcal B_3$ on the pieces of
Corollary~\ref{cor:transfer} with $\dim \widehat T_p=4$. By
Proposition~\ref{prop:length} the limit $Q_p$ in \eqref{eq:length-limit}
is unique. Its restriction $q=Q_p|_{\widehat T_p^\perp}$ is a nonzero even
$\lambda_3(p)$-homogeneous solution of \eqref{eq:signorini} in
$\R^3$ with thin plane $\{z=0\}$. Let $\mathcal P_{\rm reg}$
consist of the pairs for which $K=\{x:q(x,0)=0\}$ satisfies the
sector hypotheses preceding \eqref{eq:regular-sector} and $q$
satisfies all three estimates in \eqref{eq:regular-sector}. For each such $p$, write
$\lambda=\lambda_3(p)$ and let $\beta$ be the first mixed degree
for $K$ as in Section~\ref{sec:kernel}.

\begin{lemma}\label{lem:varflat}
Up to a set with null parameter projection, $\mathcal P_{\rm reg}$ admits
a countable subdivision on which \eqref{eq:sector-flat} and
\eqref{eq:window} hold with the same $\gamma$. The estimate
\eqref{eq:window} also holds with $h_{p,e}(Ar)$ in place of
$h_{p,e}(r)$ for each fixed $A\ge1$, with the dependence on
$p,A$ specified in Lemma~\ref{lem:sector-flat}. The exponents
may be chosen to satisfy
\begin{equation}\label{eq:varpowers}
 \begin{gathered}
 3<b<\lambda,\qquad 4<\gamma<b+1,\qquad
 0<\sigma<\min\{\tau,(1+2\beta)/\lambda\},\qquad 0<\tau<2/3,\\
 k=\min\{5,2b-2\},\qquad \kappa=\beta+\epsilon<1,\qquad
 \epsilon>0,\qquad
 \min\{k,\gamma+(\gamma-\lambda)\sigma\}>4+\kappa .
 \end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:interval} and \ref{lem:first-degree-sharp},
$\lambda>436/125$ and $\beta<7/8$. In particular,
$2\lambda-6>122/125>7/8>\beta$. Also
\[
 \lambda-3-\beta+\min\{2/3,(1+2\beta)/\lambda\}>0 .
\]
Indeed each of the two expressions under comparison after
adding $\lambda-3-\beta$ decreases in $\beta$ and increases
in $\lambda$ for $3<\lambda<4$ and $0\le\beta\le1$.
At $\lambda=436/125$ and $\beta=7/8$ the minimum in the
display is $2/3$ and the left side is positive. For the given
$\lambda,\beta$, the displayed inequality is precisely $\gamma+(\gamma-\lambda)\sigma>4+\beta$
at $\gamma=\lambda+1$ and
$\sigma=\min\{2/3,(1+2\beta)/\lambda\}$.
Take $\tau$ just below $2/3$, then $\sigma$ just below
$\min\{\tau,(1+2\beta)/\lambda\}$, $\lambda_0\le b<\lambda$
close to $\lambda$, $\gamma$ just below $b+1$ and $\epsilon$
sufficiently small.
We group equal rational choices of $b,\gamma,\sigma,\tau,\epsilon$.
Using \eqref{eq:odd-growth}, \eqref{eq:odd-low-growth} and
Lemma~\ref{lem:exact-grad}, subdivide again so that
\eqref{eq:mixed-basic} holds with lower exponent $b$. As in
Lemma~\ref{lem:sector-flat}, we retain $\widehat T_p$ defined with the
original exponent $\omega$.

As in Lemma~\ref{lem:sector-flat}, choose $\gamma-1<m<b$
and $1+m<\gamma'<b+1$ so that $[m,\gamma'-1]$ contains no mixed
degree in $\R^7$ for the slit
$K(Q_p)=\widehat T_p\times(K\times\{0\})$. Discreteness permits rational choices, which
we fix on a further countable subdivision. The only consequences of \eqref{eq:sector-rate} needed there
are uniqueness of the limiting profile and positivity of the
limiting rescaled height. Here \eqref{eq:length-limit} gives
both, since $R^{-\lambda}w_p(R\,\cdot)\to Q_p$ locally uniformly
and $R^{-\lambda}H_p(R)\to\|Q_p\|_{L^2(\mathbb S^6)}>0$.
The spectral argument for \eqref{eq:sector-step} uses
$\gamma<b+1$, while identification of the invariant directions
uses \eqref{eq:regular-sector}. Thus the argument there applies
on every piece.
\end{proof}

Fix the earlier pair $p=(x_0,s)$ on a piece of
Lemma~\ref{lem:varflat}. Put $U_R=\widehat V_{p,8R}$ and take
$D$, $H$ and $G$ from Lemmas~\ref{lem:curvedslit} and
\ref{lem:kernel}. We use $P=(Y,X)$, $X=(x,z)$ and $R=|P|$.
As in Section~\ref{sec:mixed-pairs}, write
$T(P)=u^t(x_0+P)-u^s(x_0+P)$ for $P\in B_1-x_0$ and $s<t<1$.
Since $u^s\le u^t$ and both solve \eqref{eq:obstacle} in $B_1$,
$T\ge0$ and $\Delta T=\ind_{\{u^t>0\}}(x_0+\cdot)-
\ind_{\{u^s>0\}}(x_0+\cdot)\ge0$ in $B_1-x_0$.
In particular $T$ is harmonic on $\{U_p>0\}$.

\begin{lemma}\label{lem:varlower}
There exist $c_p,r_p>0$ such that
\[
 T(Rn)\ge c_p(t-s)H(Rn)
       \quad\text{for }s<t<1,\quad 0<R<r_p .
\]
\end{lemma}
\begin{proof}
We first prove that for some $\eta_1>0$ we have
\begin{equation}\label{eq:varlower-small}
 H(X)\le C_{2901} R^{\beta+\eta_1},\qquad
 \phi(X)=o(R^\beta)
       \quad\text{as }R\downarrow0,\quad P\in K_p .
\end{equation}
By \eqref{eq:curvedslit-physical}, every limit of $X/R$ along
such points lies in $K\times\{0\}$. Indeed the distance from
$X/R$ to $R^{-1}D_3$ tends to zero, and the rescaled sets avoid
every compact subset of the opening for small $R$. Continuity and
homogeneity of $\phi$ give the second assertion.

To estimate $H$, we use a planar sector of fixed positive aperture
with vertex at each point of $D$ near zero. To see that such sectors
exist, consider one component of $K\setminus\{0\}$ with angle
$2\theta$, where $0<\theta<\pi$. Write $u$ for the coordinate
along its interior bisector and $v$ for the perpendicular
coordinate. The sector is given by $u\ge |v|\cot\theta$.
On its two perturbed boundary curves from
Lemma~\ref{lem:curvedslit} the coordinate $v$ has the form
$\pm w\sin\theta+c_1g(w)$, with $|c_1|\le1$ on either curve.
Since the Lipschitz constants of $g$ tend to zero, these maps of
$w$ have Lipschitz inverses near zero. The two curves thus form
a single Lipschitz graph $u=h(v)$ through zero. The portion of
$D$ corresponding to this sector is given locally by $u\ge h(v)$,
as follows from the choice of the opening side in
Lemma~\ref{lem:curvedslit}. There are finitely many such graphs.
Taking $L_0>0$ larger than all their Lipschitz constants, we see
that at every $A=(x_*,0)\in D_3\cap B^3_{2R}$ the translate by
$A$ of the sector $\{u\ge L_0|v|,\ z=0\}$ in one of these
coordinate systems lies in $D_3$ within $B_R^3(A)$ for small $R$.

Let $\alpha(\alpha+1)$ be the first spherical mixed eigenvalue
for this last sector in three dimensions. Its Dirichlet arc has
positive length, so $\alpha>0$. In $B_R^3(A)$ let $J$ minimize
the Dirichlet integral with spherical data $H$ and zero trace on
the translated sector. Truncation gives $J\ge0$. The function
$(H-J)_+$ has zero trace on $D_3$ in the ball and on the sphere.
Testing both weak equations with it gives $H\le J$. By
\eqref{eq:kernel-annulus}, the maximum principle in $B^3_{4R}$
and \eqref{eq:kernel-powers}, for each $\epsilon>0$ we have
$J\le C_{2902}(\epsilon)R^{\beta-\epsilon}$.
The expansion of Lemma~\ref{lem:mixed-spectrum} in three
dimensions gives
\[
 \left(\fint_{B^3_l(A)} J^2\right)^{1/2}
 \le C_{2903}(\epsilon) R^{\beta-\epsilon}(l/R)^\alpha
       \quad\text{for }0<l<R .
\]
Indeed each radial coefficient is a multiple of $l^b$ for some
$b\ge\alpha$, since finite Dirichlet integral excludes the
second power $l^{-1-b}$. Applying the submean inequality for
$J^2$ in a ball of radius $|X-A|$ about $X$ yields
\[
 H(X)\le C_{2904}(\epsilon)R^{\beta-\epsilon}
                (|X-A|/R)^\alpha
       \quad\text{for }0<|X-A|<R/2 .
\]
Thus $H$ extends continuously by zero on $D_3$ near the origin.
For $P\in K_p$ choose $A$ nearest to $X$ in $D_3$. By
\eqref{eq:curvedslit-physical}, $|X-A|\le C_{2502}R^{1+\eta}$
and $|A|<2R$ for small $R$. Taking
$\epsilon=\eta_1=\alpha\eta/2$ proves \eqref{eq:varlower-small}.

Choose $0<\delta<\min\{\beta,\eta_1\}$. For positive constants
$A_0,D_0$ define $B(0)=0$ and
\[
 B(P)=H(X)-R^{\beta+\delta}
       +A_0 R^\delta\phi(X)+D_0R^{\delta-\beta}\phi(X)^2
       \quad\text{for }0<R<1 .
\]
By \eqref{eq:varlower-small}, $B<0$ on $K_p\setminus\{0\}$
near zero for every fixed choice of the constants. By
\eqref{eq:kernel-energy} and the subharmonicity argument in
Lemma~\ref{lem:kernel}, the extensions of $H$ and $\phi$ in $Y$
satisfy $\Delta H\ge0$, $\Delta\phi\ge0$ and
$\Delta(\phi^2)=2|\nabla\phi|^2$ in distributions.
The product rule and homogeneity therefore give, away from zero,
\[
 \begin{aligned}
 \Delta B\ \ge{}&
 -(\beta+\delta)(\beta+\delta+5)R^{\beta+\delta-2}
 + A_0\delta(\delta+2\beta+5)R^{\delta-2}\phi\\
 &+2D_0 R^{\delta-\beta}|\nabla\phi|^2
 +D_0(\delta-\beta)(\delta+3\beta+5)R^{\delta-\beta-2}\phi^2 .
 \end{aligned}
\]
As in the proof of Lemma~\ref{lem:sector-lower},
$|\nabla\phi(X)|\ge c_2 |X|^{\beta-1}\ge c_2 R^{\beta-1}$
for $z\ne0$. Thus we may choose $D_0$ so large that the third
term dominates the absolute value of the first. Since
$0\le\phi(X)\le C_{2905}R^\beta$, the second dominates the
absolute value of the fourth for sufficiently large $A_0$.
This proves subharmonicity throughout the punctured ball,
including both slits.

On a fixed sufficiently small sphere the closed set where
$B\ge0$ lies in the earlier positive phase. The compact-set
comparison in Section~\ref{sec:intro} gives
$T\ge c_3(t-s)B$ there with $c_3>0$ independent of $t$.
On $\{B>0\}$ inside the sphere, $T$ is harmonic, so
$c_3(t-s)B-T$ is subharmonic. On the remaining boundary
of this set, including the origin if it lies in the boundary,
$B=0$ and $T\ge0$. The maximum principle extends the inequality
to the ball.
Finally, \eqref{eq:kernel-powers} with $\epsilon=\delta/2$ gives
$R^{\beta+\delta}=o(H(Rn))$. Hence $B(Rn)\ge H(Rn)/2$ at
all sufficiently small radii, proving the assertion.
\end{proof}

Fix a smooth radial cutoff $\chi$ equal to one on $B_{1/16}$
and zero outside $B_{1/8}$. Identify $H_0\in \widehat T_p$ with $(H_0,0)$.
For $Z$ defined near $H_0+B_{R/8}$ put
\begin{equation}\label{eq:var-moment}
 \mathcal M_R(Z,H_0)=
 \int Z(P)\Delta_{\rm cl}
 \left(\chi\left(\frac{P-H_0}{R}\right)G(P-H_0)\right)\,dP .
\end{equation}
The integral is over the complement of the thin plane in
the indicated ball. For $|P-H_0|<R/16$ off the plane, the cutoff equals one and
$G(P-H_0)$ is harmonic, so the classical Laplacian in
\eqref{eq:var-moment} vanishes there. In $\mathcal M_{2R}-\mathcal M_R$
the cutoffs themselves cancel near the pole, allowing us to use
the mixed equations.

\begin{lemma}\label{lem:vmoment}
For all sufficiently small $R>0$, $Z\in L^2(B_R)$,
$H_0\in \widehat T_p$ with $|H_0|\le R/2$ and $0\le j\le3$ we have
\begin{equation}\label{eq:vmoment-bound}
 |\nabla_{H_0}^j\mathcal M_R(Z,H_0)|
    \le C_{2811}R^{-j-\kappa}\|Z(R\,\cdot)\|_{L^2(B_1)}.
\end{equation}
For the difference estimate fix $A\ge1$ and take $\tau,\sigma$
as in \eqref{eq:varpowers}. Suppose $Z$ is defined on $B_{4R}$
and $Z(R\,\cdot)$ satisfies the hypotheses on $Z$ of
Lemma~\ref{lem:varcut} with these parameters and $0<d<1$.
Then, uniformly in $d$,
\begin{equation}\label{eq:vmoment-diff}
 |\nabla_{H_0}^j(\mathcal M_{2R}-\mathcal M_R)(Z,H_0)|
    \le C_{2812}R^{-j-\kappa}d^\sigma
                       \|Z(R\,\cdot)\|_{L^2(B_4)} .
\end{equation}
\end{lemma}
\begin{proof}
Set $G_R(P)=G(RP)/G(Rn)$ and $h=H_0/R$. Rescaling
\eqref{eq:var-moment}, the kernel including the Jacobian is
\[
 R^5G(Rn)\Delta_{\rm cl}[\chi(P-h)G_R(P-h)] .
\]
By \eqref{eq:kernel-y}, the classical Laplacian in this formula
and its first three derivatives in $h$ are bounded in $L^2(B_1)$.
Indeed the product rule involves at most first derivatives of
$\nabla_Y^iG_R$, $0\le i\le3$, on fixed annuli about $h$.
The bounds also justify differentiation in $L^2$ by translation
in $Y$. Since $R^5G(Rn)\le C_{2813}R^{-\kappa}$ by
\eqref{eq:kernel-powers}, we obtain \eqref{eq:vmoment-bound}.
For the difference, replace $\chi$ by $\chi(\cdot/2)-\chi$,
supported in $1/16\le |P|\le1/4$. After $j$ differentiations
each term is the classical Laplacian of a product of a smooth
cutoff derivative and a translate of a derivative of $G_R$.
Each cutoff derivative is even in $z$ and supported in
$\{1/16\le|P-h|\le1/4\}\subset B_1$. On its $1/64$-neighbourhood
the pole is at distance at least $3/64$, so \eqref{eq:kernel-y}
and \eqref{eq:kernel-limits} give a uniform $L^2$ bound for
the translated derivative. It solves the mixed problem there
for $R^{-1}D_7$, since translations along $\widehat T_p$ preserve the slit.
Using \eqref{eq:varcut} term by term with $\delta=1/64$ and
restoring the factor $R^{5-j}G(Rn)$ gives
\eqref{eq:vmoment-diff}.
\end{proof}

\begin{proposition}\label{prop:varnull}
We have $\LL^1(\pi_t\mathcal P_{\rm reg})=0$.
\end{proposition}
\begin{proof}
Retain the earlier pair $p$ and take a later pair $p'=(x',t)$ on
the same piece of Lemma~\ref{lem:varflat}. Use $r=|x'-x_0|$,
$R_*=8r$, $O$ and $d_L$ as in \eqref{eq:curved-compare} and write
\[
 D_R=\widehat V_{p',8R}\circ O-U_R,\qquad
 \alpha=\gamma-\lambda .
\]
The estimates below apply to sufficiently close pairs in the metric
of the piece. Since $O L_p=L_{p'}$, Lemma~\ref{lem:curved}
gives two even solutions $\widehat V_{p',8R}\circ O$ and $U_R$
of \eqref{eq:signorini} in $B_{32R}$ with the same thin plane $L_p$.
By \eqref{eq:curved}, \eqref{eq:mixed-cacc} and
\eqref{eq:varpowers},
\begin{equation}\label{eq:vchange}
 \|U_{2R}-U_R\|_{L^\infty(B_{8R})}
       +R[\nabla(U_{2R}-U_R)]_{4R}\le C_{2814}R^k .
\end{equation}
The same estimate holds for the later replacements in the aligned
coordinates. By \eqref{eq:length-limit}, \eqref{eq:curved} and
\eqref{eq:mixed-basic}, $R^{-\lambda}U_R(R\,\cdot)\to q$
locally uniformly on $B_{16}$ and strongly in $H^1$ on
smaller balls by \eqref{eq:mixed-cacc}.

\paragraph{Derivatives in the four directions of invariance.}
For a unit vector $v\in \widehat T_p$ put
$A_R(H_0)=\mathcal M_R(\partial_v U_R,H_0)$.
Tangential difference quotients of $U_R$ satisfy
\eqref{eq:mixed-cacc} and have subharmonic absolute value.
Indeed the positive part of a difference is subharmonic, since
on its positivity set the larger solution is harmonic and the
smaller is superharmonic. Passing to the limit gives the same
properties for $\partial_v U_R$. In the applications of
Lemma~\ref{lem:varcut} below, fix $A\ge\max\{1,C_{2501}\}$.
By \eqref{eq:curvedslit-good}
with $d=R^\alpha$, this derivative vanishes on the prescribed
contact region and is harmonic through the opening outside the
exceptional sets in \eqref{eq:var-good}. Thus
\eqref{eq:vmoment-diff} applies. Split the difference as
\[
 A_{2R}-A_R
 =(\mathcal M_{2R}-\mathcal M_R)(\partial_v U_R,\cdot)
    +\mathcal M_{2R}(\partial_v(U_{2R}-U_R),\cdot).
\]
For the first term \eqref{eq:sector-flat} at $8R$ bounds
$[\partial_v U_R]_{4R}$ by $C_{2815}(p)R^{\gamma-1}$. For the second term, \eqref{eq:vchange} gives
$[\partial_v(U_{2R}-U_R)]_{2R}=O(R^{k-1})$, to which we apply
\eqref{eq:vmoment-bound} at scale $2R$. For $0\le j\le3$ this yields
\[
 \sup_{|H_0|\le R/2}|\nabla^j (A_{2R}-A_R)(H_0)|
 \le C_{2815}(R^{\gamma-1-\kappa+\alpha\sigma-j}
                         +R^{k-1-\kappa-j}).
\]
Both exponents exceed $3-j$ by \eqref{eq:varpowers}.
For $j\le2$, \eqref{eq:vmoment-bound} and \eqref{eq:sector-flat}
give $|\nabla^j A_R(0)|\le C_{2816}R^{\gamma-1-\kappa-j}\to0$
as $R\downarrow0$. Summing the difference bounds at radii
$2^{-i}R$, $i\ge1$, gives $|\nabla^j A_R(0)|\le C_{2817}R^{3-j}$.
For $j=3$ both exponents are positive. Summing outwards by
doubling the radius to a fixed small interval and using
\eqref{eq:vmoment-bound} there gives a uniform bound for
$|\nabla^3 A_R(H_0)|$ when $|H_0|\le R/2$. Taylor's
formula now yields
\begin{equation}\label{eq:vflat}
 |\mathcal M_R(\partial_v U_R,H_0)|\le C_{2818}R^3
 \quad\text{for } |H_0|\le R/2,\quad v\in \widehat T_p,\quad |v|\le1 .
\end{equation}

\paragraph{The difference of the two centred Signorini replacements.}
At $R=2^{-j}R_*$ for $j\ge0$, we have
\[
 \|D_R(R\,\cdot)\|_{L^\infty(B_4)}
       \le C_{2819}r^{\gamma-3}R^3 .
\]
Indeed the proof of \eqref{eq:moment-centres} uses only
\eqref{eq:window} at fixed multiples of $r$, the inward estimate
\eqref{eq:mixed-inward} and Remark~\ref{rem:curved-transfer}.
For the centred differences, \eqref{eq:mixed-propagation}
and the iteration following it give \eqref{eq:mixed-inward}
with $l=3$, $\lambda_0=b$ and $\omega=\gamma$, since
$4<\gamma<b+1$. After division by the cube of the radius, the factor $2^{-3}$
cancels and the errors sum to $O(r^{\gamma-3})$ since $\gamma>3$.
We restrict to a sufficiently small metric neighbourhood of $p$
on the piece of Lemma~\ref{lem:varflat}. Use
$d=R^\alpha+C_{2819}r^{\gamma-3}R^{3-\lambda}$ in
Lemma~\ref{lem:curvedslit} for each of the two replacements.
When $d<1$, \eqref{eq:curvedslit-good} places both thin traces
in the same phase at every point satisfying \eqref{eq:var-good}
after rescaling. Thus $D_R(R\,\cdot)$ has zero trace on the prescribed contact
region and is harmonic across the prescribed opening. It is even
and harmonic off $L_p$ in $B_4$. As a difference of two Signorini
solutions it satisfies \eqref{eq:mixed-cacc}, and both its
positive and negative parts are subharmonic by the argument
above. This verifies the hypotheses on $Z$ in Lemma~\ref{lem:varcut}. For $d\ge1$ the direct bound \eqref{eq:vmoment-bound}
at both scales suffices, using the norm on $B_{2R}$.
Consequently \eqref{eq:vchange} and \eqref{eq:vmoment-diff} give
\[
 |\mathcal M_{2R}(D_{2R},0)-\mathcal M_R(D_R,0)|
 \le C_{2820}\big(R^{k-\kappa}+r^{\gamma-3}R^{3-\kappa}d^\sigma\big).
\]
For fixed $r$, \eqref{eq:vmoment-bound} bounds the moment at
$R$ by $C_{2821}r^{\gamma-3}R^{3-\kappa}$, which tends to zero.
Since $0<\sigma<1$, the second summand above is bounded up to
a constant by
\[
 r^{\gamma-3}R^{3-\kappa+\alpha\sigma}
 +r^{(\gamma-3)(1+\sigma)}R^{3-\kappa+(3-\lambda)\sigma}.
\]
Both powers of $R$ are positive and at $R=8r$ both terms are
of order $r^{\gamma-\kappa+\alpha\sigma}$. Summing gives
\begin{equation}\label{eq:vdiff}
 |\mathcal M_{R_*}(D_{R_*},0)|\le
 C_{2821}(r^{k-\kappa}+r^{\gamma-\kappa+\alpha\sigma})
 \le C_{2822}r^4 .
\end{equation}

\paragraph{The transverse part of the translation.}
For a unit vector $v\in L_p\cap \widehat T_p^\perp$ we have
$[\partial_v U_R]_{4R}\le C_{2823}R^{\lambda-1}$ by convergence
to $q$. The same application of \eqref{eq:vmoment-diff} as
for $A_R$ with $j=0$ and \eqref{eq:vchange} gives, on summing
from zero,
\[
 |\mathcal M_R(\partial_v U_R,0)|
 \le C_{2824}(R^{\lambda-1-\kappa+\alpha\sigma}
                     +R^{k-1-\kappa}).
\]
Here $\lambda-1>\kappa$ ensures vanishing of the moments at zero.
By \eqref{eq:sector-flat} and \eqref{eq:mixed-cacc} applied to
derivatives along $\widehat T_p$, we have
$[\nabla_Y\partial_v U_R]_{2R}\le C_{2825}R^{\gamma-2}$.
Translate the argument of $\partial_v U_R$ in \eqref{eq:var-moment}
and use \eqref{eq:vmoment-bound}. For $|H_0|\le R/2$ we obtain
\begin{equation}\label{eq:vtransverse}
 |\mathcal M_R(\partial_v U_R,H_0)|\le C_{2826}
 (R^{\lambda-1-\kappa+\alpha\sigma}
       +R^{k-1-\kappa}+R^{\gamma-1-\kappa}).
\end{equation}

Now put $R=R_*$, $e=d_L/|d_L|=e_Y+e_X$ in the two subspaces
above and $F(P)=U_R(P+d_L)-U_R(P)$. Since $8R=64r$, we use
the fixed multiple $64$ in Lemma~\ref{lem:varflat} and the
gradient comparison in Remark~\ref{rem:curved-transfer}.
As in the proof of \eqref{eq:moment-tilt}, \eqref{eq:window}
at $8R$ and \eqref{eq:sector-flat} then give
\[
 [\partial_e U_R]_{8R}\le C_{2827}r^{\gamma-1},\qquad
 [\nabla\partial_e U_R]_{4R}\le C_{2828}r^{\gamma-2},\qquad
 |e_X|\le C_{2829}r^\alpha .
\]
For the last bound, subtract $\partial_{e_Y}U_R$ and use
\eqref{eq:sector-flat} to obtain
$[\partial_{e_X}U_R]_{8R}=O(r^{\gamma-1})$.
By the argument in the proof of Lemma~\ref{lem:sector-flat}
using \eqref{eq:regular-sector}, $v\mapsto\partial_v q$ is
injective on $L_p\cap \widehat T_p^\perp$. Compactness of the unit sphere
in this subspace and strong $H^1$ convergence after scaling give
a uniform positive lower bound for
$R^{1-\lambda}[\partial_v U_R]_{8R}$ on that sphere for small $R$.
Since $R=8r$, we obtain $|e_X|=O(r^{\gamma-\lambda})$.
For $Z\in L^2(B_{2R})$ and $|H_0|\le R/2$, changing variables in
\eqref{eq:var-moment} gives
$\mathcal M_R(Z,H_0)=\mathcal M_R(Z(\cdot+H_0),0)$.
Integrating $\partial_e U_R$ along the segment therefore gives
\[
 \mathcal M_R(F,0)
   =\int_0^{|d_L|}\mathcal M_R(\partial_e U_R,l e_Y)\,dl+\mathcal E,
 \qquad
 |\mathcal E|\le C_{2830}R^{-\kappa}r^2 |e_X|
                              [\nabla\partial_e U_R]_{4R}.
\]
Indeed, replacing $le$ by $le_Y$ costs at most
$C l|e_X|[\nabla\partial_e U_R]_{4R}$ in quadratic mean on
$B_R$, by integration in the omitted direction. Apply
\eqref{eq:vmoment-bound} and integrate in $l$.
Since $|le_Y|\le r=R/8$, the two components of the derivative
in the integral are covered by \eqref{eq:vflat} and
\eqref{eq:vtransverse}, respectively. This gives
\[
 |\mathcal M_R(F,0)|\le C_{2831}
  (r^4+r^{\gamma+\alpha-\kappa}
       +r^{\gamma-\kappa+\alpha\sigma}+r^{k+\alpha-\kappa})
 \le C_{2832}r^4
\]
by \eqref{eq:varpowers}. At scale $8R$, \eqref{eq:curved-compare}
gives $\widehat G=D_R-F+O(R^k)$ on $B_R$. The error contributes
$O(R^{k-\kappa})$ to the moment by \eqref{eq:vmoment-bound}.
Combining the bound for $F$ with \eqref{eq:vdiff} gives
\begin{equation}\label{eq:vG}
 |\mathcal M_R(\widehat G,0)|\le C_{2833}r^4 .
\end{equation}

\paragraph{The sign of the limiting integral.}
Suppose there is a sequence of later pairs tending to $p$ in
the metric of the piece with $(t-s)/r^4\to\infty$. We suppress
the sequence index. By Lemma~\ref{lem:varlower},
\eqref{eq:kernel-limits} and \eqref{eq:kernel-powers},
\begin{equation}\label{eq:vM}
 M(r)\ge T(rn/2)\ge c_4(t-s)H(Rn),\qquad
 r^k=o(M(r)),\qquad R=8r .
\end{equation}
Here $M(r)=\sup_{B_r}T$. Since $rn/2=Rn/16$, the ratio
$H(rn/2)/H(Rn)$ tends to $16^{-\beta}$ as $r\downarrow0$.
The lower bound $H(Rn)\ge C_{2602}^{-1}R^\kappa$ and
$(t-s)/r^4\to\infty$ give $M(r)/r^{4+\kappa}\to\infty$,
while $k>4+\kappa$. By \eqref{eq:mixed-M}, $\widehat G(R\,\cdot)/M(r)$ is bounded
on $B_2$. It is nonnegative, and its integral on $B_{1/2}$
is bounded below by a positive constant. Indeed, subharmonicity
gives $\int_{B_{2r}} T\ge c_5 r^7 M(r)$ by averaging over balls
of radius $r$ centred in $B_r$. The map
$P\mapsto d+\Psi_{p'}(ORP)$ with $d=x'-x_0$ takes $B_{1/2}$
onto a set containing $B_{2r}$ for small $r$, since
$\Psi_{p'}$ differs from the identity by $O(r^2)$ there in
physical coordinates. Its Jacobian is comparable to $R^7$.
Taking the even part preserves the integral on $B_{1/2}$.

By \eqref{eq:curved-compare} the function
$\widehat G(R\,\cdot)/M(r)$ differs uniformly by $o(1)$ on $B_2$
from
\[
 \frac{\widehat V_{p',8R}(OR\,\cdot)-U_R(R\,\cdot+d_L)}{M(r)} .
\]
The two functions in the numerator solve \eqref{eq:signorini}
in $B_2$ with thin plane $L_p$, since $O$ maps $L_p$ onto
$L_{p'}$ and $d_L\in L_p$. After division by $R^\lambda$,
both converge uniformly to $q$ on $B_2$. For the first, the difference
from $R^{-\lambda}U_R(R\,\cdot)$ is $O(r^{\gamma-\lambda})$
by the bound on $D_R$ at $R=8r$. For the second, the translation
$d_L/R$ is bounded and its component perpendicular to $\widehat T_p$
tends to zero since $e_X\to0$. The conclusion follows from
local uniform convergence and invariance of $q$ along $\widehat T_p$. By \eqref{eq:mixed-cacc}
and the compactness argument preceding Lemma~\ref{lem:mixed-spectrum}
the difference of these two solutions divided by $M(r)$ converges
along a subsequence strongly in $L^2(B_1)$ to a nonnegative,
nonzero mixed solution $Z$ of \eqref{eq:mixed-weak} in $B_1$
for $K(q)=\R^4\times K\times\{0\}$. The strict signs in \eqref{eq:regular-sector}
give both boundary conditions away from the edges. The uniform
$o(1)$ error therefore gives $\widehat G(R\,\cdot)/M(r)\to Z$
strongly in $L^2(B_1)$ along the same subsequence.

With $G_R(P)=G(RP)/G(Rn)$, the kernel
$\Delta_{\rm cl}(\chi G_R)=G_R\Delta\chi+2\nabla\chi\cdot\nabla G_R$
off the plane is supported in $1/16\le |P|\le1/8$. By
\eqref{eq:kernel-limits} it converges strongly in $L^2$ there
to $\Delta_{\rm cl}(\chi\Gamma)$. Rescaling the moment gives
\[
 \frac{\mathcal M_R(\widehat G,0)}{M(r)R^5G(Rn)}
 \to \int_{B_1\setminus L_p}Z\Delta_{\rm cl}(\chi\Gamma).
\]
By the spherical expansion, the projection of $Z$ onto the first
mode is $c_6\Phi$ with $c_6>0$. In fact, local finite energy
excludes the negative radial power and positivity gives the
strict sign. The kernel $\Delta_{\rm cl}(\chi\Gamma)$ contains
only this angular mode. Writing $\rho=|P|$, polar integration
therefore yields
\[
 \begin{aligned}
 \int_{B_1\setminus L_p}Z\Delta_{\rm cl}(\chi\Gamma)
 &= c_6\int_{\mathbb S^6}\Phi^2
       \int_0^1\big(\rho\chi''(\rho)-(4+2\beta)\chi'(\rho)\big)\,d\rho\\
 &=c_6(5+2\beta)\int_{\mathbb S^6}\Phi^2>0 .
 \end{aligned}
\]
In view of \eqref{eq:kernel-flux} and \eqref{eq:vM}, the
denominator $M(r)R^5G(Rn)$ is at least a positive multiple of
$t-s$. This contradicts \eqref{eq:vG} along the chosen sequence.

We have proved $t-s\le C_{2834}(p)r^4$ for all sufficiently
close later pairs. Bounding the constants and reciprocal metric
radii by integers and using separability as in
Proposition~\ref{prop:window} gives a countable subdivision with
a uniform fourth-order bound on each piece. On each four-dimensional Lipschitz graph of
Corollary~\ref{cor:transfer}, the parameter is a function of
the graph coordinates with the same fourth-order bound up to
a constant. For sufficiently small distances this implies the
modulus in Theorem~\ref{lem:slice} with $d=k=4$, so each such
piece has null parameter projection. This proves the proposition.
\end{proof}

\section{The singular set for almost every parameter}

\begin{proof}[Proof of Theorem~\ref{thm:measure}]
For $p\in\mathcal A_2$, Proposition~\ref{prop:all-anomalies}
gives $\eta_p(r)/\sqrt{\ell(r)}\to2$ as $r\downarrow0$.
Put $w_r=r^{-2}W_p(r\,\cdot)$. Since $U_p$ solves
\eqref{eq:obstacle} and $\Delta P_p=1$, we have
$-\Delta w_r=\ind_{r^{-1}K_p}$ on each fixed ball for small $r$,
with $w_r=-P_p\le0$ on $r^{-1}K_p$. Hence $(w_r)_\pm$ are
subharmonic. Local compactness of $w_r/a_p(r)$ in $L^2$ and
the submean inequality give the first estimate of
\eqref{eq:transverse-tube} with $a=a_p(r)$. Applying
Lemma~\ref{lem:sharp-anomalous-tube} gives the asserted distance bound.
For $p\in\mathcal A_2^*$ the identification of the quadratic limit in
Section~\ref{sec:transverse-moment} gives $s^2=(X\cdot e_p)^2$
in the coordinates used there. The convergence of measures follows from
\eqref{eq:transverse-rate} of Proposition~\ref{prop:transverse-moment}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:reduction}]
By Proposition~\ref{hi:prop:all-high}, the pairs $p\in\mathcal S$
with $k_p\ge3$ or $\dim T_p\le3$ project under $\pi_t$ onto
a set of measure zero. For $p=(x_0,t_0)\in\mathcal O_2$ take the cubic $p_3$ constructed
before \eqref{eq:cubic}. The remainder $R=U_p-P_p-p_3$ satisfies
$-\Delta R=\ind_{K_p}$ in $B_1-x_0$. Use $H$, $M$ and $N$ from
\eqref{eq:HD} and \eqref{eq:logfrequency} for this $R$, with
$h=\sqrt H$.
Proposition~\ref{thm:frequency} gives $\lim_{r\downarrow0}N(r)\in[3,4]$.
Lemma~\ref{lem:new-compactness} excludes limits strictly
between three and four by homogeneity of the harmonic limit. If $N(r)$ in \eqref{eq:logfrequency} tends
to four as $r\downarrow0$, then \eqref{eq:log-conclusion} gives
$p\in\mathcal Q$. If $N(r)\to3$, Lemma~\ref{lem:new-doubling} with
$\varepsilon=1/2$ bounds $M(r)/M(s)$ for $0<s\le r<r_1$ by
multiples of $(r/s)^{6-1/2}$ from below and $(r/s)^{6+1/2}$
from above. Since $H/M\to1$ by the proof of
Lemma~\ref{lem:new-compactness}, taking reciprocal square roots
gives \eqref{eq:ordratios} for $h(s)/h(r)$. By
Proposition~\ref{prop:ordseven}, \eqref{eq:ordratios} implies
$p\in\mathcal L_3$. Propositions~\ref{prop:qprojection} and
\ref{lg:null} give $\LL^1(\pi_t\mathcal Q)=0$ and
$\LL^1(\pi_t\mathcal L_3)=0$, respectively.
For the anomalous rank-two points Proposition~\ref{prop:anomalous-endpoint}
gives $\LL^1(\pi_t\mathcal A_2)=0$. These cases exhaust
$\mathcal S$ by \cite[Proposition 3.9(a)]{FRS20}.

Consider now a rank-one pair $p=(x,t)$. We use the coordinates
of \eqref{eq:odd-square}.
By Section~\ref{sec:polynomial-rank-one}, $\lambda_2>2$.
If $2<\lambda_2<3$, the compactness assertion following
\eqref{eq:odd-low-growth} gives a nonzero even $\lambda_2$-homogeneous solution of
\eqref{eq:signorini} in $\R^7$ with thin plane $L_p$, contrary to
\cite[Theorem~1]{FSgap}. If $\lambda_2>3$, then
\eqref{eq:poly-next} gives $p\in\mathcal T_3$ with $p_3=0$.
If $\lambda_2=3$, Proposition~\ref{prop:odd-strict} with $k=3$
gives the limit of $r^{-3}(U_p-P_p)(r\,\cdot)$ as the sum of an
odd harmonic cubic and $H_g$ from \eqref{eq:odd-H}, where $g$
is a nonnegative homogeneous quadratic on $L_p$.
If $g=0$, the limit in \eqref{eq:odd-unique-limit} is a
harmonic cubic vanishing on $L_p$, so $p\in\mathcal T_3$.
If $g\ne0$, the harmonic part of the limit contributes zero
to its distributional Laplacian. The remaining term satisfies
$\Delta H_g=-2g\,\HH^{6}\lfloor L_p$, so $p\in\mathcal N$. Finally, the first assertion of
Proposition~\ref{prop:odd-strict} gives $\lambda_3>3$ throughout
$\mathcal T_3$.

By Proposition~\ref{prop:nonh-projection},
$\LL^1(\pi_t\mathcal N)=0$. Every $p\in\mathcal T_3$ with
$\lambda_3(p)\ge4$ belongs to $\mathcal T_4\cup\mathcal F$
by definition. Propositions~\ref{prop:T4-seven} and
\ref{prop:failed-four} give
$\LL^1(\pi_t(\mathcal T_4\cup\mathcal F))=0$.

It remains to consider $\mathcal B_3$. Take the countable pieces
of Corollary~\ref{cor:transfer} with $l=3$ and use the space
$\widehat T_p$ of Section~\ref{sec:two-dimensional-reduction} on each.
On each piece, the pairs with $\dim \widehat T_p\le3$ form a set
whose projection under $\pi_t$ is null by Corollary~\ref{cor:transfer}.
For $\dim \widehat T_p=5$, Lemma~\ref{lem:two-dimensional-reduction}
gives $w_p^{\rm ev}(r\,\cdot)=b r^{7/2}Q_{7/2,e}
+O(r^{15/4})$ uniformly on $B_1$ for some $b>0$
and some unit vector $e\in L_p\cap \widehat T_p^\perp$.
Here $h(r)=\|w_p(r\,\cdot)\|_{L^2(\mathbb S^6)}$ as in
\eqref{eq:slit-basic}. The even part has spherical norm at most
$h(r)$, so its leading term gives $h(r)\ge c_1r^{7/2}$. Together with
$h(r)\le C_2r^{7/2}$ from \eqref{eq:slit-basic}, this proves
\eqref{eq:slit-initial} with $b(r)=br^{7/2}$ and $\beta=1/4$.
Thus $p\in\mathcal P$, and $\LL^1(\pi_t\mathcal P)=0$ by
Proposition~\ref{prop:slitfinish}.

When $\dim \widehat T_p=4$, each $q\in\mathcal C_p$ is invariant under
translations along $\widehat T_p$. Thus $p\in\mathcal B_3^*$ with $F=\widehat T_p$. The centres lie on countably
many four-dimensional Lipschitz graphs by
Corollary~\ref{cor:transfer}. By Proposition~\ref{prop:transverse-null},
$\pi_t\mathcal D_*$ has measure zero. Under \eqref{eq:ray-input},
Proposition~\ref{prop:ray-null} gives
$\LL^1(\pi_t\mathcal D_{\rm ray})=0$.
For $p\in\mathcal J$ we can apply Proposition~\ref{prop:pinning}
with $\gamma=1$, by \eqref{eq:intro-cap} and
\eqref{eq:intro-finite}. Hence the pairs in $\mathcal J$ on these pieces have null
parameter projection. More generally, let $\eta$ be the constant
of Corollary~\ref{cor:uniformopening}. Lemma~\ref{lem:openinggain}
gives \eqref{eq:pin-lower} with $\gamma=1-\eta$.
For this value of $\gamma$, the expansion needed in
Proposition~\ref{prop:pinning} has the form of
\eqref{eq:intro-finite} with the following changes prescribed
by \eqref{eq:pin-expansion}. We take $D_p\subset(3,5-\eta)$ and allow a
remainder of order $O(r^{5-\eta}\ell(r)^4)$, since $4+\gamma=5-\eta$. Fix $0<\epsilon<1/4$ and put $\gamma=1/2+\epsilon$.
For every $p\in\mathcal H_*$ on these pieces, \eqref{eq:half-lower}
gives \eqref{eq:pin-lower}. Proposition~\ref{prop:pinning}
therefore gives a null parameter projection for those pairs in
$\mathcal H_*$ satisfying \eqref{eq:pin-expansion} with degrees in
$(3,4+\gamma)$ and remainder $O(r^{4+\gamma}\ell(r)^4)$.

For the remaining pairs in $E$, the proof of
Corollary~\ref{cor:uniformopening} gives
$|t-s|\le C_3|x'-x|^{\omega-1+\eta}$ for nearby pairs
$(x,s),(x',t)$ on the same piece. The exponent $\omega>4$
may depend on the piece, whereas $\eta\in(0,1)$ is common to
all the pieces.

Choose $\delta=\eta$. Since $E$ consists of singular
pairs, the preceding inclusions prove $\Sigma^t=E_t$ outside a
null set of parameters. Restrict each graph to the centres
in $\pi_x E$ on its piece and let $D_i$ be the resulting coordinate
domain. Composing the parameter with the Lipschitz parametrization
gives $f_i$ on $D_i$. Since $\omega-1+\eta>3+\delta$, the
modulus on each piece implies the asserted bound for $f_i$. When
$\dim_{\HH}\pi_x E\le 3+\delta$, each coordinate domain has
dimension at most $3+\delta<\omega-1+\eta$. The image estimate
in Section~\ref{sec:intro} therefore gives $\LL^1(\pi_t E)=0$.

Finally restrict the same four-dimensional graphs to the centres of
pairs in $\mathcal H_*$ and subdivide them by Lemma~\ref{lem:half-bound}
for a fixed $\epsilon\in(0,1/4)$. The level-set estimate in
Section~\ref{sec:intro} gives
$\dim_{\HH}(\mathcal H_*)_t\le 2\epsilon$ for almost every $t$.
Choose a sequence $\epsilon_j\downarrow0$ in $(0,1/4)$.
Outside the union of the corresponding null sets,
$\dim_{\HH}(\mathcal H_*)_t\le 2\epsilon_j$ for every $j$,
so $\dim_{\HH}(\mathcal H_*)_t=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:angular}]
By Proposition~\ref{prop:degrees}, $\mathfrak L\cap(0,M]$ is
finite for each $M>0$. Lemma~\ref{lem:interval} gives
$\mathfrak L_{3,4}\subset(\tfrac{436}{125},\tfrac{357}{100})$.
Let $Q$ be a nonzero even solution of \eqref{eq:signorini} in
$\R^3$ with thin plane $\{z=0\}$, homogeneous of degree
$\lambda\in(3,4)$. Define $f_1$ by \eqref{eq:intro-angular}.
By Lemma~\ref{lem:regular3}, $f_1=0$ is equivalent to invariance
of $Q$ under rotation through $2\pi/3$ in the thin plane.
Proposition~\ref{prop:extremal} characterizes the largest degree
$\lambda_*$ by this invariance, gives the two bounds on $\lambda_*$
and proves uniqueness up to rotation and positive rescaling.
Lemma~\ref{lem:separated} gives $|f_1|\ge c_*$ whenever $f_1\ne0$
provided $\|Q\|_{L^2(\mathbb S^2)}=1$.
\end{proof}

\begin{lemma}\label{lem:intermediate-seven}
There is a universal constant $c_*>0$ such that for almost every
$t\in I$, every $x\in\Sigma^t$ gives a pair $p=(x,t)\in E$ with
$\lambda_3(p)\in\mathfrak L_{3,4}\setminus\{\lambda_*\}$.
For every four-dimensional $F\subset L_p$ along which all
members of $\mathcal C_p$ are translation invariant, and every
$q\in\mathcal C_p$, let $Q$ and $f_k$ be the normalized restriction
and its trace coefficients from \eqref{eq:intro-angular}. Then
\[
 \mathbox{|f_1|\ge c_*,\qquad 13|f_3|\ge5|f_1|.}
\]
Equality in the second inequality holds precisely when, after a
rotation of the thin plane, $Q(x_1,x_2,z)$ is a positive multiple
of $Q_{7/2}(x_1,z)$. Furthermore,
\[
 \mathbox{\dim_{\HH}\Sigma^t<\tfrac78,\qquad
           \dim_{\HH}(E^+)_t<\tfrac38}
 \quad\text{for almost every }t\in I.
\]
\end{lemma}
\begin{proof}
Outside the exceptional set of parameters in the proof of
Theorem~\ref{thm:reduction}, each singular pair belongs to $E$
and lies on a piece with $\dim \widehat T_p=4$. First take $F=\widehat T_p$.
Each $q\in\mathcal C_p$ solves \eqref{eq:signorini} in $\R^7$
with thin plane $L_p$ and is homogeneous of degree
$\lambda_3(p)\in(3,4)$. Its odd part across $L_p$ is harmonic
by reflection and vanishes since the degree is nonintegral.
Test the distributional equation for $q$ against products of
a test function on $F^\perp$ and a nonnegative function in
$C_c^\infty(F)$ of integral one. Invariance along $F$ then
gives the Signorini conditions for $q|_{F^\perp}$ with thin
plane $L_p\cap F^\perp$. The restriction is nonzero and even
across this plane, so $\lambda_3(p)\in\mathfrak L$.

If the coefficient $f_1$ of one such limit vanishes, then
Lemma~\ref{lem:regular3} gives $p\in\mathcal D_3$.
Applying Proposition~\ref{prop:three-null} on the countably
many pieces gives a null parameter projection for these pairs.
At every remaining pair, $f_1\ne0$ for every $q\in\mathcal C_p$.
Hence $\lambda_3(p)\ne\lambda_*$ by Proposition~\ref{prop:extremal},
and $|f_1|\ge c_*$ by Lemma~\ref{lem:separated}.
By Lemma~\ref{lem:disk}, the inequality $13|f_3|\le5|f_1|$
implies either $p\in\mathcal D_*$ or $Q$ is a positive multiple
of a rotation of $Q_{7/2}$. Proposition~\ref{prop:transverse-null} gives
$\LL^1(\pi_t\mathcal D_*)=0$. For a positive multiple of a
rotation of $Q_{7/2}$, \eqref{eq:disk-coeff} with $b=c=0$ gives
$13|f_3|=5|f_1|$.

Finally, for a fixed $q$ let $H\subset L_p$ be the space of all
its tangential directions of translation invariance. Any two admissible planes $F_1,F_2$ are four-dimensional
subspaces of $H$. Choose an orthogonal map of $H$ carrying
$F_1$ to $F_2$ and extend it by the identity on $H^\perp$.
The extension fixes the normal $n$ to $L_p$ and preserves
$q$, since $q$ is constant on each translate of $H$.
Thus $q|_{F_1^\perp}$ and $q|_{F_2^\perp}$ differ only by an
orthogonal change of the two tangential variables.
In particular, $|f_1|$ and $|f_3|$ are independent of $F$.
The inequalities and the equality criterion therefore hold for
every admissible $F$ outside a single null set of parameters.

For the dimension estimates we can group the pairs by their
degree $\lambda=\lambda_3(p)$, since $\mathfrak L_{3,4}$ is
finite by Theorem~\ref{thm:angular}. Fix one such degree. Each
$q\in\mathcal C_p$ is, up to an orthogonal map and positive
scaling, the extension by constancy of a member of
$\mathcal U_\lambda$. By Corollary~\ref{cor:first-lift} we can
choose $\kappa$ and $\epsilon$ depending only on $\lambda$ with
\[
 \max\left\{\lambda-3,\max_{Q\in\mathcal U_\lambda}
       b(Q^\uparrow)\right\}<\kappa<v_\lambda,\qquad
 0<\epsilon<\min\{\lambda-3,v_\lambda-\kappa\}.
\]
Indeed $\lambda<357/100$ gives $\lambda-3<7/8$.
In particular $\sup_{q\in\mathcal C_p}b(q)<\kappa$.
For $p=(x,s)$ and $p'=(x',t)$ on one piece with
$s<t$ and $r=|x'-x|$, put
$M(r)=\sup_{P\in B_r}(u^t(x+P)-u^s(x+P))$ as in
Section~\ref{sec:mixed-pairs}. Lemma~\ref{lem:open-degree} at radius
$r/2$ and \eqref{eq:mixed-fourth} give
\begin{equation}\label{eq:final-pair}
 c_p(t-s)(r/2)^\kappa\le M(r)\le C_1 r^\omega
 \quad\text{for sufficiently small }r>0 ,
\end{equation}
where $\omega>4$. Subdivide into countably many pieces with
$c_p\ge1/j$ and admissible radii at least $1/j$ for a fixed
integer $j$ on each piece. Restrict the centres to cubes of
diameter less than $1/j$. Dividing \eqref{eq:final-pair} by
$c_p(r/2)^\kappa$ and using $r^\omega\le r^4$ yields
$t-s\le C_2r^{4-\kappa}$ on each resulting piece.

For $p\in E^+$ at this degree, take $\gamma=1+\lambda-\epsilon$.
Since $0<\epsilon<\lambda-3$ and $\lambda<4$, we have
$4<\gamma<5$ and $\lambda>\gamma-1$. Moreover, either
$\mathcal C_p$ is a singleton or \eqref{eq:window-height}
holds, since $H_p=h_v$ for $v=U_p-P_{3,p}$. Hence
$p\in\mathcal W_\gamma$. By
Proposition~\ref{prop:window}, after a further countable
subdivision we obtain \eqref{eq:final-pair} with $\gamma$
in place of $\omega$. Hence the parameter has modulus
$C_3r^{1+\lambda-\epsilon-\kappa}$ on these pieces.

Apply the level-set estimate of Section~\ref{sec:intro} in the
four-dimensional graph coordinates of Corollary~\ref{cor:transfer}.
For almost every $t$, the centres of degree $\lambda$ in
$\Sigma^t$ have Hausdorff dimension at most
$4-(4-\kappa)=\kappa<7/8$. For the centres of the same degree
in $(E^+)_t$, subtracting $1+\lambda-\epsilon-\kappa$ from
the graph dimension four gives the bound
\[
 3-\lambda+\epsilon+\kappa<3-\lambda+v_\lambda\le 3/8 .
\]
The exponents are fixed before subdivision at each degree.
Taking the maximum over the finitely many degrees preserves
both strict bounds.
\end{proof}

\begin{corollary}\label{cor:pure-null}
We have $\LL^1(\pi_t\mathcal Z_0)=0$.
\end{corollary}
\begin{proof}
Since $\mathcal Z_0\subset E$, the proof of
Theorem~\ref{thm:reduction} places every $p\in\mathcal Z_0$
outside a null set of parameters on a piece with $\dim \widehat T_p=4$.
For such $p$ write $Q_p=aQ_{7/2,e}$ with $a>0$ in the notation of
Section~\ref{sec:slit-sharp}. With $h(r)=\|w_p(r\,\cdot)\|_{L^2(\mathbb S^6)}$,
\eqref{eq:intro-limit} gives
$h(r)/r^{7/2}\to\|Q_p\|_{L^2(\mathbb S^6)}>0$.
Proposition~\ref{prop:purelimit} thus gives \eqref{eq:slit-initial}
with $b(r)=ar^{7/2}$. Hence the pair belongs to $\mathcal P$,
and Proposition~\ref{prop:slitfinish} gives the conclusion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:limit}]
Propositions~\ref{prop:minimal} and \ref{prop:reflection-min}
give the bounds for the minima. The alternatives for the contact
arcs follow from Lemma~\ref{lem:semicircle},
Proposition~\ref{prop:arcs} and Corollary~\ref{cor:three-arcs-only}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:thinlimit}]
For the even solution $w$ of \eqref{eq:signorini} in $B_{r_0}^3$
with thin plane $\{z=0\}$, write $H(r)=\|w(r\,\cdot)\|_{L^2(\mathbb S^2)}$.
Since $w$ is even in $z$, restriction to $z>0$ halves both
$\int_{B_r^3}|\nabla w|^2$ and $H(r)^2$. The frequency on the
upper half-ball is therefore $\lambda$ in the limit as $r\downarrow0$.
Corollary~\ref{cor:length-thin} gives the asserted convergence of
$r^{-\lambda}w(r\,\cdot)$. If $Q$ is a positive multiple of
$Q_{7/2}$ after a rotation of the thin plane,
Proposition~\ref{prop:purelimit} gives the bound on $\sup_{B_r^3}|w-Q|$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By the proof of Theorem~\ref{thm:reduction}, outside a null set
of parameters every singular pair $p$ lies in $E$ on a piece
with $\dim \widehat T_p=4$. Fix such a pair $p$. Proposition~\ref{prop:length}
gives \eqref{eq:intro-limit}. Restricting the locally uniform
convergence to $\mathbb S^6$ and taking $L^2$ norms gives
\[
 \lim_{r\downarrow0}r^{-\lambda_3(p)}h_v(r)
       =\|Q_p\|_{L^2(\mathbb S^6)}>0
       \quad\text{for }v=U_p-P_{3,p}.
\]
Thus $p\in\mathcal B_{\rm lim}$. Set
$a_*=\|Q_p\|_{L^2(\mathbb S^6)}$ and $q_0=Q_p/a_*$. By
Proposition~\ref{prop:length}, $q_0$ is even across $L_p$ and
invariant under translations along $\widehat T_p$. Test the distributional
conditions on $\Delta q_0$ in \eqref{eq:signorini} against products of a test function on $\widehat T_p^\perp$ and a
nonnegative smooth function of compact support and integral one on
$\widehat T_p$. Integration in $\widehat T_p$ shows that $q_0|_{\widehat T_p^\perp}$ solves
the Signorini problem in $\widehat T_p^\perp$ with thin plane
$L_p\cap \widehat T_p^\perp$. With $F=\widehat T_p$, normalize this restriction
in $L^2(\mathbb S^2)$ to obtain $Q$ and define its trace $f$ by
\eqref{eq:intro-angular}. Apply Theorem~\ref{thm:limit} to $Q$,
with $D$ the union of the nondegenerate closed zero arcs of $f$.
Suppose first that $D$ is a semicircle. By
Lemma~\ref{lem:semicircle}, $\lambda_3(p)=7/2$ and the unique
normalized profile has the form \eqref{eq:profile3} with both
forms in \eqref{eq:profile3-forms} positive semidefinite. Since $p\in\mathcal B_{\rm lim}$, we have
$\mathcal C_p=\{q_0\}$. The restriction of $q_0$ to $\widehat T_p^\perp$
is a positive multiple of $Q$, and $q_0$ is constant along $\widehat T_p$.
Thus every member of $\mathcal C_p$ has the form
\eqref{eq:profile3} in these coordinates, so $p\in\mathcal D_{\rm slit}$. If $c=0$, the sign
conditions force $b=0$ and $a>0$. Hence $p\in\mathcal Z_0$ and
Corollary~\ref{cor:pure-null} gives a null parameter image.
If the first form is positive definite, the pair belongs to
$\mathcal D_*$, whose projection is null by
Proposition~\ref{prop:transverse-null}.

The remaining semicircle case has $c>0$ and
$4c(a-c/5)=b^2$, since the first form in \eqref{eq:profile3-forms}
is singular. Choose the even solution $U$ of
\eqref{eq:signorini} given by Lemma~\ref{lem:shadow} in a ball
about zero in $\widehat T_p^\perp$ with thin plane $L_p\cap \widehat T_p^\perp$.
After division by $r^{7/2}$ the error in that lemma is $O(r^{1/4})$.
Since $q_0$ is even across $L_p$, \eqref{eq:intro-limit} gives
\[
 r^{-7/2}U(r\,\cdot)\to a_*q_0|_{\widehat T_p^\perp}
 \quad\text{locally uniformly in }\R^3\text{ as }r\downarrow0 .
\]
The limit at zero gives $U(0)=0$. Choose a unit vector $e$ in
the thin plane with $q_0(e)>0$. The convergence along this ray
gives $U(re)>0$ for all sufficiently small $r>0$. Hence zero
is a free boundary point of the trace of $U$.
Put $h_U(r)=\|U(r\,\cdot)\|_{L^2(\mathbb S^2)}$ and denote
the limiting frequency of $U$ at zero by $\lambda_U$.
The nonzero limit above gives $h_U(2r)/h_U(r)\to2^{7/2}$.
By the logarithmic height identity in \eqref{eq:length-almgren}
and frequency monotonicity, $\log(h_U(2r)/h_U(r))$ tends to
$\lambda_U\log 2$. Hence $\lambda_U=7/2$.
As verified in Lemma~\ref{lem:shadow}, the normalized limit
belongs, up to rotation and positive scaling, to the family
in \cite[(1.7)--(1.8)]{SYhalf}.

The relative interior of the zero set of the limiting trace is
$\{s<0\}$. Any rotation identifying this profile with a multiple
of $Q_{7/2}$ must therefore preserve the edge and the opening.
For $s>0$ the trace in \eqref{eq:profile3} has second derivative
$2cs^{3/2}$ in the edge direction, whereas the trace of $Q_{7/2}$
is constant along that direction. After dilation to the unit ball,
the second alternative of \cite[Theorem 1.2]{SYhalf} therefore
applies to $U$. The locally uniform limit of $r^{-7/2}U(r\,\cdot)$
identifies the leading term as $a_*q_0|_{\widehat T_p^\perp}$. Let $c_0>0$
be the exponent in that second alternative. Combining the power
estimate for $U$ with the approximation in Lemma~\ref{lem:shadow}
gives \eqref{eq:ray-input} with exponent $\min\{c_0,1/4\}$. Thus $p\in\mathcal D_{\rm ray}$ and
Proposition~\ref{prop:ray-null} gives a null parameter projection.

Consider now the case of three contact arcs. If $f_1=0$,
Theorem~\ref{thm:angular} gives $p\in\mathcal D_3$, and
Proposition~\ref{prop:three-null} gives a null parameter image.
For the remaining profiles, Theorem~\ref{thm:limit}
gives three contact arcs, $f>0$ on $O$, $g>0$ on
$\operatorname{int}D$ and order $3/2$ at each of the six endpoints. Consequently \eqref{eq:arc-leading}
and its differentiated expansion give \eqref{eq:regular-sector}.
In detail, on the unit annulus near an endpoint the trace on the
opening has a positive leading coefficient at power $3/2$ and
the conormal on the contact side has a positive leading coefficient
at power $1/2$. Two derivatives cost at most the inverse square
root of the distance to the edge. On each ball in the last line
of \eqref{eq:regular-sector} this distance is bounded below by
three quarters of its value at the centre. On closed subarcs
away from the endpoints use reflection and the strict signs.
Homogeneity gives the asserted powers at every radius. This
places $p$ in $\mathcal P_{\rm reg}$, whose projection is null
by Proposition~\ref{prop:varnull}.

By Theorem~\ref{thm:limit}, the semicircle and the three
disjoint arcs exhaust the possibilities for $D$. For each
alternative the parameter image on every piece is null. The
pieces are countable in number, and the parameters excluded in
Theorem~\ref{thm:reduction} form a null set. It follows that
$\LL^1(\{t\in I:\Sigma^t\ne\varnothing\})=0$.
For every $t\in I$ with $\Sigma^t=\varnothing$, the dichotomy
recalled in \cite[Section~1]{FS19} implies that each point of
$\Gamma^t$ is regular.
The regularity theorems of Caffarelli \cite{Caf77} and Kinderlehrer
and Nirenberg \cite{KN77} give local real analyticity.
\end{proof}

\end{document}